\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,left=0.92in,right=0.92in,top=0.8in,bottom=0.8in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2225}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{normalfont}
\usepackage{graphicx}
\usepackage{mleftright}
\mleftright
\usepackage{flafter}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={A tale of two wells: Magnetic tunneling in electric double wells and phase transitions},pdfauthor={Simon Becker}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Magnetic tunneling in electric double wells and phase transitions]{A tale of two wells: Magnetic tunneling\\ in electric double wells and phase transitions}
\author{Simon Becker}
\address{\normalfont Department of Decision Sciences, Bocconi University, Milan, Italy}
\email{\href{mailto:simon.becker@unibocconi.it}{simon.becker@unibocconi.it}}
\thanks{ORCID \href{https://orcid.org/0000-0002-6703-9511}{0000-0002-6703-9511}.}

\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
We study the first spectral gap
of~\(\left( -\mathrm{i} h \nabla - \varepsilon A \right)^{2} + V\) for a double-well
potential~\(V.\) We show that a magnetic field can close the gap even when a unique shortest
path in the Agmon metric connects the wells.

Suppose the shortest path is unique and nondegenerate, and the isolated wells have
equal ground energies both at zero field and at \(\varepsilon=\tau\sqrt h\).
For fixed \(\tau\), the ratio of the splitting at this field to its zero-field value
tends to \(\mathrm{e}^{-C\tau^2}\) as \(h\to0\). We
express~\(C\) in terms of the Lorentz force and the inverse Jacobi operator along the path,
answering a question of Helffer and Sj\"ostrand for~\(V \in C^{2}\) and~\(A \in C^{1}.\)

For symmetric wells we determine the transition from Gaussian decay of the splitting to
crossings of the lowest even and odd levels. When the shortest path becomes degenerate of
order~\(2 m\) in a transverse direction coupled to the field, the first crossings occur at
fields of order~\(h^{1 - 1/\left(2 m \right)}.\)

For analytic data we find a critical magnetic field independent of~\(h\) just before the
shortest path splits into two. At a fixed field below this threshold the ground state is even
for all sufficiently small~\(h.\) At a fixed field just above it the ground state changes
parity infinitely often as~\(h \to 0.\)

A smooth perturbation flat along the shortest path can produce infinitely many
parity changes at every fixed positive field below this threshold.
For smooth confining planar wells symmetric about both coordinate axes and a unique
nondegenerate minimizing segment, this oscillation is generic at all
sufficiently small fixed positive fields.
\end{abstract}
\maketitle
\emergencystretch=1.5em
\raggedbottom
\setlength{\abovedisplayskip}{4pt plus 2pt minus 1.5pt}
\setlength{\belowdisplayskip}{4pt plus 2pt minus 1.5pt}
\setlength{\jot}{2.5pt}
\allowdisplaybreaks[1]

\section{Introduction and main results}\label{sec:introduction}

We consider the magnetic Schr\"odinger operator on~\(L^{2} \left( \mathbb{R}^{n} \right),\)
\(n \geq 2,\)
\begin{equation}\label{eq:operator}
  P_{h,\varepsilon} \coloneqq \left(-\mathrm{i} h \nabla - \varepsilon A \left(x \right)
    \right)^{2}+V \left(x \right),\qquad h > 0,\quad \varepsilon \in \mathbb{R}.
\end{equation}
We take the Friedrichs extension from~\(C_c^\infty \left( \mathbb{R}^n \right),\)
see~\cite[Theorem~2.12]{TeschlQM}. Let
\(A \in C^{1} \left( \mathbb{R}^{n}; \mathbb{R}^{n} \right)\) and
\(V \in C^{2} \left(\mathbb{R}^{n}; [0,\infty) \right)\) be such that~\(V\) is bounded away
from zero at infinity, \(V^{-1} \left( 0 \right) = \left\{ a_{-}, a_{+} \right\}\)
and~\(D^{2} V \left( a_{\pm} \right) > 0.\) For small \(h, \left\lvert \varepsilon \right\rvert\)
write~\(\lambda_{1} \leq \lambda_{2}\) for the lowest two eigenvalues counted with multiplicity
and put
\begin{equation}\label{eq:gap-definition}
  \Delta_{h} \left( \varepsilon \right) \coloneqq \lambda_{2} \left( h, \varepsilon \right) -
    \lambda_{1} \left( h, \varepsilon \right).
\end{equation}
At zero field the contributions from the shortest paths between the wells have the same sign.
A magnetic field changes their magnitudes and relative phases. Can the gap close if there is
only one shortest path? For a nondegenerate path the gap at fields of order~\(\sqrt{h}\) is
reduced by a Gaussian factor in the resonant case. We shall see how the ground state can
change parity when the path becomes degenerate.

We write~\(t_{+} = \max \left( t, 0 \right),\) \(\log^{+} t = \left( \log t \right)_{+}\)
for~\(t > 0,\) \(B \left( a, r \right) = \left\{ x: \left\lvert x - a \right\rvert < r \right\}\)
and~\(K \Subset O\) if~\(\overline{K}\) is compact and contained in the open set~\(O.\) The \(L^{p}\)
norms are denoted by~\(\left\lVert \cdot \right\rVert_{p}.\) We
write~\(\left\lVert \cdot \right\rVert\) for the \(L^{2}\) norm and the induced operator norm. On
complex spaces the inner product is antilinear in its first argument. We denote the identity
by~\(I\) and the indicator of a set~\(E\) by~\(\mathbf{1}_{E}.\)

For a locally absolutely continuous path~\(z \colon D \to \mathbb{R}^{n}\) on an interval~\(D,\)
define its \emph{Agmon action} (or \emph{Agmon length}) and its \emph{electric action},
respectively, by
\begin{equation*}
  \mathcal{L}_{V} \left( z \right) = \int_{D} \sqrt{V \left( z \right)}\,\left\lvert \dot{z}
    \right\rvert \,\mathrm{d} s, \qquad I_{V} \left( z \right) = \tfrac{1}{2} \int_{D}
    \bigl(\left\lvert \dot{z} \right\rvert^{2} + V \left( z \right) \bigr)\,\mathrm{d} s.
\end{equation*}
The Agmon length depends only on the path, whereas the electric action also depends on the
speed at which it is traversed. The \emph{Agmon distance} is the infimum of the lengths of
absolutely continuous paths \(z \colon \left[ 0, 1 \right] \to \mathbb{R}^{n}\) joining the
given endpoints,
\begin{equation}\label{eq:agmon-distance}
  d_{V} \left( a, b \right) = \inf_{z \left( 0 \right) = a,\ z \left( 1 \right) = b} \mathcal{L}_{V} \left( z \right), \qquad S_{0} = d_{V} \left( a_{-}, a_{+} \right).
\end{equation}
For a path of finite action on~\(\mathbb{R}\) joining~\(a_{-}\) to~\(a_{+},\)
\begin{equation*}
  I_{V} \left( z \right) - \mathcal{L}_{V} \left( z \right) = \tfrac{1}{2} \int_{\mathbb{R}}
    \big(\left\lvert \dot{z} \right\rvert - \sqrt{V \left( z \right)} \big)^{2}\,\mathrm{d} s.
\end{equation*}
Thus \(I_{V} \left( z \right) \geq \mathcal{L}_{V} \left( z \right) \geq S_{0},\) with equality
throughout precisely for a shortest path traversed at speed~\(\sqrt{V}.\) By
Lemma~\ref{lem:geodesic} every shortest path (minimizing Agmon geodesic) has such a
parametrization~\(\gamma,\) unique up to translation. It satisfies
\begin{equation}\label{eq:geodesic}
  \gamma \left( s \right) \rightarrow a_{\pm} \quad \text{as } s \rightarrow \pm \infty, \qquad \left\lvert \dot{\gamma} \right\rvert^{2} = V \left( \gamma \right), \qquad \ddot{\gamma} = \tfrac{1}{2} \nabla V \left( \gamma \right).
\end{equation}
In particular \(I_{V} \left( \gamma \right) = \mathcal{L}_{V} \left( \gamma \right) = S_{0}.\)
For the passage from length to action see Simon~\cite[Proposition~1.4]{Simon}, with \(V / 2\)
in his normalization. For smooth symmetric wells at zero field~\cite[Theorem~1.5]{Simon}
gives \(h \log \Delta_{h} \left( 0 \right) \to -S_{0}.\)

Suppose that at each of the two fields~\(0\) and~\(\tau \sqrt{h}\) the wells are in resonance,
i.e., their ground energies agree when each well is considered separately. If the minimizing
Agmon geodesic~\(\gamma\) is unique and nondegenerate, then
\begin{equation*}
  \lim_{h \rightarrow 0} \frac{\Delta_{h} \left( \tau \sqrt{h} \right)}{\Delta_{h} \left( 0 \right)}
    = \mathrm{e}^{-C_{\gamma} \tau^{2}}, \qquad \tau \in \mathbb{R}.
\end{equation*}
Indeed, at these two fields the energy difference of the isolated wells vanishes.
In Theorem~\ref{thm:endpoint} the numerator is therefore
\(t_1(h)(\mathrm e^{-C_\gamma\tau^2}+\mathcal O_T(s_h))\) and the denominator is
\(t_1(h)(1+\mathcal O(s_h))\), where \(T>|\tau|\) is fixed, \(t_1(h)>0\) is the zero-field weight of the path
and \(s_h\to0\) measures the variation of the coefficients on the scale \(\sqrt h\).
The common weight cancels even if \(t_1(h)/(\sqrt h\,\mathrm e^{-S_0/h})\to0\).
Corollary~\ref{thm:gaussian-crossover} gives the range of \(\tau\) and allows a small mismatch
between the well energies.

For analytic~\(V, A,\) Helffer and Sj\"ostrand~\cite[(3.32), pp.~648--650]{HSB} computed the
coefficient~\(C_{\gamma}\) of~\(\varepsilon^{2}\) in the real part of the critical value of the
magnetic action~\eqref{eq:action} by matching phases from the two wells at a point
of~\(\gamma.\) They asked for an intrinsic expression for~\(C_{\gamma}\) that makes its
independence of the matching point clear, see~\cite[pp.~649--650, after
Proposition~3.13]{HSB}.

The second variation of~\(I_{V}\) at~\(\gamma\) gives the Jacobi operator.
Put~\(v = \dot{\gamma}.\) On~\(L^{2} \left( \mathbb{R}; \mathbb{R}^{n} \right),\) with pairing
\(\left\langle u, w \right\rangle = \int_{\mathbb{R}} u \cdot w\,\mathrm{d} s,\) let
\begin{equation}\label{eq:jacobi-operator}
  J \coloneqq -\partial_{s}^{2} + \tfrac{1}{2} D^{2} V \left( \gamma \right), \qquad D \left( J
    \right) \coloneqq H^{2} \left( \mathbb{R}; \mathbb{R}^{n} \right).
\end{equation}
Here~\(H^{k}\) is the Sobolev space of functions with weak derivatives through order~\(k\)
in~\(L^{2}.\) We call a solution of~\(J u = 0\) a Jacobi field. Time translation always gives one
such field, since differentiating~\eqref{eq:geodesic} gives~\(J v = 0.\) We call~\(\gamma\)
nondegenerate if every square-integrable Jacobi field is a multiple of~\(v,\)
\begin{equation}\label{eq:nondegenerate}
  \ker J = \mathbb{R} v.
\end{equation}
For this condition on a minimizing orbit see Schatzman~\cite[(26)]{Schatzman} and Jendrej and
Smyrnelis~\cite[(7)--(8)]{JS}. By Lemma~\ref{lem:coercivity}, \(J_{\perp} = J|_{v^{\perp}}\)
then has a bounded inverse on~\(v^{\perp}.\)
With~\(\left( D A \right)_{j k} = \partial_{k} A_{j},\) define the magnetic field tensor~\(F\)
and the \hypertarget{lorentz}{Lorentz force}~\(g\) along the path by
\begin{align*}
  F \left( x \right) & = D A \left( x \right) - D A \left( x \right)^{T}, \qquad F_{j k} \left( x
    \right) = \partial_{k} A_{j} \left( x \right) - \partial_{j} A_{k} \left( x \right), \\
  g \left( s \right) & = -F \left( \gamma \left( s \right) \right) \dot{\gamma} \left( s \right).
\end{align*}
Thus \(d \left( A \cdot \mathrm{d} x \right)\) has components~\(-F_{j k}.\) In dimension three
\(g \left( s \right) = \dot{\gamma} \left( s \right) \times \left( \nabla \times A \right) \left(
\gamma \left( s \right) \right)\)
is the Lorentz force for unit charge. For a compactly supported variation~\(u,\) differentiate
the line integral and integrate~\(A \left( \gamma \right) \cdot \dot{u}\) by parts. In any
dimension this gives, cf.~\eqref{eq:line-variation},
\begin{equation*}
  \left. \partial_{t} \int_{\gamma + t u} A \cdot \mathrm{d} x \right|_{t = 0} = \left\langle g, u
    \right\rangle.
\end{equation*}
Since~\(F\) is skew-symmetric, \(g \left( s \right) \cdot v \left( s \right) = 0\) for each~\(s.\)
Thus~\(J u_{g} = g\) has a unique solution with~\(u_{g} \perp v.\) Our answer to the question of
Helffer and Sj\"ostrand is
\begin{equation}\label{eq:main-coefficient}
  C_{\gamma} = C_{\gamma} \left( F \right) \coloneqq \tfrac{1}{2} \left\langle g, J_{\perp}^{-1} g
    \right\rangle.
\end{equation}
Indeed \(2 C_{\gamma} = \left\langle J u_{g}, u_{g} \right\rangle \geq 0\) by minimality.
By~\eqref{eq:nondegenerate} equality holds precisely when~\(u_{g} = 0,\) i.e., when the Lorentz
force vanishes along~\(\gamma.\)

A unique minimizer may be degenerate. For example, the least action among paths displaced
transversally by~\(r\) at the midpoint can be \(S_{0} + c r^{2 m} + o \left( r^{2 m} \right),\)
\(c > 0,\) \(m \geq 2.\) In this case the gap can close before the minimizer splits into two, see
Theorems~\ref{thm:smooth-quartic} and~\ref{thm:transition}.

\subsection{The spectral gap under finite regularity}\label{sec:finite-gap}
We allow several minimizing paths and unequal well energies. Put
\(d_{\pm} \left( x \right) = d_{V} \left( a_{\pm}, x \right)\) and
\(d_{V} \left( a, K \right) = \inf_{x \in K} d_{V} \left( a, x \right)\)
for~\(K \neq \varnothing.\) Fix~\(0 < r < S_{0} / 4\) and choose bounded smooth connected
domains~\(U_{\pm}\) with
\begin{equation}\label{eq:well-domains}
  \left\{ x: d_{V} \left( a_{\pm}, x \right) \leq S_{0} - r \right\} \subset U_{\pm}, \qquad a_{\mp}
    \notin \overline{U_{\pm}}.
\end{equation}
The domains overlap in the barrier, but each contains just one well.
Let~\(\mu_{\pm} \left( h, \varepsilon \right)\) be the lowest Dirichlet eigenvalues
on~\(U_{\pm}.\) Resonance
means~\(\mu_{-} \left( h, \varepsilon \right) = \mu_{+} \left( h, \varepsilon \right).\) At
zero field the change of variables \(x = a_{\pm} + \sqrt{h}\,y\) gives the harmonic oscillators
\begin{equation}\label{eq:oscillator-energies}
  -\Delta_{y} + \left\lvert M_{\pm} y \right\rvert^{2}, \qquad M_{\pm} = \big(D^{2} V \left( a_{\pm}
    \right) / 2 \big)^{1 / 2}.
\end{equation}
Each has ground energy~\(\operatorname{tr} M_{\pm}\) and excitation gap twice the smallest
eigenvalue of~\(M_{\pm}\)~\cite[Section~8.3]{TeschlQM}. In
particular~\(\mu_{\pm} \left( h, 0 \right) = h \operatorname{tr} M_{\pm} + o \left( h \right)\)
by Lemma~\ref{lem:common-spectral}. We assume that both ground energies lie below either
first excitation, i.e.,
\begin{equation}\label{fr:eq:oscillator-order}
  \max_{\pm} \operatorname{tr} M_{\pm} < \min_{\pm} \big(\operatorname{tr} M_{\pm} + 2
    \lambda_{\min} \left( M_{\pm} \right) \big).
\end{equation}
This holds if the wells are in resonance at zero field for all small~\(h.\) If the inequality
is strictly reversed, both lowest levels come from the same well.

Let~\(u_{\pm} > 0\) be the~\(L^{2}\)-normalized Dirichlet ground states at zero field. Suppose first that~\(V\) is invariant under a hyperplane reflection
exchanging the wells. Write~\(\Omega_{-}\) for the half-space
containing~\(a_{-}\) and~\(\nu\) for its outward normal.
Choose the normalized even and odd eigenfunctions~\(\psi_{+}, \psi_{-}\)
of the lowest two levels positive in~\(\Omega_{-}.\)
Green's identity on this half-space gives the Lifshitz--Herring
formula~\cite{Herring},~\cite[\S5.7.1]{DA}
\begin{align*}
 \Delta_h(0)\int_{\Omega_-}\psi_+\psi_-\,\mathrm{d}x
 &=\int_{\Omega_-}(\psi_+ P_{h,0}\psi_- -\psi_- P_{h,0}\psi_+)\,\mathrm{d}x\\
 &=h^2\int_{\partial\Omega_-}(\psi_-\partial_\nu\psi_+
             -\psi_+\partial_\nu\psi_-)\,\mathrm{d}\sigma .
\end{align*}
To recover the factor two in~\(t_{j}\) below, substitute formally
\(\psi_{\pm} = \left( u_{-} \pm u_{+} \right) / \sqrt{2}.\) The boundary integrand becomes
\(u_{-} \partial_{\nu} u_{+} - u_{+} \partial_{\nu} u_{-}.\) In the volume integral we get
\begin{equation*}
  \int_{\Omega_{-}} \psi_{+} \psi_{-}\,\mathrm{d} x\ \simeq\ \tfrac{1}{2} \int_{\Omega_{-}} \left( u_{-}^{2} - u_{+}^{2} \right) \,\mathrm{d} x\ \longrightarrow\ \tfrac{1}{2}
\end{equation*}
by concentration of~\(u_\pm\) at~\(a_\pm.\)

In general we isolate the contribution of each minimizing path~\(\gamma_j.\) Through its
midpoint~\(x_j,\)
where~\(d_{-} \left ( x_{j} \right ) = d_{+} \left ( x_{j} \right ) = S_{0} / 2,\) take a small
disc~\(\Sigma_{j} \subset U_{-} \cap U_{+}\) normal to the path. Orient its unit normal~\(\nu\)
from~\(a_{-}\) towards~\(a_{+}.\) For a real cutoff
\(\chi_{j} \in C_{c}^{\infty} \left ( \Sigma_{j} \right )\) equal to one near~\(x_{j},\) define the
\hypertarget{amplitude-zero}{zero-field tunneling amplitude} along~\(\gamma_{j}\) by
\begin{equation*}
  t_{j} \left ( h \right ) = 2 h^{2} \int_{\Sigma_{j}} \chi_{j} \left ( u_{-} \partial_{\nu} u_{+} -
    u_{+} \partial_{\nu} u_{-} \right ) \, \mathrm {d} \sigma.
\end{equation*}
Here \(\partial_{\nu} = \nu \cdot \nabla\) and~\(\mathrm {d} \sigma\) is surface measure.

In a magnetic field let~\(\varphi_{\pm}\) be normalized Dirichlet ground states in~\(U_{\pm}.\)
Write~\(P = P_{h, \varepsilon}\) as in~\eqref{eq:operator}
and~\(D_{\nu} = \partial_{\nu} - \mathrm {i} \varepsilon A \cdot \nu / h.\) For smooth
functions~\(u, v\) on a bounded smooth domain~\(\Omega,\) integration by parts gives
\begin{equation*}
  \int_{\Omega} \left ( \bar {u} P v - \overline {P u}\, v \right ) \, \mathrm {d} x = -h^{2}
    \int_{\partial \Omega} \left ( \bar {u} D_{\nu} v - v \overline {D_{\nu} u} \right ) \, \mathrm {d}
    \sigma.
\end{equation*}
The contribution of~\(\gamma_{j}\) to the off-diagonal entry of the interaction matrix is the
\hypertarget{current-def}{surface integral}
\begin{equation*}
  w_{j} \left ( h, \varepsilon \right ) = -h^{2} \int_{\Sigma_{j}} \chi_{j}
    \big( \overline {\varphi_{-}} D_{\nu} \varphi_{+} - \varphi_{+} \overline {D_{\nu} \varphi_{-}}
    \big )\, \mathrm {d} \sigma.
\end{equation*}
Thus~\(-2 w_{j} \left ( h, 0 \right ) = t_{j} \left ( h \right )\) when~\(\varphi_{\pm} = u_{\pm}.\)
For the interaction matrix see~\cite[(2.25)]{HS1} at zero field and~\cite[(3.10)]{HSB} in a
magnetic field. Changing the domains or cutoffs changes~\(t_{j} \left ( h \right )\) and the well
energies by at most \(\mathcal {O} \left ( \mathrm {e}^{- \left ( S_{0} + c \right ) / h} \right )\) for
some~\(c > 0\) (see \S\ref{sec:common-reduction}).

The error depends on the variation of~\(D^{2} V\) and~\(D A\) at scale~\(\sqrt{h}.\) Choose an
increasing concave modulus~\(\omega\) with
\(\omega \left( 0 \right) = \omega \left( 0 + \right) = 0,\) \(\omega \left( r \right) \geq r\)
on~\(\left[ 0, 1 \right],\) such that on each compact set~\(K\) we have, in operator norm,
\begin{equation}\label{eq:endpoint-rate}
  \left\lVert D^{2} V \left( x \right) - D^{2} V \left( y \right) \right\rVert + \left\lVert D A
    \left( x \right) - D A \left( y \right) \right\rVert \leq C_{K} \omega \left( \left\lvert x - y
    \right\rvert \right), \qquad x, y \in K.
\end{equation}
We write~\(s_{h} = \omega \left( \sqrt{h} \right)\) for the corresponding
\hypertarget{errorscale}{error scale}. Throughout, \(c, C > 0\) may change from line to line,
\(\mathcal{O}_{T}\) is uniform for~\(\left\lvert \tau \right\rvert \leq T,\)
\(h^{o \left( 1 \right)} = \mathrm{e}^{o \left( \left\lvert \log h \right\rvert \right)}\)
and~\(X \asymp Y\) means~\(c Y \leq X \leq C Y\) for nonnegative~\(X, Y.\) We write~\(X \sim Y\)
if~\(X / Y \to 1\) and~\(X \ll Y,\) or~\(Y \gg X,\) if~\(X / Y \to 0\) in the limit under
consideration.

For a Hermitian \(2 \times 2\) matrix with diagonal entries~\(\mu_{-}, \mu_{+}\) and off-diagonal
entry~\(w,\) the eigenvalues differ by
\(\sqrt{\left( \mu_{+} - \mu_{-} \right)^{2} + 4 \left\lvert w \right\rvert^{2}}.\) In our
case~\(w\) is, to leading order, the sum of the \hyperlink{current-def}{surface
integrals}~\(w_{j}\) in a common gauge and phase convention. This explains both the factor two
in~\(t_{j}\) and the modulus of the sum in~\eqref{eq:endpoint-gap}.
\begin{theorem}
\label{thm:endpoint}
Let \(V \in C^{2} \left( \mathbb{R}^{n}; [0, \infty) \right)\) and
\(A \in C^{1} \left( \mathbb{R}^{n}; \mathbb{R}^{n} \right),\) with
\(V^{-1} \left( 0 \right) = \left\{ a_{-}, a_{+} \right\},\)
\(D^{2} V \left( a_{\pm} \right) > 0\) and
\(\liminf_{\left\lvert x \right\rvert \rightarrow \infty} V \left( x \right) > 0.\)
Choose~\(U_{\pm}\) as in~\eqref{eq:well-domains} and assume~\eqref{fr:eq:oscillator-order}.
Suppose every minimizing Agmon geodesic satisfies~\eqref{eq:nondegenerate}. Up to
parametrization there are then finitely many such geodesics \(\gamma_{1}, \ldots, \gamma_{N}\)
(see the end of \S\ref{sec:proofs}). Set
\begin{equation}\label{eq:path-data}
  L_{j} = \int_{\gamma_{j}} A \cdot \mathrm{d} x, \qquad \delta_{h} \left( \tau \right) = \mu_{+}
    \left( h, \tau \sqrt{h} \right) - \mu_{-} \left( h, \tau \sqrt{h} \right).
\end{equation}
For small~\(h\) the weights~\(t_{j} \left( h \right)\) are positive and
\(t_{j} \left ( h \right ) = h^{1 / 2 + o \left ( 1 \right )} \mathrm{e}^{-S_{0} / h}.\) Put
\begin{equation}\label{eq:tunneling-sum}
  Z_{h} \left( \tau \right) = \sum_{j = 1}^{N} t_{j} \left( h \right) \,\mathrm{e}^{-C_{\gamma_{j}}
    \tau^{2} - \mathrm{i} \tau L_{j} / \sqrt{h}}, \qquad Z_{h} \left( 0 \right) = \sum_{j} t_{j}
    \left( h \right).
\end{equation}
For each fixed~\(T > 0,\) uniformly for~\(\left \lvert \tau \right \rvert \leq T,\)
\begin{equation}\label{eq:endpoint-gap}
  \Delta_{h} \left ( \tau \sqrt{h} \right ) = \sqrt{\delta_{h} \left ( \tau \right )^{2} + \left \lvert
    Z_{h} \left ( \tau \right ) \right \rvert^{2}} + \mathcal{O}_{T} \big(s_{h} Z_{h} \left ( 0 \right ) \big).
\end{equation}
The two lowest eigenvalues are separated from the rest of the spectrum by~\(c h.\)
If~\(Z_{h} \left( \tau \right) = 0\) and~\(\delta_{h} \left( \tau \right) \neq 0,\) the error in
replacing the gap by~\(\left \lvert \delta_{h} \left ( \tau \right ) \right \rvert\) is bounded by
\begin{equation*}
  C_{T} \frac{\left ( s_{h} Z_{h} \left ( 0 \right ) \right )^{2}}{\left \lvert \delta_{h} \left ( \tau
    \right ) \right \rvert } + C \mathrm{e}^{- \left ( S_{0} + c \right ) / h}.
\end{equation*}
\end{theorem}

A gauge change~\(A \mapsto A + \nabla f,\)
\(f \in C^{2} \left( \mathbb{R}^{n}; \mathbb{R} \right),\) leaves~\(C_{\gamma_{j}}\)
and~\(\delta_{h}\) unchanged and adds \(f \left( a_{+} \right) - f \left( a_{-} \right)\) to
each~\(L_{j}\) in~\eqref{eq:path-data}. Thus only the fluxes~\(L_{j} - L_{k}\)
enter~\eqref{eq:endpoint-gap}. For a single path the phase drops out. We use
\(C^{k, \alpha}_{\mathrm{loc}}\) for the local H\"older space of order~\(k\) and
exponent~\(\alpha.\)

\begin{corollary}
\label{thm:gaussian-crossover}
In Theorem~\ref{thm:endpoint} suppose there is just one minimizing path~\(\gamma.\)
Fix~\(T > 0.\) If
\(\left \lvert \delta_{h} \left ( \tau \right ) \right \rvert \leq C_{T} \sqrt{s_{h}}\,t_{1} \left ( h
\right )\)
for~\(\left\lvert \tau \right\rvert \leq T\) and small~\(h,\) then the first two eigenvalues are
separated from the rest by~\(c h\) and, uniformly for~\(\left\lvert \tau \right\rvert \leq T,\)
\begin{equation*}
  \frac{\Delta_{h} \left ( \tau \sqrt{h} \right )}{\Delta_{h} \left ( 0 \right )} =
    \mathrm{e}^{-C_{\gamma} \tau^{2}} + \mathcal{O}_{T} \left ( s_{h} \right ).
\end{equation*}
For~\(V \in C^{2, \alpha}_{\mathrm{loc}}\) and~\(A \in C^{1, \alpha}_{\mathrm{loc}},\)
\(0 < \alpha \leq 1,\) one can take~\(s_{h} = h^{\alpha / 2}.\) Suppose now
that~\(C_{\gamma} > 0.\) Fix~\(0 < \kappa < 1.\) If
\(\left\lvert \delta_{h} \left( \tau \right) \right\rvert^{2} \leq C s_{h} t_{1} \left( h
\right)^{2} \mathrm{e}^{-C_{\gamma} \tau^{2}}\)
throughout \(C_{\gamma} \tau^{2} \leq \kappa \log \left( 1 / s_{h} \right),\) then uniformly in
this interval
\begin{equation}\label{eq:relative-gaussian}
  \frac{\Delta_{h} \left( \tau \sqrt{h} \right)}{\Delta_{h} \left( 0 \right)} =
    \mathrm{e}^{-C_{\gamma} \tau^{2}} \big(1 + \mathcal{O}_{\kappa} \left( \left( 1 + \tau^{4} \right)
    s_{h}^{1 - \kappa} \right) \big).
\end{equation}
In particular, both conclusions hold without a condition on the well energies if an
isometry~\(R\) exchanges the wells, \(V \circ R = V\) and
\(R^{*} A \coloneqq \left( D R \right)^{T} \left( A \circ R \right) = \pm A + \nabla f\) for
some real~\(f \in C^{2}.\)
\end{corollary}

\subsection{The Gaussian factor}\label{sec:why-gaussian}
Helffer and Sj\"ostrand already obtained the Gaussian for analytic coefficients~\cite[(3.32)
and Remark~3.17]{HSB}. To see why the coefficient in Corollary~\ref{thm:gaussian-crossover}
involves the inverse of the Jacobi operator~\eqref{eq:jacobi-operator}, vary the minimizing
Agmon geodesic~\(\gamma\) in a direction orthogonal to its velocity~\(v = \dot{\gamma}.\) Let
\(u \in H^{2} \left( \mathbb{R}; \mathbb{R}^{n} \right)\) be such a direction, normalized
by~\(\left\langle J u, u \right\rangle = 1.\) For~\(A \left( a_{\pm} \right) = 0\) the two
variations computed in \S\ref{sec:proofs} give
\begin{align*}
  I_{V} \left( \gamma \pm t u \right) & = S_{0} + t^{2} / 2 + o \left( t^{2} \right), \\
  \int_{\gamma \pm t u} A \cdot \mathrm{d} x & = \int_{\gamma} A \cdot \mathrm{d} x \pm b t + o
    \left( t \right), \qquad b = \left\langle g, u \right\rangle.
\end{align*}
Write~\(L \left( z \right) = \int_{z} A \cdot \mathrm{d} x.\) By Stokes' theorem
\(L \left( \gamma + t u \right) - L \left( \gamma - t u \right)\) is the magnetic flux through
the strip between these paths. With~\(t = \sqrt{h}\,r\) and~\(\varepsilon = \sqrt{h}\,\tau,\) the
two formal path contributions factor as \[ \exp\!\left(-\frac{I_V(\gamma\pm tu)+\mathrm
i\varepsilon L(\gamma\pm tu)}h\right) \simeq \underbrace{\mathrm e^{-(S_0+\mathrm
i\varepsilon L(\gamma))/h}}_{\text{contribution of }\gamma} \mathrm e^{-r^2/2}\mathrm
e^{\mp\mathrm i\tau br}. \] After division by the common factor the sum is
\begin{equation*}
  \mathrm{e}^{-r^{2} / 2} \big(\mathrm{e}^{-\mathrm{i} \tau b r} + \mathrm{e}^{\mathrm{i} \tau b r}
    \big) = 2 \mathrm{e}^{-r^{2} / 2} \cos \left( \tau b r \right).
\end{equation*}

We now examine the dependence of the phase on the variation of~\(\gamma.\) If the
\hyperlink{lorentz}{Lorentz force}~\(g\) vanishes, so does the first variation of the phase.
Otherwise we put
\begin{equation*}
  u = \frac{u_{g}}{\sqrt{\left\langle g, u_{g} \right\rangle }}, \qquad u_{g} = J_{\perp}^{-1} g.
\end{equation*}
Then~\(b J u = g\) and~\(b^{2} / 2 = C_{\gamma}\) by~\eqref{eq:main-coefficient}. On any
finite-dimensional subspace~\(E \subset H^{2} \cap v^{\perp}\) containing~\(u,\) take coordinates
orthonormal for~\(\left\langle J \cdot, \cdot \right\rangle\) with first vector~\(u.\)
Write~\(z = r u + w,\) where~\(\left\langle J u, w \right\rangle = 0.\) Then
\begin{equation*}
  \left\langle J z, z \right\rangle = r^{2} + \left\langle J w, w \right\rangle, \qquad \left\langle
    g, z \right\rangle = b \left\langle J u, z \right\rangle = b r.
\end{equation*}
Thus in the quadratic approximation the integral for displacements \(\sqrt{h}\,z\) factors as
\begin{equation*}
  \int_{\mathbb{R}} \mathrm{e}^{-r^{2} / 2} \cos \left( \tau b r \right) \,\mathrm{d} r
    \int_{\mathbb{R}^{\dim E - 1}} \mathrm{e}^{-\left\lvert y \right\rvert^{2} / 2}\,\mathrm{d} y,
\end{equation*}
where~\(y\) denotes the coordinates of~\(w.\) The second factor cancels upon division by the
value at~\(\tau = 0.\) The first gives
\begin{equation*}
  \frac{1}{\sqrt{2 \pi}} \int_{\mathbb{R}} \mathrm{e}^{-r^{2} / 2} \cos \left( \tau b r \right)
    \,\mathrm{d} r = \mathrm{e}^{-b^{2} \tau^{2} / 2} = \mathrm{e}^{-C_{\gamma} \tau^{2}}.
\end{equation*}
This computation uses only ordinary Lebesgue integrals.

We now recover the same Gaussian from the \hyperlink{current-def}{surface integral} in
\S\ref{sec:finite-gap}. For either well~\(a = a_{\pm}\) let
\(d = d_{\pm} = d_{V} \left( a, \cdot \right)\) be the Agmon
distance~\eqref{eq:agmon-distance}. Use the Wentzel--Kramers--Brillouin (WKB) ansatz
\(\varphi_{\pm} \simeq f\,\mathrm{e}^{-\Psi / h}\) with amplitude~\(f\) and complex phase~\(\Psi.\)
Acting on the exponential, \(-\mathrm{i} h \nabla - \varepsilon A\) produces the
factor~\(\mathrm{i} \left( \nabla \Psi + \mathrm{i} \varepsilon A \right).\) Since the energy
is of order~\(h,\) the leading terms in~\eqref{eq:operator} give
\begin{equation*}
  \left( \nabla \Psi + \mathrm{i} \varepsilon A \right)^{2} = V, \qquad \Psi \left( a \right) = 0,
\end{equation*}
where~\(Z^{2} = \sum_{j} Z_{j}^{2}.\) In this eikonal equation set
\(\Psi = d - \mathrm{i} \varepsilon \theta + \varepsilon^{2} q + \cdots.\)
Using~\(\left\lvert \nabla d \right\rvert^{2} = V\) and comparing the coefficients
of~\(\varepsilon\) and~\(\varepsilon^{2}\) gives
\begin{equation*}
  \nabla d \cdot \nabla \theta = \nabla d \cdot A, \qquad 2 \nabla d \cdot \nabla q = \left\lvert A
    - \nabla \theta \right\rvert^{2}, \qquad \theta \left( a \right) = q \left( a \right) = 0.
\end{equation*}
Integrating along the minimizing arc~\(\dot{z} = \nabla d \left( z \right)\) with
\(z \left( -\infty \right) = a\) and~\(z \left( 0 \right) = x\) gives
\begin{equation*}
  \theta \left( x \right) = \int_{z} A \cdot \mathrm{d} x, \qquad q \left( x \right) = \tfrac{1}{2}
    \int_{-\infty}^{0} \left\lvert \left( A - \nabla \theta \right) \left( z \left( s \right)
    \right) \right\rvert^{2}\,\mathrm{d} s.
\end{equation*}
We denote these functions by~\(\theta_{\pm}, q_{\pm}\) for the two wells.
At~\(\varepsilon = \sqrt {h}\, \tau\) the quadratic term in~\(\Psi\) therefore
contributes~\(\mathrm {e}^{-\varepsilon^{2} q_{\pm} / h} = \mathrm {e}^{-\tau^{2} q_{\pm}}.\)

Let~\(\Sigma\) meet~\(\gamma\) normally at~\(x_{0},\) where
\(d_{-} \left ( x_{0} \right ) = d_{+} \left ( x_{0} \right ) = S_{0} / 2.\) In the
\hyperlink{current-def}{surface integral} the derivatives of the phases give the leading term
\begin{equation*}
  h \big( \overline {\varphi_{-}} D_{\nu} \varphi_{+} - \varphi_{+} \overline {D_{\nu} \varphi_{-}}
    \big ) \simeq \overline {\varphi_{-}} \varphi_{+} \big( \partial_{\nu} \overline {\Psi_{-}} -
    \partial_{\nu} \Psi_{+} - 2 \mathrm {i} \varepsilon A \cdot \nu \big ).
\end{equation*}
At~\(x_{0}\) the last factor tends to~\(2 \sqrt {V \left ( x_{0} \right )},\) since
\(\nabla d_{\pm} \left ( x_{0} \right ) = \mp \sqrt {V \left ( x_{0} \right )}\, \nu.\)
Put~\(D = d_{-} + d_{+}\) and~\(\Theta = \theta_{-} - \theta_{+}.\) The exponent in the product
is
\begin{equation*}
  -\frac {\overline {\Psi_{-}} + \Psi_{+}}{h} = -\frac {D}{h} - \frac {\mathrm {i} \tau}{\sqrt {h}} \Theta
    - \tau^{2} \left ( q_{-} + q_{+} \right ) + o \left ( 1 \right ).
\end{equation*}
For a justification under our regularity assumptions see \S\ref{sec:flux-proof}.

The restriction of~\(D\) to~\(\Sigma\) has a nondegenerate minimum~\(S_{0}\) at~\(x_{0}\)
by~\eqref{eq:second-variation-on-section} and~\eqref{eq:nondegenerate}.
Write~\(H = D^{2}_{\Sigma} D \left ( x_{0} \right ) > 0\) for its Hessian
and~\(\beta = \nabla_{\Sigma} \Theta \left ( x_{0} \right )\) for the tangential gradient. Put~\(x = x_{0} + \sqrt {h}\, Y\) in orthonormal coordinates on~\(\Sigma.\)
For bounded~\(Y\) we have
\[
 D \left ( x \right ) = S_{0} + \tfrac {h}{2} Y \cdot H Y + o \left ( h \right ), \qquad
 \Theta \left ( x \right ) = \Theta \left ( x_{0} \right ) + \sqrt {h}\, \beta \cdot Y + o \left ( \sqrt {h} \right ).
\]
By reducing the radius of the original disc we have
\( D(x)-S_0\geq c|x-x_0|^2 \) there, with~\(c>0\) independent
of~\(h.\) We can therefore pass to the limit on the expanding discs since
\[
 \exp \left ( - \frac {D \left ( x \right ) - S_{0}}{h} \right )\leq\exp( -c|Y|^{2} ).
\]
In taking the ratio to the zero-field current we cancel
\(h^{( n - 1 )/2}\mathrm {e}^{-S_{0} / h}\) and the common value of the
amplitude at~\(x_{0}.\) Extract the constant phase
\(\exp \left ( -\mathrm {i} \tau \Theta \left ( x_{0} \right ) / \sqrt {h} \right ).\)
Besides~\(\exp( -\tau^{2}( q_{-}+q_{+} )( x_{0} ) )\) there remains the
Fourier transform of a normalized Gaussian,
\begin{equation*}
  \frac {\displaystyle \int_{\mathbb {R}^{n - 1}} \mathrm {e}^{-Y \cdot H Y / 2 - \mathrm {i} \tau \beta
    \cdot Y}\, \mathrm {d} Y}{\displaystyle \int_{\mathbb {R}^{n - 1}} \mathrm {e}^{-Y \cdot H Y /
    2}\, \mathrm {d} Y} = \mathrm {e}^{-\tau^{2} \beta \cdot H^{-1} \beta / 2}.
\end{equation*}
Indeed, set~\(Z = H^{1 / 2} Y.\) The Jacobians cancel, and
\(\beta \cdot Y = \left ( H^{-1 / 2} \beta \right ) \cdot Z.\) If~\(\beta \neq 0,\) take the first
axis parallel to~\(H^{-1 / 2} \beta\) and integrate in that coordinate. For~\(\beta = 0\) the
quotient is one. This calculation accounts only for motion of the common endpoint. The two
arcs with that endpoint fixed contribute~\(q_{-}\) and~\(q_{+}.\) By
Lemma~\ref{fr:lem:coefficient},
\begin{equation*}
  q_- \left( x_0 \right)+q_+\left( x_0 \right)+\tfrac{1}{2} \beta \cdot H^{-1} \beta=
    \tfrac{1}{2} \left\langle g, J_\perp^{-1} g \right\rangle=C_\gamma.
\end{equation*}
Thus the three terms on the left may depend on the section, but their sum is intrinsic.

Under the hypotheses of Corollary~\ref{thm:gaussian-crossover}, assume in addition
that~\(V, A \in C^\infty\) and that the wells are in resonance at both fields. For every
fixed~\(M > 0\) we prove in \S\ref{sec:smooth-coefficients}, following Helffer and
Sj\"ostrand~\cite[Remark~3.17]{HSB},
\begin{equation*}
  \mathrm{e}^{C_{\gamma} \tau^{2}} \frac{\Delta_{h} \left( \tau \sqrt{h} \right)}{\Delta_{h} \left(
    0 \right)} = 1 + \mathcal{O}_{M} \big(h \left( 1 + \tau^{4} \right) \big), \qquad \left\lvert \tau
    \right\rvert \leq M \sqrt{\log \left( 1 / h \right)}.
\end{equation*}

\subsection{The magnetic action and the splitting for analytic coefficients}\label{sec:action-intro}
For analytic coefficients we can keep a sufficiently small~\(\varepsilon\) fixed as~\(h \to 0,\)
as in~\cite[Proposition~3.12]{HSB}. Its permitted size may depend on the path. Choose the
gauge \(A \left( a_{\pm} \right) = 0.\) Extend~\(V, A\) holomorphically near
\(\overline{\gamma \left( \mathbb{R} \right)}.\) We extend both the Euclidean dot product and
the~\(L^{2}\) pairing on curves by complex bilinearity, so
\(\dot{z}^{\,2} = \sum_{k} \dot{z}_{k}^{2}.\) For small
\(u \in H^{2} \left( \mathbb{R}; \mathbb{C}^{n} \right)\) put
\begin{equation}\label{eq:action}
  \mathcal{A}_{\varepsilon} \left( z \right) \coloneqq \int_{\mathbb{R}} \left( \tfrac{1}{2}
    \dot{z}^{\,2} + \tfrac{1}{2} V \left( z \right) + \mathrm{i} \varepsilon A \left( z \right)
    \cdot \dot{z} \right) \mathrm{d} s, \qquad z \coloneqq \gamma + u.
\end{equation}
For real~\(z, \varepsilon\) we have
\(\operatorname{Re} \mathcal{A}_{\varepsilon} \left( z \right) = I_{V} \left( z \right)\) and
\(\operatorname{Im} \mathcal{A}_{\varepsilon} \left( z \right) = \varepsilon \int_{z} A \cdot
\mathrm{d} x.\)
In particular~\(\mathcal{A}_{0} = I_{V}\) on real paths. The dependence of the decay rate
on~\(\varepsilon\) comes from evaluating the action at a complex critical
path~\(z_{\varepsilon}\) issuing from~\(\gamma.\) Differentiating at zero gives
\(J \partial_{\varepsilon} z_{\varepsilon}|_{0} = -\mathrm{i} g,\) so after fixing translation,
\(z_{\varepsilon} = \gamma - \mathrm{i} \varepsilon u_{g} + \mathcal{O} \left( \varepsilon^{2} \right).\)
For~\(g \neq 0\) this path is nonreal for small~\(\varepsilon \neq 0.\) For the action integral
see~\cite[Remark~3.16]{HSB} and for the choice of gauge and convergence see
\S\ref{sec:critical-action}.

\begin{theorem}
\label{thm:main}
Let \(V \in C^{\infty} \left( \mathbb{R}^{n}; [0, \infty) \right)\) and
\(A \in C^{\infty} \left( \mathbb{R}^{n}; \mathbb{R}^{n} \right).\) Let~\(a_{-}, a_{+}\) be
distinct zeros of~\(V\) with~\(D^{2} V \left( a_{\pm} \right) > 0.\) Suppose that~\(\gamma\) is a
minimizing geodesic for~\eqref{eq:agmon-distance}, parametrized as in~\eqref{eq:geodesic},
that meets no zero of~\(V\) in its interior and satisfies~\eqref{eq:nondegenerate}. Assume
that~\(V\) and~\(A\) are real analytic on a neighborhood
of~\(\overline{\gamma \left ( \mathbb{R} \right )}.\)

In the gauge \(A \left( a_{\pm} \right) = 0,\) for all sufficiently small~\(\varepsilon\) there
is a unique critical curve~\(z_{\varepsilon} \coloneqq \gamma + u_{\varepsilon}\)
of~\eqref{eq:action} with~\(u_{\varepsilon}\) small
in~\(H^{2} \left( \mathbb{R}; \mathbb{C}^{n} \right)\)
and~\(\left\langle u_{\varepsilon}, v \right\rangle = 0.\) The curve and its critical value
\(S \left( \varepsilon \right) \coloneqq \mathcal{A}_{\varepsilon} \left( z_{\varepsilon} \right)\)
are analytic in~\(\varepsilon.\) For real~\(\varepsilon,\)
\begin{equation*}
  S \left( \varepsilon \right) = S_{0} + \mathrm {i} \varepsilon \int_{\gamma} A \cdot \mathrm {d} x +
    \sum_{j \geq 1} C_{2 j} \varepsilon^{2 j} + \mathrm {i} \sum_{j \geq 1} \Phi_{2 j + 1}
    \varepsilon^{2 j + 1}, \qquad C_{2 j}, \Phi_{2 j + 1} \in \mathbb {R},
\end{equation*}
where~\(C_{2} = C_{\gamma}\) is given by~\eqref{eq:main-coefficient}. All critical curves
sufficiently close to~\(\gamma\) have the same action. In particular the choice of a transverse
condition fixing translation does not affect~\(S.\) The coefficients of order at least two are
gauge invariant. To compute those through order~\(2 j + 1\) one needs only the derivatives
of~\(V\) and~\(F\) along~\(\gamma\) and~\(j\) applications of~\(J_{\perp}^{-1}\) by
Proposition~\ref{prop:all-order-recursion}. If~\(g = 0,\) then~\(z_{\varepsilon} = \gamma\) and
\(S \left( \varepsilon \right) = S_{0} + \mathrm {i} \varepsilon \int_{\gamma} A \cdot \mathrm {d} x\)
exactly.
\end{theorem}

Jain and Kivelson~\cite{JK} studied both the modulus and the phase of the tunneling matrix
element in a strong field, comparing semiclassical path integrals with numerical solutions
for planar wells. For escape from a metastable well, Sharpee, Dykman and Platzman~\cite[(2),
(7)--(9)]{SDP} follow a complex trajectory until position and momentum are real. Here the
minima of~\(V\) prescribe both endpoints.

For the splitting we need the individual contributions of the minimizing
geodesics~\(\gamma_{j}.\) Expanding the two covariant derivatives in the
\hyperlink{current-def}{interaction coefficient}~\(w_{j} \left( h, \varepsilon \right)\) of
\S\ref{sec:finite-gap} gives
\begin{equation}\label{eq:local-flux}
  w_{j} = -\int_{\Sigma_{j}} \chi_{j} \big[h^{2} \left ( \overline {\varphi_{-}}\, \partial_{\nu}
    \varphi_{+} - \varphi_{+} \partial_{\nu} \overline {\varphi_{-}} \right ) - 2 \mathrm {i} h
    \varepsilon \left ( A \cdot \nu \right ) \overline {\varphi_{-}} \varphi_{+} \big]\, \mathrm {d}
    \sigma.
\end{equation}
At zero field~\(-2 w_{j} \left( h, 0 \right) = t_{j} \left( h \right)\) for positive ground
states.

\begin{theorem}
\label{cor:spectral-tunneling}
Assume the hypotheses of Theorem~\ref{thm:endpoint} with~\(V, A\) smooth and real analytic near
\(\bigcup_{j} \overline{\gamma_{j} \left ( \mathbb{R} \right )}.\) Let~\(S_{j}\) be the action of
Theorem~\ref{thm:main} along~\(\gamma_{j}.\) Choose the phases of~\(\varphi_{\pm}\) as in
\S\ref{sec:analytic-flux}, with both states positive at zero field. There are constants
\(c, \varepsilon_{0}, h_{0} > 0\) such that, uniformly for real
\(\left \lvert \varepsilon \right \rvert \leq \varepsilon_{0}\) and~\(0 < h < h_{0},\)
\begin{equation}\label{eq:uniform-spectral-input}
  w_{j} \left( h, \varepsilon \right) = \sqrt{h}\,\mathrm{e}^{-S_{j} \left( \varepsilon \right) / h}
    b_{j} \left( \varepsilon, h \right) + \mathcal{O} \left( \mathrm{e}^{- \left( S_{0} + c \right) / h}
    \right).
\end{equation}
Each amplitude~\(b_{j}\) has an expansion in integer powers of~\(h.\) More precisely,
\(b_{j} \left( \cdot, h \right)\) and its coefficients~\(b_{j, k}\) are holomorphic on a fixed
complex neighborhood of~\(\left[ -\varepsilon_{0}, \varepsilon_{0} \right].\) In the supremum
norm there, for constants~\(C, c_{*} > 0\) independent of~\(j, h,\)
\begin{equation*}
  \left\lVert b_{j, k} \right\rVert \leq C^{k + 1} k!, \qquad \Big\lVert b_{j} \left( \cdot, h
    \right) - \sum_{k = 0}^{m - 1} h^{k} b_{j, k} \Big\rVert \leq C^{m + 1} m!h^{m}, \qquad 1 \leq m
    \leq c_{*} / h.
\end{equation*}
The leading coefficient is given by~\eqref{eq:leading-flux-symbol} and satisfies
\begin{equation*}
  b_{j, 0} \left( 0 \right) = -\tfrac{1}{2} \lim_{h \to 0} \frac{t_{j} \left( h
    \right)}{\sqrt{h}\,\mathrm{e}^{-S_{0} / h}} < 0, \qquad \inf_{j,\,\left\lvert \varepsilon
    \right\rvert \leq \varepsilon_{0}} \left\lvert b_{j, 0} \left( \varepsilon \right) \right\rvert
    > 0.
\end{equation*}
The gap is
\begin{equation}\label{eq:analytic-gap}
  \Delta_{h} \left( \varepsilon \right) = \sqrt{\delta_{h} \left( \varepsilon / \sqrt{h} \right)^{2}
    + 4 h \Big\lvert \textstyle \sum_{j} b_{j} \left( \varepsilon, h \right) \mathrm{e}^{-S_{j}
    \left( \varepsilon \right) / h} \Big\rvert^{2}} + \mathcal{O} \left( \mathrm{e}^{- \left( S_{0} + c
    \right) / h} \right).
\end{equation}
For one path at resonance
\(\Delta_{h} \left( \varepsilon \right) = \sqrt{h}\,a \left( \varepsilon \right)
\mathrm{e}^{-\operatorname{Re} S_{1} \left( \varepsilon \right) / h} \left( 1 + \mathcal{O} \left( h \right)
\right)\)
with~\(a = 2 \left\lvert b_{1, 0} \right\rvert\) positive, even and real analytic.
\end{theorem}
Multiplying the two states by~\(\mathrm{e}^{\mathrm{i} \alpha_{\pm}}\) multiplies every~\(w_{j}\)
by \(\mathrm{e}^{\mathrm{i} \left( \alpha_{+} - \alpha_{-} \right)}.\) The error
in~\eqref{eq:analytic-gap} is absolute. At a cancellation it need not be small relative to
the gap.

\subsection{Tunneling amplitudes at zero field}\label{sec:weights-intro}
For the \hyperlink{amplitude-zero}{amplitude}~\(t_{j} \left( h \right)\) along~\(\gamma_{j},\)
Theorem~\ref{thm:endpoint} gives
\(t_{j} \left( h \right) / \left( \sqrt{h}\,\mathrm{e}^{-S_{0} / h} \right) = h^{o \left( 1 \right)}.\)
This ratio may tend to zero. To obtain a positive limit it suffices to control the
accumulated variation of~\(D^{2} V\) as one approaches the wells. Let~\(\omega_{V}\) be a concave
modulus of continuity of~\(D^{2} V\) in small balls about the wells. We use one comparable to
the oscillation of~\(D^{2} V\) at each scale plus the scale itself, as constructed at the start
of \S\ref{sec:agmon-distance}. We prove the estimates below in \S\ref{sec:flux-proof}. Under
the local Dini condition
\begin{equation}\label{eq:dini}
  \int_{0}^{1} \omega_{V} \left( s \right) \,\frac{\mathrm{d} s}{s} < \infty,
\end{equation}
put
\begin{equation}\label{eq:integrated-modulus}
  E_{h} = s_{h} + \int_{0}^{\sqrt{h}} \omega_{V} \left( s \right) \,\frac{\mathrm{d} s}{s} +
    \omega_{V} \left( \sqrt{h} \right) \log \left( 1 / h \right).
\end{equation}
Then~\(E_{h} = o \left( 1 \right)\) by~\eqref{eq:dini}, as shown in \S\ref{sec:agmon-distance}.
The constants~\(a_{j}\) below depend only on~\(V,\) see~\eqref{fr:eq:dini-limit-weight} and
Proposition~\ref{fr:prop:interaction}.
\begin{corollary}
\label{thm:finite-crossover}
Under the hypotheses of Theorem~\ref{thm:endpoint} and~\eqref{eq:dini}, there are~\(a_{j} > 0\)
such that
\begin{equation}\label{eq:fixed-prefactors}
  t_{j} \left( h \right) = \sqrt{h}\,\mathrm{e}^{-S_{0} / h} \big(a_{j} + \mathcal{O} \left( E_{h} \right)
    \big).
\end{equation}
Replacing the weights in Theorem~\ref{thm:endpoint} by their leading terms gives, uniformly
for~\(\left\lvert \tau \right\rvert \leq T,\)
\begin{equation}\label{fr:eq:detuned-gap}
  \Delta_{h} \left( \tau \sqrt{h} \right) = \sqrt{\delta_{h} \left( \tau \right)^{2} +
    h\,\mathrm{e}^{-2 S_{0} / h} \Big\lvert \sum_{j} a_{j}\,\mathrm{e}^{-C_{\gamma_{j}} \tau^{2} -
    \mathrm{i} \tau L_{j} / \sqrt{h}} \Big\rvert^{2}} + \mathcal{O}_{T} \big(\sqrt{h}\,\mathrm{e}^{-S_{0} / h}
    E_{h} \big).
\end{equation}
\end{corollary}

\begin{remark}
Without the Dini condition~\eqref{eq:dini}, the normalized gap
\(\Delta_{h} \left( 0 \right) / \left( \sqrt{h}\,\mathrm{e}^{-S_{0} / h} \right)\) can tend to
zero even for symmetric~\(C^{2}\) wells with a unique nondegenerate minimizing path.
Proposition~\ref{prop:endpoint-obstruction} gives examples with decay rate
\(\left( \log \left( 1 / h \right) \right)^{-\beta}\) for every~\(\beta > 0.\)
\end{remark}

The prefactor in~\eqref{eq:fixed-prefactors} also arises in the instanton approach to
molecular tunneling. Mil'nikov and Nakamura~\cite{MilN} give a procedure for computing
the ground-state splitting along a minimum-action path. Erakovi\'c, Vaillant and
Cvita\v{s}~\cite{EVC} extend it to asymmetric paths and compute the contribution of
fluctuations by integrating a Riccati equation along the path. Here the question is how
little regularity at the ends of the path suffices for a positive limiting prefactor.

For difference operators, Klein and Rosenberger~\cite[Theorems~1.8 and~1.12]{KRDiff}
derive full expansions of the interaction both for a single minimizing geodesic and
for a smooth family of such geodesics in the Finsler metric of the operator.
In~\eqref{fr:eq:detuned-gap} the paths are isolated, and each carries its own magnetic phase.

\subsection{Level crossings}
Suppose an isometric involution~\(R\) exchanges~\(a_{-}\) and~\(a_{+},\) \(V \circ R = V\)
and~\(R^{*} A = A + \nabla f\) with \(f \in C^{2} \left( \mathbb{R}^{n}; \mathbb{R} \right).\)
Since~\(\left( R^{*} \right)^{2} = I\) we can use the invariant gauge
\begin{equation*}
  \tfrac{1}{2} \left( A + R^{*} A \right) = A + \nabla \left( f / 2 \right)
\end{equation*}
in~\eqref{eq:operator} and~\eqref{eq:path-data}. Choose~\(U_{+} = R U_{-}.\)
Then~\(P_{h, \varepsilon}\) commutes with~\(\Pi u = u \circ R.\)
Write~\(E_{\pm} \left( h, \varepsilon \right)\) for its lowest eigenvalue
on~\(\ker \left( \Pi \mp I \right),\) respectively. Define the \hypertarget{signedgap}{signed
gap}
by~\(\Delta_{h}^{\mathrm{sgn}} \left( \varepsilon \right) = E_{-} \left( h, \varepsilon \right) -
E_{+} \left( h, \varepsilon \right).\)
When these are the two lowest levels,
\(\Delta_{h} = \left\lvert \Delta_{h}^{\mathrm{sgn}} \right\rvert.\) The ground state is even
for~\(\Delta_{h}^{\mathrm{sgn}} > 0\) and odd for~\(\Delta_{h}^{\mathrm{sgn}} < 0.\) At a simple
zero the levels exchange order.

\begin{corollary}
\label{cor:signed-gap}
With the assumptions above and those of Theorem~\ref{thm:endpoint}, fix~\(M > 0\) and let
\(\left\lvert \tau \right\rvert \leq M \sqrt{\log \left( 1 / s_{h} \right)}.\) For small~\(h\)
the two lowest eigenvalues at~\(\varepsilon = \tau \sqrt{h}\) are~\(E_{+}\) and~\(E_{-},\) each
simple in its respective subspace. Uniformly in this range,
\begin{equation}\label{eq:signed-gap}
  \Delta_{h}^{\mathrm{sgn}} \left( \tau \sqrt{h} \right) = \sum_{j} t_{j} \left( h \right)
    \,\mathrm{e}^{-C_{\gamma_{j}} \tau^{2}} \cos \left( \tau L_{j} / \sqrt{h} \right) + \mathcal{O}_{M} \big(
    \left( 1 + \tau^{4} \right) s_{h} Z_{h} \left( 0 \right) \big).
\end{equation}
If~\(L_{j} \neq 0\) for every minimizing path in the invariant gauge, then for each
fixed~\(T > 0\) and all sufficiently small~\(h\) there are at least \(c_{T} h^{-1 / 2}\) crossings
in~\(0 < \varepsilon < T \sqrt{h},\) with~\(c_{T} > 0.\)

Suppose there are just two paths, interchanged by~\(R\) up to reversal, with flux
\(\Phi = L_{1} - L_{2} \neq 0.\) Put~\(C_{\gamma} = C_{\gamma_{1}} = C_{\gamma_{2}}.\) For
fixed~\(T > 0\) there are at least
\(T \left\lvert \Phi \right\rvert / \left( \pi \sqrt{h} \right) - \mathcal{O} \left( 1 \right)\)
crossings in~\(\left\lvert \varepsilon \right\rvert \leq T \sqrt{h}.\) Every coincidence there
satisfies, for some~\(k \in \mathbb{Z},\)
\begin{equation*}
  \varepsilon = \left( 2 k + 1 \right) \pi h / \Phi + \mathcal{O}_{T} \left( h s_{h} \right).
\end{equation*}
If~\(C_{\gamma} > 0\) and~\(0 < \kappa < 1,\) the lower bound for the number of crossings
continues to hold on replacing~\( T \) by
\( \sqrt{\left( \kappa / C_{\gamma} \right) \log \left( 1 / s_{h} \right)}. \)
\end{corollary}
For the two paths the invariant gauge gives~\( L_{2} = -L_{1}, \) so \( L_{1} = \Phi / 2. \)
Since~\( \tau / \sqrt{h} = \varepsilon / h, \) the leading sum in~\eqref{eq:signed-gap} is a
positive multiple of \( \cos \left( \varepsilon \Phi / \left( 2 h \right) \right). \) At the
endpoints of each interval
\( \left[ 2 \pi k h / \left\lvert \Phi \right\rvert, 2 \pi \left( k + 1 \right) h / \left\lvert \Phi
\right\rvert \right] \)
contained in either range the leading term has opposite signs and dominates the error. Hence
there is a crossing in the interval. Under~\eqref{growth} one can differentiate the expansion
to obtain uniqueness and simplicity, see \S\ref{sec:flux-proof}.

The two phases differ, up to orientation, by~\( \varepsilon \Phi / h, \) as in the interference
experiment of Aharonov and Bohm~\cite[p.~486, Fig.~2]{AB}. For two planar paths interchanged
by inversion, Helffer and Sj\"ostrand~\cite[(4.10)--(4.19), pp.~654--655]{HSB} used the sign
of the interaction to obtain double eigenvalues near these fields. On the circle,
Bonnaillie-No\"el, H\'erau and Raymond~\cite[Theorem~1.2, Remark~1.3 and
Theorem~1.4]{BHRFlux} compute the contributions of the two arcs. If one is shorter in the
Agmon metric it dominates. If reflection interchanges the arcs, the leading term of the gap
contains the absolute value of a cosine. At a zero of the cosine this estimate alone gives an
upper bound on the gap. The sign in~\eqref{eq:signed-gap} lets us detect an exchange of the
two levels.

For axially symmetric potentials Lavine and O'Carroll~\cite{LO} and Avron, Herbst and
Simon~\cite[Corollary~5.5]{AHS} gave examples where a constant field makes the ground state
angular momentum about the axis nonzero. A symmetry can even force degeneracy. In Helffer's
example~\cite[\S2, (2.3)--(2.5)]{HelfferSem} outside a disc, take an even confining potential
and half a quantum of flux, \( \varepsilon A / h = \tfrac{1}{2} \nabla \theta \) in polar
coordinates. Complex conjugation reverses the flux and multiplication
by~\(\mathrm e^{\mathrm i \theta}\) restores it. Since this multiplier is odd under
inversion, \(u \mapsto \mathrm e^{\mathrm i \theta} \bar u\) takes each even eigenfunction
to an odd one with the same energy. For the dependence of a bound state energy on the flux
see also Helffer~\cite{HelfferAB}.

Helffer and Kachmar~\cite[Theorems~1.1, 1.2 and~1.4]{HKAharonov} place an Aharonov--Bohm pole
at each of two radial minima. Let~\(r\) be the distance to the nearest integer of the flux per
pole in units of~\(2 \pi h.\) For fixed~\(r < 1 / 2\) the leading power of~\(h\) is \(1 / 2 - r\) and
the Agmon exponent is unchanged. For~\(r = 1 / 2\) each isolated ground state is double. Only
the middle two of the four resulting levels coincide to leading order. Fournais and
Morin~\cite[Theorems~3 and~4]{FM} find the same arrangement of four levels for the Neumann
Laplacian outside two well-separated identical discs in a constant field when the ground
energy for a single disc is double.

The Neumann problem on the unit disc illustrates how crossings can arise even
without two wells. For a constant field, Helffer and L\'ena~\cite[Theorem~1.2]{HLdisk}
show that the ground state passes successively through the angular momentum sectors
\(n=0,1,\ldots\), with a unique crossing between each consecutive pair.
A related question concerns the ground energy itself. Fournais and Persson
Sundqvist~\cite[Theorem~1.8]{FPS} exhibit nonuniform radial fields for which this
energy fails to be monotone even at large field strengths.

For three radial wells at the vertices of a sufficiently large equilateral triangle, Helffer,
Kachmar and Persson Sundqvist~\cite[Theorems~1.2 and~1.4]{HKPS} obtain infinitely many ground
state crossings as~\(h \downarrow 0\) at fixed positive field. With just two of these wells the
gap stays open for small~\(h.\)

For a spin, two paths of rotation can also interfere. Garg~\cite{Garg} found zeros of the
tunnel splitting as a transverse field varies. Wernsdorfer and Sessoli~\cite[Fig.~2]{WS}
observed oscillations of the splitting in~\(\mathrm{Fe}_{8}.\)

\subsection{One path splitting into two}\label{transition-intro}
Fix an integer~\(m \geq 2.\) Consider the planar double well
\begin{equation}\label{polynomial}
  V_{\rho} \left( x, y \right) = \left( 1 - x^{2} - y^{2} \right)^{2} + 4 x^{2} y^{2} + \left( c - 1
    \right) y^{2 m} + \rho y^{2}, \qquad c > 1, \quad A = \left( 0, x \right).
\end{equation}
For~\(m = 2\) this
is~\(\left( 1 - x^{2} \right)^{2} + \left( 6 x^{2} - 2 + \rho \right) y^{2} + c y^{4}.\) When
also~\(c = 3,\) \(V_{\rho} / 2\) is the potential of Benderskii, Vetoshkin, Kats and
Trommsdorff~\cite[(2)]{BVKT} with~\(\alpha = \left( 2 - \rho \right) / 6\) and
\(\omega^{2} = 4 + \rho.\) They discuss stability of the axial path via the second
variation~\cite[pp.~4--5]{BVKT}.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{contours.pdf}
\caption{Level curves of~\(V_{\rho}\) in~\eqref{polynomial} for~\(m = c = 2.\) The dots mark the
wells~\(\left( \pm 1, 0 \right).\) On~\(x = 0\) the minimum is
\(1 - \left( 2 - \rho \right)^{2} / 8,\) so the orange contour~\(V_\rho=0.55\) crosses this
line only in the first two panels. Compare the minimizing paths in
Figure~\ref{fig:agmon-transition}.}
\label{fig:potential}
\end{figure}
Decrease~\(\rho\) through zero. The axial
path~\(\gamma \left( s \right)=\left( \tanh s, 0 \right)\) remains critical throughout. It is
the unique shortest path for small \(\rho \ge 0.\) For small~\(\rho < 0\) the two shortest paths
pass on opposite sides of the origin.

We first consider the case~\(\rho=0.\) We minimize the action over paths passing
through~\(\left( 0, b \right).\) The increase in action is of order~\(b^{2 m},\) whereas the flux
between the new path and the axis is of order~\(\left\lvert b \right\rvert,\) see
\S\ref{sec:quartic-example}. Thus paths with
\(\left\lvert b \right\rvert \asymp h^{1/\left( 2 m \right)}\) still contribute. Their
magnetic phases differ by order one when \[ \varepsilon |b|/h\asymp1,\qquad \text{that
is,}\qquad \varepsilon\asymp h^{1-1/(2m)} . \]

For a general family~\(V_\rho\) a star denotes evaluation at~\begin{math} \rho=0. \end{math} The
\hyperlink{signedgap}{signed
gap}~\begin{math} \Delta_h^{\mathrm{sgn}} \left( \rho, \varepsilon \right)=E_- - E_+\end{math} is positive
for an even ground state and negative for an odd one. At fixed~\begin{math} h, \rho \end{math} we number its
positive zeros in~\begin{math} \varepsilon \end{math} in increasing order, counting each once. At a simple zero the
levels exchange order. At a quadratic contact they do not.

We allow~\begin{math} V_\rho \end{math} continuous and~\(A\) real, measurable and locally bounded
on~\(\mathbb R^n,\) defining~\(P_{h, \varepsilon}\) by closing its quadratic form
on~\(C_c^\infty.\) The differentiability assumptions are local. To differentiate the signed
gap we impose in the invariant gauge the growth condition
\begin{equation}\label{growth}
  \left\lvert A \left( x \right) \right\rvert \le C \mathrm e^{b \left\lvert x \right\rvert }
    \sqrt{1+V_\rho \left( x \right)} \qquad \left( \left\lvert x \right\rvert \ge R_0
    \right).
\end{equation}
Here~\(C, b, R_0 > 0.\) We call the closure of the minimizing path at~\(\rho=0\) the
reference arc. In the hypotheses below the magnetic field couples to the second Jacobi field.
The order~\(2 m\) refers to the action \emph{after} minimization in the remaining directions.
\begin{list}{\textup{(H\arabic{enumi})}}{\usecounter{enumi}
\renewcommand{\theenumi}{H\arabic{enumi}}
\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}
\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}
\item\label{hyp:symmetry-and-regularity} A fixed orthogonal involution~\(R\) exchanges the wells
of~\(V_\rho,\) preserves~\(V_\rho\) and satisfies~\(R^* A=A.\) The nonnegative~\(V_{\rho}\)
have exactly two nondegenerate zeros. The map~\(\rho \mapsto V_{\rho}\) is continuous in the
locally uniform topology and in~\(C^{2}\) near the closed reference arc. There the
distributional field~\(F = D A - \left( D A \right)^{T}\) is continuous. We use a common
concave modulus~\(\omega\) as in~\eqref{eq:endpoint-rate} for~\(D^{2} V_{\rho}, F.\) For line
integrals we use \S\ref{sec:proofs}.
\item\label{hyp:confinement} The positive lower bound at infinity and~\eqref{growth}
are uniform.
\item\label{hyp:jacobi-fields} The reference minimizing path~\(\gamma\) is unique and centered
by \(R \gamma \left( s \right) = \gamma \left( -s \right).\) Its Jacobi operator satisfies
\begin{equation*}
  \ker J = \operatorname{span} \left\{ \dot{\gamma}, \xi_{*} \right\}, \qquad \xi_{*} \perp
    \dot{\gamma}, \quad \left\lVert \xi_{*} \right\rVert_{2} = 1, \quad M_{*} = -\left\langle g,
    \xi_{*} \right\rangle > 0.
\end{equation*}
\item\label{hyp:quartic-minimum} Continue the symmetric critical path as~\(\gamma_{\rho}\) and
the normalized extra eigenvector as~\(\xi_{\rho}\) on~\(\dot{\gamma}_{\rho}^{\perp}\)
(\S\ref{sec:second-jacobi-field}). Put
\(S_{\rho} = I_{V_{\rho}} \left( \gamma_{\rho} \right),\)
\(S_{*} = I_{V_{0}} \left( \gamma \right),\) and let~\(k_{\rho} \left( r \right)\) be the local
minimum of \(I_{V_{\rho}} \left( \gamma_{\rho} + r \xi_{\rho} + u \right)\) over
small~\(u \in H^{1}\) perpendicular to~\(\dot{\gamma}_{\rho}, \xi_{\rho}.\) Assume
\(k_{0} \left( r \right) - S_{*} = q_{2 m} r^{2 m} / \left( 2 m \right) + o \left( r^{2 m} \right)\)
with~\(q_{2 m} > 0.\)
\item\label{hyp:eigenvalue-parameter} Use the eigenvalue of the Jacobi operator corresponding
to~\(\xi_{\rho}\) as parameter~\(\rho\) and assume
\begin{equation}\label{cost}
  k_{\rho} \left ( r \right ) - S_{\rho} = \frac {\rho r^{2}}{2} + \frac {q_{2 m} r^{2 m}}{2 m} + o
    \big( \left \lvert \rho \right \rvert r^{2} + r^{2 m} \big ) \qquad \left ( \left ( r, \rho \right )
    \to \left ( 0, 0 \right ) \right ).
\end{equation}
\item\label{hyp:analytic-extension} For the analytic assertion only, \(V_{\rho}, A\) in an invariant
gauge extend holomorphically to a fixed neighborhood of the closed reference arc, smoothly
in~\(\rho\) there.
\end{list}
In (H3) we choose the sign of~\(\xi_{*}\) so that~\(M_{*} > 0\) once the pairing is nonzero. The
second variation alone does not determine~\(m.\) In~\eqref{polynomial} even the entire Jacobi
operator on the axis is independent of~\(m.\)

For a family first given in a parameter~\(t,\) suppose the eigenvalue in (H5) has nonzero
derivative at zero. Then (H4) implies~\eqref{cost} for jointly~\(C^{3}\) families, and also
for~\(V_{t} = V_{0} + t W\) with fixed path and~\(V_{0}, W \in C^{2},\) see
\S\ref{sec:second-jacobi-field}. In~\eqref{polynomial} the eigenvalue is exactly~\(\rho,\)
\(M_{*} = 2 / \sqrt{3}\) and
\begin{equation*}
  q_{2 m} = m \left( c - 1 \right) \left( 3 / 4 \right)^{m} \int_{\mathbb{R}} \operatorname{sech}^{4
    m} s\,\mathrm{d} s, \qquad q_{4} = \tfrac{36}{35} \left( c - 1 \right), \quad q_{6} =
    \tfrac{72}{77} \left( c - 1 \right).
\end{equation*}
In \S\ref{sec:quartic-example} we compute these constants and give bounded real analytic
examples, including ones invariant under inversion but under neither coordinate reflection.

To see which paths contribute,
put~\(r = \left( h / q_{2 m} \right)^{1 / \left( 2 m \right)} x.\) The leading terms
in~\eqref{cost} divided by~\(h\) become~\(U x^{2} / 2 + x^{2 m} / \left( 2 m \right),\) and the
linear magnetic phase is~\(\Lambda x\) up to sign, where the \hypertarget{scaled-fields}{scaled
parameters} are
\begin{equation*}
  U = \frac{\rho}{h^{1 - 1 / m} q_{2 m}^{1 / m}}, \qquad \Lambda = \frac{M_{*} \varepsilon}{h^{1 - 1
    / \left( 2 m \right)} q_{2 m}^{1 / \left( 2 m \right)}}.
\end{equation*}
Pairing opposite displacements as in \S\ref{sec:why-gaussian} gives, with~\(m\) fixed,
\begin{equation}\label{quartic}
  F_{U} \left( \Lambda \right) = \int_{\mathbb{R}} \mathrm{e}^{-x^{2 m} / \left( 2 m \right) - U
    x^{2} / 2} \cos \left( \Lambda x \right) \,\mathrm{d} x.
\end{equation}
For~\(m = 2\) this is a form of the Pearcey integral~\cite{Pearcey}. Indeed, \(x = \sqrt{2}\,t\)
gives~\(F_{U} \left( \Lambda \right) = 2 \sqrt{2}\,P \left( U, \sqrt{2}\,\Lambda \right)\) in
the representation of L\'opez and Pagola~\cite[(2)]{LP}.

Dividing the signed gap by its zero-field value cancels the prefactor in~\eqref{law},
leaving~\(F_{U} \left( \Lambda \right) / F_{U} \left( 0 \right) + o \left( 1 \right)\)
since~\(F_{U} \left( 0 \right) > 0.\) Condition~(M) on~\(D^{2} V_{\rho}\) near the wells suffices
for the crossings. The Dini condition~(D) gives the limiting prefactor. Both conditions
in~\eqref{DM} follow from uniform H\"older continuity.

\begin{theorem}\label{thm:smooth-quartic}
Assume (H1)--(H5). The symmetric path is the unique shortest path for small~\(\rho \geq 0.\)
At~\(\rho = 0\) it becomes degenerate. For small~\(\rho < 0\) it ceases to minimize and there are
at least two shortest paths.

For small fields the lowest even and odd levels are the two lowest eigenvalues, each simple
in its parity sector. Assume in addition \textup{(M)}. In the transition
regime~\(\rho = \mathcal{O} \left( h^{1 - 1 / m} \right),\) the signed gap satisfies
\begin{equation}\label{law}
  \Delta_{h}^{\mathrm{sgn}} \left( \rho, \varepsilon \right) = h^{1 / \left( 2 m \right)}
    \mathrm{e}^{-S_{\rho} / h} K_{h} \left( \rho \right) \big(F_{U} \left( \Lambda \right) + o
    \left( 1 \right) \big)
\end{equation}
uniformly for bounded~\(U, \Lambda.\) The prefactor~\(K_{h} \left( \rho \right)\) is positive.
Under \textup{(D)} one may take it constant.

For every real~\(U,\) \(F_{U}\) has infinitely many simple positive zeros. All its positive zeros
are simple if~\(m = 2\) or~\(U \leq 0.\) For~\(m > 2\) multiple positive zeros occur at an unbounded
set of positive~\(U\) with no finite accumulation point. Near each such multiple zero, one can
tune~\(\rho\) so that both the signed gap and its field derivative vanish.

For each fixed~\(j \geq 1\) and bounded~\(U,\) the~\(j\)th positive crossing
satisfies~\(\varepsilon_{j} \left( h \right) \asymp h^{1 - 1 / \left( 2 m \right)}.\) If the
first~\(j\) positive zeros of~\(F_{U}\) are simple, the corresponding crossings are simple and,
writing~\(\Lambda_{j} \left( U \right)\) for the~$j$th zero,
\begin{equation}\label{first}
  \varepsilon_{j} \left( h \right ) = \frac{h^{1 - 1 / \left( 2 m \right )} q_{2 m}^{1 / \left( 2 m
    \right )}}{M_{*}} \big( \Lambda_{j} \left( U \right ) + o \left( 1 \right ) \big )
\end{equation}
uniformly on compact sets of such~$U.$
\end{theorem}

At~$\rho = 0$ the first crossings are simple, of order~$h^{3 / 4}$ for a quartic minimum
and~\(h^{5 / 6}\) for a sextic minimum. In the sextic example two crossings can merge
at~\(\rho > 0,\) see \S\ref{sec:quartic-example}. Proposition~\ref{prop:quartic-paths}
describes the minimizers. Proposition~\ref{prop:normalized-gap} characterizes the normalized
limit for bounded~\(U\) via the zero-field states and flux.
Proposition~\ref{prop:singular-perturbations} allows singular perturbations in the barrier,
including certain~\(L^{2}\) one-forms in two dimensions.

\subsection{The critical magnetic field}
Let~\(h\) and~\(\rho\) tend to zero with~\(\left\lvert U \right\rvert \to \infty.\) On the two-path
side the weight in~\eqref{quartic} concentrates near
\(x = \pm \left\lvert U \right\rvert^{1 / \left( 2 m - 2 \right)}.\) On the one-path side it
concentrates at zero on the scale~\(U^{-1 / 2}.\) Accordingly, for bounded~\(\lambda,\)
Proposition~\ref{prop:quartic-uniform} gives
\begin{equation*}
  \frac{\Delta_{h}^{\mathrm{sgn}} \left( \rho, \varepsilon \right)}{\Delta_{h}^{\mathrm{sgn}} \left(
    \rho, 0 \right)} \longrightarrow
  \begin{cases}
    \cos \lambda, & U \to -\infty, \quad \Lambda = \lambda \left\lvert U \right\rvert^{-1 / \left( 2
      m - 2 \right)}, \\
    \mathrm{e}^{-\lambda^{2} / 2}, & U \to +\infty, \quad \Lambda = \lambda \sqrt{U}.
  \end{cases}
\end{equation*}
The cosine locates the first crossings. The Gaussian stays positive, so on the one-path side
we must increase the field further.

For~\(\rho > 0,\) equate the quadratic and higher powers in~\eqref{cost} up to constants, then
compare with the magnetic phase. The relations
\(\rho a_{\rho}^{2} = q_{2 m} a_{\rho}^{2 m} = M_{*} \varepsilon_{\rho} a_{\rho}\) give the
scales
\begin{equation}\label{eq:transition-scales}
  p = 2 m, \qquad a_{\rho} = \left( \rho / q_{2 m} \right)^{1 / \left( p - 2 \right)}, \qquad
    \varepsilon_{\rho} = \rho a_{\rho} / M_{*}, \qquad L = \rho a_{\rho}^{2} / h = U^{m / \left( m -
    1 \right)}.
\end{equation}
Indeed, write the cosine in~\eqref{quartic} as the real part of an exponential and
put~\(x = U^{1 / \left( p - 2 \right)} z.\) The exponential becomes
\(\exp \left( -L P_{t} \left( z \right) \right)\) with
\begin{equation}\label{eq:transition-phase}
  P_{t} \left( z \right) = z^{p} / p + z^{2} / 2 - \mathrm{i} t z, \qquad t = \varepsilon /
    \varepsilon_{\rho} = \Lambda / U^{\left( p - 1 \right) / \left( p - 2 \right)}.
\end{equation}
By conjugation take~\(t \geq 0.\) On the imaginary axis~\(P_{t}' \left( \mathrm{i} b \right) = 0\)
means~\(t = b + \left( -1 \right)^{m - 1} b^{p - 1}.\) For even~\(m\) two solutions coalesce. For
odd~\(m\) the real solution~\(b\) stays simple, but a pair of critical points off the axis comes
to dominate the integral. Denote the transition value of~\(t\) by~\(\kappa_{m}.\) For even~\(m\) it
is the maximum of~\(b - b^{p - 1}\) on~\(b \geq 0,\)
\begin{equation*}
  b_{m} = \left( p - 1 \right)^{-1 / \left( p - 2 \right)}, \qquad \kappa_{m} = b_{m} - b_{m}^{p -
    1}.
\end{equation*}
For odd~\(m,\) \(\kappa_{m}\) is determined by equality of the real parts of the three critical
values, see \S\ref{sec:higher-threshold}. For instance~\(\kappa_{3} = 1.42917486 \ldots.\)

\begin{theorem}\label{thm:transition}
Under (H1)--(H6), for small~\(\rho > 0\) there is a critical field
\begin{equation}\label{threshold}
  \varepsilon_{c} \left( \rho \right) = \varepsilon_{\rho} \big(\kappa_{m} + \mathcal{O} \left( a_{\rho}^{2}
    \right) \big).
\end{equation}
For fixed~\(\rho, \varepsilon\) below this field the ground state is eventually even
as~\(h \downarrow 0.\) At every fixed sufficiently small field above it the ground state
changes parity infinitely often. More precisely, for some \(\delta > 0\) independent of~\(\rho,\)
with~\(T, C > 0\) depending on the parameters,
\begin{equation*}
  \mathrm{e}^{T / h} \Delta_{h}^{\mathrm{sgn}} =
  \begin{cases}
    h^{1 / 2} \left( C + \mathcal{O} \left( h \right) \right), & 0 \leq \varepsilon < \varepsilon_{c}, \\
    h^{1 / 2} \left( C \cos \left( \Omega / h + \theta \right) + \mathcal{O} \left( h \right) \right), &
      \varepsilon_{c} < \varepsilon < \varepsilon_{c} + \delta \varepsilon_{\rho}.
  \end{cases}
\end{equation*}
In the second line~\(\Omega > 0,\) \(\theta\) is real and all sufficiently late crossings
in~\(1 / h\) are simple with consecutive spacings \(\pi / \Omega + \mathcal{O} \left( j^{-2} \right)\) as
the index~\(j \to \infty.\) At~\(\varepsilon = \varepsilon_{c}\) the right hand side is
\(h^{1 / 3} \left( C + o \left( 1 \right) \right)\) for even~\(m,\) and
\(h^{1 / 2} \left( C_{0} + C \cos \left( \Omega / h + \theta \right) + \mathcal{O} \left( h \right) \right)\)
with~\(C_{0}, \Omega > 0\) for odd~\(m.\)

For each small fixed~\(\rho > 0\) the single cosine and spacing formulas extend to all
sufficiently small fields above~\(\varepsilon_{c}\) with at most finitely many exceptions, none
for~\(m = 2.\) At an exception the cosine is replaced by a finite sum of cosines with distinct
positive frequencies. For small~\(\rho \leq 0\) the single cosine formula holds at every small
positive field. At zero field the first formula holds for~\(\rho < 0,\) and the power
is~\(1 / \left( 2 m \right)\) at~\(\rho = 0.\)
\end{theorem}

Thus~\(\varepsilon_{c} \asymp \rho^{\left( 2 m - 1 \right) / \left( 2 m - 2 \right)}.\) The
exponent is \(3 / 2\) for the quartic and~\(5 / 4\) for the sextic. For~\(m = 2\) the leading term
is~\(2 \rho^{3 / 2} / \left( 3 \sqrt{3}\,M_{*} \sqrt{q_{4}} \right).\) Under (H6) we
have~\(M_{\rho} = \left\langle F \left( \gamma_{\rho} \right) \dot{\gamma}_{\rho}, \xi_{\rho}
\right\rangle = M_{*} + \mathcal{O} \left( \rho \right).\)
Thus Proposition~\ref{prop:quartic-paths} gives
\begin{equation*}
  C_{\gamma_{\rho}} = \frac{M_{*}^{2}}{2 \rho} + \mathcal{O} \left( 1 \right), \qquad \varepsilon_{c} \left(
    \rho \right) C_{\gamma_{\rho}}^{3 / 2} = \frac{M_{*}^{2}}{3 \sqrt{6 q_{4}}} \left( 1 + \mathcal{O} \left(
    \rho \right) \right) \quad \left( m = 2 \right).
\end{equation*}

In Theorem~\ref{thm:transition} we vary~\(h\) at fixed field. Now increase the field from zero
at each~\(h,\) taking
\(h^{1 - 1 / m} \ll \rho \left( h \right) \leq C \left( h \log \left( 1 / h \right) \right)^{1 - 1 / m}.\)
Here~\(L \to \infty\) at most logarithmically and smoothness suffices for the leading term
in~\eqref{threshold}.

\begin{theorem}\label{thm:log-window}
Assume (H1)--(H5) and smooth data in space and parameter near the closed reference arc.
Let~\(\rho > 0\) satisfy~\(1 \ll L \leq C \log \left( 1 / h \right)\) for some fixed~\(C > 0.\) For
each fixed~\(j \geq 1\) the~\(j\)th positive crossing satisfies
\begin{equation}\label{eq:higher-first}
 \frac{\varepsilon_j}{\varepsilon_\rho}=\kappa_m+
 \begin{cases}
 \big((p-2)/(2b_m)\big)^{1/3}\zeta_j L^{-2/3}+\mathcal{O}_j(L^{-1}),
       &m\ \text{even},\\
 \mathcal{O}_j(L^{-1}),&m\ \text{odd},
 \end{cases}
\end{equation}
where~\(0 < \zeta_{1} < \zeta_{2} < \cdots\) are the zeros
of~\(\operatorname{Ai} \left( -\zeta \right).\) For even~\(m\) these crossings are simple.
\end{theorem}

We use the Airy function~\(\operatorname{Ai}\) with the normalization
\begin{equation*}
  \operatorname{Ai}'' \left( x \right) = x \operatorname{Ai} \left( x \right), \qquad
    \operatorname{Ai} \left( x \right) \sim \frac{\mathrm{e}^{-2 x^{3 / 2} / 3}}{2 \sqrt{\pi}\,x^{1
    / 4}} \quad \left( x \to +\infty \right).
\end{equation*}
For~\(m = 2\) and~\(\sqrt{h} \ll \rho \leq C \sqrt{h \log \left( 1 / h \right)}\) this gives
\begin{equation*}
  \varepsilon_{j} = \frac{2 \rho^{3 / 2}}{3 \sqrt{3}\,M_{*} \sqrt{q_{4}}} + \frac{\left( 3 q_{4}
    \rho \right)^{1 / 6}}{M_{*}} h^{2 / 3} \big(\zeta_{j} + o \left( 1 \right) \big).
\end{equation*}
For analytic data at fixed small~\(\rho > 0\) the expansion is centered at the exact critical
field, see~\eqref{airyexact} and \S\ref{sec:higher-threshold}.

Return to the analytic double well. Fix~\(\rho > 0\)
and~\(0 < \varepsilon < \varepsilon_{c} \left( \rho \right)\) and let \(h\) decrease to zero. For
the polynomial~\eqref{polynomial}, Theorem~\ref{thm:transition} gives~\(E_{+} < E_{-}\) for all
small~\(h.\) Can the Taylor series of the potential along the minimizing path determine this
ordering? The next perturbation is flat on the axis, i.e., it and all its derivatives vanish
there.

\begin{theorem}\label{thm:flat-bumps}
Fix~\(m \geq 2\) and let~\(\varepsilon_{c} \left( \rho \right)\) be the critical field
for~\eqref{polynomial} with~\(c = 2.\) There is a nonnegative
\(W \in C^{\infty}_{c} \left( \mathbb{R}^{2} \right),\) even in each coordinate and flat on
\(y = 0,\) such that for every sufficiently small fixed~\(\rho > 0\) and every
fixed~\(0 < \varepsilon < \varepsilon_{c} \left( \rho \right)\) the axis remains the unique
minimizing path and the ground state of~\(V_{\rho} + W\) changes parity infinitely often
as~\(h \downarrow 0.\)

More precisely, let~\(N \left( H \right)\) count the zeros of the signed gap in
\(H \leq 1 / h \leq 2 H\) with multiplicities and~\(N_{1} \left( H \right)\) the simple zeros. For
some~\(\omega_{\rho, \varepsilon} > 0,\)
\begin{equation*}
  N_{1} \left( H \right) \sim N \left( H \right) \sim \frac{\omega_{\rho, \varepsilon}}{\pi} H \quad
    \left( H \to \infty \right), \qquad \omega_{\rho, \varepsilon} \asymp \varepsilon^{3} / \rho.
\end{equation*}
\end{theorem}

Is this exceptional? Take~\(A=(-y,0)\)
and fix a closed disc about zero of radius greater than one. Consider
smooth potentials even in each coordinate, fixed outside the disc,
tending to infinity and positive except for nondegenerate zeros at
\((\pm1,0).\) Assume the segment joining the wells is the unique
minimizing path and satisfies~\eqref{eq:nondegenerate}. In the relative
\(C^\infty\) topology residual means containing a countable intersection
of open dense sets.

\begin{theorem}\label{thm:generic-parity}
Each such potential has a neighborhood and a number~\(\varepsilon_*>0\)
such that for a residual set in this neighborhood the ground state
changes parity infinitely often as~\(h\downarrow0\) at every fixed
\(0<\varepsilon<\varepsilon_*.\)

For any such~\(V_0\) analytic near the segment the same holds for some
\(\varepsilon_*>0\) and a residual set in the cone~\(V_0+W\) with
\(W\ge0\) smooth, even in each coordinate, supported in the disc and
flat on~\(y=0.\)
\end{theorem}

In Theorem~\ref{thm:flat-bumps} a single perturbation works for infinitely many~\(h.\) If we
can choose it for each~\(h,\) how small a perturbation closes the gap? Fix a compact
neighborhood~\(K\) of the origin disjoint from the wells. Write~\(\Delta_h[W]\) for the gap at
field~\(\varepsilon\) with potential~\(V_{\rho} + W,\) and set
\begin{equation*}
 d_h=\inf\big\{\|W\|_\infty: W\in L^\infty(\mathbb R^2),\ W\ge0,\
 \operatorname{supp}W\subset K,\ \Delta_h[W]=0\big\}.
\end{equation*}
Here support means essential support. No symmetry is imposed on~\(W.\) Let~\(u_{h}\)
and~\(v_{h} = u_{h} \left( -\,\cdot\, \right)\) be the normalized Dirichlet ground states at
this field in reflected left and right domains containing~\(K\) as in~\eqref{eq:well-domains},
with~\(r\) small. Put~\(I_h = \int_K \left\lvert u_h v_h \right\rvert \,\mathrm{d} X.\)

\begin{theorem}
For\label{thm:stability}~\eqref{polynomial} and the bounded analytic wells of \S\ref{sec:quartic-example}, fix
sufficiently small~\(\rho > 0\) and \(0 < \varepsilon < \varepsilon_{c} \left( \rho \right).\)
Then for some~\(\eta > 0,\)
\begin{equation}\label{eq:stability}
  d_h = \left( \frac{\pi}{2} + \mathcal{O} \left( \mathrm{e}^{-\eta / h} \right) \right)
    \frac{\Delta_h[0]}{I_h} = \big(C_* + \mathcal{O} \left( h \right) \big) \sqrt{h}\,\mathrm{e}^{-
    \left( T - D \right) / h}.
\end{equation}
Here~\(T\) is the decay rate of the gap in Theorem~\ref{thm:transition}, \(C_{*} > 0\) is
independent of~\(K,\) and the decay rate of the overlap is
\begin{equation*}
  D = -\lim_{h \downarrow 0} h \log I_{h} = -\lim_{h \downarrow 0} h \log \left\lvert u_{h} \left( 0
    \right) \right\rvert^{2}, \qquad S_{\rho} < D < T.
\end{equation*}
More generally, uniformly for~\(0 \leq s \leq 1,\)
\begin{equation}\label{eq:stability-profile}
  \inf_{\substack{0 \leq W \leq s d_h \\
  \operatorname{supp} W \subset K}} \frac{\Delta_h[W]}{\Delta_h[0]} = 1 - s + \mathcal{O} \left(
    \mathrm{e}^{-\eta / h} \right).
\end{equation}
Both conclusions hold with the infima restricted to smooth perturbations invariant under
inversion and supported in~\(K^{\circ}\) away from~\(y = 0.\)
\end{theorem}

Thus~\(h \log d_{h} \to D - T,\) with the same rate in each fixed~\(C^{k}\) norm
by~\eqref{eq:stability-cutoff}. With support of area at most~\(\mathrm{e}^{-\alpha / h},\)
\(0 < \alpha \leq T - D,\) the least sup norm is of order
\(h^{3 / 2} \mathrm{e}^{- \left( T - D - \alpha \right) / h},\) see~\eqref{eq:stability-area}.

\smallskip\noindent\emph{Relation to earlier work.}
At zero field, Helffer and Sj\"ostrand~\cite[\S\S2, 6]{HS1} and Simon~\cite[Theorems~2.1
and~2.3]{Simon} use Agmon's estimates~\cite{Agmon} both to isolate the low levels and to
compute their splitting. For smooth coefficients the magnetic WKB construction of Helffer and
Sj\"ostrand~\cite[(2.40), Proposition~2.12 and Remarks~3.8, 3.17]{HSB} gives, for each~\(N,\) a
remainder
\begin{equation*}
  \mathcal{O} \left( h^{N} \mathrm{e}^{-S_{0} / h} \right), \qquad \varepsilon^{2} \leq M^{2} h \log \left( 1 /
    h \right).
\end{equation*}
To see the limitation of this estimate, consider a single nondegenerate path and analytic
coefficients. Fix~\(\varepsilon\) small with
\(\operatorname{Re} S \left( \varepsilon \right) > S_{0}.\) At resonance the splitting
in~\eqref{eq:analytic-gap} is then smaller than this error scale for every \(N.\) The analytic
remainder~\(\mathcal{O} \left( \mathrm{e}^{- \left( S_{0} + c \right) / h} \right)\)
of~\cite[Corollary~2.8 and Proposition~3.12]{HSB} resolves the gap. Theorem~\ref{thm:main}
justifies their formal action calculation~\cite[Remark~3.16]{HSB}. The coefficient
of~\(\mathrm{i} \varepsilon\) is the line integral along~\(\gamma,\) cf.~\cite[Lemma~3.15]{HSB}.
For the quadratic coefficient, restricting the solution~\(u_{g} = J_{\perp}^{-1} g\) of the
forced Jacobi equation to the two arcs meeting at~\(\gamma \left( s \right)\) recovers the
three terms of~\cite[(2.26), (3.32)]{HSB}, see~\eqref{eq:matching-formula}.

\medskip\noindent\emph{Two deep wells in a constant field.}
For~\(A \left( x \right) = \left( -x_{2}, x_{1} \right) / 2\) in the plane
and~\(\lambda = h^{-1},\)
\begin{equation*}
  \lambda^{2} P_{h, b} = \left( -\mathrm{i} \nabla - b \lambda A \right)^{2} + \lambda^{2} V.
\end{equation*}
Thus a strong field~\(b \lambda\) with wells of depth of order \(\lambda^{2}\) corresponds to a
fixed~\(\varepsilon = b\) in~\eqref{eq:operator}. A constant shift of~\(V\) leaves the gap
unchanged.

\smallskip\noindent\emph{Decay of eigenfunctions.}
Erd\H{o}s~\cite{Erdos}, Nakamura~\cite{NakGauss} and Sordoni~\cite{Sordoni} studied Gaussian
decay at spatial infinity. In the semiclassical limit Nakamura~\cite{NakTunnel} obtained a
field-dependent decay estimate for a single well analytic in the angular variable. With
harmonic confinement in one direction, Br\"uning, Dobrokhotov and Nekrasov~\cite{BDN} reduce
the problem by Fourier transformation in that variable, see also Dobrokhotov and
Anikin~\cite[\S5.6]{DA} and Figure~\ref{fig:numerical-gap}.

Decay of the individual states leaves open the question of cancellation in their interaction
matrix element, the hopping coefficient. For two sufficiently distant translates of a
compactly supported radial well, Fefferman, Shapiro and Weinstein~\cite[Theorems~1.5, 1.7 and
Proposition~5.1]{FSW} perform the angular integration explicitly. The resulting kernel
involves the modified Bessel function~\(I_{0}\) and is positive. This gives lower bounds on the
modulus of the hopping coefficient and on the gap. For the exponential rate see Helffer and
Kachmar~\cite[Theorem~1.4]{HKStrong}, and for a weaker separation hypothesis see Helffer,
Kachmar and Persson Sundqvist~\cite[Theorem~1.2]{HKPS}.

Morin~\cite[Theorem~1, Proposition~3, (1.5)--(1.6) and (4.15)]{Morin} computed the prefactor.
Write~\(\varphi_{h}\) for the normalized radial ground state in one well
and~\(d \left( 0, L \right)\) for the Agmon distance to the midpoint in the effective radial
potential. For fixed~\(b > 0\) and sufficiently large separation~\(2 L,\) he finds
\begin{equation*}
  -h \log \left\lvert \varphi_{h} \left( L \right) \right\rvert^{2} \longrightarrow 2 d \left( 0, L
    \right) < S, \qquad \Delta_{h} \left( b \right) \sim 2 C \sqrt{h}\,\mathrm{e}^{-S / h}, \quad C
    > 0.
\end{equation*}
The product of the moduli at the midpoint is exponentially larger than the gap. The analogous
difference of rates~\(T - D\) determines the size of the perturbation in
Theorem~\ref{thm:stability}.

\medskip\noindent\emph{Closing of the gap.}
For nonradial wells the distinction between the limits \(\lambda \to \infty\)
and~\(d \to \infty,\) where~\(2 d\) is the separation, is important. In both cases the following
lower bounds allow a set of exceptions of density zero, i.e., of measure~\(o \left( R \right)\)
in~\(\left[ 0, R \right].\)

Fix two sufficiently distant translates of a compactly supported \(C^{3}\) well taking values
in~\(\left[ -1, 0 \right]\) with a unique nondegenerate minimum of value~\(-1.\) Fefferman,
Shapiro and Weinstein~\cite[Theorem~1.1]{FSWLower} prove, for sufficiently small
fixed~\(b > 0\) and each~\(\delta > 0,\) that outside such a set
\begin{equation*}
  \lambda^{2} \Delta_{1 / \lambda} \left( b \right) \geq \exp \left( -\lambda^{1 + \delta} \right).
\end{equation*}
Their continuation in~\(\lambda\) uses Shpigel's estimates for the anisotropic magnetic
oscillator~\cite[Appendix~C]{FSWLower}.

If instead~\(\lambda > 0\) and small~\(b > 0\) are fixed, the isolated states change only by
magnetic translation. For smooth compactly supported nonpositive wells, Fefferman, Kwon,
Shapiro and Weinstein~\cite[Theorems~1.1 and~1.2, \S1.2]{FKSW} obtain
\(\log \left(\lambda^2 \Delta_{1/\lambda} \left(b \right) \right)=-b \lambda d^2+o
\left(d^2 \right)\)
outside a set of density zero in~\(d.\)

An exceptional set of measure~\(o(R)\) in~\([0,R]\) may of course
contain infinitely many crossings. In the following examples inversion
exchanges the wells. There are two different questions, according as
one prescribes the coupling or the potential.

\emph{Given~\(\lambda,\) can one close the gap?}
For~\(b=1,\ \lambda\gg1,\) Fefferman, Shapiro and
Weinstein~\cite[Theorem~2]{FSWAnn},~\cite[Theorem~1.1 and (2.32)]{FSWZero}
move a perturbation of a radial well. The phase varies with its position,
and the two parity energies exchange order. Both the sup norm and the
area of the support are exponentially small in~\(\lambda.\)
For the different wells of~\S\ref{sec:quartic-example} we can specify
the least size of such a perturbation. In the notation of
Theorem~\ref{thm:stability},
\begin{equation*}
 d_h\sim\frac{\pi}{2}\frac{\Delta_h[0]}{I_h},\qquad h=1/\lambda .
\end{equation*}
Here we require~\(W\geq0,\ \operatorname{supp}W\subset K,\) with no
symmetry restriction on~\(W.\)

\emph{Given the potential, how often does the gap close?}
Buck, Fefferman, G\'omez-Serrano, Hayat, Shapiro and
Weinstein~\cite[Theorem~1.1 and Fig.~1]{BFGHSW} construct a smooth
compactly supported profile giving infinitely many crossings at a
fixed~\(b>0\) for every sufficiently large separation along the symmetry
axis. In fact their estimates imply
\begin{equation*}
 \#\{\text{sign changes of the signed gap for }H\leq\lambda\leq 2H\}
 \geq c H,\qquad H\gg1 .
\end{equation*}
The two reflected cusps give conjugate contributions to the hopping
coefficient. The phase of the cosine increases by at least~\(c'H\)
on~\([H,2H]\) by~\cite[(6)--(7)]{BFGHSW}. At its successive extrema
the signed gap has the sign of minus twice the hopping coefficient
by~\cite[(191), (219)--(220)]{BFGHSW}.

\emph{Which fields give infinitely many crossings?}
In Theorem~\ref{thm:transition} fix~\(\rho>0\) small. As~\(\varepsilon\)
passes through~\(\varepsilon_c(\rho)\) the real minimizing path stays
unique. Analyticity near the path lets us follow the complex saddles.
Just above threshold two saddles give a cosine and the late crossings
are simple. For~$0<\varepsilon<\varepsilon_c(\rho)$ the unperturbed
ground state is eventually even.

The perturbation in Theorem~\ref{thm:flat-bumps} works simultaneously
for all fields in this last interval. It produces infinitely many
parity changes while preserving the path and every derivative
of~\begin{math} V_\rho \end{math} there. Reflection again gives the oscillation
as in~\cite{FSWZero,BFGHSW}. Away from switches of the minimizing pair
the leading interaction is quadratic in~\(W.\) The field selects
points on opposite sides of the perpendicular bisector, at distance
of order~$\varepsilon^2/\rho$ from the axis. Together with their reflections
they give a frequency of order~\(\varepsilon^3/\rho.\) For discs centered
on the bisector see Proposition~\ref{prop:flat-count}, where the count
is sublinear.

\medskip\noindent\emph{Tunneling without an electric potential.}
For~\(V=0\) the geometry of the boundary can give rise to wells. In their work on the onset
of superconductivity, Bernoff and Sternberg~\cite{BS} singled out the points of maximum
curvature of the boundary. For the Neumann Laplacian in a constant field, Helffer and
Morame~\cite[\S\S10--11]{HM} proved that the ground state concentrates near these points. To
see the scales, let \(t\) be arc length and~\(\kappa \left(t \right)\) the curvature. After a
local change of gauge and subtraction of a common energy, the model for motion along the
boundary takes the form~\cite[(1.3)--(1.4), \S1.1.4]{BHRPure}
\begin{equation*}
  h^{3/2} \big(-c_1 h^{1/2} \partial_t^2+c_2 \left(\max \kappa - \kappa \left(t
    \right) \right) \big),\qquad c_1,c_2 > 0.
\end{equation*}
Thus the semiclassical parameter is~$h^{1 / 4}.$ At a unique nondegenerate maximum the
harmonic approximation predicts a gap of order~\(h^{3/2} h^{1/4}=h^{7/4},\) as proved
by Fournais and Helffer~\cite[Theorem~1.1 and Corollary~1.3]{FH}. With two symmetric
nondegenerate maxima the gap is exponentially small. Bonnaillie-No\"el, H\'erau and Raymond
conjectured a formula for the ellipse~\cite[Conjecture~1.4]{BHREllipse} and proved it for a
class of symmetric domains~\cite[Theorem~1.3 and Remark~1.4]{BHRPure}. For a boundary arc of action~$s$ the size of the corresponding term is
\[
 h^{13/8}\exp(-s/h^{1/4}).
\]
On the ellipse the two moduli coincide. After removing a common phase
one has~\(a(\mathrm e^{\mathrm i\theta}+\mathrm e^{-\mathrm i\theta})
=2a\cos\theta,\) where~\(2\theta\) is the phase difference.

Consider next a field taking the values~\(b_-,b_+\) on the two sides of
a curve, with~\(b_-b_+<0\) and~\(|b_-|\ne |b_+|.\)
The curvature again selects the wells. With one nondegenerate maximum
Assaad, Helffer and Kachmar~\cite[Corollary~1.4]{AHK} get a gap of
order~\(h^{7/4}.\) With two symmetric maxima on a closed curve
Fournais, Helffer and Kachmar~\cite[Theorem~3.4]{FHK} obtain one
exponentially small term per arc.

For a zero of order~\(k\) along a curve~\begin{math} \Gamma \end{math} the wells may be
minima of~\begin{math} \partial_\nu^k B|_\Gamma. \end{math} See Bonnaillie-No\"el,
H\'erau and Raymond~\cite[Corollary~1.21]{BHRWKB} for a model exponential
upper bound. For~$\Gamma$ closed, small variation of this derivative
and two symmetric nondegenerate minima, Abou Alfa~\cite[Theorem~1.2 and Corollary~1.4]{AbouAlfa}
computes both arc contributions, with factors
\[
 \exp(-s_j/h^{1/(k+2)}),\qquad j=1,2,
\]
where~\(s_j\) are the respective actions.

A positive field can itself have isolated minima in the plane. At a single nondegenerate
minimum the low levels are spaced on the scale~\(h^{2},\) see Helffer and
Kordyukov~\cite[Theorems~1.1 and~1.2]{HKo} and the normal form of Raymond and V\~u
Ng\d{o}c~\cite[Theorem~1.6 and Corollary~1.7]{RV}. Guedes Bonthonneau and
Raymond~\cite[\S1.2]{BR} constructed local WKB solutions for analytic fields and, with Nguyen
Duc and V\~u Ng\d{o}c, for smooth fields on surfaces~\cite[Theorem~2.2]{GNRV}. Under
analyticity assumptions Guedes Bonthonneau, Raymond and V\~u Ng\d{o}c~\cite[Theorem~1.1]{GRV}
bound the mass outside a fixed neighborhood of the minimum by~\(C \exp \left(-c/h \right).\)

For two separated radial magnetic wells in a constant background, Fournais, Morin and
Raymond~\cite[Theorem~1.1]{FMR} compute the splitting and find a positive correction to the
action obtained from the isolated states. For a class of symmetric fields analytic in the
transverse variable, Fournais, Guedes Bonthonneau, Morin and Raymond~\cite[Theorem~1.8, (1.7)
and Remark~1.9(iv)]{FGMR} obtain a gap asymptotic to~\(c_0 h^{3/2} \mathrm {e}^{-S/h},\)
\(c_0 > 0.\) Here the flux through a complex surface gives the decay exponent~$S$ itself. In
Corollary~\ref{cor:signed-gap} the flux enclosed by the two real paths gives their relative
phase.

Exner and Morin~\cite[Theorem~2.3 and Corollaries~2.4 and~2.7]{EM} perturb the field in just
one of two radial magnetic wells. When the difference of the isolated energies dominates the
interaction, the ground state concentrates in the lower well. This is the magnetic analogue
of Simon's \emph{flea on the elephant}~\cite{SimonIV}. In~\eqref{eq:endpoint-gap} the
corresponding quantities are~$\left\lvert \delta_h \right\rvert$
and~\(\left\lvert Z_h \right\rvert.\) The symmetric perturbations in
Theorems~\ref{thm:flat-bumps} and~\ref{thm:stability} act on the interaction while preserving
resonance.

\smallskip\noindent\emph{Organization.} We reduce~\eqref{eq:gap-definition} to the interaction matrix in \S\ref{sec:agmon-distance}.
In \S\ref{sec:weak-magnetic-fields} we compute the amplitudes of \S\ref{sec:weights-intro}
and treat periodic wells (\S\ref{sec:periodic-wells}). In \S\ref{sec:degenerate-geodesic} we
prove Theorem~\ref{thm:smooth-quartic}. Proposition~\ref{prop:logarithmic-wells} shows what
can happen when (M) fails. A single example realizes independently prescribed subsequential limits
of the first~$N$ scaled crossings near~$(\Lambda_j(0))_{j=1}^N$. In \S\ref{sec:critical-field}
we determine the critical field and the first crossings.
Proposition~\ref{prop:smooth-field-range} explains the logarithm in
Theorem~\ref{thm:log-window} and Proposition~\ref{prop:finite-airy} gives a finite regularity
version. We construct a flat perturbation with infinitely many parity changes in
\S\ref{sec:flat-perturbation} and prove genericity for smooth symmetric planar wells in \S\ref{sec:generic-parity}.

\section{The Agmon distance and the interaction matrix}\label{sec:agmon-distance}
Under the local assumptions of \S\ref{transition-intro}, each distance
\begin{math} d_ \pm = d_{V} \left ( a_ \pm , \cdot \right ) \end{math} in~\eqref{eq:agmon-distance} is regular near
the midpoint. Indeed the second variation is positive for a fixed endpoint
(Lemma~\ref{lem:coercivity}). The sum can have a degenerate transverse minimum because the
common endpoint can move.

\smallskip\noindent\emph{Regularity at the wells.}
For~\(a = a_ \pm \left ( \rho \right )\) and~\begin{math} x, y \in B \left ( a, r_{0} \right ) \end{math} let
\begin{equation*}
  \left \lVert D^{2} V_{\rho} \left ( x \right ) - D^{2} V_{\rho} \left ( a \right ) \right \rVert \leq 
    \eta \left ( \left \lvert x - a \right \rvert \right ), \qquad \left \lVert D^{2} V_{\rho} \left ( x
    \right ) - D^{2} V_{\rho} \left ( y \right ) \right \rVert \leq \nu_{\mathrm{w}} \left ( \left \lvert
    x - y \right \rvert \right ),
\end{equation*}
where~\(r_{0} > 0\) is fixed, \(\eta, \nu_{\mathrm{w}}\) are increasing concave moduli
independent of~$\rho$ and
\begin{math} s \leq \eta \left ( s \right ) \leq \nu_{\mathrm{w}} \left ( s \right ) \leq C \omega \left ( s \right ) \end{math}
for small~$s.$ Thus~$\eta$ measures the variation of~\(D^{2}V_{\rho}\) relative to its value at the well,
whereas~$\nu_{\mathrm{w}}$ compares two arbitrary points near the well.
The conditions in Theorem~\ref{thm:smooth-quartic} are
\begin{equation}\label{DM}
  \text{(D)} \quad \int_{0}^{r_{0}} \eta \left( u \right) \frac{\mathrm{d} u}{u} < \infty, \qquad \text{(M)} \quad \int_{s}^{r_{0}} \min \left\{ \nu_{\mathrm{w}} \left( s \right), \eta \left( u \right) \right\} \frac{\mathrm{d} u}{u} \longrightarrow 0 \quad \left( s \downarrow 0 \right).
\end{equation}
Condition (D) implies (M). To see this, write the integral in (M) as the integral over~\(( 0, r_{0} )\) of
\begin{equation*}
 G_{s}( u ) = \mathbf{1}_{\{u \geq s\}}\min\{\nu_{\mathrm{w}}( s ), \eta( u )\} / u .
\end{equation*}
For fixed~$u$ we have~\begin{math} 0 \leq G_{s}( u ) \leq \nu_{\mathrm{w}}( s ) / u\to0 \end{math} as~$s\downarrow0,$ and
\begin{math} 0 \leq G_{s}( u ) \leq \eta( u ) / u, \end{math} which is integrable by (D). Dominated convergence gives (M). If (D) fails we can
still use the first argument of the minimum. The integral in (M) is at most
\begin{math} \nu_{\mathrm{w}}( s )\int_{s}^{r_{0}}\mathrm{d}u / u = \nu_{\mathrm{w}}( s )\log( r_{0} / s ). \end{math}
Hence~\begin{math} \nu_{\mathrm{w}}( s )\log( 1 / s )\to0 \end{math} also suffices for (M).

In Theorem~\ref{thm:endpoint} take~\(\eta = \nu_{\mathrm{w}} = \omega_{V}\) as in
\S\ref{sec:weights-intro}. To construct~$\omega_{V},$ let \(\nu_{V} \left ( s \right )\) be the
maximal oscillation of~$D^{2} V$ between points at distance at most~$s$ in the same closed
well ball. Set
\begin{equation*}
  \widehat{\nu_{V}} \left ( s \right ) = \inf_{t > 0} \left ( 1 + s / t \right ) \nu_{V} \left ( t
    \right ), \qquad \omega_{V} \left ( s \right ) = s + 2 \int_{0}^{1} \widehat{\nu_{V}} \left ( s t
    \right ) \,\mathrm{d} t.
\end{equation*}
We check that~$\omega_{V}$ is an increasing concave modulus comparable to~\(s + \nu_{V}( s ).\)

First we compare~$\widehat{\nu_{V}}$ with~$\nu_{V}.$ Let~$x, y$ lie in the same well ball,
\(|x - y| \leq s,\) and let~$t>0.$ The ball is convex, so it contains the segment from~$x$ to~$y.$ Divide the segment
into at most~\(1 + s / t\) pieces of length at most~$t$ and add the oscillations. This gives
\begin{math} \nu_{V}( s ) \leq ( 1 + s / t )\nu_{V}( t ). \end{math} The infimum over~$t$ is~\(\widehat{\nu_{V}}( s ),\) and the
choice~$t = s$ bounds this infimum by~\(2\nu_{V}( s ).\) Therefore
\begin{equation*}
 \nu_{V} \leq \widehat{\nu_{V}}\leq2\nu_{V} .
\end{equation*}

Next, $\widehat{\nu_{V}}$ is an infimum of increasing affine functions of~$s.$ It is therefore increasing and concave,
and so is its average~\begin{math} s\mapsto\int_{0}^{1}\widehat{\nu_{V}}( st )\,\mathrm{d}t. \end{math} Since~\(\widehat{\nu_{V}}\geq0,\) concavity on the
segment from~$0$ to~$s$ gives~\begin{math} \widehat{\nu_{V}}( st ) \geq t\,\widehat{\nu_{V}}( s ) \end{math} for~\(0 \leq t\leq1.\) Consequently
\begin{equation*}
 2\int_{0}^{1}\widehat{\nu_{V}}( st )\,\mathrm{d}t\geq2\,\widehat{\nu_{V}}( s )\int_{0}^{1}t\,\mathrm{d}t = \widehat{\nu_{V}}( s ) \geq \nu_{V}( s ).
\end{equation*}
In the other direction monotonicity gives
\begin{math} 2\int_{0}^{1}\widehat{\nu_{V}}( st )\,\mathrm{d}t\leq2\widehat{\nu_{V}}( s )\leq4\nu_{V}( s ). \end{math} Altogether
\begin{equation*}
 s + \nu_{V}( s ) \leq \omega_{V}( s ) \leq s + 4\nu_{V}( s ).
\end{equation*}
In particular~\(\omega_{V}( s )\to0\) as~$s\downarrow0$ since~$D^{2}V$ is uniformly continuous on the well balls.

Finally we verify the claim of \S\ref{sec:weights-intro} that~\(E_{h} = o( 1 )\) under the Dini
condition~\eqref{eq:dini}. In the definition~\eqref{eq:integrated-modulus} of~$E_{h}$ the term~\(s_{h} = \omega( \sqrt{h} )\)
tends to zero, and so does~\begin{math} \int_{0}^{\sqrt{h}}\omega_{V}( s )\,\mathrm{d}s / s, \end{math} being the tail of a convergent integral. For the last term
use that~$\omega_{V}$ is increasing and that~\begin{math} \int_{\sqrt{h}}^{h^{1 / 4}}\mathrm{d}s / s = \tfrac{1}{4}\log( 1 / h ). \end{math} Thus
\begin{equation*}
 \omega_{V}( \sqrt{h} )\log( 1 / h )
 =4\int_{\sqrt{h}}^{h^{1 / 4}}\omega_{V}( \sqrt{h} )\,\frac{\mathrm{d}s}{s}
 \leq4\int_{\sqrt{h}}^{h^{1 / 4}}\omega_{V}( s )\,\frac{\mathrm{d}s}{s}\longrightarrow0 .
\end{equation*}
Hence~\(E_{h} = o( 1 ).\)

\subsection{The distance from one well}\label{sec:distance-from-one-well}
In this subsection we first collect the facts on shortest arcs. We then show that the second variation of the
action controls the full~$H^{1}$ norm, up to the kernel of the Jacobi operator. This makes the distance from a single well
twice differentiable along the arcs.

\begin{lemma}\label{lem:geodesic}
The infimum in~\eqref{eq:agmon-distance} is attained.
Under~\eqref{hyp:symmetry-and-regularity} and~\eqref{hyp:confinement},
\(d_{V_{\rho}} \to d_{V_{0}}\) locally uniformly as~$\rho \to 0.$ Shortest arcs with convergent
endpoints, traversed at constant Agmon speed on~\(\left [ 0, 1 \right ],\) have a subsequence
converging uniformly to a shortest arc.

Suppose~$V$ is~$C^{2}$ near the shortest arcs between the wells. Distinct such arcs meet only
at the wells. Each has a unique parametrization~\eqref{eq:geodesic} up to translation,
with~\begin{math} I_{V} \left ( \gamma \right ) = S_{0}, \end{math} $\gamma \in C^{3}$ and
\begin{equation*}
  \left \lvert \gamma \left ( s \right ) - a_{ \pm } \right \rvert + \sum_{j = 1}^{3} \left \lvert
    \gamma^{\left ( j \right )} \left ( s \right ) \right \rvert \leq C \mathrm{e}^{-c \left \lvert s
    \right \rvert }, \qquad \pm s \geq 0.
\end{equation*}
In particular \begin{math} v = \dot{\gamma} \in H^{2} \left ( \mathbb{R}; \mathbb{R}^{n} \right ) \end{math}
and~\(J v = 0.\)
\end{lemma}
\begin{proof}
The lemma has a metric part and a differentiable part. For the first we only use that~$V$
is comparable to the squared distance near the wells and bounded below elsewhere. We estimate~$d_{V}$ from above and below
by Euclidean distances (Step~1), describe shortest arcs parametrized by their Agmon length (Step~2),
construct them by compactness (Step~3) and let~$\rho\to0$ (Step~4). For the second part we change to the
parameter in which~\(|\dot\gamma|^{2} = V( \gamma )\) and derive the differential equation from the minimality of the electric action
(Steps~5--7).

\smallskip\noindent\emph{Step 1: comparison with the Euclidean distance.}
Let~\(r=|x - y|>0.\) An absolutely continuous path from~$x$ to~$y$ has Euclidean length at least~$r$ up to its first exit
from the open ball~\(B( x, r ),\) and up to then it stays in the closed ball. The segment~\([x, y]\) has length~$ r $ and is contained in the
closed ball. Hence
\[
  \min_{\overline{B \left(x,r \right)}} \sqrt V \le d_V \left(x,y \right)/r \le 
    \max_{\overline{B \left(x,r \right)}} \sqrt V.
\]
Now let~\begin{math} a \end{math} be a well. Since~$V(a)=0,$ \begin{math} \nabla V(a)=0 \end{math} and~\( D^{2}V( a )>0, \) Taylor's formula gives
\begin{equation*}
 c|z-a| \le \sqrt{V(z)} \le C|z-a|,\qquad |z-a| \le r_1,
\end{equation*}
for some~\begin{math} r_{1}>0. \end{math} Let~\begin{math} |x - a|=r \leq r_{1} \end{math} and let~$z$ be a path from~\begin{math} a \end{math} to~\(x.\) Stop it at the first time~$t_{1}$ at which~\(|z - a|=r\)
and put~\begin{math} \varrho( t )=|z( t ) - a|. \end{math} As~\(|\dot\varrho| \leq |\dot{z}|\) almost everywhere,
\begin{equation*}
 \mathcal{L}_{V}( z ) \geq \int_{0}^{t_{1}}c\,\varrho\,|\dot{z}|\,\mathrm{d}t \geq c\int_{0}^{t_{1}}\varrho\,\dot\varrho\,\mathrm{d}t = \frac c2\,r^{2} .
\end{equation*}
The segment from~$a$ to~$x$ has Agmon length at most~\begin{math} \int_{0}^{r}C\varrho\,\mathrm{d}\varrho = Cr^{2} / 2. \end{math} Together with the comparison
of~\(d_{V}( x, y ) / r\) with~$\sqrt{V}$ and the continuity of~$V$ we obtain
\begin{equation}\label{eq:local-distance}
  d_{V} \left ( a, x \right ) \asymp \left \lvert x - a \right \rvert^{2} \asymp V \left ( x \right )
    \quad \left ( x \to a \right ), \qquad \lim_{y \to x} \frac {d_{V} \left ( x, y \right )}{\left \lvert
    x - y \right \rvert } = \sqrt {V \left ( x \right )}.
\end{equation}

The function~$d_{V}$ is a metric that induces the Euclidean topology. Indeed~\(d_{V}( x, y )\to0\) as~$y \to x$ by the upper bound above. Conversely, fix~$x$
and~$r>0.$ Since~$V$ has finitely many zeros, some annulus~\begin{math} \{r' \leq |z - x| \leq r''\}, \end{math} \(0<r'<r''<r,\) contains no zero of~$V.$ A path from~$x$
to a point at distance at least~$r$ crosses it, so its Agmon length is bounded below by a positive constant.
The closed balls of~$d_{V}$ are compact. For this let~\(V \geq c_{0}>0\) outside~\(B( 0, R ),\) with~$R$ so large that the center of the~$d_{V}$-ball lies in~\(B( 0, R ).\) A path from this center to~$y$ with~\(|y|>R\) has
Agmon length at least~\begin{math} \sqrt{c_{0}}\,( |y|-R ). \end{math} Thus~$d_{V}$-balls are bounded, and they are closed by continuity of~$d_{V}.$

\smallskip\noindent\emph{Step 2: shortest arcs in Agmon arclength.}
Let~$z$ be a shortest arc of length~$S>0$ from~$x$ to~$y.$ Let~$\ell( \tau )$ be the Agmon length of~$z$ up to time~$\tau$ and
put~\begin{math} \sigma( \ell( \tau ) ) = z( \tau ). \end{math} This is well defined, since~\begin{math} \ell( \tau_{1} ) = \ell( \tau_{2} ) \end{math} implies~\begin{math} d_{V}( z( \tau_{1} ), z( \tau_{2} ) ) = 0. \end{math} We claim that, in Agmon
arclength~$t$ (distance from the initial point),
\begin{equation}\label{eq:agmon-arclength}
  d_{V} \left( \sigma \left( t \right), \sigma \left( u \right) \right) = \left\lvert t - u \right\rvert, \qquad \sqrt{V \left( \sigma \left( t \right) \right)}\,\left\lvert \sigma' \left( t \right) \right\rvert = 1 \quad \text{a.e.}
\end{equation}
For the first identity let~\(0 \leq t<u \leq S.\) The portion of the arc between~$\sigma( t )$ and~$\sigma( u )$ has length~$u - t,$
so~\begin{math} d_{V}( \sigma( t ), \sigma( u ) ) \leq u - t. \end{math} Using this bound also on~\([0, t]\) and~\([u, S],\) we get
\begin{equation*}
 S = d_{V}( \sigma( 0 ), \sigma( S ) ) \leq t + d_{V}( \sigma( t ), \sigma( u ) ) + ( S - u ),
\end{equation*}
and hence~\begin{math} d_{V}( \sigma( t ), \sigma( u ) ) \geq u - t. \end{math}

Conversely, suppose that a map~\(\sigma\colon[0, S] \to \mathbb{R}^{n}\) satisfies the first identity. We show that~$\sigma$ is absolutely continuous,
satisfies the second identity and is a shortest arc. The first identity makes~$\sigma$
injective, so it visits each zero of~$ V $ at most once. Away from these times~$V( \sigma )$ is locally bounded below. The lower bound for\nobreakspace $d_V(x,y)/|x-y|$ of
Step~1 shows that\nobreakspace $\sigma$ is locally Lipschitz there. At every point of differentiability divide the first identity by\nobreakspace \begin{math} |t-u| \end{math} and
let~$u \to t.$ The limit in~\eqref{eq:local-distance} gives\nobreakspace \(\sqrt{V(\sigma(t))}\,|\sigma'(t)|=1.\) Near a visit\nobreakspace $ t_0 $ to a zero\nobreakspace \(a\) the comparison
of\nobreakspace $d_V( a,\cdot)$ and\nobreakspace \begin{math}V\end{math} in~\eqref{eq:local-distance} yields
\[
 V(\sigma(t)) \asymp d_V(a,\sigma(t))=|t-t_0|,\qquad
 |\sigma'(t)|=V(\sigma(t))^{-1/2} \le C|t-t_0|^{-1/2}.
\]
The last bound is integrable, and~\begin{math} \sigma \end{math} is continuous at\nobreakspace \begin{math} t_0. \end{math} Therefore~\begin{math} \sigma \end{math} is absolutely continuous on\nobreakspace \([0,S].\) Its Agmon length
is\nobreakspace $\int_0^S\sqrt{V(\sigma)}\,|\sigma'|\,\mathrm{d}t=S=d_V(\sigma(0),\sigma(S)),$ so~\(\sigma\) is a shortest arc.

\smallskip\noindent\emph{Step 3: existence of shortest arcs.}
Existence is contained in Monteil and Santambrogio~\cite[Theorem~3 and Proposition~5]{MSmetric}, whose hypotheses hold since~\begin{math} \sqrt V \end{math} is continuous with
finite zero set and\nobreakspace $d_{V}$ has compact closed balls. The argument is short in our case. Let~$x \ne y,$ $S=d_V(x,y),$ and
let~\begin{math} z_j \end{math} be paths from~\(x\) to\nobreakspace $y$ with lengths~\begin{math} S_j \rightarrow S. \end{math} Reparametrize them as in Step~2 by Agmon length divided by\nobreakspace $S_j$ and call the
result\nobreakspace $\sigma_{j}\colon[0, 1] \to \mathbb R^{n}.$ Then
\[
 d_V(\sigma_j(t),\sigma_j(u)) \leq S_j|t-u|,
\]
and all\nobreakspace $ \sigma_j $ take values in one closed ball of~$ d_V,$ which is compact. On this compact set\nobreakspace $ d_V $ and the Euclidean distance are uniformly
equivalent as metrics, i.e., the identity map is uniformly continuous in both directions. By Arzel\`a--Ascoli a
subsequence converges uniformly to some~$ \sigma $ with\nobreakspace \begin{math} d_V(\sigma(t),\sigma(u)) \le S|t-u|. \end{math} As\nobreakspace $ d_V(\sigma(0),\sigma(1))=S, $ the
triangle inequality used in Step~2 forces equality for all\nobreakspace $t,u.$ After rescaling the parameter to\nobreakspace \([0,S]\) Step~2 shows that~\(\sigma\) is a shortest arc.

\smallskip\noindent\emph{Step 4: dependence on\nobreakspace \(\rho.\)}
Let\nobreakspace \begin{math} x,y \end{math} range over a compact set. The lengths of the segments\nobreakspace \begin{math} [x,y] \end{math} with respect to\nobreakspace \begin{math} V_\rho \end{math} are bounded for small\nobreakspace \begin{math} \vert \rho\vert , \end{math} hence
so are the distances\nobreakspace \begin{math} d_{V_{\rho}}( x, y ). \end{math} By the uniform lower bound at infinity in~\eqref{hyp:confinement} and the estimate at the end of Step~1 all shortest arcs for these
endpoints lie in a fixed ball\nobreakspace \begin{math} B_{1}. \end{math}

We next show that the zeros\nobreakspace \begin{math} a_ \pm (\rho) \end{math} converge to\nobreakspace \begin{math} a_ \pm \end{math} after labeling. By~\eqref{hyp:confinement} they stay in a compact set, and by locally uniform
convergence each limit point is a zero of\nobreakspace \begin{math} V_{0}. \end{math} Near\nobreakspace \begin{math} a_{+} \end{math} and near\nobreakspace \begin{math}a_-\end{math} the functions\nobreakspace \begin{math} V_\rho \end{math} are uniformly strictly convex
by the\nobreakspace \begin{math} C^{2} \end{math} convergence in~\eqref{hyp:symmetry-and-regularity}. A strictly convex function has at most one minimum, so at most one of the two
zeros of\nobreakspace \begin{math}V_\rho\end{math} lies near each of~\begin{math} a_ \pm . \end{math} Hence exactly one does.

We now align the zeros. Take smooth cutoffs\nobreakspace \begin{math} \chi_ \pm = 1 \end{math} near\nobreakspace \begin{math} a_ \pm \end{math} with disjoint supports and put
\[
 T_\rho x=x+\sum_ \pm \chi_ \pm (x)\big(a_ \pm (\rho) - a_ \pm \big).
\]
Then~\begin{math} T_\rho a_ \pm=a_ \pm (\rho),\end{math} and\nobreakspace \begin{math} T_{\rho} x = x + o( 1 ), \end{math} \begin{math} DT_{\rho}( x ) = I + o( 1 ) \end{math} uniformly in\nobreakspace \begin{math} x. \end{math} For small\nobreakspace \begin{math} \vert \rho\vert \end{math} this is a diffeomorphism of\nobreakspace \begin{math} \mathbb R^n. \end{math}
On a ball\nobreakspace \begin{math} B_2 \end{math} slightly larger than\nobreakspace \begin{math} B_1 \end{math} we claim that
\[
 V_\rho\circ T_\rho=(1+o(1))V_0\quad\text{uniformly}.
\]
Near\nobreakspace \begin{math} a=a_ \pm \end{math} the map~\begin{math} T_\rho \end{math} is a translation, and both sides vanish to second order at\nobreakspace \begin{math} a. \end{math} Taylor's formula with integral remainder gives
\begin{equation*}
 V_{\rho}( T_{\rho} x ) - V_{0}( x ) = \int_{0}^{1}( 1 - \tau )( x - a )\cdot\big[D^{2}V_{\rho}( a( \rho ) + \tau( x - a ) ) - D^{2}V_{0}( a + \tau( x - a ) )\big]( x - a )\,\mathrm d\tau .
\end{equation*}
The bracket is~$o( 1 )$ uniformly, and~\begin{math} |x - a|^{2} \leq CV_{0}( x ). \end{math} In the rest of~$B_{2}$ the function~$V_{0}$ is bounded below by a positive constant
and~\(V_{\rho}\circ T_{\rho} \to V_{0}\) uniformly. This proves the claim.

For a path~$z$ in~$B_{2}$ the Agmon length of~$T_{\rho}\circ z$ with respect to~$V_{\rho}$ is
\begin{equation*}
 \int\sqrt{V_{\rho}( T_{\rho} z )}\,|DT_{\rho}( z )\dot{z}|\,\mathrm{d}s = ( 1 + o( 1 ) )\mathcal{L}_{V_{0}}( z ).
\end{equation*}
Apply this to a shortest arc of~$V_{0}$ from~$x$ to~$y$ for an upper bound of~\begin{math} d_{V_{\rho}}( T_{\rho} x, T_{\rho} y ). \end{math} Apply it to~\(T_{\rho}^{-1}\) of a shortest arc of~$V_{\rho}$ for a lower bound. The
result is
\begin{equation*}
 d_{V_{\rho}}( T_{\rho} x, T_{\rho} y ) = ( 1 + o( 1 ) )\,d_{V_{0}}( x, y ).
\end{equation*}
The segment from~$x$ to~$T_{\rho} x$ has length~$o( 1 )$ with respect to~$V_{\rho},$ uniformly in~$x.$ By the triangle inequality we may
replace~\(T_{\rho} x, T_{\rho} y\) by~$x, y$ with an error~\(o( 1 ).\) This proves that~\(d_{V_{\rho}} \to d_{V_{0}}\) locally uniformly.

Let now~\(\rho_{j}\to0\) and let~\begin{math} \sigma_{j}\colon[0, 1] \to \mathbb{R}^{n} \end{math} be shortest arcs for~\(V_{\rho_{j}},\) of length~$S_{j}$ and traversed at constant Agmon
speed, whose endpoints converge to~$x$ and~$y.$ The first identity in~\eqref{eq:agmon-arclength}, rescaled to~\([0, 1],\) reads
\begin{math} d_{V_{\rho_{j}}}( \sigma_{j}( t ), \sigma_{j}( u ) ) = S_{j}|t - u|. \end{math} Here~\begin{math} S_{j} \to S = d_{V_{0}}( x, y ) \end{math} by the convergence of the distances, and all arcs lie in~$B_{1}.$ Hence
\begin{equation*}
 \sup_{t, u}\big|\,d_{V_{0}}( \sigma_{j}( t ), \sigma_{j}( u ) ) - S|t - u|\,\big|\longrightarrow0 .
\end{equation*}
This makes the sequence equicontinuous. By Arzel\`a--Ascoli a subsequence converges uniformly to some~$\sigma$ with
\begin{math} d_{V_{0}}( \sigma( t ), \sigma( u ) ) = S|t - u|. \end{math} If~$S>0,$ Step~2 shows that~$\sigma$ is a shortest arc. If~$S = 0$ it is constant.
For a fixed potential the same argument applies with~\(V_{\rho_{j}} = V_{0}.\)

\smallskip\noindent\emph{Step 5: the parameter~$s.$}
Suppose from now on that~$V$ is~$C^{2}$ near the shortest arcs between the wells. Let~\begin{math} \sigma\colon[0, S_{0}] \to \mathbb{R}^{n} \end{math} be such an arc in Agmon arclength,
\(\sigma( 0 ) = a_{-},\) \(\sigma( S_{0} ) = a_{+}.\) By injectivity it meets no well at an interior time. The
comparison~\eqref{eq:local-distance} at both ends and compactness in between give
\begin{equation}\label{eq:p1-V-along-arc}
 V( \sigma( t ) ) \asymp \min\{t, S_{0} - t\}, \qquad 0 \leq t \leq S_{0} .
\end{equation}
We look for a parameter~$s$ in which the speed is~$\sqrt{V}.$ This is the change of parameter in~\cite[proof of Theorem~9, (4.1)--(4.2)]{MSmetric}
with \(W = V / 2.\) Write~\begin{math} \gamma( s ) = \sigma( t( s ) ) \end{math} with~$t( \cdot )$ increasing. By the second identity in~\eqref{eq:agmon-arclength},
\begin{equation*}
 |\dot\gamma( s )|=|\sigma'( t( s ) )|\,\dot{t}( s ) = \frac{\dot{t}( s )}{\sqrt{V( \gamma( s ) )}} .
\end{equation*}
Thus~\(|\dot\gamma|^{2} = V( \gamma )\) if and only if~\(\dot{t} = V( \sigma( t ) ).\) This is an autonomous scalar equation with a continuous positive right hand side on~\(( 0, S_{0} ).\)
Separation of variables gives all its solutions, namely the inverse functions of
\begin{equation*}
 s( t ) = \int_{S_{0} / 2}^{t}\frac{\mathrm{d}u}{V( \sigma( u ) )}
\end{equation*}
and their translates. By~\eqref{eq:p1-V-along-arc} the integral diverges logarithmically at~$0$ and at~$S_{0},$ so~$s$ maps~\(( 0, S_{0} )\) onto~$\mathbb{R}.$ This
proves existence and uniqueness of the parametrization up to translation. It satisfies
\begin{equation*}
 I_{V}( \gamma ) = \frac{1}{2}\int_{\mathbb{R}}\big( |\dot\gamma|^{2} + V( \gamma )\big )\,\mathrm{d}s
 =\int_{\mathbb{R}}V( \gamma )\,\mathrm{d}s = \int_{\mathbb{R}}\dot{t}\,\mathrm{d}s = S_{0} .
\end{equation*}

\smallskip\noindent\emph{Step 6: the differential equation.}
Expanding the square shows that every locally absolutely continuous~$z$ on~$\mathbb{R}$ with~\(z( \pm \infty ) = a_ \pm\) satisfies
\begin{equation}\label{eq:real-action-minimum}
  I_{V} \left ( z \right ) = \mathcal{L}_{V} \left ( z \right ) + \frac{1}{2} \int_{\mathbb{R}} \left (
    \left \lvert \dot{z} \right \rvert - \sqrt{V \left ( z \right )} \right )^{2}\,\mathrm{d} s \geq 
    S_{0}.
\end{equation}
The last inequality holds since~\begin{math} \mathcal{L}_{V}( z ) \geq d_{V}( z( -T ), z( T ) ), \end{math} which tends to~\begin{math} d_{V}( a_{-}, a_{+} ) = S_{0} \end{math} as~$T \to \infty.$ By Step~5 there is equality for~$z = \gamma.$

Let~\begin{math} u \in C_{c}^{\infty}( \mathbb{R};\mathbb{R}^{n} ). \end{math} For small~$|t|$ the path~$\gamma + tu$ stays in the region where~$V$ is~$C^{2}$ and has the same limits
as~$\gamma.$ Hence~\(t\mapsto I_{V}( \gamma + tu )\) has a minimum at~$t = 0.$ The integrand depends on~$t$ only on the compact support of~$u,$ so we may differentiate
under the integral. This gives
\begin{equation*}
  0 = \left. \frac{\mathrm{d}}{\mathrm{d} t} I_{V} \left ( \gamma + t u \right ) \right|_{t = 0} =
    \int_{\mathbb{R}} \big( \dot{\gamma} \cdot \dot{u} + \tfrac{1}{2} \nabla V \left ( \gamma \right )
    \cdot u \big )\,\mathrm{d} s.
\end{equation*}
Thus~$\ddot\gamma=\tfrac{1}{2}\nabla V(\gamma)$ in the sense of distributions. The right hand side is continuous, so~\( \gamma \in C^{2}. \) Then~\(\nabla V(\gamma) \in C^1\) and~\begin{math} \gamma \in C^3. \end{math}
This proves~\eqref{eq:geodesic}. The argument used only that~\(\gamma\) is a curve joining the wells for which equality holds in~\eqref{eq:real-action-minimum}.

Suppose that two shortest arcs~\(\gamma_1,\gamma_2\) between the wells meet at a point~\(x\) other than a well. Translate the parameters so that~\begin{math} \gamma_{1}( 0 ) = \gamma_{2}( 0 ) = x. \end{math} Both
initial pieces have length~\(d_{V}( a_{-}, x ),\) and both final pieces have length~\begin{math} S_{0} - d_{V}( a_{-}, x ). \end{math} Hence the path~$\widetilde\gamma$ equal to~$\gamma_{1}$ for~$s\leq0$ and
to~$\gamma_{2}$ for~$s\geq0$ has length~$S_{0}$ and speed~$\sqrt{V}.$ There is equality for~$\widetilde\gamma$ in~\eqref{eq:real-action-minimum}, so~$\widetilde\gamma$ is~$C^{3}$
also at the join. Therefore~\begin{math} \dot\gamma_{1}( 0 ) = \dot{\widetilde\gamma}( 0 ) = \dot\gamma_{2}( 0 ). \end{math} Both curves solve~\(\ddot{z} = \tfrac{1}{2}\nabla V( z )\) with the same position and velocity at time zero. As~$\nabla V$ is~$C^{1}$ near
the arcs, uniqueness for the Cauchy problem gives~\(\gamma_{1} = \gamma_{2}.\) Distinct arcs therefore meet only at the wells.

\smallskip\noindent\emph{Step 7: exponential decay.}
Normalize~\(t( 0 ) = S_{0} / 2.\) For~$ s\leq0 $ we have~\(t( s ) \leq S_{0} / 2,\) and~\eqref{eq:p1-V-along-arc} gives~\(\dot{t} = V( \sigma( t ) ) \geq ct.\)
Hence~\begin{math} \frac{\mathrm{d}}{\mathrm{d}s}( \mathrm{e}^{-cs}t( s ) )\geq0 \end{math} and~\begin{math} t( s ) \leq \tfrac{1}{2}S_{0}\mathrm{e}^{cs}. \end{math} By~\eqref{eq:local-distance} both~\(|\gamma - a_{-}|^{2}\)
and~\(|\dot\gamma|^2 = V( \gamma )\) are bounded by~\begin{math} Ct( s ). \end{math} Thus
\begin{equation}\label{eq:decay-along-an-arc}
  \left\lvert \gamma \left(s \right) - a_{-} \right\rvert+\left\lvert \dot{\gamma} \left(s
    \right) \right\rvert \leq C \sqrt{t \left(s \right)} \leq C \sqrt{S_{0}}\,\mathrm{e}^{c s/2}.
\end{equation}
Since~\begin{math} \nabla V(a_-)=0 \end{math} and~\(\nabla V\) is Lipschitz near the arc, \begin{math} |\ddot\gamma|=\tfrac{1}{2}|\nabla V( \gamma )| \le C|\gamma - a_{-}|. \end{math}
Differentiating~\eqref{eq:geodesic} once more gives~\begin{math} 2\gamma^{( 3 )} = D^{2}V( \gamma )\dot\gamma, \end{math} hence~\begin{math} |\gamma^{( 3 )}| \leq C|\dot\gamma|. \end{math} Both derivatives decay at the same rate. For~$s\geq0$ apply
this to the reversed path~\(s\mapsto\gamma( -s ),\) which is a shortest arc from~$a_{+}$ to~$a_{-}.$

By these bounds~$v = \dot\gamma$ and its first two derivatives are square integrable, i.e., \(v \in H^{2}.\) The formula for~\(\gamma^{( 3 )}\) says
that~\begin{math} Jv=-\ddot{v} + \tfrac{1}{2}D^{2}V( \gamma )v = 0. \end{math}
\end{proof}

The reference path in~\eqref{hyp:jacobi-fields} is the only shortest arc between the wells at~$\rho = 0.$ The compactness statement of
Lemma~\ref{lem:geodesic} therefore shows that for small~$|\rho|$ every shortest arc between the wells of~$V_{\rho}$ is uniformly close to it. In particular all
these arcs lie in the region where~$V_{\rho}$ is~$C^{2}.$

For a minimizing geodesic~$\gamma$ let the quadratic form of~$J$
in~\eqref{eq:jacobi-operator} be~\begin{math} Q = I_{V}'' \left ( \gamma \right ), \end{math} i.e., for
\begin{math} u, w \in H^{1} \left ( \mathbb{R}; \mathbb{R}^{n} \right ), \end{math}
\begin{equation}\label{eq:jacobi-form}
  Q \left ( u, w \right ) \coloneqq \int_{\mathbb{R}} \left ( \dot{u} \cdot \dot{w} + \tfrac{1}{2} u
    \cdot D^{2} V \left ( \gamma \right ) w \right ) \,\mathrm{d} s, \qquad Q \left ( u \right )
    \coloneqq Q \left ( u, u \right ).
\end{equation}

Under her nondegeneracy assumption Schatzman~\cite[Lemma~4.5]{Schatzman} bounds the excess
action from below by the squared~$H^{1}$ distance to the translates of a minimizer, locally
and up to a constant. We need the following estimate also when there is a second Jacobi
field.
\begin{lemma}\label{lem:coercivity}
For some~$c > 0$ we have
\[
  Q \left( u \right) \geq c \left\lVert u \right\rVert_{H^{1}}^{2} \quad \text{if} \quad u \perp \ker J \quad \text{or} \quad u \left( s_{0} \right) = 0
\]
for a fixed~\(s_{0} \in \mathbb{R}.\) In the second case~$c$ may depend on~$s_{0}.$
\end{lemma}
\begin{proof}
The form~$Q$ is nonnegative since~$\gamma$ minimizes the action. We first show that neither of the two subspaces contains a nonzero null
vector of~$Q$ (Steps~1 and~2). A compactness argument then turns positivity into the lower bound by the~\begin{math} H^{1} \end{math} norm (Step~3).

\smallskip\noindent\emph{Step 1: $Q\geq0,$ and null vectors lie in~$ \ker J. $}
Let~$u \in C_c^\infty(\mathbb R;\mathbb R^n).$ By~\eqref{eq:real-action-minimum} the function~\begin{math} t\mapsto I_{V}( \gamma + tu ) \end{math} has a minimum
at~$t=0.$ It is twice continuously differentiable near zero with
\begin{equation*}
 \frac{\mathrm{d}^{2}}{\mathrm{d}t^{2}}I_{V}( \gamma + tu )\Big|_{t = 0} = \int_{\mathbb{R}}\big( |\dot{u}|^{2} + \tfrac{1}{2}u\cdot D^{2}V( \gamma )u\big )\,\mathrm{d}s = Q( u ).
\end{equation*}
Hence~\(Q( u )\geq0.\) Since~\(D^{2}V( \gamma )\) is bounded, $Q$ is continuous on~$H^{1},$ and~\(C_{c}^{\infty}\) is dense there. Thus~$Q\geq0$ on~$H^{1}.$

Suppose that~\(Q( u ) = 0.\) The Cauchy--Schwarz inequality for the nonnegative form~$Q$ gives
\[
 |Q(u,w)|^2\leq Q(u)Q(w)=0\qquad\text{for all }w\in H^1 .
\]
Taking~\(w \in C_{c}^{\infty}\) we see that~$Ju = 0$ in the sense of distributions. Then~\begin{math} 2\ddot{u} = D^{2}V( \gamma )u \in L^{2}, \end{math} so~$u \in H^{2}$ and~$u \in \ker J.$

\smallskip\noindent\emph{Step 2: no null vectors under the constraints.}
If~\(u\perp\ker J\) and~\begin{math} Q(u)=0, \end{math} Step~1 gives~$u \in \ker J$ and therefore~$u = 0.$

Let~\begin{math} u(s_0)=0 \end{math} and~\begin{math} Q(u)=0. \end{math} Put~\begin{math} u_ \pm (s)=\mathbf 1_{\{\pm (s-s_0)>0\}}u(s). \end{math}
Since the continuous function~\(u\) vanishes at~$s_0,$ both~\(u_ \pm\) are in~\begin{math} H^{1}, \end{math} with weak derivatives~$\mathbf 1_{\{\pm (s-s_0)>0\}}\dot u.$ The
two functions have disjoint supports up to one point, so
\begin{equation*}
 0 = Q( u ) = Q( u_{-} ) + Q( u_{+} ), \qquad Q( u_ \pm )\geq0.
\end{equation*}
Hence~\begin{math} Q(u_ \pm)=0, \end{math} and Step~1 gives~\begin{math} Ju_ \pm=0 \end{math} on the whole line. The solution~$u_{ + }$ vanishes for~\(s<s_{ 0 },\)
the solution~\begin{math} u_- \end{math} for~$s>s_0.$ A solution of the linear equation~\(Ju_ \pm = 0\) that vanishes on an open interval vanishes identically by uniqueness for the Cauchy problem.
Thus~\begin{math} u = u_-+u_+=0. \end{math}

\smallskip\noindent\emph{Step 3: compactness.}
Let~\(X \subset H^1\) be one of the two subspaces and suppose that no~\begin{math} c>0 \end{math} works on~$ X. $ Then there are~\(u_j \in X\)
with~\begin{math} \|u_j\|_{H^1}=1 \end{math} and~\(Q(u_j)\to0.\) After passing to a subsequence~\(u_j\rightharpoonup u\) weakly in~\begin{math} H^1. \end{math} The constraints are given by bounded
linear functionals on~$H^1,$ namely~$L^2$ pairings with elements of~$ \ker J $ or evaluation at~$ s_{0}. $ Hence~$u \in X.$ The function~$ Q $ is continuous and convex on~$H^1,$
so its sublevel sets are closed and convex and therefore weakly closed. Thus~$Q(u) \le \liminf_{j}Q(u_j)=0,$ and~\(u=0\) by Step~2.

It remains to exclude that the sequence escapes to infinity. As~\begin{math} s \rightarrow  \pm \infty \end{math} we have~\(\tfrac{1}{2}D^{2}V(\gamma(s)) \to M_ \pm ^2>0\) with~$ M_ \pm $ from~\eqref{eq:oscillator-energies}. Fix~$T>0$
and~\(0<c_{0}\leq1\) such that~\begin{math} \tfrac{1}{2}D^{2}V( \gamma( s ) ) \geq c_{0}I \end{math} for~\(|s| \geq T,\) and let~$C_{0}$ bound~\begin{math} \|\tfrac{1}{2}D^{2}V( \gamma )\|. \end{math} Then
\begin{equation*}
 Q( u_{j} ) \geq \|\dot{u}_{j}\|^{2} + c_{0}\int_{|s| \geq T}|u_{j}|^{2}\,\mathrm{d}s - C_{0}\int_{|s|<T}|u_{j}|^{2}\,\mathrm{d}s
 \geq c_{0}\|u_{j}\|_{H^{1}}^{2} - ( c_{0} + C_{0} )\|u_{j}\|_{L^{2}( -T, T )}^{2} .
\end{equation*}
The embedding~\begin{math} H^{1}( -T, T ) \subset L^{2}( -T, T ) \end{math} is compact by Rellich's theorem, so~\(u_{j}\to0\) in~\(L^{2}( -T, T ).\) With~\(Q( u_{j} )\to0\) the inequality
gives~\begin{math} c_{0} = c_{0}\|u_{j}\|_{H^{1}}^{2}\to0, \end{math} a contradiction.
\end{proof}

We use the lemma to invert~$J.$ The Lax--Milgram theorem states that for a bounded coercive bilinear form~$Q$ on a Hilbert space~$X$ and a bounded linear
functional~$\ell$ there is a unique~$u \in X$ with~\(Q( u, w ) = \ell( w )\) for all~$w \in X,$ and~\begin{math} \|u\|_{X} \leq C\|\ell\|. \end{math}

First take~\(X = H^{1}\cap( \ker J )^{\perp}\) and~\(\ell( w ) = \langle f, w\rangle\) with~\(f \in L^{2}\cap( \ker J )^{\perp}.\) We
obtain~$u \in X$ with~\(Q( u, w ) = \langle f, w\rangle\) for~$w \in X.$ For~$w \in \ker J$ both sides vanish. Since~\(H^{1} = X\oplus\ker J,\) the identity holds for
all~\(w \in H^{1},\) i.e., $Ju = f$ in the sense of distributions. Second, take for~$X$ the functions in~\begin{math} H^{1}( ( -\infty, s_{0}] ) \end{math} or~\begin{math} H^{1}( [s_{0}, \infty ) ) \end{math} that vanish
at~$s_{0}.$ Extended by zero they belong to~\(H^{1}( \mathbb{R} )\) and vanish at~$s_{0},$ so~$Q$ is coercive on~$X$ by the second case of the lemma. We
obtain the inverse of~$J$ on each half-line with zero Dirichlet data at~$s_{0}.$ In all cases
\begin{math} \ddot{u} = \tfrac{1}{2}D^{2}V( \gamma )u - Ju \in L^{2}, \end{math} so the inverses map~$L^{2}$ boundedly into~$H^{2}.$

\smallskip \noindent \emph{Differentiability of the distance from one well.}
Let~$a$ be one of the wells and~\(d\coloneqq d_{V}( a, \cdot ).\) We show that~$d$ is~$C^{2}$ near the part of a minimizing geodesic that starts
at~$a$ and ends before the other well, and we estimate the modulus of continuity of~\(D^{2}d.\) The plan is as follows. Shortest arcs from~$a$ solve a boundary value problem
on a half-line. The linearized problem is invertible by Lemma~\ref{lem:coercivity}, so the inverse function theorem gives a~$C^{1}$ family of solutions. By compactness every shortest arc belongs
to this family. Differentiating its action then gives~$\nabla d.$

\smallskip\noindent\emph{Step 1: the boundary value problem.}
Fix an interior point~\begin{math} x_1 \end{math} of the minimizing geodesic~$\gamma$ and let~$ \Gamma_{a} $ be the closed arc of~$\gamma$ from~\(a\)
to~$x_{1}.$ For~\(x \in \Gamma_a,\) $x \neq a,$ write~\(z_x\) for the part from~\begin{math} a \end{math} to~\(x\) parametrized on~$\mathbb R_-=(-\infty,0]$ as
in~\eqref{eq:geodesic}, with~\(z_x( 0 ) = x.\) Thus~\begin{math} z_x(s)=\gamma(s+s_x) \end{math} if~\(a=a_-\) and~\(\gamma( s_x ) = x.\) For~\begin{math} a=a_+ \end{math} the time is reversed. We put~\(z_a\equiv a.\)

The arc~\begin{math} z_x \end{math} is the unique shortest arc from~$a$ to~\begin{math} x. \end{math} Indeed, join another shortest arc from~\(a\) to~$ x $ to the remaining part of~$\gamma.$ The result has
length~\(S_{0},\) so it is a shortest arc between the wells. It meets~$ \gamma $ at interior points and coincides with~$\gamma$ by Lemma~\ref{lem:geodesic}.

The set~\(\{z_x - a:x \in \Gamma_a\}\) is compact in~\begin{math} H^2(\mathbb R_-;\mathbb R^n). \end{math} In fact~\(x\mapsto z_x - a\) is continuous, being given by translation of the
function~$\gamma - a,$ which is in~$H^{2}$ near the end at~$ a, $ and it tends to zero as~$x \to a.$ Let~\begin{math} \mathcal{U} \subset H^{2}( \mathbb{R}_{-};\mathbb{R}^{n} ) \end{math} be a small open neighborhood of this set, bounded and such that~$a + u$ takes
values in the region where~$V$ is~$C^{2}.$ This is possible by the embedding
\begin{equation*}
 |u( s )|+|\dot{u}( s )| \leq C\|u\|_{H^{2}}, \qquad s\leq0 .
\end{equation*}
Consider the map
\begin{align*}
  \mathcal{F}_{a}: \mathcal{U} & \longrightarrow L^{2} \left ( \mathbb{R}_{-}; \mathbb{R}^{n} \right )
 \times \mathbb{R}^{n}, \\
  u & \longmapsto \left ( -\ddot {u} + \tfrac{1}{2} \nabla V \left ( a + u \right ), \,a + u \left ( 0
    \right ) \right ).
\end{align*}
It is well defined since~\(\nabla V( a ) = 0\) implies~\begin{math} |\nabla V( a + u )| \leq C|u|. \end{math} It is~$C^{1}.$ For the proof let~\(u, u + k \in \mathcal{U}.\) Then
\begin{equation*}
 \nabla V( a + u + k ) - \nabla V( a + u ) - D^{2}V( a + u )k = \int_{0}^{1}\big[D^{2}V( a + u + \tau k ) - D^{2}V( a + u )\big]k\,\mathrm{d}\tau .
\end{equation*}
By~\eqref{eq:endpoint-rate} the~$L^{2}$ norm of the right hand side is at most~\begin{math} C\omega( \|k\|_{\infty} )\|k\|_{2} = o( \|k\|_{H^{2}} ). \end{math} Thus the derivative in the direction~$k$ is~\(D^{2}V( a + u )k.\) It depends
continuously on~\(u\) in operator norm because
\[
 \|[D^{2}V( a + u' ) - D^{2}V( a + u )]k\|_{2} \leq C\omega( \|u'-u\|_{\infty} )\|k\|_{2} .
\]
The remaining terms of~\begin{math} \mathcal{F}_{a} \end{math} are affine and bounded.

\smallskip\noindent\emph{Step 2: the linearized problem is invertible.}
At~\( z_{x} - a \) the derivative is
\begin{displaymath}
 L_{x} u\coloneqq D\mathcal {F}_{a}( z_{x} - a )u = ( J_{x}u, u( 0 ) ), \qquad
 J_{x}=-\partial_{s}^{2} + \tfrac {1}{2} D^{2}V( z_{x} ).
\end{displaymath}
Given~\begin{math} \lparen f,b\rparen \in L^{2} \times \mathbb{R}^{n} \end{math} we solve~\(L_{x}u=\lparen f,b\rparen .\) To remove the boundary value write~\begin{math} u\lparen s \rparen = \mathrm{e}^{s}b + w\lparen s \rparen . \end{math}
Since~\begin{math} J_x(\mathrm e^{s}b)=\mathrm e^s(\tfrac{1}{2}D^{2}V(z_x) - I)b,\end{math} it remains to solve
\begin{equation*} 
 J_{x} w = f - \mathrm{e}^{s}\big( \tfrac{1}{2} D^{2}V( z_{x} ) - I\big )b,
 \qquad w( 0 ) = 0.
 \end{equation*}
For~$ x \neq a $ the operator~\(J_{x}\) is~$J$ restricted to a half-line, up to a translation and possibly a reversal of time. Its Dirichlet inverse constructed after Lemma~\ref{lem:coercivity} gives a unique
solution~$w,$ and
\begin{equation*}
 \|w\|_{H^{2}} \leq C( \|f\|_{L^{2}}+|b| ).
\end{equation*}
For~$x = a$ we have~\begin{math} J_{a}=-\partial_{s}^{2} + M_{a}^{2} \end{math} with~\begin{math} M_{a}^{2} = D^{2}V( a ) / 2, \end{math} \(M_{a}>0\) as in~\eqref{eq:oscillator-energies}. Its quadratic
form~\begin{math} \|\dot{w}\|^{2} + \|M_{a}w\|^{2} \end{math} is coercive on~\(H^{1}_{0}( \mathbb{R}_{-} ),\) and the same conclusion holds. In this case the solution
of~\(L_{a}u = ( 0, b )\) is explicit,
\begin{equation*}
 L_{a}^{-1}( 0, b ) = \mathrm{e}^{sM_{a}}b, \qquad s\leq0 .
\end{equation*}
Thus~$D\mathcal{F}_{a}$ is invertible on the compact set~\begin{math} \{z_{x} - a:x \in \Gamma_{a}\}. \end{math} Since invertibility is an open condition and inversion is continuous, after shrinking~$\mathcal{U}$ the derivative
is invertible on~$\mathcal{U}$ with uniformly bounded inverses.

By the inverse function theorem each~\(x \in \Gamma_{a}\) has the following property. There are a neighborhood~\(\mathcal{U}_{x} \subset \mathcal{U}\) of~\(z_{x} - a\) in~$H^{2}$ and a ball~$B_{x}$ about~$x$ such that for every~$y \in B_{x}$ the
equation~\begin{math} \mathcal{F}_{a}( u ) = ( 0, y ) \end{math} has exactly one solution~\(u \in \mathcal{U}_{x}.\) This solution is a~$C^{1}$ function of~$y$ with values in~$H^{2}.$

\smallskip\noindent\emph{Step 3: shortest arcs to nearby points belong to the family.}
Let~\(y_{j} \to x \in \Gamma_{a}\) and let~$z_{j}$ be shortest arcs from~$a$ to~$y_{j}.$ We show that~\(z_{j} - a \to z_{x} - a\) in~\(H^{2}( \mathbb{R}_{-} )\) in the parametrization~\eqref{eq:geodesic} with~\(z_{j}( 0 ) = y_{j},\) where~$z_{j}\equiv a$ if~\(y_{j} = a.\)

By Lemma~\ref{lem:geodesic} and the uniqueness of the shortest arc to~$x,$ the arcs~$z_{j},$ traversed at constant Agmon speed, converge uniformly to that of~$z_{x}.$ If~$x = a$ their images shrink to~$a.$ So for
large~$j$ they stay in the region where~$V$ is~$C^{2}$ and away from the other well. Steps~5 and~6 in the proof of Lemma~\ref{lem:geodesic}, applied on~\(( -\infty, 0]\) with
the fixed endpoint~$y_{j},$ the inequality~\begin{math} I_{V}( z ) \geq \mathcal{L}_{V}( z ) \geq d( y_{j} ) \end{math} and variations supported in~\(( -\infty, 0 ),\) give the parametrization
\begin{equation*}
 |\dot{z}_{j}|^{2} = V( z_{j} ), \qquad \ddot{z}_{j} = \tfrac{1}{2}\nabla V( z_{j} ), \qquad z_{j}( -\infty ) = a, \quad z_{j}( 0 ) = y_{j} .
\end{equation*}
On the union of these arcs~$V \asymp d$ by~\eqref{eq:local-distance} near~$a$ and by compactness elsewhere. Each initial piece of~$z_{j}$ is a shortest arc, so~\(d( z_{j}( s ) )\) is the
Agmon length of~$z_{j}$ on~\(( -\infty, s]\) and
\begin{equation*}
 \partial_{s}d( z_{j}( s ) ) = \sqrt{V( z_{j} )}\,|\dot{z}_{j}|=V( z_{j}( s ) ) \geq c\,d( z_{j}( s ) ).
\end{equation*}
Integration from~$s$ to~$0$ gives~\begin{math} d( z_{j}( s ) ) \leq \mathrm{e}^{cs}d( y_{j} ). \end{math} Near~$a$ the quantities~\(|z_{j} - a|,\) \begin{math} |\dot{z}_{j}|=\sqrt{V( z_{j} )} \end{math} and~\begin{math} |\ddot{z}_{j}|=\tfrac{1}{2}|\nabla V( z_{j} )| \leq C|z_{j} - a| \end{math} are bounded by~\(C\sqrt{d( z_{j} )},\)
and elsewhere they are bounded while~$d$ is bounded below. After decreasing~$c,$
\begin{equation*}
  \left \lvert z_{j} \left ( s \right ) - a \right \rvert + \left \lvert \dot {z}_{j} \left ( s \right )
    \right \rvert + \left \lvert \ddot {z}_{j} \left ( s \right ) \right \rvert \leq C \sqrt{d \left ( z_{j}
    \left ( s \right ) \right )} \leq C \mathrm{e}^{c s} \sqrt{d \left ( y_{j} \right )}, \qquad s \leq 0.
\end{equation*}

In particular~\(\dot{z}_{j}( 0 )\) is bounded. Take any subsequence and a further subsequence along which~\(\dot{z}_{j}( 0 )\) converges. Since also~\begin{math} z_{j}( 0 ) = y_{j} \to x, \end{math} continuous dependence on the data in the Cauchy problem
for~\(\ddot{z} = \tfrac{1}{2}\nabla V( z )\) gives convergence in~\(C^{2}( [-T, 0] )\) for each~$T>0.$ By the bound just proved
\[
 \|z_j-a\|_{H^2(-\infty,-T)}^2\leq C\mathrm e^{-2cT}\qquad\text{uniformly in }j .
\]
Hence the subsequence converges in~\(a + H^{2}( \mathbb{R}_{-} )\) to some~$z_{\infty}$ with~\(z_{\infty}( 0 ) = x.\) The action
\begin{math} I_{V}( z ) = \tfrac{1}{2}\int_{-\infty}^{0}( |\dot{z}|^{2} + V( z ) )\,\mathrm{d}s \end{math} is continuous in~\(z - a \in \mathcal{U}\) as~\begin{math} V( z ) \leq C|z - a|^{2}. \end{math} Therefore
\begin{equation*}
 \mathcal{L}_{V}( z_{\infty} ) \leq I_{V}( z_{\infty} ) = \lim_{j}I_{V}( z_{j} ) = \lim_{j}d( y_{j} ) = d( x ).
\end{equation*}
So~$z_{\infty}$ is a shortest arc from~$a$ to~$x$ with speed~$\sqrt{V},$ i.e., \(z_{\infty} = z_{x}.\) As every subsequence has a further subsequence with this limit, the whole sequence converges.

It follows that each~\(x \in \Gamma_{a}\) has a ball~\(B_{x}' \subset B_{x}\) such that for~\(y \in B'_{x}\) every shortest arc~$z$ from~$a$ to~$y$ satisfies~\(z - a \in \mathcal{U}_{x}.\) Otherwise there would be~$y_{j} \to x$ and shortest
arcs violating the convergence just proved. By Step~2 there is exactly one such arc, which we denote again by~$z_{y},$ and
\begin{equation*}
 z_{y} = a + \mathcal{F}_{a}^{-1}( 0, y ),
\end{equation*}
where the inverse takes values in~$\mathcal{U}_{x}.$ Let~$\mathcal{N}_{a}$ be the union of the balls~\(B'_{x},\) \(x \in \Gamma_{a}.\) On this open neighborhood of~$\Gamma_{a}$ the shortest
arc from~$a$ is unique and~\(y\mapsto z_{y} - a \in H^{2}\) is~$C^{1}.$

\smallskip\noindent\emph{Step 4: the gradient of~$d.$}
Let~\(x \in \mathcal{N}_{a},\) \(b \in \mathbb{R}^{n}\) and~\begin{math} w = D_{x}z_{x}\,b, \end{math} the derivative of~$z_{x}$ in the direction~$b$ of its endpoint. Then~\(w( 0 ) = b.\) Since~\begin{math} d( x ) = I_{V}( z_{x} ) \end{math} and~$I_{V}$ is~$C^{1}$
on~$a + \mathcal{U},$ the function~$d$ is~$C^{1}.$ The chain rule and an integration by parts give
\begin{equation*}
  D d \left ( x \right ) b = \int_{-\infty}^{0}\big( \dot{z}_{x}\cdot\dot{w} + \tfrac{1}{2}\nabla V( z_{x} )\cdot w\big )\,\mathrm{d}s
  =\dot { z }_{ x } \left ( 0 \right ) \cdot b + \int_{ -\infty }^{ 0 }
    \big( -\ddot { z }_{ x } + \tfrac{ 1 }{ 2 } \nabla V \left ( z_{ x } \right ) \big ) \cdot w\, \mathrm { d } s=
    \dot { z }_{ x } \left ( 0 \right ) \cdot b.
\end{equation*}
The boundary term at~$-\infty$ vanishes since~$\dot{z}_{x}$ and~$w$ are in~$H^{1}$ and tend to zero there. The last integral vanishes by~\eqref{eq:geodesic}. With~\begin{math} |\dot{z}_{x}|^{2} = V( z_{x} ) \end{math} this gives the first two of the relations
\begin{equation}\label{eq:gradient-of-distance}
  p \left ( x \right ) \coloneqq \nabla d \left ( x \right ) = \dot {z}_{x} \left ( 0 \right ), \qquad
    \left \lvert p \left ( x \right ) \right \rvert^{2} = V \left ( x \right ), \qquad D p \left ( a
    \right ) = M_{a}.
\end{equation}
For the third, differentiate~\begin{math} \mathcal{F}_{a}( z_{x} - a ) = ( 0, x ) \end{math} in the direction~$b.$ This gives~\begin{math} L_{x}D_{x}z_{x}\,b = ( 0, b ), \end{math} i.e.,
\begin{equation}\label{eq:p1-derivative-of-arc}
 D_{x}z_{x}\,b = L_{x}^{-1}( 0, b ), \qquad Dp( x )b = \partial_{s}\big( L_{x}^{-1}( 0, b )\big )( 0 ).
\end{equation}
At~$x = a$ we have~\begin{math} L_{a}^{-1}( 0, b ) = \mathrm{e}^{sM_{a}}b, \end{math} whose derivative at~$s = 0$ is~\(M_{a}b.\) The map~\(u\mapsto\dot{u}( 0 )\) is bounded on~\(H^{2}( \mathbb{R}_{-} ),\) so~$p$ is~$C^{1}$ and~$d$ is~$C^{2}.$

\smallskip\noindent\emph{Step 5: the modulus of continuity of~\(D^{2}d.\)}
Let~$x, y$ lie in a compact subset of~$\mathcal{N}_{a}.$ If~\(|x - y|\) is small they lie in one of the balls above, and the~$C^{1}$ dependence of~$z_{x}$ on~$x$ gives~\begin{math} \|z_{x} - z_{y}\|_{\infty} \leq C|x - y|. \end{math} For
other pairs the bound is trivial. By~\eqref{eq:p1-derivative-of-arc}, the resolvent identity
\begin{equation*}
 L_{x}^{-1} - L_{y}^{-1} = L_{x}^{-1}( L_{y} - L_{x} )L_{y}^{-1},
\end{equation*}
the uniform bounds on the inverses and the trace estimate for~\(\dot{u}( 0 ),\)
\begin{equation*}
  \left \lVert D p \left ( x \right ) - D p \left ( y \right ) \right \rVert \leq C \left \lVert L_{x}^{-1}
    \left ( L_{y} - L_{x} \right ) L_{y}^{-1} \right \rVert \leq C \left \lVert D^{2} V \left ( z_{x}
    \right ) - D^{2} V \left ( z_{y} \right ) \right\rVert_{\infty} \leq C \omega \left ( \left \lvert x
    - y \right \rvert \right ).
\end{equation*}
In the second inequality we used that~\begin{math} ( L_{y} - L_{x} )u = \big( \tfrac{1}{2}[D^{2}V( z_{y} ) - D^{2}V( z_{x} )]u, 0\big ). \end{math} In the last we used~\eqref{eq:endpoint-rate}
and~\(\omega( Cr ) \leq C\omega( r )\) for~$C\geq1,$ which holds since~$\omega$ is concave and~\(\omega( 0 ) = 0.\) If~$x, y$ are close to~$a,$ then the arcs stay in the
well ball and we can use~$\nu_{\mathrm{w}}$ in place of~$\omega.$ If in addition~$y = a,$ then~$z_{y}\equiv a$ and~\begin{math} |z_{x}( s ) - a| \leq C|x - a|, \end{math} so we can use~$\eta.$

\smallskip\noindent\emph{Step 6: families and higher regularity.}
All estimates are uniform for the family~$V_{\rho}$ with small~$|\rho|.$ To see this, apply the construction to
\begin{equation*}
 \mathcal{F}_{a( \rho )}( u ) = \big( -\ddot{u} + \tfrac{1}{2}\nabla V_{\rho}( a( \rho ) + u ), \,a( \rho ) + u( 0 )\big ),
\end{equation*}
in which~$u$ is measured from the moving well~\(a( \rho ).\) Since~\begin{math} \nabla V_{\rho}( a( \rho ) ) = 0, \end{math} the mean value formula gives
\begin{equation*}
 \nabla V_{\rho}( a( \rho ) + u ) - \nabla V_{0}( a + u ) = \int_{0}^{1}\big[D^{2}V_{\rho}( a( \rho ) + \tau u ) - D^{2}V_{0}( a + \tau u )\big]u\,\mathrm{d}\tau ,
\end{equation*}
and the~$L^{2}$ norm of this difference is~\(o( 1 )\|u\|_{2}\) by the~$C^{2}$ convergence in~\eqref{hyp:symmetry-and-regularity}. The derivatives in~$u$ differ by~$o( 1 )$ in
operator norm for the same reason. So~\(\mathcal{F}_{a( \rho )}\) and~\(D\mathcal{F}_{a( \rho )}\) are continuous in~$\rho,$ uniformly on~$\mathcal{U}.$ The implicit function theorem gives solutions near~\(z_{x} - a\)
that are~$C^{1}$ in the endpoint, with derivatives continuous in~\((\rho,\text{endpoint}).\) Step~3 applies to sequences~\(\rho_{j}\to0,\) $y_{j} \to x$ by the statement on families in
Lemma~\ref{lem:geodesic}. In particular~\begin{math} \nabla d_{V_{\rho}}( a( \rho ), \cdot ) \end{math} and~\begin{math} D^{2}d_{V_{\rho}}( a( \rho ), \cdot ) \end{math} are jointly continuous in~$\rho$ and the space variable.

If~$V$ is~$C^{k},$ $k\geq2,$ or smooth near the arcs, then~$\mathcal{F}_{a}$ is~\begin{math} C^{k-1} \end{math} or smooth. The~$ j $th derivative of the nonlinear term is the multilinear map~\((k_1,\ldots,k_j)\mapsto\tfrac{1}{2}D^{j+1}V(a+u)[k_1,\ldots,k_j].\)
For~\begin{math} j\geq1 \end{math} its values are in~$L^2$ since all factors are bounded and~$ k_{1} $ is square integrable. If~$ V $ is real analytic, the Taylor series of~$\mathcal F_a$ converges, and~$\mathcal {F}_{a}$ is
analytic. The corresponding inverse function theorems give~$C^{k-1},$ smooth or analytic dependence of~\(z_{x}\) on~$ x. $

\smallskip\noindent\emph{Step 7: the flow of~\begin{math} -2\nabla d. \end{math}}
Let~$x \in \mathcal N_a.$ Each initial piece of~$z_{x}$ minimizes to its own endpoint. As long as~\(z_{x}( s )\) stays in~$\mathcal{N}_{a},$ uniqueness gives~\begin{math} z_{z_{x}( s )}( r ) = z_{x}( s + r ) \end{math} for~$r\leq0,$
and~\eqref{eq:gradient-of-distance} gives~\begin{math} \dot{z}_{x}( s ) = p( z_{x}( s ) ). \end{math} In the time
variable used for the transport equations,
\hypertarget{flow}{\begin{math} X_{ t } x \coloneqq z_{ x } \left ( -2 t \right ) \end{math}} therefore solves
\begin{math} \dot {X}_{ t }=-2 p \left ( X_{ t } \right ), \end{math} \(X_{ 0 } x = x.\) The flow runs backwards along the arc towards the well.

Since~\(Dp = D^{2}d\) is symmetric, continuous and equal to~\(M_{a}>0\) at~$a,$ there are~$c>0$ and a ball~\(B( a, r ) \subset \mathcal{N}_{a}\) on which~$Dp \geq cI.$ For~\(x \in B( a, r ),\)
\begin{equation*}
 ( x - a )\cdot p( x ) = \int_{0}^{1}( x - a )\cdot Dp( a + \tau( x - a ) )( x - a )\,\mathrm{d}\tau \geq c|x - a|^{2} .
\end{equation*}
So as long as~\(X_{t} \in B( a, r ),\)
\begin{equation*}
 \partial_{t}|X_{t} - a|^{2}=-4( X_{t} - a )\cdot p( X_{t} ) \leq - 4c|X_{t} - a|^{2} .
\end{equation*}
The ball is therefore invariant for~$t\geq0,$ and~\begin{math} |X_{t} - a| \leq \mathrm{e}^{-2ct}|X_{0} - a| \end{math} in it. Differentiating the flow in the initial point gives~\begin{math} \partial_{t}DX_{t}=-2Dp( X_{t} )DX_{t}. \end{math} For~\(b \in \mathbb{R}^{n}\) and~\(Y = DX_{t}( x )b,\)
\[
 \partial_t|Y|^2=-4Y\cdot Dp(X_t)Y\leq-4c|Y|^2\qquad\text{in }B(a,r).
\]

By a tube we mean the open set of points reaching this ball without leaving the neighborhood~$\mathcal{N}_{a}.$ It is open by continuity of the flow, and it contains~$\Gamma_{a}.$
On a compact subset the entry times are bounded, again by continuity of the flow. Up to entry~\(|DX_{t}|\) is bounded by Gronwall's inequality since~$Dp$ is bounded, and after entry the two differential inequalities apply. Hence, on
compact subsets of the tube,
\begin{equation}\label{eq:contraction-of-flow}
  \left \lvert X_{ t } x - a \right \rvert + \left \lVert D X_{ t } \left ( x \right ) \right \rVert \leq C
    \mathrm {e}^{-c t}.
\end{equation}
As~\begin{math} X_{t}x = z_{x}( -2t ), \end{math} this says that~\begin{math} |z_{x}( s ) - a|+\|D_{x}z_{x}( s )\| \leq C\mathrm{e}^{cs} \end{math} for~$s\leq0,$ with another~$c>0.$

Finally, let~$K$ be compact and let~$\Omega$ be a domain compactly contained in the tube that contains~$K$ and all arcs~$z_{x},$ $x \in K.$ Then
\begin{equation}\label{eq:strict-distance-inequality}
  \min_{y \in \partial \Omega} \left\{ d \left ( y \right ) + d_{V} \left ( y, x \right ) \right\} \geq 
    d \left ( x \right ) + c, \qquad x \in K.
\end{equation}
Indeed the triangle inequality gives\nobreakspace \begin{math} d(y)+d_V(y,x) \ge d(x). \end{math} Suppose there were equality for some~\begin{math} x \in K \end{math} and\nobreakspace \begin{math} y \in \partial\Omega. \end{math} Joining shortest arcs from\nobreakspace \begin{math} a \end{math} to\nobreakspace \begin{math} y \end{math}
and from~\begin{math} y \end{math} to\nobreakspace \begin{math} x \end{math} would give a shortest arc from\nobreakspace \begin{math} a \end{math} to\nobreakspace \begin{math} x \end{math} through\nobreakspace \begin{math} y. \end{math} By uniqueness it is\nobreakspace \begin{math} z_x \end{math} and lies in the open set\nobreakspace \begin{math} \Omega, \end{math} which does not contain\nobreakspace \begin{math} y. \end{math} So the continuous
function\nobreakspace \begin{math} d\lparen y \rparen + d_{V}\lparen y, x \rparen - d\lparen x \rparen \end{math} is positive on the compact set\nobreakspace \begin{math} \partial\Omega \times K \end{math} and has a positive minimum\nobreakspace \begin{math} c \end{math} there.

\subsection{The magnetic action and the Jacobi equation}\label{sec:proofs}\label{sec:critical-action}
In this subsection we choose the vector potential along the paths, compute the first variation of its line integral and prove
Theorem\nobreakspace \ref{thm:main}. We then express the coefficient\nobreakspace \begin{math} C_{ \gamma } \end{math} by the data of the two wells at a point of\nobreakspace \begin{math} \gamma. \end{math}

\smallskip\noindent\emph{Two representatives of the potential.}
The operator depends on\nobreakspace \begin{math} A \end{math} only up to a gradient, and we choose the gradient according to the purpose. In the Coulomb gauge\nobreakspace \begin{math} \operatorname{div}A = 0 \end{math} the potential solves
an elliptic equation whose right hand side contains only derivatives of\nobreakspace \begin{math} F. \end{math} This gives the modulus of continuity\nobreakspace \eqref{eq:coulomb-gauge} near all arcs, which we need when we average over balls of radius\nobreakspace \begin{math} \sqrt h. \end{math} At a well
this modulus only gives\nobreakspace \begin{math}|A(x)| \le C|x-a|\big(1+\int_{|x-a|}^1\omega(t)\,\mathrm{d}t/t\big),\end{math} and the integral may diverge as\nobreakspace \begin{math}x \to a.\end{math} The radial gauge at a well~\(a\) satisfies~\begin{math} |A(x)| \le C|x-a|. \end{math} This makes the line integral of~$A$ converge
absolutely along every path in~$\gamma+H^1$ close to~$\gamma.$ The two representatives differ near the arcs by the gradient of a~\(C^1\) function that vanishes at both wells. We show below that all quantities entering the results are the same for both.

\smallskip\noindent\emph{The Coulomb gauge.}
Changing an~\(L^\infty_{\mathrm{loc}}\) vector potential on a curve, which is a set of measure zero, may change its line
integral without changing the operator. To define the integral we use continuity of~$F$
in~\eqref{hyp:symmetry-and-regularity} to choose a continuous representative in the Coulomb
gauge, i.e., with vanishing divergence. Let~$\Gamma$ be the radial fundamental solution of~$\Delta,$ so that\nobreakspace \begin{math} \Delta( \Gamma*T ) = T \end{math} for every distribution\nobreakspace \begin{math} T \end{math} of compact support. Its first
derivatives satisfy~\begin{math} |\partial_{k}\Gamma( y )| \leq C|y|^{1 - n}. \end{math} Put
\[
  f \coloneqq \Gamma* \operatorname{div} \left( \chi A \right), \qquad \chi \in C_{c}^{\infty} \left( \mathbb{R}^{n} \right), \quad \chi = 1 \text{ near the arcs}, \quad F \in C^{0} \left( \operatorname{supp} \chi \right).
\]
For~$\chi$ to have the last property we take its support in the region of~\eqref{hyp:symmetry-and-regularity}. Since~\begin{math} f = \sum_{j}\partial_{j}\Gamma*( \chi A_{j} ) \end{math} with~\(\partial_{j}\Gamma \in L^{1}_{\mathrm{loc}}\) and~$\chi A_{j}$ bounded of
compact support, $f$ is continuous. By construction~\(\Delta f = \operatorname{div}( \chi A ).\)

On~\(\left\{ \chi = 1 \right\}^{\circ}\) we have in distributions
\begin{equation*}
  \operatorname{div} \left ( A - \nabla f \right ) = 0, \qquad \Delta \left ( A - \nabla f \right )_{j}
 = \sum_{k} \partial_{k} F_{j k}.
\end{equation*}
The first identity is~\(\operatorname{div}A - \Delta f = 0.\) For the second,
\begin{equation*}
 \Delta A_{j} - \partial_{j}\Delta f = \sum_{k}\partial_{k}^{2}A_{j} - \partial_{j}\sum_{k}\partial_{k}A_{k} = \sum_{k}\partial_{k}( \partial_{k}A_{j} - \partial_{j}A_{k} ) = \sum_{k}\partial_{k}F_{jk}.
\end{equation*}
On the same set~\begin{math} \Delta\sum_{k}\partial_{k}\Gamma*( \chi F_{jk} ) = \sum_{k}\partial_{k}( \chi F_{jk} ) = \sum_{k}\partial_{k}F_{jk}. \end{math} So the~$j$th component of~$A - \nabla f$ and~\begin{math} \sum_{k}\partial_{k}\Gamma*( \chi F_{jk} ) \end{math} solve the same Poisson equation on~\(\{\chi = 1\}^{\circ}.\) Their difference is a harmonic distribution, hence a smooth harmonic function by Weyl's lemma. Thus for some harmonic~$H_{j},$
\begin{equation}\label{eq:coulomb-potential}
  \left ( A - \nabla f \right )_{j} = H_{j} + \sum_{k} \partial_{k} \Gamma* \left ( \chi F_{j k}
    \right ).
\end{equation}
The convolution of~\(\partial_{ k } \Gamma \in L^{ 1 }_{ \mathrm{ loc } }\) with the continuous compactly supported function~$\chi F_{jk}$ is continuous.
Hence~\(\widetilde{A} = A - \nabla f\) has a
continuous representative. In particular~\begin{math} f \end{math} is locally Lipschitz there
as~$\nabla f=A-\widetilde{A}$ is locally bounded. The function~$H_j$ and its derivatives are bounded on compact subsets of~$\{\chi = 1\}^{\circ}.$

\smallskip\noindent\emph{Normalization at the wells.}
To preserve the endpoint phases and make the new potential vanish at the wells, add to~\begin{math} f \end{math} a
harmonic polynomial~$ P $ with $P \left ( a_ \pm \right ) = -f \left ( a_ \pm \right )$ and
\begin{math}\nabla P \left ( a_ \pm \right ) = \widetilde{A} \left ( a_ \pm \right ).\end{math} In orthonormal
coordinates with~$a_ \pm $ on the first axis take
\begin{equation*}
  P \left ( x \right ) = H \left ( x_{ 1 } \right ) - \tfrac{ 1 }{ 2 } x_{ 2 }^{ 2 } H'' \left ( x_{ 1 } \right )+
    \sum_{ j = 2 }^{ n } x_{ j } L_{ j } \left ( x_{ 1 } \right ).
\end{equation*}
If~\begin{math} a_ \pm = ( t_ \pm , 0, \ldots, 0 ), \end{math} then on the first axis~$P = H,$ \(\partial_{1}P = H'\) and~\(\partial_{j}P = L_{j}\) for~$j\geq2.$ So we prescribe
\begin{equation*}
 H( t_ \pm )=-f( a_ \pm ), \qquad H'( t_ \pm ) = \widetilde A_{1}( a_ \pm ), \qquad
 L_{j}( t_ \pm ) = \widetilde A_{j}( a_ \pm )\quad( 2 \leq j \leq n ).
\end{equation*}
These are four conditions on~$H$ and two on each~$L_{j}.$ By Hermite interpolation at the two points~\(t_{-} \neq t_{+}\) they determine a polynomial~$H$ of degree at most
three and affine functions~$L_{j}.$ Thus~\begin{math} H^{( 4 )} = L_{j}''=0 \end{math} and
\begin{equation*}
 \Delta P = \big( H''-\tfrac{1}{2}x_{2}^{2}H^{( 4 )}\big ) - H''+\sum_{j = 2}^{n}x_{j}L_{j}''=0 .
\end{equation*}
Replace~$f$ by~$f + P.$ Then~\(\operatorname{div}( A - \nabla f ) = 0\) still holds near the arcs, and
\begin{equation*}
 f( a_ \pm ) = 0, \qquad( A - \nabla f )( a_ \pm ) = \widetilde A( a_ \pm ) - \nabla P( a_ \pm ) = 0 .
\end{equation*}
Under~\eqref{hyp:symmetry-and-regularity} choose~$\chi$ invariant under~$R$ and replace~$f$ by~\(\tfrac{1}{2}( f + f\circ R ).\) Since~\(R^{*}A = A\) and~\(R^{*}\nabla f = \nabla( f\circ R ),\) we have
\begin{equation*}
 A - \nabla( f\circ R ) = R^{*}( A - \nabla f ).
\end{equation*}
As~$R$ is orthogonal, the right hand side has zero divergence, and as~$R$ exchanges the wells, it vanishes there, and so does~$f\circ R.$ Thus the average keeps the three properties. Now~$A - \nabla f$ is also invariant under~$R^{*},$ because~\(R^{2} = I.\)

The new potential~$A - \nabla f$ still has the form~\eqref{eq:coulomb-potential} near the arcs, with other harmonic functions~$H_{j}.$ Indeed its divergence is zero there, and only this and the definition of~$F$ were used to derive the Poisson equation.
Finally multiply~$f$ by a cutoff that is supported in~\(\left\{ \chi = 1 \right\}^{\circ},\) equal to one near the arcs and, under~\eqref{hyp:symmetry-and-regularity}, invariant under~$R.$ Near the arcs nothing changes. The resulting~$f$ is Lipschitz with compact support.

For the family~$V_{\rho}$ the potential~$A$ does not depend on~$\rho,$ but the wells~\(a_ \pm ( \rho )\) do. So only the polynomial~$P$ and its reflection depend on~$\rho.$ They are determined by the values of the fixed continuous functions~$f, \widetilde A$ at~\(a_ \pm ( \rho )\)
and by the points~\(a_ \pm ( \rho ).\) Hence their coefficients are continuous in~$\rho.$ The new potential converges uniformly near the arcs as~$\rho\to0,$ and all bounds below are uniform for small~$|\rho|.$

The product rule gives
\begin{equation*}
 ( -\mathrm{i}h\nabla - \varepsilon( A - \nabla f ) )( \mathrm{e}^{-\mathrm{i}\varepsilon f / h}u ) = \mathrm{e}^{-\mathrm{i}\varepsilon f / h}( -\mathrm{i}h\nabla - \varepsilon A )u
\end{equation*}
for~\(u \in H^{1}\) of compact support. The gauge transformation
$u \mapsto \exp \left(-\tfrac{\mathrm i \varepsilon f}{h} \right) u$ is therefore unitary on~\(L^{2}\) and preserves the value of the quadratic form, i.e., the form with potential~\(A-\nabla f\) at the image equals the form with potential~$ A $ at~$ u. $ It maps compactly
supported~\begin{math} H^1 \end{math} functions to such functions, since~$ f $ is Lipschitz. These functions belong to both form domains. To see this, mollify such a~$u.$ The mollified functions are in~\(C_{c}^{\infty},\) have supports in a fixed compact set and converge to~$u$ in~$H^{1}.$ As~$A$ and~$V$ are locally bounded,
they converge in the form norm. Both forms are the closures of their restrictions to these functions. So the gauge transformation maps one form domain onto the other, and the two operators are unitarily equivalent.

Two such representatives, obtained for instance from different cutoffs~$\chi,$ are continuous near the arcs and differ by the gradient of a Lipschitz function that vanishes at the wells. This function has a continuous gradient, so it is~$C^{1},$ and by the fundamental theorem of calculus
the line integrals of the two representatives between the wells agree. The integral over a minimizing geodesic converges absolutely since~$A$ is bounded near the arcs and~$\dot\gamma$ decays exponentially. We
write~$A$ again for the new potential. By the derivation of~\eqref{eq:coulomb-potential} it solves the elliptic equation~\begin{math} \Delta A_{j} = \sum_{k}\partial_{k}F_{jk} \end{math} near the arcs. By elliptic
regularity it is analytic where~$F$ is, see Morrey and Nirenberg~\cite{MN} and
H\"ormander~\cite[Theorem~7.5.1]{HorLPDO}.

\smallskip\noindent\emph{Smoothing and oscillation of the potential.}
Let~$\bar{u}$ denote \hypertarget{smoothing}{convolution} with a smooth radial probability
density supported in the ball of radius~$\sqrt{h}$ (a bar on a complex wave function will
denote conjugation). Locally, for~\(0 < r < 1,\) we have
\begin{equation}\label{eq:coulomb-gauge}
  \begin{split}
    \left\lvert A - \bar{A} \right\rvert & \leq C \sqrt{h} s_{h}, \qquad \sup_{y, z \in B \left( x,
      r \right)} \left\lvert A \left( y \right) - A \left( z \right) \right\rvert \leq C r D \left(
      r \right), \\
    D \left( r \right) & = 1 + \int_{r}^{1} \omega \left( t \right) \,\frac{\mathrm{d} t}{t}, \qquad
      r D \left( r \right) \leq C \omega \left( r \right).
  \end{split}
\end{equation}
The first line compares~$A$ with its average and bounds its oscillation on a ball of radius~$r.$ The function~$D( r )$ grows at most logarithmically as~$r\downarrow0,$ and it is bounded if~$\omega$ satisfies the Dini condition.
We prove these estimates for~\(x, y, z\) near the arcs and small~$h.$ By~\eqref{eq:coulomb-potential} the potential is there a sum of harmonic functions and of the terms~\(K*( \chi F_{jk} )\) with~\(K\coloneqq\partial_{k}\Gamma.\)

For the first inequality let~$\bar{K}$ be the average of~$K.$ The average of~\(K*( \chi F_{jk} )\) is~\(\bar{K}*( \chi F_{jk} ).\) If~\(|y|>\sqrt{h},\) then~$K$ is harmonic in~\(B( y, \sqrt{h} ).\) A radial average is an average over spheres about~$y$ of radius less than~$\sqrt{h},$ and on each of them the mean value of~$K$ is~\(K( y ).\) Thus~\(\bar{K}( y ) = K( y ).\) So~$K - \bar{K}$ is supported in the closed ball~\(\{|y| \leq \sqrt{h}\}.\) It is odd since~$K$ is odd and the averaging density is even. For~\(|y| \leq \sqrt{h}\) the average~$\bar{K}( y )$ only involves values of~$K$ in~\(\{|y|\leq2\sqrt{h}\}.\) By Fubini's theorem and~\begin{math} |K( y )| \leq C|y|^{1 - n} \end{math} the~$L^{1}$ norm is at most
\begin{equation*}
 \int_{|y| \leq \sqrt{h}}|K|\,\mathrm{d}y + \int_{|y|\leq2\sqrt{h}}|K|\,\mathrm{d}y \leq C\int_{0}^{2\sqrt{h}}r^{1 - n}r^{n - 1}\,\mathrm{d}r = 2C\sqrt{h} .
\end{equation*}
By oddness~\begin{math} \int(K-\bar K)=0, \end{math} so in the convolution~\begin{math} \int(K-\bar K)(y)\,(\chi F_{jk})(x-y)\,\mathrm{d}y \end{math} we may subtract the constant~\begin{math} F_{jk}( x ). \end{math} As~$\chi=1$ near~$x,$ the contribution to~\(A_{j} - \bar A_{j}\) is bounded by
\begin{equation*}
  \int_{\left \lvert y \right \rvert \leq \sqrt{h}} \left \lvert K \left ( y \right ) - \bar{K} \left ( y
    \right ) \right \rvert \,\left \lvert F_{j k} \left ( x - y \right ) - F_{j k} \left ( x \right )
    \right \rvert \,\mathrm{d} y \leq C \sqrt{h} \omega \left ( \sqrt{h} \right ).
\end{equation*}
Harmonic functions agree with their radial averages and contribute zero. This proves the first inequality with~\(s_{h} = \omega( \sqrt{h} ).\) A smooth gauge change as in \S\ref{sec:periodic-wells} adds a smooth vector field to~$A.$ Its
first order Taylor term averages to zero, so it changes~$A - \bar{A}$ only by~\begin{math} \mathcal{O}( h ) = \mathcal{O}( \sqrt{h}\,s_{h} ), \end{math} because~\(\omega( r ) \geq r.\)

For the oscillation let~\(y, z \in B( x, r ).\) Harmonic functions have bounded gradients on compact sets and contribute~\(\mathcal O(r).\) In~\(K*(\chi F_{jk})\) subtract~$\chi F_{jk}( x )$
from~\( \chi F_{jk}, \) with~$ x $ fixed. By linearity this removes from~$A_j$ the smooth function~$F_{jk}( x )K*\chi,$ whose gradient~\begin{math} F_{jk}( x )K*\nabla\chi \end{math} is uniformly bounded. There remains the convolution
of~$K$ with~\begin{math} G(w)=\chi(w)(F_{jk}(w) - F_{jk}(x)), \end{math} a bounded function of compact support with~\begin{math} |G(w)| \le C\omega(|w-x|) \end{math} for~$|w - x|\leq1.$ We may assume~\(4r<1,\) since otherwise the assertion follows from the boundedness of~\begin{math} A. \end{math} We split the difference
\[
 \int\big(K(y-w) - K(z-w)\big)G(w)\,\mathrm{d}w
\]
at~$ |w-x|=4r. $ For~\begin{math} |w-x|<4r \end{math} both arguments of~$K$ have modulus less than~\(5r,\) and this part is at most
\[ 
 2C\omega(4r)\int_{B(0,5r)}|K|\,\mathrm{d}w \le C'r\omega(4r) \le C''r .
 \]
For~\begin{math}|w-x|\geq4r\end{math} every point~\begin{math}q\end{math} of the segment from~\begin{math} y \end{math} to~\begin{math}z\end{math} satisfies~\begin{math} |q-w| \geq \tfrac{3}{4}|w-x|. \end{math} Indeed~\begin{math}|q - x|<r \le \tfrac{1}{4}|w - x|.\end{math} The second derivatives of~$\Gamma$ satisfy~\begin{math} |\nabla K( q )| \leq C|q|^{-n}. \end{math} As~\(|y - z|<2r,\) the mean value theorem gives
\begin{math} |K( y - w ) - K( z - w )| \leq Cr|w - x|^{-n}. \end{math} In polar coordinates about~$x$ this part is bounded by
\begin{equation*}
 Cr\int_{4r}^{1}\omega( t )t^{-n}t^{n - 1}\,\mathrm{d}t + \mathcal{O}( r ) \leq Cr\int_{r}^{1}\omega( t )\,\frac{\mathrm{d}t}t + \mathcal{O}( r ),
\end{equation*}
where the term~$\mathcal{O}( r )$ comes from~\(|w - x|\geq1.\) The sum of all contributions is at most~\(CrD( r ).\)

Finally, since~$\omega$ is concave with~\(\omega( 0 ) = 0,\) the quotient~\(\omega( t ) / t\) is decreasing. Hence~\begin{math} \omega( t ) / t \leq \omega( r ) / r \end{math} for~$t \geq r,$ and
\begin{equation*}
 rD( r ) \leq r + r\,\frac{\omega( r )}r\int_{r}^{1}\mathrm{d}t\leq2\omega( r ), \qquad 0<r\leq1 .
\end{equation*}
This proves~\eqref{eq:coulomb-gauge}.

\smallskip\noindent\emph{The radial gauge.}
The Coulomb potential need not be Lipschitz at the wells. For the variation of line integrals we need the bound~\begin{math} |A( x )| \leq C|x - a| \end{math} near each well~$a,$ and we obtain it by a further change of gauge.
For the radial gauge at~$a$ compare M\u{a}ntoiu and Purice~\cite[(2.16)]{MP}, whose field
matrix is~$-F.$ Suppose first that~$A$ is smooth. With~\begin{math} ( DA )_{jk} = \partial_{k}A_{j} \end{math} we have
\begin{align*}
 \partial_{t}\big( tA( a + ty )\big )&=A( a + ty ) + t\,DA( a + ty )y, \\
 \nabla_{y}\big( A( a + ty )\cdot y\big )&=A( a + ty ) + t\,DA( a + ty )^{T}y .
\end{align*}
The difference is~\(tF( a + ty )y\) since~\(F = DA - DA^{T}.\) Integration over~$0 \leq t\leq1$ gives
\begin{equation}\label{eq:radial-gauge}
  A^{\mathrm{rad}} \left ( a + y \right ) \coloneqq A \left ( a + y \right ) - \nabla_{y} \int_{0}^{1} A
    \left ( a + t y \right ) \cdot y\, \mathrm{d} t = \int_{0}^{1} t F \left ( a + t y \right )
    y\, \mathrm{d} t.
\end{equation}
For continuous~$A, F$ apply this to approximations~\(A_{\delta}, F_{\delta}\) by convolution. Then~$A_{\delta} \to A$ and~$F_{\delta} \to F$ locally uniformly. Hence the scalar
functions~\begin{math} \int_{0}^{1}A_{\delta}( a + ty )\cdot y\,\mathrm{d}t \end{math} and, by the formula, also their gradients converge locally uniformly. So the limit is~$C^{1}$ and~\eqref{eq:radial-gauge} holds for~$A, F.$ In particular
\begin{equation*}
 |A^{\mathrm{rad}}( a + y )| \leq \tfrac{1}{2}|y|\sup_{0 \leq t\leq1}\|F( a + ty )\| .
\end{equation*}

This construction uses~$A$ and~$F$ only in a ball about~$a$ on which both are continuous. The function
\begin{equation*}
 \phi_{a}( a + y ) = \int_{0}^{1}A( a + ty )\cdot y\,\mathrm{d}t
\end{equation*}
is~$C^{1}$ there and vanishes at~$y = 0,$ i.e., at the well. Let~$\kappa_ \pm$ be smooth cutoffs with supports in small disjoint balls about~$a_ \pm$ and equal to one near~$a_ \pm .$ Put
\begin{equation*}
 \phi = \kappa_{-}\phi_{a_{-}} + \kappa_{+}\phi_{a_{+}}, \qquad A^{\circ} = A - \nabla\phi .
\end{equation*}
Here~$A$ is the Coulomb representative. The new potential~$A^{\circ}$ agrees with the radial one near each well, where~\(\nabla\phi = \nabla\phi_{a_ \pm },\) and with~$A$ outside the two balls. It is continuous near the arcs and has the same field~$F.$
Since~$ \phi $ is~$C^{1}$ with compact support, multiplication by~$\exp( -\mathrm{i}\varepsilon\phi / h )$ is again a unitary equivalence. Line integrals between the wells do not change since~\(\phi(a_ \pm)=0.\)
Under~\eqref{hyp:symmetry-and-regularity} choose the two cutoffs to be exchanged by~$ R. $ Since~$A$ is invariant, $\phi_{a_-}\circ R=\phi_{a_+},$ so~$\phi\circ R=\phi$ and~\begin{math} A^\circ \end{math} is still invariant under~$R^{*}.$

In all calculations with line integrals of varying paths we use the representative~$A^{ \circ }$ and write~$ A $ for it as well. It satisfies
\begin{equation}\label{eq:p1-linear-bound}
 |A(x)|\leq C|x-a_\pm|\qquad\text{near }a_\pm .
\end{equation}
In general~\begin{math} A^\circ \end{math} is not divergence free on the balls where~$\phi\neq0,$ and~\eqref{eq:coulomb-gauge} was not proved for it. Whenever we use~\eqref{eq:coulomb-gauge} or~$\operatorname{div}A = 0,$ the potential is the Coulomb representative.
If the given potential is~$C^{1}$ near the arcs and vanishes at the wells, then it satisfies~\eqref{eq:p1-linear-bound} itself, and the following calculations apply to it without a change of gauge.

\smallskip\noindent\emph{Variation of the line integral.}
Let~\begin{math} z \in \gamma + H^{1}( \mathbb{R};\mathbb{R}^{n} ) \end{math} be close to~$\gamma.$ Near the ends, \eqref{eq:p1-linear-bound} gives~\begin{math} |A( z )| \leq C( |\gamma - a_ \pm |+|z - \gamma| ), \end{math} which is
square integrable by Lemma~\ref{lem:geodesic}. On bounded intervals~$A( z )$ is bounded. Thus~\(A(z) \in L^{2},\) and~\begin{math} \dot {z} \in L^{2}, \end{math} so by Cauchy--Schwarz the
integral~\(L(z)\coloneqq\int_{z}A\cdot\mathrm{d}x=\int_{\mathbb R}A(z)\cdot\dot z\,\mathrm{d}s\) converges absolutely. For small~\(u \in H^1\) and~\begin{math} z_{t} = z + tu \end{math} we claim that
\begin{equation}\label{eq:line-variation}
  L \left ( z + u \right ) - L \left ( z \right ) = -\int_{0}^{1} \left \langle u, F \left ( z_{t} \right )
    \dot{z}_{t} \right \rangle \, \mathrm{d} t, \qquad L' \left ( z \right ) u = -\left \langle u, F
    \left ( z \right ) \dot{z} \right \rangle.
\end{equation}

The proof differentiates in~$t$ and removes the derivative of~$u$ by an integration by parts in~$s.$ Only~$F$ then remains. We begin with a smooth potential and pass to the general case by approximation.

\emph{Smooth~$A$ and compactly supported~$u.$} Since~\(\partial_{t}\dot{z}_{t} = \dot{u},\) the product rule gives
\begin{math} \partial_{t}( A( z_{t} )\cdot\dot{z}_{t} ) = ( DA( z_{t} )u )\cdot\dot{z}_{t} + A( z_{t} )\cdot\dot{u} \end{math} and
\begin{math} \partial_{s}( A( z_{t} )\cdot u ) = ( DA( z_{t} )\dot{z}_{t} )\cdot u + A( z_{t} )\cdot\dot{u}. \end{math} The terms containing~$\dot{u}$ cancel in the difference. As~\begin{math} ( DAu )\cdot\dot{z}_{t} = u\cdot DA^{T}\dot{z}_{t}, \end{math}
\begin{align*}
 &\partial_{t}\big( A( z_{t} )\cdot\dot{z}_{t}\big )
   -\partial_{s}\big( A( z_{t} )\cdot u\big )\\
 &\qquad = ( DA( z_{t} )u )\cdot\dot{z}_{t} - ( DA( z_{t} )\dot{z}_{t} )\cdot u
 =-u\cdot F( z_{t} )\dot{z}_{t}.
\end{align*}
These identities hold for almost every~$s,$ and all terms are integrable over~\begin{math} ( s, t ) \in \mathbb{R} \times [0, 1], \end{math} being products of bounded functions of compact support in~$s$ with~$\dot{z}_{t}$ or~$\dot{u}.$ Integrate over this set. The integral of the first term is~\begin{math} L( z + u ) - L( z ). \end{math} The second term integrates to zero since~\(A( z_{t} )\cdot u\) is absolutely continuous in~$s$ with compact support. This is the first formula in~\eqref{eq:line-variation}.

\emph{Continuous~$A, F.$} Apply the formula to the approximations~\(A_{\delta}, F_{\delta}.\) On the support of~$u$ all paths stay in a compact set, on which the convergence is uniform, and~\(\dot{z}_{t} \in L^{2}.\) So both sides converge. On the left the difference~\(L( z + u ) - L( z )\) is understood as the integral of the difference of the integrands, which vanishes outside the support of~$u.$

\emph{General~\(u \in H^{1}.\)} Let~\begin{math} u_{N}( s ) = \kappa( s / N )u( s ) \end{math} with~\(\kappa \in C_{c}^{\infty},\) \(0 \leq \kappa\leq1\) and~$\kappa = 1$ near zero. Then~$u_{N} \to u$ in~$H^{1},$ since~\begin{math} \dot{u}_{N} = \kappa( \cdot / N )\dot{u} + N^{-1}\dot\kappa( \cdot / N )u. \end{math} On the tails
\begin{equation*}
 |A( z + u_{N} )| \leq C\big( |\gamma - a_ \pm |+|z - \gamma|+|u|\big ) \in L^{2} .
\end{equation*}
Since~$u_{N} \to u$ pointwise, dominated convergence gives~\begin{math} A( z + u_{N} ) \to A( z + u ) \end{math} in~$L^{2}.$ With~\(\dot{u}_{N} \to \dot{u}\) in~$L^{2}$ this shows~\begin{math} L( z + u_{N} ) \to L( z + u ). \end{math} On the right hand side~$F$ is bounded and continuous
near the arcs. By dominated convergence~\begin{math} F( z + tu_{N} )^{T}u_{N} \to F( z + tu )^{T}u \end{math} in~$L^{2}$ for each~$t,$ with norms bounded uniformly in~\(0 \leq t\leq1,\) and~\(\dot{z} + t\dot{u}_{N} \to \dot{z} + t\dot{u}\) in~$L^{2}.$ So the first formula holds for~$u.$

\emph{The derivative.} In the first formula~\(\dot{z}_{t} = \dot{z} + t\dot{u},\) so
\begin{equation*}
 \langle u, F( z_{t} )\dot{z}_{t}\rangle - \langle u, F( z )\dot{z}\rangle = \langle u,( F( z_{t} ) - F( z ) )\dot{z}\rangle + t\langle u, F( z_{t} )\dot{u}\rangle .
\end{equation*}
Here~\begin{math} \|F( z_{t} ) - F( z )\|_{\infty} \leq C\omega( \|u\|_{\infty} ). \end{math} Hence
\begin{align*}
 \big|L( z + u ) - L( z ) + \langle u, F( z )\dot{z}\rangle\big|
 & \leq \int_{0}^{1}\big|\langle u,( F( z_{t} ) - F( z ) )\dot{z}\rangle\big|\,\mathrm{d}t + \int_{0}^{1}t\,\big|\langle u, F( z_{t} )\dot{u}\rangle\big|\,\mathrm{d}t\\
 & \leq C\|u\|_{2}\big( \omega( \|u\|_{\infty} )\|\dot{z}\|_{2} + \|\dot{u}\|_{2}\big ).
\end{align*}
This is~\begin{math} o( \|u\|_{H^{1}} ), \end{math} and it is~\begin{math}\mathcal{O}( \|u\|_{H^{1}}^{2} )\end{math} if~$F$ is Lipschitz.
In particular~$L'(\gamma)u=-\langle u,F(\gamma)\dot\gamma\rangle=\langle g,u\rangle$ with the \hyperlink{lorentz}{Lorentz force}~\(g.\)

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We look for critical points of the action near~$\gamma.$ At~\(\varepsilon = 0\) the second variation is~$ J, $ which has the kernel~$ \mathbb{R}v $ caused by translation in time. We therefore split a displacement
into its component along~\begin{math} v \end{math} and the rest (Lyapunov--Schmidt reduction). The implicit function theorem determines the second part from the first and from~$ \varepsilon. $ The remaining scalar equation holds automatically
by conservation of energy. The expansion of the critical value then follows from stationarity.

\smallskip\noindent\emph{Step 1: conventions.}
The hypotheses of the theorem differ from those of \S\ref{sec:distance-from-one-well}, as~$V$ may have further zeros. Two facts proved there remain valid. First, the
decay~\eqref{eq:decay-along-an-arc} of~\(\gamma - a_ \pm\) and of the first three derivatives of~$\gamma$ holds since its proof uses only the equation~\eqref{eq:geodesic}, the behavior of~$V$ near~$a_ \pm$ and~$V>0$ on the interior of
the arc. Second, Lemma~\ref{lem:coercivity} holds. It uses in addition only that~$\gamma$ minimizes~$I_{V}$ among nearby paths with the same limits, which follows from~\begin{math} I_{V}( z ) \geq \mathcal{L}_{V}( z ) \geq S_{0}. \end{math}

Recall from \S\ref{sec:action-intro} that~\(A( a_ \pm ) = 0.\) As~$A$ is smooth, it satisfies the linear bound~\eqref{eq:p1-linear-bound}. So the formula~\eqref{eq:line-variation} for the variation of the line integral applies to the given analytic potential, and we do not change the gauge in this proof. Write~\(z = \gamma + u\) and set~\( t = \mathrm{i}\varepsilon. \) Then
\begin{equation*}
  \mathcal{A}_{-\mathrm{i} t} \left ( z \right ) = \tfrac{1}{2} \int_{\mathbb{R}} \left ( \dot{z}^2 +
    V \left ( z \right ) \right ) \, \mathrm{d} s + t \int_{\mathbb{R}} A \left ( z \right ) \cdot
    \dot{z}\, \mathrm{d} s.
\end{equation*}
This choice makes all coefficients real for real~\begin{math} t. \end{math} On complex valued functions the products~\begin{math} \dot {z}^{2} = \dot {z}\cdot\dot {z}, \end{math} $A\cdot\dot {z}$ and the pairing~\(\langle u,w\rangle=\int u\cdot w\,\mathrm{d}s\) are bilinear.

\smallskip\noindent\emph{Step 2: the action is holomorphic.}
We show that~\begin{math} ( t, u )\mapsto\mathcal{A}_{-\mathrm{i}t}( \gamma + u ) \end{math} is holomorphic near~$(0,0)$ in~\begin{math} \mathbb{C} \times H^1( \mathbb{R};\mathbb{C}^n ). \end{math} A convergent series of continuous homogeneous polynomials on a Banach space, uniformly
convergent on a ball, defines a holomorphic function. We expand in this way. The closed arc~\(\overline{\gamma( \mathbb R )}\) is compact and~$V,A$ are analytic near it, so there is~$ C\geq1 $ with
\[
 \tfrac1{k!}\big(|D^kV(\gamma(s))|+|D^kA(\gamma(s))|\big)\leq C^{k+1},\qquad k\geq0,\ s\in\mathbb R .
\]
Consider~$V( \gamma + u ) = \sum_{k\geq0}D^{k}V( \gamma )[u, \ldots, u] / k!.$ The terms of order zero and one are integrable as~$V\lparen \gamma\rparen \in L^{1}$ and~$\nabla V(\gamma) \in L^2$ by~\eqref{eq:decay-along-an-arc}. For~$k\geq2$ the~$k$th term satisfies
\begin{equation*}
 \tfrac1{k!}\big\|D^{k}V( \gamma )[u, \ldots, u]\big\|_{L^{1}} \le C^{k + 1}\|u\|_{\infty}^{k - 2}\|u\|_{2}^{2} .
\end{equation*}
For the expansion of~$A\lparen \gamma+u\rparen$ we have~\(A( \gamma ) \in L^{2},\) because~\(A( a_ \pm ) = 0\) and~$A$ is Lipschitz near the arc, and for~$k\geq1$ the~$k$th term has~$L^{2}$ norm at
most~\begin{math} C^{k + 1}\|u\|_{\infty}^{k - 1}\|u\|_{2}. \end{math} Since~\begin{math} \|u\|_{\infty} \leq C'\|u\|_{H^{1}}, \end{math} both series converge uniformly on a small ball of~$H^{1},$ in~$L^{1}$ and~$L^{2}$ respectively. The pairing of~\(A( \gamma + u ) \in L^{2}\)
with~\(\dot\gamma + \dot{u} \in L^{2}\) and the quadratic term~\begin{math} \tfrac{1}{2}\int( \dot\gamma + \dot{u} )^{2}\,\mathrm{d}s \end{math} are continuous polynomials in their arguments. This proves the claim.

\smallskip\noindent\emph{Step 3: the critical point equation.}
The calculation leading to~\eqref{eq:line-variation} uses only the product rule and is valid for the holomorphic extension of~$A.$ Differentiating the action in a direction~\(k \in C_{c}^{\infty}\) gives
\begin{equation*}
 \int_{\mathbb{R}}\big( \dot{z}\cdot\dot{k} + \tfrac{1}{2}\nabla V( z )\cdot k\big )\,\mathrm{d}s - t\langle k, F( z )\dot{z}\rangle .
\end{equation*}
So the critical point equation is
\begin{equation}\label{eq:magnetic-trajectory}
  \mathcal{G} \left ( z, t \right ) \coloneqq - \ddot{z} + \tfrac{1}{2} \nabla V \left ( z \right ) - t F
    \left ( z \right ) \dot{z} = 0.
\end{equation}
Conversely, for every~$k \in H^{1}$ the derivative of the action in the direction~$k$ is~\(\langle\mathcal{G}( z, t ), k\rangle\) if~\(u \in H^{2},\) by density of~\(C_{c}^{\infty}.\)

If~$u \in H^{1}$ is small and solves the equation, then~\(\nabla V( z ) \in L^{2}\) and~\(F( z )\dot{z} \in L^{2}.\) Thus~$\ddot{z} \in L^{2}$ and~\(u \in H^{2}.\) Subtracting~\(\ddot\gamma = \tfrac{1}{2}\nabla V( \gamma )\)
we find~\begin{math} \|\ddot{u}\|_{2} \leq C( \|u\|_{H^{1}}+|t| ). \end{math} So smallness in~$H^{1}$ implies smallness in~$H^{2},$ and we may work in~$H^{2}.$

Expanding as in Step~2 we see that~\(\mathcal{G}( \gamma + u, t )\) is a holomorphic function of~\begin{math} (u,t) \end{math} near zero with values in~$L^2.$ Here~\begin{math} F( \gamma + u ) \end{math} is given by a series that converges in~\begin{math} L^\infty \end{math} and is multiplied
by~$\dot z \in L^2.$ The derivative in~\(z\) at~\((\gamma,0)\) is~\begin{math} -\partial_s^2+\tfrac{1}{2}D^{2}V(\gamma)=J,\end{math} with kernel spanned by~$ v. $

\smallskip\noindent\emph{Step 4: the projected equation.}
Write~$u=av+w,$ \begin{math} w\perp v, \end{math} with~\begin{math} a \in \mathbb{C}. \end{math} With~$\Pi_{\perp}$ the orthogonal projection onto~\(v^\perp,\) first solve
\[
  \Pi_\perp \mathcal G \left(\gamma+a v+w,t \right)=0,\qquad w \in H^2 \cap v^\perp.
\]
The left hand side is a holomorphic function of~\begin{math} (a,w,t) \end{math} with values in~\begin{math} L^2\cap v^\perp \end{math} and vanishes at the origin. Its derivative in~$ w $ at the origin is~\begin{math} J_\perp\colon H^2\cap v^\perp \to L^2\cap v^\perp, \end{math} which is an isomorphism
by the inverse constructed after Lemma~\ref{lem:coercivity}. The analytic implicit function theorem gives a unique small solution~\begin{math} w=w(a,t), \end{math} and it is holomorphic near zero.

\smallskip\noindent\emph{Step 5: the full equation.}
We claim that~$\mathcal G(z,t)=0$ for~\begin{math} z=z(a,t)=\gamma+av+w(a,t). \end{math} By the projected equation~$\mathcal{G} = bv$ with a number~$b \in \mathbb{C}.$ Pair this with~$\dot{z}.$ Since~\(F^{T}=-F\) the magnetic term drops out,
\(F( z )\dot{z}\cdot\dot{z} = 0,\) and
\begin{equation*}
  b \left \langle v, \dot{z} \right \rangle = \left \langle \mathcal{G}, \dot{z} \right \rangle =
    \tfrac{1}{2} \int_{\mathbb{R}} \left ( V \left ( z \right ) - \dot{z}^{2} \right )'\,\mathrm{d} s =
    0, \qquad \left \langle v, \dot{z} \right \rangle = S_{0} + o \left ( 1 \right ).
\end{equation*}
The integral vanishes since~\(V( z ) - \dot{z}^{2}\) is absolutely continuous and tends to zero at~$\pm \infty,$ as~$z \to a_ \pm$ and~$\dot{z}\to0.$ For the second relation recall that~\begin{math} \|v\|^{2} = \int V( \gamma )\,\mathrm{d}s = S_{0} \end{math}
and~$\dot{z} \to v$ in~$L^{2}$ as~\(( a, t )\to0.\) It follows that~$b = 0.$

Conversely, let~\(z = \gamma + u\) be a critical curve with~$u$ small in~$H^{2}.$ Put~\begin{math} a = \langle u, v\rangle / \|v\|^{2}. \end{math} Then~\(w = u - av\) is small, orthogonal to~$v$ and solves the projected equation, so~\(w = w( a, t ).\) The critical curves near~$\gamma$
are therefore exactly the curves~\(z( a, t ).\) The one with~\(\langle u, v\rangle = 0\) is~\(z( 0, t ).\) This proves existence, uniqueness and analyticity of~\begin{math} z_{\varepsilon} = z( 0, \mathrm{i}\varepsilon ). \end{math}

\smallskip\noindent\emph{Step 6: the critical value does not depend on~$a.$}
As~$\partial_{a}z \in H^{2},$ Step~3 gives
\[
 \partial_a\mathcal A_{-\mathrm i t}(z)
=\langle\mathcal G(z,t),\partial_a z\rangle=0.
\]
Hence all critical curves close to~\(\gamma\) have the same action~$S(-\mathrm{i}t),$ which is holomorphic in~$t.$

At fixed~\(z = \gamma\) the derivative of~$\mathcal G$ in~\begin{math} t \end{math}
is the \hyperlink{lorentz}{Lorentz force}
\begin{math} g=-F(\gamma)\dot\gamma. \end{math} Skew symmetry gives
\begin{math} g\cdot v = 0 \end{math} pointwise, so~$g\perp v.$ Differentiate~\begin{math} \mathcal{G}( z( a, t ), t ) = 0 \end{math} at~\begin{math} ( a, t ) = ( 0, 0 ). \end{math} By the chain rule
\begin{equation*}
 J\,\partial_{a}z = J( v + \partial_{a}w ) = 0, \qquad J\,\partial_{t}z + g = J\,\partial_{t}w + g = 0 .
\end{equation*}
Using~$Jv = 0$ and~\(\partial_{a}w, \partial_{t}w\perp v\) we obtain
\begin{equation*}
 J_{\perp}\partial_{a} w = 0, \qquad J_{\perp}\partial_{t} w=-g.
\end{equation*}
Consequently~\begin{math} \partial_{a}w( 0, 0 ) = 0, \end{math} \(\partial_{a} z( 0, 0 ) = v\) and
\begin{equation}\label{eq:p1-first-order-path}
 w( 0, t )=-tu_{g} + \mathcal{O}_{H^{2}}( t^{2} ), \qquad u_{g} = J_{\perp}^{-1}g .
\end{equation}
Suppose that translation is fixed by another analytic condition~\(\ell( z, t ) = 0\) with~\(\ell( \gamma, 0 ) = 0\) that is transverse to~$v,$ i.e., \begin{math} D_{z}\ell( \gamma, 0 )v\neq0. \end{math} The derivative of~\(\ell( z( a, t ), t )\) in~$a$ at the origin is~\(D_{z}\ell( \gamma, 0 )v.\) By
the implicit function theorem the condition determines~\(a = a( t )\) locally, and the action of~\(z( a( t ), t )\) is again~\(S( -\mathrm{i}t ).\) From now on take~$a = 0.$

\smallskip\noindent\emph{Step 7: expansion of the critical value.}
The chain rule for~\begin{math} S( -\mathrm{i}t ) = \mathcal{A}_{-\mathrm{i}t}( z( 0, t ) ) \end{math} gives
\begin{equation*}
 \frac{\mathrm{d}}{\mathrm{d}t}S( -\mathrm{i}t ) = \int_{z( 0, t )}A\cdot\mathrm{d}x + \langle\mathcal{G}( z( 0, t ), t ), \partial_{t}z( 0, t )\rangle .
\end{equation*}
The first term comes from the explicit factor~$t$ in front of the line integral. The second vanishes by stationarity. By~\eqref{eq:line-variation}, whose remainder is quadratic here since~$F$
is Lipschitz, and by~\eqref{eq:p1-first-order-path},
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} t} S \left ( -\mathrm{i} t \right ) = \int_{\gamma + w \left ( 0, t
    \right )} A \cdot \mathrm{d} x = L_{\gamma} - t \left \langle g, J_{\perp}^{-1} g \right \rangle +
    \mathcal{O} \left ( t^{2} \right ), \qquad L_{\gamma} = \int_{\gamma} A \cdot \mathrm{d} x.
\end{equation*}
Integrating
gives~\begin{math} S \left ( -\mathrm{i} t \right ) = S_{0} + t L_{\gamma} - \tfrac{1}{2} t^{2} \left \langle g,
J_{\perp}^{-1} g \right \rangle + \mathcal{O} \left ( t^{3} \right ). \end{math}
Since~\begin{math} t^{2} = ( \mathrm{i}\varepsilon )^{2}=-\varepsilon^{2}, \end{math} the coefficient of~$\varepsilon^{2}$ is~\begin{math} \tfrac{1}{2}\langle g, J_{\perp}^{-1}g\rangle = C_{\gamma} \end{math} as in~\eqref{eq:main-coefficient}.

\smallskip\noindent\emph{Step 8: reality, gauge invariance and the case~$g = 0.$}
The coefficients of~\(\mathcal{G}( \cdot, t )\) are real for real~$t.$ Taking complex conjugates of the equation for~\(w( 0, t )\) shows that~\(\overline{w( 0, t )}\) solves the equation with parameter~$\bar{t}.$ By uniqueness~\begin{math} \overline{w( 0, t )} = w( 0, \bar{t} ). \end{math} So~\(S( -\mathrm{i}t )\) is real for
real~$t,$ and its Taylor coefficients~$\sigma_{m}$ in~\begin{math} S( -\mathrm{i}t ) = \sum_{m}\sigma_{m}t^{m} \end{math} are real. Inserting~$t = \mathrm{i}\varepsilon$ gives the asserted form with~\begin{math} C_{2j} = ( -1 )^{j}\sigma_{2j} \end{math} and~\begin{math} \Phi_{2j + 1} = ( -1 )^{ j }\sigma_{2j + 1}. \end{math}

Let~\begin{math} f \end{math} be a function, analytic near the arc, such that~\begin{math} A + \nabla f \end{math} also vanishes at the wells. This change of~\begin{math} A \end{math} leaves~\begin{math} F \end{math} and the equation~$\mathcal G = 0$ unchanged. It
adds~$t\int_{\mathbb R}\frac{\mathrm d}{\mathrm{d}s}f(z)\,\mathrm{d}s=t(f(a_+) - f(a_-))$ to the action of every curve. Only the coefficient of order one changes.

If~$g=0,$ then~\begin{math} \mathcal G(\gamma,t)=-\ddot\gamma+\tfrac{1}{2}\nabla V(\gamma)+tg=0 \end{math} for all~$t.$ By uniqueness~\(w( 0, t )\equiv0,\) i.e., \(z_{\varepsilon} = \gamma,\) and the action of~$\gamma$ is~\(S_{0} + tL_{\gamma}\) exactly. The statement on the number of
inversions is Proposition~\ref{prop:all-order-recursion}.
\end{proof}

Stationarity also explains why an approximation to the path through order~$j$ suffices for
the action through order~\(2 j + 1.\) Write \(\left [ t^{m} \right ]\) for the Taylor coefficient
of degree~$m$ at zero.
\begin{proposition}\label{prop:all-order-recursion}
Write \begin{math} w \left ( 0, t \right ) = \sum_{m \geq 1} t^{m} u_{m}, \end{math}
\begin{math} U_{j} \coloneqq \sum_{m = 1}^{j} t^{m} u_{m} \end{math} and~\(U_{0} = 0.\) Then
\begin{equation*}
  u_{m} = -J_{\perp}^{-1} \Pi_{\perp} \left [ t^{m} \right ] \mathcal {G} \left ( \gamma + U_{m - 1}, t
    \right ), \qquad S \left ( -\mathrm {i} t \right ) = \mathcal {A}_{-\mathrm {i} t} \left ( \gamma +
    U_{j} \right ) + \mathcal {O} \left ( t^{2 j + 2} \right ).
\end{equation*}
In particular~$j$ inversions determine the action through degree~\(2 j + 1.\)
\end{proposition}
\begin{proof}
We compare coefficients in the equation for~\begin{math} z( 0, t ) = \gamma + w( 0, t ), \end{math} and then use that the action is stationary there, so that an error in the path enters quadratically.

\smallskip\noindent\emph{Step 1: the recursion.}
Write~\begin{math} w( 0, t ) = U_{m - 1} + t^{m}u_{m} + \mathcal{O}_{H^{2}}( t^{m + 1} ). \end{math} The derivative of~\begin{math} \mathcal{G} \end{math} in~$ z $ at~$(\gamma+U_{m-1},t)$ is~\begin{math} J + \mathcal {O}( t ), \end{math} since it equals~\begin{math} J \end{math} at~$(\gamma,0)$ and~\begin{math} U_{m - 1} = \mathcal{O}( t ). \end{math} Taylor's formula gives
\[
 0=\mathcal G(\gamma+w(0,t),t)=\mathcal G(\gamma+U_{m-1},t)+t^{m}Ju_m+\mathcal O_{L^2}(t^{m+1}).
\]
The coefficient of~\(t^m\) in~\eqref{eq:magnetic-trajectory} therefore reads
\begin{math} 0 = J u_{m} + \left [ t^{m} \right ] \mathcal{G} \left ( \gamma + U_{m - 1}, t \right ). \end{math} Since~\(u_{m}\perp v,\) applying~\(\Pi_\perp\) and~\begin{math} J_{\perp}^{-1} \end{math}
gives the recursion.

\smallskip\noindent\emph{Step 2: the action.}
Put~\begin{math} z = \gamma + w( 0, t ). \end{math} Then~\begin{math} \gamma+U_j=z+k \end{math} with
\begin{math} k=-t^{j + 1} u_{j + 1} + \mathcal{O}_{H^{2}} \mleft ( t^{j + 2} \mright ). \end{math} By stationarity~$\mathcal{A}_{-\mathrm{i}t}'\lparen z\rparen =0.$ The second derivative is~\begin{math} \mathcal A_{-\mathrm{i}t}''( z ) = J + \mathcal O( t ) \end{math} as a form
on~\(H^1,\) and the third derivatives are bounded near~\(\gamma.\) Taylor's formula at~$ z $ with increment~\(k\) gives
\begin{equation*}
 \mathcal{A}_{-\mathrm{i}t}( z + k ) - \mathcal{A}_{-\mathrm{i}t}( z ) = \tfrac{1}{2}\mathcal{A}_{-\mathrm{i}t}''( z )[k, k] + \mathcal{O}( \|k\|_{H^1}^3 ).
\end{equation*}
Since~\begin{math} \|k\|_{H^{ 1 }}^{ 3 } = \mathcal{O}( t^{3j + 3} ) \end{math} and~$3j+3\geq2j+3,$ this is
\begin{equation*}
  \mathcal{A}_{-\mathrm{i} t} \left(\gamma+U_{j} \right) - S \left(-\mathrm{i} t \right)=
    \tfrac{1}{2} t^{2 j+2} Q \left(u_{j+1} \right)+\mathcal{O} \left(t^{2 j+3} \right).
\end{equation*}
In particular the difference is~$\mathcal {O}( t^{2j + 2} ).$ The path~$U_j$ requires the~$ j $ inversions that produce~\(u_1,\ldots,u_j,\) and it determines the action through degree~$2j + 1.$

\smallskip\noindent\emph{Step 3: only the linear coefficient involves~$A$ itself.}
Apply~\eqref{eq:line-variation} with~$z=\gamma$ and~$u = U_{j}.$ For the truncated displacement~\(U_j\) one has
\begin{equation*}
  \int_{\gamma + U_{j}} A \cdot \mathrm{d} x - L_{\gamma} = -\int_{0}^{1} \left \langle U_{j}, F
    \left ( \gamma + s U_{j} \right ) \left ( \dot{\gamma} + s \dot{U}_{j} \right ) \right \rangle
    \,\mathrm{d} s.
\end{equation*}
The right hand side contains only~$ F $ and is~$\mathcal O \left(t \right).$ The equation~\eqref{eq:magnetic-trajectory} that determines the fields~\(u_m\) also contains only~$ V $ and~$F.$ The action~\eqref{eq:action} multiplies the
line integral by another factor~$t.$ Consequently~$A$ enters only through the term~$tL_\gamma,$ and all coefficients of order at least two are determined by the derivatives of~\(V\) and~\begin{math} F \end{math} along~$ \gamma. $
\end{proof}

\smallskip\noindent\emph{Varying the common endpoint of two arcs.}
We next compare the action on the whole path with the three terms in the Gaussian calculation
on a transverse disc in \S\ref{sec:why-gaussian}. Fix~$s \in \mathbb {R}$
and~$x=\gamma \left(s \right),$ and consider the two arcs from the wells to~$x.$ By Step~1 of \S\ref{sec:distance-from-one-well} they are
\[
 z^{-}_{x}( r ) = \gamma( s + r ), \qquad z^{+}_{x}( r ) = \gamma( s - r ), \qquad r\leq0 .
\]
Varying the common endpoint of the two arcs in direction~\(y\) gives the field
\[
 (Ky)(s+r)=D_{x}z_x^-(r)y,\qquad (Ky)(s-r)=D_{x}z_x^+(r)y,\qquad r\leq0 .
\]
By~\eqref{eq:p1-derivative-of-arc} each of the two functions of~\(r\) is in~$H^{2}( \mathbb{R}_{-} ),$ equals~\begin{math} y \end{math} at~\begin{math} r=0 \end{math} and solves the Jacobi equation along its arc. The substitutions~\begin{math} r=s'-s \end{math} and~\begin{math} r = s - s' \end{math} turn this equation into~\(Ju=0\) for~$ s'<s $ and~\begin{math} s'>s, \end{math} since
the second derivative does not change under reversal of time. The two pieces agree at~$s,$ so~$ Ky $ is continuous and lies in~\(H^{1}(\mathbb{R}).\) Thus~$K y$ is the unique continuous, piecewise Jacobi field in~\(H^{1}\)
solving~$J \left ( K y \right ) = 0$ on either side of~\(s\)
with~$\left(K y \right) \left(s \right)=y.$ The operator~\(K\) depends on~$ s. $

For the uniqueness let~\begin{math} u \end{math} be the difference of two such fields. Then~\begin{math} u( s ) = 0. \end{math} Integration by parts on each side of~\begin{math} s \end{math} gives
\[
 Q(u)=\int_{-\infty}^{s}u\cdot Ju\,\mathrm{d}s'+\int_s^\infty u\cdot Ju\,\mathrm{d}s'=0,
\]
as the boundary terms contain~\(u( s ) = 0.\) Lemma~\ref{lem:coercivity} with~\(s_{0} = s\) shows that~$u = 0.$

The arcs from the two wells have opposite terminal velocities. By~\eqref{eq:gradient-of-distance}
\begin{math} \nabla d_{-} \left ( x \right ) = \dot{z}_{x}^{-}( 0 ) = v \left ( s \right ) \end{math}
and~\begin{math} \nabla d_{+} \left ( x \right ) = \dot{z}_{x}^{+}( 0 ) = -v \left ( s \right ). \end{math}
Write~\begin{math} H_{s} \coloneqq D^{2} \left ( d_{-} + d_{+} \right ) \left ( x \right ) \end{math} and
differentiate~\eqref{eq:gradient-of-distance} on each side in the direction~$y.$ This gives~\begin{math} D^{2}d_{-}( x )y = ( Ky )'( s- ) \end{math} and, because of the reversed time, \begin{math} D^{2}d_{+}( x )y=-( Ky )'( s+ ). \end{math} The sum is the first of the relations
\begin{equation*}
  \left ( K y \right )' \left ( s - \right ) - \left ( K y \right )' \left ( s + \right ) = H_{s} y, \qquad
    J \left ( K y \right ) = \left ( H_{s} y \right ) \delta_{s},
\end{equation*}
where~$\delta_{s}$ is unit mass at~$s.$ To prove the second relation let~$u \in H^{1}$ and integrate by parts in~\(Q( u, Ky )\) on either side of~$s.$ The integrals over the two half-lines vanish by the Jacobi equation, and the boundary terms give
\begin{equation*}
 Q( u, Ky ) = u( s )\cdot( Ky )'( s- ) - u( s )\cdot( Ky )'( s+ ).
\end{equation*}
With the first relation we obtain
for the form~\eqref{eq:jacobi-form}
\begin{equation}\label{eq:p1-Q-with-K}
 Q( u, Ky ) = u( s )\cdot H_{s}y, \qquad u \in H^{1} .
\end{equation}
For~\(u \in C_{c}^{\infty}\) this is the second relation in the sense of distributions.

Let~$u \in H^{1}$ and take~\(y = u \left ( s \right ).\) The difference $u - K y$ vanishes at~$s,$
so~\begin{math} Q \left ( u - K y, K y \right ) = 0 \end{math} by~\eqref{eq:p1-Q-with-K}. Hence~\begin{math} Q( u ) = Q\big( ( u - Ky ) + Ky\big ) = Q( u - Ky ) + Q( Ky ). \end{math} By~\eqref{eq:p1-Q-with-K} with~$u$ replaced by~$Ky$ we have~\begin{math} Q( Ky ) = y\cdot H_{s}y, \end{math} and we get
\begin{equation}\label{eq:second-variation-on-section}
  Q \left ( u \right ) = Q \left ( u - K u \left ( s \right ) \right ) + u \left ( s \right ) \cdot H_{s} u
    \left ( s \right ), \qquad u \in H^{1}.
\end{equation}
Taking~$u = K y$ gives~\begin{math} y\cdot H_{s}y = Q( Ky )\geq0, \end{math} i.e., \(H_{s} \geq 0.\)

We also have~\(\ker J = K \left ( \ker H_{s} \right ).\) If~\(H_{s}y = 0,\) the jump formula gives~\(J( Ky ) = 0\) on the whole line. Conversely let~$u \in \ker J.$ Then~\(Q( u ) = 0,\) and both terms in~\eqref{eq:second-variation-on-section} are
nonnegative, so both vanish. By Lemma~\ref{lem:coercivity}, \(u = Ku( s ).\) Moreover~\begin{math} u( s )\cdot H_{s}u( s ) = 0 \end{math} with~\(H_{s}\geq0\) implies~\(H_{s}u( s ) = 0.\) In particular
\(\ker H_{s} = \mathbb{R} v \left ( s \right )\) under~\eqref{eq:nondegenerate}. Indeed~$v$ is a Jacobi field on the whole line, so~\(v = K( v( s ) )\) by uniqueness, and~$K$ is injective since~\(( Ky )( s ) = y.\)

\smallskip\noindent\emph{The first two terms of the magnetic phase.}
We now identify the two phase corrections of \S\ref{sec:why-gaussian}. On either tube recall
the minimizing arc~$z_{x}$ from the well to~$x$ and the \hyperlink{flow}{backward
flow}~\begin{math} X_{t} x = z_{x} \left ( -2 t \right ). \end{math} The change of variable~\(s' = -2 t\) absorbs the
factor~$1 / 2$ in~$q.$ Put
\begin{equation}\label{eq:phase-and-transport}
  \theta \left ( x \right ) \coloneqq \int_{-\infty}^{0} A \left ( z_{x} \right ) \cdot
    \dot{z}_{x}\,\mathrm{d} s', \qquad B \coloneqq A - \nabla \theta, \qquad q \left ( x \right )
    \coloneqq \int_{0}^{\infty} \left \lvert B \left ( X_{t} x \right ) \right \rvert^{2}\,\mathrm{d} t.
\end{equation}
The first integral converges since~$A$ is bounded near the arcs and~\begin{math} |\dot{z}_{x}( s' )| \leq C\mathrm{e}^{cs'}. \end{math} To compute~$\nabla\theta$ let~\begin{math} Y( s' ) = D_{x}z_{x}( s' ). \end{math} By~\eqref{eq:contraction-of-flow}, uniformly for~$x$ in compact subsets of the tube,
\begin{equation}\label{eq:p1-arc-derivative-decay}
 |z_{x}( s' ) - a|+|\dot{z}_{x}( s' )|+\|Y( s' )\| \leq C\mathrm{e}^{cs'}, \qquad s'\leq0 .
\end{equation}
We also need a relation between~$\dot{z}_{x}$ and~$Y.$
Differentiating~\begin{math} z_{z_{x} \left ( r \right )} \left ( s' \right ) = z_{x} \left ( s' + r \right ) \end{math}
at~$r = 0$ gives, with~\begin{math} \dot{z}_{x}( 0 ) = p( x ), \end{math}
\begin{equation*}
 \dot{z}_{x} \left ( s' \right ) = Y \left ( s' \right ) p \left ( x \right ).
\end{equation*}

Let first~$A$ be smooth and vary~$x$ in the direction~$b.$ The arc varies by~\(w = Yb,\) and the calculation before~\eqref{eq:line-variation} gives
\begin{equation*}
 D\theta( x )b = \int_{-\infty}^{0}\big( \partial_{s'}( A( z_{x} )\cdot w ) - w\cdot F( z_{x} )\dot{z}_{x}\big )\,\mathrm{d}s'
 =A( x )\cdot b - \int_{-\infty}^{0}Yb\cdot F( z_{x} )\dot{z}_{x}\,\mathrm{d}s' .
\end{equation*}
The endpoint moves, so there is a boundary term at~\(s'=0.\) The one at~$-\infty$ vanishes by~\eqref{eq:p1-arc-derivative-decay}. We may differentiate under the integral for the following reason. By~\(\dot{z}_{x} = p( z_{x} )\) we have~\(\dot{Y} = Dp( z_{x} )Y,\) so~\begin{math} \|\dot{Y}( s' )\| \leq C\mathrm{e}^{cs'}. \end{math} The derivative of the integrand~\(A( z_{x} )\cdot\dot{z}_{x}\) in the direction~$b$ is~\begin{math} ( DA( z_{x} )Yb )\cdot\dot{z}_{x} + A( z_{x} )\cdot\dot{Y}b \end{math} and is bounded by~\(C\mathrm{e}^{cs'}\) uniformly for~$x$ in compact sets. Thus
\begin{equation*}
  \nabla \theta \left ( x \right ) = A \left ( x \right ) - \int_{-\infty}^{0} Y \left ( s' \right )^{T} F
    \left ( z_{x} \left ( s' \right ) \right ) \dot{z}_{x} \left ( s' \right ) \,\mathrm{d} s'.
\end{equation*}
For continuous~\begin{math} A,F \end{math} use smooth approximations~$A_\delta,F_\delta$ by
convolution. The corresponding functions~\(\theta_\delta\) and, by the formula, their gradients converge locally uniformly. Indeed~$ A_{\delta} $ and~$F_{ \delta }$ converge uniformly on the compact set covered by the arcs and
the exponential bounds~\eqref{eq:p1-arc-derivative-decay} control the integrals. So~$ \theta $ is~\(C^1\) and the formula holds for~$ A, F. $ Substituting~$\dot z_x=Yp(x)$ we obtain
\begin{equation}\label{eq:skew-symmetry}
  B \mleft( x \mright ) = \mathsf{R} \mleft( x \mright ) p \mleft( x \mright ), \qquad \mathsf{R} \mleft( x
    \mright ) \coloneqq \int_{-\infty}^{0} Y^{T} F \mleft( z_{x} \mright ) Y\,\mathrm{d} s', \qquad
    \mathsf{R}^{T} = -\mathsf{R}.
\end{equation}
The skew symmetry follows from~\(F^{T}=-F.\) By~\eqref{eq:p1-arc-derivative-decay} $\mathsf R$ is bounded, and~\begin{math} |p|=\sqrt{V} \leq C|x - a|. \end{math}
In particular \begin{math} \mleft\lvert B \mright\rvert \leq C \mleft\lvert x - a \mright\rvert. \end{math} Since~\begin{math} |X_{t}x - a| \leq C\mathrm{e}^{-ct}, \end{math} the integral defining~$q$ is
finite. By skew symmetry we also have
\begin{equation}\label{eq:p1-B-orthogonal}
 B\cdot p = ( \mathsf Rp )\cdot p = 0 .
\end{equation}

These functions do not depend on which of the two representatives of the potential we use. By~\eqref{eq:skew-symmetry} $\mathsf R$ contains only~$F,$ so~$B$ and~$q$ are the same for both. Let~$A$ be replaced by~\(A - \nabla\phi,\) where~$\phi$ is~$C^{1}$ and vanishes at the wells. Then~$\theta( x )$ is replaced by
\begin{equation}\label{eq:p1-theta-gauge}
 \theta( x ) - \int_{-\infty}^{0}\frac{\mathrm{d}}{\mathrm{d}s'}\phi( z_{x}( s' ) )\,\mathrm{d}s'=\theta( x ) - \phi( x ).
\end{equation}
The function~$\phi$ is the same for the two wells and cancels in the difference~\(\theta_{-}-\theta_{+}\) used below. So we may compute with the representative satisfying~\eqref{eq:p1-linear-bound} and use the results for~$B,$ $q$ and this difference also in the Coulomb gauge.

Denote the functions of the two wells by~$\theta_ \pm,q_ \pm$ and put~\begin{math} \Theta \coloneqq \theta_- - \theta_+. \end{math} At~\begin{math} x=\gamma(s) \end{math} the arc~\(z^+_x\) runs along~\(\gamma\) in the opposite direction. So~$\theta_-(x)$ is the line integral over~$\gamma|_{(-\infty,s]}$
and~$-\theta_+(x)$ the one over~$\gamma|_{[s,\infty)}.$ In the gradients the endpoint terms~\(A(x)\) cancel. The derivatives of~\begin{math} z_x^ \pm \end{math} in the direction~\begin{math} y \end{math} are the restrictions of~\(Ky\) to the two half-lines, and~\begin{math} \dot z^+_x(r)=-v(s-r). \end{math} So
\begin{equation*}
 \nabla\theta_{-}( x )\cdot y = A( x )\cdot y - \int_{-\infty}^{s}Ky\cdot F( \gamma )v\,\mathrm{d}s', \qquad
 \nabla\theta_{+}( x )\cdot y = A( x )\cdot y + \int_{s}^{\infty} Ky\cdot F( \gamma )v\,\mathrm{d}s' .
\end{equation*}
As~\(g=-F( \gamma )v,\) subtraction gives
\begin{equation*}
  \Theta \mleft( \gamma \mleft( s \mright ) \mright ) = \int_{\gamma} A \cdot \mathrm{d} x = L_{\gamma},
    \qquad \nabla \Theta \mleft( \gamma \mleft( s \mright ) \mright ) \cdot y = \mleft\langle g, K y
    \mright\rangle.
\end{equation*}

\begin{lemma}\label{fr:lem:coefficient}
Suppose~\eqref{eq:nondegenerate} holds and put~\(u_{g} \coloneqq J_{\perp}^{-1} g.\)
At~\(x = \gamma \mleft( s \mright )\) we have
\begin{math} H_{s} u_{g} \mleft( s \mright ) = \nabla \Theta \mleft( x \mright ) \end{math} and
\begin{equation}\label{eq:matching-formula}
  C_{\gamma} = q_{-} \mleft( x \mright ) + q_{+} \mleft( x \mright ) + \tfrac{1}{2} \nabla \Theta \mleft( x
    \mright ) \cdot H_{s}^{-1} \nabla \Theta \mleft( x \mright ),
\end{equation}
where~\(H_{s}^{-1}\) acts on~\(v \mleft( s \mright )^{\perp}.\)
\end{lemma}
\begin{proof}
We decompose~$u_{g}$ at the time~$s$ into the field~\(K( u_{g}( s ) ),\) which moves the common endpoint, and a part~$w$ that vanishes at~$s.$ The first part gives the last term in~\eqref{eq:matching-formula}. For the second part we
complete the square in the action of each arc and find that~$Q( w )$ is the integral of~\(|B|^{2}\) over the two arcs, i.e., \(2q_{-}+2q_{+}.\)

\smallskip\noindent\emph{Step 1: the endpoint.}
Since~\(J u_{g} = g,\) we have~\begin{math} Q( u_{g}, w ) = \langle g, w\rangle \end{math} for all~\(w \in H^{1}.\) Testing against the piecewise Jacobi
field~$K y$ and using~\eqref{eq:p1-Q-with-K} gives
\begin{equation*}
  y \cdot H_{s} u_{g} \mleft( s \mright ) = Q \mleft( u_{g}, K y \mright ) = \mleft\langle g, K y
    \mright\rangle = y \cdot \nabla \Theta \mleft( x \mright ).
\end{equation*}
As~$y$ is arbitrary, \begin{math} H_{s}u_{g}( s ) = \nabla\Theta( x ). \end{math} This vector lies in the range of the symmetric matrix~$H_{s},$ which is~\begin{math} ( \ker H_{s} )^{\perp} = v( s )^{\perp}. \end{math}
Thus~\begin{math} u_{g} \mleft( s \mright ) = H_{s}^{-1} \nabla \Theta \mleft( x \mright ) \end{math}
modulo~\(\mathbb{R} v \mleft( s \mright ) = \ker H_{s},\) and
\begin{equation*}
 u_{g}( s )\cdot H_{s}u_{g}( s ) = \nabla\Theta( x )\cdot H_{s}^{-1}\nabla\Theta( x ).
\end{equation*}
Subtract the variation of the endpoint
by putting~\begin{math} w = u_{g} - K \mleft( u_{g} \mleft( s \mright ) \mright ). \end{math}
Then~\(w \mleft( s \mright ) = 0.\) By~\eqref{eq:main-coefficient}, \begin{math} 2C_{\gamma} = \langle g, u_{g}\rangle = Q( u_{g} ), \end{math} and~\eqref{eq:second-variation-on-section} gives
\begin{equation*}
  2 C_{\gamma} = Q \mleft( u_{g} \mright ) = Q \mleft( w \mright ) + \nabla \Theta \mleft( x \mright ) \cdot
    H_{s}^{-1} \nabla \Theta \mleft( x \mright ).
\end{equation*}

It remains to compute~\(Q \mleft( w \mright )\) with the endpoint fixed.

\smallskip\noindent\emph{Step 2: completing the square on one arc.}
Parametrize each
arc~\(z = z_{x}\) from its well to~$x$ on~\(( -\infty, 0].\) On either arc
put~\begin{math} \mathcal{D} u = \dot{u} - D p \left ( z \right ) u, \end{math} where~$p = \nabla d.$
Let~\begin{math} u \in H^{1}( \mathbb{R}_{-};\mathbb{R}^{n} ) \end{math} with~\(u \left ( 0 \right ) = 0\) and set~\(\sigma = z + t u\) for small~$|t|.$ This path runs in the tube from the well to~$x.$ Take the representative of~$A$ that is radial near the wells, for which~\eqref{eq:p1-linear-bound} holds. By the remark after~\eqref{eq:p1-B-orthogonal} this changes neither~$B$ nor~$q$ nor~$\Theta.$ The line integral~\begin{math} L( \sigma ) = \int_{-\infty}^{0}A( \sigma )\cdot\dot\sigma\,\mathrm{d}r \end{math} then converges absolutely.
The functions~$d$ and~$\theta$ are~$C^{1}$ and vanish at the well, so
\begin{equation*}
 d( x ) = \int_{-\infty}^{0}p( \sigma )\cdot\dot\sigma\,\mathrm{d}r, \qquad \theta( x ) = \int_{-\infty}^{0}\nabla\theta( \sigma )\cdot\dot\sigma\,\mathrm{d}r .
\end{equation*}
Subtract these from the action and from the line integral. Since~\(\left \lvert p \right \rvert^{2} = V\) and~$B \cdot p = 0$
by~\eqref{eq:p1-B-orthogonal}, we obtain
\begin{align*}
  I_{V} \left ( \sigma \right ) - d \left ( x \right ) & = \tfrac{1}{2} \left \lVert \dot{\sigma} - p
    \left ( \sigma \right ) \right\rVert_{2}^{2} = \tfrac{1}{2} t^{2} \left \lVert \mathcal{D} u
    \right\rVert_{2}^{2} + o \left ( t^{2} \right ), \\
  L \left ( \sigma \right ) - \theta \left ( x \right ) & = \left \langle B \left ( \sigma \right ),
    \dot{\sigma} - p \left ( \sigma \right ) \right \rangle = t \left \langle B \left ( z \right ),
    \mathcal{D} u \right \rangle + o \left ( t \right ).
\end{align*}
For the first equality in the first line expand the square. For the first equality in the second line use~\(A - \nabla\theta = B\) and subtract~\(B( \sigma )\cdot p( \sigma ) = 0.\)

For the expansions we use~\(\dot{z} = p \left ( z \right ).\) This gives
\begin{equation*}
 \dot\sigma - p( \sigma ) = t\,\mathcal{D}u - \big[p( z + tu ) - p( z ) - tDp( z )u\big].
\end{equation*}
The bracket is~\begin{math} t\int_{0}^{1}[Dp( z + \tau tu ) - Dp( z )]u\,\mathrm{d}\tau. \end{math} Its~$L^{2}$ norm is~$o( t )$ since~$D p$ is uniformly continuous near the arc and~\(\|tu\|_{\infty}\to0.\) This proves the first expansion.
For the second it remains to see that~\begin{math} B \left ( \sigma \right ) \to B \left ( z \right ) \end{math} in~$L^{2}.$ This follows by dominated convergence,
since~$B$ is continuous and~\begin{math} \left \lvert B \left ( \sigma \right ) \right \rvert \leq C \left ( \left \lvert z - a
\right \rvert + \left \lvert u \right \rvert \right ) \end{math}
for~\(|t|\leq1.\)

\smallskip\noindent\emph{Step 3: two consequences.}
Write~$Q_ \pm$ for the restrictions of the form~$Q$ to the two arcs in the variable~$r\leq0.$ The arc~$z$ solves~\(\ddot{z} = \tfrac{1}{2}\nabla V( z )\) and~\(u( 0 ) = 0,\) so the first variation of~$I_{V}$ at~$z$ in the direction~$u$ vanishes. Taylor's formula
gives~\begin{math} I_{V}( \sigma ) = d( x ) + \tfrac{1}{2}t^{2}Q_ \pm ( u ) + o( t^{2} ). \end{math} Comparison with Step~2 yields~\begin{math} Q_ \pm ( u ) = \|\mathcal{D}u\|_{2}^{2}, \end{math} and by polarization
\[
 Q_\pm(u_1,u_2)=\langle\mathcal Du_1,\mathcal Du_2\rangle\qquad\text{if }u_1(0)=u_2(0)=0 .
\]
The formula~\eqref{eq:line-variation} also holds for~$L$ on~\(( -\infty, 0]\) and variations with~\(u( 0 ) = 0,\) since the boundary term~\(A( z_{t} )\cdot u\) in its proof vanishes at~$r = 0.$ As~\(L( z ) = \theta( x ),\) the second expansion gives
\begin{equation*}
 -\langle u, F( z )\dot{z}\rangle = L'( z )u = \langle B( z ), \mathcal{D}u\rangle .
\end{equation*}

Let~\begin{math} w_{-}( r ) = w( s + r ) \end{math} and~\begin{math} w_{+}( r ) = w( s - r ) \end{math} be the
corresponding restrictions of~$w.$ Away from the time~$s$ we have~\(Jw = g,\) because~\(J( Ky ) = 0\) there. On the left arc~\begin{math} g( s + r )=-F( z^{-}_{x} )\dot{z}^{-}_{x}. \end{math} On the right arc~\begin{math} \dot{z}^{+}_{x}( r )=-v( s - r ), \end{math} so~\begin{math} g( s - r )=+F( z^{+}_{x} )\dot{z}^{+}_{x}. \end{math} Integrating by parts
and using~\(u( 0 ) = 0,\) we obtain~\begin{math} Q_ \pm ( w_ \pm , u ) = \pm \langle F( z )\dot{z}, u\rangle, \end{math} and with the preceding identity
\begin{equation*}
  \left \langle \mathcal{D} w_ \pm , \mathcal{D} u \right \rangle = Q_ \pm \left ( w_ \pm , u \right )
    = \mp \left \langle B \left ( z \right ), \mathcal{D} u \right \rangle.
\end{equation*}
The right arc has the minus sign because its orientation was reversed.

\smallskip\noindent\emph{Step 4: \(\mathcal{D}w_ \pm = \mp B( z ).\)}
It suffices to show that~$\mathcal{D} u$ can be any smooth function~$f$ with compact support in~\(( -\infty, 0 ),\) since these functions are dense in~$L^{2}.$ Given~$f,$
solve the linear equation~\begin{math} \dot{u} = D p \left ( z \right ) u + f \end{math} backwards from~\(u \left ( 0 \right ) = 0.\) We must check that~\(u \in H^{1}.\) There is~\(r_{*}<0\) such that~\(f( r ) = 0\) and~\(D p \left ( z( r ) \right ) \geq c I\) for~\(r \leq r_{*},\)
since~\(z( r ) \to a\) and \begin{math} D p \left ( a \right ) = M_{a} > 0. \end{math}
Thus~\begin{math} \frac{\mathrm{d}}{\mathrm{d} r} \left \lvert u \right \rvert^{2} = 2u\cdot Dp( z )u \geq 2 c \left \lvert u
\right \rvert^{2} \end{math}
there, and~\begin{math} |u( r )| \leq \mathrm{e}^{c( r - r_{*} )}|u( r_{*} )| \end{math} for~\(r \leq r_{*}.\) The equation gives the same decay for~$\dot{u}.$ Hence~\(u \in H^{1},\) as required. It follows
that~\(\mathcal{D} w_ \pm = \mp B \left ( z \right ).\)

\smallskip\noindent\emph{Step 5: conclusion.}
With the substitution~\(r=-2t\) and~\begin{math} X_{t} x = z_{x} \left ( -2 t \right ), \end{math} the definition~\eqref{eq:phase-and-transport} of~$q_ \pm$ gives
\begin{equation*}
  Q_{ \pm } \left ( w_{ \pm } \right ) = \int_{-\infty}^{0} \left \lvert B \left ( z_{x} \left ( r \right )
    \right ) \right \rvert^{2}\,\mathrm{d} r = 2 \int_{0}^{\infty} \left \lvert B \left ( X_{t} x
    \right ) \right \rvert^{2}\,\mathrm{d} t = 2 q_{ \pm } \left ( x \right ).
\end{equation*}
Since~\(w( s ) = 0,\) \begin{math} Q( w ) = Q_{-}( w_{-} ) + Q_{+}( w_{+} ) = 2q_{-}( x ) + 2q_{+}( x ). \end{math} Inserting this into the formula for~$2C_{\gamma}$ in Step~1 proves~\eqref{eq:matching-formula}.
\end{proof}

\smallskip\noindent\emph{The contribution of the endpoint.}
We record how much the last term can contribute as the section varies. Set
\begin{equation}\label{eq:transverse-contribution}
  B_{\gamma} \coloneqq \tfrac{1}{2} \max_{s} u_{g} \left ( s \right ) \cdot H_{s} u_{g} \left ( s
    \right ), \qquad b_{\gamma} \coloneqq C_{\gamma} - B_{\gamma} = \min_{s} \left ( q_{-} + q_{+}
    \right ) \left ( \gamma \left ( s \right ) \right ).
\end{equation}
The last equality is~\eqref{eq:matching-formula}, since by the lemma~\begin{math} u_{g}( s )\cdot H_{s}u_{g}( s ) = \nabla\Theta\cdot H_{s}^{-1}\nabla\Theta \end{math} at~\(\gamma( s ).\) We check that the maximum is attained. The identity~\eqref{eq:second-variation-on-section} shows
that
\begin{equation*}
 u_{g} \left ( s \right ) \cdot H_{s} u_{g} \left ( s \right ) = \min_{u \left ( s \right ) = u_{g}
\left ( s \right )} Q \left ( u \right ),
\end{equation*}
with minimizer~\(K( u_{g}( s ) ).\) Testing with
\begin{math} u \left ( t \right ) = \mathrm{e}^{-\left \lvert t - s \right \rvert } u_{g} \left ( s \right ) \end{math}
bounds the minimum by \begin{math} C \left \lvert u_{g} \left ( s \right ) \right \rvert^{2}, \end{math} which tends to zero as~$s \to  \pm \infty$ since~\(u_{g} \in H^{1}.\) The left hand side is a continuous nonnegative function of~$s.$ So the maximum exists.

Suppose that~$g\neq0.$ We show that
\begin{equation*}
 0 < B_{\gamma} < C_{\gamma} .
\end{equation*}
Assume first that~\(B_{\gamma} = C_{\gamma},\) and let~$s$ be a maximizing section. In the preceding
proof~\begin{math} Q( w ) = 2C_{\gamma} - u_{g}( s )\cdot H_{s}u_{g}( s ) = 0 \end{math} and~\(w( s ) = 0.\) Lemma~\ref{lem:coercivity} gives~$w = 0.$ Then~\(g = J w = 0\) off that section, and~$g = 0$ by continuity.

Assume next that~\(B_{\gamma} = 0.\) Then~\begin{math} u_{g}( s )\cdot H_{s}u_{g}( s ) = 0 \end{math} for all~$s,$ and~\begin{math} u_{g}( s ) \in \ker H_{s} = \mathbb{R} v \left ( s \right ). \end{math} In the interior of a
minimizing path~\begin{math} \left \lvert v \right \rvert^{2} = V \left ( \gamma \right ) > 0. \end{math} Hence~\(u_{g} = fv\) with the~$C^{2}$ function~\begin{math} f = u_{g}\cdot v/|v|^{2}. \end{math} By~$J v = 0$ in~\eqref{eq:jacobi-operator} and the product
rule
\begin{equation*}
  J \left ( f v \right ) = -f'' v - 2 f' \dot{v}, \qquad v \cdot J \left ( f v \right ) = - \left (
    \left \lvert v \right \rvert^{2} f' \right )'.
\end{equation*}
Since~$v\cdot g = 0$ and~\(J( fv ) = g,\) we get~\begin{math} \left ( \left \lvert v \right \rvert^{2} f' \right )' = 0. \end{math} On the other hand
\begin{math} \left \lvert v \right \rvert^{2} f' = v \cdot \dot{u}_{g} - \dot{v} \cdot u_{g}, \end{math} as one sees by inserting~\(u_{g} = fv,\) and this vanishes at
infinity. Thus~$f'=0$ and~\(u_{g} = c v.\) Since~\(u_{g}\perp v,\) \(u_{g} = 0\) and~\(g = Ju_{g} = 0.\) Both cases contradict~$g\neq0.$

\smallskip\noindent\emph{Finiteness of the set of minimizing geodesics.}
We finish the proof of finiteness in Theorem~\ref{thm:endpoint}. Along a minimizing geodesic~$d_{-}$ increases from~$0$ to~$S_{0}$ and~\begin{math} d_{-}+d_{+}=S_{0}, \end{math} so it contains exactly one point of the
compact set
\begin{equation*}
 \mathcal{M} = \left\{ d_{-} = d_{+} = S_{0} / 2 \right\}.
\end{equation*}
Conversely, joining shortest arcs from~$a_{-}$ and~$a_{+}$ to a point of~$\mathcal{M}$ gives a minimizing geodesic, and by
Lemma~\ref{lem:geodesic} there is only one through each interior point. So the minimizing geodesics are in bijection with the points of~$\mathcal{M}.$

We show that each~\(x = \gamma \left ( s \right ) \in \mathcal{M}\) is isolated in~$\mathcal{M}.$ Let~\begin{math} \mathcal{S} = \{d_{-}=S_{0} / 2\}. \end{math} By~\eqref{eq:gradient-of-distance},
\begin{math} \nabla d_{-} \left ( x \right ) = v \left ( s \right ) \neq 0, \end{math} so near~$x$ this level set is a~$C^{2}$ hypersurface with tangent space~\(v \left ( s \right )^{\perp}\) at~$x.$
Since~\begin{math} \nabla \left ( d_{-} + d_{+} \right ) \left ( x \right ) = v( s ) - v( s ) = 0, \end{math} the restriction of~\(d_{-}+d_{+}\) to~$\mathcal{S}$ has at~$x$ the Hessian~\begin{math} H_{s}\vert_{v( s )^{\perp}}, \end{math} without a term from the curvature of~$\mathcal{S}.$ This Hessian is
positive because~\(H_{s}\geq0\) and~\(\ker H_{s} = \mathbb{R}v( s )\) by~\eqref{eq:second-variation-on-section} and~\eqref{eq:nondegenerate}. Hence~$x$ is a strict local minimum of~\(d_{-}+d_{+}\) on~$\mathcal{S},$ with value~$S_{0}.$ All points of~$\mathcal{M}$ lie on~$\mathcal{S}$
and have~$d_{-}+d_{+}=S_{0},$ so~\(x\) is the only one nearby. An infinite set~$\mathcal M$ would have an accumulation
point in~\(\mathcal M\) by compactness, contradicting isolation. Thus~\(\mathcal M\) is finite.

\subsection{A second Jacobi field}\label{sec:second-jacobi-field}
In this subsection we assume (H1)--(H4) and that the eigenvalue of the Jacobi operator belonging to~$\xi_{\rho}$ is used as the parameter~\begin{math} \rho. \end{math} We construct the
objects named in~\eqref{hyp:quartic-minimum} and compare two reduced actions.
The parameter~\(r\) in~\eqref{hyp:quartic-minimum} is the~\(L^2\) component along the extra
eigenvector~$\xi_\rho$ of the displacement of the entire path. In~\eqref{eq:local-flux} we
integrate over the possible positions of a single point on that path. We compare the two
constrained minima.

\smallskip\noindent\emph{Symmetry.}
Write \begin{math} \left ( \mathcal{R} z \right ) \left ( s \right ) \coloneqq R z \left ( -s \right ) \end{math} for the action of the symmetry on paths. It is a unitary involution on~$L^{2}.$
By~\eqref{hyp:symmetry-and-regularity} and~\eqref{hyp:jacobi-fields},
\begin{equation*}
  \mathcal{R} \gamma = \gamma, \quad \mathcal{R} v = -v, \quad \left [ J, \mathcal{R} \right ] = 0,
    \quad \mathcal{R} g = -g.
\end{equation*}
The first relation is~\begin{math} R\gamma( -s ) = \gamma( s ). \end{math} Its derivative is~\begin{math} -Rv( -s ) = v( s ), \end{math} which is the second. Since~$V\circ R = V$ and~\(R^{2} = I,\) \begin{math} D^{2}V( Rx ) = RD^{2}V( x )R. \end{math} Hence~\begin{math} D^{2}V( \gamma( -s ) ) = RD^{2}V( \gamma( s ) )R, \end{math} and~$J$ commutes with~$\mathcal{R}.$
From~\(R^{*}A = A,\) i.e., \begin{math} A( x ) = R^{T}A( Rx ), \end{math} we get~\begin{math} F( Rx ) = RF( x )R. \end{math} Therefore
\begin{equation*}
 ( \mathcal{R}g )( s )=-RF( \gamma( -s ) )v( -s )=-F( \gamma( s ) )Rv( -s ) = F( \gamma( s ) )v( s )=-g( s ).
\end{equation*}

The line~\(\ker J\cap v^{\perp} = \mathbb{R}\xi_{*}\) is invariant under~$\mathcal{R},$ which acts there by a sign. Pairing with~$g$ determines which one.
Indeed,
\begin{equation*}
 \langle g, \mathcal{R}\xi_{*}\rangle
 = \langle\mathcal{R} g, \xi_{*}\rangle = -\langle g, \xi_{*}\rangle\ne0
\end{equation*}
by~\eqref{hyp:jacobi-fields}. So the sign is~$-1,$ and both generators~\(v, \xi_{*}\) of~$\ker J$ are
odd. An even function is therefore orthogonal to~$\ker J.$ By Lemma~\ref{lem:coercivity}~$J$ is invertible from the even functions in~$H^{2}$ onto the even
subspace~\(\ker( \mathcal{R} - I )\) of~$L^{2}.$

\smallskip\noindent\emph{The symmetric critical path~$\gamma_{\rho}.$}
We solve~\begin{math} -\ddot{z} + \nabla V_{\rho}( z ) / 2 = 0 \end{math} near~$\gamma$ among even paths. The wells move with~$\rho,$ so we first fix a path with the correct limits. Let~$\kappa$ be smooth with~$\kappa = 0$ for~\(s \leq - 1,\) $\kappa = 1$
for~$s\geq1$ and~\begin{math} \kappa( s ) + \kappa( -s ) = 1, \end{math} and put
\begin{equation*}
 z_{\rho}^{0} = ( 1 - \kappa )a_{-}( \rho ) + \kappa a_{+}( \rho ).
\end{equation*}
Then~\(z_{\rho}^{0}\) is smooth and equal to~\(a_{ \pm } \left ( \rho \right )\) for~$\pm s \geq 1,$ and~\(\mathcal{R} z_{\rho}^{0} = z_{\rho}^{0}\) as~\begin{math} Ra_{-}( \rho ) = a_{+}( \rho ). \end{math} Write~\(z = z_{\rho}^{0} + u\) with even~$u \in H^{2}$ and consider
\begin{equation*}
 \Phi_{\rho}( u )=-\ddot{z}_{\rho}^{0} - \ddot{u} + \tfrac{1}{2}\nabla V_{\rho}( z_{\rho}^{0} + u ).
\end{equation*}
As~\begin{math} \nabla V_{\rho} \left ( a_ \pm \left ( \rho \right ) \right ) = 0, \end{math} the last term is at most~$C|u|$ for~\(|s|\geq1.\) So~\(\Phi_{\rho}( u ) \in L^{2},\) and as for~$\mathcal{F}_{a}$ in \S\ref{sec:distance-from-one-well}~$\Phi_{\rho}$ is~$C^{1}$
from a neighborhood of~\(\gamma - z_{0}^{0}\) in the even part of~$H^{2}$ to the even part of~$L^{2}.$ By the~$C^{2}$ convergence of~$V_{\rho},$ $\Phi_{\rho}$ and its derivative are continuous in~$\rho.$ At~$\rho = 0,$ \(u = \gamma - z_{0}^{0}\) we have~\(\Phi_{0} = 0\) and the
derivative is~$J,$ which is invertible on even functions. The implicit function theorem gives a unique even solution
$\gamma_{\rho}$ near~$\gamma,$ and~\begin{math} \gamma_{\rho} - z_{\rho}^{0} \to \gamma - z_{0}^{0} \end{math} in~$H^{2}.$

\smallskip\noindent\emph{The extra eigenvector~$\xi_{\rho}.$}
Write~\(v_{\rho} \coloneqq \dot{\gamma}_{\rho}\) and let~$J_{\rho}$ be given
by~\eqref{eq:jacobi-operator} along~$\gamma_{\rho}.$ Differentiating the equation for~$\gamma_{\rho}$ gives~\(J_{\rho} v_{\rho} = 0.\) The convergence of~$\gamma_{\rho}$ and this equation give~\(v_{\rho} \in H^{2}\) and~$v_{\rho} \to v$ in~$H^{2}.$ The difference~\(J_{\rho} - J\) is multiplication by
\begin{math} \tfrac{1}{2}( D^{2}V_{\rho}( \gamma_{\rho} ) - D^{2}V_{0}( \gamma ) ), \end{math} which tends to zero uniformly in~$s$
by~\eqref{hyp:symmetry-and-regularity} and the embedding~\(H^{2} \subset L^{\infty}.\)

By Lemma~\ref{lem:coercivity} zero is an isolated eigenvalue of~$J\geq0$ of multiplicity two. Fix~$c>0$ smaller than the gap
above it. For small~$|\rho|$ the circle~\(\left \lvert z \right \rvert = c\) is in the resolvent sets of~$J$ and~$J_{\rho}.$ By the contour formula for the spectral projection~\cite[Chap.~III, \S6.4]{KatoPT},
\begin{equation*}
 \mathbf{1}_{[-c, c]}( J_{\rho} )=-\frac1{2\pi\mathrm{i}}\oint_{|z|=c}( J_{\rho} - z )^{-1}\,\mathrm{d}z .
\end{equation*}
The resolvent identity reads
\begin{equation*}
 ( J_{\rho} - z )^{-1} - ( J - z )^{-1}=-( J_{\rho} - z )^{-1}( J_{\rho} - J )( J - z )^{-1},
\end{equation*}
and on the circle~\(( J_{\rho} - z )^{-1}\) is uniformly bounded from~$L^{2}$ to~$H^{2}.$ Hence
\begin{equation*}
  I - \Pi_{\rho} \coloneqq \mathbf{1}_{\left [ -c, c \right ]} \left ( J_{\rho} \right ), \qquad
    \left \lVert \Pi_{\rho} - \Pi_{0} \right\rVert_{L^{2} \to H^{2}} \leq C \left \lVert J_{\rho} - J
    \right\rVert_{L^{2} \to L^{2}} = o \left ( 1 \right ).
\end{equation*}
Here~$\mathbf{1}_{I}$ is the indicator of~$I.$ We stress that~$\Pi_{\rho}$ is the projection onto the spectral subspace \emph{above} the two small eigenvalues.
When the norm of the difference is less than one the projections~\(I - \Pi_{\rho}\) and~\(I - \Pi_{0}\) have the same rank.
Thus~$\ker \Pi_{\rho}$ is two-dimensional. It contains~$v_{\rho}$ since~\(J_{\rho} v_{\rho} = 0.\) The vector
\begin{equation*}
  b_{\rho} \coloneqq \left ( I - \Pi_{\rho} \right ) \xi_{*} - \frac{\left \langle \xi_{*}, v_{\rho}
    \right \rangle }{\left \lVert v_{\rho} \right \rVert^{2}} v_{\rho}
\end{equation*}
lies in~\(\ker \Pi_{\rho} \cap v_{\rho}^{\perp}\) and tends to~\begin{math} ( I - \Pi_{0} )\xi_{*}-\langle\xi_{*}, v\rangle v / \|v\|^{2} = \xi_{*} \end{math} in~$H^{2}.$ So it is nonzero and spans this line. It is odd
under~$\mathcal{R},$ because~$\xi_{*}$ and~$v_{\rho}$ are odd and~$\Pi_{\rho}$ commutes with~$\mathcal{R}.$ Put
\begin{math} \xi_{\rho} \coloneqq b_{\rho} / \left \lVert b_{\rho} \right \rVert. \end{math} The self-adjoint operator~$J_{\rho}$ maps~\(\ker\Pi_{\rho}\cap v_{\rho}^{\perp}\) into itself, so~$\xi_{\rho}$ is an eigenvector. By the choice of parameter in~\eqref{hyp:eigenvalue-parameter}
\begin{math} J_{\rho} \xi_{\rho} = \rho \xi_{\rho}. \end{math}

Thus the two coordinates omitted by~$\Pi_{\rho}$ are precisely
\begin{equation*}
  \left ( I - \Pi_{\rho} \right ) u = \frac{\left \langle u, v_{\rho} \right \rangle }{\left \lVert
    v_{\rho} \right\rVert_{2}^{2}} v_{\rho} + \left \langle u, \xi_{\rho} \right \rangle \xi_{\rho}.
\end{equation*}
Only the second one measures a change of shape. The first is the infinitesimal time shift
in~\eqref{eq:geodesic}.

\smallskip\noindent\emph{The reduced action~$k_{\rho}.$}
We remove translation by imposing~\(z - \gamma_{\rho} \perp v_{\rho}.\)
Prescribing~\begin{math} \left \langle z - \gamma_{\rho}, \xi_{\rho} \right \rangle = r \end{math} leaves only the
variations in~\(\mathcal{K}_{\rho} \coloneqq \operatorname{ran} \Pi_{\rho}.\) For a constrained
critical point we must solve
\begin{equation*}
  \Pi_{\rho} \left ( -\ddot{z} + \tfrac{1}{2} \nabla V_{\rho} \left ( z \right ) \right ) = 0, \qquad z
    = \gamma_{\rho} + r \xi_{\rho} + u, \quad u \in H^{2} \cap \mathcal{K}_{\rho}.
\end{equation*}
The space~$\mathcal{K}_{\rho}$ depends on~$\rho.$ To apply the implicit function theorem in a fixed space, put
\begin{equation*}
 \mathcal{T}_{\rho} = \Pi_{\rho} \Pi_{0} + \left ( I - \Pi_{\rho} \right ) \left ( I - \Pi_{0} \right )
 =I + ( \Pi_{\rho} - \Pi_{0} )( 2\Pi_{0} - I ) = I + o \left ( 1 \right )
\end{equation*}
in~\(L^2\) and~$H^{2}.$ For small~\begin{math} |\rho| \end{math} this operator is invertible. It maps~$\mathcal {K}_{0}$ into~$\mathcal K_{\rho}$ and~\(\ker\Pi_0\) into~\begin{math} \ker\Pi_{\rho}, \end{math} so it carries~$\mathcal{K}_{0}$ onto~$\mathcal K_\rho.$ Write~\(u=\mathcal T_\rho\tilde u\) with~$\tilde u \in H^2\cap\mathcal K_0$ and apply~$\mathcal T_\rho^{-1}$
to the equation. The derivative in~$\tilde u$
at~\(r = \tilde{u} = 0\) is~\begin{math} \mathcal{T}_{\rho}^{-1}J_{\rho}\mathcal{T}_{\rho}. \end{math} It is uniformly invertible, since~\(J_{\rho} \geq - o( 1 )\) and the spectrum of~\(J_{\rho}|_{\mathcal{K}_{\rho}}\) avoids~\([-c, c],\) so
\begin{equation*}
 J_{\rho}|_{\mathcal{K}_{\rho}} \geq c .
\end{equation*}
The implicit function theorem gives a unique small solution~\begin{math} u = u_{\rho}( r ) \in H^{2}\cap\mathcal{K}_{\rho}. \end{math} It is~$C^{1}$ in~$r,$ and~\begin{math} u_{\rho}( r ), u_{\rho}'( r ) \end{math} are jointly continuous in~\(( r, \rho )\) with values in~$H^{2}.$ Since~$\gamma_{\rho}$ is critical, \(u_{\rho}( 0 ) = 0.\) Differentiating the
equation at~$r = 0$ gives~\begin{math} J_{\rho} u_{\rho}'( 0 )=-\Pi_{\rho} J_{\rho}\xi_{\rho}=-\rho\,\Pi_{\rho}\xi_{\rho} = 0. \end{math} Therefore
\begin{equation}\label{eq:p1-u-rho-small}
 u_\rho(0)=u_\rho'(0)=0,\qquad u_\rho(r)=\int_0^ru_\rho'(q)\,\mathrm dq=o_{H^2}(|r|)\quad\text{as }(r,\rho)\to(0,0).
\end{equation}

We check that this critical point is the local minimum in~\eqref{hyp:quartic-minimum}. For~\(k \in H^{1}\cap\mathcal{K}_{\rho}\) the lower bound for~$J_{\rho}$ gives~\begin{math} \langle J_{\rho} k, k\rangle \geq c\|k\|^{2}, \end{math} and the definition gives~\begin{math} \langle J_{\rho} k, k\rangle \geq \|\dot{k}\|^{2} - C\|k\|^{2}. \end{math} A
convex combination yields~\begin{math} \langle J_{\rho} k, k\rangle \geq c'\|k\|_{H^{1}}^{2} \end{math} as forms. If~$z$ is close to~$\gamma_{\rho}$ in~$H^{1},$ then
\begin{equation*}
 I_{V_{\rho}}''( z )[k, k] = \langle J_{\rho} k, k\rangle + \tfrac{1}{2}\int_{\mathbb{R}}k\cdot\big[D^{2}V_{\rho}( z ) - D^{2}V_{\rho}( \gamma_{\rho} )\big]k\,\mathrm{d}s \geq \tfrac{1}{2}c'\|k\|_{H^{1}}^{2} ,
\end{equation*}
because the bracket is uniformly small. So~\begin{math} u\mapsto I_{V_{\rho}}( \gamma_{\rho} + r\xi_{\rho} + u ) \end{math} is strictly convex on a small ball of~\(H^{1}\cap\mathcal{K}_{\rho},\) whose radius does not depend on~$\rho, r,$ and its critical point~\(u_{\rho}( r )\) is the unique minimum there. Consequently
\begin{math} k_{\rho}( r ) = I_{V_{\rho}}( z ) \end{math} with~\begin{math} z = \gamma_{\rho} + r\xi_{\rho} + u_{\rho}( r ). \end{math}

Since~$\mathcal{R}$ preserves the action, \(\mathcal{R}\gamma_{\rho} = \gamma_{\rho}\) and~\(\mathcal{R}\xi_{\rho}=-\xi_{\rho},\) uniqueness
gives \begin{math} u_{\rho} \left ( -r \right ) = \mathcal{R} u_{\rho} \left ( r \right ), \end{math} so~$k_{\rho}$ is
even. In the derivative of~$k_{\rho}$ the term with~\begin{math} u_{\rho}' \left ( r \right ) \in \mathcal{K}_{\rho} \end{math} vanishes by
the projected equation. Thus
\begin{equation*}
  k_{\rho}' \left ( r \right ) = \left \langle - \ddot{z} + \tfrac{1}{2} \nabla V_{\rho} \left ( z
    \right ), \xi_{\rho} \right \rangle, \qquad k_{\rho}'' \left ( 0 \right ) = \left \langle J_{\rho}
    \xi_{\rho}, \xi_{\rho} \right \rangle = \rho.
\end{equation*}
For the second derivative differentiate once more at~$r = 0$ and use~\(\partial_{r}z = \xi_{\rho}\) there. In particular~$k_{\rho}$ is~$C^{2}.$

\smallskip\noindent\emph{The reduced action~$f$ on a section.}
We now fix the crossing point on a hyperplane instead.
We use the orthogonal projection of~\(\xi_{*} \left ( 0 \right )\) onto the section, without
normalizing it, so that the coordinate~$r$ has the same scale in both minimizations. Put
\begin{equation*}
  x_{*} \coloneqq \gamma \left ( 0 \right ), \quad \nu \coloneqq v \left ( 0 \right ) / \left \lvert v
    \left ( 0 \right ) \right \rvert, \quad e \coloneqq \xi_{*} \left ( 0 \right ) - \left ( \nu \cdot
    \xi_{*} \left ( 0 \right ) \right ) \nu, \quad \mathcal{E} \coloneqq \left\{ \nu, e
    \right\}^{\perp}, \quad \Sigma \coloneqq x_{*} + \nu^{\perp}.
\end{equation*}
Here~$\Sigma$ is the hyperplane normal to~$\gamma$ at its center~$x_{*},$ $e$ the direction in it in which the second variation degenerates and~$\mathcal{E}$ the space of the other transverse directions.
As~$v$ and~$\xi_{*}$ are odd, \(Rv( 0 )=-v( 0 )\) and~\begin{math} R\xi_{*}( 0 )=-\xi_{*}( 0 ), \end{math} so~\(R \nu = -\nu,\) \(R e = -e.\) Since~$\gamma_{\rho}$ and~$\gamma$ are even, \(\gamma_{\rho}( 0 ) - x_{*}\) is fixed by the orthogonal matrix~$R$ and hence orthogonal to~$\nu$ and~$e.$ Thus
\begin{math} \gamma_{\rho} \left ( 0 \right ) \in x_{*} + \mathcal{E}. \end{math} With~$d_{ \pm }$ evaluated at
parameter~$\rho$ put
\begin{equation*}
 \psi_{\rho} \left ( r, y \right ) \coloneqq \left ( d_{-} + d_{+} \right ) \left ( x_{*} + r e + y \right ), \qquad y \in \mathcal{E}.
\end{equation*}

We show that~$e\neq0$ and that~$\psi_{0}$ is nondegenerate in~$y.$ If~$e = 0,$ subtracting a multiple of~$v$ from~$\xi_{*}$ would give a
nonzero Jacobi field in~$H^{1}$ vanishing at zero, contrary to Lemma~\ref{lem:coercivity} with~\(s_{0} = 0.\) By~\(\ker J = K( \ker H_{0} ),\) proved after~\eqref{eq:second-variation-on-section}, the traces at time zero
of~\(v, \xi_{*}\) span~$\ker H_{0},$ i.e., \(\ker H_{0} = \operatorname{span}\{\nu, e\}.\) Since~\(H_{0}\geq0,\) it is positive on the complement~$\mathcal{E}.$ So
\begin{math} B_{*} \coloneqq D_{y}^{2} \psi_{0} \left ( 0, 0 \right ) > 0. \end{math} At~$\rho = 0$ we also have~\begin{math} \partial_{y}\psi_{0}( 0, 0 ) = 0, \end{math} as the terminal velocities at~$x_{*}$ are opposite. By Step~6 of \S\ref{sec:distance-from-one-well} the first two derivatives of~$\psi_{\rho}$ in~\(( r, y )\)
are jointly continuous in~\(( r, y, \rho ).\) The implicit function theorem solves \(\partial_{y} \psi_{\rho} = 0\)
uniquely near zero by~\(y = Y \left ( r, \rho \right ),\) where~$Y$ and~$Y_{r}$ are continuous and~\(Y( 0, 0 ) = 0.\) Since~\(D_{y}^{2}\psi_{\rho}>0\) near zero, \(Y( r, \rho )\) is the unique minimum of~\(\psi_{\rho}( r, \cdot )\) in a fixed small ball. We put
\begin{math} X_{\rho} \left ( r \right ) \coloneqq x_{*} + r e + Y \left ( r, \rho \right ), \end{math}
\hypertarget{section-minimum}{\begin{math} f \left ( r, \rho \right ) \coloneqq \psi_{\rho} \left ( r, Y \left (
r, \rho \right ) \right ). \end{math}}
For~$n = 2$ omit~$y$ and set~\(\det B_{*} = 1.\)

At~$r = 0$ the minimizer is the symmetric path. The half~\(\gamma_{\rho}|_{( -\infty, 0]}\) solves the boundary value problem of \S\ref{sec:distance-from-one-well} with endpoint~\(\gamma_{\rho}( 0 )\) and is close to~\(\gamma|_{( -\infty, 0]},\) so it is the shortest arc
from~\(a_{-}( \rho )\) to this point. The same holds for the other half. Their terminal velocities are~\(\pm v_{\rho}( 0 ).\) So~\(\nabla( d_{-}+d_{+} )\) vanishes at~\(\gamma_{\rho}( 0 )\) and the uniqueness of~$Y$ gives
\begin{math} X_{\rho} \left ( 0 \right ) = \gamma_{\rho} \left ( 0 \right ) \end{math}
and~\begin{math} f \left ( 0, \rho \right ) = S_{\rho}. \end{math}

Finally we record the parity in~$r.$ Since~$R$ exchanges the wells and preserves~$V_{\rho},$ \(d_{-}\circ R = d_{+}\) and~\begin{math} \psi_{\rho}( -r, Ry ) = \psi_{\rho}( r, y ). \end{math} Hence
\begin{math} R X_{\rho} \left ( r \right ) = X_{\rho} \left ( -r \right ) \end{math} and~$f$ is even. As~$R$ maps the arc from~\(a_{+}( \rho )\) to~$x$ onto the arc from~\(a_{-}( \rho )\) to~$Rx$ and~\(R^{*}A = A,\) we have~\(\theta_{-}\circ R = \theta_{+}.\) So~\(\Theta\circ R=-\Theta\)
and~\begin{math} \Theta \left ( X_{\rho} \left ( r \right ) \right ) \end{math} is odd in~$r.$

\begin{lemma}\label{lem:reduced-action}
In these coordinates, as~\begin{math} \left ( r, \rho, y \right ) \to 0, \end{math}
\begin{equation}\label{eq:section-expansion}
  \begin{split}
    \Theta \left( X_{\rho} \left( r \right) + y \right) & = -M_{*} r + o \left( \left\lvert r
      \right\rvert \right) + \mathcal{O} \left( \left\lvert y \right\rvert \right), \\
    f \left( r, \rho \right) & = S_{\rho} + \rho r^{2} / 2 + q_{2 m} r^{2 m} / \left( 2 m \right) +
      o \left( \left\lvert \rho \right\rvert r^{2} + r^{2 m} \right).
  \end{split}
\end{equation}
The second expansion is equivalent to~\eqref{cost}. The equivalence also holds
with~$\rho = 0$ throughout.
\end{lemma}
\begin{proof}
The first expansion is a first order Taylor expansion of~$\Theta.$ For the equivalence we use the minimizer of each problem as a competitor for the other. The two families of
curves have the same derivative in~$r$ up to a multiple of~$v,$ i.e., up to a translation in time, which does not change the action.

\smallskip\noindent\emph{Step 1: the derivative of the joined curves.}
Join the two minimizing segments at~\(X_{\rho} \left ( r \right )\) at time zero and denote the resulting curve by~\(z_{f}( r ).\) Its action is~\(d_{-}+d_{+}\) at~\(X_{\rho}( r ),\) i.e., \begin{math} I_{V_{\rho}}( z_{f}( r ) ) = f( r, \rho ). \end{math}
Differentiate~\begin{math} \partial_{y} \psi_{\rho} \left ( r, Y \left ( r, \rho \right ) \right ) = 0 \end{math} in~$r$
at~\(r = \rho = 0.\) The mixed derivative~\begin{math} \partial_{r}\partial_{y}\psi_{0}( 0, 0 ) \end{math} is the restriction of~$H_{0}e$ to~$\mathcal{E}$ and vanishes since~\(H_{0} e = 0,\) leaving
\begin{math} B_{*} Y_{r} \left ( 0, 0 \right ) = 0. \end{math} Hence~\(Y_{r}( 0, 0 ) = 0\) and~\begin{math} \partial_{r}X_{0}( 0 ) = e. \end{math} By the~$C^{1}$ dependence of the two arcs on their endpoint, the derivative of the joined curve in~$r$ at~\(r = \rho = 0\) is the piecewise Jacobi field with trace~$e,$ i.e.,
\begin{equation*}
 Z \coloneqq K e = \xi_{*} - \left ( \nu \cdot \xi_{*} \left ( 0 \right ) \right ) v / \left \lvert v
\left ( 0 \right ) \right \rvert .
\end{equation*}
The last equality holds since the right hand side is a Jacobi field on~$\mathbb{R}$ and equals~$e$ at time zero.

\smallskip\noindent\emph{Step 2: the phase.}
In the formula for~\(\nabla\theta_{-}-\nabla\theta_{+}\) from \S\ref{sec:proofs} the terms~$A( x )$ cancel. The remaining integrals contain only~$F,$ which does not depend on~$\rho,$ and the arcs and their derivatives in the endpoint. These are continuous in~\(( x, \rho )\) and decay exponentially, uniformly for small~$|\rho|.$ So the gradient of~$\Theta$ is continuous in~\(( x, \rho ).\) Therefore, as~\(( r, \rho )\to0,\)
\begin{equation*}
 \frac{\mathrm{d}}{\mathrm{d}r}\Theta( X_{\rho}( r ) )\longrightarrow\nabla\Theta( x_{*} )\cdot e = \langle g, Ke\rangle = \langle g, Z\rangle
 = \left \langle g, \xi_{*} \right \rangle = -M_{*},
\end{equation*}
where we used~$g \perp v.$ Since~\(\Theta( X_{\rho}( r ) )\) is odd in~$r,$ it vanishes at~$r = 0.$ Integration gives~\begin{math} \Theta( X_{\rho}( r ) )=-M_{*}r + o( |r| ). \end{math} A displacement~$y$ changes the phase
by~\(\mathcal{O} \left ( \left \lvert y \right \rvert \right )\) by the uniform $C^{1}$ bound. This proves
the first line of~\eqref{eq:section-expansion}.

\smallskip\noindent\emph{Step 3: the two families of curves.}
The \hyperlink{section-minimum}{section minimum}~\(f \left ( r, \rho \right )\) fixes a crossing
coordinate, whereas~\(k_{\rho} \left ( r \right )\) in~\eqref{hyp:quartic-minimum} fixes a path
component. Denote the minimizer in~\eqref{hyp:quartic-minimum}
by~\begin{math} z_{k} \left ( r \right ) = \gamma_{\rho} + r\xi_{\rho} + u_{\rho}( r ). \end{math} We have, uniformly as~\(\left ( r, \rho \right ) \to 0,\)
\begin{equation*}
  z_{f} \left ( r \right ) = \gamma_{\rho} + r Z + o_{H^{1}} \left ( \left \lvert r \right \rvert
    \right ), \qquad z_{k} \left ( r \right ) = \gamma_{\rho} + r \xi_{*} + o_{H^{2}} \left (
    \left \lvert r \right \rvert \right ).
\end{equation*}
For the first, \(z_{f}( 0 ) = \gamma_{\rho}\) and~\(\partial_{r}z_{f}( r )\) is continuous in~\(( r, \rho )\) with values in~$H^{2}$ on each half-line and in~$H^{1}$ on~$\mathbb{R}.$ By Step~1 it tends to~$Z.$ Integrate in~$r.$ For the second use~\(\xi_{\rho} \to \xi_{*}\) in~$H^{2}$ and~\eqref{eq:p1-u-rho-small}.

\smallskip\noindent\emph{Step 4: $f$ is bounded by~$k_{\rho}.$}
We translate~\(z_{k}( r )\) in time so that it crosses~$\Sigma$ at time zero. Let~$s$ be its hitting time near zero,
so that \begin{math} \nu \cdot \left ( z_{k} \left ( r \right ) \left ( s \right ) - x_{*} \right ) = 0. \end{math} It exists and is unique since the time derivative
of the left hand side is close to~\begin{math} \nu\cdot v( 0 ) = \left \lvert v \left ( 0 \right ) \right \rvert > 0. \end{math} At time zero the left hand side is~\(\mathcal{O}( |r| ),\) because~\begin{math} \gamma_{\rho}( 0 ) - x_{*} \in \mathcal{E}. \end{math} Hence \begin{math} s = \mathcal{O} \left ( \left \lvert r \right \rvert \right ). \end{math}
Expanding in~$s$ and using~\(v_{\rho}( 0 ) \to v( 0 )\) and the continuity of~$\xi_{*}$ we find
\begin{equation*}
 z_{k}( r )( s ) - x_{*}=( \gamma_{\rho}( 0 ) - x_{*} ) + s\,v( 0 ) + r\,\xi_{*}( 0 ) + o( |r| ).
\end{equation*}
Pair this with~$e.$ The first two terms are orthogonal to~$e,$ and \begin{math} e \cdot \xi_{*} \left ( 0 \right ) = \left \lvert e \right \rvert^{2}. \end{math} So the point of~$\Sigma$ on~\(z_{k}( r )\) is~\(x_{*}+r'e + y'\) with small~$y' \in \mathcal{E}$ and
\begin{equation*}
  r'=\frac{e \cdot \left ( z_{k} \left ( r \right ) \left ( s \right ) - x_{*} \right )}{\left \lvert e
    \right \rvert^{2}} = r + o \left ( \left \lvert r \right \rvert \right ), \qquad f \left ( r', \rho
    \right ) \leq k_{\rho} \left ( r \right ).
\end{equation*}
For the inequality note that the two parts of~\(z_{k}( r )\) join the wells to this point, so
\begin{math} k_{\rho}( r ) = I_{V_{\rho}}( z_{k}( r ) ) \geq \mathcal{L}_{V_{\rho}}( z_{k}( r ) ) \geq \psi_{\rho}( r', y' ) \geq \psi_{\rho}( r', Y( r', \rho ) ) = f( r', \rho ). \end{math}

\smallskip\noindent\emph{Step 5: $k_{\rho}$ is bounded by~$f.$}
For the reverse inequality choose~$s$ so that
\begin{math} \left \langle z_{f} \left ( r \right ) \left ( \cdot + s \right ) - \gamma_{\rho}, v_{\rho} \right \rangle = 0. \end{math}
Translation is differentiable from $H^{ 1 }$ into $L^{ 2 },$ so the left hand side is~$C^{1}$ in~$s$ with derivative~\begin{math} \langle\dot{z}_{f}( r )( \cdot + s ), v_{\rho}\rangle. \end{math} This tends to~\(\left \lVert v \right\rVert_{ 2 }^{ 2 }>0\) as~\(( r, s, \rho )\to0.\) At~$s = 0$ the left hand side is~\(\mathcal{O}( |r| )\) by Step~3. Thus~$s$ exists,
is unique near zero and~\begin{math} s = \mathcal{O} \left ( \left \lvert r \right \rvert \right ). \end{math}
Separating the translation of the reference path from that of the
variation gives in $L^{ 2 }$
\begin{equation*}
  z_{ f } \left ( r \right ) \left ( \cdot + s \right ) - \gamma_{ \rho } = r Z \left ( \cdot + s \right ) +
    \int_{ 0 }^{ s } v_{ \rho } \left ( \cdot + t \right ) \, \mathrm{ d } t + o \left ( \left \lvert r
    \right \rvert \right ) = r Z + s v_{ \rho } + o \left ( \left \lvert r \right \rvert \right ).
\end{equation*}
For the last equality use continuity of translation on $L^{ 2 }$ and
$v_{\rho} \to v$ there, which give
\begin{equation*}
 \|rZ( \cdot + s ) - rZ\|=o( |r| ), \qquad \Big\|\int_{0}^{s}\big( v_{\rho}( \cdot + t ) - v_{\rho}\big )\,\mathrm{d}t\Big\| \leq |s|\sup_{|t| \leq |s|}\|v_{\rho}( \cdot + t ) - v_{\rho}\|=o( |r| ).
\end{equation*}
Now pair with $\xi_{\rho}.$
The term containing the time shift vanishes since~\(\xi_{\rho}\perp v_{\rho},\) while
\begin{math} \left \langle Z, \xi_{\rho} \right \rangle \to \left \langle Z, \xi_{*} \right \rangle = 1. \end{math} Hence
\begin{equation*}
  r'' = \left \langle z_{f} \left ( r \right ) \left ( \cdot + s \right ) - \gamma_{\rho}, \xi_{\rho}
    \right \rangle = r + o \left ( \left \lvert r \right \rvert \right ), \qquad k_{\rho} \left ( r''
    \right ) \leq f \left ( r, \rho \right ).
\end{equation*}
For the inequality write the translated curve as~\begin{math} \gamma_{\rho} + r''\xi_{\rho} + u. \end{math} Then~$u \in H^{1}$ is orthogonal to~$v_{\rho}$ and~$\xi_{\rho},$ and it is small in~$H^{1}$ by continuity of translation there. So it is admissible in the definition of~\(k_{\rho}( r'' ).\) Its action
is~\begin{math} I_{V_{\rho}}( z_{f}( r ) ) = f( r, \rho ). \end{math}

\smallskip\noindent\emph{Step 6: change of variable.}
By the implicit function theorem~$r'$ and~$r''$ are continuous functions of~$r,$ and~\begin{math} r', r''=r + o( |r| ) \end{math} uniformly as~$\rho\to0.$
Fix~\(0 < \delta < 1.\) When \(\left \lvert r \right \rvert + \left \lvert \rho \right \rvert\) is small, the images
of~\(\left ( 1 - \delta \right ) r\) and~\(\left ( 1 + \delta \right ) r\) under either change of variable bracket~$r.$ The intermediate value theorem
gives a preimage of~$r$ between~\(( 1 - \delta )r\) and~\(( 1 + \delta )r.\) As~$\delta$ is arbitrary, the preimage is~\begin{math} r + o \left ( \left \lvert r \right \rvert \right ). \end{math}
Take~\(r_{1} = r''( r )\) in Step~5, and let~$r_{2}$ be the preimage of~$r$ under the map of Step~4. This gives
\begin{equation*}
 k_{ \rho } \left ( r_{ 1 } \right ) \leq f \left ( r, \rho \right ) \leq k_{ \rho } \left ( r_{ 2 } \right ), \qquad r_{i} = r + o \left ( \left \lvert r \right \rvert \right ).
\end{equation*}
In the same way, with~\(r_{3} = r'( r )\) and the preimage~$r_{4}$ of~$r$ under the map of Step~5, \begin{math} f( r_{3}, \rho ) \leq k_{\rho}( r ) \leq f( r_{4}, \rho ). \end{math}
Replacing~$r$ by any~$r_{i}$
multiplies~$\rho r^{2}$ and~$r^{2m}$ by~\(1 + o( 1 ),\) and so
changes~\begin{math} \rho r^{ 2 } / 2 + q_{ 2 m } r^{ 2 m } / \left ( 2 m \right ) \end{math}
by~\begin{math} o \left ( \left \lvert \rho \right \rvert r^{ 2 } + r^{ 2 m } \right ). \end{math} Hence the expansion~\eqref{cost} of~$k_{\rho}$ implies the second line of~\eqref{eq:section-expansion} and conversely. For~$\rho = 0$ all steps apply with~$\rho$ fixed, which gives the last assertion.
\end{proof}

\smallskip\noindent\emph{Sufficient conditions for~\eqref{cost}.}
We verify the sufficient conditions for~\eqref{hyp:eigenvalue-parameter} stated
after~\eqref{cost}. The family is given in a parameter~$t,$ and~$\rho( t )$ is the eigenvalue of the Jacobi operator belonging to the extra eigenvector. We assume~\eqref{hyp:quartic-minimum} and~\(\rho' \left ( 0 \right ) \neq 0,\) and either that~\begin{math} \left ( t, x \right ) \mapsto V_{t} \left ( x \right ) \end{math} is~$C^{ 3 }$ or
that~\(V_{t} = V_{0} + tW\) with~\(V_{0}, W \in C^{2}\) and symmetric critical path~\(\gamma_{t} = \gamma\) for all~$t.$ We show that~\(f( r, \rho ) - S_{\rho}\) and~\(f( r, 0 ) - S_{*}\) differ by~\(\rho r^{2} / 2\) up to a small error, and then apply Lemma~\ref{lem:reduced-action}.

\emph{Step 1: expansion of the second derivatives.}
We claim that, uniformly in~$s \in \mathbb{R}$
as~\begin{math} \left ( \rho, b \right ) \to \left ( 0, 0 \right ), \end{math}
\begin{equation*}
  \tfrac{ 1 }{ 2 } \left ( D^{ 2 } V_{ \rho } \left ( \gamma_{ \rho } \left ( s \right ) + b \right ) - D^{ 2 } V_{ 0 }
    \left ( \gamma \left ( s \right ) + b \right ) \right ) = \rho D \left ( s \right ) + o \left (
    \left \lvert \rho \right \rvert \right )
\end{equation*}
for a bounded continuous matrix function~\(D \left ( s \right ).\)

In the first case the wells~\(a_ \pm ( t )\) are~$C^{1}$ by the implicit function theorem for~\(\nabla V_{t}( a ) = 0.\) So~\(z_{t}^{0}\) is~$C^{1}$ in~$t,$ and the map~\(\Phi_{t}( u )\) that defines~$\gamma_{t}$ is~$C^{1}$ in~\(( t, u )\) from~$H^{2}$ to~$L^{2}.$ On the tails this uses that
\begin{math} \nabla V_{t}( a_ \pm ( t ) + u ) \end{math} and its derivative in~$t$ vanish at~$u = 0$ and are~\(\mathcal{O}( |u| ).\) Hence~\(\gamma_{t} - z_{t}^{0}\) is~$C^{1}$ in~$H^{2},$ \(J_{t} - J\) is~$C^{1}$ in operator norm and so is the simple eigenvalue~$\rho( t )$ on the odd
functions orthogonal to~$v_{t}.$ As~\(\rho'( 0 )\neq0\) we can use~$\rho$ as parameter, and
\(\rho \mapsto \gamma_{ \rho } - z_{ \rho }^{ 0 }\) is~$C^{ 1 }$ in~$H^{ 2 }.$ The function~\begin{math} \tfrac{1}{2}D^{2}V_{\rho}( \gamma_{\rho}( s ) + b ) \end{math} is then~$C^{1}$ in~$\rho,$ and its derivative is uniformly continuous in~\(( \rho, b )\) near zero, uniformly in~$s,$ since all
curves stay in a compact set. Taylor's formula in~$\rho$ gives the claim with~$D( s )$ the derivative at~\(\rho = b = 0.\)

In the second case~\begin{math} J_{t} = J + \tfrac{1}{2}tD^{2}W( \gamma ) \end{math} and again~$\rho( t )$ is~$C^{1}.$ The left hand side is~\begin{math} \tfrac{1}{2}tD^{2}W( \gamma( s ) + b ). \end{math} Since~\begin{math} t = \rho / \rho' \left ( 0 \right ) + o \left ( \rho \right ) \end{math} and~$D^{2}W$ is uniformly continuous near the arc, the claim holds with
\begin{math} D = D^{2} W \left ( \gamma \right ) / \left ( 2 \rho' \left ( 0 \right ) \right ). \end{math}

\emph{Step 2: normalization of~$D.$} We show that~\(\langle DZ, Z\rangle = 1\) for the field~$Z$ in the proof of Lemma~\ref{lem:reduced-action}. By Step~1 with~$b = 0,$ \begin{math} \|J_{\rho} - J\|=\mathcal{O}( |\rho| ). \end{math} The estimate for the spectral projections above gives
\begin{equation*}
 \left \lVert \Pi_{ \rho } Z \right\rVert_{ H^{ 2 } } = \|( \Pi_{\rho} - \Pi_{0} )Z\|_{H^{2}} = \mathcal{ O } \left ( \left \lvert \rho \right \rvert \right ),
\end{equation*}
as~\(\Pi_{0} Z = 0.\) Since~\(JZ = 0,\) Step~1 gives the first equality below. For the second decompose~$Z$ into its components along~$v_{\rho},$ $\xi_{\rho}$ and in~$\mathcal{K}_{\rho}.$ These subspaces reduce~$J_{\rho},$ and the component
along~$v_{\rho}$ contributes zero. Hence
\begin{equation*}
  \rho \left \langle D Z, Z \right \rangle + o \left ( \left \lvert \rho \right \rvert \right ) = 
    \left \langle J_{\rho} Z, Z \right \rangle = \rho \left \lvert \left \langle Z, \xi_{\rho}
    \right \rangle \right \rvert^{2} + \left \langle J_{\rho} \Pi_{\rho} Z, \Pi_{\rho} Z \right \rangle
 = \rho + o \left ( \left \lvert \rho \right \rvert \right ),
\end{equation*}
For the last equality, the term involving~$\Pi_{\rho} Z$ is~\(\mathcal{O} \left ( \rho^{2} \right )\) by the~$H^{2}$
estimate, since~\(J_{ \rho }: H^{ 2 } \to L^{ 2 }\) is uniformly bounded, and \begin{math} \left \langle Z, \xi_{\rho} \right \rangle \to \langle Z, \xi_{*}\rangle = 1. \end{math} Dividing by~$\rho$ and letting~$\rho\to0$ we get \(\left \langle D Z, Z \right \rangle = 1.\) This explains the
coefficient one in the quadratic term of~\eqref{cost}.

\emph{Step 3: comparison of the two section minima at~$\rho$ and zero.} Let~\(z_{f}^{\rho}( r )\) be the joined curve of Lemma~\ref{lem:reduced-action} at parameter~$\rho.$ Measured from the
respective symmetric curves, both displacements~\begin{math} u = z_{f}^{\rho}( r ) - \gamma_{\rho} \end{math} and~\begin{math} u = z_{f}^{0}( r ) - \gamma \end{math} have the same trace constraint
\(u \left ( 0 \right ) \in r e + \mathcal{E},\) as~\begin{math} \gamma_{\rho}( 0 ) \in x_{*}+\mathcal{E}, \end{math} and both equal
\begin{math} r Z + o_{ H^{ 1 } } \left ( \left \lvert r \right \rvert \right ). \end{math} The first variation of~\(I_{V_{\rho}}\) at~$\gamma_{\rho}$ vanishes on~$H^{1},$ so Taylor's formula with integral
remainder gives
\begin{equation*}
 I_{V_{\rho}}( \gamma_{\rho} + u ) - S_{\rho} = \int_{0}^{1}( 1 - \tau )\int_{\mathbb{R}}\big( |\dot{u}|^{2} + \tfrac{1}{2}u\cdot D^{2}V_{\rho}( \gamma_{\rho} + \tau u )u\big )\,\mathrm{d}s\,\mathrm{d}\tau .
\end{equation*}
Subtract the same formula at~$\rho = 0.$ The terms~\(|\dot{u}|^{2}\) cancel. Inserting Step~1 with~\(b = \tau u( s )\) and using~\begin{math} \int_{0}^{1}( 1 - \tau )\,\mathrm{d}\tau = \tfrac{1}{2}, \end{math} we obtain for small~$u \in H^{1}$
\begin{equation*}
  I_{ V_{ \rho } } \left ( \gamma_{ \rho } + u \right ) - S_{ \rho } - I_{ V_{ 0 } } \left ( \gamma + u \right )+
    S_{ * } = \tfrac{ 1 }{ 2 } \rho \left \langle D u, u \right \rangle + o \left ( \left \lvert \rho
    \right \rvert \left \lVert u \right\rVert_{ H^{ 1 } }^{ 2 } \right ).
\end{equation*}
For either
competitor~\begin{math} \left \langle D u, u \right \rangle = r^{ 2 } \left \langle D Z, Z \right \rangle + o \left (
r^{ 2 } \right ) = r^{ 2 } + o \left ( r^{ 2 } \right ). \end{math}

The number~\(f( r, \rho )\) is the minimum of~\begin{math} I_{V_{\rho}}( \gamma_{\rho} + u ) \end{math} over small~$u \in H^{1}$ with~\(u( 0 ) \in re + \mathcal{E},\) since the action of such a curve is at least~\(\psi_{\rho}( r, y )\) for its crossing point~\(x_{*}+re + y.\) Test this minimum with~\begin{math} u = z_{f}^{0}( r ) - \gamma. \end{math} This gives
\begin{equation*}
 f( r, \rho ) - S_{\rho} \leq f( r, 0 ) - S_{*}+\tfrac{1}{2}\rho r^{2} + o( |\rho|r^{2} ).
\end{equation*}
Testing the minimum at parameter zero with~\begin{math} u = z_{f}^{\rho}( r ) - \gamma_{\rho} \end{math} gives the opposite inequality. Thus
\begin{math} f \left ( r, \rho \right ) - S_{ \rho } = f \left ( r, 0 \right ) - S_{ * } + \rho r^{ 2 } / 2 + o \left (
\left \lvert \rho \right \rvert r^{ 2 } \right ). \end{math}
By~\eqref{hyp:quartic-minimum} and Lemma~\ref{lem:reduced-action} at~$\rho = 0,$ \begin{math} f( r, 0 ) - S_{*}=q_{2m}r^{2m} / ( 2m ) + o( r^{2m} ). \end{math} So the second expansion in~\eqref{eq:section-expansion} holds, and
Lemma~\ref{lem:reduced-action} gives~\eqref{cost}.

\begin{proposition}\label{prop:quartic-paths}
Assume (H1)--(H5). For small~$\rho > 0$ the symmetric path is the unique minimizer and is
nondegenerate. With \begin{math} g_{ \rho }=-F \left ( \gamma_{ \rho } \right ) \dot{ \gamma }_{ \rho } \end{math} and
\begin{math} M_{\rho}=-\left \langle g_{\rho}, \xi_{\rho} \right \rangle, \end{math}
\begin{equation*}
  C_{ \gamma_{ \rho } } = M_{ \rho }^{ 2 } / \left ( 2 \rho \right ) + \mathcal{ O } \left ( 1 \right ) \sim M_{ * }^{ 2 } /
    \left ( 2 \rho \right ).
\end{equation*}
For small~$\rho < 0$
put~\begin{math} b = \left ( \left \lvert \rho \right \rvert / q_{ 2 m } \right )^{ 1 / \left ( 2 m - 2 \right ) }. \end{math}
Then
\begin{equation*}
  S_{ \rho } - d_{ V_{ \rho } } \left ( a_{ - }, a_{ + } \right ) = \left ( \frac{ m - 1 }{ 2 m } + o \left ( 1
    \right ) \right ) \left \lvert \rho \right \rvert b^{ 2 }.
\end{equation*}
There are at least two minimizers, with~\(\left \lvert r \right \rvert / b \to 1.\) There are
exactly two, nondegenerate and exchanged by~$R$ up to reversal,
if~\begin{math} k_{\rho}'' \left ( r \right ) > 0 \end{math} for~\begin{math} \big\lvert \rvert r \lvert / b - 1 \big\rvert < c \end{math}
with some fixed~$c > 0,$ as in jointly smooth families.
\end{proposition}
\begin{proof}
We first show that shortest arcs correspond to the minima of the function~$k_{\rho}$ of one variable (Step~1), and that such an arc is nondegenerate exactly if~\(k_{\rho}''>0\) there (Step~2). The assertions then follow from the expansion~\eqref{cost}, first for~$\rho>0$ (Step~3) and then
for~$\rho<0$ (Steps~4 and~5).

\smallskip\noindent\emph{Step 1: reduction to~$k_{\rho}.$}
Let~\(\rho_{j}\to0\) and let~$z_{j}$ be shortest arcs between the wells of~\(V_{\rho_{j}}.\) By Lemma~\ref{lem:geodesic} and the uniqueness of~$\gamma$ they converge to~$\gamma$ uniformly when traversed at constant Agmon speed. The curve~$\gamma$ crosses~$\Sigma$ at~$x_{*}$ with nonzero
normal velocity. By the intermediate value theorem~$z_{j}$ crosses~$\Sigma$ at a point~\(x_{j} \to x_{*}.\) Parametrize~$z_{j}$ as in~\eqref{eq:geodesic} with~\(z_{j}( 0 ) = x_{j}.\) Both halves are shortest arcs from a well to~$x_{j}.$ By Steps~3 and~6 of
\S\ref{sec:distance-from-one-well}, \begin{math} z_{j} - a_ \pm ( \rho_{j} ) \to \gamma - a_ \pm \end{math} in~$H^{2}$ on the two half-lines. Together with~\(\gamma_{\rho_{j}} \to \gamma\) this gives~\begin{math} \|z_{j} - \gamma_{\rho_{j}}\|_{H^{1}}\to0, \end{math} and since the curves~$z_{j}$ are~$C^{3}$ also at the join the convergence holds in~\(H^{2}( \mathbb{R} ).\)

As in Step~5 of the proof of Lemma~\ref{lem:reduced-action} there is a small time~$s$ such that the displacement of~\(z = z_{j}( \cdot + s )\) from~\(\gamma_{\rho_{j}}\) is perpendicular
to~\(v_{\rho_{j}}.\) Put~\begin{math} r = \langle z - \gamma_{\rho_{j}}, \xi_{\rho_{j}}\rangle \end{math} and~\begin{math} u = z - \gamma_{\rho_{j}} - r\xi_{\rho_{j}} \in \mathcal{K}_{\rho_{j}}. \end{math} Both~$r$ and~$u$ are small, and~$z$ solves the full Euler equation, so~$u$ solves the projected equation. By uniqueness~\(u = u_{\rho_{j}}( r ),\) i.e., \(z = z_{k}( r ).\)

Consequently, for fixed small~\(r_{0}>0\) and all small~$|\rho|$ every shortest arc is, up to translation, one of the curves~\(z_{k}( r ),\) \(|r|<r_{0},\) and its length is~\(k_{\rho}( r ).\) On the other hand~\begin{math} k_{\rho}( r ) = I_{V_{\rho}}( z_{k}( r ) ) \geq d_{V_{\rho}}( a_{-}( \rho ), a_{+}( \rho ) ) \end{math} for all~\(|r| \leq r_{0}.\) Therefore
\begin{equation*}
 \min_{|r| \leq r_{0}}k_{\rho}( r ) = d_{V_{\rho}}( a_{-}( \rho ), a_{+}( \rho ) ),
\end{equation*}
and the shortest arcs are the curves~\(z_{k}( r )\) at the minima. Different minima~$r$ give different arcs. Indeed, suppose that~\begin{math} z_{k}( r_{1} ) = z_{k}( r_{2} )( \cdot + s ). \end{math} Both curves are close to~$\gamma,$ so~$s$ is small, and the time~$s$ for which the displacement is
perpendicular to~$v_{\rho}$ is locally unique. Hence~$s = 0$ and~\(r_{1} = r_{2}.\)

\smallskip\noindent\emph{Step 2: nondegeneracy.}
At such a minimum
set~\(z = z_{k} \left ( r \right )\) and~\begin{math} w = \partial_{r} z = \xi_{\rho} + u_{\rho}'( r ). \end{math} For all~$r$ near the minimum the projected equation says that
\begin{math} I_{V_{\rho}}' \left ( z_{k}( r ) \right ) u = 0 \end{math} for~\(u \in \mathcal{ K }_{ \rho } \cap H^{ 1 }.\) Differentiating in~$r$ gives
\begin{math} I_{ V_{ \rho } }'' \left ( z \right ) \left [ w, u \right ] = 0. \end{math} Differentiating~\begin{math} k_{\rho}'( r ) = I_{V_{\rho}}'( z_{k}( r ) )\xi_{\rho} \end{math} gives~\begin{math} k_{\rho}''( r ) = I_{V_{\rho}}''( z )[w, \xi_{\rho}]. \end{math} This equals~\begin{math} I_{V_{\rho}}''( z )[w, w], \end{math} since
\begin{math} w - \xi_{ \rho } = u_{ \rho }' \left ( r \right ) \in \mathcal{ K }_{ \rho }. \end{math} Hence, for~$t \in \mathbb{R}$ and~\(u \in \mathcal{K}_{\rho}\cap H^{1},\)
\begin{equation*}
  I_{ V_{ \rho } }'' \left ( z \right ) \left [ t w + u, t w + u \right ] = t^{ 2 } k_{ \rho }'' \left ( r
    \right ) + I_{ V_{ \rho } }'' \left ( z \right ) \left [ u, u \right ], \qquad k_{ \rho }'' \left ( r
    \right ) = I_{ V_{ \rho } }'' \left ( z \right ) \left [ w, \xi_{ \rho } \right ].
\end{equation*}
The form~\begin{math} I_{V_{\rho}}''( z )[u, u] \end{math} is coercive on~$\mathcal{ K }_{ \rho }$ by the convexity shown in the construction of~$k_{\rho}.$

Let~$\zeta$ be a null vector of the Jacobi operator along~$z.$ By translation invariance~$\dot{z}$ is another one. Since~\begin{math} \left \langle v_{ \rho }, \dot{ z } \right \rangle \to \left \lVert v \right \rVert^{ 2 } > 0, \end{math} we can form
\begin{equation*}
 \zeta'=\zeta - \frac{\langle\zeta, v_{\rho}\rangle}{\langle\dot{z}, v_{\rho}\rangle}\,\dot{z} .
\end{equation*}
This is again a null vector, and it lies in~\begin{math} v_{ \rho }^{ \perp } = \mathbb{ R } w \oplus \mathcal{ K }_{ \rho }. \end{math} Write~\(\zeta'=tw + u.\) The displayed identity gives
\begin{equation*}
 0 = I_{V_{\rho}}''( z )[\zeta', \zeta'] = t^{2}k_{\rho}''( r ) + I_{V_{\rho}}''( z )[u, u].
\end{equation*}
If~\begin{math} k_{\rho}'' \left ( r \right ) > 0, \end{math} then~$t = 0$ and~$u = 0,$ so~$\zeta$ is a multiple of~$\dot{z}$ and the arc is nondegenerate.
If~\begin{math} k_{\rho}'' \left ( r \right ) = 0, \end{math} then~\begin{math} I_{V_{\rho}}''( z )[w, w] = 0. \end{math} The form~\(I_{V_{\rho}}''( z )\) is nonnegative as~$z$ is minimizing, so~$w$ is in the kernel by Step~1 in the proof of
Lemma~\ref{lem:coercivity}. Since~$w\neq0$ is perpendicular to~$v_{\rho},$ it is not a multiple of~$\dot{z}.$ Thus only in the first case is~$\dot{z}$ the sole Jacobi field up
to multiples.

\smallskip\noindent\emph{Step 3: $\rho>0.$}
By the expansion~\eqref{cost}, \begin{math} k_{\rho}( r ) - S_{\rho} \geq \tfrac{1}{4}\rho r^{2} + q_{2m}r^{2m} / ( 4m )>0 \end{math} for small~$r\neq0$ and~$\rho>0.$ So the only minimum is at zero. The corresponding arc is~\(z_{k}( 0 ) = \gamma_{\rho},\) and it is nondegenerate by Step~2 since~\begin{math} k_{\rho}''( 0 ) = \rho>0. \end{math}

Since~\(g_{\rho}\perp v_{\rho},\) we can split \begin{math} g_{\rho} = -M_{\rho} \xi_{\rho} + \Pi_{\rho} g_{\rho}. \end{math} The inverse of~$J_{\rho}$ on~\(v_{\rho}^{\perp}\) multiplies~$\xi_{\rho}$ by~$1 / \rho$ and preserves~$\mathcal{K}_{\rho}.$ So~\eqref{eq:main-coefficient} gives
\begin{equation*}
  2 C_{\gamma_{\rho}} = \frac{M_{\rho}^{2}}{\rho} + \left \langle \Pi_{\rho} g_{\rho}, \left (
    J_{\rho}|_{\mathcal{K}_{\rho}} \right )^{-1} \Pi_{\rho} g_{\rho} \right \rangle=
    \frac{M_{\rho}^{2}}{\rho} + \mathcal{O} \left ( 1 \right )
\end{equation*}
by the lower bound~\(J_{\rho}|_{\mathcal{K}_{\rho}} \geq c\) and the boundedness of~\(\|g_{\rho}\|.\) As~\(\gamma_{\rho} \to \gamma,\) $v_{\rho} \to v$ and~\(\xi_{\rho} \to \xi_{*},\) we have~\begin{math} M_{\rho} \to - \langle g, \xi_{*}\rangle = M_{*}>0. \end{math} This proves the formula for~\(C_{\gamma_{\rho}}.\)

\smallskip\noindent\emph{Step 4: $\rho<0,$ location of the minima.}
At a minimum, comparison with~$r = 0$ and~\eqref{cost} give
\begin{math} 0 \geq k_{\rho} \left ( r \right ) - S_{\rho} \geq c r^{2 m} - C \left \lvert \rho \right \rvert r^{2}. \end{math} Thus~\begin{math} |r|^{2m - 2} \leq C|\rho|/c \end{math}
and~\(r = \mathcal{O} \left ( b \right ).\) By the definition of~$b,$ \begin{math} q_{2m}b^{2m}=|\rho|b^{2}. \end{math} Inserting~$r = bx$ in~\eqref{cost} we find, uniformly for bounded~$x,$
\begin{equation*}
  \frac{k_{\rho} \left ( b x \right ) - S_{\rho}}{\left \lvert \rho \right \rvert b^{2}} = \frac{x^{2
    m}}{2 m} - \frac{x^{2}}{2} + o \left ( 1 \right ).
\end{equation*}
The derivative of the limiting polynomial is~\begin{math} x( x^{2m - 2} - 1 ). \end{math} Its only minima are at~$ \pm 1,$ of
value~\begin{math}\tfrac1{2m} - \tfrac{1}{2}=- \left ( m - 1 \right ) / \left ( 2 m \right ).\end{math} Testing at~\begin{math} x=\pm1 \end{math} bounds the minimum of the left hand side from above by this value up to~\(o(1),\) and the uniform convergence bounds it from below. This proves the
distance formula by Step~1. It also confines all minimizers
to~\begin{math} \left\lvert r \right\rvert/b=1+o \left(1 \right), \end{math} since the limiting polynomial is larger than its minimum by a positive constant away from~$ \pm1. $ As~$k_{\rho}$ is even, the minima occur in pairs~$ \pm r\neq0,$ which gives at
least two shortest arcs. Since~\begin{math} z_k(-r)=\mathcal{R}z_k(r), \end{math} the arcs of a pair are exchanged by~$R$ up to reversal.

\smallskip\noindent\emph{Step 5: $\rho<0,$ uniqueness of the pair.}
Suppose that~\(k_{\rho}''( r )>0\) for~\begin{math} \big||r|/b - 1\big|<c. \end{math} By Step~4 all minima lie in these two intervals for small~$|\rho|.$ On each of them~$k_{\rho}$ is strictly convex and has at most one minimum. So there is exactly one pair, and both arcs are nondegenerate by Step~2.

It remains to verify the condition for jointly smooth families. Then~\(k_{\rho}( r )\) is smooth in~\(( \rho, r )\) by the smooth implicit function theorem. The function~\(\partial_{\rho} k_{\rho}''( r )\) is continuous, and it equals one at~\(( 0, 0 )\) since~\begin{math} k_{\rho}'' \left ( 0 \right ) = \rho. \end{math} Hence
\begin{math} k_{\rho}'' \left ( r \right ) = k_{0}'' \left ( r \right ) + \rho \left ( 1 + o \left ( 1 \right ) \right ). \end{math}
By~\eqref{hyp:quartic-minimum} the Taylor polynomial of\nobreakspace \begin{math} k_{0} - S_{*} \end{math} of degree\nobreakspace \begin{math} 2m \end{math} at zero is\nobreakspace \(q_{2m}r^{2m}/\lparen 2m\rparen .\) Taylor's formula for\nobreakspace \( k_{0}'' \) gives
\begin{math} k_{0}'' \mleft ( r \mright ) = \mleft ( \mleft ( 2 m - 1 \mright ) q_{2 m} + o \mleft ( 1 \mright ) \mright )
r^{2 m - 2}. \end{math} With\nobreakspace \begin{math} r=\pm bx \end{math} and\nobreakspace \begin{math} q_{2m}b^{2m-2}=\vert \rho\vert \end{math} we get
\begin{equation*}
 k_{\rho}''\lparen \pm bx \rparen =\vert \rho\vert \big( \lparen 2m - 1 \rparen x^{2m - 2} - 1 + o\lparen 1 \rparen \big ),
\end{equation*}
uniformly for bounded\nobreakspace \(x.\) As\nobreakspace \begin{math} 2m - 1>1, \end{math} this is positive for\nobreakspace \( x \) in a fixed neighborhood of one. This
proves strict convexity near\nobreakspace \(\pm b.\)
\end{proof}
\subsection{The two lowest eigenvalues and the signed gap}\label{sec:common-reduction}
We first separate the two lowest levels from the rest of the spectrum on the scale\nobreakspace \( h. \) We
then compute the matrix on their span to exponential accuracy. In the symmetric case its
off-diagonal entry also determines which parity lies lower.

In this subsection the main tools are the following. The \emph{IMS formula} splits the
quadratic form of\nobreakspace \begin{math} P \end{math} into pieces supported near and away from the wells. \emph{Agmon's
identity} is an energy identity with an exponential weight and shows that low-energy states
decay like\nobreakspace \begin{math} \mathrm {e}^{-d / h}, \end{math} where\nobreakspace \begin{math} d \end{math} is the Agmon distance to the well. Rescaling by\nobreakspace \(\sqrt{h}\)
at a well turns\nobreakspace \(P / h\) into a harmonic oscillator and gives the low eigenvalues to leading
order. Finally the interaction of the two wells is computed from the two one-well ground
states by projecting them onto the two lowest levels.

We suppress the field in\nobreakspace \begin{math} P = P_{h, \varepsilon} \end{math}
and\nobreakspace \begin{math} \delta_{h} = \delta_{h} \left ( \varepsilon / \sqrt {h} \right ) = \mu_{+} - \mu_{-}, \end{math}
where\nobreakspace \begin{math} \mu_ \pm \end{math} are the lowest Dirichlet eigenvalues on the domains\nobreakspace \begin{math} U_ \pm \end{math}
of~\eqref{eq:well-domains}. Write\nobreakspace \(S=S_{0}\) for fixed wells and\nobreakspace \( S = S_{\rho} \) for the
family of \S\ref{transition-intro}, even when
\begin{math} d_{V} \mleft ( a_{-}, a_{+} \mright ) < S_{\rho}. \end{math} This is harmless for the following reason.
At\nobreakspace \(\rho=0\) we have\nobreakspace \( d_{-}+d_{+} \geq S_{0}, \) with equality exactly on the reference arc. On a
compact set disjoint from the arc therefore\nobreakspace \(d_{-} + d_{+}>S_{0} + 2c.\) By Lemma~\ref{lem:geodesic} the
distances depend continuously on\nobreakspace \begin{math} \rho, \end{math} locally uniformly in\nobreakspace \begin{math} x, \end{math} and\nobreakspace \( S_{\rho} \to S_{0}. \) Thus
on such a set\nobreakspace \begin{math} d_{-}+d_{+}>S_{\rho} + c \end{math} for small\nobreakspace \begin{math} \left\lvert \rho \right\rvert. \end{math}
In exponential remainders\nobreakspace \(c > 0\) may decrease from line to line. In particular a
factor\nobreakspace \begin{math} h^{-N} \end{math} in front of\nobreakspace \begin{math} \mathrm {e}^{-c / h} \end{math} is absorbed by decreasing\nobreakspace \ensuremath{c.}

\smallskip\noindent\emph{The quadratic form.}
For \(D_{\varepsilon} \coloneqq - \mathrm{i} h \nabla - \varepsilon A\) consider
\begin{equation*}
\mathfrak{p}_{\varepsilon} \left ( u, v \right ) \coloneqq \left \langle D_{\bar{\varepsilon}} u,
D_{\varepsilon} v \right \rangle + \left \langle \sqrt{V} u, \sqrt{V} v \right \rangle .
\end{equation*}
The inner product is antilinear in its first argument. Since the first
factor contains~$\bar\varepsilon,$ the form is a polynomial in~$\varepsilon$ for fixed~$u,v,$
and it equals~$\langle u,Pv\rangle$ for test functions. For real~$ \varepsilon $ it is
nonnegative. We then take its closure from~\begin{math} C_c^\infty \end{math} and
call the domain of the closure the \emph{form domain}. On a domain~$\Omega$ we
start from~\(C_c^\infty(\Omega).\) This is the Dirichlet realization. In this subsection nonreal~\(\varepsilon\) occur only on bounded
domains, where~\(A\) is bounded. There the forms for all~\(\varepsilon \in \mathbb C\) have the same form
domain, because they differ from the one at~$\varepsilon = 0$ by terms with at most one derivative. The closure exists even
for~\(A, \sqrt{V} \in L^{2}_{\mathrm{loc}}.\) Indeed, suppose that~\(u_{j} \to 0\) in~$L^{2}$ and that
\(( D_{\varepsilon} u_{j}, \sqrt{V} u_{j} )\) converges in~$L^{2}$ to~\(( g_{1}, g_{2} ).\) For a test
function~$\chi$ we have
\begin{equation*}
 \int \chi D_{\varepsilon} u_{j} = \int ( \mathrm{i} h\nabla\chi - \varepsilon A\chi )u_{j}\longrightarrow0,
 \qquad \int\chi\sqrt{V} u_{j}\longrightarrow0,
\end{equation*}
since~\(A\chi, \sqrt{V}\chi \in L^{2}.\) Hence~\(g_{1} = g_{2} = 0,\) which is the criterion for closability.

We use two consequences of the product rule
\begin{equation}\label{eq:p2-product-rule}
 D_{\varepsilon}( \chi u ) = \chi D_{\varepsilon} u - \mathrm{i} h\,u\nabla\chi .
\end{equation}

\smallskip\noindent\emph{The IMS formula.}
For a finite smooth real partition~\(\sum_{j} \chi_{j}^{2} = 1\) with bounded gradients the IMS
formula~\cite[Lemma~3.1]{SimonI} reads
\begin{equation*}
  \mathfrak{p}_{\varepsilon} \left ( u, u \right ) = \sum_{j} \big( \mathfrak{p}_{\varepsilon} \left (
    \chi_{j} u, \chi_{j} u \right ) - h^{2} \left \lVert u \nabla \chi_{j} \right \rVert^{2} \big ).
\end{equation*}
To check it, insert~\eqref{eq:p2-product-rule} in both factors of the kinetic term.
With~$\varepsilon$ replaced by~$\bar\varepsilon$ in the first factor,
\begin{equation*}
 \overline{D_{\bar\varepsilon}( \chi_{j}u )}\cdot D_{\varepsilon}( \chi_{j}u )
 =\chi_{j}^{2}\,\overline{D_{\bar\varepsilon}u}\cdot D_{\varepsilon} u
 +\mathrm{i} h\,\chi_{j}\nabla\chi_{j}\cdot\big( \bar{u} D_{\varepsilon} u - u\overline{D_{\bar\varepsilon}u}\big )
 +h^{2}|u|^{2}|\nabla\chi_{j}|^{2} .
\end{equation*}
Sum over~$j.$ The middle terms cancel
since~\begin{math} 2\sum_{j}\chi_{j}\nabla\chi_{j} = \nabla\sum_{j}\chi_{j}^{2} = 0, \end{math} and~\(\sum_{j}\chi_{j}^{2} = 1\) in the first term
and in the potential term. The last term is the cost of localizing. It is only of
order~\(h^{2}\) for fixed cutoffs.

\smallskip\noindent\emph{Agmon's identity.}
For~$\varepsilon=\alpha+\mathrm i b,$ \begin{math} \alpha,b \in \mathbb R, \end{math}
let~\(u\) be in the form domain with~\(Pu \in L^2,\) and put~$v=\mathrm e^{\phi/h} u,$
with~$ \phi $ real, bounded and Lipschitz. Multiplication by such a function preserves the
form domain. Indeed for~\(u \in C_c^\infty\) the product is bounded, Lipschitz and of compact support.
Its mollifications converge to it in~\(H^1,\) and also after multiplication by~$ A $
or~$\sqrt {V}$ by dominated convergence. For general~\begin{math} u \end{math} approximate in the form
norm and use~\eqref{eq:p2-product-rule}.

Put~\(G=\nabla\phi-bA,\) a real vector field. We have~\begin{math} D_{\varepsilon} = D_{\alpha} - \mathrm {i} bA \end{math}
and~\begin{math} -\mathrm {i} h\nabla\mathrm {e}^{\mp\phi / h} = \pm \mathrm {i}\,\mathrm {e}^{\mp\phi / h}\nabla\phi. \end{math}
Hence
\begin{align*}
 D_{ \varepsilon } u&=D_{ \varepsilon }( \mathrm{e}^{-\phi / h}v )
   =\mathrm{e}^{-\phi / h}\big( D_{ \alpha } v + \mathrm{i} Gv\big ), \\
 D_{\bar\varepsilon}( \mathrm{e}^{2\phi / h}u )&=D_{\bar\varepsilon}( \mathrm{e}^{\phi / h}v )
   =\mathrm{e}^{\phi / h}\big( D_{ \alpha } v - \mathrm{i} Gv\big ).
\end{align*}
In~\begin{math} \mathfrak{p}_{\varepsilon} \lparen \mathrm{e}^{2 \phi/h} u,u\rparen \end{math} the exponential factors
cancel, and
\begin{equation*}
 \overline{( D_\alpha v - \mathrm{i}Gv )}\cdot( D_\alpha v + \mathrm{i}Gv )
 =|D_\alpha v|^2 + 2\mathrm{i}\,G\cdot\operatorname{Re}( \bar{v}D_\alpha v )-|G|^2|v|^2 .
\end{equation*}
The cross term is purely imaginary. Since
\begin{math} \mathfrak{p}_{ \varepsilon } ( \mathrm{e}^{2 \phi / h} u, u ) - \mu\|v\|^{ 2 }
=\langle \mathrm{e}^{2 \phi / h} u,( P - \mu )u\rangle, \end{math} taking real parts gives Agmon's identity,
cf.~\cite{Agmon} and, for real magnetic fields,~\cite[Theorem~1.1]{HSB},
\begin{equation}\label{eq:agmon-identity}
  \left \lVert D_{\alpha} v \right \rVert^{2} + \int \left ( V - \left \lvert \nabla \phi - b A
    \right \rvert^{2} - \operatorname{Re} \mu \right ) \left \lvert v \right \rvert^{2} =
    \operatorname{Re} \left \langle v, \mathrm{e}^{\phi / h} \left ( P - \mu \right ) u \right \rangle.
\end{equation}

\smallskip\noindent\emph{Exponential decay of low-energy states.}
Let~\(\Omega = \mathbb{R}^{n}\) or~$U_{ \pm },$
\begin{math} Z_{\Omega} \coloneqq \Omega \cap V^{-1} \left ( 0 \right ) \end{math} and
\begin{math} d_{\Omega} \coloneqq \min_{a \in Z_{\Omega}} d_{V} \left ( a, \cdot \right ), \end{math}
the Agmon distance to the nearest well in~$\Omega.$
Suppose~$P u = \mu u$ on~$\Omega,$ \(\left \lVert u \right \rVert = 1,\)
\(\left \lvert \mu \right \rvert \leq C h,\) \(\left \lvert b \right \rvert \leq C \sqrt{h}\)
and~$b = 0$ on the whole space. We show that~$u$ is bounded in~$L^{2}$
by~\begin{math} \mathrm{e}^{-( 1 - \delta' )d_{\Omega} / h} \end{math} for each~\(0<\delta'<1.\) The idea is to take in~\eqref{eq:agmon-identity} a
weight~$\phi$ with~\(|\nabla\phi|^{2}<V.\) The integrand is then positive except in a small
neighborhood of the wells, where the weight is bounded.

\emph{The weight.} Take
\begin{math} \phi = \min \left ( N, \left ( 1 - \delta' \right ) d_{\Omega} \right ) \end{math} with~$N>0.$ Comparing
with the straight segment from~$x$ to~$y$ gives
\begin{equation*}
 |d_{V}( a, x ) - d_{V}( a, y )| \leq d_{V}( x, y ) \leq |x - y|\max_{[x, y]}\sqrt{V} .
\end{equation*}
Thus~$d_{\Omega}$ is locally Lipschitz, hence differentiable a.e., and
letting~$y \to x$ we get \(\left \lvert \nabla d_{\Omega} \right \rvert^{2} \leq V\) a.e.
Closed Agmon balls are compact, so~$\phi$ is constant outside a compact set and is
bounded and Lipschitz. By~\eqref{eq:local-distance}, $V \asymp d_{\Omega}$ near~$Z_{\Omega}.$
Elsewhere in~$\Omega$ the potential is bounded below, because~$\overline{U_ \pm }$ contains just one well
and~$V$ is bounded away from zero at infinity. Hence~\begin{math} V \geq c_{0}\min( d_{\Omega}, 1 ) \end{math} on~$\Omega.$

\emph{The lower bound.} When~$b \neq 0$ the domain is bounded, so
\begin{math} \left \lvert b A \right \rvert^{2} = \mathcal{O} \left ( h \right ). \end{math}
Using~\begin{math} |X - Y|^{2} \leq ( 1 + \delta' )|X|^{2} + ( 1 + 1 / \delta' )|Y|^{2}, \end{math}
\begin{equation*}
 |\nabla\phi - bA|^{2} \leq ( 1 + \delta' )( 1 - \delta' )^{2}V + C_{\delta'}h = ( 1 - c_{\delta'} )V + C_{\delta'}h,
 \qquad c_{\delta'}\coloneqq1 - ( 1 - \delta'^{2} )( 1 - \delta' )>0 .
\end{equation*}
With~$|\mu| \leq Ch$ we obtain, for constants which may depend on~$\delta',$
\begin{equation*}
  V - \left \lvert \nabla \phi - b A \right \rvert^{2} - \operatorname{Re} \mu \geq c_{\delta'} V - C
    h \geq c_{\delta'} V / 2 + h - C' h \mathbf{1}_{\left\{ d_{\Omega} < C_{\delta'} h \right\} }.
\end{equation*}
For the second inequality choose~$C_{\delta'}$ so large that~\begin{math} \tfrac{1}{2}c_{\delta'}c_{0}C_{\delta'} \geq C + 1. \end{math}
Where~\(d_{\Omega} \geq C_{\delta'}h\) we have~\(V \geq c_{0}C_{\delta'}h\) for small~$h,$ so
\begin{math} \tfrac{1}{2}c_{\delta'}V \geq ( C + 1 )h. \end{math} Where~\(d_{\Omega}<C_{\delta'}h\) take~\(C'=C + 1.\)

\emph{Conclusion.}
For~\(v = \mathrm{e}^{\phi / h} u\) the right hand side of~\eqref{eq:agmon-identity}
vanishes, since~\(Pu = \mu u.\) Hence
\begin{equation*}
  \left \lVert D_{\alpha} v \right \rVert^{2} + \tfrac{1}{2} c_{\delta'} \left \lVert \sqrt{V} v
    \right \rVert^{2} + h \left \lVert v \right \rVert^{2} \leq C' h\!\int_{d_{\Omega} < C_{\delta'}
    h}\!\left \lvert v \right \rvert^{2} \leq C'' h \left \lVert u \right \rVert^{2}.
\end{equation*}
In the last inequality~\(\phi / h \leq C_{\delta'}\) on the integration set, independently
of~$N,$ so~\(|v| \leq C|u|\) there. Divide by~$h.$ This bounds~\(\|v\|\) and
\begin{math} h^{-1 / 2}\|( \sqrt{V}v, D_{\alpha} v )\| \end{math} by constants. To return to~$u$ use
\begin{equation*}
 \mathrm{e}^{\phi / h} D_{\alpha} u = D_{\alpha} v + \mathrm{i} v \nabla \phi, \qquad
 |v\nabla\phi| \leq \sqrt{V}|v| .
\end{equation*}
Finally let~$N \to \infty.$ By monotone convergence
\begin{equation}\label{weighted-state}
  \left \lVert \exp \left ( \tfrac{\left ( 1 - \delta' \right ) d_{\Omega}}{h} \right ) u \right \rVert +
    h^{-1 / 2} \left \lVert \exp \left ( \tfrac{\left ( 1 - \delta' \right ) d_{\Omega}}{h} \right )
    \left ( \sqrt{V} u, D_{\alpha} u \right ) \right \rVert \leq C_{\delta'}.
\end{equation}
We refer to this bound as the weighted estimate.

For the harmonic approximation at nondegenerate wells see~\cite[Theorem~1.1]{SimonI} at zero
field and~\cite[\S2]{HSB} for smooth magnetic potentials. We keep track of the error in terms
of the modulus of continuity.
\begin{lemma}\label{lem:common-spectral}
For real \(\left \lvert \varepsilon \right \rvert \leq T\) the~$m$th eigenvalue on~$\Omega,$
counted with multiplicity, satisfies for fixed~$m$
\begin{equation}\label{oscillator-levels}
  \lambda_{m} \left ( \Omega \right ) / h = e_{m} \left ( \Omega, \varepsilon \right ) + \mathcal{O}_{m, T} \left (
    s_{h} \right ), \qquad H_{\Omega} \left ( \varepsilon \right ) \coloneqq \bigoplus_{a \in 
    Z_{\Omega}} \left ( \left ( -\mathrm{i} \nabla_{Y} - \tfrac{\varepsilon}{2} F \left ( a \right ) Y
    \right )^{2} + \left \lvert M_{a} Y \right \rvert^{2} \right ),
\end{equation}
where~\(e_{m} \left ( \Omega, \varepsilon \right )\) is the~$m$th eigenvalue
of~\(H_{\Omega} \left ( \varepsilon \right )\) on
\begin{math} \bigoplus_{a \in Z_{\Omega}} L^{2} \left ( \mathbb{R}^{n} \right ). \end{math} In particular, for
any~$E_{*}$ strictly between the two sides of~\eqref{fr:eq:oscillator-order} and small
\(h, \left \lvert \varepsilon \right \rvert,\) below~$h E_{*}$ there are two levels
on~$\mathbb{R}^{n}$ and one on each~$U_{ \pm }.$ All three spectra avoid
\begin{math} \left ( h \left ( E_{*} - c \right ), h \left ( E_{*} + c \right ) \right ) \end{math} for some~$c > 0.$
\end{lemma}
\begin{proof}
At a well~$P / h$ is close to a harmonic oscillator in the variable~\(Y = ( x - a ) / \sqrt{h}.\) We
first estimate the difference of the two quadratic forms (Step~1). A crude lower bound then
shows that~$P / h$ has only boundedly many eigenvalues below a fixed energy (Step~2). For the
upper bound we transplant oscillator eigenfunctions to the wells (Step~3), for the lower
bound we transplant eigenfunctions of~$P$ to the oscillator (Step~4). Here Gaussian
decay controls the error, which grows polynomially in~$Y.$ In Step~5 we deduce the last assertions.

Throughout we use the min--max principle~\cite[Theorem~4.10]{TeschlQM} in the following form. If a nonnegative closed
form~$q$ has on some~$m$-dimensional subspace of its domain the bound~\begin{math} q( f ) \leq E\|f\|^{2}, \end{math}
then the~$m$th min--max value is at most~$E.$ If~\begin{math} q( f ) \geq E\|f\|^{2} \end{math} for all~$f$ satisfying
at most~$N$ linear constraints, then the spectrum below~$E$ consists of at most~$N$
eigenvalues counted with multiplicity.

\smallskip\noindent\emph{Step 1: comparison of the forms at a well.}
Let~$\mathcal{U}_{a}$ be the unitary change to the radial gauge~\eqref{eq:radial-gauge} followed by
\begin{math} u \mapsto h^{n / 4} u ( a + \sqrt{h}\,Y ). \end{math} With~\(x = a + \sqrt{h}\,Y\) in a fixed
small ball about~$a$ we have~\begin{math} -\mathrm{i} h\nabla_{x} = \sqrt{h}( -\mathrm{i}\nabla_{Y} ), \end{math} so the
form of~$P / h$ becomes
\begin{equation*}
  p_{a, h} \left ( f \right ) = \left \lVert \left ( -\mathrm{i} \nabla_{Y} - C_{a, h} \right ) f
    \right \rVert^{2} + \int V_{a, h} \left \lvert f \right \rvert^{2}\,\mathrm{d} Y, \quad C_{a, h}
    \left ( Y \right ) = \frac{\varepsilon}{\sqrt{h}} A^{\mathrm{rad}} \left ( x \right ), \quad V_{a,
    h} \left ( Y \right ) = \frac{V \left ( x \right )}{h}.
\end{equation*}
Write~\(p_{a, 0}\) for the oscillator form,
\begin{equation*}
 p_{a, 0}( f ) = \big\|( -\mathrm{i}\nabla_{Y} - \tfrac\varepsilon2F( a )Y )f\big\|^{2} + \big\||M_{a}Y|f\big\|^{2} .
\end{equation*}
By the formula~\eqref{eq:radial-gauge} for the radial gauge and by~\begin{math} \int_{0}^{1}t\,\mathrm{d}t = \tfrac{1}{2}, \end{math}
\begin{equation*}
 C_{a, h}( Y ) - \tfrac\varepsilon2F( a )Y = \varepsilon\int_{0}^{1}t\,\big( F( a + t\sqrt{h}Y ) - F( a )\big )Y\,\mathrm{d}t .
\end{equation*}
Since~\(V( a ) = 0,\) \(\nabla V( a ) = 0\) and~\begin{math} M_{a}^{2} = \tfrac{1}{2}D^{2}V( a ), \end{math} Taylor's formula with integral remainder gives
\begin{equation*}
 V_{a, h}( Y )-|M_{a}Y|^{2} = \int_{0}^{1}( 1 - t )\,Y\cdot\big( D^{2}V( a + t\sqrt{h}Y ) - D^{2}V( a )\big )Y\,\mathrm{d}t .
\end{equation*}
The modulus~$\omega$ of~\eqref{eq:endpoint-rate} is increasing, concave and vanishes at zero, so~\begin{math} \omega( \lambda r ) \leq ( 1 + \lambda )\omega( r ) \end{math}
for~$\lambda\geq0.$ Hence
\begin{math} \omega ( \sqrt{h} | Y | ) \leq ( 1 + |Y| ) s_{h} \end{math} with~\(s_{h} = \omega( \sqrt{h} ),\) and therefore
\begin{equation*}
  \left \lvert C_{a, h} \left ( Y \right ) - \tfrac{\varepsilon}{2} F \left ( a \right ) Y \right \rvert
 \leq C_{T} s_{h} \left \lvert Y \right \rvert \left ( 1 + \left \lvert Y \right \rvert \right ),
    \qquad \left \lvert V_{a, h} \left ( Y \right ) - \left \lvert M_{a} Y \right \rvert^{2} \right \rvert
 \leq C s_{h} \left \lvert Y \right \rvert^{2} \left ( 1 + \left \lvert Y \right \rvert \right ).
\end{equation*}
Moreover
\begin{math} \left \lvert C_{a, h} \left ( Y \right ) \right \rvert \leq C_{T} \left \lvert Y \right \rvert \end{math}
and \begin{math} V_{a, h} \left ( Y \right ) \asymp \left \lvert Y \right \rvert^{2} \end{math} in the ball. We claim
that, for~$f$ supported there,
\begin{equation}\label{eq:oscillator-form-comparison}
  \begin{aligned}
    p_{a, h} \left( f \right) & \asymp p_{a, 0} \left( f \right) \asymp \left\lVert \nabla f
      \right\rVert^{2} + \left\lVert \left\lvert Y \right\rvert f \right\rVert^{2}, \\
    \left\lvert p_{a, h} \left( f \right) - p_{a, 0} \left( f \right) \right\rvert & \leq C_{T}
      s_{h} \big(p_{a, 0} \left( f \right) + \left\lVert \left( 1 + \left\lvert Y \right\rvert
      \right)^{2} f \right\rVert^{2} \big).
  \end{aligned}
\end{equation}
For the first line, the triangle inequality gives
\begin{equation*}
 \|\nabla f\| \leq \|( -\mathrm{i}\nabla - C_{a, h} )f\|+C_{T}\||Y|f\|, \qquad
 \|( -\mathrm{i}\nabla - C_{a, h} )f\| \leq \|\nabla f\|+C_{T}\||Y|f\|,
\end{equation*}
and~\begin{math} \||Y|f\|^{2} \asymp \int V_{a, h}|f|^{2}. \end{math} The same holds
for~\(p_{a, 0},\) because~\(|F( a )Y| \leq C|Y|\) and~\(|M_{a}Y| \asymp |Y|.\) For the second line put~\begin{math} g_{h} = ( -\mathrm{i}\nabla - C_{a, h} )f \end{math}
and~\begin{math} g_{0} = ( -\mathrm{i}\nabla - \tfrac\varepsilon2F( a )Y )f. \end{math} Then
\begin{align*}
 \big|\|g_{h}\|^{2} - \|g_{0}\|^{2}\big|& \leq \|g_{h} - g_{0}\|\,( \|g_{h}\|+\|g_{0}\| )\\
 & \leq C_{T}s_{h}\big\||Y|( 1+|Y| )f\big\|\,p_{a, 0}( f )^{1 / 2}
 \leq C_{T}s_{h}\big( p_{a, 0}( f ) + \|( 1+|Y| )^{2}f\|^{2}\big ),
\end{align*}
and the potentials differ by at most \begin{math} Cs_{h}\int|Y|^{2}( 1+|Y| )|f|^{2} \leq Cs_{h}\|( 1+|Y| )^{2}f\|^{2}. \end{math}

\smallskip\noindent\emph{Step 2: boundedly many levels below a fixed energy.}
Choose a smooth partition of unity in squares \begin{math} \chi_{0}^{2} + \sum_{a \in Z_{\Omega}}\chi_{a}^{2} = 1, \end{math}
with~$\chi_{a}$ supported in disjoint balls as in Step~1, \(\chi_{a} = 1\) near~$a,$ and~$\chi_{0}$
supported in~$\{ V \geq c \}.$ Write
\begin{math} \mathcal{U} u = ( \mathcal{U}_{a} \chi_{a} u )_{a \in Z_{\Omega}}. \end{math} Since each~$\mathcal{U}_{a}$ is unitary,
\begin{equation}\label{eq:p2-norm-splitting}
 \|\mathcal{U}u\|^{2} + \|\chi_{0}u\|^{2} = \|u\|^{2} .
\end{equation}
The IMS formula at the start of \S\ref{sec:common-reduction}, divided by~$h,$ reads
\begin{equation}\label{eq:p2-ims-scaled}
 \frac{\mathfrak{p}_{\varepsilon}( u, u )}h = \sum_{a \in Z_{\Omega}}p_{a, h}( \mathcal{U}_{a}\chi_{a}u )
 +\frac{\mathfrak{p}_{\varepsilon}( \chi_{0}u, \chi_{0}u )}h - h\int|u|^{2}\Big( |\nabla\chi_{0}|^{2} + \sum_{a \in Z_{\Omega}}|\nabla\chi_{a}|^{2}\Big ).
\end{equation}
The last term is at least~\(-Ch\|u\|^{2},\) and~\begin{math} \mathfrak{p}_{\varepsilon}( \chi_{0}u, \chi_{0}u ) \geq c\|\chi_{0}u\|^{2}. \end{math}
By the first line of~\eqref{eq:oscillator-form-comparison}, \begin{math} p_{a, h} \geq c_{T}p_{a, 0}. \end{math} The sum of
the forms~\(p_{a, 0}\) is the form of~$H_{\Omega}.$ Let~\(e_{1} \leq e_{2} \leq \cdots\) be the eigenvalues
of~$H_{\Omega}.$ By the spectral theorem
\[
  \frac{\mathfrak{p}_{\varepsilon} ( u, u )}{h} + C h \lVert u \rVert^{2} \geq c_{T} e_{N + 1} \lVert \mathcal{U} u \rVert^{2} + \frac{c}{h} \lVert \chi_{0} u \rVert^{2} \quad \text{if} \quad \mathbf{1}_{( -\infty, e_{N + 1} )} ( H_{\Omega} ) \mathcal{U} u = 0.
\]
The first line of~\eqref{eq:oscillator-form-comparison} also bounds~$H_{\Omega}$ from below by a
multiple of the ordinary oscillator~\(-\Delta+|Y|^{2},\) uniformly for~\(|\varepsilon| \leq T.\)
Thus~\(e_{N} \to \infty.\) The orthogonality condition imposes at most~$N$ linear constraints
on~$u.$ Given~$E,$ choose~$N$ with~\begin{math} c_{T}e_{N + 1}>E + 1, \end{math} then~$h$ so small
that~\(c / h>E + 1\) and~\(Ch<1.\) By~\eqref{eq:p2-norm-splitting} the form of~$P / h$ is at
least~\(E\|u\|^{2}\) under the constraints. By min--max the part of the
spectrum of~$P / h$ below~$E$ consists of at most~$N$ eigenvalues.

\smallskip\noindent\emph{Step 3: upper bound.}
Let~$q$ denote the form of~$H_{\Omega}.$ We first show that its eigenfunctions have Gaussian
decay. Let~\(H_{\Omega} f = ef\) with~$e$ bounded. On each summand apply Agmon's
identity~\eqref{eq:agmon-identity} with~$h = 1,$ $b = 0,$ potential~\(|M_{a}Y|^{2}\) and
\begin{math} \phi = \min ( c | Y |^{2}, N ). \end{math} For~$c$ small~\begin{math} |\nabla\phi|^{2}\leq4c^{2}|Y|^{2} \leq \tfrac{1}{2}|M_{a}Y|^{2}, \end{math}
so~\(v = \mathrm{e}^{\phi} f\) satisfies
\begin{equation*}
 \int\big( \tfrac{1}{2}|M_{a}Y|^{2} - e\big )|v|^{2}\,\mathrm{d}Y\leq0 .
\end{equation*}
The integrand is at least~\(|v|^{2}\) for~\(|Y| \geq R_{e},\) and~\(\phi \leq cR_{e}^{2}\) for~\(|Y| \leq R_{e}.\)
Hence~\(\|v\| \leq C\|f\|\) independently of~$N.$ Let~$N \to \infty$ and use the
triangle inequality for combinations of the first~$m$
orthonormal eigenfunctions. On their span
\begin{equation*}
 \| \exp ( c | Y |^{2} ) f \| \leq C_{m, T} \| f \| .
\end{equation*}
For~$f$ in this span consider the trial function
\begin{math} \mathcal{U}^{*}f = \sum_{a}\chi_{a}\mathcal{U}_{a}^{-1}f_{a}. \end{math} The function~\(1 - \chi_{a}^{2}\) vanishes
for~\(|x - a|<c,\) that is, for~\(|Y|<c / \sqrt{h},\) and the supports of the~$\chi_{a}$ are
disjoint. Thus~$\mathcal{U}^{*}$ preserves the norm up to~\begin{math} \mathcal{O} ( \mathrm{e}^{-c / h} )\|f\|. \end{math}
We claim that
\begin{equation*}
  h^{ -1 } \mathfrak{ p }_{ \varepsilon } \left ( \mathcal{ U }^{ * } f, \mathcal{ U }^{ * } f \right ) \leq q
    \left ( f \right ) + C_{ m, T } s_{ h } \left \lVert f \right \rVert^{ 2 }.
\end{equation*}
Put~\begin{math} \tilde\chi_{a}( Y ) = \chi_{a}( a + \sqrt{h}Y ). \end{math} The left side equals~\begin{math} \sum_{a}p_{a, h}( \tilde\chi_{a}f_{a} ). \end{math}
By the second line of~\eqref{eq:oscillator-form-comparison} each term is at most
\begin{math} ( 1 + Cs_{h} )p_{a, 0}( \tilde\chi_{a}f_{a} ) + Cs_{h}\|( 1+|Y| )^{2}f_{a}\|^{2}, \end{math} and the fourth moment is bounded by the Gaussian estimate.
The IMS formula for the pair~\begin{math} \tilde\chi_{a},( 1 - \tilde\chi_{a}^{2} )^{1 / 2} \end{math} gives
\begin{math} p_{a, 0}( \tilde\chi_{a}f_{a} ) \leq p_{a, 0}( f_{a} ) + Ch\|f_{a}\|^{2}, \end{math} since derivatives of~$\tilde\chi_{a}$ in~$Y$
are~\(\mathcal{O}( \sqrt{h} ).\) Finally~\begin{math} q( f ) \leq e_{m}\|f\|^{2} \end{math} and~\(h \leq \sqrt{h} \leq s_{h}.\) This
proves the claim. By min--max on the~$m$-dimensional space of the functions~\(\mathcal{U}^{*}f,\)
\begin{equation*}
 \lambda_{m} \left ( \Omega \right ) / h \leq e_{m} + C_{m, T} s_{h}.
\end{equation*}
In particular the first~$m$ min--max values of~$P / h$ are bounded. By Step~2 they are
eigenvalues for small~$h.$

\smallskip\noindent\emph{Step 4: lower bound.}
We now interchange the roles of the two operators. The weighted estimate~\eqref{weighted-state} applies to each of the first~$m$ normalized
eigenfunctions of~$P,$ since their eigenvalues are~$\mathcal{O}( h )$ by Step~3. By~\eqref{eq:local-distance}
\begin{math} d_{\Omega} ( a + \sqrt{h} Y ) \asymp h | Y |^{2} \end{math} on the
balls and~$d_{\Omega} \geq c$ on~\(\operatorname{supp} \chi_{0}.\) Hence, for~$u$ in the
span of these eigenfunctions,
\begin{equation*}
  \left \lVert \exp \left ( c \left \lvert Y \right \rvert^{2} \right ) \mathcal{U} u \right \rVert +
    \mathrm{e}^{c / h} \left \lVert \chi_{0} u \right \rVert \leq C_{m, T} \left \lVert u \right \rVert.
\end{equation*}
For such~$u$ the formula~\eqref{eq:p2-ims-scaled} without its nonnegative term containing~$\chi_{0}u$ gives
\begin{equation*}
 \sum_{a}p_{a, h}( \mathcal{U}_{a}\chi_{a}u ) \leq h^{-1}\mathfrak{p}_{\varepsilon}( u, u ) + Ch\|u\|^{2} \leq C_{m, T}\|u\|^{2} .
\end{equation*}
By the first line of~\eqref{eq:oscillator-form-comparison} also~\begin{math} q( \mathcal{U}u ) \leq C\|u\|^{2}. \end{math} The second
line, with the Gaussian bound for the fourth moment, now gives
\begin{equation*}
q \left ( \mathcal{U} u \right ) \leq h^{-1} \mathfrak{p}_{\varepsilon} \left ( u, u \right ) + C_{m,
T} s_{h} \left \lVert u \right \rVert^{2} \leq \big( \lambda_{m}( \Omega ) / h + C_{m, T}s_{h}\big )\|u\|^{2} .
\end{equation*}
By~\eqref{eq:p2-norm-splitting},
\begin{math} \| \mathcal{U} u \|^{2} = \| u \|^{2} - \|\chi_{0} u \|^{2} = ( 1 + \mathcal{O}( \mathrm{e}^{-c / h} ) )\|u\|^{2}. \end{math}
Thus~$\mathcal{U}$ is injective on the span, and its image is
an~$m$-dimensional trial space for~$q.$ Min--max gives~\begin{math} e_{m} \leq \lambda_{m}( \Omega ) / h + C_{m, T}s_{h}. \end{math}
Together with Step~3 this proves~\eqref{oscillator-levels}.

\smallskip\noindent\emph{Step 5: the gap at~\(hE_{*}.\)}
At~$\varepsilon = 0$ let~$q_{0}$ be the oscillator form. Since
\begin{math} \left \lvert F \left ( a \right ) Y \right \rvert \leq C \left \lvert M_{a} Y \right \rvert, \end{math}
expansion of the square gives
\begin{equation*}
 |q( f ) - q_{0}( f )| \leq |\varepsilon|\sum_{a}\|\nabla f_{a}\|\,\|F( a )Yf_{a}\|+\tfrac{\varepsilon^{2}}4\sum_{a}\|F( a )Yf_{a}\|^{2}
 \leq C|\varepsilon|\,q_{0}( f ), \qquad |\varepsilon|\leq1 .
\end{equation*}
By min--max
\begin{math}e_m \left(\Omega,\varepsilon \right)=e_m \left(\Omega,0 \right) \left(1+\mathcal O \left(
\left\lvert \varepsilon \right\rvert \right) \right).\end{math}
The eigenvalues~$e_m(\Omega,0)$ are those of the oscillators~\eqref{eq:oscillator-energies}. For~\begin{math}\Omega = U_ \pm\end{math}
the lowest is~\begin{math}\operatorname{tr}M_ \pm \end{math} and the next is~\begin{math}\operatorname{tr}M_ \pm+2\lambda_{\min}(M_ \pm). \end{math}
For~$\Omega = \mathbb{R}^{n}$ take the union of both lists. By the ordering~\eqref{fr:eq:oscillator-order}
the numbers~$\operatorname{tr}M_ \pm $ lie below~\begin{math} E_* \end{math} and all others above. Choose~$ c $ smaller than half
the distance of~\begin{math} E_* \end{math} from all these numbers. For small~$h,\vert \varepsilon\vert$ the errors
in~\eqref{oscillator-levels} are smaller than~\begin{math} c, \end{math} which gives the asserted numbers of levels
and the gap at~$h E_*.$

At zero field~\eqref{oscillator-levels} on~\(U_ \pm\) also gives
\begin{math} \delta_h/h=\operatorname{tr} M_+ - \operatorname{tr} M_-+o \left(1 \right). \end{math} If
the strict reverse of~\eqref{fr:eq:oscillator-order} holds, the two lowest eigenvalues
of~$H_{\mathbb R^n}(0)$ belong to the same summand, so both lowest levels come from the same well.
For the family of \S\ref{transition-intro} all constants are uniform in~$\rho,$ since the modulus~$\omega,$ the bounds
on~\(D^{2}V_{\rho}\) at the wells and the lower bound at infinity are uniform.
\end{proof}

\smallskip\noindent\emph{Pointwise bounds.}
For pointwise bounds we use the interior estimate
\begin{equation}\label{eq:interior-estimate}
  \left \lVert u \right\rVert_{C^{1} \left ( B_{1} \right )} \leq C \left ( \left \lVert u
    \right\rVert_{L^{2} \left ( B_{2} \right )} + \left \lVert L u \right\rVert_{L^{p'} \left ( B_{2}
    \right )} \right ), \qquad p' > n,
\end{equation}
where~$B_{j}$ are concentric balls of radii~$j$ and~$L = -\Delta$ up to bounded lower order
terms, i.e., \(L=-\Delta + \beta\cdot\nabla + \gamma\) with bounded~$\beta, \gamma,$ and~\(u \in W^{2, p'}_{\mathrm{loc}},\) which holds for our
eigenfunctions by elliptic regularity. The constant depends only on~$n, p'$ and the
bounds for~$\beta, \gamma.$ To prove the estimate we use the
interior~\(W^{2, q}\) estimate~\cite[Theorem~9.11]{GT} for operators with bounded lower order coefficients. It bounds~\(\|u\|_{W^{2, q}}\) on a ball by the~$L^{q}$ norms of~$u$ and~$Lu$
on a larger one. Start with~$q = 2.$ By the Sobolev
embedding~\cite[Theorem~7.26]{GT}, \(W^{2, q} \subset L^{q_{1}}\) with~\begin{math} 1 / q_{1} = 1 / q - 2 / n \end{math} if this
is positive, and otherwise~\(W^{2, q} \subset L^{q_{1}}\) for every~\(q_{1}<\infty.\) After finitely many steps on
successively smaller balls we reach~\(q = p'>n,\) for which~\(W^{2, p'} \subset C^{1}.\)

We apply this to a state~$u$ as in the weighted estimate~\eqref{weighted-state}. Near the
minimizing arcs we use the Coulomb gauge of \S\ref{sec:proofs}, in which~$A$ and~$\operatorname{div} A$
are bounded. Let~\(B( x_{0}, 2h )\) lie in this region and scale~\(x = x_{0} + h Y.\) Then the equation~\(( P - \mu )u = 0\) becomes
\begin{equation*}
 \big( ( -\mathrm{i}\nabla_{Y} - \varepsilon A )^{2} + V - \mu\big )u
 =-\Delta_{Y}u + 2\mathrm{i}\varepsilon A\cdot\nabla_{Y}u + \big( \mathrm{i}\varepsilon h\operatorname{div}_{x}A + \varepsilon^{2}A^{2} + V - \mu\big )u = 0,
\end{equation*}
with bounded coefficients. The estimate~\eqref{eq:interior-estimate} with~$Lu = 0$ and the
change of variables in the~$L^{2}$ norm give
\begin{equation*}
 |u( x_{0} )|+h|\nabla u( x_{0} )| \leq C\|u( x_{0} + h\,\cdot\, )\|_{L^{2}( B_{2} )} = Ch^{-n / 2}\|u\|_{L^{2}( B( x_{0}, 2h ) )} .
\end{equation*}
On~\(B( x_{0}, 2h )\) the distance~\(d = d_{\Omega}\) differs from~\(d( x_{0} )\) by~\(\mathcal{O}( h ),\) since it is
Lipschitz. Therefore~\eqref{weighted-state} yields
\begin{equation*}
  \left \lvert u \left ( x_{0} \right ) \right \rvert + h \left \lvert \nabla u \left ( x_{0} \right )
    \right \rvert \leq C h^{-n / 2} \exp \left ( -\tfrac{\left ( 1 - \delta' \right ) d \left ( x_{0}
    \right )}{h} \right ).
\end{equation*}

\smallskip\noindent\emph{Two one-well states and their residuals.}
When the well energies differ, one has to keep track of the overlap of the states on each
side of the separating surface. We follow Helffer and
Sj\"ostrand~\cite[Theorem~2.9]{HS1},~\cite[Theorem~3.1 and Remark~3.7]{HSB}. For the
corresponding interaction matrix and surface integral on a vector bundle see Klein and
Rosenberger~\cite[Theorem~4.4 and Proposition~5.3]{KR}. The plan is as follows. The two
cut-off ground states nearly solve the eigenvalue equation. We compute the matrix of~$P$ on them.
Its off-diagonal entry consists of overlap terms and of a flux through the
separating discs. Then we project onto the spectral subspace below~$hE_{ * }$ and remove the overlap by a change of basis.

Let~\begin{math} \varepsilon \end{math} be real and so small that Lemma~\ref{lem:common-spectral} gives the gap at~\(hE_*.\) All constants below are uniform for
such~\(\varepsilon,\) since those in the weighted estimate~\eqref{weighted-state} and in the lemma are. Take normalized Dirichlet ground states~\begin{math} \varphi_\pm \end{math} on the
domains~\(U_\pm\) of~\eqref{eq:well-domains}, with energies~\(\mu_ \pm,\) and real cutoffs
\(0 \le \chi_\pm\leq1,\) \begin{math} \chi_\pm \in C_c^\infty \left(U_\pm \right), \end{math} equal to one near
$\left\{d_\pm \le S-r \right\}.$ Put
\begin{equation*}
  \psi_{ \pm } \coloneqq \chi_{ \pm } \varphi_{ \pm }, \quad r_{ \pm } \coloneqq \left ( P - \mu_{ \pm }
    \right ) \psi_{ \pm }, \quad \mathfrak{r} \coloneqq \exp \left ( -\tfrac{S - r'}{h} \right ), \qquad
    r < r' < S / 4.
\end{equation*}
Thus~$r_ \pm$ are functions, whereas~$r, r'$ are fixed numbers. The number~$\mathfrak{r}$ is the size of the residuals. We claim that
\begin{equation}\label{eq:p2-residuals}
  \left \lVert r_{ \pm } \right \rVert = \mathcal{O} \left ( \mathfrak{r} \right ), \quad \left \lVert \psi_{ \pm }
    \right \rVert^{2} = 1 + \mathcal{O} \left ( \mathfrak{r}^{2} \right ), \quad \left \langle \psi_{ \pm }, r_{ \pm }
    \right \rangle = h^{2} \left \lVert \varphi_{ \pm } \nabla \chi_{ \pm } \right \rVert^{2} = \mathcal{O} \left (
    \mathfrak{r}^{2} \right ).
\end{equation}
Applying the product rule~\eqref{eq:p2-product-rule} twice gives
\begin{math} \left [ P, \chi \right ] = -2 \mathrm{i} h \nabla \chi \cdot D_{\varepsilon} - h^{2} \Delta
\chi. \end{math} Since~\begin{math} ( P - \mu_ \pm )\varphi_ \pm = 0, \end{math}
\begin{equation*}
 r_ \pm =[P, \chi_ \pm ]\varphi_ \pm =-2\mathrm{i}h\nabla\chi_ \pm \cdot D_{\varepsilon}\varphi_ \pm - h^{2}( \Delta\chi_ \pm )\varphi_ \pm .
\end{equation*}
This is supported where~\(d_ \pm  \geq S - r.\) Choose~$\delta'$ with \begin{math} \left ( 1 - \delta' \right ) \left ( S - r \right ) > S - r'. \end{math}
The weighted estimate~\eqref{weighted-state} bounds~$\varphi_ \pm$ and~\(D_{\varepsilon}\varphi_ \pm\) in~$L^{2}$ there
by~$C\mathfrak{r}.$ This gives the first bound, the second, because
\begin{math} 1 - \|\psi_ \pm \|^{2} = \int( 1 - \chi_ \pm ^{2} )|\varphi_ \pm |^{2}, \end{math} and the last one. For the identity in~\eqref{eq:p2-residuals} test
the equation for~$\varphi_{ \pm }$ against~\(\chi_{ \pm }^{2} \varphi_{ \pm }.\) By~\eqref{eq:p2-product-rule}
\begin{equation*}
 |D_{\varepsilon}( \chi\varphi )|^{2} = \operatorname{Re}\big( \overline{D_{\varepsilon}( \chi^{2}\varphi )}\cdot D_{\varepsilon}\varphi\big ) + h^{2}|\varphi|^{2}|\nabla\chi|^{2} ,
\end{equation*}
since the terms linear in~$\nabla\chi$ agree on both sides. Integrating,
\begin{math} \mathfrak{p}_{\varepsilon}( \psi_ \pm , \psi_ \pm ) = \mu_ \pm \|\psi_ \pm \|^{2} + h^{2}\|\varphi_ \pm \nabla\chi_ \pm \|^{2}. \end{math}

\smallskip\noindent\emph{Splitting the overlap.}
To split the overlap choose a function~$\vartheta$ of compact support with~$\vartheta = 1$ near the
half-arcs from~$a_{-}$ to the midpoints~$x_{j}$ and~$\vartheta = 0$ near those from~$a_{+},$
except for a jump at the midpoints. Near the discs~$\Sigma_{j}$ of \S\ref{sec:finite-gap} set
\begin{equation*}
\vartheta \left ( y + s \nu \right ) = \chi_{j} \left ( y \right ) \mathbf{1}_{\left\{ s < 0 \right\} }, \qquad
y \in \Sigma_{j},
\end{equation*}
with the cutoffs~$\chi_{j}$ from the definition of~$w_{j}.$ Since~\(\chi_{j} = 1\) near~$x_{j},$ these prescriptions agree near the arcs, so we can extend smoothly off
the discs by a partition of unity. For the family take the reference arc and the
section~$\Sigma$ of \S\ref{sec:second-jacobi-field}. Across~$\Sigma_{j}$ in the direction~$\nu$ the function~$\vartheta$
jumps from~$\chi_{j}$ to~$0.$ Writing~$\nabla_{\mathrm{reg}}$
for the gradient off the discs, we have
\begin{equation*}
  \nabla \vartheta = \left ( \nabla_{\mathrm{reg}} \vartheta \right ) \,\mathrm{d} x - \sum_{j}
    \chi_{j} \nu\,\mathrm{d} \sigma_{\Sigma_{j}}, \qquad I_{-} \coloneqq \left \langle \psi_{-},
    \vartheta \psi_{+} \right \rangle, \quad I_{+} \coloneqq \left \langle \psi_{-}, \left ( 1 -
    \vartheta \right ) \psi_{+} \right \rangle.
\end{equation*}
Thus~\begin{math} I_{-} + I_{+} = \left \langle \psi_{-}, \psi_{+} \right \rangle. \end{math}

\smallskip\noindent\emph{The off-diagonal entry.}
On the part weighted
by~$\vartheta$ we move~$P$ to~$\psi_{-}.$ The jump of~$\vartheta$ across the discs gives the
interaction term,
\begin{equation}\label{eq:matrix-entry}
  \left \langle \psi_{-}, P \psi_{+} \right \rangle = \mu_{-} I_{-} + \mu_{+} I_{+} + w + \mathcal{O} \left (
    \exp \left ( -\tfrac{S + c}{h} \right ) \right ), \qquad w \coloneqq \sum_{j} w_{j}.
\end{equation}
To prove this put \begin{math} \mathbf{j} = \mathbf{j} \left [ \psi_{-}, \psi_{+} \right ], \end{math} where
\begin{equation*}
  \mathbf{j} \left [ u, v \right ] \coloneqq \mathrm{i} h \left ( \bar{u} D_{\varepsilon} v +
    \overline{D_{\varepsilon} u}\,v \right ), \qquad - \operatorname{div} \mathbf{j} \left [ u, v
    \right ] = \bar{u} P v - \overline{P u} v.
\end{equation*}
The second identity expresses that~$\mathbf{j}$ is the current belonging to~$P.$ We use it in
integrated form. Let~$\eta$ be smooth, real and of compact support. By~\eqref{eq:p2-product-rule},
\begin{align*}
 \int\eta\big( \bar{u}Pv - \overline{Pu}\,v\big )
 &=\mathfrak{p}_{\varepsilon}( \eta u, v ) - \mathfrak{p}_{\varepsilon}( u, \eta v )\\
 &=\int\big( \overline{-\mathrm{i}hu\nabla\eta}\cdot D_{\varepsilon} v - \overline{D_{\varepsilon} u}\cdot( -\mathrm{i}hv\nabla\eta )\big )
  =\int\mathbf{j}[u, v]\cdot\nabla\eta .
\end{align*}
The same formula holds with~$\eta = \vartheta$ if~\(\nabla\eta\,\mathrm{d}x\) is replaced by the vector
measure~$\nabla\vartheta.$ Indeed, apply it to mollifications of~$\vartheta.$ Off the discs~$\vartheta$ is smooth, and
near the discs the current is continuous, because~\(\varphi_ \pm  \in C^{1}\) and~$A$ is continuous there. Thus the
right hand side converges. Write
\begin{equation*}
 \langle\psi_{-}, P\psi_{+}\rangle = \int\vartheta\,\overline{\psi_{-}}P\psi_{+}+\int( 1 - \vartheta )\overline{\psi_{-}}P\psi_{+}
\end{equation*}
and apply this formula to the first integral. This gives
\begin{equation*}
  \left \langle \psi_{-}, P \psi_{+} \right \rangle = \left \langle P \psi_{-}, \vartheta \psi_{+}
    \right \rangle + \left \langle \psi_{-}, \left ( 1 - \vartheta \right ) P \psi_{+} \right \rangle +
    \int \mathbf{j} \cdot \mathrm{d} \left ( \nabla \vartheta \right ).
\end{equation*}
Substituting~\begin{math} P \psi_{ \pm } = \mu_{ \pm } \psi_{ \pm } + r_{ \pm } \end{math} gives
\begin{align*}
  \left \langle \psi_{-}, P \psi_{+} \right \rangle - \mu_{-} I_{-} - \mu_{+} I_{+} & = w + \int
    \mathbf{j} \cdot \nabla_{\mathrm{reg}} \vartheta\,\mathrm{d} x \\
  & \quad + \left \langle \vartheta r_{-}, \psi_{+} \right \rangle + \left \langle \psi_{-}, \left ( 1 -
    \vartheta \right ) r_{+} \right \rangle.
\end{align*}
Here the discs contribute~$w.$ To see this, write~\(D_{\varepsilon}\cdot\nu=-\mathrm{i}hD_{\nu}\) with \begin{math} D_{\nu} = \partial_{\nu} - \mathrm {i} \varepsilon A \cdot \nu / h. \end{math}
The cutoffs~$\chi_ \pm$ equal one on~$\Sigma_{j},$ so
\[
 \mathbf j\cdot\nu=h^2\big(\overline{\varphi_-}D_\nu\varphi_+-\varphi_+\overline{D_\nu\varphi_-}\big)\quad\text{on }\Sigma_j,
 \qquad -\int_{\Sigma_{j}} \chi_{j} \mathbf{j} \cdot \nu\,\mathrm{d} \sigma = w_{j}
\]
by the definition of~$w_{j}$ in \S\ref{sec:finite-gap}, cf.~\eqref{eq:local-flux}.

It remains to bound the other three integrals. Their integrands have compact supports disjoint from all
the minimizing arcs. For~$\nabla_{\mathrm{reg}}\vartheta$ this holds by construction. On the half-arcs from~$a_{-}$ we
have~\(d_{-} \leq S / 2<S - r,\) so~$r_{-}$ vanishes near them, and near the other half-arcs~$\vartheta = 0.$ For~\(( 1 - \vartheta )r_{+}\) interchange the wells.
A point where~\(d_{-}+d_{+}=S_{0}\) lies on a minimizing arc. Thus~\(d_{-} + d_{+} > S + c\) on these supports, also for the family by the
continuity in~$\rho$ explained at the beginning. Each of the three integrands is bounded by a product of one of~\begin{math} |\varphi_{-}|,|D_{\varepsilon}\varphi_{-}| \end{math} and one
of~\begin{math} |\varphi_{+}|,|D_{\varepsilon}\varphi_{+}|. \end{math} By the Cauchy--Schwarz inequality and the weighted
estimate~\eqref{weighted-state} for both states the integrals are at most
\begin{equation*}
 C\sup\exp\Big( -\frac{( 1 - \delta' )( d_{-}+d_{+} )}h\Big ) \leq C\exp\Big( -\frac{( 1 - \delta' )( S + c )}h\Big ),
\end{equation*}
with the supremum over the supports. Take~$\delta'$ small and decrease~$c.$ This proves~\eqref{eq:matrix-entry}.

\smallskip\noindent\emph{Projection onto the two lowest levels.}
The cutoff states~$\psi_{ \pm }$ are neither orthogonal nor exact eigenfunctions. We account
for the overlap first and then project onto the two lowest levels.
Define~\(T: \mathbb{C}^{2} \to L^{2}\) by its columns \begin{math} \left ( \psi_{-}, \psi_{+} \right ), \end{math} and
put
\begin{equation*}
  L \coloneqq
  \begin{pmatrix}
    0 & I_{-} \\
    \overline{I_{+}} & 0
  \end{pmatrix}
  , \qquad D \coloneqq \operatorname{diag} \left( \mu_{-}, \mu_{+} \right), \qquad W \coloneqq
  \begin{pmatrix}
    0 & w \\
    \bar{w} & 0
  \end{pmatrix}
  .
\end{equation*}
In the rest of this subsection~$D$ and~$L$ denote these matrices, not a momentum or a differential operator.
Let \begin{math} \mathcal{P} \coloneqq \mathbf{1}_{\left ( -\infty, h E_{*} \right )} \left ( P \right ) \end{math} be the
spectral projection onto the two lowest levels,
\(T_{0} \coloneqq \mathcal{P} T\) and~\begin{math} B \coloneqq T - T_{0} = ( I - \mathcal{P} )T. \end{math} We first show that
\begin{equation}\label{eq:p2-projection-error}
h \left \lVert B \right \rVert + \left \lVert P B \right \rVert \leq C
\mathfrak{r}.
\end{equation}
By definition~\begin{math} P T - T D = \left ( r_{-}, r_{+} \right ). \end{math} Apply~$I - \mathcal{P},$ which commutes with~$P.$ The
columns~$B_ \pm$ of~$B$ satisfy~\begin{math} ( P - \mu_ \pm )B_ \pm = ( I - \mathcal{P} )r_ \pm . \end{math} By
Lemma~\ref{lem:common-spectral} we have~\(P \geq h( E_{*}+c )\) on~\(\operatorname{ran}( I - \mathcal{P} ),\) while~\begin{math} \mu_ \pm  \leq h( E_{*}-c ). \end{math}
Hence~\begin{math} 2ch\|B_ \pm \| \leq \|r_ \pm \| \leq C\mathfrak{r}, \end{math} and~\begin{math} \|PB_ \pm \| \leq |\mu_ \pm |\|B_ \pm \|+\|r_ \pm \| \leq C\mathfrak{r}. \end{math}

Since~$\mathcal{P}$ and~$I - \mathcal{P}$ have orthogonal ranges and commute
with~$P,$ both~\(T_{0}^{*} B\) and~\(T_{0}^{*} P B\) vanish. Inserting~\(T = T_{0} + B\) gives
\begin{equation*}
  \left \lVert T^{*} P T - T_{0}^{*} P T_{0} \right \rVert = \left \lVert B^{*} P B \right \rVert \leq 
    \left \lVert B \right \rVert \,\left \lVert P B \right \rVert \leq C \mathfrak{r}^{2} / h.
\end{equation*}
In the same way \begin{math} T^{*}T - T_{0}^{*}T_{0} = B^{*}B = \mathcal{O}( \mathfrak{r}^{2} / h^{2} ). \end{math}
The error is quadratic in~$\mathfrak{r}.$ This is why projection preserves the interaction computed
in~\eqref{eq:matrix-entry}, which is much smaller than~$\mathfrak{r}.$ The residual
bounds~\eqref{eq:p2-residuals} give the diagonal entries \begin{math} \|\psi_ \pm \|^{2} = 1 + \mathcal{O}( \mathfrak{r}^{2} ) \end{math}
and~\begin{math} \langle\psi_ \pm , P\psi_ \pm \rangle = \mu_ \pm + \mathcal{O}( \mathfrak{r}^{2} ). \end{math} The off-diagonal entries are
\begin{equation*}
 ( L + L^{*} )_{12} = I_{-}+I_{+}=\langle\psi_{-}, \psi_{+}\rangle, \qquad
 ( DL + L^{*}D )_{12} = \mu_{-}I_{-}+\mu_{+}I_{+} .
\end{equation*}
By the formula~\eqref{eq:matrix-entry} for the off-diagonal entry of the energy matrix,
\begin{align*}
  T_{0}^{*} T_{0} & = T^{*} T - B^{*} B = I + L +
    L^{*} + \mathcal{O} \left ( \mathfrak{r}^{2} / h^{2} \right ), \\
  T_{0}^{*} P T_{0} & = T^{*} P T - B^{*} P B = D + W
    + D L + L^{*} D + \mathcal{O} \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ).
\end{align*}
Indeed~\begin{math} \mathfrak{r}^{2} = \exp( -( 2S - 2r' ) / h ) \end{math} and~\(2r'<S / 2,\) so
\begin{math} \mathfrak{r}^{2} / h^{2} = \mathcal{O} \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ). \end{math}

\smallskip\noindent\emph{Removing the overlap.}
We also need
\begin{math} \left \lVert L \right \rVert + \left \lVert W \right \rVert = \mathcal{O} \left ( \mathfrak{r} \right ). \end{math}
By the triangle inequality, and for the family by continuity in~$\rho,$ \begin{math} d_{-} + d_{+} \geq S - r' / 2 \end{math} everywhere. Thus
\begin{equation*}
 |I_ \pm | \leq C\int|\varphi_{-}\varphi_{+}| \leq C\exp\Big( -\frac{( 1 - \delta' )( S - r'/2 )}h\Big ) \leq C\mathfrak{r}
\end{equation*}
for small~$\delta',$ by the weighted estimate~\eqref{weighted-state}. For~$w$ use on the discs the pointwise bounds
following the interior estimate~\eqref{eq:interior-estimate}. They only introduce a power of~\(h^{-1}.\)
For quasimodes at a common energy compare the orthonormalization in~\cite[\S2.2,
Proposition~2.4]{HKPS}. Here it matters how we split the overlap,
because the energies~\(\mu_{-}, \mu_{+}\) enter~\begin{math} ( DL + L^{*}D )_{12} \end{math} with different coefficients~\(I_{-}, I_{+}.\)
Set~\begin{math} T_{1} = T_{0} \left ( I - L \right ). \end{math} Multiplication on the left by~\(I - L^{*}\) and on
the right by~$I - L$ cancels~\(L + L^{*}\) in the Gram matrix and~\(D L + L^{*} D\) in the energy
matrix,
\begin{align*}
 ( I - L^{*} )( I + L + L^{*} )( I - L )&=I + \mathcal{O}( \|L\|^{2} ), \\
 ( I - L^{*} )( D + W + DL + L^{*}D )( I - L )&=D + W + \mathcal{O}\big( \|L\|\|W\|+\|D\|\|L\|^{2}\big ).
\end{align*}
Thus
\begin{equation*}
  T_{1}^{*} T_{1} = I + \mathcal{O} \left ( \mathfrak{r}^{2} / h^{2} \right ), \qquad T_{1}^{*} P T_{1} = D + W
    + \mathcal{O} \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ).
\end{equation*}
Put~\(G = T_{1}^{*}T_{1}.\) The columns of~\begin{math} T_{2}\coloneqq T_{1}G^{-1 / 2} \end{math} are orthonormal and lie in~$\operatorname{ran}\mathcal{P}.$ This space is
two-dimensional by Lemma~\ref{lem:common-spectral}, so they form a basis of it. The matrix
\begin{math} T_{2}^{*}PT_{2} = G^{-1 / 2}T_{1}^{*}PT_{1}G^{-1 / 2} \end{math} therefore has the eigenvalues~\(\lambda_{1}, \lambda_{2}\) of~$P.$ It differs from~\(T_{1}^{*}PT_{1}\)
by~\(\mathcal{O} \left ( \mathfrak{r}^{2} / h \right ),\)
since~\begin{math} \|G^{-1 / 2} - I\|=\mathcal{O}( \mathfrak{r}^{2} / h^{2} ) \end{math} and \begin{math} \left \lVert D + W \right \rVert = \mathcal{O} \left ( h \right ). \end{math}
Eigenvalues of Hermitian matrices move by at most the norm of a
perturbation. So~\(\lambda_{1}, \lambda_{2}\) agree with the eigenvalues of~$D + W$ up
to~\begin{math} \mathcal{O}( \mathrm{e}^{-( S + c ) / h} ). \end{math}

The result is
\begin{equation}\label{eq:two-level-reduction}
  \Delta_{h} = \sqrt{\delta_{h}^{2} + 4 \left \lvert w \right \rvert^{2}} + \mathcal{O} \left ( \mathrm{e}^{-
    \left ( S + c \right ) / h} \right ), \qquad \Delta_{h}^{\mathrm{sgn}} = -2 \operatorname{Re} w + \mathcal{O}
    \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ).
\end{equation}
The first identity follows by
solving~\begin{math} \left ( \lambda - \mu_{-} \right ) \left ( \lambda - \mu_{+} \right ) = \left \lvert w
\right \rvert^{2} \end{math}
for the eigenvalues of~$D + W.$ The second uses the
convention~\hyperlink{signedgap}{\begin{math} \Delta_{h}^{\mathrm{sgn}} = E_{-} - E_{+} \end{math}} and the symmetry~\(\Pi u = u\circ R.\)
Take~\(U_{+}=RU_{-}\) and~\(\psi_{+} = \Pi \psi_{-}\) as in
Corollary~\ref{cor:signed-gap}. Then~\(\mu_{-}=\mu_{+}\eqqcolon\mu\) and~$D = \mu I.$ Subtracting~$\mu$ times the Gram matrix from the energy matrix removes the overlap,
\begin{equation*}
T_{0}^{*} \left ( P - \mu \right ) T_{0} = W + \mathcal{O} \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ).
\end{equation*}
As~\(\Pi^{2} = I\) and~$\Pi$ commutes with~$\mathcal{P},$ the
vector~\begin{math} T_{0} \left ( 1, \pm 1 \right )^{T} = \mathcal{P}( \psi_{-} \pm \psi_{+} ) \end{math} has parity~$\pm 1.$ Its squared
norm is~\(2 + \mathcal{O} \left ( \mathfrak{r} \right ),\) so it is nonzero. The two-dimensional space~$\operatorname{ran}\mathcal{P}$ thus
contains one line of each parity, and~$P$ preserves both. These vectors are therefore eigenvectors, with
energies~$E_ \pm .$ Their Rayleigh quotients give
\begin{equation*}
 E_ \pm - \mu = \frac{\pm2\operatorname{Re}w + \mathcal{O}( \mathrm{e}^{-( S + c ) / h} )}{2 + \mathcal{O}( \mathfrak{r} )}
 = \pm \operatorname{Re} w + \mathcal{O} \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ),
\end{equation*}
since~\begin{math} |w|\mathfrak{r} = \mathcal{O}( \mathfrak{r}^{2} ). \end{math} Subtraction gives the second identity in~\eqref{eq:two-level-reduction}.

\smallskip\noindent\emph{Change of the domains and cutoffs.}
We check that the choice of the artificial Dirichlet boundary has no effect at this
precision. The field is still real and small, and the constants are uniform in it. For two domains~$U, U'$ containing the same well as in~\eqref{eq:well-domains} denote the corresponding ground
state pairs by~\(\left ( \mu, \varphi \right )\) and~\(\left ( \mu', \varphi' \right ),\) and by~$d$ the distance to the well. Choose
\begin{math} \chi \in C_{c}^{\infty} \left ( U \cap U' \right ), \end{math} \(0 \leq \chi\leq1,\) equal to one
on~\(\left\{ d \leq S - r \right\},\) and choose phases with
\begin{math} a \coloneqq \left \langle \varphi', \chi \varphi \right \rangle \geq 0. \end{math}

First compare the energies. On~$U'$ the operator~$P - \mu'$ vanishes on~$\varphi'$ and is at least~$ch$ on its
orthogonal complement, by Lemma~\ref{lem:common-spectral}. Testing with~$\chi \varphi$ and
using the cutoff identity in~\eqref{eq:p2-residuals} gives
\begin{equation*}
  0 \leq c h \left ( \left \lVert \chi \varphi \right \rVert^{2} - a^{2} \right ) \leq \left ( \mu - \mu'
    \right ) \left \lVert \chi \varphi \right \rVert^{2} + h^{2} \left \lVert \varphi \nabla \chi
    \right \rVert^{2}.
\end{equation*}
By~\eqref{eq:p2-residuals}
\begin{math} \left \lVert \chi \varphi \right \rVert^{2} = 1 + \mathcal{O} \left ( \mathfrak{r}^{2} \right ) \end{math} and the
last term is \(\mathcal{O} \left ( \mathfrak{r}^{2} \right ).\) Hence~\(\mu'-\mu \leq C\mathfrak{r}^{2}.\) Interchanging~$U, U'$ gives
\begin{math} \left \lvert \mu - \mu' \right \rvert = \mathcal{O} \left ( \mathfrak{r}^{2} \right ). \end{math}

Next compare the states. Inserting this in the same inequality gives~\begin{math} 1 - a^{2} = \mathcal{O}( \mathfrak{r}^{2} / h ), \end{math} so
\begin{math} 1 - a = \mathcal{O} \left ( \mathfrak{r}^{2} / h \right ) \end{math} and
\begin{equation*}
\left \lVert \varphi' - \chi \varphi \right \rVert^{2} = 1 + \|\chi\varphi\|^{2} - 2a = \mathcal{O} \left ( \mathfrak{r}^{2} / h \right ).
\end{equation*}
Near the section~$\chi = 1.$ We apply the interior estimate~\eqref{eq:interior-estimate} on~$h$-balls to
\begin{equation*}
\left ( P - \mu \right ) \left ( \varphi - \varphi' \right ) = \left ( \mu - \mu' \right ) \varphi' .
\end{equation*}
Since~\(|\varphi'| \leq Ch^{-n / 2},\) the difference and its scaled gradient are bounded there by~\(C h^{-N} \mathfrak{r}.\)

Finally compare the surface integrals. In the difference of the two
values of~$w_{j}$ every term contains one such difference and the other
state or its scaled gradient. On a small section~$d_ \pm$ is close to~$S / 2,$ so the latter is
\begin{math} \mathcal{O} \left ( \exp \left ( -\tfrac{S}{3 h} \right ) \right ) \end{math} by~\eqref{weighted-state} and the pointwise bounds
after~\eqref{eq:interior-estimate}. Thus
changing either domain changes~$w_{j},$ and in particular~\(t_{j} \left ( h \right )\) at zero
field, by
\begin{equation*}
 \mathcal{O}\Big( h^{-N}\exp\Big( -\frac{S - r'+S / 3}h\Big )\Big ) = \mathcal{O} \left ( \exp \left ( -\tfrac{S + c}{h} \right ) \right ),
\end{equation*}
since~\(r' < S / 4.\) At zero field the positive ground states already satisfy~$a\geq0.$ The
same bound holds for a change of~$\chi_{j},$ since~\(d_{-} + d_{+} > S + c\) on the support of the
difference.

This comparison uses that~$P$ is self-adjoint, and it fixes the relative phase of~$\varphi$ and~$\varphi'$ by~$a\geq0.$ Both points
matter when the currents are continued to complex fields. In the step on general well domains in the proof of
Proposition~\ref{prop:magnetic-flux} we therefore apply it for real fields only, check that the phases used there
are compatible with it, and pass to complex fields by means of the two-constants estimate~\eqref{eq:two-constants} below.

\smallskip\noindent\emph{Derivatives of the two levels.}
To locate a simple zero of the signed gap we will also differentiate the signed gap. On the
whole space the form domain can depend on the field. We first differentiate on bounded
sublevel sets and then show that the derivatives converge as these sets
exhaust~$\mathbb{R}^{ n }.$

\begin{lemma}\label{lem:parity-eigenvalues}
Under the symmetry of Corollary~\ref{cor:signed-gap}, \(E_{\pm}\) are continuous for
small~$h > 0$ and small real~$\varepsilon.$
Set~\begin{math} d_{ * } \coloneqq \min \left ( d_{ - }, d_{ + } \right ). \end{math} If for some~$b > 0$
\begin{equation}\label{eq:growth-in-agmon-distance}
  \left \lvert A \left ( x \right ) \right \rvert \leq C \exp \left ( b d_{ * } \left ( x \right ) \right )
    \sqrt{V \left ( x \right )}, \qquad \left \lvert x \right \rvert \geq R_{ 0 },
\end{equation}
then there are~\(c, C > 0\) such that for
\begin{math} j, k \in \mathbb{N}_{0} = \left\{ 0, 1, \ldots \right\}, \end{math}
\begin{equation*}
  \left \lvert \partial_{h}^{j} \partial_{\varepsilon}^{k} E_{ \pm } \left ( h, \varepsilon \right )
    \right \rvert \leq C^{j + k + 1} j!k!\,h^{1 - j}, \qquad \left ( 1 + j + k \right ) h < c.
\end{equation*}
This applies uniformly under~\eqref{hyp:symmetry-and-regularity},~\eqref{hyp:confinement} as
\begin{math} d_{*} \left ( x \right ) \geq c \left ( \left \lvert x \right \rvert - R_{0} \right ) \end{math} near
infinity, so~\eqref{growth} implies~\eqref{eq:growth-in-agmon-distance}.
\end{lemma}
\begin{proof}
Restrict~\(P\) to the bounded set~$\{d_{*}<m\}$ with Dirichlet conditions. The lowest
eigenvalue~$E_{m}$ in a parity space converges to~\(E = E_ \pm\) exponentially fast in~\(m / h\) (Step~1). For fixed~$m$
it extends holomorphically in~\( ( h, \varepsilon ) \) to a polydisc, but the radius shrinks like~\(\mathrm{e}^{ -bm }\) (Step~2).
By a two-constants estimate the differences~\(E_{m + 1} - E_m\) remain exponentially small on a
smaller complex polydisc (Step~3). For small~\(h\) their decay outweighs the loss in Cauchy's inequality, and we can
differentiate the telescoping series term by term (Step~4).

\smallskip\noindent\emph{Step 1: Dirichlet approximation and continuity.}
In either parity space let~$E_{m}$ be the lowest Dirichlet eigenvalue
on~\(\left\{d_* < m \right\},\) and write~\begin{math} E \end{math} for the lowest eigenvalue on~$\mathbb{R}^{n}.$
The sets~\(\{d_*<m\}\) are bounded, because closed Agmon balls are compact, and invariant under~$ R. $
By Lemma~\ref{lem:common-spectral} and the argument after~\eqref{eq:two-level-reduction} there is just
one level below~\(h( E_{*}+c )\) in each parity space, and it lies below~\(h( E_{*}-c ).\) So
the next eigenvalue in the whole-space sector is separated from~$E$ by at least~\(2c h.\)
A function in the form domain on~\begin{math} \{d_*<m\}, \end{math} extended by zero, is in the form domain on~$\mathbb{R}^{n}.$ By
min--max~\(E \leq E_{m + 1} \leq E_{ m },\) and
the second Dirichlet eigenvalue is also at least~\(E + 2c h.\)

For an upper bound on~$E_{m}$ take~$u$ in the sector with~\( P u = E u, \)
$\left\lVert u \right\rVert=1,$ and test with~$\chi_{m} u,$ where $\chi_{m}=\chi \left(d_{*} - m \right)$ and~$\chi$ is
smooth, one below~\(-1\) and zero above~$-1 / 2.$ Since~\(d_{*}\circ R = d_{*},\) this preserves parity. The cutoff identity
in~\eqref{eq:p2-residuals}, which holds for Lipschitz cutoffs with the same proof, gives
\begin{math} \mathfrak{p}_{\varepsilon}( \chi_{m}u, \chi_{m}u ) = E\|\chi_{m}u\|^{2} + h^{2}\|u\nabla\chi_{m}\|^{2}. \end{math} The gradient satisfies
\(\left \lvert \nabla \chi_{m} \right \rvert^{2} \le C V\) and is supported in~\begin{math} \{d_{*} \geq m-1\}. \end{math}
By the weighted estimate~\eqref{weighted-state}
at~\(\delta' = 1 / 2,\)
\begin{equation*}
 \|u\nabla\chi_{m}\|^{2} \leq C\int_{d_{*} \geq m - 1}V|u|^{2} \leq C\mathrm{e}^{-( m - 1 ) / h}\big\|\mathrm{e}^{d_{*}/( 2h )}\sqrt{V}u\big\|^{2} \leq Ch\,\mathrm{e}^{-( m - 1 ) / h} .
\end{equation*}
In the same way~\begin{math} \|\chi_{m}u\|\geq1 / 2 \end{math} for~$m\geq2$ and small~$h.$ Thus
\begin{equation}\label{eq:dirichlet-approximation}
  0 \leq E_{m} - E \leq h^{2} \frac{\left \lVert u \nabla \chi_{m} \right \rVert^{2}}{\left \lVert u
    \chi_{m} \right \rVert^{2}} \leq C h^{3} \exp \left ( -\tfrac{m - 1}{h} \right ).
\end{equation}
On a fixed bounded set~$A$ and~$V$ are bounded. The form domain there is~\(H^{1}_{0}\) for all~$h, \varepsilon,$ and the form
depends continuously on the parameters relative to the~$H^{1}$ norm. So~$E_{m}$ is continuous. By~\eqref{eq:dirichlet-approximation}
the convergence~$E_{m} \to E$ is locally uniform for small~$h,$ so~$E$ is continuous. The
bound also gives a gap of at least $c h / 2$ above~$E_{m}$ for all~\(m \geq m_{0},\)
with~$m_{0}$ large and independent of~$h.$

\smallskip\noindent\emph{Step 2: holomorphy on a shrinking polydisc.}
Near the wells pass to reflected radial gauges, with gauge functions cut off in disjoint well balls as in \S\ref{sec:proofs}. The factor
\(\exp( -\mathrm{i}\varepsilon f / h )\) is even, so parity is preserved, and the eigenvalues do not
change. Near a well now~\begin{math} |A| \leq C|x - a| \leq C\sqrt{V}. \end{math} In a bounded region away from the wells~$A$ is
bounded and~$V$ is bounded below. With the growth condition~\eqref{eq:growth-in-agmon-distance} we get
\(\left \lvert A \right \rvert \leq C \mathrm{e}^{b m} \sqrt{V}\)
on~\(\left\{ d_{*} < m \right\}.\) Introduce parameters \begin{math} h = h_{0} \left ( 1 + t_{1} \right ), \end{math}
\(\varepsilon = \varepsilon_{0} + t_{2}\) and let~\(P_{m} \left ( t \right ),\)
\(D \left ( t \right )\) denote the sector operator and the magnetic momentum, now for~\(t \in \mathbb{C}^{2}.\) For fixed~$m$ the
form domain is independent of~$t$ and the form is polynomial in~$t.$ For holomorphy of the resolvent in each variable see
Kato~\cite[Chap.~VII, Theorem~4.2]{KatoPT} or~\cite[Theorem~0.1]{VV}. We need the size of the
neighborhood as~$m$ increases, so we repeat the argument with constants. With~\(D = D \left ( 0 \right )\)
and~\begin{math} Q \coloneqq P_{m} \left ( 0 \right ) + h_{0}, \end{math}
\begin{equation*}
  D \left ( t \right ) = \left ( 1 + t_{1} \right ) D + \left ( \varepsilon_{0} t_{1} - t_{2} \right ) A,
    \qquad \left \lVert D Q^{-1 / 2} \right \rVert \leq 1, \qquad \left \lVert A Q^{-1 / 2}
    \right \rVert \leq C \mathrm{e}^{b m}.
\end{equation*}
For the first identity insert~\begin{math} -\mathrm{i}h_{0}\nabla = D + \varepsilon_{0}A. \end{math} The two bounds say
that~\(\|Du\|^{2}\) and~\(\|\sqrt{V}u\|^{2}\) are at most~\(\langle u, Qu\rangle.\) We claim that,
for \begin{math} \left \lvert z - E_{m} \left ( 0 \right ) \right \rvert = c h_{0} / 3, \end{math}
\begin{align*}
  \left \lVert Q^{-1 / 2} \left ( P_{m} \left ( t \right ) - P_{m} \left ( 0 \right ) \right ) Q^{-1 / 2}
    \right \rVert & \leq C \left ( \left \lvert t \right \rvert \mathrm{e}^{b m} + \left \lvert t
    \right \rvert^{2} \mathrm{e}^{2 b m} \right ), \\
  \left \lVert Q^{1 / 2} \left ( P_{m} \left ( 0 \right ) - z \right )^{-1} Q^{1 / 2} \right \rVert & \leq 
    C.
\end{align*}
Here the first operator is defined by its form. For the first line write~\(D( t ) = D + \mathcal{E}( t )\) and expand
\begin{math} \left \langle D \left ( \bar{t} \right ) u, D \left ( t \right ) v \right \rangle. \end{math} Each term
contains one or two factors~$\mathcal{E},$ and \begin{math} \|\mathcal{E}( t )Q^{-1 / 2}\| \leq C|t|\mathrm{e}^{bm}. \end{math} For the second
line use the spectral theorem. The norm is the supremum of \begin{math} \left ( s + h_{0} \right ) / \left \lvert s - z \right \rvert \end{math} over the
spectrum of~\(P_{m} \left ( 0 \right ).\) By the gap in Step~1, \(|s - z| \geq ch_{0} / 6\) there. This gives a bound for~\(s \leq C'h_{0}.\)
For~\(s \geq C'h_{0}\geq2|z|\) we have~\(|s - z| \geq s / 2.\)

Now let
\begin{math} \max \left \lvert t_{j} \right \rvert < r_{m} \coloneqq \delta \mathrm{e}^{-b m} \end{math}
with~\begin{math} \delta \end{math} small. Write
\[
 Q^{-1/2}(P_m(t) - z)Q^{-1/2}=Q^{-1/2}(P_m(0) - z)Q^{-1/2}+K_t,\qquad K_t=Q^{-1/2}(P_m(t) - P_m(0))Q^{-1/2}.
\]
The product of the norms of~\(K_{t}\) and of the inverse of the first operator is less than~\begin{math} 1/2. \end{math} By the Neumann series the circle stays
in the resolvent set, and the resolvent on it is holomorphic in~\begin{math} t. \end{math} The enclosed spectral projection, a contour integral of the
resolvent, is holomorphic. Its rank is constant, hence one. Thus the enclosed eigenvalue~$E_m \left(t \right)$
is holomorphic there, being the trace of~\begin{math} P_m(t) \end{math} times the projection, and \begin{math} \left \lvert E_{m} \left ( t \right ) \right \rvert \leq C h_{0}. \end{math}
For real~$t$ it is the lowest eigenvalue in the sector. Indeed the same estimate holds for
real~\begin{math} z \leq E_{m}( 0 ) - ch_{0} / 3, \end{math} so no spectrum appears below the circle.

\smallskip\noindent\emph{Step 3: from the real slice to a complex polydisc.}
The difficulty in differentiating the limit in~\eqref{eq:dirichlet-approximation}
is the radius of this polydisc. Indeed, Cauchy's inequality gives, for a multiindex~$\alpha,$
\begin{equation*}
 \left \lvert\partial_{t}^{\alpha} E_{m}( 0 )\right \rvert
 \leq C h_{0}\,\alpha!\,r_{m}^{-|\alpha|}
 = C h_{0}\,\alpha!\,\delta^{-|\alpha|}\mathrm{e}^{bm|\alpha|}.
\end{equation*}
For~\(b \left \lvert \alpha \right \rvert > 0\) the bound grows exponentially in~$m.$
We shall pay the same price for differentiating~\(E_{m + 1} - E_{m},\)
but on the real slice we gain exponential decay by~\eqref{eq:dirichlet-approximation}.
We have to show that a fixed fraction of this decay survives on a complex polydisc of radius
\(r_{m + 1} / 4.\)

Here is the elementary estimate we use. Let~$a \leq A$ be real numbers and let~$f$
be holomorphic in~\(|z|<1,\) with~\(\log|f| \leq A\) in the disc and
\(\log|f| \leq a\) on~\(( -1, 1 ).\) Then
\begin{equation}\label{eq:two-constants}
 \log|f( x + \mathrm{i} y )| \leq A - ( A - a )\big( 1 - x^{2} + y^{2} - 2|y|\big ).
\end{equation}
To prove it, call the factor multiplying~$A - a$ on the right~\begin{math} H( x, y ) = 1 - x^{2} + y^{2} - 2|y|. \end{math} It is harmonic separately for
$y>0$ and~$y<0,$ since~\(x^{2} - y^{2}\) and~$y$ are harmonic. On the
diameter~\(H = 1 - x^{2}\leq1,\) so the right side of~\eqref{eq:two-constants} is at least~$a.$ On the circular arcs~\(x^{2} + y^{2} = 1\)
and~\begin{math} H = 2|y|( |y|-1 )\leq0, \end{math} so the right side is at least~$A.$ Thus~$\log|f|$ minus the right side is
subharmonic in each half-disc with nonpositive boundary values, taken as upper limits. The maximum
principle in the two half-discs proves~\eqref{eq:two-constants}.
For~\(|z|\leq1 / 4\) we can use~\begin{math} 1 - 1 / 16 - 1 / 2 = 7 / 16 \end{math} as a lower bound
for~$H.$

Apply this estimate to
\begin{math} f( t ) = \left ( E_{m + 1} - E_{m} \right ) \left ( r_{m + 1} t \right ), \end{math} which is holomorphic for~\begin{math} |t_{1}|,|t_{2}|<1 \end{math} since~\(r_{m + 1} \leq r_{m}.\) By Step~2
we can take~\(A = \log( Ch_{0} ).\) For real~$t$ we have~\begin{math} 0 \leq E_{m} - E_{m + 1} \leq E_{m} - E, \end{math} and~\(h\leq2h_{0}.\)
Hence~\eqref{eq:dirichlet-approximation} allows~\begin{math} a = \log( Ch_{0} ) - ( m - 1 ) / ( 2h_{0} ). \end{math}
First fix a real~$t_{2}$ and use the estimate in~$t_{1}.$ For~\(|t_{1}|\leq1 / 4\) it gives~\begin{math} \log|f| \leq A - \tfrac7{16}( A - a ). \end{math}
Then fix such a complex~$t_{1}$ and use it in~$t_{2},$ with the bound just obtained on the
diameter. Together the two
applications retain a fraction~\(\left ( 7 / 16 \right )^{2}\) of $A - a$ in the logarithm.
Thus, for some~$c'>0$ and~\(m \geq m_{0}\geq2,\)
\[
 |E_{m+1}-E_m|\leq C h_{0} \exp \left( -c' m / h_{0} \right)\qquad\text{for }\max|t_j|\leq r_{m+1}/4 .
\]

\smallskip\noindent\emph{Step 4: summation.}
By Cauchy's
inequalities, for~\(\alpha = \left ( j, k \right ),\)
\begin{equation*}
  \left \lvert \partial_{t}^{\alpha} \left ( E_{m + 1} - E_{m} \right ) \left ( 0 \right ) \right \rvert
 \leq C \alpha! \left ( 4 / r_{m + 1} \right )^{\left \lvert \alpha \right \rvert } h_{0} \exp \left (
    -\tfrac{c' m}{h_{0}} \right ).
\end{equation*}
Here~\begin{math} r_{m + 1}^{-|\alpha|} = \delta^{-|\alpha|}\mathrm{e}^{b( m + 1 )|\alpha|}. \end{math}
For~\begin{math} c' / h_{0} > b \left \lvert \alpha \right \rvert + 1 \end{math} the last bound is therefore at most
\begin{math} C^{1 + \left \lvert \alpha \right \rvert } \alpha!h_{0} \mathrm{e}^{-m}. \end{math} This condition holds
if~\begin{math} ( 1 + j + k )h_{0}<c \end{math} with~$c$ small. The constants do not depend on the base point~\(( h_{0}, \varepsilon_{0} ),\) so the series of derivatives
of
\begin{equation*}
 E = E_{m_{0}} + \sum_{m \geq m_{0}}( E_{m + 1} - E_{m} )
\end{equation*}
converges uniformly near each real base point, for all orders up to~$|\alpha|.$ This permits termwise differentiation. With Cauchy's bound on~\(E_{m_{0}},\) where~\(r_{m_{0}}\) is
a fixed number, we get \begin{math} |\partial_{t}^{\alpha} E| \leq C^{1+|\alpha|}\alpha!\,h_{0}. \end{math} This is
the assertion since~\begin{math} \partial_{t_{1}} = h_{0} \partial_{h} \end{math} and
\(\partial_{t_{2}} = \partial_{\varepsilon}.\)

\smallskip\noindent\emph{Step 5: the last statement.}
Under~\eqref{hyp:confinement} we have~\(\sqrt{V_{\rho}} \geq c>0\) for~\(|x| \geq R_{0},\) uniformly
in~$\rho.$ A path from a well to~$x$ therefore has Agmon length at least~\(c( |x|-R_{0} ).\) So~\begin{math} |x| \leq R_{0} + d_{*}( x ) / c. \end{math} As~\(1 + V_{\rho} \leq CV_{\rho}\) there,
\eqref{growth} gives \begin{math} |A| \leq C\mathrm{e}^{( b / c )d_{*}}\sqrt{V_{\rho}}, \end{math} which
is~\eqref{eq:growth-in-agmon-distance} with another~$b.$ The gaps and constants used above are uniform in~$\rho.$
\end{proof}

\smallskip\noindent\emph{Differentiating the exponentially small error.}
Finally the error~\begin{math} R_{h} \coloneqq \Delta_{h}^{\mathrm{sgn}} + 2 \operatorname{Re} w \end{math} is
exponentially small by~\eqref{eq:two-level-reduction}. To retain this accuracy for a fixed
number of derivatives, we combine the bound on~$R_{h}$ with a polynomial bound on a higher
derivative. Take~\(\partial = \partial_{h}\) or~$\partial_{\varepsilon}$ and
\begin{math} \ell_{h} \coloneqq \exp \left ( - \left ( S + c \right ) / \left ( k h \right ) \right ). \end{math}
For~$0 \leq j < k$ we have
\begin{equation}\label{eq:interpolation}
  \left \lvert \partial^{j} R_{h} \right \rvert \leq C_{k} \left ( \ell_{h}^{-j} \sup \left \lvert R_{h}
    \right \rvert + \ell_{h}^{k - j} \sup \left \lvert \partial^{k} R_{h} \right \rvert \right ),
\end{equation}
where the suprema are over increments of the variable in~\begin{math} \left [ 0, \left ( k - 1 \right ) \ell_{h} \right ]. \end{math}
In fact, at the increments~$m \ell_{h}$ with~\(m = 0, \ldots, k - 1\) Taylor's formula gives
\begin{equation*}
 R_{h}( \,\cdot + m\ell_{h} ) = \sum_{j = 0}^{k - 1}\frac{m^{j}}{j!}\,\ell_{h}^{j}\partial^{j}R_{h}
 +\mathcal{O}_{k} \left ( \ell_{h}^{k} \sup \left \lvert \partial^{k} R_{h} \right \rvert \right ).
\end{equation*}
These are~$k$ linear equations for the~$k$ unknowns~\begin{math} \ell_{h}^{j}\partial^{j}R_{h} / j!. \end{math} Their matrix~\(( m^{j} )\) is a
Vandermonde matrix with distinct nodes, hence invertible with a bound depending only on~$k.$
Thus \begin{math} |\ell_{h}^{j}\partial^{j}R_{h}| \leq C_{k}( \sup|R_{h}|+\ell_{h}^{k}\sup|\partial^{k}R_{h}| ), \end{math} which is~\eqref{eq:interpolation}.

The reason for the choice of~$\ell_{h}$ in~\eqref{eq:interpolation} is the exact balance
\begin{equation*}
  \ell_{h}^{-j} \mathrm{e}^{- \left ( S + c \right ) / h} = \ell_{h}^{k - j} = \exp\! \left (
    -\frac{\left ( 1 - j / k \right ) \left ( S + c \right )}{h} \right ).
\end{equation*}
For fixed~$j$ the exponent exceeds~\begin{math} S \end{math} precisely if~\begin{math} c>j(S+c)/k. \end{math} Taking~\begin{math}k > j \left ( S + c \right ) / c\end{math} leaves a strictly positive margin
above~$ S, $ enough to absorb any fixed power of~\begin{math} h^{-1}. \end{math}

It remains to show that \(\sup \left\lvert \partial^k R_h \right\rvert \le C_k h^{-N_k}.\)
For~$\Delta_h^{\mathrm{sgn}}=E_--E_+$ this is
Lemma~\ref{lem:parity-eigenvalues}. For~\(w\) use the
resolvent argument of Step~2 of its proof on the bounded domains~\begin{math} U_\pm. \end{math} There~\begin{math} A \end{math} is bounded
and~\begin{math} Q=P(0)+h_0 \ge h_0,\end{math} so~$\|AQ^{-1/2}\| \le Ch_0^{-1/2}.$ The projection\nobreakspace \ensuremath{\mathcal P_ \pm (t)} onto the
ground state is therefore holomorphic for~\ensuremath{\vert t\vert <\delta\sqrt{h_{0}}.} On the contour the resolvents at~\ensuremath{t} and at~\ensuremath{0}
differ by at most~\ensuremath{C\delta / h_{0},} and the contour has length~\ensuremath{\mathcal {O}( h_{0} ).} So~\ensuremath{\|\mathcal{P}_{-}\lparen t\rparen - \mathcal{P}_{-}\lparen 0\rparen \| \leq C\delta,} and for
small~\ensuremath{\delta} the scalar product under the root below has distance at most\nobreakspace \ensuremath{\tfrac{1}{2}} from one. Put
\begin{equation*}
 \varphi_{-}\lparen t\rparen = \frac{\mathcal{P}_{-}\lparen t\rparen \varphi_{-}\lparen 0\rparen }{\langle\varphi_{-}\lparen 0\rparen , \mathcal{P}_{-}\lparen t\rparen \varphi_{-}\lparen 0\rparen \rangle^{1 / 2}}, \qquad
 \varphi_{+}\lparen t\rparen = \Pi\varphi_{-}\lparen t\rparen .
\end{equation*}
For real\nobreakspace \ensuremath{t} these are normalized ground states, because\nobreakspace \ensuremath{\mathcal{P}_{-}\lparen t \rparen} is then an orthogonal projection. Other
choices of the reflected states differ from these by a common phase, which
cancels in the integrand~\eqref{eq:local-flux} of~\begin{math} w. \end{math} For complex\nobreakspace \ensuremath{t} they solve elliptic equations with bounded
coefficients after scaling by\nobreakspace \ensuremath{h_{0},} and division by~\ensuremath{\lparen 1 + t_{1} \rparen ^{2},} so the interior estimate~\eqref{eq:interior-estimate} on~\ensuremath{h_{0}}-balls
bounds them and their gradients near the section by\nobreakspace \ensuremath{Ch_{0}^{-N}.} Replacing the conjugate
of\nobreakspace \ensuremath{\varphi_{-}\lparen t \rparen} by that of\nobreakspace \ensuremath{\varphi_{-}\lparen \bar{t}\rparen} we obtain a holomorphic
extension of\nobreakspace \ensuremath{w} bounded by\nobreakspace \ensuremath{Ch_0^{-N}.} Cauchy's inequality on a disc of radius\nobreakspace \ensuremath{\delta\sqrt {h_{0}} / 2} gives the polynomial bound for the derivatives.
Since\nobreakspace \begin{math} 1 / h \end{math} varies
by\nobreakspace \ensuremath{o \left ( 1 \right )} over the increments in~\eqref{eq:interpolation}, the bound~\eqref{eq:two-level-reduction} holds
for\nobreakspace \ensuremath{\sup|R_h|} with a larger constant. We conclude that
\[
  \left\lvert \partial^j R_h \right\rvert \le C_k h^{-N_k} \exp \left(-\frac{\left(k-j
    \right) \left(S+c \right)}{k h} \right)=\mathcal O \left(\exp \left(-\tfrac{S+c'}{h} \right)
    \right)
\]
for some~\ensuremath{c' > 0} provided \ensuremath{k > j \left ( S + c \right ) / c.}

\section{Tunneling in weak magnetic fields}\label{sec:weak-magnetic-fields}
In the \hyperlink{current-def}{surface integral} both well states are exponentially small. To
determine the coefficient of the gap we estimate each state and its normal derivative
relative to the positive Dirichlet ground state at zero field.

\subsection{The ground state of a single well and its amplitude}\label{sec:single-well}
We need pointwise bounds for one-well states which are sharp up to a factor close to one. The \begin{math} L^2 \end{math} weights
of \S\ref{sec:common-reduction} lose an arbitrarily small exponential factor and do not suffice.
Instead we compare with explicit functions by means of the maximum principle. The first step is to pass from a
complex-valued equation to an inequality for the modulus.

\smallskip\noindent\emph{Kato's inequality.}
To control the modulus of a complex error by a real supersolution we use Kato's
inequality~\cite{KatoMagnetic}. For a metric connection see Braverman, Milatovic and
Shubin~\cite[Theorem~5.7, (5.6)]{BMS}. We give the argument for complex fields and the rough
coefficients of \S\ref{sec:singular-perturbations}. Put\nobreakspace \begin{math} D = -\mathrm{i} h \nabla - A_{0} \end{math}
with\nobreakspace \begin{math} A_0 \end{math} real in\nobreakspace \begin{math} L^2_{\mathrm{loc}}. \end{math} Suppose \begin{math} 0 \leq V \in L^{1}_{\mathrm{loc}} \end{math}
and\nobreakspace \begin{math} B' \end{math} is real with\nobreakspace \begin{math} B',\operatorname{div} B' \end{math} bounded. For\nobreakspace \begin{math} b \in \mathbb{R} \end{math} and\nobreakspace \begin{math} E \end{math}
locally in the form domain, i.e., \begin{math} E, DE, \sqrt{V}E \in L^{2}_{\mathrm{loc}}, \end{math}
\begin{equation}\label{eq:kato-inequality}
  \begin{split}
    \left( \left( D - \mathrm{i} b B' \right)^{2} + V - \mu \right) E = G \in L^{1}_{\mathrm{loc}} &\ \Longrightarrow\ L \left\lvert E \right\rvert \leq \left\lvert G \right\rvert, \\
    L & \coloneqq -h^{2} \Delta + V - \operatorname{Re} \mu - 2 h b B' \cdot \nabla - h b
      \operatorname{div} B' - b^{2} \left\lvert B' \right\rvert^{2}.
  \end{split}
\end{equation}
The inequality is distributional. We shall take
\begin{math} A_{0} = \left ( \operatorname{Re} \varepsilon \right ) B', \end{math}
\begin{math} b = \operatorname {Im} \varepsilon \end{math} for the continuation in\nobreakspace \begin{math} \varepsilon. \end{math} Then\nobreakspace \begin{math} D - \mathrm {i}bB'=-\mathrm {i}h\nabla - \varepsilon B'. \end{math}

The idea is to test the equation against a regularization of\nobreakspace \begin{math} E/|E| \end{math} and to take real
parts. For\nobreakspace \begin{math} \delta>0 \end{math} put~\begin{math} r = \left ( \left \lvert E \right \rvert^{2} + \delta^{2} \right )^{1 / 2}. \end{math} Let~\(0 \leq \chi \in C_{c}^{\infty}\) and
take the test function~\(\chi E/r.\)

\emph{Derivatives of~\(r\) and~$E / r.$} Since~\(E \in L^{2}_{\mathrm {loc}}\) and~\begin{math} A_{0} \in L^{2}_{\mathrm {loc}}, \end{math} \( \nabla E \in L^{1}_{\mathrm{loc}} \) and
the chain rule applies to~$ r $ and~$E/r,$ which are smooth functions of~\begin{math} E \end{math} with bounded derivatives. The real
vector potential contributes nothing to
\(\operatorname{Re} \left(\mathrm i \bar E\,D E \right)=h\operatorname{Re}(\bar E\nabla E)=\tfrac h2\nabla|E|^2=hr\nabla r.\) Hence
\begin{equation*}
  h \nabla r = \operatorname{Re} \left ( \mathrm{i} \bar{E} D E \right ) / r, \qquad D \left ( E / r
    \right ) = D E / r + \mathrm{i} h E \nabla r / r^{2}.
\end{equation*}
In particular
\begin{equation}\label{eq:p2-diamagnetic}
h \left \lvert \nabla r \right \rvert \leq \left \lvert E \right \rvert \left \lvert D E \right \rvert /
r \leq \left \lvert D E \right \rvert .
\end{equation}

\emph{The test is admissible.} The equation is given for test functions in~\(C_{c}^{\infty}.\) The function~\(\varPsi = \chi E / r\) is
bounded with compact support, \(D\varPsi \in L^{2}\) and~\(\sqrt{V}\varPsi \in L^{2}.\) Since~\(A_{0}\varPsi \in L^{2},\) also~\(\nabla\varPsi \in L^{2}.\) Mollify~$\varPsi.$ Along a sequence the mollifications converge to~$\varPsi$
in~$H^{1}$ and a.e., with a common bound and a common compact support. By dominated convergence they converge also after multiplication
by~$A_{0}$ or~$\sqrt{V}$ in~$L^{2},$ and in the pairing with~\(G \in L^{1}_{\mathrm{loc}}.\) So the equation may be tested with~$\varPsi.$

\emph{The two kinetic terms.} By the product rule, \begin{math} D( \chi E / r ) = \chi D( E / r ) - \mathrm{i}h( E / r )\nabla\chi. \end{math} With the formulas for~$\nabla r$
and~\(D( E / r )\) we get
\begin{align*}
 \operatorname{Re}\big( \overline{-\mathrm{i}hE / r}\,\nabla\chi\cdot DE\big )&=\nabla\chi\cdot\operatorname{Re}( \mathrm{i}h\bar{E}DE ) / r = h^{2}\nabla\chi\cdot\nabla r, \\
 \operatorname{Re}\big( \overline{D( E / r )}\cdot DE\big )&=\frac{|DE|^{2}}r - \frac{h\nabla r\cdot\operatorname{Re}( \mathrm{i}\bar{E}DE )}{r^{2}} = \frac{|DE|^{2} - h^{2}|\nabla r|^{2}}r .
\end{align*}
For the terms with~$b$ expand
\begin{equation*}
 ( D - \mathrm{i}bB' )^{2}E - D^{2}E=-2\mathrm{i}bB'\cdot DE - hb( \operatorname{div}B' )E - b^{2}|B'|^{2}E ,
\end{equation*}
using~\begin{math} D\cdot( B'E ) = B'\cdot DE - \mathrm{i}h( \operatorname{div}B' )E. \end{math} Multiply by~$\chi\bar{E} / r$ and note
that~\begin{math} \operatorname{Re}( -2\mathrm{i}b\bar{E}B'\cdot DE )=-2hb\,rB'\cdot\nabla r. \end{math} Thus
\begin{align*}
  \operatorname{Re} \left \langle D \left ( \chi E / r \right ), D E \right \rangle & = h^{2} \int
    \nabla \chi \cdot \nabla r + \int \frac{\chi}{r} \left ( \left \lvert D E \right \rvert^{2} - h^{2}
    \left \lvert \nabla r \right \rvert^{2} \right ) \geq h^{2} \int \nabla \chi \cdot \nabla r, \\
  \operatorname{Re} \left \langle \chi E / r, \left ( \left ( D - \mathrm{i} b B' \right )^{2} - D^{2}
    \right ) E \right \rangle & = -2 h b \int \chi B' \cdot \nabla r - \int \frac{\chi \left \lvert E
    \right \rvert^{2}}{r} \left ( h b \operatorname{div} B' + b^{2} \left \lvert B' \right \rvert^{2}
    \right ).
\end{align*}
The inequality in the first line is~\eqref{eq:p2-diamagnetic}. This is where the sign in~\eqref{eq:kato-inequality} comes from.

\emph{Conclusion.} The sum of the two lines and of~\begin{math} \int( V - \operatorname{Re}\mu )\chi|E|^{2} / r \end{math} equals~\begin{math} \operatorname{Re}\int\chi\bar{E}G / r \leq \int\chi|G|. \end{math} Now
let~$\delta \downarrow 0.$ Then~\(0 \leq r-|E| \leq \delta,\) so~\(r \to |E|\) uniformly. In the terms containing~$\nabla r$ integrate by parts to
move the derivative to~$\chi$ and~$\chi B'.$ In the others~\begin{math} |E|^{2} / r \leq |E|, \end{math} and~\begin{math} V|E|=\sqrt{V}\,\sqrt{V}|E| \in L^{1}_{\mathrm{loc}}, \end{math}
so dominated convergence applies. The limit is~\eqref{eq:kato-inequality} tested against~$\chi.$

\smallskip\noindent\emph{The comparison principle.}
Suppose that~$f$ is real, $L f \leq 0$ in a bounded domain and~\begin{math} f_{+} = \max \left ( f, 0 \right ) \in H^{1}_{0}. \end{math} Test
against~$f_{+},$ which is a limit in~$H^{1}$ of nonnegative test functions. The drift contributes
\begin{equation*}
-2hb\int f_{+}B'\cdot\nabla f=- h b \int B' \cdot \nabla \left ( f_{+}^{2} \right ) = h b \int \left ( \operatorname{div} B'
\right ) f_{+}^{2},
\end{equation*}
which cancels the divergence term in~$L.$ Hence
\begin{equation*}
  h^{2} \left \lVert \nabla f_{+} \right \rVert^{2} + \int \left ( V - \operatorname{Re} \mu - b^{2}
    \left \lvert B' \right \rvert^{2} \right ) f_{+}^{2} \leq 0.
\end{equation*}
It follows that~\(f_{+}=0,\) i.e., $f \leq 0,$
if~\begin{math} V - \operatorname{Re} \mu - b^{2} \left \lvert B' \right \rvert^{2} > 0 \end{math} in the comparison
domain. We use this with~\(f=|E|-g,\) where~\(Lg \geq |G|\) and~\(g \geq |E|\) on the boundary. We call such a~$g$ a supersolution.

To construct supersolutions near the well we write them as~$vf$ with \begin{math} v = h^{-n / 4} \mathrm{e}^{-d / h} a, \end{math} $a > 0,$
where~$d$ is the Agmon distance to the well and~$p = \nabla d.$ By the product rule
\begin{math} L( vf ) - fLv=-h^{2}( 2\nabla v\cdot\nabla f + v\Delta f ) - 2hbvB'\cdot\nabla f, \end{math} and~\(\nabla\log v=-p / h + \nabla\log a.\) Therefore
\begin{equation}\label{eq:conjugated-operator}
  \frac{L \left ( v f \right ) - f L v}{h v} = 2 \left ( p - h \nabla \log a - b B' \right ) \cdot
    \nabla f - h \Delta f.
\end{equation}
The leading part is the derivative of~$f$ along the flow of~$2p.$ It is called the transport term.

\smallskip\noindent\emph{A weight for the outer boundary.}
Fix a compact set~$K$ and a domain~$\Omega$ as in~\eqref{eq:strict-distance-inequality},
with~\begin{math} d = d_{V} \left ( a, \cdot \right ). \end{math} Thus~$\Omega$ is contained in the tube and contains~$K$ with all its minimizing arcs. On~$\partial\Omega$ we only know the states up
to factors~\(\mathrm{e}^{\delta'/h}.\) To control these boundary values without
affecting the leading term on~$K,$ we use the length of the shortest detour
through~$\partial \Omega,$
\begin{math} d_{\partial} \left ( x \right ) \coloneqq \min_{y \in \partial \Omega} \left\{ d \left ( y \right ) +
d_{V} \left ( y, x \right ) \right\}. \end{math}
On~$\partial \Omega$ we have~\(d_{\partial} = d,\) by taking~$y = x$ and by the triangle inequality. Also
\begin{math} \left \lvert d_{\partial} \left ( x \right ) - d_{\partial} \left ( y \right ) \right \rvert \leq d_{V}
\left ( x, y \right ). \end{math}
We can choose~\(\beta, c > 0\) and a smooth real~$\Phi,$ constant near~$a,$ with
\begin{equation}\label{eq:boundary-weight}
  \Phi \geq d + c \text{ on } K, \qquad \Phi \leq d - c \text{ on } \partial \Omega, \qquad \left\lvert \nabla \Phi \right\rvert \leq \left( 1 - \beta \right) \sqrt{V}.
\end{equation}
To construct~$\Phi$ start with \begin{math} f \coloneqq \left ( 1 - 2 \beta \right ) d_{\partial}. \end{math} By the strict
inequality~\eqref{eq:strict-distance-inequality} \(d_{\partial} \geq d + c\) on~$K,$ so~\(f \geq d + c / 2\) there for small~$\beta.$ On~$\partial\Omega$
we have~\begin{math} f = d - 2\beta d \leq d - 2\beta\min_{\partial\Omega}d, \end{math} and~\(\min_{\partial \Omega} d > 0.\) As for~$d_{\Omega}$ in \S\ref{sec:common-reduction},
\begin{math} \left \lvert \nabla f \right \rvert \leq \left ( 1 - 2 \beta \right ) \sqrt{V} \end{math} a.e. Next compose~$f$ with the contraction
\begin{equation*}
t \mapsto f \left ( a \right ) + \operatorname{sgn} \left ( t - f \left ( a \right ) \right ) \left (
\left \lvert t - f \left ( a \right ) \right \rvert - \delta \right )_{+} .
\end{equation*}
It is constant for~\(|t - f( a )| \leq \delta.\) The composition is constant near~$a,$ its values differ from those of~\(f\) by at most~$ \delta, $ and the
gradient bound is preserved. Finally mollify at a scale much smaller than~$ \delta $ and than the radius of the ball where the function is constant. Off a smaller ball~$\sqrt{V}$ is continuous and bounded
below, so the gradient bound holds with~\(1-\beta\) in place of~$1 - 2\beta.$ For small~$\delta$ all three properties in~\eqref{eq:boundary-weight} hold with a smaller~$c.$

We check that~\begin{math} \mathrm e^{-\Phi/h} \end{math} is a supersolution. For~$\mu=\mathcal O \left(h \right)$ and~\(d \geq R^{2} h\) we have
\begin{equation*}
  \mathrm{e}^{\Phi / h} L \left ( \exp \left ( -\tfrac{\Phi}{h} \right ) \right ) = V - \left \lvert
    \nabla \Phi - b B' \right \rvert^{2} - \operatorname{Re} \mu + h \Delta \Phi - h b
    \operatorname{div} B' > 0.
\end{equation*}
The equality is a direct computation: \(-h^{2}\Delta\) contributes~\(-|\nabla\Phi|^{2} + h\Delta\Phi\) and the drift~\(2bB'\cdot\nabla\Phi.\) For the sign we use two properties of~$b, B'$ that hold in our applications. Away
from the well \begin{math} \left \lvert b B' \right \rvert + h \left \lvert b \operatorname{div} B' \right \rvert = o \left ( 1
\right ). \end{math} Since~\begin{math} 1 - ( 1 - \beta )^{2} \geq \beta, \end{math} the right side is there at least \(\beta V - o \left ( 1 \right )>0.\)
Near the well~$\nabla \Phi = 0$ and
\begin{math} b^{2} \left \lvert B' \right \rvert^{2} + h \left \lvert b \operatorname{div} B' \right \rvert \leq V
/ 2 + C h. \end{math}
There the right side is at least~\(V / 2 - C h,\) which is positive for large~$R$ since~\(V \asymp d \geq R^{2}h.\)

By~\eqref{eq:boundary-weight}, \begin{math} \Phi \leq d - c \leq ( 1 - \delta' )d \end{math} on~$\partial\Omega$ for small~\(\delta' > 0,\) and~$\Phi \geq d + c$ on~$K.$ So the supersolution
\begin{math} h^{-N} \exp \left ( -\tfrac{\Phi}{h} \right ) \end{math} dominates
\begin{math} h^{-N} \exp \left ( -\tfrac{\left ( 1 - \delta' \right ) d}{h} \right ) \end{math} on~$\partial \Omega$
and is \begin{math} \mathcal{O} \left ( \exp \left ( -\tfrac{d + c'}{h} \right ) \right ) \end{math} on~$K.$ The first property matches the
weighted estimate~\eqref{weighted-state}. By the second the boundary has no influence on~$K$ to leading order.

\smallskip\noindent\emph{The one-well states for complex fields.}
Write~\hypertarget{well-scale}{$\ell = \sqrt{h}$}. To estimate field derivatives by Cauchy's
formula we normalize the well states for complex~\(z = \varepsilon / \ell.\)
Fix~\begin{math} \left ( a, U \right ) = \left ( a_ \pm , U_ \pm \right ) \end{math} as in~\eqref{eq:well-domains}.
For the Dirichlet operator~\(P_{z} \coloneqq P_{h, \ell z}\) on~$U$
write~\(\mu_{z}, \mathcal{P}_{z}\) for the first eigenvalue and its spectral projection,
initially for~$z \in \mathbb{R}.$ Put~\(Q \coloneqq P_{0} + h,\) so
that~\begin{math} \|\sqrt{V}u\|^{2} + h\|u\|^{2} \leq \langle u, Qu\rangle. \end{math} We use two gauges, the radial gauge cut off near~$a$ and
the Coulomb gauge of \S\ref{sec:proofs} with~\(A( a ) = 0.\) They satisfy
\begin{align*}
  \left \lvert A^{\mathrm{rad}} \right \rvert & \leq C \sqrt{V}, & \quad \left \lVert A^{\mathrm{rad}}
    Q^{-1 / 2} \right \rVert & \leq C, \\
  \left \lvert A \right \rvert & \leq C D \left ( \ell \right ) \left ( \sqrt{V} + \ell \right ), &
    \left \lVert A Q^{-1 / 2} \right \rVert & \leq C D \left ( \ell \right ).
\end{align*}
Here~\begin{math} D( r ) = 1 + \int_{r}^{1}\omega( t )\,\mathrm{d}t / t \end{math} is the logarithmic factor in~\eqref{eq:coulomb-gauge}. The first line follows
from~\begin{math} |A^{\mathrm{rad}}( x )| \leq C|x - a| \end{math} near~$a$ and from~$V \geq c$ elsewhere in~$U.$ For the second line
let~\begin{math} r = \max \left ( \ell, \left \lvert x - a \right \rvert \right ). \end{math} Since~\(A \left ( a \right ) = 0,\) the bound for the oscillation in~\eqref{eq:coulomb-gauge} gives~\(|A( x )| \leq CrD( r ).\)
Now~$D$ is decreasing and~\(r \leq C( \sqrt{V} + \ell ).\) The operator bounds follow from the form bound for~$Q,$ as~\(\ell^{2} = h.\)

\emph{Continuation in~$z.$} We repeat the resolvent estimate in Step~2 of the proof of
Lemma~\ref{lem:parity-eigenvalues} on~$U.$ If~\begin{math} \|AQ^{-1 / 2}\| \leq \kappa, \end{math} then
\[
 \|Q^{-1/2}(P_z-P_0)Q^{-1/2}\|\leq C\big(|\ell z|\kappa+|\ell z|^2\kappa^2\big),\qquad
 \|Q^{1/2}(P_0-\zeta)^{-1}Q^{1/2}\|\leq C\quad\text{for }|\zeta-\mu_0|=ch .
\]
For~$|\ell z|\kappa$ small the eigenvalue and the projection continue holomorphically. The difference of the
resolvents of~$P_{z}$ and~$P_{0}$ on the circle has norm at most~\begin{math} C|\ell z|\kappa\|Q^{-1 / 2}\|^{2} \leq C|\ell z|\kappa / h, \end{math} and the circle has length~\(\mathcal{O}( h ).\) So
the projections differ by~\(\mathcal{O}( |\ell z|\kappa ).\) In the radial gauge~$\kappa = C$ and
\(\left \lvert \mu_{z} \right \rvert \leq C h\) on~\(\left \lvert \ell z \right \rvert < c.\) In the Coulomb gauge
\begin{equation}\label{eq:p2-projection-difference}
\left\lVert \mathcal{P}_{z} - \mathcal{P}_{0} \right\rVert \leq C \left\lvert \ell z \right\rvert
D \left( \ell \right)\qquad\text{for~\(\left\lvert \ell z \right\rvert D \left( \ell \right)\) small.}
\end{equation}
Thus we estimate the
energy in the radial gauge on a fixed disc in~$\varepsilon$ and the projection in the Coulomb
gauge.

\emph{The energy.} For real~$z$ the two gauges are unitarily equivalent and give the same eigenvalue. Complex conjugation maps~$P_{z}$
to~\(P_{-z},\) so~\(\mu_{z} = \mu_{-z}.\) By the identity theorem both statements persist on the common disc. In the
radial gauge~$\mu_{z}$ is therefore an even holomorphic function of~$\varepsilon = \ell z$ bounded by~$C h$ on \(\left \lvert \ell z \right \rvert < c.\)
Cauchy's estimate bounds the coefficient of~\(\left ( \ell z \right )^{2 j}\) by~\(C h c^{-2 j}.\)
Summing the geometric series from~$j = 1$ gives
\begin{equation}\label{eq:one-well-energy}
  \left \lvert \mu_{z} - \mu_{0} \right \rvert \leq C h \left \lvert \ell z \right \rvert^{2}, \qquad
    \left \lvert \ell z \right \rvert < c / 2.
\end{equation}

\emph{The phase.} To fix a common phase for all arcs from~$a,$ we project a fixed Gaussian. Set
\begin{equation*}
  G^{a} \left ( Y \right ) \coloneqq \kappa_{a} \exp \left ( -\tfrac{Y \cdot M_{a} Y}{2} \right ),
    \qquad \kappa_{a} \coloneqq \pi^{-n / 4} \left ( \det M_{a} \right )^{1 / 4}, \qquad u_{z}
    \coloneqq \frac{\mathcal{P}_{z} G_{h}^{a}}{\left \langle G_{h}^{a}, \mathcal{P}_{z} G_{h}^{a}
    \right \rangle^{1 / 2}},
\end{equation*}
where~\(G_{h}^{a}\) is \begin{math} h^{-n / 4} G^{a} \left ( \left ( x - a \right ) / \ell \right ) \end{math} cut off
near~$a$ and normalized. The function~$G^{a}$ is the normalized ground state of the
oscillator~\begin{math} -\Delta_{Y}+|M_{a}Y|^{2} \end{math} with energy~$\operatorname{tr}M_{a}.$ For real~$z$ the denominator is the norm of the numerator,
since~$\mathcal{P}_{z}$ is an orthogonal projection. For complex~$z$ we continue the square
root positive at zero. Since~\(G_{h}^{a}\) is real and conjugation takes~$P_{z}$ into~\(P_{-\bar{z}},\) we have \(\overline{u_{z}} = u_{-\bar{z}}.\)

\smallskip\noindent\emph{Approximation at the well.}
For fixed~$R$ and~\(|\ell z|D( \ell )\) small we have
\begin{equation}\label{eq:harmonic-approximation}
  \mu_{0} / h = \operatorname{tr} M_{a} + \mathcal{O} \left ( \eta \left ( \ell \right ) \right ), \qquad h^{n /
    4} u_{z} \left ( a + \ell Y \right ) = G^{a} \left ( Y \right ) + \mathcal{O}_{C^{1} \left ( \left \lvert Y
    \right \rvert \leq R \right )} \left ( \eta \left ( \ell \right ) + \left \lvert z \right \rvert \ell D
    \left ( \ell \right ) \right ).
\end{equation}
Here~\(\eta\) is the modulus of~$ D^{2}V $ at the well from \S\ref{sec:agmon-distance}. To prove this we first estimate how
well~$G_h^a$ solves the equation at~\(z=0,\) then use the spectral gap to get~$L^{ 2 }$ bounds, and finally the
interior estimate to get pointwise ones.

\emph{Zero field.} On the support of the cutoff Taylor's formula gives
\begin{equation*}
  \left \lvert h^{-1} V \left ( a + \ell Y \right ) - \left \lvert M_{a} Y \right \rvert^{2} \right \rvert
 \leq C \left \lvert Y \right \rvert^{2} \eta \left ( \ell \left \lvert Y \right \rvert \right ) \leq C
    \left ( 1 + \left \lvert Y \right \rvert \right )^{3} \eta \left ( \ell \right ).
\end{equation*}
The last step uses concavity, \begin{math} \eta( \lambda s ) \leq ( 1 + \lambda )\eta( s ). \end{math} The cutoff of the Gaussian causes only errors~\(\mathcal{O}( \mathrm{e}^{-c / h} ).\) As the Gaussian has finite moments,
\begin{math} \|( P_{0} / h - \operatorname{tr}M_{a} )G_{h}^{a}\| \leq C\eta( \ell ). \end{math} By the spectral theorem the distance
from~$\operatorname{tr}M_{a}$ to the spectrum of~\(P_{0} / h\) is at most this norm. By Lemma~\ref{lem:common-spectral}
only~\(\mu_{0} / h\) is close to~$\operatorname{tr}M_{a},$ the rest of the spectrum having distance at least~$c.$ Hence
\begin{equation*}
  \left \lvert \mu_{0} / h - \operatorname{tr} M_{a} \right \rvert + \left \lVert \left ( 1 -
    \mathcal{P}_{0} \right ) G_{h}^{a} \right \rVert \leq C \left \lVert \left ( P_{0} / h -
    \operatorname{tr} M_{a} \right ) G_{h}^{a} \right \rVert \leq C' \eta \left ( \ell \right ).
\end{equation*}

\emph{The~$L^{2}$ estimate.} From the last bound and the estimate~\eqref{eq:p2-projection-difference} of~\(\mathcal{P}_{z} - \mathcal{P}_{0},\)
\begin{equation*}
 \mathcal{P}_{z}G_{h}^{a} = G_{h}^{a} - ( 1 - \mathcal{P}_{0} )G_{h}^{a} + ( \mathcal{P}_{z} - \mathcal{P}_{0} )G_{h}^{a}
 =G_{h}^{a} + \mathcal{O}_{L^{2}}\big( \eta( \ell )+|\ell z|D( \ell )\big ).
\end{equation*}
In particular \begin{math} \left \langle G_{h}^{a}, \mathcal{P}_{z} G_{h}^{a} \right \rangle = 1 + \mathcal{O}( \eta( \ell )+|\ell z|D( \ell ) ), \end{math} so
the same estimate holds for~\(u_{z} - G_{h}^{a}.\)

\emph{The~$C^{1}$ estimate.}
In the scaled variables we have, on~\(\left \lvert Y \right \rvert \leq 2 R,\)
\begin{align*}
  \ell^{-1} D_{\ell z} & = -\mathrm{i} \nabla_{Y} - z A \left ( a + \ell Y \right ), \\
  \left \lvert A \left ( a + \ell Y \right ) \right \rvert & \leq C_{R} \ell D \left ( \ell \right ),
    \qquad \left \lvert \operatorname{div}_{Y} A \left ( a + \ell Y \right ) \right \rvert \leq C \ell.
\end{align*}
The last bound holds since~$\operatorname{div}_{x}A$ is bounded in the Coulomb gauge. Use that~$G^{a}$ solves the oscillator equation. In the variable~$Y,$
\begin{align*}
 h^{-1}( P_{z} - \mu_{z} )G^{a}&=\Big( \frac{V( a + \ell Y )}h-|M_{a}Y|^{2}\Big )G^{a} + \Big( \operatorname{tr}M_{a} - \frac{\mu_{z}}h\Big )G^{a}\\
 &\quad + 2\mathrm{i}zA\cdot\nabla_{Y}G^{a} + \mathrm{i}z( \operatorname{div}_{Y}A )G^{a} + z^{2}A^{2}G^{a} .
\end{align*}
By the estimate~\eqref{eq:one-well-energy} for~\(\mu_{z} - \mu_{0}\) and the bounds just listed, \begin{math} \left ( P_{z} - \mu_{z} \right ) G_{h}^{a} \end{math} is therefore
bounded there by
\begin{math} C_{R} h^{1 - n / 4} \left ( \eta \left ( \ell \right ) + \left \lvert \ell z \right \rvert D \left (
\ell \right ) \right ). \end{math}
Since~\begin{math} ( P_{z} - \mu_{z} )u_{z} = 0, \end{math} the scaled difference~\begin{math} h^{n / 4}( u_{z} - G_{h}^{a} )( a + \ell Y ) \end{math} solves an elliptic equation with
bounded coefficients and a right hand side of size~\begin{math} C_{R}( \eta( \ell )+|\ell z|D( \ell ) ). \end{math} Its~$L^{2}$ norm has the same
bound. The interior estimate~\eqref{eq:interior-estimate} gives~\eqref{eq:harmonic-approximation}.

\smallskip\noindent\emph{The zero-field amplitude.}
At zero field~\(u_{0} > 0,\) since the ground state of~\(-h^{2}\Delta + V\) has a constant sign and~\begin{math} \langle G_{h}^{a}, u_{0}\rangle>0. \end{math} Write
\hypertarget{well-amplitude}{\begin{math} u_{0} = h^{-n / 4} \mathrm{e}^{-d / h} b_{h}, \end{math}
\(\psi \coloneqq \log b_{h}\)}. This separates the exponential decay from the amplitude~$b_{h}.$ We shall see that to leading order~$\psi$ satisfies a first-order
linear equation \begin{math} 2p\cdot\nabla\psi = \operatorname{tr}M_{a} - \Delta d, \end{math} called the transport equation. It is an ordinary
differential equation along the minimizing arcs. To find~\(b_{h} \left ( x \right )\) we therefore follow the
\hyperlink{flow}{flow}~\begin{math} X_{t} x = z_{x} \left ( -2 t \right ), \end{math} which satisfies~\begin{math} \dot{X}_{t}=-2p( X_{t} ), \end{math} to
within~\(\mathcal{O} \left ( \ell \right )\) of the well. There the value of~$b_{h}$ is known
by~\eqref{eq:harmonic-approximation}. To compare~\(b_{h} \left ( x \right )\)
and~\(b_{h} \left ( y \right )\) we may stop when the two orbits are
within~\(\mathcal{O} \left ( \ell \right )\) of \emph{each other}. This leads to the two conditions
in~\eqref{DM}. To measure the variation of the amplitude over a distance~$w,$ put
\begin{equation}\label{eq:amplitude-modulus}
  \mathcal{I} \left ( \ell, w \right ) \coloneqq \int_{0}^{\log^{+} \left ( w / \ell \right )} \min
    \left\{ \nu_{\mathrm{w}} \left ( w \mathrm{e}^{-v} \right ), \eta \left ( \mathrm{e}^{-v} \right )
    \right\} \,\mathrm{d} v,
\end{equation}
extending the moduli constantly past~$r_{0}.$

\begin{lemma}\label{lem:amplitude-estimates}
On compact subsets of the tube of \S\ref{sec:distance-from-one-well} we have
\begin{equation}\label{eq:logarithmic-derivative}
  b_{h} = h^{o \left( 1 \right)}, \qquad \ell \left\lvert \nabla \psi \right\rvert \leq C s_{h}, \qquad \ell \left\lvert \nabla \psi \left( x \right) \right\rvert \leq C \min \left\{ \nu_{\mathrm{w}} \left( \ell \right), \eta \left( \left\lvert x - a \right\rvert + \ell \right) \right\} \quad \text{near } a.
\end{equation}
Under \hyperref[DM]{\textup{(D)}} the limit is
\begin{equation}\label{fr:eq:dini-limit-weight}
  b_{0} \left ( x \right ) = \kappa_{a} \exp \left ( -\int_{0}^{\infty} \left ( \Delta d \left ( X_{t} x
    \right ) - \operatorname{tr} M_{a} \right ) \,\mathrm{d} t \right )
\end{equation}
and the error in~$b_{h}$ is bounded by a constant times
\begin{equation*}
  s_{h} + \int_{\ell}^{r_{0}} \min \left\{ \nu_{\mathrm{w}} \left ( \ell \right ), \eta \left ( s
    \right ) \right\} \frac{\mathrm{d} s}{s} + \int_{0}^{\ell} \eta \left ( s \right ) \frac{\mathrm{d}
    s}{s}.
\end{equation*}
Without \hyperref[DM]{\textup{(D)}}, for~\(\left \lvert x - y \right \rvert \leq w,\)
\begin{equation}\label{eq:amplitude-ratio}
  \left \lvert \psi \left ( x \right ) - \psi \left ( y \right ) \right \rvert \leq C \mathcal{I} \left (
    \ell, w \right ) + o \left ( 1 \right ), \qquad \ell, w \to 0,
\end{equation}
where~$\mathcal{I}$ is given in~\eqref{eq:amplitude-modulus}.
For~\(\left \lvert x - y \right \rvert \leq z w,\) $z \geq 1,$ the right hand side may be
replaced by \begin{math} C \mathcal{I} \left ( \ell, w \right ) + C \left ( 1 + \log z \right ). \end{math}
\end{lemma}

\begin{proof}
The proof has four parts. First we compare~$u_{0}$ with explicit super- and subsolutions. This
gives the crude bound~\(\psi = o( \log( 1 / h ) )\) (Step~1). Next we bound~$\nabla\psi$ by a
maximum principle in the two variables~$x, y$ (Steps~2--5). With the
gradient bound we can average the equation for~$\psi$ at scale~$\ell$ and obtain an ordinary differential equation along
the flow~$X_{t}$ (Step~6). Integrating it gives the limit~\eqref{fr:eq:dini-limit-weight} under (D) (Step~7) and
the bound~\eqref{eq:amplitude-ratio} for differences in general (Step~8).

\smallskip\noindent\emph{Equation for~$\psi.$}
Substitute~\begin{math} u_{0} = h^{-n / 4} \mathrm{e}^{-d / h + \psi} \end{math} into
\begin{math} \left ( -h^{2} \Delta + V \right ) u_{0} = \mu_{0} u_{0}. \end{math} For any function~$f$ we
have~\begin{math} \Delta\mathrm{e}^{f} = ( \Delta f+|\nabla f|^{2} )\mathrm{e}^{f}. \end{math} With~\(f=-d / h + \psi\) and~$p = \nabla d$ this gives
\begin{equation*}
 -h^{2}\Big( -\frac{\Delta d}h + \Delta\psi + \frac{|p|^{2}}{h^{2}} - \frac{2p\cdot\nabla\psi}h+|\nabla\psi|^{2}\Big ) + V = \mu_{0} .
\end{equation*}
Since~\(\left \lvert p \right \rvert^{2} = V\) by the eikonal equation~\eqref{eq:gradient-of-distance}, the terms of order
one cancel. Dividing by~$h$ we see that the
\hyperlink{well-amplitude}{logarithm} of the amplitude satisfies
\begin{equation}\label{eq:logarithmic-equation}
  2 p \cdot \nabla \psi - h \Delta \psi = \mu_{0} / h - \Delta d + h \left \lvert \nabla \psi
    \right \rvert^{2}.
\end{equation}
Here~\(d, \psi \in C^{2}\) in the tube. For~$d$ this holds since~\(p \in C^{1}.\) The function~$u_{0}$ is~$C^{2}$ by elliptic regularity, because~\(V \in C^{2},\) and it is positive.

\smallskip\noindent\emph{Regularized moduli.}
We may average~\(\eta \left ( s t \right )\) against a smooth probability density~$k( t )$ supported in~\(1 < t < 2\)
throughout the proof. By concavity~\begin{math} \eta( s ) \leq \eta( st )\leq2\eta( s ) \end{math} for these~$t,$ so this changes~$\eta$ by at most a factor two. The
average is again increasing and concave. Writing it as~\begin{math} \int\eta( u )k( u / s )\,\mathrm{d}u / s \end{math} and differentiating the kernel we get
\begin{math} \left \lvert \eta^{\left ( j \right )} \left ( s \right ) \right \rvert \leq C_{j} \eta \left ( s
\right ) s^{-j} \end{math}
for~$s > 0.$

\smallskip\noindent\emph{Step 1: size of~$\psi.$}
On~\(d \leq R^{2} h\) we have~\(|x - a| \leq C_{R}\ell.\) There~\begin{math} d( a + \ell Y ) / h = \tfrac{1}{2}Y\cdot M_{a}Y + \mathcal{O}_{R}( \eta( \ell ) ), \end{math} because~\(d( a ) = 0,\)
\(p( a ) = 0\) and~\begin{math} \|Dp( x ) - M_{a}\| \leq C\eta( |x - a| ). \end{math} By the approximation~\eqref{eq:harmonic-approximation} of~$u_{0}$ by
the Gaussian,
\begin{equation}\label{eq:p2-initial-value}
 \psi = \log \kappa_{a} + \mathcal{O}_{R} \left ( \eta \left ( \ell \right ) \right )\qquad( d \leq R^{2}h ).
\end{equation}
Outside this
region the inhomogeneous term~\(\mu_{0} / h - \Delta d\) in~\eqref{eq:logarithmic-equation} is of order at
most~\(\eta ( \sqrt{d} ).\) Indeed~\(\Delta d( a ) = \operatorname{tr}M_{a},\) so near the well
\begin{equation*}
 |\mu_{0} / h - \Delta d| \leq |\mu_{0} / h - \operatorname{tr}M_{a}|+|\operatorname{tr}M_{a} - \Delta d| \leq C\eta( \ell ) + C\eta( |x - a| ) \leq C\eta( \sqrt{d} ),
\end{equation*}
as~\(|x - a| \asymp \sqrt{d}\) and~$\sqrt{d} \geq R\ell.$ Away from the well~\(\eta( \sqrt{d} ) \geq c.\) Since \begin{math} 2 p \cdot \nabla \log \sqrt{d} = V / d \asymp 1, \end{math}
a function of~$\sqrt{d}$ whose logarithmic derivative is~$\eta( \sqrt{d} )$ balances this term. We therefore try
\begin{equation*}
  \psi_{ \pm } = \log \kappa_{a} \pm C_{R} \eta \left ( \ell \right ) \pm K \int_{R \ell}^{\sqrt{d}}
    \eta \left ( s \right ) \,\frac{\mathrm{d} s}{s}.
\end{equation*}
Differentiating, and using~$V \asymp d$ and~\(|p|^{2} = V\) on the tube, we have
\begin{equation*}
  2 p \cdot \nabla \psi_{ \pm } = \pm K \frac{V}{d} \eta \left ( \sqrt{d} \right ), \qquad h \left (
    \left \lvert \Delta \psi_{ \pm } \right \rvert + \left \lvert \nabla \psi_{ \pm } \right \rvert^{2}
    \right ) \leq C_{K} \frac{h}{d}\,\eta \left ( \sqrt{d} \right ).
\end{equation*}
For the second bound, \begin{math} \nabla\psi_ \pm = \pm K\eta( \sqrt{d} )\,p / ( 2d ) \end{math} is~\(\mathcal{O}( K\eta( \sqrt{d} ) / \sqrt{d} ).\) A further derivative costs at most~$C / \sqrt{d}$ by the bound for~$\eta'$ and
the boundedness of~\(D^{2}d.\)

For a function~\begin{math} v = h^{-n / 4}\mathrm{e}^{-d / h + \psi_{+}} \end{math} the computation leading to~\eqref{eq:logarithmic-equation} gives
\begin{equation*}
 \frac{( -h^{2}\Delta + V - \mu_{0} )v}{hv} = 2p\cdot\nabla\psi_{+}-h\Delta\psi_{+}-h|\nabla\psi_{+}|^{2} - \Big( \frac{\mu_{0}}h - \Delta d\Big )
 \geq \Big( c_{0}K - \frac{C_{K}h}d - C\Big )\eta( \sqrt{d} ),
\end{equation*}
with~\(c_{0} = \inf V / d>0.\) Choose~$K$ so large that~\(c_{0}K>2C,\) then~$R$ so large that~\begin{math} C_{K} h / d \leq C_{K} / R^{2} <C. \end{math}
Then~$v$ is a supersolution on~\(d>R^{2}h.\) For~$\psi_{-}$ the transport term and~\(-( \mu_{0} / h - \Delta d )\) sum to at most~\begin{math} ( -c_{0}K + C )\eta( \sqrt{d} ), \end{math}
while~\begin{math} -h\Delta\psi_{-} \leq C_{K}( h / d )\eta( \sqrt{d} )<C\eta( \sqrt{d} ) \end{math} and~\begin{math} -h|\nabla\psi_{-}|^{2}\leq0. \end{math} Thus \begin{math} h^{-n / 4} \exp \left ( -d / h + \psi_{-} \right ) \end{math} is a
subsolution. At~\(d = R^{2} h\) the integral in~$\psi_ \pm$ vanishes, and~\(\psi_{-} \leq \psi \leq \psi_{+}\) by~\eqref{eq:p2-initial-value} if~$C_{R}$ is large.

For the outer boundary take~\(\Omega, K, \Phi\) as in~\eqref{eq:boundary-weight}. By the weighted estimate~\eqref{weighted-state} and the pointwise bounds after~\eqref{eq:interior-estimate}, $u_{0}$
is at most~\begin{math} h^{-N}\mathrm{e}^{-( 1 - \delta' )d / h} \end{math} on~$\partial\Omega,$ hence at most~\(h^{-N}\mathrm{e}^{-\Phi / h}.\)
As~$\psi_{-} \leq C$ and~$\Phi \leq d - c$ there, the same holds for the subsolution. Now apply the comparison principle
on~\(\Omega\cap\{d>R^{2}h\}\) with~$b = 0$ to the two differences. For large~$R$ we have~\(V - \mu_{0}>0\) there. This gives
\begin{equation*}
  h^{-n / 4} \exp \left ( -d / h + \psi_{-} \right ) - h^{-N} \exp \left ( -\tfrac{\Phi}{h} \right )
 \leq u_{0} \leq h^{-n / 4} \exp \left ( -d / h + \psi_{+}\right ) + h^{-N} \exp \left (
    -\tfrac{\Phi}{h} \right ).
\end{equation*}
On~$K$ the terms with~$\Phi$ are smaller than~\begin{math} h^{-n / 4}\mathrm{e}^{-d / h} \end{math} by a factor~\(\mathrm{e}^{-c / h},\)
since~\(\Phi \geq d + c.\) By the bound for~\(|\psi_ \pm |\) given next, \begin{math} \mathrm{e}^{\psi_ \pm } = h^{o( 1 )}. \end{math} So these terms change~$\psi$ only by~\(\mathcal{O}( \mathrm{e}^{-c / h} ).\)
It follows on the smaller tube that~\begin{math} B_{0} = 1 + \sup \left \lvert \psi \right \rvert \end{math} satisfies
\begin{equation*}
  B_{0} \leq C_{R} + C \int_{\ell}^{1} \eta \left ( s \right ) \frac{\mathrm{d} s}{s} = o \left ( \log
    \left ( 1 / h \right ) \right ), \qquad \ell B_{0} \leq C \eta \left ( \ell \right ).
\end{equation*}
For the first assertion split the integral at a small fixed~$\delta_{0}.$ The part over~\(( \ell, \delta_{0} )\) is
at most~\begin{math} \eta( \delta_{0} )\log( 1 / \ell ), \end{math} the rest is bounded, and~\(\eta \left ( 0 + \right ) = 0.\) For the second use
\begin{math} \eta \left ( s \right ) / s \leq \eta \left ( \ell \right ) / \ell \end{math} for~$s \geq \ell,$ by concavity, and~\(\ell \leq \eta( \ell ).\) In
particular \begin{math} \log b_{h} = o \left ( \log \left ( 1 / h \right ) \right ), \end{math} which is the meaning
of~\begin{math} b_{h} = h^{o \left ( 1 \right )}. \end{math} From now on the number~$R$ of this step and the resulting bound for~$B_{0}$ are fixed. In Steps~2--5 the letter~$R$ denotes a new, larger parameter.

\smallskip\noindent\emph{Step 2: the two-point function.}
Differentiating~\eqref{eq:logarithmic-equation} would produce third derivatives of the Agmon distance~$d,$ which need not exist. To avoid them we
subtract~\eqref{eq:logarithmic-equation} at $x, y.$ Compare the two-point maximum principle
of Andrews and Clutterbuck~\cite[proof of Theorem~2.1]{AC}. Here the bound must also depend
on the distances of both points from the well. Write
\begin{math} [f] \coloneqq f \left ( x \right ) - f \left ( y \right ) \end{math} and put
\begin{equation*}
  s \coloneqq \frac{\left \lvert x - y \right \rvert }{\ell}, \quad \varphi \left ( s \right ) \coloneqq
    s + 1 - \mathrm{e}^{-s}, \quad D \coloneqq d \left ( x \right ) + d \left ( y \right ), \quad r
    \coloneqq \left ( D + R^{2} \ell^{2} \right )^{1 / 2}.
\end{equation*}
In Steps~2--5 the letters~$D$ and~$s$ have this meaning. The function~$\varphi$ satisfies
\begin{equation*}
 \varphi( 0 ) = 0, \qquad s \leq \varphi( s )\leq2s, \qquad 1 \leq \varphi'( s ) = 1 + \mathrm{e}^{-s}\leq2, \qquad \varphi''( s )=-\mathrm{e}^{-s} .
\end{equation*}
The linear term in~$\varphi$ controls large separations, while
\begin{math} -\varphi'' \left ( s \right ) = \mathrm{e}^{-s} \end{math} stays positive as~$s \to 0.$ The aim is a
bound~\([\psi] \leq M\sigma\varphi( s )\) with a constant~$M$ and a weight~$\sigma$ of the size expected for~\(\ell|\nabla\psi|.\) To use the
sharper modulus near the well, choose an increasing smooth $\chi,$ zero near~$0$ and one
for~$D \geq \delta,$ where \(\left\{ d \leq \delta \right\}\) lies in a ball about~$a$
with~$D p \geq c I.$ (Here~$Dp$ is the Jacobian matrix of~$p.$) Put
\begin{equation}\label{eq:weight-for-the-gradient}
  \sigma \coloneqq \mathrm{e}^{k D} \left ( \frac{\nu_{\mathrm{w}} \left ( \ell \right ) \eta \left ( r
    \right )}{\nu_{\mathrm{w}} \left ( \ell \right ) + \eta \left ( r \right )} + s_{h} \chi \left ( D
    \right ) \right ).
\end{equation}
The fraction is comparable to
\begin{math} \min \left ( \nu_{\mathrm{w}} \left ( \ell \right ), \eta \left ( r \right ) \right ). \end{math} For~$k$
fixed we have
\begin{equation}\label{eq:bounds-for-the-weight}
  \ell B_{0} \leq C \sigma, \quad \sigma \leq C_{k} s_{h}, \quad \left \lvert [\Delta d] \right \rvert
 \leq C \left ( 1 + s \right ) \sigma, \quad \left \lvert \nabla^{j}_{x, y} \sigma \right \rvert \leq 
    C_{k} \left ( \sigma / r^{j} + s_{h} \right ), \quad j = 1, 2.
\end{equation}
The constants do not depend on~$R$ as long as~\(R\ell\leq1.\) We check these in turn.

\emph{First bound.} As~$r \geq \ell$ and~\(\nu_{\mathrm{w}} \geq \eta,\) the fraction is at least~\(\tfrac{1}{2}\eta( \ell ),\) and~\(\ell B_{0} \leq C\eta( \ell )\) by Step~1. In particular
\begin{equation}\label{eq:p2-sigma-lower}
 \ell \leq \eta( \ell )\leq2\sigma .
\end{equation}

\emph{Second bound.} The fraction is at most~\(\nu_{\mathrm{w}}( \ell ) \leq Cs_{h},\) and~$\mathrm{e}^{kD}$ is bounded.

\emph{Third bound.} Let~$D<\delta,$ so both points lie in the ball. The continuity of~$Dp$ in \S\ref{sec:distance-from-one-well}, used
directly for the two points and then by way of~$a,$ gives
\begin{equation*}
\left \lvert [\Delta d] \right \rvert \leq C \min \left\{ \nu_{\mathrm{w}} \left ( \ell s \right ),
\eta \left ( C r \right ) \right\} \leq C( 1 + s )\min\{\nu_{\mathrm{w}}( \ell ), \eta( r )\},
\end{equation*}
since~\begin{math} |x - a|+|y - a| \leq Cr. \end{math}
For~$D \geq \delta$ we have~$\chi = 1$ and~\(\sigma \geq s_{h},\) while~\begin{math} |[\Delta d]| \leq C
\omega \left ( \ell s \right ) \leq C\left ( 1 + s \right ) s_{h}. \end{math}

\emph{Fourth bound.} We have~\begin{math} \nabla D = ( p( x ), p( y ) ) \end{math} and~\(|p| \leq C\sqrt{d},\) so~\(\left \lvert \nabla D \right \rvert \leq C r\)
and~\(\left \lvert \nabla^{2} D \right \rvert \leq C.\) Hence~$|\nabla r| \leq C$ and~\(|\nabla^{2}r| \leq C / r.\) The fraction is~$g( r )$ with
\begin{equation*}
 g = \frac{\nu\eta}{\nu + \eta}, \qquad g'=\frac{\nu^{2}\eta'}{( \nu + \eta )^{2}}, \qquad
 g''=\frac{\nu^{2}\eta''}{( \nu + \eta )^{2}} - \frac{2\nu^{2}\eta'^{2}}{( \nu + \eta )^{3}}, \qquad \nu = \nu_{\mathrm{w}}( \ell ).
\end{equation*}
By the bounds
\begin{math} r^{j} \left \lvert \eta^{\left ( j \right )} \left ( r \right ) \right \rvert \leq C_{j} \eta \left ( r
\right ) \end{math} we get~\begin{math} |g^{( j )}| \leq Cg / r^{j}. \end{math} Derivatives of~$\mathrm{e}^{kD}$ and~$\chi( D )$ are bounded, and~$r \leq C.$ The product rule gives the fourth bound.

\smallskip\noindent\emph{Step 3: the claim, and the position of a maximum.}
Choose~$\Omega, \Phi$ as in~\eqref{eq:boundary-weight} for a smaller compact set~$K,$ with~$\overline{\Omega}$ in the
region where Step~1 bounds~$\psi,$ and put
\begin{math} \zeta \coloneqq C_{0} B_{0} \left ( d - \Phi \right )_{+}^{3}. \end{math} The function~\(t_{+}^{3}\) is~$C^{2}.$ On~$\partial\Omega$ we have~\(d - \Phi \geq c,\) and near~$K$ we have~\(d - \Phi<0.\) For large~$C_{0}$
therefore~\(\zeta \geq 2 B_{0}\) on~$\partial \Omega,$ $\zeta = 0$ near~$K$ and
\begin{math} \left \lVert \zeta \right\rVert_{C^{2}} \leq C B_{0}. \end{math} Also
\begin{equation*}
p \cdot \nabla \zeta = 3C_{0}B_{0}( d - \Phi )_{+}^{2}\,( |p|^{2} - p\cdot\nabla\Phi ) \geq 0,
\end{equation*}
since \begin{math} \left \lvert \nabla \Phi \right \rvert \leq \left \lvert p \right \rvert. \end{math} We claim that, for suitable~\(k, M, R\) and small~$h,$
\begin{equation}\label{eq:gradient-comparison}
  [\psi] \leq M \sigma \varphi \left ( s \right ) + \zeta \left ( x \right ) + \zeta \left ( y \right ),
    \qquad x, y \in \Omega.
\end{equation}
Suppose not. Then the left side minus the right side has a positive maximum over~\(\overline\Omega \times \overline\Omega.\) If~$x$ or~$y$ is in~$\partial\Omega,$
the difference is at most~\begin{math} 2( B_{0} - 1 ) - 2B_{0}<0. \end{math} For~$x = y$ it is~\(-2\zeta( x )\leq0.\) Hence the maximum is attained at interior and distinct points~$x, y.$ There the functions
in~\eqref{eq:gradient-comparison} are~$C^{2},$ and we can use the first and second order conditions. Assume~$M\geq1.$

\smallskip\noindent\emph{Step 4: first derivatives at the maximum.}
Put \begin{math} e = \left ( x - y \right ) / \left \lvert x - y \right \rvert. \end{math} At the maximum the derivatives of both sides
of~\eqref{eq:gradient-comparison} in~\(( x, y )\) agree. Take the
direction~\begin{math} \left ( p \left ( x \right ), p \left ( y \right ) \right ). \end{math} In this direction the derivative of~$s$ is~\([p]\cdot e / \ell\) and that
of~$D$ is~\(V( x ) + V( y ).\) Since~\(\mathrm{e}^{-k D} \sigma\) is increasing in~$D,$ the derivative of~$\sigma$ is at least~\begin{math} k\sigma( V( x ) + V( y ) ). \end{math} The derivative
of the terms with~$\zeta$ is nonnegative. Hence
\begin{equation*}
  \left [ p \cdot \nabla \psi \right ] \geq M \sigma \left ( \varphi' \frac{[p] \cdot e}{\ell} + k
    \varphi \left ( V \left ( x \right ) + V \left ( y \right ) \right ) \right ) \geq c M \sigma s.
\end{equation*}
For the last inequality let first~$D < \delta.$ Then~$D p \geq c I$ on
the ball gives~\begin{math} [p]\cdot e \geq c|x - y|=c\ell s, \end{math} and~\(\varphi'\geq1.\) Otherwise \(\left \lvert [p] \right \rvert \leq C \ell s\) and
\begin{math} V \left ( x \right ) + V \left ( y \right ) \geq c_{\delta}, \end{math} because one of the points satisfies~\(d \geq \delta / 2.\) As~$\varphi'\leq2$ and~$\varphi \geq s,$
the parenthesis is at least~\(( kc_{\delta} - 2C )s,\) so we can fix~$k$ large.

The gradients in~$x$ and in~$y$ alone give
\begin{equation*}
 \nabla\psi( x ) = M\Big( \varphi\nabla_{x}\sigma + \frac{\sigma\varphi'e}\ell\Big ) + \nabla\zeta( x ), \qquad
 -\nabla\psi( y ) = M\Big( \varphi\nabla_{y}\sigma - \frac{\sigma\varphi'e}\ell\Big ) + \nabla\zeta( y ).
\end{equation*}
By the bounds~\eqref{eq:bounds-for-the-weight}, $\varphi \leq 2 s$ and~\(\ell s=|x - y| \leq C r,\) we have
\begin{equation*}
 \ell\varphi|\nabla\sigma| \leq C_{k}\ell s( \sigma / r + s_{h} ) \leq C_{k}( \sigma + \ell s\,s_{h} ), \qquad \ell|\nabla\zeta| \leq C\ell B_{0} \leq C\sigma .
\end{equation*}
Therefore
\begin{equation*}
  \ell \left ( \left \lvert \nabla \psi \left ( x \right ) \right \rvert + \left \lvert \nabla \psi \left (
    y \right ) \right \rvert \right ) \leq C_{k} M \left ( \sigma + \ell s\,s_{h} \right ), \qquad h
    \left \lvert \left [ \left \lvert \nabla \psi \right \rvert^{2} \right ] \right \rvert \leq C_{k}
    M^{2} s_{h} \left ( 1 + s \right ) \sigma.
\end{equation*}
In the second estimate we used \(\sigma^{2} \leq C_{k} s_{h} \sigma\) and
\begin{math} \left ( \ell s\,s_{h} \right )^{2} \leq C \ell s\,s_{h}^{2} \leq C s\,s_{h} \sigma. \end{math} The latter holds since~$\ell s$ is bounded
and~\(\ell s_{h} \leq C\ell \leq C\sigma\) by~\eqref{eq:p2-sigma-lower}.

\smallskip\noindent\emph{Step 5: second derivatives and contradiction.}
Translating~$x, y$ by the same vector leaves~\(s = \left \lvert x - y \right \rvert / \ell\)
unchanged. To use the strict concavity of~$\varphi,$ reflect the second increment
across~$e^{\perp}.$ With~\begin{math} H z = z - 2 \left ( e \cdot z \right ) e \end{math} we have~\begin{math} x + z - y - Hz = ( x - y ) + 2( e\cdot z )e, \end{math} hence for small~$z$
\begin{equation*}
  \frac{\left \lvert x + z - y - H z \right \rvert }{\ell} = s + \frac{2 e \cdot z}{\ell}, \qquad h
    \Delta_{z} \varphi \big( s + 2 e \cdot z / \ell \big ) \big|_{z = 0} = 4 \varphi'' \left ( s
    \right ) = -4 \mathrm{e}^{-s}.
\end{equation*}
Consider~\eqref{eq:gradient-comparison} with \(\left ( x, y \right )\)
replaced by~\begin{math} \left ( x + z, y + H z \right ). \end{math} The difference of the two sides has a maximum at~$z = 0,$ so its Laplacian in~$z$ is nonpositive there. Since~$H$ is
orthogonal, \begin{math} \Delta_{z}\psi( y + Hz )|_{z = 0} = \Delta\psi( y ), \end{math} and we get \(h[\Delta \psi]\) on
the left. On the right the product rule gives
\begin{equation*}
 M\big( 4\sigma\varphi''+2h\nabla_{z}\sigma\cdot\nabla_{z}\varphi + h\varphi\Delta_{z}\sigma\big ) + h\big( \Delta\zeta( x ) + \Delta\zeta( y )\big ), \qquad |\nabla_{z}\varphi|\leq4 / \ell .
\end{equation*}
The terms after the first are bounded by~\eqref{eq:bounds-for-the-weight} and~\(h = \ell^{2},\) so
\begin{align*}
  h[\Delta \psi] & \leq - 4 M \sigma \mathrm{e}^{-s} + C_{k} M \big( \ell \left ( \sigma / r + s_{h}
    \right ) + s \ell^{2} \left ( \sigma / r^{2} + s_{h} \right ) \big ) + C h B_{0} \\
  & \leq - 4 M \sigma \mathrm{e}^{-s} + C_{k} M \sigma \left ( 1 + s \right ) \left ( 1 / R + s_{h}
    \right ).
\end{align*}
For the second line use~$r \geq R\ell,$ which gives~\(\ell / r\leq1 / R\) and~\begin{math} \ell^{2} / r^{2}\leq1 / R, \end{math} and~\eqref{eq:p2-sigma-lower}, which gives~\(\ell s_{h}\leq2\sigma s_{h}.\)
Finally~\begin{math} hB_{0} = \ell\cdot\ell B_{0} \leq C\ell\sigma \leq Cs_{h}\sigma, \end{math} since~\(\ell \leq \omega( \ell ) = s_{h}.\)

Now subtract~\eqref{eq:logarithmic-equation} at~$y$ from the same equation at~$x,$
\begin{equation*}
 2[p\cdot\nabla\psi] - h[\Delta\psi]=-[\Delta d] + h\big[|\nabla\psi|^{2}\big] .
\end{equation*}
The constant~\(\mu_{0} / h\) has dropped out. By Step~4 and the bound for~\(h[\Delta\psi]\) the left side is at least
\begin{equation*}
 cM\sigma( s + \mathrm{e}^{-s} ) - C_{k}M\sigma( 1 + s )( 1 / R + s_{h} ).
\end{equation*}
The right side is at most~\begin{math} C( 1 + s )\sigma + C_{k}M^{2}s_{h}( 1 + s )\sigma \end{math} by the third bound in~\eqref{eq:bounds-for-the-weight} and Step~4. Using
\begin{math} s + \mathrm{e}^{-s} \geq \max( s, 1 ) \geq \left ( 1 + s \right ) / 2 \end{math} and~\(Ms_{h} \leq M^{2}s_{h}\) we obtain, with a smaller~$c$ and a larger~$C_{k},$
\begin{equation*}
  c M \sigma \left ( 1 + s \right ) \leq C_{k} \sigma \left ( 1 + s \right ) \left ( 1 + M / R + M^{2}
    s_{h} \right ).
\end{equation*}
Divide by~\(\sigma( 1 + s )>0.\) The constants~\(c, C_{k}\) do not depend on~\(M, R, h.\)
Choose~\(R, M > 3 C_{k} / c\) and then~$h$ with~\(3 C_{k} M s_{h} < c.\) Each of the three terms on the right is then less than~\(cM / 3.\) This contradiction
proves~\eqref{eq:gradient-comparison}.

Let~$x$ be in the interior of~$K,$ where~$\zeta = 0.$ Divide~\eqref{eq:gradient-comparison} by~\(|x - y|=\ell s\) and let~$y \to x$ from any direction. Since~\begin{math} \varphi( s ) / s \to \varphi' \left ( 0 \right ) = 2, \end{math} this gives
\begin{math} \ell \left \lvert \nabla \psi \left ( x \right ) \right \rvert \leq 2 M \sigma \left ( x, x \right ). \end{math} By the
second bound in~\eqref{eq:bounds-for-the-weight} the right side is~\(\mathcal{O}( s_{h} ).\) Near~$a$ we have~\(\chi( D ) = 0\) in the definition~\eqref{eq:weight-for-the-gradient} of~$\sigma$ and~\begin{math} r \leq C_{R}( |x - a|+\ell ), \end{math}
so the right side is at most~\begin{math} C\min\{\nu_{\mathrm{w}}( \ell ), \eta( |x - a|+\ell )\}. \end{math} With Step~1 this proves~\eqref{eq:logarithmic-derivative}.

\smallskip\noindent\emph{Step 6: the averaged transport equation.}
In~\eqref{eq:logarithmic-equation} the term~$h\Delta\psi$ contains second derivatives, for which we have no bound. We now average at scale~$\ell$ to estimate~$h \Delta \bar{\psi}$ using only first derivatives
of~$\psi.$ In a smaller well ball put
\begin{math} m \left ( x \right ) \coloneqq \min \left\{ \nu_{\mathrm{w}} \left ( \ell \right ), \eta \left (
\left \lvert x - a \right \rvert + \ell \right ) \right\} \end{math}
and elsewhere put~\(m \left ( x \right ) \coloneqq s_{h}.\) By~\eqref{eq:logarithmic-derivative} and concavity of~$\eta,$ \begin{math} \ell\sup_{B( x, \ell )}|\nabla\psi| \leq Cm( x ). \end{math} Let~\begin{math} \kappa_{\ell} \left ( y \right ) = \ell^{-n} \kappa \left ( y / \ell \right ) \end{math}
be the \hyperlink{smoothing}{averaging kernel}, a radial probability density supported in~\(B( 0, \ell ),\) and let a bar denote convolution with it. In
averaging~\eqref{eq:logarithmic-equation} at radius~$\ell$ the only terms involving
derivatives of~$\psi$ are controlled by
\begin{align*}
  \left \lvert \bar{\psi} - \psi \right \rvert + h \left \lvert \Delta \bar{\psi} \right \rvert +
    \left \lvert \overline{p \cdot \nabla \psi} - p \cdot \nabla \bar{\psi} \right \rvert & \leq C
    \ell \sup_{B \left ( x, \ell \right )} \left \lvert \nabla \psi \right \rvert \leq C m \left ( x
    \right ), \\
  h \overline{\left \lvert \nabla \psi \right \rvert^{2}} & \leq C m \left ( x \right )^{2}.
\end{align*}
The bound for~$\bar\psi - \psi$ and the last line follow from the mean value theorem and from~\(h = \ell^{2}.\) For the Laplacian move one derivative to the kernel,
\begin{equation*}
  h \left \lvert \Delta \bar{\psi} \left ( x \right ) \right \rvert \leq h \left \lVert \nabla
    \kappa_{\ell} \right\rVert_{1} \sup_{B \left ( x, \ell \right )} \left \lvert \nabla \psi
    \right \rvert \leq C \ell \sup_{B \left ( x, \ell \right )} \left \lvert \nabla \psi \right \rvert.
\end{equation*}
For
the commutator we have
\begin{equation*}
 \overline{p\cdot\nabla\psi}( x ) - p( x )\cdot\nabla\bar\psi( x ) = \int\kappa_{\ell}( x - y )\,( p( y ) - p( x ) )\cdot\nabla\psi( y )\,\mathrm{d}y,
\end{equation*}
and
\begin{math} \left \lvert p \left ( x \right ) - p \left ( y \right ) \right \rvert \leq C \ell \end{math}
for~\(\left \lvert x - y \right \rvert \leq \ell.\) Moreover
\(\left \lvert \overline{\Delta d} - \Delta d \right \rvert \leq C m\) by the moduli of continuity of~$Dp$ in
\S\ref{sec:distance-from-one-well}. The averaged equation therefore reads \begin{math} 2p\cdot\nabla\bar\psi = \mu_{0} / h - \Delta d + \mathcal{O}( m ). \end{math} Since~\begin{math} \dot{X}_{t} = -2 p \left ( X_{t} \right ), \end{math}
\begin{equation}\label{eq:averaged-transport}
  \frac{\mathrm{d}}{\mathrm{d} t} \bar{\psi} \left ( X_{t} x \right ) = \left ( \Delta d - \mu_{0} / h
    \right ) \left ( X_{t} x \right ) + \mathcal{O} \left ( m \left ( X_{t} x \right ) \right ).
\end{equation}

\smallskip\noindent\emph{Step 7: the limit under~\hyperref[DM]{\textup{(D)}}.}
To recover the amplitude~\begin{math} b_{h} \left ( x \right ) = \mathrm{e}^{\psi \left ( x \right )} \end{math}
from~\eqref{eq:averaged-transport}, fix~$R,$ say~$R = 1,$ and stop when~\begin{math} \sqrt{d \left ( X_{T} x \right )} = R \ell, \end{math}
taking $T = 0$ if~\(\sqrt{d \left ( x \right )} \leq R \ell.\) Integrating back to time zero gives
\begin{equation*}
  \bar{\psi} \left ( x \right ) = \bar{\psi} \left ( X_{T} x \right ) - \int_{0}^{T} \left ( \Delta d
    \left ( X_{t} x \right ) - \mu_{0} / h \right ) \,\mathrm{d} t + \mathcal{O} \Big( \int_{0}^{T} m \left ( X_{t}
    x \right ) \,\mathrm{d} t \Big ).
\end{equation*}
We estimate these integrals by the variable~\begin{math} s = \sqrt{d \left ( X_{t} x \right )}. \end{math} As~\begin{math} \frac{\mathrm{d}}{\mathrm{d}t}d( X_{t}x )=-2|p|^{2}=-2V, \end{math} we
have~\begin{math} -\dot{s} / s = V \left ( X_{t} x \right ) / s^{2} \asymp 1, \end{math} so~$\mathrm{d} t$ is
comparable to~\(-\mathrm{d} s / s.\) In the well ball~\(|X_{t}x - a| \asymp s.\) The time spent outside this ball is bounded and contributes~\(\mathcal{O}( s_{h} )\) to the
integral of~$m.$ For the
constant~\begin{math} \mu_{0} / h - \operatorname{tr} M_{a} = \mathcal{O} \left ( \eta \left ( \ell \right ) \right ) \end{math} note that~\begin{math} \eta( \ell ) \leq \min\{\nu_{\mathrm{w}}( \ell ), \eta( s )\} \end{math} for~$s \geq \ell.$
So the integral of~\begin{math} m+|\mu_{0} / h - \operatorname{tr}M_{a}| \end{math} over~\([0, T]\)
is bounded by
\begin{equation*}
  C_{R} s_{h} + C \int_{\ell}^{r_{0}} \min \left\{ \nu_{\mathrm{w}} \left ( \ell \right ), \eta \left (
    s \right ) \right\} \frac{\mathrm{d} s}{s}.
\end{equation*}
We now replace \(\mu_0/h\) by \(\operatorname{tr}M_a\) and extend the integral to infinity.
The same change of variables bounds the tail by
\[
 \int_T^\infty \big|\Delta d(X_t x)-\operatorname{tr}M_a\big|\,\mathrm dt
 \le C_R\int_0^\ell \eta(s)\,\frac{\mathrm ds}{s}.
\] Under
\hyperref[DM]{\textup{(D)}} the function~\(\eta( s ) / s\) is integrable, and~\begin{math} \min\{\nu_{\mathrm{w}}( \ell ), \eta( s )\}\to0 \end{math} for each~$s.$ So these bounds tend to zero by dominated convergence. The integral
in~\eqref{fr:eq:dini-limit-weight} converges, uniformly on compact sets. At the stopping point \begin{math} \bar\psi = \psi + \mathcal{O}( s_{h} ) = \log\kappa_{a} + \mathcal{O}( s_{h} ) \end{math} by~\eqref{eq:p2-initial-value}. Altogether
\[
 \psi(x)=\log\kappa_a-\int_0^\infty(\Delta d(X_tx)-\operatorname{tr}M_a)\,\mathrm dt+\text{error},
\]
where the error is bounded by a constant times the expression stated in the lemma. Since it tends to
zero and~\(b_0\) is bounded, exponentiating gives~\eqref{fr:eq:dini-limit-weight} with the same bound.

\smallskip\noindent\emph{Step 8: differences of~$\psi.$}
Let~\(|x-y| \le w.\) Subtract~\eqref{eq:averaged-transport} along the two orbits~$x_t=X_t x,$ \begin{math} y_t=X_t y. \end{math} The constant~\begin{math} \mu_{0} / h \end{math} drops out. We
follow both orbits up to the time~\begin{math} T \end{math} with~\begin{math} c T=\log^{+} \left(w/\ell \right),\end{math} where~$ c $ is the constant
in the contraction estimate~\eqref{eq:contraction-of-flow}. That estimate gives
\begin{math} \left\lvert x_t - y_t \right\rvert \le C w \mathrm e^{-c t}. \end{math} At time~$T$ this is at most~$C\ell,$ so
\begin{math} \left \lvert \psi \left ( x_{T} \right ) - \psi \left ( y_{T} \right ) \right \rvert \leq C s_{h} \end{math}
by the gradient bound~\eqref{eq:logarithmic-derivative}. Also~\(|\bar\psi - \psi| \leq Cs_{h}.\) Thus
\begin{equation*}
  \left \lvert \psi \left ( x \right ) - \psi \left ( y \right ) \right \rvert \leq C s_{h} + C
    \int_{0}^{T} \left ( \left \lvert \Delta d \left ( x_{t} \right ) - \Delta d \left ( y_{t} \right )
    \right \rvert + m \left ( x_{t} \right ) + m \left ( y_{t} \right ) \right ) \,\mathrm{d} t.
\end{equation*}
On a fixed initial interval long enough for both orbits to enter the well ball the integrand
is at most~\begin{math} C( \omega( Cw ) + s_{h} ) = o \left ( 1 \right ). \end{math} Thereafter
\begin{math} \left \lvert x_{t} - a \right \rvert + \left \lvert y_{t} - a \right \rvert \leq C \mathrm{e}^{-c t} \end{math}
and~\begin{math} \ell \leq w \mathrm{e}^{-c t} \leq \mathrm{e}^{-ct} \end{math} up to time~$T.$ Comparing~$\Delta d$ at the two points
directly gives the bound~\begin{math} C\nu_{\mathrm{w}}( w\mathrm{e}^{-ct} ), \end{math} and comparing via~$a$ gives~\(C\eta( \mathrm{e}^{-ct} ).\) Since~$m$ is increasing in~$\ell,$ the same bounds hold for~\(m( x_{t} )\) and~\(m( y_{t} ).\) So the integrand is at most
\begin{math} C \min \left\{ \nu_{\mathrm{w}} \left ( w \mathrm{e}^{-c t} \right ), \eta \left ( \mathrm{e}^{-c t}
\right ) \right\}. \end{math}
Substituting~$v = c t$ gives the bound in~\eqref{eq:amplitude-ratio}
with~\(\mathcal{I} \left ( \ell, w \right )\) as in~\eqref{eq:amplitude-modulus}.

Now let~\(\left \lvert x - y \right \rvert \leq z w\) with~$z\geq1.$ On compact sets still~\begin{math} |x_{t} - y_{t}| \leq Czw\mathrm{e}^{-ct}. \end{math} For nearby points this is~\eqref{eq:contraction-of-flow}, for
points at a distance bounded below it follows from~\begin{math} |x_{t} - a|+|y_{t} - a| \leq C\mathrm{e}^{-ct}. \end{math} Follow the orbits up to~\begin{math} cT = \log^{+}( zw / \ell ). \end{math} Then~\begin{math} |x_{T} - y_{T}| \leq C\ell, \end{math} and the terms at the endpoints are again~\(\mathcal{O}( s_{h} ).\) The integrand is bounded by a constant, so the times with~$c t \leq \log z$ and the initial interval contribute at most~\(C( 1 + \log z ).\) For~$c t \geq \log z$ put~\(v = c t - \log z.\)
Then~\begin{math} zw\mathrm{e}^{-ct} = w\mathrm{e}^{-v}, \end{math} \(\mathrm{e}^{-ct} \leq \mathrm{e}^{-v}\) and~\begin{math} 0 \leq v \leq \log^{+}( w / \ell ). \end{math} So this part is at most~\(C\mathcal{I}( \ell, w ).\)

All constants are uniform for the family of \S\ref{transition-intro}, because those in \S\ref{sec:distance-from-one-well} and in the spectral estimates are.
\end{proof}

One example exhibits both terms involving~$\omega_{V}$ in~\eqref{eq:integrated-modulus}.
Here~\begin{math} D_{h} = \mathrm{e}^{S_{0} / h} \Delta_{h} \left ( 0 \right ) / \sqrt{h} \end{math} denotes the
normalized zero-field gap.

\begin{proposition}\label{prop:endpoint-obstruction}
Given an increasing concave modulus~$\omega$ as in~\eqref{eq:endpoint-rate}, put
\begin{math} \mathcal{H} \left ( \ell \right ) \coloneqq \int_{\ell}^{1} \omega \left ( r \right ) \,\mathrm{d} r / r. \end{math}
There are even~$C^{2}$ potentials with~\(\omega_{V} \asymp \omega\) and a unique nondegenerate
minimizing path with the following properties.
\begin{itemize}
\item If~\(\mathcal{H} \left ( 0 \right ) < \infty,\) \(D_{h} - a \asymp E_{h}\) for some~$a > 0.$
In particular the error \(\ell^{\sigma} \log \left ( 1 / h \right )\) is attained for
~\(C^{2, \sigma}\) wells, \(0 < \sigma \leq 1.\) \item
If~\(\mathcal{H} \left ( 0 \right ) = \infty,\) one may arrange
\begin{math} \log D_{h} \sim \mathcal{H} \left ( \ell \right ) / 2 \end{math} or
\begin{math} \log D_{h} \sim - \mathcal{H} \left ( \ell \right ) / 2, \end{math} or obtain the entire interval
~\begin{math} \left [ -1 / 2, 1 / 2 \right ] \end{math} as the set of limit points
of~\(\log D_{h} / \mathcal{H} \left ( \ell \right )\) for a single potential. Every power
\begin{math} \left ( \log \left ( 1 / h \right ) \right )^{\alpha}, \end{math} $\alpha \neq 0,$ occurs as an equivalent
of~$D_{h}$ up to a constant.
\end{itemize}
\end{proposition}
\begin{proof}
The one-well energy samples both sides of the well. The integral along the minimizing path
samples only the inner side. We exploit this difference by prescribing the curvature
separately on the two sides. Step~1 constructs the potential, Step~2 checks the geometric
hypotheses and reduces the problem to dimension one. In Step~3 we integrate the
transport equation exactly and obtain a formula for~$\log D_{h}$ with two correction terms. Step~4 computes
the one-well energy. Steps~5 to~7 treat the assertions one after another.

\smallskip\noindent\emph{Step 1: the potential.}
For signs \begin{math} c_{ \pm } \in \left\{ -1, 1 \right\} \end{math}
and~\(0 < r < r_{0}\) let
\begin{equation*}
  U'' \left ( 1 \pm r \right ) = 2 + 2 c_{ \pm }\,\Omega \left ( r \right ), \qquad \Omega \left ( r
    \right ) \coloneqq \omega \left ( r \right ) \sigma \left ( \log \left ( 1 / r \right ) \right ),
    \qquad U \left ( 1 \right ) = U' \left ( 1 \right ) = 0.
\end{equation*}
In this proof~$\Omega$ and~$\sigma$ are these functions of one variable. We take~$\sigma = 1$ except in the example with several limit points. There
\(\left \lvert \sigma \right \rvert \leq 1,\) $\sigma$ is Lipschitz
and~\(\left \lvert \sigma \right \rvert\) attains one in every closed interval of length two.

\emph{The modulus of~$\Omega.$} Let~\(0 < s < r.\) If~\(r - s \leq s,\) use~\begin{math} \omega( r ) - \omega( s ) \leq \omega( r - s ), \end{math} \begin{math} \log( r / s ) \leq ( r - s ) / s \end{math} and the monotonicity of~\(\omega( t ) / t,\)
\begin{equation*}
  \left \lvert \Omega \left ( r \right ) - \Omega \left ( s \right ) \right \rvert \leq \omega \left ( r -
    s \right ) + C \omega \left ( s \right ) \left ( r - s \right ) / s \leq C' \omega \left ( r - s
    \right ) \quad \left ( r - s \leq s \right ).
\end{equation*}
For~\(s < r / 2\) we have~\(r - s>r / 2,\) so \begin{math} \omega \left ( r \right ) \leq 2 \omega \left ( r - s \right ) \end{math} and~\begin{math} |\Omega( r ) - \Omega( s )|\leq2\omega( r )\leq4\omega( r - s ). \end{math} Conversely the
interval~\begin{math} [\log( 1 / r ), \log( 1 / r ) + 2] \end{math} contains a point where~\(|\sigma|=1.\) Hence
\begin{equation*}
\sup_{0 < s \leq r} \left \lvert \Omega \left ( s \right ) \right \rvert \geq \omega \left (
\mathrm{e}^{-2} r \right ) \geq \mathrm{e}^{-2} \omega \left ( r \right ).
\end{equation*}
Two points on opposite sides of the well are compared via the well. So~$U''$ has near~$1$ a modulus of continuity comparable to~$\omega.$

\emph{The function~$U.$} By Taylor's formula \begin{math} U( 1 \pm r ) = \int_{0}^{r}( r - s )U''( 1 \pm s )\,\mathrm{d}s. \end{math} Substituting~$s = rt$ we get
\begin{equation*}
  U \left ( 1 \pm r \right ) = r^{2} \left ( 1 + c_{ \pm } b \left ( r \right ) \right ), \qquad b \left ( r
    \right ) \coloneqq 2 \int_{0}^{1} \left ( 1 - t \right ) \Omega \left ( r t \right ) \,\mathrm{d} t.
\end{equation*}
The weight~\(2( 1 - t )\) has integral one, so~\begin{math} |b( r )| \leq \omega( r ). \end{math} Differentiating~\begin{math} r^{2}b( r ) = 2\int_{0}^{r}( r - s )\Omega( s )\,\mathrm{d}s \end{math} we also get~\begin{math} |rb'( r )| \leq C\omega( r ). \end{math}
Take~$r_{0}$ small, so that~\(|b|\leq1 / 2.\)
Complete~$U$ by smooth cutoffs to an even confining potential positive
off~\(\left\{ \pm 1 \right\}.\) Then
\begin{math} V \left ( x, y \right ) \coloneqq U \left ( x \right ) + \left \lvert y \right \rvert^{2}, \end{math} $x \in \mathbb{R},$ \(y \in \mathbb{R}^{n - 1},\)
has~\(\omega_{V} \asymp \omega,\) since~\(\omega( r ) \geq r.\) At both wells~\(M_ \pm = I.\)

\smallskip\noindent\emph{Step 2: the minimizing path and the reduction to one dimension.}
Since
\begin{math} I_{V} \left ( x, y \right ) = I_{U} \left ( x \right ) + \tfrac{1}{2} \left \lVert y
\right\rVert_{H^{1}}^{2}, \end{math}
the minimizer is given up to translation by~$y = 0,$ \(\dot{x} = \sqrt{U \left ( x \right )}.\)
To check nondegeneracy put \begin{math} \alpha = \left ( \sqrt{U} \right )' \left ( x \left ( s \right ) \right ), \end{math} which is bounded. Then~\(\ddot{x} = \alpha\dot{x}.\) Differentiating once more and comparing
with~\(\ddot{x} = U'( x ) / 2\) we find
\begin{math} \dot{\alpha} + \alpha^{2} = U'' \left ( x \left ( s \right ) \right ) / 2. \end{math} For~\(u \in H^{1}( \mathbb{R} )\) an integration by parts gives
\begin{equation*}
 \|\dot{u} - \alpha u\|^{2} = \int\big( \dot{u}^{2} - \alpha( u^{2} )'+\alpha^{2}u^{2}\big )\,\mathrm{d}s = \int\big( \dot{u}^{2} + ( \dot\alpha + \alpha^{2} )u^{2}\big )\,\mathrm{d}s .
\end{equation*}
Hence the form~\eqref{eq:jacobi-form} of the Jacobi operator on~\(( u, v )\) is
\begin{equation*}
  Q \left ( u, v \right ) = \left \lVert \dot{u} - \alpha u \right \rVert^{2} + \left \lVert v
    \right\rVert_{H^{1}}^{2}, \qquad \ker J = \mathbb{R} \left ( \dot{x}, 0 \right ).
\end{equation*}
Indeed on the kernel~$v = 0,$ and~$\dot{u} = \alpha u$ fixes~$u$ up to a multiple of its solution~$\dot{x}.$

By separation of
variables the eigenvalues of~\(P_{h, 0}\) are sums of eigenvalues of~\(-h^{2}\partial_{x}^{2} + U\) and of the oscillator~\begin{math} -h^{2}\Delta_{y}+|y|^{2}, \end{math} whose gap is~$2h.$ So~\(\Delta_{h} \left ( 0 \right )\) is the smaller of~$2 h$ and the gap for~$U.$ The latter
is~\(o \left ( h \right )\) by~\eqref{oscillator-levels}, since the two wells of~$U$ have the same oscillator. Thus~\(\Delta_{h}( 0 )\) is the gap for~$U$ when~$h$ is small.
The preceding estimates at zero field hold with the same proofs in dimension one. We apply them to~$U$
with section~\(\left\{ 0 \right\}.\)

\smallskip\noindent\emph{Step 3: a formula for~$\log D_{h}.$}
Put~\(r = 1 - x,\)
\begin{math} p \left ( r \right ) \coloneqq \sqrt{U \left ( 1 - r \right )} \end{math}
and~\begin{math} P_{0} \coloneqq - h^{2} \partial_{r}^{2} + p^{2}. \end{math} On the interval about~$r = 0$ chosen
as in~\eqref{eq:well-domains} let~$u$ be the positive normalized Dirichlet ground state, of
energy~\(h \lambda_{h}.\) The Agmon distance to the well is~\(\int_{0}^{r}p.\) In accordance with \S\ref{sec:single-well} write
\begin{equation*}
\psi \left ( r \right ) \coloneqq \log \left ( h^{1 / 4} u \left ( r \right ) \right ) + h^{-1}
\int_{0}^{r} p \left ( s \right ) \,\mathrm{d} s, \qquad 0 \leq r \leq 1 .
\end{equation*}

\emph{The gap in terms of~$u.$} The section~$x = 0$ corresponds to~$r = 1.$ There the reflected states~\begin{math} u_ \pm ( x ) = u( 1\mp x ) \end{math}
have equal values~$u( 1 )$ and opposite normal derivatives~\begin{math} \partial_{x}u_ \pm = \mp u'( 1 ). \end{math} The surface integral~\eqref{eq:local-flux} is therefore~\begin{math} w = 2h^{2}u( 1 )u'( 1 ). \end{math} Thus~\eqref{eq:two-level-reduction} gives
\begin{math} -4 h^{2} u \left ( 1 \right ) u' \left ( 1 \right ) \end{math} for the leading gap. Substitute
\begin{math} u' / u = \psi' - p / h. \end{math} For the second formula below, the transport equation~\eqref{eq:logarithmic-equation} reads
\begin{equation*}
 2p\psi'-h\psi''=\lambda_{h} - p'+h( \psi' )^{2} .
\end{equation*}
Divide it by~$p$ and integrate from~$\ell$ to~$1.$ We find
\begin{align*}
  \Delta_{h} \left ( 0 \right ) & = 4 h \left ( p \left ( 1 \right ) - h \psi' \left ( 1 \right ) \right ) u
    \left ( 1 \right )^{2} + \mathcal{O} \left ( \exp \left ( -\tfrac{S_{0} + c}{h} \right ) \right ), \\
  2 \left ( \psi \left ( 1 \right ) - \psi \left ( \ell \right ) \right ) & = \lambda_{h} \int_{\ell}^{1}
    \frac{\mathrm{d} r}{p \left ( r \right )} - \log \frac{p \left ( 1 \right )}{p \left ( \ell \right )}
    + h \int_{\ell}^{1} \frac{\psi'' + \left ( \psi' \right )^{2}}{p}\,\mathrm{d} r.
\end{align*}

\emph{The error terms.}
Put~\begin{math} L \coloneqq \log \left ( 1 / \ell \right ) = \int_{\ell}^{1}\mathrm{d}r / r. \end{math} By Step~1 we have~$p \asymp r$ and
\(\left \lvert p' \right \rvert \leq C\) on~\(( 0, 1],\) and
\begin{math} \ell \left \lvert \psi' \right \rvert \leq C \omega \left ( \ell \right ) \end{math}
by~\eqref{eq:logarithmic-derivative}. Integrating by parts,
\begin{equation*}
 h\int_{\ell}^{1}\frac{\psi''}p\,\mathrm{d}r = h\Big[\frac{\psi'}p\Big]_{\ell}^{1} + h\int_{\ell}^{1}\frac{p'\psi'}{p^{2}}\,\mathrm{d}r .
\end{equation*}
Since~\(h / p( \ell ) \leq C\ell\) and~\begin{math} h\int_{\ell}^{1}r^{-2}\,\mathrm{d}r \leq \ell, \end{math} both terms are
\begin{math} \mathcal{O} \left ( \ell \left \lVert \psi' \right\rVert_{\infty} \right ) = \mathcal{O}( \omega( \ell ) ). \end{math} The quadratic term
is~\begin{math} \mathcal{O} \left ( \omega \left ( \ell \right )^{2} L \right ), \end{math} because~\begin{math} h( \psi' )^{2} \leq C\omega( \ell )^{2}. \end{math} At the lower endpoint,
\begin{math} p \left ( \ell \right ) / \ell = ( 1 + c_{-}b( \ell ) )^{1 / 2} = 1 + \mathcal{O} \left ( \omega \left ( \ell \right ) \right ) \end{math} and,
by the approximation~\eqref{eq:harmonic-approximation} with~\(\kappa_{a} = \pi^{-1 / 4},\)
\begin{math} \psi \left ( \ell \right ) = -\tfrac{1}{4} \log \pi + \mathcal{O} \left ( \omega \left ( \ell \right ) \right ). \end{math}

\emph{Collecting terms.}
We have~\begin{math} S_{0} = 2 \int_{0}^{1} p \left ( r \right ) \,\mathrm{d} r, \end{math} so~\begin{math} u( 1 )^{2} = h^{-1 / 2}\mathrm{e}^{2\psi( 1 ) - S_{0} / h}. \end{math} The first identity above
gives
\begin{equation*}
  \log D_{h} = \log \left ( 4 p \left ( 1 \right ) \right ) + 2 \psi \left ( 1 \right ) + \mathcal{O} \left ( \ell
    \omega \left ( \ell \right ) \right ).
\end{equation*}
The exponentially small error is absorbed because~\begin{math} \psi( 1 ) = o( \log( 1 / h ) ). \end{math}
Substitution of the second identity cancels~\(\log p \left ( 1 \right ).\) What remains is
\begin{equation*}
 \log4 + 2\psi( \ell ) + \log p( \ell ) + \lambda_{h}\int_{\ell}^{1}\frac{\mathrm{d}r}{p( r )}, \qquad \log p( \ell )=-L + \mathcal{O}( \omega( \ell ) ).
\end{equation*}
Separating~\(\int_{\ell}^{1} \mathrm{d} r / r = L\)
from~\begin{math} \int_{\ell}^{1} \mathrm{d} r / p \left ( r \right ), \end{math} we obtain
\begin{equation}\label{eq:logarithmic-correction}
  \begin{split}
    \log D_{h} & = \log \frac{4}{\sqrt{\pi}} + \left( \lambda_{h} - 1 \right) L + \lambda_{h}
      I_{\ell} + \mathcal{O} \left( \omega \left( \ell \right) + \omega \left( \ell \right)^{2} L \right), \\
    I_{\ell} & \coloneqq \int_{\ell}^{1} \left( \frac{1}{p \left( r \right)} - \frac{1}{r} \right)
      \,\mathrm{d} r.
  \end{split}
\end{equation}

\smallskip\noindent\emph{Step 4: the one-well energy.}
We show that~\(\lambda_{h} - 1\) is given by the Rayleigh quotient of the Gaussian up to a quadratic error. For the cutoff Gaussian~\(G = G_{h}^{a}\) of \S\ref{sec:single-well} at~$a = 1$ we have
\begin{math} \left \lVert \left ( P_{0} / h - \lambda_{h} \right ) G \right \rVert \leq C \omega \left ( \ell \right ), \end{math} as shown in the proof of~\eqref{eq:harmonic-approximation}.
The gap
gives~\begin{math} \left \lVert G - \left \langle u, G \right \rangle u \right \rVert \leq C \omega \left ( \ell \right ). \end{math}
Since~\begin{math} \left ( P_{0} / h - \lambda_{h} \right ) G \perp u, \end{math} replacing the first~$G$ in the
scalar product by this difference gives
\begin{equation*}
\left \lvert \left \langle G, \left ( P_{0} / h - \lambda_{h} \right ) G \right \rangle \right \rvert
=\left \lvert \left \langle G - \langle u, G\rangle u, \left ( P_{0} / h - \lambda_{h} \right ) G \right \rangle \right \rvert
 \leq C \omega \left ( \ell \right )^{2}.
\end{equation*}
Thus~\begin{math} \lambda_{h} = \langle G,( P_{0} / h )G\rangle + \mathcal{O}( \omega( \ell )^{2} ). \end{math} In the Rayleigh quotient put~\(x = 1 \pm \ell t.\) The rescaled potential is~\begin{math} U / h = t^{2}( 1 + c_ \pm b( \ell t ) ), \end{math} the oscillator with potential~$t^{2}$ has
energy one, and the square of the Gaussian is~\begin{math} \pi^{-1 / 2}\mathrm{e}^{-t^{2}}. \end{math} So
\begin{equation*}
  \lambda_{h} - 1 = \frac{c_{-} + c_{+}}{\sqrt{\pi}} \int_{0}^{\infty} t^{2} b \left ( \ell t \right )
    \mathrm{e}^{-t^{2}}\,\mathrm{d} t + \mathcal{O} \left ( \omega \left ( \ell \right )^{2} \right )
\end{equation*}
with any bounded extension of~$b.$ The cutoffs contribute only~\(\mathcal{O}( \mathrm{e}^{-c / h} ).\) Here
\begin{math} \left \lvert b \left ( \ell t \right ) \right \rvert \leq C \left ( 1 + t \right ) \omega \left ( \ell
\right ) \end{math}
by concavity, so~\begin{math} \lambda_{h} - 1 = \mathcal{O}( \omega( \ell ) ). \end{math} If~$\sigma = 1,$ then~\begin{math} t\omega( r ) \leq \omega( rt ) \leq \omega( r ) \end{math} for~$0 \leq t\leq1$ and~\begin{math} 2\int_{0}^{1}( 1 - t )t\,\mathrm{d}t = \tfrac{1}{3} \end{math} give
\begin{math} \omega \left ( r \right ) / 3 \leq b \left ( r \right ) \leq \omega \left ( r \right ). \end{math}

\smallskip\noindent\emph{Step 5: the case~\(\mathcal{H}( 0 )<\infty.\)}
Put~$\sigma = 1$ and~\(c_{-} = c_{+} = 1.\)
In~\eqref{eq:logarithmic-correction} both leading errors are positive,
\begin{equation*}
  \left ( \lambda_{h} - 1 \right ) L \asymp \omega \left ( \ell \right ) L, \qquad I_{\ell} - I_{0} =
    \int_{0}^{\ell} \left ( 1 - \frac{1}{\sqrt{1 + b \left ( r \right )}} \right ) \frac{\mathrm{d}
    r}{r} \asymp \int_{0}^{\ell} \omega \left ( r \right ) \frac{\mathrm{d} r}{r}.
\end{equation*}
For the first, the integral over~\(1<t<2\) in the formula for~\(\lambda_{h} - 1\) is already at least~\(c\,\omega( \ell ),\) and~\begin{math} \omega( \ell )^{2} = o( \omega( \ell ) ). \end{math} For the second use~$b \asymp \omega.$ In
particular~$I_{0}$ converges.
Since~$I_{\ell}$ is bounded, the remaining term
\begin{math} \left ( \lambda_{h} - 1 \right ) I_{\ell} = \mathcal{O} \left ( \omega \left ( \ell \right ) \right ) \end{math} is
negligible compared with \(\omega \left ( \ell \right ) L,\) as is the error
in~\eqref{eq:logarithmic-correction}. Both leading errors tend to zero. For the first,
\begin{math} \omega( \ell )L\leq2\int_{\ell}^{\sqrt\ell}\omega( r )\,\mathrm{d}r / r\to0. \end{math} Hence
\begin{equation*}
 \log D_{h} - \log\frac{4\,\mathrm{e}^{I_{0}}}{\sqrt\pi} \asymp \omega( \ell )L + \int_{0}^{\ell}\omega( r )\frac{\mathrm{d}r}r \asymp E_{h} ,
\end{equation*}
where the last relation is the definition~\eqref{eq:integrated-modulus} with~\(\omega_{V} \asymp \omega\) and~\(\log( 1 / h ) = 2L.\) Exponentiating proves
the first assertion with~\begin{math} a = 4 \mathrm{e}^{I_{0}} / \sqrt{\pi}. \end{math} For~\(\omega( r ) = r^{\sigma}\) with an exponent~\(0<\sigma\leq1\) the integral is~\(\ell^{\sigma} / \sigma,\) so~\begin{math} E_{h} \asymp \ell^{\sigma}\log( 1 / h ). \end{math}

\smallskip\noindent\emph{Step 6: the case~\(\mathcal{H}( 0 ) = \infty\) with a single limit.}
The two corrections in~\eqref{eq:logarithmic-correction} sample different parts of the
potential. The oscillator density is even about~$x = 1,$ so its first correction
contains~\(c_{-} + c_{+}.\) In contrast, $I_{\ell}$ uses only~\(x = 1 - r < 1.\) On that side the
integrand near zero is
\begin{equation*}
  \frac{1}{p \left ( r \right )} - \frac{1}{r} = \frac{\left ( 1 + c_{-} b \left ( r \right ) \right )^{-1
    / 2} - 1}{r} = -\frac{c_{-} b \left ( r \right )}{2 r} + \mathcal{O}\! \left ( \frac{b \left ( r
    \right )^{2}}{r} \right ).
\end{equation*}
If~\(\mathcal{H} \left ( 0 \right ) = \infty,\) take~\(c_{-} = -c_{+}.\) The first correction in the Gaussian
Rayleigh quotient cancels, leaving
\begin{math} \lambda_{h} = 1 + \mathcal{O} \left ( \omega \left ( \ell \right )^{2} \right ). \end{math}

We next replace~$b$ by~$\Omega$ in the integral of~\(b( r ) / r.\) Insert the definition of~$b$ and substitute~\(s = rt.\) The identity
\begin{equation*}
  \int_{\ell}^{r_{0}} b \left ( r \right ) \frac{\mathrm{d} r}{r} = 2 \int_{0}^{1} \left ( 1 - t
    \right ) \int_{\ell t}^{r_{0} t} \Omega \left ( s \right ) \frac{\mathrm{d} s}{s}\,\mathrm{d} t =
    \int_{\ell}^{r_{0}} \Omega \left ( r \right ) \frac{\mathrm{d} r}{r} + C_{0} + \mathcal{O} \left ( \omega
    \left ( \ell \right ) \right )
\end{equation*}
follows by comparing the inner integral with~\begin{math} \int_{\ell}^{r_{0}}\Omega\,\mathrm{d}s / s, \end{math} since the integral from~$\ell t$ to~$\ell$ is bounded by
\begin{math} \omega \left ( \ell \right ) \left \lvert \log t \right \rvert, \end{math} which is integrable in~$t,$ and that from~$r_{0} t$
to~$r_{0}$ is independent of~$\ell.$ The part of~$I_{\ell}$ over~\(( r_{0}, 1 )\) is also independent of~$\ell.$ Thus by expanding \begin{math} \left ( 1 + c_{-} b \right )^{-1 / 2} \end{math}
in~$I_{\ell},$
\begin{equation*}
  \log D_{h} = -\frac{c_{-}}{2} \int_{\ell}^{r_{0}} \Omega \left ( r \right ) \frac{\mathrm{d} r}{r} +
    o \left ( \mathcal{H} \left ( \ell \right ) \right ), \qquad \omega \left ( \ell \right )^{2} L \leq 
    \int_{\ell}^{1} \omega \left ( r \right )^{2} \frac{\mathrm{d} r}{r} = o \left ( \mathcal{H} \left (
    \ell \right ) \right ).
\end{equation*}
Here the quadratic remainder in~$I_{\ell}$ is bounded by~\begin{math} C\int_{\ell}^{1}\omega^{2}\,\mathrm{d}r / r. \end{math} This is~\(o( \mathcal{H}( \ell ) ),\) because~\(\omega( r )\to0\) as~$r\to0$ and~\(\mathcal{H}( \ell ) \to \infty.\) The
inequality for~\(\omega( \ell )^{2}L\) holds as~$\omega$ is increasing. Finally
\begin{math} ( \lambda_{h} - 1 )I_{\ell} = \mathcal{O}( \omega( \ell )^{2}L ), \end{math} since~\(|I_{\ell}| \leq CL.\)

Taking~$\sigma = 1,$ the integral of~$\Omega / r$ is~\(\mathcal{H}( \ell ) + \mathcal{O}( 1 ).\) The choices~\(c_{-}=\mp1\) give the two asserted equivalents~\(\pm \mathcal{H}( \ell ) / 2\) for~$\log D_{h}.$

\emph{Powers of the logarithm.} For given~$\alpha\neq0$ choose
\(c_{-} = -\operatorname{sgn} \alpha\) and
\begin{math} \omega \left ( r \right ) = 2 \left \lvert \alpha \right \rvert / \log \left ( 1 / r \right ) \end{math}
for~\(0<r \leq r_{1}.\) This function is increasing, and concave for~$\log(1/r)>2.$ Continue it linearly with its slope at~\begin{math} r_{1}. \end{math} The slope tends to infinity as~\(r_{ 1 }\to0,\) so for small~$ r_{1} $ we have~\(\omega(1)\geq1,\) and~\begin{math} \omega(r) \ge r \end{math} on~$[0,1]$ by concavity.
As \begin{math} \int_0^1 \omega \left(r \right)^2\,\mathrm d r/r < \infty \end{math}
and~\begin{math} \omega \left(\ell \right)^{2} L=4\alpha^{2}/L\to0 \end{math} for small~$ \ell, $ the error in the last formula for~\(\log D_{h}\)
has a limit. Indeed the quadratic remainder in~$I_\ell$ converges as~$\ell\to0,$ and all other errors tend to zero. The leading term is
\[
 -\frac{c_-}2\int_\ell^{r_1}\frac{2|\alpha|}{\log(1/r)}\frac{\mathrm dr}r=\alpha\log\log(1/\ell)+\text{const} .
\]
Since~\begin{math} \log( 1 / \ell ) = \tfrac{1}{2}\log( 1 / h ), \end{math} this gives \begin{math} D_{h} \sim c \left ( \log \left ( 1 / h \right ) \right )^{\alpha}, \end{math}
$c > 0.$

\smallskip\noindent\emph{Step 7: an interval of limit points.}
We let~$\sigma$ change sign on longer and longer intervals. Write~\begin{math} \mathcal{H}( \mathrm{e}^{-L} ) = \int_{0}^{L}\omega( \mathrm{e}^{-v} )\,\mathrm{d}v, \end{math} where~$L\geq0$ is now a variable. Define~$L_{m}$ by \begin{math} \mathcal{H} \left ( \mathrm{e}^{-L_{m}} \right ) = m!. \end{math}
Since~\(\mathcal{H} \left ( \mathrm{e}^{-L} \right )\) has bounded derivative in~$L$ and~\begin{math} ( m + 1 )!-m! \to \infty, \end{math}
\begin{math} L_{m + 1} - L_{m} \to \infty. \end{math} We can therefore put~\(\sigma = \left ( -1 \right )^{m}\)
on~\begin{math} \left [ L_{m} + 1, L_{m + 1} \right ] \end{math} for all large~$m,$ joining these values linearly on the intervals~\([L_{m}, L_{m} + 1]\) and
extending constantly to the left. This~$\sigma$ is Lipschitz, and~\(|\sigma|<1\) only inside intervals of length one which are far apart, so it has the properties required in Step~1. At~\(\ell = \mathrm{e}^{-L_{m + 1}}\) we obtain
\begin{equation*}
  \int_{\ell}^{r_{0}} \Omega \left ( r \right ) \frac{\mathrm{d} r}{r} = \left ( -1 \right )^{m} \left (
    m + 1 \right )! + \mathcal{O} \left ( m! \right ).
\end{equation*}
To see this put~\(r = \mathrm{e}^{-v}.\) The interval~\(L_{m} + 1 \leq v \leq L_{m + 1}\) contributes~\(( -1 )^{m}\) times \begin{math} ( m + 1 )!-m!-\mathcal{O}( 1 ). \end{math} The integral over~\(v \leq L_{m} + 1,\) i.e.\ above~\(\mathrm{e}^{-1 - L_{m}},\) is bounded by~\(m! + \mathcal{O} \left ( 1 \right ).\) After
division by~\(\mathcal{H}( \ell ) = ( m + 1 )!\) the formula for~$\log D_{h}$ in Step~6 gives the limit points~\(\mp c_{-}/2,\) according to the parity of~$m,$ that
is, both endpoints~\(\pm1 / 2.\) The quotient~\(\log D_{h} / \mathcal{H}( \ell )\) is continuous in~$h > 0,$ since the two lowest eigenvalues are simple. It therefore takes every intermediate value for arbitrarily small~$h.$
As~\(\left \lvert \Omega \right \rvert \leq \omega,\) its limit points lie in~\([-1 / 2, 1 / 2].\) So the set of limit points is the entire interval.
\end{proof}
\subsection{Magnetic transport}\label{sec:magnetic-transport}
To justify the one-well calculation of \S\ref{sec:why-gaussian}, we approximate the Dirichlet
state~$u_{z}$ at~$\varepsilon = \ell z,$ $\ell = \sqrt{h},$
by~\begin{math} u_{0} \exp \left ( \mathrm{i} z \theta / \ell - z^{2} q \right ). \end{math} Here~\(u_{0} > 0\) is the
Dirichlet ground state at zero field, $\theta$ is the first-order phase and~$q$ the
second-order phase of~\eqref{eq:phase-and-transport}. Keeping~$u_{0}$ exact
avoids any assumption on the limit of the \hyperlink{well-amplitude}{zero-field
amplitude}~$b_{h}.$ With~$p = \nabla d$ the two phases satisfy the transport equations
\begin{equation}\label{eq:transport-equations}
  p \cdot B = 0, \qquad 2 p \cdot \nabla q = \left \lvert B \right \rvert^{2}, \qquad B = A - \nabla
    \theta.
\end{equation}
The first identity follows from~$B = \mathsf{R} p$ in~\eqref{eq:skew-symmetry}, since
\(p \cdot \mathsf{R} p = 0\) for a skew-symmetric matrix~$\mathsf{R}.$ For the second we use the
\hyperlink{flow}{flow}~$X_{t},$ which solves~\begin{math} \partial_{t} X_{t} x = -2 p \left ( X_{t} x \right ). \end{math}
Since~\begin{math} X_{t + s} = X_{s} \circ X_{t}, \end{math} the definition of~$q$ gives
\begin{equation*}
  q \left ( X_{t} x \right ) = \int_{t}^{\infty} \left \lvert B \left ( X_{s} x \right )
    \right \rvert^{2}\,\mathrm{d} s = q \left ( x \right ) - \int_{0}^{t} \left \lvert B \left ( X_{s} x
    \right ) \right \rvert^{2}\,\mathrm{d} s.
\end{equation*}
If~$q$ is differentiable, we differentiate at~$t = 0$ and obtain
\begin{math} -2 p \cdot \nabla q = -\left \lvert B \right \rvert^{2}. \end{math} In general~$B$ and~$q$ are only
continuous, and the second equation in~\eqref{eq:transport-equations} is meant in the sense of
distributions, where $p \cdot \nabla q$ is the functional
\begin{math} \varphi \mapsto - \int q \operatorname{div} \left ( \varphi p \right ) \,\mathrm{d} x. \end{math} To prove it,
let~$\varphi$ be a smooth function with compact support in the tube. For
small~$\left \lvert t \right \rvert$ the change of variables~\(y = X_{t} x\) gives
\begin{equation*}
  \int q \left ( X_{t} x \right ) \varphi \left ( x \right ) \,\mathrm{d} x = \int q \left ( y \right )
    \varphi \left ( X_{-t} y \right ) \det D X_{-t} \left ( y \right ) \,\mathrm{d} y.
\end{equation*}
We have \begin{math} \partial_{t} X_{-t} y |_{t = 0} = 2 p \left ( y \right ) \end{math} and
\begin{math} \partial_{t} \det D X_{-t} \left ( y \right ) |_{t = 0} = 2 \operatorname{div} p \left ( y \right ), \end{math}
so the derivative of the right side at~$t = 0$ is
\begin{math} \int q \left ( 2 p \cdot \nabla \varphi + 2 \varphi \operatorname{div} p \right ) = 2 \int q
\operatorname{div} \left ( \varphi p \right ). \end{math}
The derivative of the left side at~$t = 0$ is
\(-\int \left \lvert B \right \rvert^{2} \varphi\) by the formula for~\(q \left ( X_{t} x \right ).\) Equating
the two proves the second equation.

\begin{lemma}\label{lem:dirichlet-state}
Let~$u_{z}$ be normalized as in \S\ref{sec:single-well}. For
\begin{math} \left \lvert \operatorname{Re} z \right \rvert \leq M \sqrt{\log \left ( 1 / s_{h} \right )}, \end{math}
\(\left \lvert \operatorname{Im} z \right \rvert \leq T,\) on compact subsets of the tube away
from~$a$ we have
\begin{equation}\label{eq:magnetic-approximation}
  \frac{\exp \left ( -\tfrac{\mathrm{i} z \theta}{\ell} \right )}{u_{0}} \binom{u_{z}}{\left ( h \nabla
    - \mathrm{i} z \ell A \right ) u_{z}} = \mathrm{e}^{-z^{2} q} \binom{1}{-p} + \mathcal{O}_{M, T} \left (
    \left ( 1 + \left \lvert z \right \rvert \right )^{3} s_{h} \right ).
\end{equation}
This holds uniformly for the family of Theorem~\ref{thm:smooth-quartic}.
\end{lemma}
\begin{proof}
For smooth fields compare the transport equations in~\cite[\S2]{HSB}. The idea is to insert the
approximate state into the equation for~\begin{math} u_{ z }, \end{math} to show that the resulting error is small relative
to the approximate state itself, and to deduce from a comparison principle that the difference of the
two states is small relative to~$u_0.$
With continuous~$F,$ the derivatives of~$\theta, q$ needed to apply the Schr\"odinger operator need
not exist classically. We therefore average both functions at radius~\begin{math} \ell \end{math} as in \S \ref{sec:proofs}.
The proof has six steps. Step~1 bounds the errors made by averaging. Step~2 computes the error in the
Schr\"odinger equation. Step~3 constructs a supersolution. Step~4 compares the difference of the
states with it. Step~5 estimates the gradient of the difference, and Step~6 returns from the averaged
phases to~$\theta$ and~$q.$

\smallskip \noindent\emph{Notation and standing facts.}
Throughout the proof~$A$ is the potential in the Coulomb gauge of \S \ref{sec:proofs} with~\begin{math} A \left(a \right)=0, \end{math}
for which the estimates\nobreakspace \eqref{eq:coulomb-gauge} hold.
We work on a compact part of the tube and on the domain~$ U $ of~$u_z,$ which we take large enough
to contain the domain\nobreakspace \(\Omega\) of Step~4. A bar denotes the \hyperlink{smoothing}{average} at scale~\begin{math} \ell, \end{math}
that is, convolution with a smooth radial probability density~\(\chi_{\ell}\) supported
in~\begin{math} B \left ( 0, \ell \right ), \end{math}
so that \(\left\lVert \nabla^j \chi_\ell \right\rVert_1 \le C_j \ell^{-j}.\) Write
\[
  r \coloneqq \left\lvert x-a \right\rvert,\qquad D_\ell \coloneqq \left(r+\ell \right)
    s_h,\qquad A_\ell \coloneqq A-\nabla \bar{\theta}.
\]
Thus\nobreakspace \(D_\ell\) is a function of\nobreakspace $x,$ which will measure all errors. It should not be confused with
the function\nobreakspace \(D \mleft ( r \mright )\) of~\eqref{eq:coulomb-gauge} or with the derivative~\ensuremath{D.} We recall that
$s_h=\omega \left(\ell \right) \ge \ell$ and that concavity of~$ \omega $ gives
\(\omega \left(\lambda t \right) \leq \left(1+\lambda \right) \omega \left(t \right).\)
Since~$r$ is bounded, we have
\begin{equation}\label{eq:p3-size-of-Dl}
  h \leq \ell s_{h} \leq D_{\ell} \leq C s_{h}, \qquad \left ( r + \ell \right ) \left ( \ell + D_{\ell}
    \right ) \leq C D_{\ell}.
\end{equation}
We shall also use
\(\left \lvert p \right \rvert = \sqrt{V} \leq C r,\)
\begin{math} \left \lvert p \left ( x \right ) - p \left ( y \right ) \right \rvert \leq C \left \lvert x - y \right \rvert \end{math}
and, by the contraction estimate~\eqref{eq:contraction-of-flow} for the flow,
\begin{equation}\label{eq:p3-flow-distance}
  \left \lvert X_{t} x - a \right \rvert \leq C r \mathrm{e}^{-c t}, \qquad \left \lvert X_{t} x - X_{t} y
    \right \rvert \leq C \left \lvert x - y \right \rvert \mathrm{e}^{-c t}.
\end{equation}
For the second bound suppose first that~\(\left \lvert x - y \right \rvert\) is so small that the segment from~$x$
to~$y$ lies in a slightly larger compact part of the tube. Then we integrate the bound for~$D X_{t}$ along this
segment. If~\(\left \lvert x - y \right \rvert\) is bounded below, the bound follows from
\begin{math} \left \lvert X_{t} x - a \right \rvert + \left \lvert X_{t} y - a \right \rvert \leq C \mathrm{e}^{-c t}. \end{math} The first
bound is the case~$y = a,$ since~\(X_{t} a = a.\)

\smallskip\noindent\emph{Step 1: errors made by averaging.}
We prove, on a slightly smaller tube,
\begin{equation}\label{eq:regularized-phase}
  \begin{aligned}
    \left\lvert \bar{\theta} - \theta \right\rvert & \leq C \ell s_{h}, \qquad \left\lvert \bar{q} -
      q \right\rvert + \ell \left\lvert \nabla \bar{q} \right\rvert + \ell^{2} \left\lvert D^{2}
      \bar{q} \right\rvert \leq C D_{\ell}, \\
    \left\lvert A_{\ell} - B \right\rvert + \ell \left\lvert \operatorname{div} A_{\ell}
      \right\rvert & \leq C D_{\ell}, \qquad \left\lvert p \cdot A_{\ell} \right\rvert \leq C \ell
      D_{\ell}, \qquad \left\lvert 2 p \cdot \nabla \bar{q} - \left\lvert A_{\ell} \right\rvert^{2}
      \right\rvert \leq C D_{\ell}.
  \end{aligned}
\end{equation}

\emph{(a) The modulus of~$\mathsf{R}$ and the sizes of~\(B, \theta, q.\)}
In~\eqref{eq:skew-symmetry} we have
\begin{math} \mathsf{R} \left ( x \right ) = \int_{-\infty}^{0} Y_{x}^{T} F \left ( z_{x} \right ) Y_{x}\,\mathrm{d} s' \end{math}
with~\(Y_{x} = D_{x} z_{x}.\) By \S\ref{sec:distance-from-one-well}, \begin{math} Y_{x} b = L_{x}^{-1} \left ( 0, b
\right ) \end{math} is bounded in~\(H^{2} \left ( \mathbb{R}_{-} \right ),\) and
\begin{equation*}
  \left \lVert Y_{x} - Y_{y} \right\rVert_{H^{2}} \leq C \left \lVert L_{x}^{-1} \left ( L_{y} - L_{x}
    \right ) L_{y}^{-1} \right \rVert \leq C \left \lVert D^{2} V \left ( z_{x} \right ) - D^{2} V \left (
    z_{y} \right ) \right\rVert_{\infty} \leq C \omega \left ( \left \lvert x - y \right \rvert \right ).
\end{equation*}
Also~\begin{math} \left \lvert F \left ( z_{x} \right ) - F \left ( z_{y} \right ) \right \rvert \leq C \omega \left (
\left \lvert x - y \right \rvert \right ) \end{math} because
\begin{math} \left \lVert z_{x} - z_{y} \right\rVert_{\infty} \leq C \left \lvert x - y \right \rvert. \end{math} Changing the three
factors of the integrand one at a time and using the Cauchy--Schwarz inequality in~$s',$ we find
\begin{equation}\label{eq:p3-modulus-R}
  \left \lvert \mathsf{R} \left ( x \right ) \right \rvert \leq C, \qquad \left \lvert \mathsf{R} \left ( x
    \right ) - \mathsf{R} \left ( y \right ) \right \rvert \leq C \omega \left ( \left \lvert x - y
    \right \rvert \right ).
\end{equation}
Hence~\begin{math} \left \lvert B \right \rvert = \left \lvert \mathsf{R} p \right \rvert \leq C r, \end{math} and the first bound
in~\eqref{eq:p3-flow-distance} gives
\begin{math} q \left ( x \right ) \leq C \int_{0}^{\infty} r^{2} \mathrm{e}^{-2 c t}\,\mathrm{d} t \leq C r^{2}. \end{math}

For~$\theta$ near~$a$ recall that~\(A \left ( a \right ) = 0,\) so~\eqref{eq:coulomb-gauge} gives
\begin{math} \left \lvert A \left ( y \right ) \right \rvert \leq C \rho D \left ( \rho \right ) \end{math}
for~\(\rho = \left \lvert y - a \right \rvert.\) At~\(y = z_{x} \left ( s' \right )\) we
have~\(\rho \leq C r \mathrm{e}^{c s'}\) and
\begin{math} \left \lvert \dot{z}_{x} \left ( s' \right ) \right \rvert = \left \lvert p \left ( y \right ) \right \rvert \leq C r
\mathrm{e}^{c s'}. \end{math} For~\(0 < \rho \leq r \leq 1,\)
\begin{equation*}
  D \left ( \rho \right ) = D \left ( r \right ) + \int_{\rho}^{r} \omega \left ( t \right )
    \,\frac{\mathrm{d} t}{t} \leq D \left ( r \right ) \Big( 1 + C \log \frac{r}{\rho} \Big ),
\end{equation*}
since~\begin{math} \omega \left ( t \right ) \leq \omega \left ( 1 \right ) \leq C D \left ( r \right ). \end{math}
For~$\rho \geq r$ simply~\begin{math} D \left ( \rho \right ) \leq D \left ( r \right ). \end{math} As
\begin{math} \rho \left ( 1 + C \log \left ( r / \rho \right ) \right ) \leq C' \sqrt{r \rho} \end{math} for~$\rho \leq r,$ we
obtain~\begin{math} \rho D \left ( \rho \right ) \leq C \sqrt{r \rho}\,D \left ( r \right ) \end{math} whenever~$\rho \leq C r.$
The integrand of~\(\theta \left ( x \right )\) is therefore at most
\begin{math} C r^{2} D \left ( r \right ) \mathrm{e}^{3 c s' / 2}, \end{math} and
\begin{equation}\label{eq:p3-size-theta}
  \left\lvert \theta \left( x \right) \right\rvert \leq C r^{2} D \left( r \right) \quad \text{near } a.
\end{equation}

\emph{(b) Oscillation on balls of radius~$\ell.$}
Let~\(\left \lvert y - x \right \rvert \leq \ell.\) From
\begin{math} B \left ( y \right ) - B \left ( x \right ) = \mathsf{R} \left ( x \right ) \left ( p \left ( y \right ) - p \left ( x
\right ) \right ) + \left ( \mathsf{R} \left ( y \right ) - \mathsf{R} \left ( x \right ) \right ) p \left ( y \right ) \end{math}
and~\eqref{eq:p3-modulus-R} we get
\begin{equation*}
  \left \lvert B \left ( y \right ) - B \left ( x \right ) \right \rvert \leq C \ell + C s_{h} \left ( r + \ell
    \right ) = C \left ( \ell + D_{\ell} \right ) \leq C' s_{h}.
\end{equation*}
The oscillation of~$A$ is at most~\(C \ell D \left ( \ell \right ) \leq C s_{h}\) by the last two bounds
in~\eqref{eq:coulomb-gauge}. Hence the oscillation of~\(\nabla \theta = A - B\)
on~\(B \left ( x, \ell \right )\) is at most~\(C s_{h}.\) For~$q$ we use
\begin{equation*}
  \left \lvert q \left ( x \right ) - q \left ( y \right ) \right \rvert \leq \int_{0}^{\infty} \left \lvert B
    \left ( X_{t} x \right ) - B \left ( X_{t} y \right ) \right \rvert \left ( \left \lvert B \left ( X_{t} x
    \right ) \right \rvert + \left \lvert B \left ( X_{t} y \right ) \right \rvert \right ) \,\mathrm{d} t.
\end{equation*}
By~\eqref{eq:p3-flow-distance} the points~\(X_{t} x, X_{t} y\) are at distance at
most~\(C \ell \mathrm{e}^{-c t}\) from each other and at most~\begin{math} C \left ( r + \ell \right ) \mathrm{e}^{-c t} \end{math}
from~$a.$ The estimate just used for~$B$ bounds the first factor
by~\begin{math} C \left ( \ell + s_{h} \left ( r + \ell \right ) \right ) \mathrm{e}^{-c t}, \end{math} and the second factor is at
most~\begin{math} C \left ( r + \ell \right ) \mathrm{e}^{-c t}. \end{math} Integrating and using~\eqref{eq:p3-size-of-Dl} we
obtain
\begin{equation}\label{eq:p3-osc-q}
  \sup_{\left \lvert y - x \right \rvert \leq \ell} \left \lvert q \left ( x \right ) - q \left ( y \right )
    \right \rvert \leq C \left ( r + \ell \right ) \left ( \ell + D_{\ell} \right ) \leq C' D_{\ell}.
\end{equation}

\emph{(c) The first line of~\eqref{eq:regularized-phase}.}
Since~$\chi_{\ell}$ is even,~\begin{math} \int \chi_{\ell} \left ( w \right ) w\,\mathrm{d} w = 0. \end{math} Hence
\begin{equation*}
  \left \lvert \bar{\theta} \left ( x \right ) - \theta \left ( x \right ) \right \rvert = \Big\lvert \int
    \chi_{\ell} \left ( w \right ) \left ( \theta \left ( x - w \right ) - \theta \left ( x \right ) + w \cdot
    \nabla \theta \left ( x \right ) \right ) \,\mathrm{d} w \Big\rvert \leq \ell \sup_{\left \lvert y - x
    \right \rvert \leq \ell} \left \lvert \nabla \theta \left ( y \right ) - \nabla \theta \left ( x \right )
    \right \rvert \leq C \ell s_{h}.
\end{equation*}
The same computation for~$p,$ whose derivative has modulus~$C \omega$ by
\S\ref{sec:distance-from-one-well}, gives
\begin{math} \left \lvert \bar{p} - p \right \rvert \leq C \ell s_{h}. \end{math} For~$q$ the
bound~\(\left \lvert \bar{q} - q \right \rvert \leq C D_{\ell}\) is~\eqref{eq:p3-osc-q}. For~\(j = 1, 2\) the
derivative~\(\nabla^{j} \chi_{\ell}\) has integral zero, so we may subtract~\(q \left ( x \right ):\)
\begin{equation*}
  \left \lvert \nabla^{j} \bar{q} \left ( x \right ) \right \rvert = \Big\lvert \int \nabla^{j} \chi_{\ell}
    \left ( x - y \right ) \left ( q \left ( y \right ) - q \left ( x \right ) \right ) \,\mathrm{d} y
    \Big\rvert \leq C \ell^{-j} D_{\ell}.
\end{equation*}

\emph{(d) The bounds for~$A_{\ell}.$}
Averaging~\(B = A - \nabla \theta\) gives~\(\nabla \bar{\theta} = \bar{A} - \bar{B},\) hence
\(A_{\ell} = A - \bar{A} + \bar{B}.\) Fix~$x$ and split
\begin{equation*}
  B \left ( y \right ) = \mathsf{R} \left ( x \right ) p \left ( y \right ) + R_{x} \left ( y \right ),
    \qquad R_{x} \left ( y \right ) = \left ( \mathsf{R} \left ( y \right ) - \mathsf{R} \left ( x \right )
    \right ) p \left ( y \right ).
\end{equation*}
For~\(\left \lvert y - x \right \rvert \leq \ell\) the modulus~\eqref{eq:p3-modulus-R}
and~\begin{math} \left \lvert p \left ( y \right ) \right \rvert \leq C \left ( r + \ell \right ) \end{math} give the first of the
following bounds. For the second we use
\begin{math} p \left ( y \right ) \cdot R_{x} \left ( y \right ) = 0, \end{math} which holds
since~\begin{math} \mathsf{R} \left ( y \right ) - \mathsf{R} \left ( x \right ) \end{math} is skew-symmetric:
\begin{equation*}
  \left \lvert R_{x} \left ( y \right ) \right \rvert \leq C D_{\ell}, \qquad p \left ( x \right ) \cdot
    R_{x} \left ( y \right ) = \left ( p \left ( x \right ) - p \left ( y \right ) \right ) \cdot R_{x}
    \left ( y \right ) = \mathcal{O} \left ( \ell D_{\ell} \right ).
\end{equation*}
At the point~$x$ we have~\(R_{x} \left ( x \right ) = 0,\) hence
\begin{equation*}
  A_{\ell} \left ( x \right ) - B \left ( x \right ) = \left ( A - \bar{A} \right ) \left ( x \right ) +
    \mathsf{R} \left ( x \right ) \left ( \bar{p} - p \right ) \left ( x \right ) + \int \chi_{\ell} \left ( x - y
    \right ) R_{x} \left ( y \right ) \,\mathrm{d} y.
\end{equation*}
The first two terms are~\(\mathcal{O} \left ( \ell s_{h} \right ),\) by~\eqref{eq:coulomb-gauge} and by the
bound for~$\bar{p} - p,$ and the third is~\(\mathcal{O} \left ( D_{\ell} \right ).\) This
gives~\begin{math} \left \lvert A_{\ell} - B \right \rvert \leq C D_{\ell}. \end{math} In particular
\begin{equation}\label{eq:p3-size-Al}
  \left \lvert A_{\ell} \right \rvert \leq C \left ( r + \ell \right ).
\end{equation}

For the divergence write, with~$x$ still fixed and~$x'$ near~$x,$
\begin{equation*}
  \operatorname{div} \bar{B} \left ( x' \right ) = \int \chi_{\ell} \left ( x' - y \right )
    \operatorname{div}_{y} \left ( \mathsf{R} \left ( x \right ) p \left ( y \right ) \right ) \,\mathrm{d} y +
    \int \nabla \chi_{\ell} \left ( x' - y \right ) \cdot R_{x} \left ( y \right ) \,\mathrm{d} y.
\end{equation*}
The first integral vanishes, since
\begin{math} \operatorname{div}_{y} \left ( \mathsf{R} \left ( x \right ) p \left ( y \right ) \right ) = \sum_{j, k}
\mathsf{R}_{j k} \left ( x \right ) \partial_{j} p_{k} \left ( y \right ) \end{math}
pairs a skew-symmetric matrix with the symmetric matrix~\(D p = D^{2} d.\)
At~$x' = x$ the second is at most
\begin{math} \left \lVert \nabla \chi_{\ell} \right\rVert_{1} \sup \left \lvert R_{x} \right \rvert \leq C D_{\ell} /
\ell. \end{math}
It remains to bound~\(\operatorname{div} \left ( A - \bar{A} \right ).\) Near the well the
divergence of~$A$ is zero in the Coulomb gauge, and after an additional smooth gauge change it is a
smooth function. Its difference from its average is then at most~$C \ell,$ and
\(\ell \cdot \ell \leq D_{\ell}.\) Away from the well~$\operatorname{div} A$ is bounded and
\(\ell \leq s_{h} \leq C D_{\ell}.\) In both cases
\begin{math} \ell \left \lvert \operatorname{div} A_{\ell} \right \rvert \leq C D_{\ell}. \end{math}

For the radial component,~\begin{math} p \left ( x \right ) \cdot \mathsf{R} \left ( x \right ) p \left ( x \right ) = 0 \end{math}
gives
\begin{equation*}
  p \cdot A_{\ell} \left ( x \right ) = p \left ( x \right ) \cdot \left ( A - \bar{A} \right ) \left ( x
    \right ) + p \left ( x \right ) \cdot \mathsf{R} \left ( x \right ) \left ( \bar{p} - p \right ) \left ( x
    \right ) + \int \chi_{\ell} \left ( x - y \right ) p \left ( x \right ) \cdot R_{x} \left ( y \right )
    \,\mathrm{d} y.
\end{equation*}
The first two terms are at most~\(C r \ell s_{h} \leq C \ell D_{\ell},\) and so is the third by the
bound for~\begin{math} p \left ( x \right ) \cdot R_{x} \left ( y \right ). \end{math}

\emph{(e) The averaged second transport equation.}
We average the second equation in~\eqref{eq:transport-equations}. Its right side becomes
\(\overline{\left \lvert B \right \rvert^{2}}.\) On the left we exchange averaging with~$p \cdot \nabla.$
By the definition of~$p \cdot \nabla q$ as a distribution, and
since~\begin{math} \nabla_{x} \chi_{\ell} \left ( x - y \right ) = -\nabla_{y} \chi_{\ell} \left ( x - y \right ), \end{math}
\begin{equation*}
  \overline{p \cdot \nabla q} \left ( x \right ) = -\int q \left ( y \right ) \operatorname{div}_{y} \left (
    \chi_{\ell} \left ( x - y \right ) p \left ( y \right ) \right ) \,\mathrm{d} y, \qquad p \left ( x \right )
    \cdot \nabla \bar{q} \left ( x \right ) = -\int q \left ( y \right ) \operatorname{div}_{y} \left (
    \chi_{\ell} \left ( x - y \right ) p \left ( x \right ) \right ) \,\mathrm{d} y.
\end{equation*}
The integral over~$y$ of the divergence of a compactly supported field is zero, so we may
subtract~\(q \left ( x \right )\) in the difference:
\begin{equation*}
  \left ( p \cdot \nabla \bar{q} - \overline{p \cdot \nabla q} \right ) \left ( x \right ) = -\int \left ( q
    \left ( y \right ) - q \left ( x \right ) \right ) \operatorname{div}_{y} \big( \chi_{\ell} \left ( x - y
    \right ) \left ( p \left ( x \right ) - p \left ( y \right ) \right ) \big )\,\mathrm{d} y.
\end{equation*}
The divergence here is bounded by
\begin{math} C \ell \left \lvert \nabla \chi_{\ell} \left ( x - y \right ) \right \rvert + C \chi_{\ell} \left ( x - y \right ), \end{math}
since~\begin{math} \left \lvert p \left ( x \right ) - p \left ( y \right ) \right \rvert \leq C \ell. \end{math} Its~$L^{1}$ norm
in~$y$ is bounded by a constant. By~\eqref{eq:p3-osc-q} the difference
is~\(\mathcal{O} \left ( D_{\ell} \right ).\)

Finally, for~\(\left \lvert y - x \right \rvert \leq \ell,\) the bounds in (b) and (d) give
\begin{equation*}
  \big\lvert \left \lvert B \left ( y \right ) \right \rvert^{2} - \left \lvert A_{\ell} \left ( x \right )
    \right \rvert^{2} \big\rvert \leq \left \lvert B \left ( y \right ) - A_{\ell} \left ( x \right )
    \right \rvert \left ( \left \lvert B \left ( y \right ) \right \rvert + \left \lvert A_{\ell} \left ( x
    \right ) \right \rvert \right ) \leq C \left ( \ell + D_{\ell} \right ) \left ( r + \ell \right ) \leq C'
    D_{\ell},
\end{equation*}
so \begin{math} \big\lvert \overline{\left \lvert B \right \rvert^{2}} - \left \lvert A_{\ell} \right \rvert^{2} \big\rvert
 \leq C D_{\ell}. \end{math} Together with \begin{math} 2\,\overline{p \cdot \nabla q} = \overline{\left \lvert B
\right \rvert^{2}} \end{math} this proves the last estimate in~\eqref{eq:regularized-phase}.

\smallskip\noindent\emph{Step 2: the approximate state almost solves the equation.}
Squares of complex vectors are bilinear, \begin{math} Z^{2} = \sum_{j} Z_{j}^{2}. \end{math} The operator at
field~$\varepsilon = \ell z$ is
\begin{equation*}
  P = \left ( -\mathrm{i} h \nabla - \ell z A \right )^{2} + V = -\left ( h \nabla - \mathrm{i} z \ell A
    \right )^{2} + V.
\end{equation*}
Since~\(h / \ell = \ell,\) we have
\begin{equation}\label{eq:p3-gauge}
  \mathrm{e}^{-\mathrm{i} z \bar{\theta} / \ell} \left ( h \nabla - \mathrm{i} z \ell A \right )
    \mathrm{e}^{\mathrm{i} z \bar{\theta} / \ell} = h \nabla - \mathrm{i} z \ell \left ( A - \nabla
    \bar{\theta} \right ) = h \nabla - \mathrm{i} z \ell A_{\ell}.
\end{equation}
Thus removing the factor~\(\mathrm{e}^{\mathrm{i} z \bar{\theta} / \ell}\) from a function replaces~$A$
by~$A_{\ell}$ in the operator. Denote the resulting operator by~\(P \left ( A_{\ell} \right ).\) We insert
the approximate state
\begin{equation*}
  v \coloneqq u_{0} \mathrm{e}^{-z^{2} \bar{q}}, \qquad \text{and put} \quad \mathcal{B} \coloneqq
    \mathrm{i} z A_{\ell} + z^{2} \ell \nabla \bar{q}.
\end{equation*}
Here~$\mathcal{B}$ is a complex vector field, different from~$B.$ As
\begin{math} h z^{2} \nabla \bar{q} = \ell \cdot z^{2} \ell \nabla \bar{q}, \end{math} conjugation gives
\begin{equation*}
  \mathrm{e}^{z^{2} \bar{q}} \left ( h \nabla - \mathrm{i} z \ell A_{\ell} \right ) \mathrm{e}^{-z^{2}
    \bar{q}} = h \nabla - \ell \mathcal{B}.
\end{equation*}
We square this and apply it to~$u_{0}:$
\begin{equation*}
  -\left ( h \nabla - \ell \mathcal{B} \right )^{2} u_{0} = -h^{2} \Delta u_{0} + h \ell \left (
    \operatorname{div} \mathcal{B} \right ) u_{0} + 2 h \ell \mathcal{B} \cdot \nabla u_{0} - h
    \mathcal{B}^{2} u_{0}.
\end{equation*}
Now use \begin{math} -h^{2} \Delta u_{0} + V u_{0} = \mu_{0} u_{0} \end{math} and
\begin{math} \nabla \log u_{0} = -p / h + \nabla \psi, \end{math} where~\(\psi = \log b_{h}\) is the logarithm of the
amplitude in~\hyperlink{well-amplitude}{\begin{math} u_{0} = h^{-n / 4} \mathrm{e}^{-d / h} b_{h} \end{math}}. Dividing
by~$h u_{0}$ we obtain
\begin{equation}\label{eq:residual}
  \frac{\left ( P \left ( A_{\ell} \right ) - \mu_{z} \right ) v}{h v} = \frac{\mu_{0} - \mu_{z}}{h} -
    \frac{2}{\ell} p \cdot \mathcal{B} - \mathcal{B}^{2} + \ell \operatorname{div} \mathcal{B} + 2
    \ell \mathcal{B} \cdot \nabla \psi.
\end{equation}
We bound the right side. Inserting~$\mathcal{B}$ and sorting by powers of~$z$ gives
\begin{equation*}
  -\frac{2}{\ell} p \cdot \mathcal{B} - \mathcal{B}^{2} = -\frac{2 \mathrm{i} z}{\ell}\,p \cdot A_{\ell} +
    z^{2} \left ( \left \lvert A_{\ell} \right \rvert^{2} - 2 p \cdot \nabla \bar{q} \right ) - 2 \mathrm{i}
    z^{3} \ell A_{\ell} \cdot \nabla \bar{q} - z^{4} \ell^{2} \left \lvert \nabla \bar{q}
    \right \rvert^{2}.
\end{equation*}
This is the place where the transport equations are used. By the fourth and fifth estimates
in~\eqref{eq:regularized-phase} the terms of degree one and two are
\begin{math} \mathcal{O} \left ( \left ( \left \lvert z \right \rvert + \left \lvert z \right \rvert^{2} \right ) D_{\ell} \right ). \end{math}
By~\(\ell \left \lvert \nabla \bar{q} \right \rvert \leq C D_{\ell}\) and~\eqref{eq:p3-size-Al} the cubic and
quartic terms are
\begin{math} \mathcal{O} \left ( \left ( \left \lvert z \right \rvert^{3} + \left \lvert z \right \rvert^{4} D_{\ell} \right )
D_{\ell} \right ). \end{math} In the range of the lemma
\begin{math} \left \lvert z \right \rvert D_{\ell} \leq C \left ( 1 + \sqrt{\log \left ( 1 / s_{h} \right )} \right ) s_{h} = o \left (
1 \right ), \end{math} so the quartic term is also~\begin{math} \mathcal{O} \left ( \left \lvert z \right \rvert^{3} D_{\ell} \right ). \end{math}
The other terms in~\eqref{eq:residual} satisfy
\begin{align*}
  \left\lvert \mu_{0} - \mu_{z} \right\rvert / h & \leq C h \left\lvert z \right\rvert^{2} \leq C
    \left\lvert z \right\rvert^{2} D_{\ell} && \text{by the energy
    estimate~\eqref{eq:one-well-energy} and~\eqref{eq:p3-size-of-Dl}}, \\
  \ell \left\lvert \operatorname{div} \mathcal{B} \right\rvert & \leq \left\lvert z \right\rvert \ell
    \left\lvert \operatorname{div} A_{\ell} \right\rvert + \left\lvert z \right\rvert^{2} \ell^{2}
    \left\lvert \Delta \bar{q} \right\rvert \leq C \left( \left\lvert z \right\rvert + \left\lvert z
    \right\rvert^{2} \right) D_{\ell} && \text{by~\eqref{eq:regularized-phase}}, \\
  \ell \left\lvert \mathcal{B} \cdot \nabla \psi \right\rvert & \leq C s_{h} \left( \left\lvert z
    \right\rvert \left( r + \ell \right) + \left\lvert z \right\rvert^{2} D_{\ell} \right) \leq C \left(
    \left\lvert z \right\rvert + \left\lvert z \right\rvert^{2} \right) D_{\ell} && \text{since } \ell
    \left\lvert \nabla \psi \right\rvert \leq C s_{h}
\end{align*}
by the bound~\eqref{eq:logarithmic-derivative} for the logarithmic derivative of the amplitude. Altogether
\begin{equation}\label{eq:residual-bound}
  \left \lvert \left ( P \left ( A_{\ell} \right ) - \mu_{z} \right ) v \right \rvert \leq C h \left ( 1 +
    \left \lvert z \right \rvert \right )^{3} D_{\ell}\,\left \lvert v \right \rvert.
\end{equation}

\smallskip\noindent\emph{Step 3: a supersolution.}
The passage from~\eqref{eq:residual-bound} to a bound on the state uses comparison, since an
unweighted norm bound would lose the decay~\(\mathrm{e}^{-d / h}.\) Put
\begin{equation*}
  E \coloneqq \exp \left ( -\mathrm{i} z \bar{\theta} / \ell \right ) u_{z} - v, \qquad R_{h} \left ( z
    \right ) \coloneqq \left ( 1 + \left \lvert z \right \rvert \right )^{3} s_{h}.
\end{equation*}
We want to show~\begin{math} \left \lvert E \right \rvert \leq C R_{h} \left ( z \right ) u_{0} \end{math} on compact sets away
from~$a.$ By~\eqref{eq:p3-gauge} the first term of~$E$ is annihilated
by~\begin{math} P \left ( A_{\ell} \right ) - \mu_{z}, \end{math} so
\begin{math} \left ( P \left ( A_{\ell} \right ) - \mu_{z} \right ) E = -\left ( P \left ( A_{\ell} \right ) - \mu_{z}
\right ) v. \end{math}
We apply Kato's inequality~\eqref{eq:kato-inequality} with~\(B' = A_{\ell},\)
$b = \ell \operatorname{Im} z$ and~\begin{math} A_{0} = \ell \left ( \operatorname{Re} z \right ) A_{\ell}. \end{math} For
fixed~$h$ the field~$A_{\ell}$ and its divergence are bounded by Step~1, as required there. It gives
\begin{equation}\label{eq:p3-kato-E}
  L \left \lvert E \right \rvert \leq \left \lvert \left ( P \left ( A_{\ell} \right ) - \mu_{z} \right ) v
    \right \rvert, \qquad L = -h^{2} \Delta + V - \operatorname{Re} \mu_{z} - 2 h b A_{\ell} \cdot \nabla - h
    b \operatorname{div} A_{\ell} - b^{2} \left \lvert A_{\ell} \right \rvert^{2}.
\end{equation}
Let~$R \geq 1$ be a large constant, chosen below. On~\(d \geq R^{2} h\) we have~$r \geq c R \ell,$
since~$d \asymp r^{2}$ near~$a,$ and hence~\(D_{\ell} \asymp r s_{h}.\) The right side
of~\eqref{eq:p3-kato-E} is thus at most a constant times~\begin{math} h r R_{h} \left ( z \right ) u_{0}. \end{math} We
therefore look for a function~$f \geq 1$ such that~\(L \left ( u_{0} f \right )\) dominates~\(h r u_{0}.\) We
claim that for suitable constants~$k, R$ and small~$h$
\begin{equation}\label{eq:comparison-function}
  L \left ( u_{0} f \right ) \geq c h r u_{0} f \quad \left ( d \geq R^{2} h \right ), \qquad f = \left ( 1 +
    \sqrt{d} \right ) \mathrm{e}^{k d}.
\end{equation}

First take~$f = 1.$ The equation for~$u_{0}$
and~\begin{math} \nabla \log u_{0} = -p / h + \nabla \psi \end{math} give
\begin{equation*}
  \frac{L u_{0}}{h u_{0}} = \frac{\mu_{0} - \operatorname{Re} \mu_{z}}{h} + \frac{2 b}{h} p \cdot
    A_{\ell} - 2 b A_{\ell} \cdot \nabla \psi - b \operatorname{div} A_{\ell} - \frac{b^{2} \left \lvert
    A_{\ell} \right \rvert^{2}}{h}.
\end{equation*}
Here~\(\left \lvert b \right \rvert \leq T \ell.\) The first term is at least
\(-C \left \lvert z \right \rvert^{2} h.\) The second is at most
\begin{math} 2 T \ell \cdot C \ell D_{\ell} / h = 2 C T D_{\ell} \end{math} in modulus. It is the drift term along~$p,$ and
this is where the bound for~$p \cdot A_{\ell}$ is needed. The third and fourth terms are
at most~\(C_{T} D_{\ell},\) and the last is at
most~\begin{math} C_{T} \left ( r + \ell \right )^{2} \leq 2 C_{T} \left ( r^{2} + h \right ). \end{math} Hence
\begin{equation*}
  \frac{L u_{0}}{h u_{0}} \geq - C_{T} \big( \left ( 1 + \left \lvert z \right \rvert^{2} \right ) h +
    D_{\ell} + r^{2} \big ).
\end{equation*}
For general~$f$ the product rule~\eqref{eq:conjugated-operator} with~\(v = u_{0}\)
and~\(a = b_{h},\) in the notation used there, reads
\begin{equation*}
  \frac{L \left ( u_{0} f \right )}{h u_{0} f} - \frac{L u_{0}}{h u_{0}} = 2 \left ( p - h \nabla \psi - b
    A_{\ell} \right ) \cdot \nabla \log f - \frac{h \Delta f}{f}, \qquad \nabla \log f = \Big( \frac{1}{2
    \sqrt{d} \left ( 1 + \sqrt{d} \right )} + k \Big ) p.
\end{equation*}
Since~\(p \cdot p = V,\) the leading part is~\begin{math} 2 p \cdot \nabla \log f = V / \left ( \sqrt{d} \left ( 1 +
\sqrt{d} \right ) \right ) + 2 k V. \end{math}
As~\(\left \lvert p \right \rvert \leq C \sqrt{d}\) and~$D p$ is bounded, we have
\(\left \lvert \nabla \log f \right \rvert \leq C_{k}\) and
\begin{math} \left \lvert \Delta f \right \rvert \leq C_{k} f / r, \end{math} the factor~$1 / r$ coming from
\begin{math} D^{2} \sqrt{d} = D p / \left ( 2 \sqrt{d} \right ) - p \otimes p / \left ( 4 d^{3 / 2} \right ) = \mathcal{O} \left ( 1 / r \right ). \end{math} With~\(h \left \lvert \nabla \psi \right \rvert \leq C \ell s_{h}\)
and~\begin{math} \left \lvert b A_{\ell} \right \rvert \leq C_{T} \ell \left ( r + \ell \right ) \end{math} we obtain
\begin{equation*}
  \frac{L \left ( u_{0} f \right )}{h u_{0} f} - \frac{L u_{0}}{h u_{0}} = \frac{V}{\sqrt{d} \left ( 1
    + \sqrt{d} \right )} + 2 k V + \mathcal{O}_{k, T} \left ( h / r + \ell s_{h} + \ell \left ( r + \ell \right )
    \right ).
\end{equation*}
On~\(d \geq R^{2} h\) we have~\(\ell \leq C r / R,\) and therefore
\begin{equation*}
  V \asymp d \asymp r^{2}, \qquad h / r \leq C r / R^{2}, \qquad \ell s_{h} + \ell \left ( r + \ell
    \right ) + \left ( 1 + \left \lvert z \right \rvert^{2} \right ) h + D_{\ell} = o \left ( r \right ).
\end{equation*}
The term with~\(\left \lvert z \right \rvert^{2} h\) is of this kind because
\begin{math} \left \lvert z \right \rvert^{2} h \leq C \left \lvert z \right \rvert^{2} \ell r \end{math}
and~\begin{math} \left \lvert z \right \rvert^{2} \ell \leq C \left ( 1 + \log \left ( 1 / s_{h} \right ) \right ) s_{h} \to 0. \end{math}
We choose the constants in this order. First choose~$k$ with~\(2 k V \geq C_{T} r^{2},\) which cancels the
negative term~\(-C_{T} r^{2}.\) The first term~\begin{math} V / \left ( \sqrt{d} \left ( 1 + \sqrt{d} \right ) \right ) \end{math}
is at least~\(c_{1} r.\) Next choose~$R,$ depending on~$k, T,$ so large that the term of
order~$h / r$ is at most~\(c_{1} r / 4.\) For small~$h$ the terms~\(o \left ( r \right )\) are also at
most~\(c_{1} r / 4.\) This gives~\eqref{eq:comparison-function} with~\(c = c_{1} / 2.\)

\smallskip\noindent\emph{Step 4: comparison.}
Take a compact set~$K$ in the tube, not containing~$a,$ whose interior contains the compact set in
the lemma. Choose~$\Omega$ and~$\Phi$ for~$K$ as in~\eqref{eq:strict-distance-inequality}
and~\eqref{eq:boundary-weight}. We show that in~\(\Omega \cap \left\{ d > R^{2} h \right\}\)
\begin{equation*}
  L \left\lvert E \right\rvert \leq C h R_h(z) r u_{0}, \qquad \left\lvert E \right\rvert \leq
  \begin{cases}
    C_{R} R_h(z) u_{0} & \text{on } d = R^{2} h, \\
    h^{-N} \exp \left( -\Phi / h \right) & \text{on } \partial \Omega
  \end{cases}
\end{equation*}
for some fixed~$N.$
For the first bound combine~\eqref{eq:p3-kato-E},~\eqref{eq:residual-bound}, \(D_{\ell} \leq C r s_{h}\) and
\begin{math} \left \lvert v \right \rvert / u_{0} = \mathrm{e}^{-\operatorname{Re} \left ( z^{2} \right ) \bar{q}} \leq 
\mathrm{e}^{T^{2} \bar{q}} \leq C, \end{math}
which holds since~\begin{math} \operatorname{Re} \left ( z^{2} \right ) \geq - \left ( \operatorname{Im} z \right )^{2} \end{math}
and~$\bar{q} \geq 0.$

On the inner boundary~\(d = R^{2} h\) we have~\(r \leq C_{R} \ell.\) By the harmonic
approximation~\eqref{eq:harmonic-approximation}, applied at~$z$ and at~$0,$ both~$u_{z}$
and~$u_{0}$ equal the same Gaussian up to an error relative to~\begin{math} u_{0} \asymp_{R} h^{-n / 4} \end{math} of size
\begin{math} C_{R} \left ( \eta \left ( \ell \right ) + \left \lvert z \right \rvert \ell D \left ( \ell \right ) \right )
 \leq C_{R}' \left ( 1 + \left \lvert z \right \rvert \right ) s_{h}. \end{math}
Moreover~\begin{math} \bar{q} \leq \sup_{B \left ( x, \ell \right )} q \leq C_{R} h, \end{math} and~\eqref{eq:p3-size-theta}
gives
\begin{math} \left \lvert \bar{\theta} \right \rvert / \ell \leq C_{R} \ell D \left ( \ell \right ) \leq C_{R}' s_{h}. \end{math}
Hence the two factors~\(\exp \left ( -\mathrm{i} z \bar{\theta} / \ell \right )\)
and~\(\mathrm{e}^{-z^{2} \bar{q}}\) differ from one by
\begin{math} \mathcal{O}_{R} \left ( \left \lvert z \right \rvert s_{h} \right ) \end{math}
and~\begin{math} \mathcal{O}_{R} \left ( \left \lvert z \right \rvert^{2} h \right ). \end{math} Together these errors are at
most~\begin{math} C_{R} R_{h} \left ( z \right ) u_{0}. \end{math}

On the outer boundary the weighted bound~\eqref{weighted-state} and the interior
estimate~\eqref{eq:interior-estimate} on balls of radius~$h$ give
\begin{math} \left \lvert u_{z} \right \rvert \leq C h^{-n / 2} \exp \left ( -\left ( 1 - \delta' \right ) d / h \right ) \end{math}
for every fixed~\(\delta' > 0.\) They apply to complex~$z$ because
\(\left \lvert \operatorname{Im} \varepsilon \right \rvert \leq T \ell\) and~\(\left \lVert u_{z} \right \rVert \leq 
C.\) The gauge factor is at most~\begin{math} \mathrm{e}^{C_{T} / \ell} = \mathrm{e}^{C_{T} \ell / h}, \end{math}
and~\(\left \lvert v \right \rvert \leq C u_{0}\) has the same bound as~$u_{z}$ at~\(z=0.\) Now
\begin{math} \Phi \le d-c \end{math} on~\begin{math} \partial \Omega \end{math} by~\eqref{eq:boundary-weight}, whereas
\begin{math} \left(1-\delta' \right) d-C_T \ell \ge d-c \end{math} for small~$\delta'$ and then small~\(h.\) This
proves the third bound.

Consider the majorant
\[
  W \coloneqq C_1 R_h \left(z \right) u_0 f+h^{-N} \exp \left(-\Phi/h \right).
\]
By~\eqref{eq:comparison-function}, \begin{math} f \geq 1 \end{math} and the
inequality~\begin{math}L \exp \left ( -\Phi / h \right ) > 0\end{math} proved after~\eqref{eq:boundary-weight}, we
have~\begin{math} L W \geq c C_{1} h R_{h} \left ( z \right ) r u_{0}. \end{math} That inequality requires~$R$ large and
\begin{math} b^{2} \left \lvert A_{\ell} \right \rvert^{2} + h \left \lvert b \operatorname{div} A_{\ell} \right \rvert
 \leq C_{T} h, \end{math} which holds by~\eqref{eq:p3-size-Al} and Step~1. For large~$C_{1}$ we therefore have
\begin{math} L \left ( \left \lvert E \right \rvert - W \right ) \leq 0 \end{math} in~\(\Omega \cap \left\{ d > R^{2} h \right\}\)
and~\(\left \lvert E \right \rvert - W \leq 0\) on its boundary. The function is continuous and belongs
to~$H^{1},$ so its positive part is in~\(H^{1}_{0}.\) The comparison principle
following~\eqref{eq:kato-inequality} applies, because
\begin{math} V - \operatorname{Re} \mu_{z} - b^{2} \left \lvert A_{\ell} \right \rvert^{2} \geq V - C h > 0 \end{math}
on~\(d \geq R^{2} h\) for large~$ R. $ It gives~\begin{math} \left\lvert E \right\rvert \le W. \end{math}

On~\(K\) the function~$f$ is bounded and~\begin{math} \Phi \geq d + c. \end{math} Since~\begin{math} u_{0}=h^{-n/4+o \left(1 \right)}
\mathrm{e}^{-d/h},\end{math} the second term of~\(W\) is at
most~\begin{math} \mathrm e^{-c/\left(2 h \right)} u_0 \le R_h \left(z \right) u_0. \end{math} Hence
\begin{equation}\label{eq:p3-E-bound}
  \left\lvert E \right\rvert \leq C R_{h} \left( z \right) u_{0} \quad \text{on } K.
\end{equation}

\smallskip\noindent\emph{Step 5: the gradient of the difference.}
Let~$x$ be in the compact set of the lemma. By~\eqref{eq:logarithmic-derivative},
\begin{math} h \left \lvert \nabla \log u_{0} \right \rvert = \left \lvert - p + h \nabla \psi \right \rvert \leq C, \end{math}
so~\begin{math} u_{0} \left ( y \right ) \asymp u_{0} \left ( x \right ) \end{math}
for~\(\left \lvert y - x \right \rvert \leq 2 h.\) These~$y$ lie in~$K$ for small~$h.$
Put~\(y = x + h Y.\) In the variable~$Y$ the operator~\begin{math} P \left ( A_{\ell} \right ) - \mu_{z} \end{math} becomes
\begin{equation*}
  -\Delta_{Y} + 2 \mathrm{i} z \ell A_{\ell} \cdot \nabla_{Y} + \mathrm{i} z \ell h \operatorname{div}
    A_{\ell} + z^{2} h A_{\ell}^{2} + V - \mu_{z}.
\end{equation*}
By~\eqref{eq:p3-size-Al} and \(\ell \left \lvert \operatorname{div} A_{\ell} \right \rvert \leq C D_{\ell}\) its
lower order coefficients are bounded in the range of~$z$ considered. The interior
estimate~\eqref{eq:interior-estimate} on the balls~\(\left \lvert Y \right \rvert \leq 1, 2\)
and~\eqref{eq:residual-bound},~\eqref{eq:p3-E-bound} give
\begin{equation*}
  h \left \lvert \nabla E \left ( x \right ) \right \rvert \leq C \sup_{\left \lvert y - x \right \rvert
 \leq 2 h} \left ( \left \lvert E \right \rvert + \left \lvert \left ( P \left ( A_{\ell} \right ) -
    \mu_{z} \right ) v \right \rvert \right ) \leq C' R_{h} \left ( z \right ) u_{0} \left ( x \right ).
\end{equation*}

\smallskip\noindent\emph{Step 6: conclusion.}
For the approximate state,
\begin{math} \left \lvert \ell \mathcal{B} \right \rvert \leq C \ell \left ( \left \lvert z \right \rvert + \left \lvert z
\right \rvert^{2} \right ) \leq C R_{h} \left ( z \right ) \end{math}
and~\begin{math} h \left \lvert \nabla \psi \right \rvert \leq C \ell s_{h}, \end{math} so
\begin{equation}\label{eq:p3-gradient-v}
  \frac{\left ( h \nabla - \mathrm{i} z \ell A_{\ell} \right ) v}{v} = -p + h \nabla \psi - \ell
    \mathcal{B} = -p + \mathcal{O} \left ( R_{h} \left ( z \right ) \right ).
\end{equation}
Since~\begin{math} \exp \left ( -\mathrm{i} z \bar{\theta} / \ell \right ) u_{z} = v + E, \end{math}
the gauge identity~\eqref{eq:p3-gauge}, Steps~4 and~5 and the boundedness of~\(v / u_{0}\) yield
\begin{equation*}
  \frac{\exp \left ( -\mathrm{i} z \bar{\theta} / \ell \right )}{u_{0}} \binom{u_{z}}{\left ( h \nabla -
    \mathrm{i} z \ell A \right ) u_{z}} = \frac{1}{u_{0}} \binom{v + E}{\left ( h \nabla - \mathrm{i} z \ell
    A_{\ell} \right ) \left ( v + E \right )} = \mathrm{e}^{-z^{2} \bar{q}} \binom{1}{-p} + \mathcal{O} \left (
    R_{h} \left ( z \right ) \right ).
\end{equation*}
It remains to remove the bars. By~\eqref{eq:regularized-phase},
\begin{equation*}
  \left \lvert z \left ( \bar{\theta} - \theta \right ) / \ell \right \rvert + \left \lvert z^{ 2 } \left (
    \bar{q} - q \right ) \right \rvert \leq C \left ( \left \lvert z \right \rvert + \left \lvert z
    \right \rvert^{ 2 } \right ) s_{ h } = \mathcal{O} \left ( R_{ h } \left ( z \right ) \right ) = o \left ( 1 \right ).
\end{equation*}
Hence
\begin{equation*}
  \exp \left(\mathrm{i} z \left(\bar{\theta} - \theta \right)/\ell \right)=1+\mathcal{O} \left(
    R_{h} \left(z \right) \right),\qquad \mathrm{e}^{-z^{2} \bar{q}}=\mathrm{e}^{-z^{2} q} \left(1+
    \mathcal{O} \left(R_{h} \left(z \right) \right) \right).
\end{equation*}
Multiplying the last identity for the states by the first factor and inserting the second formula
gives~\eqref{eq:magnetic-approximation}. All constants depend only on the moduli, on the lower bounds
near the wells and on the compact sets, which are uniform for the family of
Theorem~\ref{thm:smooth-quartic}.
\end{proof}

\subsection{Evaluation of the current}\label{sec:flux-proof}
Fix a minimizing Agmon geodesic~\begin{math} \gamma=\gamma_j \end{math} with
midpoint~\begin{math} x_j=\gamma \left(0 \right) \end{math} and velocity~\(v = \dot{\gamma}.\) Let~$H$ be the Hessian
of~\(d_{-} + d_{+}\) on the normal disc~$\Sigma_{j}$ at~$x_{j},$ written in an orthonormal basis as in
\S\ref{sec:why-gaussian}, and put~\begin{math} \beta_{h} \coloneqq b_{-, h} b_{+, h} \end{math} for the product of
the amplitudes in Lemma~\ref{lem:amplitude-estimates}. Thus the zero-field ground states are
\begin{math} u_{ \pm } = h^{-n / 4} \mathrm{e}^{-d_{ \pm } / h} b_{ \pm , h}, \end{math} and we
write~\(\psi_{ \pm } = \log b_{ \pm , h}.\)

\begin{proposition}\label{fr:prop:interaction}
For a nondegenerate minimizing geodesic,
\begin{equation}\label{eq:zero-field-flux}
  t_{j} \left ( h \right ) = \ell \mathrm{e}^{-S_{0} / h} \frac{4 \left ( 2 \pi \right )^{\left ( n - 1
    \right ) / 2} \left \lvert v \left ( 0 \right ) \right \rvert }{\sqrt{\det H}}\,\beta_{h} \left (
    x_{j} \right ) \left ( 1 + \mathcal{O} \left ( s_{h} \right ) \right ).
\end{equation}
Under~\eqref{eq:dini}, replacing the two factors in~$\beta_{h}$
by~\eqref{fr:eq:dini-limit-weight} gives~$a_{j}$ in~\eqref{eq:fixed-prefactors}.
\end{proposition}
\begin{proof}
On the disc the product~\(u_{-} u_{+}\) is a Gaussian of width~$\ell = \sqrt{h}$ around~$x_{j},$ up to
slowly varying factors. We first expand the exponent, the amplitude and the normal derivative in the scaled
variable~$Y,$ where~\begin{math} x = x_{j} + \ell Y \in \Sigma_{j}. \end{math} Then we integrate and collect the powers of~\begin{math} h. \end{math}
Finally we insert the limit of the amplitudes under the Dini condition.

\smallskip\noindent\emph{Step 1: expansions on the disc.}
Set
\begin{math} \phi_h \left(Y \right) \coloneqq \left(d_-+d_+ - S_0 \right) \left(x \right)/h. \end{math}
We show that, after reducing the radius of the disc once,
\begin{align*}
  \phi_h \left(Y \right) & \ge c \left\lvert Y \right\rvert^2,\qquad \left\lvert \phi_h
    \left(Y \right) - Y \cdot H Y/2 \right\rvert \le C s_h \left(1+\left\lvert Y
    \right\rvert^3 \right),\\
  \left\lvert \log \beta_h \left(x \right) - \log \beta_h \left(x_j \right) \right\rvert &
 \le C s_h \left\lvert Y \right\rvert,\qquad 2 h \partial_\nu \log \left(u_+/u_-
    \right) \left(x \right)=4 \left\lvert v \left(0 \right) \right\rvert+\mathcal O \left(\ell \left(
    1+\left\lvert Y \right\rvert \right) \right).
\end{align*}

The function~\begin{math} d_{-}+d_{+} \end{math} is~\begin{math} C^2 \end{math} near~\begin{math} x_j, \end{math} and its second derivatives have
modulus~\begin{math} C \omega \end{math} by \S\ref{sec:distance-from-one-well}. At~\begin{math} x_j \end{math} its value is~\begin{math} S_{0} \end{math} and its gradient
is~\begin{math} v \mleft ( 0 \mright ) - v \mleft ( 0 \mright ) = 0. \end{math}
Taylor's formula with integral remainder therefore gives
\begin{equation*}
  \left \lvert \left ( d_{-} + d_{+} - S_{0} \right ) \left ( x_{j} + \ell Y \right ) - \tfrac{h}{2} Y \cdot H Y
    \right \rvert \leq C h \left \lvert Y \right \rvert^{2} \omega \left ( \ell \left \lvert Y \right \rvert
    \right ) \leq C h \left \lvert Y \right \rvert^{2} \left ( 1 + \left \lvert Y \right \rvert \right ) s_{h},
\end{equation*}
which is the second estimate. By~\eqref{eq:second-variation-on-section} and the nondegeneracy
condition~\eqref{eq:nondegenerate}, \(\ker H_{0} = \mathbb{R} v \left ( 0 \right )\) for the full
Hessian~$H_{0}$ of~\(d_{-} + d_{+}\) at~$x_{j}.$ Its restriction~$H$
to~\(v \left ( 0 \right )^{\perp}\) is thus positive definite. On a small disc the factor
\(\omega \left ( \ell \left \lvert Y \right \rvert \right )\) is small, and the first estimate follows.

The third estimate is obtained by integrating \begin{math} \ell \left \lvert \nabla \psi_{ \pm } \right \rvert \leq C s_{h} \end{math}
from~\eqref{eq:logarithmic-derivative} along the segment from~$x_{j}$ to~$x,$ which has
length~\(\ell \left \lvert Y \right \rvert.\) For the last one,
\begin{math} h \partial_{\nu} \log u_{ \pm } = -\partial_{\nu} d_{ \pm } + h \partial_{\nu} \psi_{ \pm } \end{math} gives
\begin{equation*}
  2 h \partial_{\nu} \log \left ( u_{+} / u_{-} \right ) = 2 \partial_{\nu} \left ( d_{-} - d_{+} \right ) + 2 h
    \partial_{\nu} \left ( \psi_{+} - \psi_{-} \right ).
\end{equation*}
The last term is~\(\mathcal{O} \left ( \ell s_{h} \right ).\) At~$x_{j}$ the normal derivatives of~$d_{-}$
and~$d_{+}$ are \(\left \lvert v \left ( 0 \right ) \right \rvert\)
and~\(-\left \lvert v \left ( 0 \right ) \right \rvert,\) and they are Lipschitz along the disc.

\smallskip\noindent\emph{Step 2: integration.}
Write the integrand of~\(t_{j} \left ( h \right )\) as
\begin{math} u_{-} \partial_{\nu} u_{+} - u_{+} \partial_{\nu} u_{-} = u_{-} u_{+} \partial_{\nu} \log \left ( u_{+} / u_{-}
\right ). \end{math}
With \(\mathrm{d} \sigma = \ell^{n - 1} \mathrm{d} Y\) and
\begin{math} u_{-} u_{+} = h^{-n / 2} \beta_{h} \left ( x \right ) \mathrm{e}^{-S_{0} / h - \phi_{h} \left ( Y
\right )} \end{math} we get
\begin{equation*}
  t_{j} \left ( h \right ) = h \cdot h^{-n / 2} \ell^{n - 1} \mathrm{e}^{-S_{0} / h} \int \chi_{j} \left ( x
    \right ) \beta_{h} \left ( x \right ) \mathrm{e}^{-\phi_{h} \left ( Y \right )} \,2 h \partial_{\nu} \log
    \left ( u_{+} / u_{-} \right ) \left ( x \right ) \,\mathrm{d} Y.
\end{equation*}
The power of~$h$ in front is~\begin{math} h^{1 - n / 2} \ell^{n - 1} = \ell. \end{math} Dividing by
\begin{math} 4 \ell \left \lvert v \left ( 0 \right ) \right \rvert \beta_{h} \left ( x_{j} \right ) \mathrm{e}^{-S_{0} / h} \end{math} and using Step~1,
\begin{equation*}
  \frac{t_{j} \left ( h \right ) \,\mathrm{e}^{S_{0} / h}}{4 \ell \left \lvert v \left ( 0 \right ) \right \rvert
    \beta_{h} \left ( x_{j} \right )} = \int \chi_{j} \left ( x \right ) \frac{\beta_{h} \left ( x \right )}{\beta_{h}
    \left ( x_{j} \right )} \mathrm{e}^{-\phi_{h} \left ( Y \right )} \left ( 1 + \mathcal{O} \left ( \ell \left ( 1 +
    \left \lvert Y \right \rvert \right ) \right ) \right ) \,\mathrm{d} Y.
\end{equation*}
We replace the factors of the integrand one at a time by their leading terms. The inequality
\begin{math} \left \lvert \mathrm{e}^{a} - \mathrm{e}^{b} \right \rvert \leq \left \lvert a - b \right \rvert
\mathrm{e}^{\max \left ( a, b \right )} \end{math} gives
\begin{align*}
  \left \lvert \beta_{h} \left ( x \right ) / \beta_{h} \left ( x_{j} \right ) - 1 \right \rvert & \leq C s_{h}
    \left \lvert Y \right \rvert \mathrm{e}^{C s_{h} \left \lvert Y \right \rvert}, \\
  \left \lvert \mathrm{e}^{-\phi_{h} \left ( Y \right )} - \mathrm{e}^{-Y \cdot H Y / 2} \right \rvert & \leq C
    s_{h} \left ( 1 + \left \lvert Y \right \rvert^{3} \right ) \mathrm{e}^{-c \left \lvert Y
    \right \rvert^{2}}.
\end{align*}
The factor \(\mathrm{e}^{C s_{h} \left \lvert Y \right \rvert}\) is absorbed by the Gaussian after
decreasing~$c.$ The cutoff differs from one only for~\(\left \lvert Y \right \rvert \geq c / \ell,\) where the
Gaussian is~\begin{math} \mathcal{O} \left ( \mathrm{e}^{-c' / h} \right ). \end{math} Finally~\(\ell \leq s_{h}.\) Thus
\begin{equation*}
  \left \lvert \frac{t_{j} \left ( h \right ) \,\mathrm{e}^{S_{0} / h}}{4 \ell \left \lvert v \left ( 0
    \right ) \right \rvert \beta_{h} \left ( x_{j} \right )} - \int_{\mathbb{R}^{n - 1}} \exp \left (
    -\tfrac{Y \cdot H Y}{2} \right ) \,\mathrm{d} Y \right \rvert \leq C s_{h} \int_{\mathbb{R}^{n -
    1}} \left ( 1 + \left \lvert Y \right \rvert^{3} \right ) \mathrm{e}^{-c \left \lvert Y
    \right \rvert^{2}}\,\mathrm{d} Y.
\end{equation*}
The integral on the right is a finite constant independent of~$h.$ In coordinates along the
eigenvectors of~$H,$ with eigenvalues~\(\lambda_{i} > 0,\) the integral on the left is
\begin{math} \prod_{i = 1}^{n - 1} \left ( 2 \pi / \lambda_{i} \right )^{1 / 2} = \left ( 2 \pi \right )^{\left ( n
- 1 \right ) / 2} / \sqrt{\det H}. \end{math}
This proves~\eqref{eq:zero-field-flux}.

\smallskip\noindent\emph{Step 3: the limit under the Dini condition.}
Assume~\eqref{eq:dini} and take~\(\eta = \nu_{\mathrm{w}} = \omega_{V}\) in
Lemma~\ref{lem:amplitude-estimates}. Since~$\omega_{V}$ is increasing,
\begin{math} \min \left\{ \omega_{V} \left ( \ell \right ), \omega_{V} \left ( s \right ) \right\} = \omega_{V} \left ( \ell
\right ) \end{math} for~$s \geq \ell.$ The error of the lemma is therefore at most
\begin{equation*}
  C \Big( s_{h} + \omega_{V} \left ( \ell \right ) \log \frac{r_{0}}{\ell} + \int_{0}^{\ell} \omega_{V} \left ( s
    \right ) \,\frac{\mathrm{d} s}{s} \Big ) \leq C' E_{h},
\end{equation*}
with~$E_{h}$ from~\eqref{eq:integrated-modulus}. As shown at the beginning of
\S\ref{sec:agmon-distance},~\(E_{h} = o \left ( 1 \right ).\) Thus
\begin{math} b_{ \pm , h} \left ( x_{j} \right ) = b_{ \pm , 0} \left ( x_{j} \right ) + \mathcal{O} \left ( E_{h} \right ) \end{math} with the
positive limits~\(b_{ \pm , 0}\) given by~\eqref{fr:eq:dini-limit-weight} for the two wells. Insert this
in~\eqref{eq:zero-field-flux} and use~\(s_{h} \leq E_{h}.\) We
obtain~\eqref{eq:fixed-prefactors} with
\begin{equation*}
  a_{j} = \frac{4 \left ( 2 \pi \right )^{\left ( n - 1 \right ) / 2} \left \lvert v \left ( 0 \right )
    \right \rvert}{\sqrt{\det H}}\,b_{-, 0} \left ( x_{j} \right ) b_{+, 0} \left ( x_{j} \right ) > 0.
    \qedhere
\end{equation*}
\end{proof}

For the magnetic integral it is useful to keep some of the exponential decay in the error.
This gives the larger interval~\eqref{eq:relative-error} used for the periodic problem.
Denote by~$b_{\gamma}$ the minimum in~\eqref{eq:transverse-contribution}, that is, the smallest value
of~\(q_{-} + q_{+}\) along~$\gamma.$ We use well domains
large enough to contain the compact segments specified below. Step~7 of the proof shows that this choice does
not affect the result.

\begin{proposition}\label{prop:magnetic-flux}
With the phases of \S\ref{sec:single-well}, write
\begin{math} R_{h} = R_{h} \left ( \tau \right ) = \left ( 1 + \left \lvert \tau \right \rvert \right )^{3} s_{h} \end{math}
for the error scale in \S\ref{sec:magnetic-transport}. For
\begin{math} \left \lvert \tau \right \rvert \leq M \sqrt{\log \left ( 1 / s_{h} \right )} \end{math} we have
\begin{equation}\label{eq:magnetic-flux}
  -2 \exp \left ( \tfrac{\mathrm{i} \tau L_{\gamma}}{\ell} \right ) \frac{w_{j} \left ( h, \tau \ell
    \right )}{t_{j} \left ( h \right )} = \mathrm{e}^{-C_{\gamma} \tau^{2}} + e_{j} \left ( \tau
    \right ), \qquad \left \lvert e_{j}^{\left ( k \right )} \left ( \tau \right ) \right \rvert \leq C_{M,
    k} \left ( 1 + \left \lvert \tau \right \rvert \right )^{k} R_{h} \left ( \mathrm{e}^{-b_{\gamma}
    \tau^{2}} + R_{h} \right ).
\end{equation}
On bounded intervals
\begin{math} e_{j} \left ( \tau \right ) = \mathcal{O}_{T} \left ( \left \lvert \tau \right \rvert s_{h} \right ), \end{math} and
taking the modulus on the left gives
\begin{math} \mathrm{e}^{-C_{\gamma} \tau^{2}} + \mathcal{O}_{T} \left ( \tau^{2} s_{h} \right ). \end{math}
\end{proposition}
\begin{proof}
Each state is the sum of the explicit approximation of \S\ref{sec:magnetic-transport} and a relative error of
size~\begin{math} R_h. \end{math} The current is bilinear in the two states, so it splits into four parts. The part with
two approximations gives the Gaussian. The part with two errors is of order~\begin{math} R_{h}^{2}. \end{math} The two mixed
parts are of order~\begin{math} R_h, \end{math} and we have to show that they also contain the decaying
factor~\begin{math} \mathrm{e}^{-b_{\gamma} \tau^{2}}. \end{math} For this we move the surface of integration towards a well.
We work with complex fields~\(z\) near~\begin{math} \tau, \end{math} so that Cauchy's inequality bounds the derivatives.
Step~1 continues the current to complex~$z.$ Step~2 collects bounds on the tube around~$\gamma.$
Step~3 computes the main part. Steps~4 to~6 treat the errors. Step~7 allows general well domains, and
Step~8 concludes.

In this proof \begin{math} p_\pm=\nabla d_\pm, \end{math} and~\begin{math} \bar{\theta}_\pm,\bar q_\pm,\bar{\Theta} \end{math} are averages at
scale~\(\ell,\) whereas a bar on a state denotes complex conjugation. We write~$u_{\pm,z}$ for the
states~$u_{z}$ of \S\ref{sec:single-well} at the two wells and~$u_\pm=u_{\pm,0}.$ We
abbreviate~$b_\gamma,C_\gamma,L_\gamma$ and~$t_j=t_j \left(h \right)$ as in the statement.

\smallskip\noindent\emph{Step 1: complex fields.}
For real~$\tau$ the conjugate of~$u_{-, \tau}$ equals~$u_{-, -\tau}$ by
\S\ref{sec:single-well}, and the conjugate of~$\left ( h \nabla - \mathrm{i} \tau \ell A \right ) u_{-, \tau}$
is~$\left ( h \nabla + \mathrm {i} \tau \ell A \right ) u_{-, -\tau}.$ For functions~$u_{L}, u_{R}$ and an oriented surface~$\Sigma$ with unit
normal~$\nu$ put
\begin{equation}\label{eq:p3-bilinear-current}
  \mathbf{J}_{z} \left [ u_{L}, u_{R} \right ] \coloneqq u_{L} \left ( h \nabla - \mathrm{i} z \ell A \right )
    u_{R} - u_{R} \left ( h \nabla + \mathrm{i} z \ell A \right ) u_{L}, \qquad \mathcal{W}_{z} \left [ u_{L}, u_{R}
    \right ] \coloneqq - h \int_{\Sigma_{j}} \chi_{j} \mathbf{J}_{z} \left [ u_{L}, u_{R} \right ] \cdot
    \nu\,\mathrm{d} \sigma.
\end{equation}
Since~$\varepsilon = \tau \ell$ and~\begin{math} h^{2} D_{\nu} = h \left ( h \nabla - \mathrm{i} \tau \ell A \right ) \cdot
\nu, \end{math} the definition of~$w_{j}$ reads
\begin{math} w_{j} \left ( h, \tau \ell \right ) = \mathcal{W}_{\tau} \left [ u_{-, -\tau}, u_{+, \tau} \right ]. \end{math} No
conjugate appears any more, so
\begin{equation*}
  w \left ( z \right ) \coloneqq \mathcal{W}_{z} \left [ u_{-, -z}, u_{+, z} \right ]
\end{equation*}
is a holomorphic continuation to the disc
\begin{math} \left \lvert z - \tau \right \rvert \leq \left ( 1 + \left \lvert \tau \right \rvert \right )^{-1}. \end{math} To see that it is holomorphic, recall that by the
construction in \S\ref{sec:single-well} the states~\(u_{ \pm , z}\) are holomorphic in~$z$ with values in~$L^{2}.$ The
proof of the interior estimate~\eqref{eq:interior-estimate} bounds them, for fixed~$h$ and locally uniformly in~$z,$ in~\(W^{2, q}\) near~$\Sigma_{j}$
for every~$q < \infty,$ hence in~\(C^{1, \alpha}\) for every~$\alpha < 1.$ A family which is continuous in~$L^{2}$ and bounded in~\(C^{1, \alpha}\)
is continuous in~$C^{1}.$ Cauchy's integral formula, valid in~$L^{2},$ therefore holds in~$C^{1}$ near~$\Sigma_{j},$ and the surface
integral is holomorphic. On this disc
\begin{equation}\label{eq:p3-disc}
  \left \lvert \operatorname{Im} z \right \rvert \leq 1, \qquad \left \lvert z^{2} - \tau^{2} \right \rvert \leq 
    \frac{2 \left \lvert \tau \right \rvert + 1}{1 + \left \lvert \tau \right \rvert} \leq 2, \qquad R_{h} \left (
    \left \lvert z \right \rvert \right ) \leq C R_{h} \left ( \tau \right ).
\end{equation}
Hence Lemma~\ref{lem:dirichlet-state} applies with~$T = 1$ and~$M + 1$ in place of~$M.$ By the second bound,
the modulus of~\(\mathrm{e}^{-z^{2} q}\) is comparable to~\(\mathrm{e}^{-\tau^{2} q}\) for bounded~$q \geq 0.$

For either well put
\begin{equation*}
  \widetilde{u}_{ \pm } \left ( z \right ) \coloneqq u_{ \pm } \exp \left ( \mathrm{i} z \bar{\theta}_{ \pm }
    / \ell - z^{2} \bar{q}_{ \pm } \right ), \qquad r_{ \pm , z} \coloneqq u_{ \pm , z} -
    \widetilde{u}_{ \pm } \left ( z \right ).
\end{equation*}
The function~\(\widetilde{u}_{ \pm } \left ( z \right )\) is~\begin{math} \exp \left ( \mathrm{i} z \bar{\theta}_{ \pm } / \ell
\right ) v \end{math} in the notation of the proof of Lemma~\ref{lem:dirichlet-state}, and~\(r_{ \pm , z}\) is
\begin{math} \exp \left ( \mathrm{i} z \bar{\theta}_{ \pm } / \ell \right ) E. \end{math} On compact subsets of the tubes away from
the wells, that proof gives, after division by the common factor
\begin{math} u_{ \pm } \exp \left ( \tfrac{\mathrm{i} z \bar{\theta}_{ \pm }}{\ell} \right ), \end{math}
\begin{equation}\label{eq:p3-state-bounds}
  \begin{aligned}
    \widetilde{u}_{\pm} \left( z \right) \text{ and } \left( h \nabla - \mathrm{i} z \ell A \right)
      \widetilde{u}_{\pm} \left( z \right) & \text{ are bounded by } C \mathrm{e}^{-\tau^{2} \bar{q}_{\pm}},
      && \text{see~\eqref{eq:p3-gradient-v}}, \\
    r_{\pm, z} \text{ and } \left( h \nabla - \mathrm{i} z \ell A \right) r_{\pm, z} & \text{ are bounded by }
      C R_{h}, && \text{see~\eqref{eq:p3-E-bound} and Step 5 there}, \\
    h^{-1} \left( P_{z} - \mu_{\pm} \left( z \right) \right) \widetilde{u}_{\pm} \left( z \right) & \text{ is
      bounded by } C R_{h} \mathrm{e}^{-\tau^{2} \bar{q}_{\pm}}, && \text{see~\eqref{eq:residual-bound}}.
  \end{aligned}
\end{equation}
Here~$P_{z}$ is the operator at field~$\ell z$ and~\(\mu_{ \pm } \left ( z \right )\) is the eigenvalue
of~\(u_{ \pm , z}.\) The left state enters at field~$-z.$ For it the same bounds hold with~$-z$ in place
of~$z.$

\smallskip\noindent\emph{Step 2: bounds on a tube around the path.}
In a tube around a compact interior segment of~$\gamma$ we use the normal coordinates
\(x = \gamma \left ( s \right ) + \ell Y,\) \(Y \perp v \left ( s \right ),\)
\(\left \lvert \ell Y \right \rvert < \rho_{0},\) with~$\rho_{0}$ small and fixed. The
equation~\begin{math} \ddot{\gamma} = \tfrac{1}{2} \nabla V \left ( \gamma \right ) \end{math} with~$\nabla V \in C^{1}$
gives~\(\gamma \in C^{3}.\) The function~\(s = s \left ( x \right )\) is defined by
\begin{math} \left ( x - \gamma \left ( s \right ) \right ) \cdot \dot{\gamma} \left ( s \right ) = 0 \end{math} and is~$C^{2}$ by the implicit
function theorem. The product of the common factors divided out
in~\eqref{eq:p3-state-bounds}, for the left state at~$-z$ and the right state at~$z,$ contains the
phase~\begin{math} -\mathrm{i} z \left ( \bar{\theta}_{-} - \bar{\theta}_{+} \right ) / \ell = -\mathrm{i} z \bar{\Theta} /
\ell. \end{math} We multiply by the constant~\(\exp \left ( \mathrm{i} z L_{\gamma} / \ell \right ),\) which also appears
on the left of~\eqref{eq:magnetic-flux}. The product becomes
\begin{equation}\label{eq:product-of-states}
  h^{-n / 2} \beta_{h} \left ( x \right ) \exp \left ( - \left ( d_{-} + d_{+} \right ) / h - \mathrm{i}
    z \left ( \bar{\Theta} - L_{\gamma} \right ) / \ell \right ).
\end{equation}
We claim that
\begin{align*}
  d_{-} + d_{+} - S_{0} & \geq c h \left \lvert Y \right \rvert^{2}, & \left \lvert \bar{\Theta} \left (
    x \right ) - L_{\gamma} \right \rvert & \leq C \ell \left ( 1 + \left \lvert Y \right \rvert \right ),
    \\
  \left \lvert \log \left ( \beta_{h} \left ( x \right ) / \beta_{h} \left ( x_{j} \right ) \right )
    \right \rvert & \leq C \left ( 1 + s_{h} \left \lvert Y \right \rvert \right ), & \left \lvert
    \bar{q}_{ \pm } \left ( x \right ) - q_{ \pm } \left ( \gamma \left ( s \right ) \right ) \right \rvert &
 \leq C s_{h} \left ( 1 + \left \lvert Y \right \rvert \right ).
\end{align*}

For the first bound,~\(d_{-} + d_{+}\) equals~\begin{math} S_{0} \end{math} on~$\gamma,$ has zero gradient there, and its Hessian is
positive on~\(v \left ( s \right )^\perp\) by~\eqref{eq:second-variation-on-section}
and~\eqref{eq:nondegenerate}, uniformly for~$ s $ in a compact interval. Taylor's formula in~\begin{math} Y \end{math} gives the
claim for small~$\rho_0.$ For the second,~$\Theta$ is~$ C^{1}, $
\begin{math} \Theta \left(\gamma \left(s \right) \right)=L_\gamma, \end{math} and
$\left\lvert \bar{\Theta} - \Theta \right\rvert \le C \ell s_h$ by~\eqref{eq:regularized-phase}. For the
third, the logarithmic derivative bound~\eqref{eq:logarithmic-derivative} controls the change
of~$\log \beta_h$ in the normal direction by~\(C s_h \left\lvert Y \right\rvert.\) Along the segment we
integrate the averaged transport equation~\eqref{eq:averaged-transport} for each of~$\psi_\pm.$ The flow
of either well moves along~\begin{math} \gamma \end{math} and covers the segment in bounded time, and the right side
of~\eqref{eq:averaged-transport} is bounded. Moreover
\begin{math} \left\lvert \bar{\psi}_\pm - \psi_\pm \right\rvert \le C s_h. \end{math} For the fourth, the argument
for~\eqref{eq:p3-osc-q} applied to two points at distance~\begin{math}\delta \leq C\end{math} shows that~$q_\pm$ changes by at
most~\begin{math} C \left(\delta+\omega \left(\delta \right) \right) \le C' \omega \left(\delta \right). \end{math}
With~\begin{math}\delta=\ell \left\lvert Y \right\rvert\end{math} this is at most
\begin{math} C s_{h} \left ( 1 + \left \lvert Y \right \rvert \right ), \end{math}
and \begin{math} \left \lvert \bar{q}_{ \pm } - q_{ \pm } \right \rvert \leq C s_{h}. \end{math}

By~\eqref{eq:p3-disc} the phase factor in~\eqref{eq:product-of-states} has modulus at most
\begin{math} \mathrm{e}^{C \left ( 1 + \left \lvert Y \right \rvert \right )}. \end{math} The linear terms in the exponent
are absorbed by the quadratic one, so~\eqref{eq:product-of-states} is bounded by
\begin{equation}\label{eq:p3-product-bound}
  C h^{-n / 2} \beta_{h} \left ( x_{j} \right ) \mathrm{e}^{-S_{0} / h - c \left \lvert Y
    \right \rvert^{2}}.
\end{equation}
Since~\begin{math} \tau^{2} s_{h} = o \left ( 1 \right ), \end{math} we may in addition replace the
factors~\begin{math} \mathrm{e}^{-\tau^{2} \bar{q}_{ \pm } \left ( x \right )} \end{math} from~\eqref{eq:p3-state-bounds}
by~\begin{math} \mathrm{e}^{-\tau^{2} q_{ \pm } \left ( \gamma \left ( s \right ) \right )} \end{math} at the cost of a
factor~\(C \mathrm{e}^{C \left \lvert Y \right \rvert},\) which is absorbed in the same way.
On a section~\(\left\{ s = \mathrm{const} \right\}\) we have~\(\mathrm{d} \sigma = \ell^{n - 1} \mathrm{d} Y,\)
and in the tube~\begin{math} \mathrm{d} x \leq C \ell^{n - 1} \mathrm{d} Y\,\mathrm{d} s. \end{math} Thus~$h$ times the integral
of~\eqref{eq:p3-product-bound} over a section or over the tube is at most
\begin{equation}\label{eq:p3-normalization}
  C h^{1 - n / 2} \ell^{n - 1} \beta_{h} \left ( x_{j} \right ) \mathrm{e}^{-S_{0} / h} = C \ell \beta_{h} \left (
    x_{j} \right ) \mathrm{e}^{-S_{0} / h} \leq C' t_{j} \left ( h \right )
\end{equation}
by~\eqref{eq:zero-field-flux}, even with any fixed power of~$\left \lvert Y \right \rvert$ as an additional
factor. On the lateral boundary~\(\left \lvert \ell Y \right \rvert = \rho_{0}\) and
for~\(\left \lvert \ell Y \right \rvert \geq c\) we gain a factor~\(\mathrm{e}^{-c' / h}.\) In what follows,
\emph{normalized} means multiplied by~\(\exp \left ( \mathrm{i} z L_{\gamma} / \ell \right )\) and divided
by~\(t_{j} \left ( h \right ).\)

\smallskip\noindent\emph{Step 3: the two approximate states.}
We show that
\begin{equation}\label{eq:p3-main-current}
  -2 \exp \left ( \tfrac{\mathrm{i} z L_{\gamma}}{\ell} \right ) \frac{\mathcal{W}_{z} \left [ \widetilde{u}_{-}
    \left ( -z \right ), \widetilde{u}_{+} \left ( z \right ) \right ]}{t_{j} \left ( h \right )} =
    \mathrm{e}^{-C_{\gamma} z^{2}} + \mathcal{O} \left ( R_{h} \mathrm{e}^{-b_{\gamma} \tau^{2}} \right ).
\end{equation}
By the derivative formula~\eqref{eq:p3-gradient-v} at both wells,
\begin{equation*}
  \mathbf{J}_{z} \left [ \widetilde{u}_{-} \left ( -z \right ), \widetilde{u}_{+} \left ( z \right ) \right ] \cdot \nu =
    \widetilde{u}_{-} \left ( -z \right ) \widetilde{u}_{+} \left ( z \right ) \left ( \partial_{\nu} d_{-} -
    \partial_{\nu} d_{+} + \mathcal{O} \left ( R_{h} \right ) \right ),
\end{equation*}
and \begin{math} \partial_{\nu} \left ( d_{-} - d_{+} \right ) = 2 \left \lvert v \left ( 0 \right ) \right \rvert + \mathcal{O}
\left ( \ell \left \lvert Y \right \rvert \right ) \end{math} on~$\Sigma_{j}.$
We insert~\eqref{eq:product-of-states} and
divide by~\(t_{j} \left ( h \right )\) in the form~\eqref{eq:zero-field-flux}. The powers of~$h$ and the
constant~\begin{math} 4 \left \lvert v \left ( 0 \right ) \right \rvert \beta_{h} \left ( x_{j} \right ) \end{math} cancel as in the proof of
Proposition~\ref{fr:prop:interaction}. The left side of~\eqref{eq:p3-main-current} is thus
\begin{equation*}
  \frac{\sqrt{\det H}}{\left ( 2 \pi \right )^{\left ( n - 1 \right ) / 2}} \int \chi_{j} \left ( x \right )
    \frac{\beta_{h} \left ( x \right )}{\beta_{h} \left ( x_{j} \right )} \mathrm{e}^{e_{0} \left ( Y \right )} \left ( 1 +
    \mathcal{O} \left ( R_{h} \left ( 1 + \left \lvert Y \right \rvert \right ) \right ) \right ) \,\mathrm{d} Y,
\end{equation*}
where
\begin{equation*}
  e_{0} = -\phi_{h} \left ( Y \right ) - \frac{\mathrm{i} z}{\ell} \left ( \bar{\Theta} \left ( x \right ) - L_{\gamma}
    \right ) - z^{2} \left ( \bar{q}_{-} + \bar{q}_{+} \right ) \left ( x \right ).
\end{equation*}
We compare~$e_{0}$ with the quadratic polynomial
\begin{equation*}
  e_{1} = -\tfrac{1}{2} Y \cdot H Y - \mathrm{i} z \nabla \Theta \left ( x_{j} \right ) \cdot Y - z^{2} \left (
    q_{-} + q_{+} \right ) \left ( x_{j} \right ).
\end{equation*}
The first terms differ by~\begin{math} C s_{h} \left ( 1 + \left \lvert Y \right \rvert^{3} \right ), \end{math} by the proof of
Proposition~\ref{fr:prop:interaction}. For the second,
\begin{math} \nabla \Theta = \nabla \theta_{-} - \nabla \theta_{+} = B_{+} - B_{-} \end{math} has modulus~$C \omega$
by~\eqref{eq:p3-modulus-R}, so
\begin{equation*}
  \left \lvert \bar{\Theta} \left ( x \right ) - L_{\gamma} - \ell \nabla \Theta \left ( x_{j} \right ) \cdot Y
    \right \rvert \leq C \ell \left \lvert Y \right \rvert \omega \left ( \ell \left \lvert Y \right \rvert \right ) +
    C \ell s_{h} \leq C' \ell s_{h} \left ( 1 + \left \lvert Y \right \rvert^{2} \right ).
\end{equation*}
The third terms are compared in Step~2. Altogether
\begin{equation*}
  \left \lvert e_{0} - e_{1} \right \rvert \leq C \left ( 1 + \left \lvert \tau \right \rvert^{2} \right ) s_{h} \left (
    1 + \left \lvert Y \right \rvert^{3} \right ).
\end{equation*}
By Step~2, by \begin{math} \left \lvert \operatorname{Re} z^{2} - \tau^{2} \right \rvert \leq 2 \end{math} and
since~\begin{math} \left ( q_{-} + q_{+} \right ) \left ( x_{j} \right ) \geq b_{\gamma} \end{math}
by~\eqref{eq:transverse-contribution}, the real parts of~$e_{0}$ and~$e_{1}$ are at most
\begin{math} C - c \left \lvert Y \right \rvert^{2} - b_{\gamma} \tau^{2}. \end{math} The same bound holds on the segment
joining~$e_{0}$ and~$e_{1}$ in the complex plane, because the real part is affine there. The mean value
estimate along this segment gives
\begin{equation*}
  \left \lvert \mathrm{e}^{e_{0}} - \mathrm{e}^{e_{1}} \right \rvert \leq C \left ( 1 + \left \lvert \tau
    \right \rvert^{2} \right ) s_{h} \left ( 1 + \left \lvert Y \right \rvert^{3} \right ) \mathrm{e}^{-c \left \lvert
    Y \right \rvert^{2} - b_{\gamma} \tau^{2}}.
\end{equation*}
Its integral is~\begin{math} \mathcal{O} \left ( R_{h} \mathrm{e}^{-b_{\gamma} \tau^{2}} \right ). \end{math} So are the errors from
the factor~\begin{math} \beta_{h} \left ( x \right ) / \beta_{h} \left ( x_{j} \right ) = 1 + \mathcal{O} \left ( s_{h} \left \lvert Y
\right \rvert \mathrm{e}^{C s_{h} \left \lvert Y \right \rvert} \right ) \end{math} and from the cutoff. The left side
of~\eqref{eq:p3-main-current} therefore equals
\begin{equation*}
  \frac {\sqrt {\det H}}{\left ( 2 \pi \right )^{\left ( n - 1 \right ) / 2}} \int_{v \left ( 0
    \right )^{\perp}} \exp \left ( -Y \cdot H Y / 2 - \mathrm {i} z \nabla \Theta \left ( x_{j} \right )
    \cdot Y - z^{2} \left ( q_{-} + q_{+} \right ) \left ( x_{j} \right ) \right ) \, \mathrm {d} Y + \mathcal {O}
    \left ( R_{h} \mathrm {e}^{-b_{\gamma} \tau^{2}} \right ).
\end{equation*}
For real~$z$ this Gaussian integral was computed in \S\ref{sec:why-gaussian}. Both sides of that formula are
entire functions of~$z,$ so it holds for complex~$z$ too. With all functions evaluated at~$x_{j},$ the
main term is
\begin{equation*}
  \exp \big( -z^{2} \nabla \Theta \cdot H^{-1} \nabla \Theta / 2 \big ) \exp \big( -z^{2} \left ( q_{-}
    + q_{+} \right ) \big ) = \mathrm {e}^{-C_{\gamma} z^{2}}
\end{equation*}
by the matching formula~\eqref{eq:matching-formula} of Lemma~\ref{fr:lem:coefficient}. This
proves~\eqref{eq:p3-main-current}.

\smallskip\noindent\emph{Step 4: the remaining parts at the midpoint.}
Write~\begin{math} u_{-, -z} = \widetilde{u}_{-} \left ( -z \right ) + r_{-, -z} \end{math} and
\begin{math} u_{+, z} = \widetilde{u}_{+} \left ( z \right ) + r_{+, z}. \end{math} By~\eqref{eq:p3-state-bounds}
and~\eqref{eq:p3-normalization}, the normalized current of the two
errors~\begin{math} r_{-, -z}, r_{+, z} \end{math} is \(\mathcal{O} \left ( R_{h}^{2} \right ).\) The normalized mixed current
of~\(r_{-, -z}\) and~\(\widetilde{u}_{+} \left ( z \right )\) is
\begin{math} \mathcal{O} \left ( R_{h} \mathrm{e}^{-\tau^{2} q_{+} \left ( x_{j} \right )} \right ). \end{math} This is not enough
if~\begin{math} q_{+} \left ( x_{j} \right ) < b_{\gamma}. \end{math} We claim
\begin{equation}\label{eq:p3-mixed}
  \exp \left ( \tfrac{\mathrm{i} z L_{\gamma}}{\ell} \right ) \frac{\mathcal{W}_{z} \left [ r_{-, -z},
    \widetilde{u}_{+} \left ( z \right ) \right ]}{t_{j} \left ( h \right )} = \mathcal{O} \left ( R_{h} \mathrm{e}^{-b_{\gamma}
    \tau^{2}} + R_{h}^{2} \right ),
\end{equation}
and the same for the current of~\(\widetilde{u}_{-} \left ( -z \right )\) and~\(r_{+, z}.\)

If the \hyperlink{lorentz}{Lorentz force}~$g$ vanishes along~$\gamma,$ then~\(C_{\gamma} = 0.\)
As~\(0 \leq b_{\gamma} \leq C_{\gamma},\) also~\(b_{\gamma} = 0,\) and there is nothing more to prove. Let~$g \neq 0.$
Then~\(b_{\gamma} < C_{\gamma},\) as shown after~\eqref{eq:transverse-contribution}. As~$s \to - \infty$ we
have~\begin{math} q_{-} \left ( \gamma \left ( s \right ) \right ) \leq C \left \lvert \gamma \left ( s \right ) - a_{-}
\right \rvert^{2} \to 0. \end{math} The transverse term in~\eqref{eq:matching-formula}
equals~\begin{math} \tfrac{1}{2} u_{g} \left ( s \right ) \cdot H_{s} u_{g} \left ( s \right ), \end{math} which also tends to zero by the
test function given after~\eqref{eq:transverse-contribution}. The matching formula therefore yields
\begin{math} q_{+} \left ( \gamma \left ( s \right ) \right ) \to C_{\gamma} \end{math} as~\(s \to - \infty,\) and likewise
\begin{math} q_{-} \left ( \gamma \left ( s \right ) \right ) \to C_{\gamma} \end{math} as~\(s \to + \infty.\) We can choose
fixed~\(s_{-} < 0 < s_{+}\) with
\begin{equation*}
  q_{+} \left ( \gamma \left ( s_{-} \right ) \right ) > b_{\gamma}, \qquad q_{-} \left ( \gamma \left ( s_{+} \right )
    \right ) > b_{\gamma}.
\end{equation*}
Since~\begin{math} d_{\mp} \left ( \gamma \left ( s_{ \pm } \right ) \right ) < S_{0}, \end{math} the
segment~\begin{math} \gamma \left ( \left [ s_{-}, s_{+} \right ] \right ) \end{math} lies in both well domains once the
constant~$r$ in~\eqref{eq:well-domains} is small. We assume this until Step~7. On the
section~\(s = s_{-}\) the factor from the right well already has the desired decay. It remains to
compare the currents through the sections~$s = 0$ and~\(s = s_-.\)

\smallskip\noindent\emph{Step 5: a correction for the difference of the two energies.}
The states at the two wells belong to the energies~\begin{math} \mu_{-} \left (z \right ) \end{math}
and~\begin{math} \mu_+\left(z \right),\end{math} whose difference
$\delta_{h} \left(z \right) = \mu_{+} \left(z \right) - \mu_{-} \left(z \right)$ is
only~\begin{math} \mathcal{O} \left(h \right). \end{math} In Green's formula this difference would produce a volume term of
relative size one. To cancel it to leading order we modify the right state along~\begin{math} \gamma. \end{math} Put
\[
  u_{L} \coloneqq r_{-,-z},\quad u_{R} \coloneqq \mathrm{e}^{\phi} \widetilde{u}_{+} \left(z
    \right),\quad \phi \left(x \right) \coloneqq \frac{\delta_{h} \left(z \right)}{2 h}\,s \left(x \right),\qquad
    \left\lVert \phi \right\rVert_{C^{2}}=\mathcal{O} \left(1 \right).
\]
The bound holds since~\begin{math} \mu_{\pm} \left(z \right)=\mathcal{O} \left(h \right) \end{math} and~\(s \mleft ( x \mright )\)
is~$C^2.$ To see the effect of~$ \phi, $ let~\(D = -\mathrm{i} h \nabla - \ell z A.\) The product rule gives
\begin{math} \mathrm {e}^{-\phi} D \mathrm {e}^{\phi} = D - \mathrm {i} h \nabla \phi. \end{math} We square this. The mixed terms are
\begin{equation*}
  -\mathrm{i} h \left ( D \cdot \left ( \nabla \phi\, u \right ) + \nabla \phi \cdot D u \right ) = -2 \mathrm{i} h
    \nabla \phi \cdot D u - h^{2} \left ( \Delta \phi \right ) u,
\end{equation*}
and~\begin{math} \left(-\mathrm{i} h \nabla \phi \right)^{2}=-h^{2} \left(\nabla \phi \right)^{2}. \end{math} Hence
\begin{equation*}
  \mathrm e^{-\phi} \left [D^{2}, \mathrm e^{\phi} \right ]=-2 \mathrm i h \nabla \phi \cdot D -
    h^{2} \big( \Delta \phi + \left ( \nabla \phi \right )^{2} \big ),
\end{equation*}
where~\begin{math} \left ( \nabla \phi \right )^{2} = \sum_{k} \left ( \partial_{k} \phi \right )^{2} \end{math} is the bilinear square. For
complex~\begin{math} z \end{math} the number~\(\delta_{h} \left ( z \right )\) and hence~$\phi$ may be complex, and no conjugate enters the
product rule. Since~\begin{math} \left \lVert \phi \right\rVert_{C^{2}} = \mathcal{O} \left ( 1 \right ), \end{math} the last term
is~\(\mathcal{O} \left ( h^{2} \right ).\)
By~\eqref{eq:p3-gradient-v},
\begin{equation*}
  D \widetilde{u}_{+} = -\mathrm{i} \left ( h \nabla - \mathrm{i} z \ell A \right ) \widetilde{u}_{+} = \mathrm{i}
    \left ( p_{+} + \mathcal{O} \left ( R_{h} \right ) \right ) \widetilde{u}_{+}.
\end{equation*}
Hence
\begin{math} -2 \mathrm{i} h \nabla \phi \cdot D \widetilde{u}_{+} = \left ( 2 h \nabla \phi \cdot p_{+} + \mathcal{O} \left ( h R_{h}
\right ) \right ) \widetilde{u}_{+}, \end{math} and
\begin{math} 2 h \nabla \phi \cdot p_{+} = \delta_{h} \left ( z \right ) p_{+} \cdot \nabla s. \end{math} Therefore
\begin{equation*}
  \frac{\left ( P_{z} - \mu_{-} \right ) u_{R}}{h u_{R}} = \frac{\left ( P_{z} - \mu_{+}\right )
    \widetilde{u}_{+}}{h \widetilde{u}_{+}} + \frac{\delta_{h} \left ( z \right )}{h} \left ( 1 + p_{+}
    \cdot \nabla s \right ) + \mathcal{O} \left ( R_{h} \right ) = \mathcal{O} \left ( \left ( 1 + \left \lvert Y \right \rvert
    \right ) R_{h} \right ).
\end{equation*}
The~$1$ in the bracket comes from~\begin{math} \mu_{+} - \mu_{-} = \delta_{h}, \end{math} and the term~\begin{math} \mathcal{O} \left ( h^{2} \right ) / h = \mathcal{O} \left ( h \right ) \end{math} from the commutator is included
in~\(\mathcal{O} \left ( R_{h} \right ).\) For the last equality we use~\eqref{eq:residual-bound} for the first
quotient. For the bracket,~\begin{math} s \left ( \gamma \left ( t \right ) \right ) = t \end{math}
and~\begin{math} p_{+} \left ( \gamma \left ( t \right ) \right ) = -\dot{\gamma} \left ( t \right ) \end{math} give
\begin{equation*}
  p_{+} \left ( \gamma \left ( t \right ) \right ) \cdot \nabla s \left ( \gamma \left ( t \right ) \right ) = -\dot
    {\gamma} \left ( t \right ) \cdot \nabla s \left ( \gamma \left ( t \right ) \right ) = -1.
\end{equation*}
The function~\(1 + p_{+} \cdot \nabla s\) is~$C^{1}$ and vanishes on~$\gamma,$ so it
is~\(\mathcal{O} \left ( \ell \left \lvert Y \right \rvert \right ),\) and~\(\ell \leq s_{h} \leq R_{h}.\)

The modification does not change the current at~$s = 0$ at our accuracy. There
\(\mathrm{e}^{\phi} = 1,\) and only the derivative of this factor contributes:
\begin{equation*}
  \mathbf{J}_{z} \left[ u_{L}, \mathrm{e}^{\phi} \widetilde{u}_{+} \right] = \mathbf{J}_{z} \left[ u_{L},
    \widetilde{u}_{+} \right] + h \left( \nabla \phi \right) u_{L} \widetilde{u}_{+} \quad \text{at } s = 0.
\end{equation*}
By~\eqref{eq:p3-state-bounds} and~\eqref{eq:p3-normalization} the last term gives
\begin{math} \mathcal{O} \left ( h R_{h} \right ) = \mathcal{O} \left ( R_{h}^{2} \right ) \end{math} after normalization.

\smallskip\noindent\emph{Step 6: moving the section.}
From the product rule
\begin{math} h \nabla \left ( f g \right ) = g \left ( h \nabla + \mathrm{i} z \ell A \right ) f + f \left ( h \nabla - \mathrm{i}
z \ell A \right ) g \end{math} and~\begin{math} P_{ \pm z} = -\left ( h \nabla \mp \mathrm{i} z \ell A \right )^{2} + V \end{math} we obtain the
bilinear Green identity
\begin{equation}\label{eq:p3-green}
  -h \operatorname{div} \mathbf{J}_{z} \left [ u_{L}, u_{R} \right ] = u_{L} \left ( P_{z} - \mu_{-} \right ) u_{R} -
    u_{R} \left ( P_{-z} - \mu_{-} \right ) u_{L}.
\end{equation}
It holds almost everywhere, since both functions are in~\(W^{2, q}_{\mathrm{loc}}\) for all~$q < \infty$ by
the elliptic regularity used for~\eqref{eq:interior-estimate}. We integrate it over the part
\(s_{-} < s < 0,\) \(\left \lvert \ell Y \right \rvert < \rho_{0}\) of the tube. The boundary consists of the sections
at~$0$ and~$s_{-}$ and the lateral boundary. With the unit normal~$\nu$ of the sections in the direction of
increasing~$s$ the divergence theorem gives
\begin{align*}
  -h \int_{s = 0} \mathbf{J}_{z} \left[ u_{L}, u_{R} \right] \cdot \nu\,\mathrm{d} \sigma & = -h \int_{s = s_{-}}
    \mathbf{J}_{z} \left[ u_{L}, u_{R} \right] \cdot \nu\,\mathrm{d} \sigma + \left( \text{lateral boundary} \right) \\
  & \quad + \int_{s_{-} < s < 0} \big( u_{L} \left( P_{z} - \mu_{-} \right) u_{R} - u_{R} \left( P_{-z} - \mu_{-}
    \right) u_{L} \big) \,\mathrm{d} x.
\end{align*}
Up to the cutoff~$\chi_{j}$ the left side is~\begin{math} \mathcal{W}_{z} \left [ u_{L}, u_{R} \right ]. \end{math} We estimate the terms on the
right after normalization.
\begin{itemize}
\item \emph{The first volume term}~\begin{math} u_{L} \left ( P_{z} - \mu_{-} \right ) u_{R}. \end{math} The factor~$u_{L}$
contributes~$C R_{h}$ by~\eqref{eq:p3-state-bounds} and the other factor
\begin{math} C h \left ( 1 + \left \lvert Y \right \rvert \right ) R_{h} \end{math} by Step~5. By~\eqref{eq:p3-normalization} the
result is~\(\mathcal{O} \left ( R_{h}^{2} \right ).\)
\item \emph{The second volume term.} The full state~\(u_{-, -z}\) solves
\begin{math} \left ( P_{-z} - \mu_{-} \right ) u_{-, -z} = 0, \end{math} because~\begin{math} \mu_{-} \left ( -z \right ) = \mu_{-} \left ( z
\right ) \end{math} by \S\ref{sec:single-well}. Hence
\begin{math} \left ( P_{-z} - \mu_{-} \right ) u_{L} = -\left ( P_{-z} - \mu_{-} \right ) \widetilde{u}_{-} \left ( -z
\right ), \end{math} which contributes
\begin{math} C h R_{h} \mathrm{e}^{-\tau^{2} \bar{q}_{-}}. \end{math} The factor~$u_{R}$
contributes~\(C \mathrm{e}^{-\tau^{2} \bar{q}_{+}}.\) Since
\begin{math} \left ( q_{-} + q_{+} \right ) \left ( \gamma \left ( s \right ) \right ) \geq b_{\gamma} \end{math} for all~$s,$ the
result is \begin{math} \mathcal{O} \left ( R_{h} \mathrm{e}^{-b_{\gamma} \tau^{2}} \right ). \end{math}
\item \emph{The section at~$s_{-}.$} The two factors contribute~$C R_{h}$
and~\(C \mathrm{e}^{-\tau^{2} \bar{q}_{+}},\) with their derivatives. By the choice of~$s_{-}$ the result
is~\begin{math} \mathcal{O} \left ( R_{h} \mathrm{e}^{-b_{\gamma} \tau^{2}} \right ). \end{math}
\item \emph{The lateral boundary and the cutoff~$\chi_{j}$ at~$s = 0.$} They change the result
by~\begin{math} \mathcal{O} \left ( \mathrm{e}^{-c / h} \right ). \end{math} This is smaller than~\begin{math} R_{h} \mathrm{e}^{-b_{\gamma}
\tau^{2}}, \end{math} which is at least a fixed power of~$h$ in the range of~$\tau$ considered,
since~\(s_{h} \geq \sqrt{h}.\)
\end{itemize}
Together with the last display of Step~5 this proves~\eqref{eq:p3-mixed}.

For the current of~\(\widetilde{u}_{-} \left ( -z \right )\) and~\(r_{+, z}\) we interchange the wells. We take
\(u_{R} = r_{+, z},\) \begin{math} u_{L} = \mathrm{e}^{\phi} \widetilde{u}_{-} \left ( -z \right ) \end{math} with the same~$\phi,$
use the energy~$\mu_{+}$ in~\eqref{eq:p3-green} and integrate over~\(0 < s < s_{+}.\)
Since~\begin{math} p_{-} \left ( \gamma \left ( t \right ) \right ) = \dot{\gamma} \left ( t \right ), \end{math} the leading terms in
\begin{math} \left ( P_{-z} - \mu_{+} \right ) u_{L} / \left ( h u_{L} \right ) \end{math} are now
\begin{math} \left ( \mu_{-} - \mu_{+} \right ) / h + \delta_{h} \left ( z \right ) p_{-} \cdot \nabla s / h, \end{math} which again cancel
on~$\gamma.$ The remaining estimates are the same with~\begin{math} q_{-} \left ( \gamma \left ( s_{+} \right ) \right ) >
b_{\gamma} \end{math} at the end section.

Adding the four parts of the current and using~\eqref{eq:p3-main-current} we obtain, on the disc
\begin{math} \left \lvert z - \tau \right \rvert \leq \left ( 1 + \left \lvert \tau \right \rvert \right )^{-1}, \end{math}
\begin{equation}\label{eq:p3-complex-flux}
  e_{j} \left ( z \right ) \coloneqq - 2 \exp \left ( \tfrac{\mathrm{i} z L_{\gamma}}{\ell} \right ) \frac{w \left ( z
    \right )}{t_{j} \left ( h \right )} - \mathrm{e}^{-C_{\gamma} z^{2}} = \mathcal{O} \left ( R_{h} \left (
    \mathrm{e}^{-b_{\gamma} \tau^{2}} + R_{h} \right ) \right ).
\end{equation}

\smallskip\noindent\emph{Step 7: general well domains.}
Let~$U_{ \pm }$ be any domains as in~\eqref{eq:well-domains}, and denote by primes the quantities for the larger
domains used so far. We compare the two currents first for real and then for complex fields.
For real fields the comparison after~\eqref{eq:two-level-reduction} gives
\begin{math} \left \lvert w - w' \right \rvert + \left \lvert t_{j} - t_{j}' \right \rvert = \mathcal{O} \left ( \mathrm{e}^{-\left ( S_{0} + c
\right ) / h} \right ), \end{math} provided that the phases of the states are chosen with positive overlap. Our states
are normalized by the condition that their inner product with the same Gaussian~\(G_{h}^{a}\) is positive.
This inner product is close to one, and the comparison bounds the difference of the two states with
positive overlap by~\(\mathcal{O} \left ( \mathfrak{r} / \ell \right )\) in~$L^{2}$ near the well, where
\begin{math} \mathfrak{r} = \exp \left ( -\left ( S_{0} - r' \right ) / h \right ) \end{math} and~\(r' < S_{0} / 4.\) Let~$u, u'$ be our states at one
well for the two domains and let~$\mathrm{e}^{\mathrm{i} \alpha} u$ have positive overlap with~$u'.$ Then
\begin{equation*}
  \left \langle G_{h}^{a}, u' \right \rangle - \mathrm{e}^{\mathrm{i} \alpha} \left \langle G_{h}^{a}, u \right \rangle =
    \mathcal{O} \left ( \mathfrak{r} / \ell \right ), \qquad \left \langle G_{h}^{a}, u \right \rangle > 0, \qquad
    \left \langle G_{h}^{a}, u' \right \rangle > 0,
\end{equation*}
and both inner products are close to one. The imaginary part gives~\begin{math} \sin \alpha = \mathcal{O} \left ( \mathfrak{r} / \ell
\right ), \end{math} and the real part gives~\(\cos \alpha > 0.\) The two conventions therefore differ
by a phase~\begin{math} \mathrm{e}^{\mathrm{i} \alpha} = 1 + \mathcal{O} \left ( \mathfrak{r} / \ell \right ). \end{math} As the currents are at most
\begin{math} \mathcal{O} \left ( \mathrm{e}^{-\left ( S_{0} - c' \right ) / h} \right ) \end{math} for every~\(c' > 0,\) this does not change the estimate.

For complex~$z$ consider the holomorphic function
\begin{equation*}
  \delta \left ( z \right ) \coloneqq \exp \left ( \tfrac{\mathrm{i} z L_{\gamma}}{\ell} \right ) \left (
    \frac{w \left ( z \right )}{t_{j}} - \frac{w' \left ( z \right )}{t_{j}'} \right ), \qquad \left \lvert z - \tau
    \right \rvert \leq \left ( 1 + \left \lvert \tau \right \rvert \right )^{-1}.
\end{equation*}
Steps~1 to~3 and the first bounds of Step~4 only concern the midpoint. They hold for both choices of domains,
since the arcs from the wells to points near~$x_{j}$ lie in~\begin{math} \left\{ d_{ \pm } \leq S_{0} - r \right\}. \end{math}
They bound both quotients, so~\(\left \lvert \delta \left ( z
\right ) \right \rvert \leq C\) on the disc. On its real diameter the exponential factor
has modulus one, and
\begin{equation*}
  \left \lvert \delta \right \rvert \leq \frac {\left \lvert w - w' \right \rvert}{t_{j}} + \frac {\left \lvert w'
    \right \rvert}{t_{j}'}\,\frac {\left \lvert t_{j} - t_{j}' \right \rvert}{t_{j}} \leq C h^{-C} \mathrm {e}^{-c / h},
\end{equation*}
since~\begin{math} t_{j} \geq h^{C} \mathrm{e}^{-S_{0}/h} \end{math} by~\eqref{eq:zero-field-flux} and~\eqref{eq:logarithmic-derivative}. After
decreasing~\begin{math} c \end{math} this is at most~\begin{math} \mathrm{e}^{-c / h}. \end{math} We apply the two-constants estimate~\eqref{eq:two-constants},
scaled to this disc, with~\begin{math} \log C \end{math} as the bound for~\begin{math} \log \left\lvert \delta \right\rvert \end{math} on the disc and~\begin{math} -c / h \end{math} on the diameter. It gives~\begin{math} \left \lvert \delta \right \rvert \leq C \mathrm{e}^{-7 c / \left ( 16 h \right )} \end{math} on the disc of
one quarter of the radius. This is at most~\begin{math} C R_h^2, \end{math} so~\eqref{eq:p3-complex-flux} holds on the smaller
disc for the original domains.

\smallskip\noindent\emph{Step 8: conclusion.}
The function~$e_j$ is holomorphic. Cauchy's inequality on the
disc~\begin{math} \left \lvert z - \tau \right \rvert \leq \tfrac{1}{4} \left ( 1 + \left \lvert \tau \right \rvert \right )^{-1} \end{math}
bounds its~$k$th derivative at~$ \tau $ by the supremum
times~$k!\,4^{k} \left(1+\left\lvert \tau \right\rvert \right)^{k}.$ This proves~\eqref{eq:magnetic-flux}.

Let now~$\left\lvert \tau \right\rvert \leq T.$ At zero field~$-2 w_{j}=t_{j} \left(h \right),$
so~$e_{j} \left ( 0 \right ) = 0.$ The bound~\(\left \lvert e_{j}' \right \rvert \leq C_{T} s_{h}\) gives
$\left \lvert e_{j} \left ( \tau \right ) \right \rvert \leq C_{T} s_{h} \left \lvert \tau \right \rvert.$
Conjugation replaces~\(u_{ \pm , \tau}\) by~$u_{ \pm , -\tau},$ so
\begin{math} \overline {w_{j} \left ( h, \tau \ell \right )} = w_{j} \left ( h, -\tau \ell \right ) \end{math} and
$e_{j} \left(-\tau \right) = \overline{e_{j} \left(\tau \right)}.$ Thus\nobreakspace $\operatorname{Re} e_{j}$ is
even and vanishes together with its first derivative at zero. With the bound for\nobreakspace $e_j''$ we get
$\mleft\lvert \operatorname{Re} e_{j} \mleft(\tau \mright) \mright\rvert \leq C_{T} s_{h} \tau^{2}.$
Put\nobreakspace \ensuremath{G=\mathrm{e}^{-C_{\gamma} \tau^{2}} \geq c_{T} > 0.} Then
\begin{equation*} 
  \big\lvert \left \lvert G + e_{j} \right \rvert - G \big\rvert = \frac{\big\lvert 2 G \operatorname{Re} e_{j} +
    \left \lvert e_{j} \right \rvert^{2} \big\rvert}{\left \lvert G + e_{j} \right \rvert + G} \leq \frac{C_{T}
    \left ( s_{h} \tau^{2} + s_{h}^{2} \tau^{2} \right )}{c_{T}} = \mathcal{O}_{T} \left ( \tau^{2} s_{h} \right ).
 \end{equation*}
This is the assertion about the modulus.
\end{proof}

\begin{proof}[Proof of Theorem\nobreakspace \ref{thm:endpoint} and Corollary\nobreakspace \ref{thm:finite-crossover}]
When the currents cancel we need an absolute error estimate.
We use the reverse triangle inequality for the Euclidean norm of
\(\bigl(\delta_h,2\sum_j w_j\bigr)\). This lets us insert the estimates of
Proposition~\ref{prop:magnetic-flux} in~\eqref{eq:two-level-reduction} without
dividing by the gap.

\smallskip \noindent\emph{Step 1: preliminary facts.}
The minimizing paths~$\gamma_1,\ldots,\gamma_N$ form a finite set by the argument at
the end of \S\ref{sec:proofs}.
Lemma\nobreakspace \ref{lem:common-spectral} separates the two lowest eigenvalues from the rest of the spectrum
by\nobreakspace $c h.$ By\nobreakspace \eqref{eq:logarithmic-derivative} the amplitudes in\nobreakspace \eqref{eq:zero-field-flux} are positive and
equal to\nobreakspace \begin{math} h^{o \left(1 \right)}. \end{math} Hence
\[
 t_{j}(h)=h^{1/2+o(1)}\mathrm{e}^{-S_{0}/h}>0.
\]
The gauge change to the potential of \S \ref{sec:proofs} vanishes at the wells and does not affect the
numbers\nobreakspace $\delta_h,L_j,C_{\gamma_j}$ or the gap. We may therefore use that potential.

\smallskip\noindent\emph{Step 2: the sum of the currents.}
By\nobreakspace \eqref{eq:magnetic-flux},
\begin{math} -2 w_{j} \left(h,\tau \sqrt {h} \right)=t_{j} \left(h \right) \mathrm {e}^{-\mathrm {i} \tau L_{j}/\sqrt {h}} \left(
\mathrm {e}^{-C_{\gamma_{j}} \tau^{2}}+e_{j} \left(\tau \right) \right). \end{math}
All states at one well have the same phase, so these terms may be added.
With~\begin{math}Z_{h}\end{math} from\nobreakspace \eqref{eq:tunneling-sum} we get\nobreakspace \begin{math} -2\sum_{j} w_{j} = Z_{h}( \tau ) + e, \end{math} where
\begin{equation*}
 \left \lvert e \right \rvert \leq \sum_{j} t_{j}( h )\left \lvert e_{j}( \tau ) \right \rvert \leq C_{T} s_{h} Z_{h}( 0 ).
\end{equation*}
The right side contains~\begin{math} Z_{h} \left ( 0 \right ) = \sum_{j} t_{j} \left ( h \right ), \end{math} because in the triangle inequality
the weights are added without phases.
The error is thus compared with~\(Z_{h} \left ( 0 \right ),\) even where~\(Z_{h} \left ( \tau \right )\)
vanishes.

\smallskip\noindent\emph{Step 3: the gap.}
Put~\(d=\delta_h(\tau),\ z=Z_h(\tau)\) and
\begin{math} F_{d}( z ) = ( d^{2} + \left \lvert z \right \rvert^{2} )^{1 / 2} \end{math} for the rest of this proof.
Since~\begin{math} 4 \left \lvert \sum_{j} w_{j} \right \rvert^{2} = \left \lvert z + e \right \rvert^{2}, \end{math} the
reduction~\eqref{eq:two-level-reduction} reads
\begin{equation*}
 \Delta_{h}( \tau\sqrt {h} ) = F_{d}( z + e ) + \mathcal{O}( \mathrm {e}^{-( S_{0} + c ) / h} ).
\end{equation*}
Replacing the well domains by others changes~$d$ and the currents only by
\begin{math} \mathcal{O} \left ( \mathrm{e}^{-\left ( S_{0} + c \right ) / h} \right ), \end{math} see \S\ref{sec:common-reduction}.
The number~\(F_{d} \left ( z \right )\) is the Euclidean norm of~\(\left ( d, z \right )\) in~$\mathbb {R} \times \mathbb {C}.$
The triangle inequality gives
\begin{equation*}
 \left \lvert F_{d}( z + e ) - F_{d}( z ) \right \rvert \leq \Vert ( d, z + e ) - ( d, z )\Vert = \left \lvert e \right \rvert.
\end{equation*}
The exponential error is smaller than~\begin{math} s_{h} Z_{h} \left ( 0 \right ), \end{math} because
\(s_{h} \geq \sqrt{h}\) and~\begin{math} Z_{h} \left ( 0 \right ) \geq h^{C} \mathrm{e}^{-S_{0} / h}. \end{math}
This proves~\eqref{eq:endpoint-gap}. For~\(z=0,\ d\ne0\) we have the sharper bound
\begin{equation*}
 F_{d}( e ) - F_{d}( 0 ) = \frac {\left \lvert e \right \rvert^{2}}{\sqrt {d^{2} + \left \lvert e \right \rvert^{2}} + \left \lvert d \right \rvert}
 \leq \frac {\left \lvert e \right \rvert^{2}}{2\left \lvert d \right \rvert},
\end{equation*}
which together with the exponential error is the last assertion of Theorem~\ref{thm:endpoint}.

\smallskip\noindent\emph{Step 4: Corollary~\ref{thm:finite-crossover}.}
Under~\eqref{eq:dini}, Proposition~\ref{fr:prop:interaction}
gives~\eqref{eq:fixed-prefactors}. Denote by~\begin{math} \widetilde Z_h \end{math} the sum~\eqref{eq:tunneling-sum} with each
weight~\begin{math} t_j \left(h \right) \end{math} replaced by its leading term~\begin{math}a_{j} \sqrt{h}\,\mathrm{e}^{-S_{0} / h}.\end{math} Since the
magnetic factors have modulus at most one, summing the finitely many errors gives
\begin{equation*}
 \left\lvert Z_h(\tau) - \widetilde Z_h(\tau) \right\rvert
 \le C\sqrt h\,\mathrm e^{-S_0/h}E_h.
\end{equation*}
By the triangle inequality of Step~3, replacing~$Z_{h}$ by~$\widetilde{Z}_{h}$ in~\eqref{eq:endpoint-gap} costs at
most this amount. The error already present
in~\eqref{eq:endpoint-gap} is at most~\begin{math} C_{T} \sqrt{h}\,\mathrm{e}^{-S_{0} / h} E_{h}, \end{math}
as~\(s_{h} \leq E_{h}\) and~\begin{math} Z_{h}( 0 ) = \mathcal{O}( \sqrt {h}\, \mathrm {e}^{-S_{0} / h} ). \end{math}
This proves~\eqref{fr:eq:detuned-gap}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:gaussian-crossover}]
We divide the formula for the gap by~\(t_{1} \left ( h \right ).\) On bounded intervals the Gaussian is bounded
below, and an absolute error suffices. On growing intervals we need the error relative to the Gaussian, and
here the exponential decay kept in Proposition~\ref{prop:magnetic-flux} is used.

\smallskip\noindent\emph{Step 1: bounded intervals.}
For one path~\begin{math} \left \lvert Z_{h} \left ( \tau \right ) \right \rvert = t_{1} \left ( h \right )
\mathrm{e}^{-C_{\gamma} \tau^{2}} \end{math} and~\begin{math} Z_{h} \left ( 0 \right ) = t_{1} \left ( h \right ). \end{math}
For~\(\left \lvert \tau \right \rvert \leq T\) put~\begin{math} a = \mathrm{e}^{-C_{\gamma} \tau^{2}}, \end{math}
\begin{math} b = \delta_{h} \left ( \tau \right ) / t_{1} \left ( h \right ). \end{math} Dividing~\eqref{eq:endpoint-gap} by the
\hyperlink{amplitude-zero}{amplitude}~\(t_{1} \left ( h \right )\) gives
\begin{math} \Delta_{h} \left ( \tau \sqrt{h} \right ) / t_{1} \left ( h \right ) = \sqrt{a^{2} + b^{2}} + \mathcal{O}_{T} \left (
s_{h} \right ). \end{math}
Since~\(a \geq \mathrm{e}^{-C_{\gamma} T^{2}}\) and~\begin{math} b^{2} = \mathcal{O}_{T} \left ( s_{h} \right ) \end{math} by hypothesis, we
have
\begin{equation*}
  0 \leq \sqrt{a^{2} + b^{2}} - a = \frac{b^{2}}{\sqrt{a^{2} + b^{2}} + a} \leq \frac{b^{2}}{2 a} =
    \mathcal{O}_{T} \left ( s_{h} \right ).
\end{equation*}
Hence~\begin{math} \Delta_{h} \left ( \tau \sqrt{h} \right ) / t_{1} \left ( h \right ) = a + \mathcal{O}_{T} \left ( s_{h}
\right ). \end{math} At~$\tau = 0$ this reads
\begin{math} \Delta_{h} \left ( 0 \right ) / t_{1} \left ( h \right ) = 1 + \mathcal{O}_{T} \left ( s_{h} \right ). \end{math}
Dividing the two estimates proves the first assertion. The spectral separation is part of
Theorem~\ref{thm:endpoint}. For H\"older data the
modulus~\(\omega \left ( s \right ) = s^{\alpha}\) near zero, continued as an increasing concave function,
satisfies~\eqref{eq:endpoint-rate} and~\(\omega \left ( s \right ) \geq s\) on~\(\left [ 0, 1 \right ],\) so
\(s_{h} = h^{\alpha / 2}.\)

\smallskip\noindent\emph{Step 2: the relative error of the current.}
Let~\(C_{\gamma} > 0.\) We divide the error in Proposition~\ref{prop:magnetic-flux} by the Gaussian
itself. Since~\(C_{\gamma} - b_{\gamma} = B_{\gamma}\) by~\eqref{eq:transverse-contribution}, the relative
error~\begin{math} \mathrm{e}^{C_{\gamma} \tau^{2}} e_{1} \left ( \tau \right ) \end{math} is
\begin{equation}\label{eq:relative-error}
  \begin{split}
    & \mathcal{O}_{M} \big(R_{h} \mathrm{e}^{B_{\gamma} \tau^{2}} + R_{h}^{2} \mathrm{e}^{C_{\gamma} \tau^{2}} \big) = o \left( 1 \right) \quad \text{for} \\
    & \hspace{12mm} C_{\gamma} \tau^{2} \leq \kappa \log \left( 1 / s_{h} \right), \qquad 0 < \kappa
      < \min \left( 2, C_{\gamma} / B_{\gamma} \right).
  \end{split}
\end{equation}
To see that it tends to zero, recall that~\(C_{\gamma} > 0\) means~$g \neq 0,$
hence~\(0 < B_{\gamma} < C_{\gamma}\) by \S\ref{sec:proofs}. In the stated range
\begin{math} \left \lvert \tau \right \rvert \leq M \sqrt{\log \left ( 1 / s_{h} \right )} \end{math} with~\(M = \sqrt{\kappa / C_{\gamma}},\) so
Proposition~\ref{prop:magnetic-flux} applies. Moreover~\begin{math} \mathrm{e}^{C_{\gamma} \tau^{2}} \leq s_{h}^{-\kappa} \end{math} and
\begin{math} \mathrm{e}^{B_{\gamma} \tau^{2}} \leq s_{h}^{-\kappa B_{\gamma} / C_{\gamma}}. \end{math}
With~\begin{math} R_{h} = \left ( 1 + \left \lvert \tau \right \rvert \right )^{3} s_{h} \end{math} the two terms are at most
\begin{equation*}
  \left( 1 + \left\lvert \tau \right\rvert \right)^{3} s_{h}^{1 - \kappa B_{\gamma} / C_{\gamma}}
    \qquad \text{and} \qquad \left( 1 + \left\lvert \tau \right\rvert \right)^{6} s_{h}^{2 - \kappa}.
\end{equation*}
Both powers of~$s_{h}$ are positive, and \begin{math} \tau^{2} = \mathcal{O} \left ( \log \left ( 1 / s_{h} \right ) \right ) \end{math}
grows more slowly than any negative power of~$s_{h}.$

If~\(0 < \kappa < 1,\) then~\(\kappa < C_{\gamma} / B_{\gamma}\) holds automatically. The first term is at most
\begin{math} C \left ( 1 + \tau^{4} \right ) s_{h}^{1 - \kappa} \end{math} since~\(B_{\gamma} / C_{\gamma} < 1.\) The second is
\begin{math} \left ( 1 + \left \lvert \tau \right \rvert \right )^{6} s_{h} \cdot s_{h}^{1 - \kappa} \leq C s_{h}^{1 - \kappa}. \end{math}
The sum is therefore
\begin{math} \mathcal{O}_{\kappa} \left ( \left ( 1 + \tau^{4} \right ) s_{h}^{1 - \kappa} \right ). \end{math}

\smallskip\noindent\emph{Step 3: growing intervals.}
Let~\(0 < \kappa < 1.\) By~\eqref{eq:two-level-reduction} and~\begin{math} 2 \left \lvert w_{1} \right \rvert = t_{1} \left (
h \right ) \mathrm{e}^{-C_{\gamma} \tau^{2}} \left \lvert 1 + \mathrm{e}^{C_{\gamma} \tau^{2}} e_{1} \right \rvert, \end{math}
\begin{equation*}
  \frac{\Delta_{h} \left ( \tau \sqrt{h} \right )}{t_{1} \left ( h \right ) \mathrm{e}^{-C_{\gamma} \tau^{2}}} =
    \Big( \left \lvert 1 + \mathrm{e}^{C_{\gamma} \tau^{2}} e_{1} \left ( \tau \right ) \right \rvert^{2} +
    \frac{\delta_{h} \left ( \tau \right )^{2}}{t_{1} \left ( h \right )^{2} \mathrm{e}^{-2 C_{\gamma}
    \tau^{2}}} \Big )^{1 / 2} + \mathcal{O} \left ( \mathrm{e}^{-c / h} \right ).
\end{equation*}
The last error is exponentially small because~\begin{math} t_{1} \left ( h \right ) \mathrm{e}^{-C_{\gamma} \tau^{2}} \geq h^{C}
\mathrm{e}^{-S_{0} / h} \end{math} in this range. By hypothesis the second term under the root satisfies
\begin{equation*}
  \frac{\delta_{h} \left ( \tau \right )^{2}}{t_{1} \left ( h \right )^{2} \mathrm{e}^{-2 C_{\gamma}
    \tau^{2}}} \leq C s_{h} \mathrm{e}^{C_{\gamma} \tau^{2}} \leq C s_{h}^{1 - \kappa}.
\end{equation*}
With Step~2 the right side is
\begin{math} 1 + \mathcal{O}_{\kappa} \left ( \left ( 1 + \tau^{4} \right ) s_{h}^{1 - \kappa} \right ). \end{math} Dividing by the
value~\begin{math} \Delta_{h} \left ( 0 \right ) / t_{1} \left ( h \right ) = 1 + \mathcal{O} \left ( s_{h}^{1 - \kappa} \right ) \end{math} at
zero proves\nobreakspace \eqref{eq:relative-gaussian}.

\smallskip\noindent\emph{Step 4: symmetric wells.}
For the last assertion let\nobreakspace \begin{math} R \end{math} be the isometry exchanging the wells and take\nobreakspace \begin{math} U_{+} = R U_{-}. \end{math} This
domain satisfies\nobreakspace \eqref{eq:well-domains}, because\nobreakspace \begin{math} d_{+} \circ R = d_{-}. \end{math} If\nobreakspace \ensuremath{u} is a Dirichlet function
on\nobreakspace \begin{math} U_{+}, \end{math} then\nobreakspace \begin{math} u \circ R \end{math} is one on\nobreakspace \begin{math} U_{-}, \end{math} and the chain rule gives
\begin{equation*}
  \big( \mleft ( -\mathrm{i} h \nabla - \varepsilon A \mright )^{2} u + V u \big ) \circ R = \mleft ( -\mathrm{i} h
    \nabla - \varepsilon R^{*} A \mright )^{2} \mleft ( u \circ R \mright ) + V \mleft ( u \circ R \mright ).
\end{equation*}
By hypothesis\nobreakspace \begin{math} R^{*} A = \pm A + \nabla f. \end{math} Multiplication
by \begin{math} \exp \left ( -\tfrac {\mathrm {i} \varepsilon f}{h} \right ) \end{math} removes\nobreakspace \begin{math} \nabla f, \end{math} and complex
conjugation changes\nobreakspace \begin{math} -A \end{math} to\nobreakspace \begin{math} A. \end{math} The Dirichlet operators on\nobreakspace \begin{math} U_{+} \end{math} and\nobreakspace \begin{math} U_{-} \end{math} therefore have the same
eigenvalues, and\nobreakspace \begin{math} \delta_{h} = 0 \end{math} on these domains. On the original ones
\begin{math} \delta_{h} = \mathcal{O} \mleft ( \exp \mleft ( -\tfrac{S_{0} + c}{h} \mright ) \mright ) \end{math} by
\S\ref{sec:common-reduction}. This is smaller than\nobreakspace \begin{math} t_{1} \left ( h \right ) \end{math} times any fixed power of\nobreakspace \begin{math} h, \end{math} so
both conditions on\nobreakspace \begin{math} \delta_{h} \end{math} hold.
\end{proof}

\begin{proof}[Proof of Corollary\nobreakspace \ref{cor:signed-gap}]
The signed gap equals\nobreakspace \begin{math} -2 \operatorname {Re} \sum_{j} w_{j} \end{math} up to an exponentially small error, and
Proposition\nobreakspace \ref{prop:magnetic-flux} turns this into a sum of cosines. To count its zeros for
general\nobreakspace \begin{math} L_{ j } \end{math} we average the sum against two nonnegative weights which detect one frequency with
opposite signs. For two exchanged paths there is just one cosine and we can locate every zero.

\smallskip\noindent\emph{Step 1: the asymptotic formula.}
Choose the reflected domains\nobreakspace \begin{math} U_+=R U_- \end{math} and the reflection-invariant gauge of \textsection\ref{sec:proofs}. The gauge
function takes the same value at both wells, so it does not change the line integrals\nobreakspace \begin{math}L_{j}\end{math} of the
invariant potential. With reflected Gaussians in \S \ref{sec:single-well} the states satisfy
$\varphi_+=\varphi_- \circ R.$ By~\eqref{eq:two-level-reduction} and the construction of\nobreakspace \begin{math} E_{\pm} \end{math}
following it there is one eigenvalue of each parity below the rest of the spectrum, and
\begin{math} \Delta_h^{\mathrm{sgn}}=-2 \operatorname{Re} \sum_j w_j+\mathcal O \left(\mathrm e^{-\left(S_0+c \right)
/h} \right). \end{math} Since
\begin{math} \operatorname{Re} \left(\exp \left(-\tfrac{\mathrm i \tau L_j}{\sqrt h} \right) \right)=
\cos \left(\tau L_j/\sqrt h \right), \end{math} the current formula\nobreakspace \eqref{eq:magnetic-flux} gives the sum
in\nobreakspace \eqref{eq:signed-gap} with an error of at most
\begin{math} \sum_{j} t_{j} \left ( h \right ) \left \lvert e_{j} \left ( \tau \right ) \right \rvert \leq C R_{h} Z_{h} \left ( 0
\right ), \end{math} and
\begin{math} R_h=\left(1+\left\lvert \tau \right\rvert \right)^3 s_h \le C \left(1+\tau^4 \right) s_h. \end{math}
The exponential error is smaller. This proves\nobreakspace \eqref{eq:signed-gap}.

\smallskip \noindent\emph{Step 2: crossings when all\nobreakspace \begin{math} L_j \ne 0. \end{math}}
Use the variable\nobreakspace \begin{math} x=\varepsilon/h=\tau/\sqrt h. \end{math} We show that the signed gap takes both signs on
every interval\nobreakspace \begin{math} I \subset \left(0,T/\sqrt h \right) \end{math} of sufficiently large fixed
length\nobreakspace \(B.\) Put
\[
  c_j=t_j \left(h \right)/Z_h \left(0 \right),\qquad \sum_j c_j=1,\qquad a_j \left(x \right)
=\mathrm e^{-C_{\gamma_j} h x^2}.
\]
Then\nobreakspace \eqref{eq:signed-gap} divided by\nobreakspace \begin{math} Z_h \left(0 \right) \end{math} reads
\(\sum_j c_j a_j \left(x \right) \cos \left(L_j x \right)+\mathcal O_T \left(s_h \right).\)
Let\nobreakspace \begin{math} m \end{math} be the index of the largest of the\nobreakspace \begin{math} N \end{math} weights, so~\begin{math} c_m \ge 1/N, \end{math}
and put\nobreakspace \begin{math} \omega_m = \left \lvert L_m \right \rvert > 0. \end{math}

First we bound oscillating integrals. The function\nobreakspace \begin{math} a_j \end{math} is nonincreasing on\nobreakspace \begin{math} \left ( 0, \infty \right ) \end{math} with values
in~\(\left ( 0, 1 \right ].\) For~$\nu \neq 0$ and~\(I = \left ( \alpha, \beta \right ),\) integration by parts gives
\begin{equation*}
  \Big\lvert \int_{I} a_{j} \left ( x \right ) \cos \left ( \nu x \right ) \,\mathrm{d} x \Big\rvert \leq 
    \frac{a_{j} \left ( \alpha \right ) + a_{j} \left ( \beta \right )}{\left \lvert \nu \right \rvert} + \frac{1}{\left \lvert
    \nu \right \rvert} \int_{I} \left \lvert a_{j}' \right \rvert \,\mathrm{d} x = \frac{2 a_{j} \left ( \alpha
    \right )}{\left \lvert \nu \right \rvert} \leq \frac{2}{\left \lvert \nu \right \rvert}.
\end{equation*}
Next we multiply~\eqref{eq:signed-gap} by~\begin{math} 1 \pm \cos \left ( \omega_{m} x \right ) \geq 0 \end{math} and average over~$I.$ By
\begin{equation*}
  \left ( 1 \pm \cos \left ( \omega_{m} x \right ) \right ) \cos \left ( L_{j} x \right ) = \cos \left ( L_{j} x
    \right ) \pm \tfrac{1}{2} \cos \left ( \left ( L_{j} + \omega_{m} \right ) x \right ) \pm \tfrac{1}{2} \cos
    \left ( \left ( L_{j} - \omega_{m} \right ) x \right )
\end{equation*}
only the frequencies~$L_{j}$ and~\(L_{j} \pm \omega_{m}\) occur. They belong to a finite set independent
of~$h.$ The frequency zero occurs precisely for~\(\left \lvert L_{j} \right \rvert = \omega_{m},\) once for each
such~$j,$ because~\(L_{j} \neq 0.\) All other terms contribute~\(\mathcal{O} \left ( B^{-1} \right ).\) Thus
\begin{equation*}
  \frac{1}{B} \int_{I} \left ( 1 \pm \cos \left ( \omega_{m} x \right ) \right )
    \frac{\Delta_{h}^{\mathrm{sgn}} \left ( h x \right )}{Z_{h} \left ( 0 \right )}\,\mathrm{d} x = \pm 
    \frac{1}{2 B} \sum_{\left \lvert L_{j} \right \rvert = \omega_{m}} c_{j} \int_{I} a_{j} \left ( x
    \right ) \,\mathrm{d} x + \mathcal{O}_{T} \left ( B^{-1} + s_{h} \right ).
\end{equation*}
All terms of the sum are positive. As~\(h x^{2} \leq T^{2}\) on~$I,$ the term~$j = m$ alone gives
\begin{equation*}
 \frac{c_{m}}{2B}\int_{I} a_{m}( x )\,\mathrm{d} x
 \geq \frac{1}{2N}\exp\big( -T^{2}\max_{j} C_{\gamma_{j}}\big ).
\end{equation*}
This lower bound does not depend on~$B, h$ or~$I.$
Choose~$B$ large and then~$h$ small so that the error is less
than it. With the upper sign the weighted average is then positive, and with the lower sign it is
negative. Since both weights are nonnegative, the signed gap is positive somewhere in the interior of~$I$ and
negative somewhere else in it. The eigenvalues~$E_{ \pm }$ are continuous in~$\varepsilon$ by
Lemma~\ref{lem:parity-eigenvalues}, so there is a crossing in the interior of~$I.$
The interval~\(\left ( 0, T / \sqrt{h} \right )\) contains~\(\lfloor T / ( B\sqrt{h} )\rfloor\) disjoint
open intervals of length~$B,$ which gives at least~\(c_{T} h^{-1 / 2}\) crossings.

\smallskip\noindent\emph{Step 3: two exchanged paths.}
Let~\(R\) map~\begin{math} \gamma_1 \end{math} to~\(\gamma_{2}\) with reversed orientation. Since~$R^* A=A,$ the line integral
of~\(A\) over~\(R \gamma_{1}\) equals~$L_1,$ and reversing the orientation gives~\(L_2=-L_1.\)
Thus~\begin{math} L_1=-L_2=\Phi/2. \end{math} The coefficient~\eqref{eq:main-coefficient} is quadratic in~$ g $ and invariant under
isometries and reversal of time, so it is the same for both paths. The same holds
for~\( B_{\gamma}, b_{\gamma}. \) Put
\begin{equation*}
  s = \frac{\left \lvert \Phi \right \rvert \varepsilon}{2 h} = \frac{\left \lvert \Phi \right \rvert \tau}{2 \sqrt{h}}.
\end{equation*}
Then~\begin{math} \cos \left ( \tau L_{j} / \sqrt{h} \right ) = \cos s \end{math} for~\(j = 1, 2,\) and the two weights add
to~\(Z_{h} \left ( 0 \right ).\) Dividing the formula of Step~1
by~\begin{math} Z_{h} \left ( 0 \right ) \mathrm{e}^{-C_{\gamma} \tau^{2}} \end{math} we obtain
\begin{equation}\label{eq:cosine-law}
  \frac{\Delta_{h}^{\mathrm{sgn}} \left ( \tau \sqrt{h} \right )}{Z_{h} \left ( 0 \right )
    \mathrm{e}^{-C_{\gamma} \tau^{2}}} = \cos s + r \left ( s \right ), \qquad \sup \left \lvert r
    \right \rvert = o \left ( 1 \right ), \qquad \sup_{\left \lvert \tau \right \rvert \leq T}
    \left \lvert r \right \rvert = \mathcal{O}_{T} \left ( s_{h} \right ).
\end{equation}
Here~\(r \left ( s \right )\) denotes the remainder. It is at
most~\begin{math} \max_{j} \mathrm{e}^{C_{\gamma} \tau^{2}} \left \lvert e_{j} \left ( \tau \right ) \right \rvert \end{math} plus an
exponentially small term. The first supremum is taken over the range in the
corollary, that is, over~\(\left \lvert \tau \right \rvert \leq T\) or, if~\(C_{\gamma} > 0\) and~\(0 < \kappa < 1,\)
over~\begin{math} C_{\gamma} \tau^{2} \leq \kappa \log \left ( 1 / s_{h} \right ). \end{math} In the second case the bound
is~\eqref{eq:relative-error}.

\emph{Counting.}
The range \begin{math} \left \lvert s \right \rvert \leq T \left \lvert \Phi \right \rvert / \left ( 2 \sqrt{h} \right ) \end{math} has
length~\(T \left \lvert \Phi \right \rvert / \sqrt{h}\) and contains
\begin{math} T \left \lvert \Phi \right \rvert / \left ( \pi \sqrt{h} \right ) + \mathcal{O} \left ( 1 \right ) \end{math} complete
intervals \begin{math} \left [ k \pi, \left ( k + 1 \right ) \pi \right ], \end{math} also when~$T$ grows as stated. At the ends of such
an interval the cosine is~\(\left ( -1 \right )^{k}\) and~\(\left ( -1 \right )^{k + 1},\) and~\(\left \lvert r
\right \rvert < 1.\) By~\eqref{eq:cosine-law} the signed gap has opposite signs there, so each open interval
contains a crossing by continuity (Lemma~\ref{lem:parity-eigenvalues}).

\emph{Location.}
For any zero in the range~\(\left \lvert \tau \right \rvert \leq T\) choose~$k$
with~\begin{math} k \pi \leq s < \left ( k + 1 \right ) \pi, \end{math} even if this interval extends beyond the
range, and put~\begin{math} y = s - \left ( k + 1 / 2 \right ) \pi \in \left [ -\pi / 2, \pi / 2 \right ). \end{math}
Since the sine is concave on~\(\left [ 0, \pi / 2 \right ],\)
\begin{equation*}
  \left \lvert r \left ( s \right ) \right \rvert = \left \lvert \cos s \right \rvert = \sin \left \lvert y \right \rvert
 \geq \left ( 2 / \pi \right ) \left \lvert y \right \rvert.
\end{equation*}
Hence~\begin{math} s = \left ( k + 1 / 2 \right ) \pi + \mathcal{O}_{T} \left ( s_{h} \right ). \end{math} Multiplying by~\(2 h / \left \lvert \Phi
\right \rvert\) gives
\begin{math} \varepsilon = \left ( 2 k + 1 \right ) \pi h / \left \lvert \Phi \right \rvert + \mathcal{O}_{T} \left ( h s_{h} \right ), \end{math}
as asserted. If~$\Phi < 0,$ replace~$k$ by~\(-k - 1.\)

\smallskip\noindent\emph{Step 4: uniqueness and simplicity under a growth condition.}
Assume in addition~\eqref{eq:growth-in-agmon-distance}. We show~\begin{math} \sup \left \lvert r' \right \rvert = o \left ( 1
\right ). \end{math} By the definition of~$e_{j},$
\begin{equation*}
  r \left ( s \right ) = \sum_{j} \frac{t_{j} \left ( h \right )}{Z_{h} \left ( 0 \right )} \operatorname{Re} \left (
    \mathrm{e}^{-\mathrm{i} \tau L_{j} / \sqrt{h} + C_{\gamma} \tau^{2}} e_{j} \left ( \tau \right ) \right ) +
    \frac{\mathrm{e}^{C_{\gamma} \tau^{2}}}{Z_{h} \left ( 0 \right )} \Big( \Delta_{h}^{\mathrm{sgn}} + 2
    \operatorname{Re} \sum_{j} w_{j} \Big ),
\end{equation*}
and the phase is~$\mp \mathrm{i} s.$ Since~\begin{math} \tau = 2 \sqrt{h}\,s / \left \lvert \Phi \right \rvert, \end{math} we have
\begin{math} \partial_{s} \tau = 2 \sqrt{h} / \left \lvert \Phi \right \rvert \end{math} and
\begin{equation*}
  \partial_{s} \big( \mathrm{e}^{\mp \mathrm{i} s + C_{\gamma} \tau^{2}} e_{j} \left ( \tau \right ) \big ) =
    \mathrm{e}^{\mp \mathrm{i} s + C_{\gamma} \tau^{2}} \Big( \mp \mathrm{i} e_{j} \left ( \tau \right ) + \frac{2
    \sqrt{h}}{\left \lvert \Phi \right \rvert} \left ( 2 C_{\gamma} \tau e_{j} \left ( \tau \right ) + e_{j}' \left (
    \tau \right ) \right ) \Big ).
\end{equation*}
By~\eqref{eq:magnetic-flux} for~\(k = 0, 1\) this is at most
\begin{math} C \left ( 1 + \sqrt{h} \left \lvert \tau \right \rvert + \sqrt{h} \right ) \end{math} times the bound
in~\eqref{eq:relative-error}, hence~\(o \left ( 1 \right ).\) The derivative of the exponentially small error
in the second term is still exponentially small relative to~\begin{math} Z_{h} \left ( 0 \right ) \mathrm{e}^{-C_{\gamma} \tau^{2}} \end{math}
by the interpolation estimate~\eqref{eq:interpolation} and its consequence stated there.

A zero satisfies~\begin{math} \left \lvert \cos s \right \rvert = \left \lvert r \right \rvert \leq 1 / 2. \end{math} In each
interval~\begin{math} \left [ k \pi, \left ( k + 1 \right ) \pi \right ] \end{math} this inequality defines a subinterval, on which
\(\left \lvert \sin s \right \rvert \geq \sqrt{3} / 2.\) There the derivative~\(-\sin s + r' \left ( s \right )\) of
the right side of~\eqref{eq:cosine-law} has constant sign. Thus there is exactly one zero in each such interval,
and it is simple.
\end{proof}

\smallskip\noindent\emph{An example in dimension two.}
Consider \begin{math} V = \left ( 1 - x^{2} \right )^{2} + 4 y^{2} \end{math}
and~\begin{math} A = \left ( 0, 6 x - 2 x^{3} \right ). \end{math} Inversion exchanges the wells. Projection onto
the~$x$ axis gives the unique minimizer \(\gamma = \left ( r, 0 \right ),\) $r = \tanh s,$ of
action~$4 / 3.$ For~\(p = 1 - r^{2}\) the two diagonal entries of~$J$ are
\begin{equation*}
  -\partial_{s}^{2} + 4 - 6 p = \left ( \partial_{s} + 2 r \right )^{*} \left ( \partial_{s} + 2 r
    \right ), \qquad - \partial_{s}^{2} + 4.
\end{equation*}
Thus \(\ker J = \mathbb{R} \dot{\gamma}.\) Indeed~\begin{math} \left ( \partial_{s} + 2 r \right ) u = 0 \end{math} has only the
multiples of~$p = \dot{r}$ as solutions, and the second operator is at least~$4.$
As~$r' = p$ and~\(p' = -2 r p,\) we have~\begin{math} p'' = 4 p - 6 p^{2}. \end{math} The only nonzero entries of~$F$
on~$\gamma$ are~\begin{math} F_{21} = -F_{12} = 6 - 6 r^{2} = 6 p. \end{math} We find
\begin{equation*}
  g = \left ( 0, -6 p^{2} \right ), \qquad u_{g} = \left ( 0, -p \right ), \qquad C_{\gamma} = 3
    \int_{-1}^{1} \left ( 1 - r^{2} \right )^{2}\,\mathrm{d} r = \frac{16}{5}.
\end{equation*}
Indeed~\begin{math} \left ( -\partial_{s}^{2} + 4 \right ) \left ( -p \right ) = p'' - 4 p = -6 p^{2}, \end{math} which
verifies~\(J u_{g} = g.\)
Thus~\eqref{eq:main-coefficient}
gives~\begin{math} C_{\gamma} = 3 \int_{\mathbb{R}} p^{3}\,\mathrm{d} s. \end{math} One power disappears
because~\(\mathrm{d} r = p\,\mathrm{d} s\) along the Agmon geodesic. At a section
through~\(\gamma \left ( s \right ),\) the decaying solutions of the transverse Jacobi equation
with trace one are~\(\mathrm{e}^{-2 \left \lvert t - s \right \rvert }\) on the two half-lines.
The jump of the derivative, which is the transverse entry of~$H_{s}$ by
\S\ref{sec:proofs}, is~\(2 - \left ( -2 \right ) = 4,\) so
\begin{math} B_{\gamma} = \tfrac{1}{2} \max_{s}4 p \left ( s \right )^{2} = 2 \end{math}
in~\eqref{eq:transverse-contribution}. In Proposition~\ref{prop:all-order-recursion},
\begin{equation*}
  u_{1} = -u_{g}, \qquad J u_{2} = \left ( 12 r p^{2}, 0 \right ), \qquad u_{2} = \left ( 2 r p, 0
    \right ).
\end{equation*}
For the first equality,~\begin{math} \left [ t \right ] \mathcal{G} \left ( \gamma, t \right ) = -F \left ( \gamma \right )
\dot{\gamma} = g. \end{math} For the second we insert~\begin{math} \gamma + t u_{1} = \left ( r, t p \right ) \end{math}
in~\eqref{eq:magnetic-trajectory}. Since~$V$ has no mixed term and is quadratic in~$y,$ the coefficient
of~$t^{2}$ comes only from the field term and equals
\begin{math} \left ( 6 p \cdot p', 0 \right ) = \left ( -12 r p^{2}, 0 \right ). \end{math} For the third, differentiate the
identity~\begin{math} -p'' + \left ( 4 - 6 p \right ) p = 0. \end{math} This gives
\begin{math} \left ( -\partial_{s}^{2} + 4 - 6 p \right ) p' = 6 p p' = -12 r p^{2} \end{math} and~\(-p' = 2 r p.\)
Moreover~\begin{math} \left \langle u_{2}, \dot{\gamma} \right \rangle = \int 2 r p^{2}\,\mathrm{d} s = 0, \end{math} as the integrand
is odd. Since~\(\gamma + t u_{1}\) has fixed
first component, its action is quadratic in~$t.$ Hence its quartic coefficient is zero.
Subtracting the quadratic variation of the omitted term~\(t^{2} u_{2},\) as in the proof of
that proposition, gives
\begin{equation*}
  C_{4} = -\tfrac{1}{2} Q \left ( u_{2} \right ) = -12 \int_{-1}^{1} r^{2} \left ( 1 - r^{2}
    \right )^{2}\,\mathrm{d} r = -64 / 35.
\end{equation*}
Here~\(t = \mathrm{i} \varepsilon,\) so~\(t^{4} = \varepsilon^{4},\) and
\begin{math} Q \left ( u_{2} \right ) = \left \langle J u_{2}, u_{2} \right \rangle = 24 \int_{\mathbb{R}} r^{2} p^{3}\,\mathrm{d}
s. \end{math}

For a constant field and harmonic confinement in~$y,$ Br\"uning, Dobrokhotov and
Nekrasov~\cite{BDN} use a partial Fourier transform, see also~\cite[\S5.6,
(5.18)--(5.19)]{DA}. The same reduction works here since the second component of~$A$ depends
only on~$x.$ Writing the momentum as~$\sqrt{h}\,\zeta$ in~$y$ gives, with~\begin{math} 4 y^{2} = -4 h \partial_{\zeta}^{2}, \end{math}
\begin{equation*}
  -h^{2} \partial_{x}^{2} + \left ( 1 - x^{2} \right )^{2} + h \left ( -4 \partial_{\zeta}^{2} + \left (
    \zeta - \tau \left ( 6 x - 2 x^{3} \right ) \right )^{2} \right ).
\end{equation*}
\begin{figure}[htbp]
\centering\includegraphics[width=0.88\textwidth]{example25-gap-ratios.pdf} \caption{The gap
ratio \begin{math} \Delta_{h} \left ( \tau \sqrt{h} \right ) / \Delta_{h} \left ( 0 \right ) \end{math} on a
logarithmic scale (left) and its negative logarithm divided by~\begin{math} \tau^{2} \end{math} (right). The
dashed curves are the limits \begin{math} \exp \mleft ( -\tfrac{16 \tau^{2}}{5} \mright ) \end{math} and~\begin{math} 16/5. \end{math}}
\label{fig:numerical-gap}
\end{figure}

\subsection{Periodic wells}\label{sec:periodic-wells}
At zero field the least Agmon distance between distinct wells gives the exponential rate of
the width of the first band~\cite[Theorem~3]{SimonIII}, see also
Outassourt~\cite{Outassourt}. The phases of the magnetic translations around a cell record
its flux. Helffer and Sj\"ostrand~\cite[\S9.2, (9.2.22)--(9.2.37)]{HSHarper} obtain Harper's
equation in two dimensions at rational flux. On the kagome lattice, with three wells per
cell, Kerdelhu\'e and Royo-Letelier~\cite[Theorems~1.5 and~1.6]{KRL} obtain a matrix of
hopping coefficients acting on three components.

Shapiro and Weinstein~\cite[Definitions~2.17--2.18 and Theorem~3.1]{SW} prove norm resolvent
convergence along admissible sequences of strong fields. Rescaling by the nearest neighbor
hopping coefficient requires a lower bound on its modulus~\cite[Theorem~1.7]{FSW}. Here, for
one pair of nearest neighbors with a unique nondegenerate path to each, the Gaussian of
Corollary~\ref{thm:gaussian-crossover} reappears in the width of the lowest spectral cluster.

Consider a lattice~\(\mathcal {L}\) of rank~\begin{math} n \end{math} in~\begin{math} \mathbb {R}^{n} \end{math}
and~\begin{math} \mathcal{L} \end{math}-periodic~\(V \geq 0,\) \begin{math} A_{\mathrm {per}}, \end{math} respectively continuous and
locally bounded, with~\begin{math} V^{-1} \left ( 0 \right ) = a + \mathcal{L} \end{math} and
\begin{math} A \mleft ( x \mright ) = F_{0} \mleft ( x - a \mright ) / 2 + A_{\mathrm{per}} \mleft ( x \mright ) \end{math} for
a constant skew matrix~\begin{math} F_{0}. \end{math} With~\begin{math} d=d_V \left(a,\cdot \right) \end{math} put
\begin{equation*}
  S_{ 0 } \coloneqq \min_{0 \neq R \in \mathcal{L}} d \left ( a + R \right ), \qquad \left\{ R \in 
    \mathcal{L}: d \left ( a + R \right ) = S_{ 0 } \right\} = \mathcal{S} \sqcup \left ( -\mathcal{S}
    \right ).
\end{equation*}
Thus~$\mathcal{S}$ contains one representative of each pair \begin{math} \left\{R,-R \right\} \end{math} of
nearest neighbors in the Agmon metric. In particular \(\mathcal{S} = \left\{ R \right\}\) means
that each well has two nearest neighbors. We assume~\(D^{2} V \left ( a \right ) > 0\) and use
the hypotheses of \S\ref{sec:proofs} near the closed minimizing arcs to~$ a \pm R, $
\begin{math} R \in \mathcal{S}, \end{math} i.e.\ \begin{math} V \in C^2 \end{math} and~\begin{math} F = D A - \left ( D A \right )^T \in C^0, \end{math}
with a common modulus for~\begin{math} D^{2} V,F \end{math} in~\eqref{eq:endpoint-rate}.

The gauge construction of \S\ref{sec:proofs} applies on the torus \(\mathbb{R}^{n} / \mathcal{L}.\) The linear
part~\begin{math} F_0 \left(x-a \right)/2 \end{math} is smooth and divergence free, so only~\begin{math} A_{\mathrm{per}} \end{math} has to be
changed. Let~\begin{math} \chi \end{math} be a smooth periodic cutoff equal to one near the arcs and supported where~\begin{math} F \end{math} is
continuous. The periodic distribution
\begin{math} \operatorname {div} \left ( \chi A_{\mathrm {per}} \right ) \end{math} has mean zero, so we can solve
\begin{math} \Delta f=\operatorname{div} \left(\chi A_{\mathrm{per}} \right) \end{math} with periodic~\begin{math} f. \end{math} The periodic
Green function equals~\begin{math} \Gamma \end{math} modulo a smooth function near the origin, and hence the
estimates~\eqref{eq:coulomb-gauge} hold for~\begin{math} A-\nabla f \end{math} as before. To make the potential vanish at~\begin{math} a \end{math} we
add to~\begin{math} f \end{math} the function
\begin{math}\mleft ( A_{\mathrm{per}} - \nabla f \mright ) \mleft ( a \mright ) \cdot \mleft ( x - a \mright )\end{math} times a
cutoff which is one near~\begin{math} a, \end{math} and extend this term periodically. Then~\begin{math} \left ( A - \nabla f \right ) \left ( a \right ) = 0 \end{math}
for the new~\(f.\) The added term is harmonic near~\(a\) and smooth elsewhere, so the divergence of the new potential
is zero near the well and bounded near the arcs. The new potential has the same form
\begin{math} F_{ 0 } \left ( x - a \right ) / 2 + A_{\mathrm{per}} \left ( x \right ). \end{math} Since~\begin{math} f \end{math} is periodic, the line
integrals from~\begin{math} a \end{math} to~\begin{math} a + R \end{math} are unchanged. We write~\begin{math} A \end{math} again for the new potential.

Let~\begin{math} \varphi \end{math} be the normalized Dirichlet ground state of energy~\begin{math} \mu \end{math} on a smooth connected
domain~\begin{math} U \end{math} satisfying
\begin{equation*}
  \left\{ d \leq S_{0} - r \right\} \subset U \Subset \left\{ d < S_{0} - r / 2 \right\}, \qquad 0 <
    r < S_{0} / 4.
\end{equation*}
For~\begin{math} \psi=\chi \varphi \end{math} cut off as in \S\ref{sec:common-reduction}, we use the
\hypertarget{magnetic-translations}{magnetic translations} of Zak~\cite{Zak},
cf.~\cite[(9.2.2)--(9.2.3)]{HSHarper}. Put
\begin{equation*}
  B \left ( X, R \right ) \coloneqq \frac{\varepsilon}{2 h} \left ( F_{0} X \right ) \cdot R, \qquad
    T_{R} u \left ( x \right ) \coloneqq \exp \left ( \mathrm{i} B \left ( R, x - a \right ) \right ) u
    \left ( x - R \right ), \qquad t_{R} \coloneqq \left \langle \psi, T_{R} \left ( P - \mu \right )
    \psi \right \rangle.
\end{equation*}
Here~$B$ is a bilinear form in two lattice or space vectors, skew-symmetric because~$F_{0}$ is. The energy
of~$\varphi$ is~$\mu,$ and~$t_{R}$ has the normalization of the matrix element~$w$
in~\eqref{eq:matrix-entry}. In
the double well at zero field the corresponding contribution to the gap
is~\begin{math} t_{j} \left ( h \right ) = -2 w_{j}. \end{math}

\begin{proposition}
For small \(h, \left \lvert \varepsilon \right \rvert\) the lowest spectral cluster is separated
from the rest of the spectrum by at least~$c h.$ On this cluster~$P$ is unitarily equivalent
up to \begin{math} \mathcal{O} \left ( \exp \left ( -\tfrac{S_{0} + c}{h} \right ) \right ) \end{math} in operator norm to the
following operator on~\(\ell^{2} \left ( \mathcal{L} \right ),\)
\begin{equation*}
  \left ( \mathcal{H} u \right )_{X} = \mu u_{X} + \sum_{R \in \mathcal{S}} \left ( t_{R} \exp \left (
    -\mathrm{i} B \left ( X, R \right ) \right ) u_{X + R} + \bar{t}_{R} \mathrm{e}^{\mathrm{i} B
    \left ( X, R \right )} u_{X - R} \right ).
\end{equation*}
Suppose \(\mathcal{S} = \left\{ R \right\}\) and the minimizing path~$\gamma$ from~$a$
to~$a + R$ is unique and nondegenerate. Denote by~\(W_{h} \left ( \varepsilon \right )\) the
diameter of the cluster. Then
\begin{equation*}
  \frac{W_{h} \left ( \tau \sqrt{h} \right )}{W_{h} \left ( 0 \right )} = \mathrm{e}^{-C_{\gamma}
    \tau^{2}} \left ( 1 + o \left ( 1 \right ) \right )
\end{equation*}
in~\eqref{eq:relative-error}, and for~\(C_{\gamma} = 0\) throughout
\begin{math} \left \lvert \tau \right \rvert \leq M \sqrt{\log \left ( 1 / s_{h} \right )}. \end{math} On
bounded~$\tau$ intervals the absolute error is
\begin{math} \mathcal{O}_{T} \left ( \tau^{2} s_{h} + \mathrm{e}^{-c / h} \right ). \end{math} For smooth data near the arc we
have~\eqref{eq:gaussian-correction} with~$W_{h}$ in place of~$\Delta_{h}.$ For analytic data
there and all small real fields
\begin{equation*}
  W_{h} \left ( \varepsilon \right ) = 4 \sqrt{h}\,b \left ( \varepsilon \right ) \exp \left (
    -\operatorname{Re} S_{\gamma} \left ( \varepsilon \right ) / h \right ) \left ( 1 + \mathcal{O} \left ( h
    \right ) \right ),
\end{equation*}
where~$S_{\gamma}$ is the critical value in Theorem~\ref{thm:main} and~$b$ is positive, even
and real analytic.

For~\(F_{0} = 0\) we also obtain the dispersion relation.
Write~\(E_{1} \left ( k, \varepsilon \right )\) for the first eigenvalue on a fundamental cell
with $u \left ( x + X \right ) = \mathrm {e}^{\mathrm {i} k \cdot X} u \left ( x \right ),$
$ X \in \mathcal{L}. $ In the periodic gauge, uniformly in~$k \in \mathbb{R}^{n}$
and~$\left\lvert \tau \right\rvert \le T,$
\begin{displaymath}
  \frac{2 \left(E_{1} \left(k,\tau \sqrt{h} \right) - \mu \left(h,\tau \sqrt{h} \right)
    \right)}{W_{h} \left(0 \right)}=-\mathrm{e}^{-C_{\gamma} \tau^{2}} \cos \left(k \cdot R -
    \frac{\tau}{\sqrt{h}} \int_{\gamma} A \cdot \mathrm{d} x \right)+\mathcal{O}_{T} \left(\left\lvert \tau
    \right\rvert s_{h}+\mathrm{e}^{-c/h} \right).
\end{displaymath}
\end{proposition}

\begin{proof}
We place one translate of the cutoff state in every well and compute the matrix of~\begin{math} P - \mu \end{math} between these
states. Step~1 treats distances and domains, and Step~2 the magnetic translations. Step~3 computes
the matrix. Step~4 shows that the span of the translates is close to a spectral subspace, and
that nothing else of the spectrum lies nearby. Step~5 deduces the unitary equivalence. Step~6 computes the
dispersion relation for~\begin{math} F_{0} = 0. \end{math} Steps~7 and~8 evaluate the width of the cluster.

\smallskip\noindent\emph{Step 1: neighbors and domains.}
The zeros of~\begin{math} V \end{math} are isolated, so~\begin{math} d_V \left(x,y \right) > 0 \end{math} for~\begin{math} x \ne y. \end{math} By continuity and
compactness modulo~$\mathcal{L},$
\begin{math} \inf_{\left \lvert x - y \right \rvert = 1} d_{V} \left ( x, y \right ) > 0. \end{math} Any path from~$x$
to~\begin{math}y\end{math} can be cut into at least~\begin{math}\left\lvert x-y \right\rvert-1\end{math} successive pieces whose endpoints have
distance one. Hence
\begin{math} d_V \left(x,y \right) \ge c \left(\left\lvert x-y \right\rvert-1 \right). \end{math}
Only finitely many lattice points therefore satisfy~\begin{math}d \left(a+R \right) \le S_0+1.\end{math}
Thus~\begin{math}\mathcal S\end{math} is finite and for some~$c > 0,$
\[
  d \left(a+R \right) \ge S_0+c,\qquad R \in \mathcal L \setminus \left(\left\{0
    \right\} \cup \mathcal S \cup \left(-\mathcal S \right) \right).
\]
Closed balls of~\begin{math} d_V \end{math} are compact by the same lower bound, so shortest arcs exist as in
Lemma~\ref{lem:geodesic}. Along a shortest arc from~$a$ the function~\begin{math} d \end{math} increases. The compact sublevel
\begin{math} \left\{d \le S_0 - r \right\} \end{math} is thus connected by such arcs, and it lies in the open
set~\begin{math} \left\{d < S_0 - r/2 \right\}. \end{math} A smooth connected domain~\begin{math} U \end{math} between the two exists: take a smooth
cutoff which is one on the sublevel and supported in the open set, a superlevel set of it at a regular value
in~\begin{math} \left(0,1 \right), \end{math} and the component containing the sublevel. The only
zero of~$V$ in~\begin{math} \overline {U} \end{math} is~$a.$

\smallskip\noindent\emph{Step 2: magnetic translations.}
The phase in~$T_{R}$ compensates for the change in vector potential under translation. Indeed
$h \nabla_x B \left(R,x-a \right)=\varepsilon F_0 R/2=\varepsilon \left(A \left(x
\right) - A \left(x-R \right) \right),$ since~$ A_{\mathrm{per}} $ is periodic.
For~$D_{\varepsilon}=-\mathrm{i} h \nabla-\varepsilon A$ this gives
\begin{equation*}
  D_{\varepsilon} T_{R} u \left ( x \right ) = \mathrm{e}^{\mathrm{i} B \left ( R, x - a \right )} \big( \left (
    -\mathrm{i} h \nabla u \right ) \left ( x - R \right ) + \left ( h \nabla_{x} B \left ( R, x - a \right ) -
    \varepsilon A \left ( x \right ) \right ) u \left ( x - R \right ) \big ) = T_{R} D_{\varepsilon} u \left ( x
    \right ).
\end{equation*}
Since~$V$ is periodic, $T_{R}$ commutes with~$P.$ By definition
\begin{equation*}
  T_{X} T_{R} u \left ( x \right ) = \mathrm{e}^{\mathrm{i} B \left ( X, x - a \right ) + \mathrm{i} B \left ( R, x - X -
    a \right )} u \left ( x - X - R \right ) = \mathrm{e}^{-\mathrm{i} B \left ( R, X \right )} T_{X + R} u \left ( x
    \right ),
\end{equation*}
and~\begin{math} -B \left ( R, X \right ) = B \left ( X, R \right ) \end{math} by skew symmetry. The
operators~$T_{X}$ are unitary. For~\(X, R \in \mathcal{L}\) we obtain
\begin{equation*}
  P T_{R} = T_{R} P, \quad T_{X} T_{R} = \mathrm{e}^{\mathrm{i} B \left ( X, R \right )} T_{X + R},
    \qquad T_{X}^{*} T_{X + R} = \exp \left ( -\mathrm{i} B \left ( X, R \right ) \right ) T_{R}.
\end{equation*}
In this
proof~\begin{math} J: \ell^{2} \left ( \mathcal{L} \right ) \to L^{2} \left ( \mathbb{R}^{n} \right ) \end{math}
denotes the map sending the unit vector at~$X$ to the
\hyperlink{magnetic-translations}{magnetic translate}~\(T_{X} \psi.\) It is not the Jacobi operator.
From the last identity,
\begin{equation*}
  \left \langle T_{X} \psi, \left ( P - \mu \right ) T_{X + R} \psi \right \rangle = \left \langle \psi, T_{X}^{*} T_{X +
    R} \left ( P - \mu \right ) \psi \right \rangle = \exp \left (
    -\mathrm{i} B \left ( X, R \right ) \right ) t_{R}.
\end{equation*}
As~\(B \left ( R, R \right ) = 0,\) we have~\(T_{-R} = T_{R}^{*},\) and since~$P$ is symmetric,
\begin{equation*}
  t_{-R} = \left \langle T_{R} \psi, \left ( P - \mu \right ) \psi \right \rangle = \left \langle \left ( P - \mu
    \right ) T_{R} \psi, \psi \right \rangle = \bar{t}_{R}.
\end{equation*}

\smallskip\noindent\emph{Step 3: the matrix of the translates.}
Fix~\(r < r' < S_{0} / 4\) and put~\begin{math} \mathfrak{r} = \exp \left ( -\tfrac{S_{0} - r'}{h} \right ). \end{math} Then
\begin{math} \mathfrak{r}^{2} h^{-N} = \mathcal{O} \left ( \exp \left ( -\tfrac{S_{0} + c}{h} \right ) \right ) \end{math} for every
fixed~$N,$ since~\begin{math} 2 \left ( S_{0} - r' \right ) > 3 S_{0} / 2. \end{math} We show
\begin{equation*}
  \left \lVert J^{*} J - I \right \rVert + \left \lVert \left ( P - \mu \right ) J \right \rVert = \mathcal{O}
    \left ( \mathfrak{r} \right ), \qquad J^{*} \left ( P - \mu \right ) J = \mathcal{H} - \mu I + \mathcal{O}
    \left ( \exp \left ( -\tfrac{S_{0} + c}{h} \right ) \right ).
\end{equation*}

Let~\begin{math} \rho_{\psi} = \left ( P - \mu \right ) \psi \end{math} be the cutoff error. As in
\S\ref{sec:common-reduction}, with~$a$ as the only well,
\begin{equation*}
  \left \lVert \rho_{\psi} \right \rVert = \mathcal{O} \left ( \mathfrak{r} \right ), \qquad \left \lVert \psi
    \right \rVert^{2} = 1 + \mathcal{O} \left ( \mathfrak{r}^{2} \right ), \qquad t_{0} = \left \langle \psi,
    \rho_{\psi} \right \rangle = h^{2} \left \lVert \varphi \nabla \chi \right \rVert^{2} = \mathcal{O} \left (
    \mathfrak{r}^{2} \right ).
\end{equation*}
The bounded set~$U$ meets only a fixed finite number~$N_{0}$ of its lattice translates. A
matrix~\(\left ( m_{X, X'} \right )\) with at most~$N_{0}$ nonzero entries in each row and column has norm at
most~\begin{math} N_{0} \sup \left \lvert m_{X, X'} \right \rvert \end{math} on~\(\ell^{2} \left ( \mathcal{L} \right ),\) by the Schur test. We
therefore only have to bound entries. The translate~$T_{R} \psi$ decays from~$a + R,$ since~\begin{math} d \left ( x - R
\right ) = d_{V} \left ( a + R, x \right ). \end{math} By the triangle inequality
\begin{math} d_{V} \left ( a, x \right ) + d_{V} \left ( x, a + R \right ) \geq d \left ( a + R \right ), \end{math}
the weighted estimate~\eqref{weighted-state}, which rests on Agmon's identity~\eqref{eq:agmon-identity}, gives for every
fixed~$\delta' > 0$ and~$R \neq 0$
\begin{equation*}
  \left \lvert \left \langle \psi, T_{R} \psi \right \rangle \right \rvert + \left \lvert \left \langle \psi, T_{R}
    \rho_{\psi} \right \rangle \right \rvert \leq C_{\delta'} \exp \left ( -\tfrac{\left ( 1 - \delta' \right ) d \left (
    a + R \right )}{h} \right ).
\end{equation*}
For small~$\delta'$ this is~\(\mathcal{O} \left ( \mathfrak{r} \right ).\) Together with the norm of~$\psi$ it
gives the bound for~\(J^{*} J - I.\) Next,
\begin{math} \left ( P - \mu \right ) J u = \sum_{X} u_{X} T_{X} \rho_{\psi}. \end{math} At each point at most~$N_{0}$ terms are nonzero, so
the Cauchy--Schwarz inequality gives
\begin{math} \left \lVert \left ( P - \mu \right ) J u \right \rVert^{2} \leq N_{0} \sum_{X} \left \lvert u_{X} \right \rvert^{2}
\left \lVert \rho_{\psi} \right \rVert^{2} = \mathcal{O} \left ( \mathfrak{r}^{2} \right ) \left \lVert u \right \rVert^{2}. \end{math}

By Step~2 the entry of~\(J^{*} \left ( P - \mu \right ) J\) at~\(\left ( X, X + R \right )\)
is~\begin{math} \mathrm{e}^{-\mathrm{i} B \left ( X, R \right )} t_{R}. \end{math} For~$R \in \mathcal{S}$ and~$-R$ in place of~$R$
these are the entries of~$\mathcal{H} - \mu I,$
since~\begin{math} \mathrm{e}^{-\mathrm{i} B \left ( X, -R \right )} t_{-R} = \mathrm{e}^{\mathrm{i} B \left ( X, R \right )} \bar{t}_{R}. \end{math}
The diagonal entries~$t_{0}$ are~\(\mathcal{O} \left ( \mathfrak{r}^{2} \right ).\) For all other~$R$ we
have~\begin{math} d \left ( a + R \right ) \geq S_{0} + c \end{math} by Step~1, and the last display with small~$\delta'$ bounds~$t_{R}$
by~\begin{math} \exp \left ( -\left ( S_{0} + c / 2 \right ) / h \right ). \end{math} This proves the second formula.

\smallskip\noindent\emph{Step 4: the spectral subspace.}
By Lemma~\ref{lem:common-spectral} for the single well domain~$U,$ there is~$c > 0$ such that the second
Dirichlet eigenvalue on~$U$ is at least~\(\mu + 2 c h.\)
Let \begin{math} \Pi \coloneqq \mathbf{1}_{\left ( -\infty, \mu + c h \right )} \left ( P \right ). \end{math}
On the range of~$1 - \Pi$ we have~\(P - \mu \geq c h.\) Applying this to~\(\left ( 1 - \Pi \right ) J u\) gives
\begin{math} c h \left \lVert \left ( 1 - \Pi \right ) J u \right \rVert \leq \left \lVert \left ( P - \mu \right ) J u
\right \rVert. \end{math} Hence, by Step~3,
\begin{equation*}
  \left \lVert \left ( 1 - \Pi \right ) J \right \rVert \leq C \mathfrak{r} / h, \qquad J^{*} \Pi J=
    J^{*} J + \mathcal{O} \left ( \mathfrak{r}^{2} / h^{2} \right ) = I + \mathcal{O} \left ( \mathfrak{r} \right ).
\end{equation*}
In particular~\begin{math} \left \lVert \Pi J u \right \rVert \geq \tfrac{1}{2} \left \lVert u \right \rVert \end{math} for small~$h,$ so
the range of~$\Pi J$ is closed. We claim
\begin{equation*}
  \operatorname{ran} \Pi J = \operatorname{ran} \Pi.
\end{equation*}
Suppose~$u = \Pi u$ is orthogonal to~$\operatorname{ran}\Pi J.$
Then~\begin{math} J^{*}u = J^{*}\Pi u = 0, \end{math} i.e.\
\begin{math} \langle T_{X}( \chi\varphi ), u\rangle = 0 \end{math} for every~$X.$ We show that the energy of such a~$u$ is too large,
unless~$u = 0.$ For this we localize near each well by the IMS formula and use the gap above the ground state on
each~$X + U.$ That argument needs orthogonality with the IMS cutoff in place of~$ \chi, $ so we
compare the two cutoffs.

\emph{(a) The partition.}
Let~\(\alpha\) be smooth with values in~$\left[0,\pi/2 \right],$ equal to~\begin{math} \pi/2 \end{math} near~$a$ and
supported in a ball in~\begin{math} U \end{math} whose lattice translates are disjoint.
With~\begin{math} \alpha_X(x)=\alpha(x-X) \end{math} set
\[
 \eta_X=\sin\alpha_X,\qquad
 \eta_{\mathrm{ext}}=\cos\Big(\sum_X\alpha_X\Big).
\]
At each point at most one~\begin{math} \alpha_{X} \end{math} is nonzero. Hence
\begin{equation*}
 \eta_{\mathrm{ext}}^{2} + \sum_{X}\eta_{X}^{2} = 1, \qquad
 |\nabla\eta_{\mathrm{ext}}|^{2} + \sum_{X}|\nabla\eta_{X}|^{2}
 \leq \|\nabla\alpha\|_{\infty}^{2}.
\end{equation*}
The error in the IMS formula of \S\ref{sec:common-reduction}
is thus at most~\begin{math} Ch^{2}\|u\|^{2}. \end{math} For~$u$ of compact support the partition is finite. The general case follows
by closing the form.

\emph{(b) Changing the cutoff.}
Both~$\eta_{0}$ and~$\chi$ equal one near~$a.$ On the support of~\(\eta_{0} - \chi\) the distance~$d$ is bounded
below, so~\eqref{weighted-state} gives~\begin{math} \|( \eta_{0} - \chi )\varphi\| \leq C\mathrm{e}^{-c'/h} \end{math} for some~\(c' > 0.\) Since
\begin{math} \eta_{X} T_{X} \varphi = T_{X} \left ( \eta_{0} \varphi \right ) \end{math}
and~\begin{math} \left \langle u, T_{X} \left ( \chi \varphi \right ) \right \rangle = 0, \end{math}
\begin{align*}
 \sum_{X}|\langle\eta_{X} u, T_{X}\varphi\rangle|^{2}
 &=\sum_{X}|\langle u, T_{X}( ( \eta_{0} - \chi )\varphi )\rangle|^{2}\\
 & \leq C\mathrm{e}^{-2c'/h}\sum_{X}\|u\|_{L^{2}( X + U )}^{2}
 \leq C'\mathrm{e}^{-2c'/h}\|u\|^{2}
\end{align*}
by bounded overlap of the sets~$X + U.$

\emph{(c) Energy near the wells.}
Since~$T_{X}$ commutes with~$P,$ it carries the Dirichlet operator on~$U$ to that on~$X + U.$ The latter
has the simple lowest eigenvalue~$\mu$ with normalized ground state~\(T_{X} \varphi,\) and its other
eigenvalues are at least~\(\mu + 2 c h.\) The function~\(f = \eta_{X} u\) lies in its form domain.
Decomposing~$f$ along~$T_{X} \varphi$ and its orthogonal complement gives
\begin{equation*}
  \mathfrak{p}_{\varepsilon} \left ( f, f \right ) \geq \mu \left \lvert \left \langle f, T_{X} \varphi \right \rangle
    \right \rvert^{2} + \left ( \mu + 2 c h \right ) \left ( \left \lVert f \right \rVert^{2} - \left \lvert
    \left \langle f, T_{X} \varphi \right \rangle \right \rvert^{2} \right ) = \left ( \mu + 2 c h \right ) \left \lVert f
    \right \rVert^{2} - 2 c h \left \lvert \left \langle f, T_{X} \varphi \right \rangle
    \right \rvert^{2}.
\end{equation*}

\emph{(d) Conclusion.}
On~$\operatorname{supp} \eta_{\mathrm{ext}}$ the potential is bounded below by a positive constant, by
periodicity, and~\(\mu = \mathcal{O} \left ( h \right ).\) Hence
\begin{math} \mathfrak{p}_{\varepsilon} \left ( \eta_{\mathrm{ext}} u, \eta_{\mathrm{ext}} u \right ) \geq \left ( \mu + 2 c h
\right ) \left \lVert \eta_{\mathrm{ext}} u \right \rVert^{2} \end{math} for small~$h.$
We add this to the estimates in (c) for all~$X,$ subtract the IMS error, and bound the sum of the scalar
products by (b). On the other hand~$u = \Pi u.$ This gives
\begin{equation*}
  \left ( \mu + 2 c h - C h^{2} \right ) \left \lVert u \right \rVert^{2} \leq \left \langle P u, u
    \right \rangle \leq \left ( \mu + c h \right ) \left \lVert u \right \rVert^{2}.
\end{equation*}
Hence~$u = 0$ for small~$h,$ which proves the claim.

\smallskip\noindent\emph{Step 5: unitary equivalence.}
By Step~4 the operator~\begin{math} G \coloneqq J^{*} \Pi J = I + \mathcal{O} \left ( \mathfrak{r} \right ) \end{math} is positive and
invertible, and~\(\mathcal{U} = \Pi J G^{-1 / 2}\) satisfies~\(\mathcal{U}^{*} \mathcal{U} = I.\) It maps
\(\ell^{2} \left ( \mathcal{L} \right )\) unitarily onto~$\operatorname{ran} \Pi.$
Put~\begin{math} M = J^{*} \Pi \left ( P - \mu \right ) J. \end{math} Then
\begin{math} \mathcal{U}^{*} \left ( P - \mu \right ) \mathcal{U} = G^{-1 / 2} M G^{-1 / 2}. \end{math}
By Step~3,~\begin{math} \left \lVert M \right \rVert = \mathcal{O} \left ( \mathfrak{r} \right ), \end{math}
so~\begin{math} G^{-1 / 2} M G^{-1 / 2} = M + \mathcal{O} \left ( \mathfrak{r}^{2} \right ). \end{math} Moreover
\begin{math} J^{*} \left ( P - \mu \right ) J - M = \left ( \left ( 1 - \Pi \right ) J \right )^{*} \left ( P - \mu \right ) J. \end{math}
Altogether
\begin{equation*}
  \mathcal{U}^{*} \left ( P - \mu \right ) \mathcal{U} = J^{*} \left ( P - \mu \right ) J + \mathcal{O} \left (
    \mathfrak{r} \left \lVert \left ( 1 - \Pi \right ) J \right \rVert + \mathfrak{r}^{2} \right ) =
    J^{*} \left ( P - \mu \right ) J + \mathcal{O} \left ( \mathfrak{r}^{2} / h \right ).
\end{equation*}
By the second formula of Step~3 the right side is~$\mathcal{H} - \mu I$ up to~\begin{math} \mathcal{O} \left ( \exp \left (
-\tfrac{S_{0} + c}{h} \right ) \right ). \end{math} This is the asserted unitary equivalence.
Since~\begin{math} \left \lvert t_{R} \right \rvert \leq \left \lVert \psi \right \rVert \left \lVert \rho_{\psi} \right \rVert, \end{math} we have
\begin{math} \left \lVert \mathcal{H} - \mu I \right \rVert = \mathcal{O} \left ( \mathfrak{r} \right ) = o \left ( h
\right ). \end{math} The cluster, i.e.\ the spectrum of~$P$ on~$\operatorname{ran} \Pi,$ lies within~\(o \left ( h \right )\)
of~$\mu,$ whereas the spectrum on~$\ker \Pi$ starts at or above~\(\mu + c h.\)

\smallskip\noindent\emph{Step 6: the dispersion relation for~\(F_{0} = 0.\)}
Now~$B = 0$ and~$T_{R}$ is translation by~$R.$ Choose a fundamental cell~$\mathcal{C}$ whose interior contains
the support of~$\alpha.$ As trial function for the fiber problem take
\begin{equation*}
 u_{k}( x ) = \sum_{X \in \mathcal{L}}\mathrm{e}^{\mathrm{i} k\cdot X}
 ( T_{X}\psi )( x ).
\end{equation*}
The sum is locally finite. Replacing~$X$ by~$X + R$ gives
\begin{math} u_{k}( x + R ) = \mathrm{e}^{\mathrm{i} k\cdot R}u_{k}( x ), \end{math} as required.

\emph{(a) Norm and energy.}
In the squared norm on~\begin{math} \mathcal C \end{math} the pair~\begin{math} ( X, X + R ) \end{math} contributes
\[
 \int_{\mathcal C} \overline{\mathrm e^{\mathrm i k \cdot X} \psi \left(x-X \right)}\,\mathrm e^{\mathrm i k
 \cdot \left(X+R \right)} \psi \left(x-X-R \right) \,\mathrm d x=\mathrm e^{\mathrm i k\cdot R}
 \int_{\mathcal C - X}\overline{\psi(y)}\,(T_R\psi)(y)\,\mathrm d y.
\]
For fixed~$R$ the cells~\begin{math} \mathcal {C} - X \end{math} tile~$\mathbb R^n$
up to null sets. All sums are finite, so we may sum over~\begin{math} X \end{math} first and obtain the whole integral
over~$\mathbb R^n.$ For the energy the
factor~\begin{math} \psi \left ( x - X - R \right ) \end{math} is replaced
by~\begin{math} \rho_\psi \left(x-X-R \right),\end{math} because~\begin{math} P \end{math} commutes with translations. Thus
\begin{equation*}
  \left \lVert u_{k} \right\rVert_{\mathcal{C}}^{2} = \sum_{R} \mathrm{e}^{\mathrm{i} k \cdot R}
    \left \langle \psi, T_{R} \psi \right \rangle = 1 + \mathcal{O} \left ( \mathfrak{r} \right ), \qquad
    \left \langle u_{k}, \left ( P - \mu \right ) u_{k} \right\rangle_{\mathcal{C}} = \sum_{R}
    \mathrm{e}^{\mathrm{i} k \cdot R} t_{R},
\end{equation*}
where~$R \in \mathcal{L}$ and the subscript denotes \(L^{2} \left ( \mathcal{C} \right ).\) By
the bounded overlap used in Step~3,
\begin{math} \left \lVert \left ( P - \mu \right ) u_{k} \right\rVert_{\mathcal{C}} = \mathcal{O} \left ( \mathfrak{r} \right ). \end{math}

\emph{(b) The second eigenvalue.}
Let~$u$ be a function in the form domain with the same quasi-periodicity, orthogonal to~$\eta_{0} \varphi$
in~\(L^{2} \left ( \mathcal{C} \right ).\) We apply the IMS formula on~$\mathcal{C}$ with~$\eta_{0}$
and~$\eta_{\mathrm{ext}}.$ This is permitted because the partition is periodic and the boundary terms on
opposite faces cancel. As \begin{math} \left \langle \eta_{0} u, \varphi \right \rangle = \left \langle u, \eta_{0}
\varphi \right \rangle = 0, \end{math} the estimates (c) and (d) of Step~4 show that the energy of~$u$ is at
least~\begin{math} \left ( \mu + 2 c h - C h^{2} \right ) \left \lVert u \right\rVert_{\mathcal{C}}^{2}. \end{math} The min--max
principle with this single constraint gives
\begin{math} E_{2} \left ( k, \varepsilon \right ) \geq \mu + c h. \end{math}

\emph{(c) The first eigenvalue.}
Let~$\widehat{Q}$ be the projection onto the orthogonal complement of the first eigenspace. By (b), as in
Step~4, we have
\begin{math} \left \lVert \widehat{Q} u_{k} \right\rVert_{\mathcal{C}} \leq C \mathfrak{r} / h. \end{math} Therefore
\begin{equation*}
  \left \langle u_{k}, \left ( P - \mu \right ) u_{k} \right\rangle_{\mathcal{C}} = \left ( E_{1} - \mu \right )
    \left ( \left \lVert u_{k} \right\rVert_{\mathcal{C}}^{2} - \big\lVert \widehat{Q} u_{k}
    \big\rVert_{\mathcal{C}}^{2} \right ) + \big\langle \widehat{Q} u_{k}, \left ( P - \mu \right ) u_{k}
    \big\rangle_{\mathcal{C}}.
\end{equation*}
The last term is~\(\mathcal{O} \left ( \mathfrak{r}^{2} / h \right ),\) and the left side
is~\(\mathcal{O} \left ( \mathfrak{r} \right ).\) The factor of~\(E_{1} - \mu\)
is~\(1 + \mathcal{O} \left ( \mathfrak{r} \right ).\) Hence first~\begin{math} E_{1} - \mu = \mathcal{O} \left ( \mathfrak{r}
\right ), \end{math} and then~\begin{math} E_{1} - \mu = \sum_{R} \mathrm e^{\mathrm i k \cdot R} t_{R} + \mathcal O \left (
\mathfrak r^{2} / h \right ). \end{math}
By Step~3 only~\begin{math} \pm \mathcal S \end{math} contributes above the exponential error. With~\begin{math} t_{-R} = \bar{t}_{R} \end{math} we obtain, uniformly in~\begin{math} k, \end{math}
\begin{equation}\label{eq:lowest-bloch-band}
  E_1 \left(k,\varepsilon \right)=\mu+2 \operatorname{Re} \sum_{R \in \mathcal S}
    \mathrm e^{\mathrm i k \cdot R} t_R+\mathcal O \left(\exp \left(-\tfrac{S_0+c}{h} \right)
    \right).
\end{equation}

\smallskip\noindent\emph{Step 7: the width of the cluster for one pair of neighbors.}
Let~\(\mathcal{S} = \left\{ R \right\}.\) The operator~$\mathcal{H}$ connects each site only
to its two neighbors along~$R.$ It therefore preserves each chain~$X + \mathbb{Z} R,$ even
for~\(F_{0} \neq 0.\) On this chain~\begin{math} B \left ( X + j R, R \right ) = B \left ( X, R \right ) \end{math}
since~\(B \left ( R, R \right ) = 0,\) so the coefficients do not depend on~$j.$ On the
exponentials~\(u_{X + j R} = \mathrm{e}^{\mathrm{i} j \vartheta}\) the operator acts as multiplication by
\begin{equation*}
  \mu + 2 \operatorname{Re} \left ( t_{R} \mathrm{e}^{\mathrm{i} \vartheta - \mathrm{i} B \left ( X, R
    \right )} \right ), \qquad 0 \leq \vartheta \leq 2 \pi,
\end{equation*}
and Fourier series in~$j$ turn it into this multiplication operator. As~$\vartheta$ varies, the phase of
the complex number in the bracket takes all values. The spectrum on every chain is therefore
\begin{math} \left [ \mu - 2 \left \lvert t_{R} \right \rvert, \mu + 2 \left \lvert t_{R} \right \rvert \right ]. \end{math}
A perturbation of norm~$\kappa'$ moves the ends of the spectrum of a self-adjoint operator by at
most~$\kappa'.$ With Step~5,
\begin{equation*}
  W_{h} \left ( \varepsilon \right ) = 4 \left \lvert t_{R} \right \rvert + \mathcal{O} \left ( \exp \left (
    -\tfrac{S_{0} + c}{h} \right ) \right ), \qquad t_{R} = w_{\gamma} + \mathcal{O} \left ( \exp \left (
    -\tfrac{S_{0} + c}{h} \right ) \right ).
\end{equation*}
Here~$w_{\gamma}$ is the current~\eqref{eq:local-flux} through a disc normal to~$\gamma$ for the
states~$\varphi$ and~\(T_{R} \varphi.\) The second formula is~\eqref{eq:matrix-entry} for the two wells~$a$
and~$a + R.$ Both have energy~$\mu,$ and~$\gamma$ is the only minimizing path, so the terms
with~$I_{ \pm }$ combine to~\(\mu \left \langle \psi, T_{R} \psi \right \rangle\) and
\begin{math} t_{R} = \left \langle \psi, \left ( P - \mu \right ) T_{R} \psi \right \rangle \end{math} is the current up to the stated
error.

Proposition~\ref{prop:magnetic-flux} may be used for this current. Its proof concerns only the two states near
the path, and here~\(\delta_{h} = 0.\) Its proof uses larger well domains, which we obtain as follows. Choose
the states on the two domains around~$a$ with positive mutual overlap and translate both
by~$T_{R}.$ The comparison following~\eqref{eq:two-level-reduction} then applies at both wells.

\smallskip\noindent\emph{Step 8: evaluation.}
\emph{(a) The dispersion relation.} Let~\(F_{0} = 0.\) Then~\begin{math} A \left ( a + R \right ) = A \left ( a \right ) = 0 \end{math}
by periodicity. The states~\(\varphi, T_{R} \varphi\) have the phase convention of \S\ref{sec:single-well}
if~$\varphi$ has it, since~$T_{R}$ is translation and carries the Gaussian at~$a$ to that at~$a + R.$
Write~\begin{math} t_{\gamma} = t_{\gamma} \left ( h \right ) > 0 \end{math} for the zero-field amplitude of~$\gamma.$
By~\eqref{eq:magnetic-flux},
\begin{equation*}
  2 \operatorname{Re} \left ( \mathrm{e}^{\mathrm{i} k \cdot R} w_{\gamma} \right ) = -t_{\gamma} \left (
    \mathrm{e}^{-C_{\gamma} \tau^{2}} \cos \left ( k \cdot R - \frac{\tau L_{\gamma}}{\sqrt{h}} \right ) + \mathcal{O}_{T}
    \left ( \left \lvert \tau \right \rvert s_{h} \right ) \right ), \qquad L_{\gamma} = \int_{\gamma} A \cdot
    \mathrm{d} x.
\end{equation*}
At zero field~\begin{math} W_{h} \left ( 0 \right ) = 4 \left \lvert t_{R} \right \rvert + \cdots = 2 t_{\gamma} \left ( 1 + \mathcal{O}
\left ( \mathrm{e}^{-c / h} \right ) \right ). \end{math}
Inserting both in~\eqref{eq:lowest-bloch-band} and dividing by~\(W_{h} \left ( 0 \right ) / 2\) gives the formula for~$E_{1}.$

\emph{(b) The ratio of the widths.} Let~$F_{0}$ be arbitrary. The modulus of~$w_{\gamma}$ does not
change if either state is multiplied by a phase or if we pass to another gauge. We choose the gauge near the arc as in
\S\ref{sec:proofs} with \begin{math} A \left ( a \right ) = A \left ( a + R \right ) = 0 \end{math} and the phases of
\S\ref{sec:single-well}. Proposition~\ref{prop:magnetic-flux} gives
\begin{equation*}
  \frac{W_{h} \left ( \tau \sqrt{h} \right )}{W_{h} \left ( 0 \right )} = \left \lvert \mathrm{e}^{-C_{\gamma}
    \tau^{2}} + e_{\gamma} \left ( \tau \right ) \right \rvert + \mathcal{O} \left ( \mathrm{e}^{-c / h} \right ),
\end{equation*}
where~$e_{\gamma}$ is the error in~\eqref{eq:magnetic-flux}. In the range
of~\eqref{eq:relative-error} the relative error is~\(o \left ( 1 \right ).\) If~\(C_{\gamma} = 0,\)
then~\begin{math} e_{\gamma} = \mathcal{O} \left ( R_{h} \right ) = o \left ( 1 \right ) \end{math} for
all~\begin{math} \left \lvert \tau \right \rvert \leq M \sqrt{\log \left ( 1 / s_{h} \right )}. \end{math} On bounded intervals the
last statement of Proposition~\ref{prop:magnetic-flux} bounds the error
by~\begin{math} \mathcal{O}_{T} \left ( \tau^{2} s_{h} + \mathrm{e}^{-c / h} \right ). \end{math}

\emph{(c) Smooth and analytic data.} For smooth data the
expansion~\eqref{eq:gaussian-correction} applies to
\begin{math} W_{h} \left ( \tau \sqrt{h} \right ) / W_{h} \left ( 0 \right ), \end{math} since its proof uses only the
modulus of the current. For analytic data insert~\eqref{eq:uniform-spectral-input}
in~\begin{math} W_{h} = 4 \left \lvert w_{\gamma} \right \rvert + \cdots. \end{math} This gives the asserted formula with
\(b = \left \lvert b_{\gamma, 0} \right \rvert\) and~\(b_{\gamma, 0}\) from~\eqref{eq:leading-flux-symbol}. For small
fields~\begin{math} \operatorname{Re} S_{\gamma} \left ( \varepsilon \right ) < S_{0} + c / 2, \end{math} so the exponential error is
relatively small. The function~\(b_{\gamma, 0}\) is holomorphic near the real interval and does not vanish there.
Hence~$b$ is positive, and it is real analytic
as~\begin{math} b \left ( \varepsilon \right )^{2} = b_{\gamma, 0} \left ( \varepsilon \right )
\overline{b_{\gamma, 0} \left ( \bar{\varepsilon} \right )}. \end{math} Complex
conjugation reverses the field, so~$b$ is even.
\end{proof}

\section{Crossings near a degenerate geodesic}\label{sec:degenerate-geodesic}
At the bifurcation the Hessian on the section loses one positive eigenvalue. We can still
integrate out the other~$n - 2$ directions as in \S\ref{sec:flux-proof}. The distribution of
the remaining coordinate at zero field will determine the crossings.

The section is organized as follows. In \S\ref{sec:current-on-section} we write the signed gap as
an integral over a transverse section, reduce this integral to the one-dimensional
integral~$F_{U}$ of~\eqref{quartic}, study the zeros of~$F_{U},$ and characterize the convergence
of the normalized gap by the zero-field distribution on the section. In \S\ref{sec:quartic-example}
we compute the coefficient~$q_{2m}$ and give examples.

Two letters have several meanings in this section. In front of a function $D$ and~$D^{2}$ denote the first and
second derivative, as in~\(D^{2}V_{\rho},\) and (D) is the Dini condition in~\eqref{DM}. From Step~2 of the proof of
Theorem~\ref{thm:smooth-quartic} to the end of that proof, $D$ with a point as its argument is the
function~\(d_{-}+d_{+}.\) The letter~$L$ always
denotes a large parameter multiplying a phase, but its value is fixed anew in each argument: it
is~\(|U|^{m / ( m - 1 )}\) for~$U \to - \infty$ in that proof, \begin{math} |\Lambda|^{2m / ( 2m - 1 )} \end{math} in the study of large zeros of~$F_{U},$
and~\(U^{m / ( m - 1 )}\) for~$U \to + \infty$ in the study of its nonreal zeros. The scales~$L_{i}$ in the proof of
Proposition~\ref{prop:logarithmic-wells} are unrelated to these.

\subsection{The flux through a transverse section}\label{sec:current-on-section}
Recall the \hyperlink{scaled-fields}{scaled parameters}~$U, \Lambda$ of
\S\ref{transition-intro}. As~$U \to + \infty$ the weight
\begin{math} \mathrm{e}^{-x^{2m} / ( 2m ) - Ux^{2} / 2} \end{math} in~\eqref{quartic} concentrates at
zero on the scale~\(U^{-1 / 2}.\) As~$U \to - \infty$ it concentrates near the two minima
\begin{math} \pm |U|^{1 / ( 2m - 2 )} \end{math} of~\begin{math} x^{2m} / ( 2m ) + Ux^{2} / 2. \end{math} To keep the phase~$\Lambda x$ of order one
in both cases, use the \hypertarget{width}{length scale}~$w$ and field variable~$\lambda$
given by~\(U^{ \pm } = \max( \pm U, 0 )\) and
\begin{equation*}
  d_{U} = \frac{\left ( 1 + U^{+} \right )^{1 / 2}}{\left ( 1 + U^{-} \right )^{1 / \left ( 2 m - 2
    \right )}}, \qquad w = \frac{\left ( h / q_{2 m} \right )^{1 / \left ( 2 m \right )}}{d_{U}}, \qquad
    \lambda = \frac{\Lambda}{d_{U}} = \frac{M_{*} \varepsilon w}{h}.
\end{equation*}
The last equality follows on inserting the definition of~$\Lambda$:
\begin{math} \Lambda / d_{U} = M_{*}\varepsilon\,h^{-1}( h / q_{2m} )^{1 / ( 2m )} / d_{U} = M_{*}\varepsilon w / h. \end{math} Thus~$w$ is
the width, measured along the section, of the region that carries the tunneling current,
and~$\lambda$ is the magnetic phase accumulated over this width. For bounded~$U$ the
number~$d_{U}$ lies between two positive constants, so that~\(w \asymp h^{1 / ( 2m )}\)
and~$\lambda \asymp \Lambda.$

\begin{proposition}\label{prop:quartic-uniform}
Assume (H1)--(H5) and \textup{(M)}. In~\eqref{law} one can take
\begin{math} K_{h} \left ( \rho \right ) = h^{o \left ( 1 \right )}, \end{math} and the error tends to zero uniformly
with every fixed number of~$\Lambda$ derivatives on compact~\(\left ( U, \Lambda \right )\) sets.

More generally, let~$h \downarrow 0$ and~$\rho \to 0$ at arbitrary rates. Uniformly for
bounded~$\lambda,$
\begin{equation}\label{tails}
  \frac{\Delta_{h}^{\mathrm{sgn}} \left ( \rho, \varepsilon \right )}{\Delta_{h}^{\mathrm{sgn}} \left (
    \rho, 0 \right )} = \frac{F_{U} \left ( d_{U} \lambda \right )}{F_{U} \left ( 0 \right )} + o \left (
    1 \right )
\end{equation}
in~$C^{k}$ for every fixed~$k.$ The limit is~\(\mathrm{e}^{-\lambda^{2} / 2}\)
as~$U \to + \infty$ and~$\cos \lambda$ as~\(U \to - \infty.\)

Along a sequence, here and in Theorem~\ref{thm:smooth-quartic} with variable~$K_{h},$ one may
replace \textup{(M)} by
\begin{equation}\label{sequence}
  \mathcal{I}(\sqrt{h},w)=o\big(1+(U^-)^{m/(m-1)}\big),\qquad
  \mathcal{I}\text{ as in~\eqref{eq:amplitude-modulus}}.
\end{equation}
\end{proposition}

We explain the meaning of the condition~\eqref{sequence}.
When~\(\eta = \nu_{\mathrm{w}} = \nu\) and~\(\sqrt{h} \leq w \leq 1,\) the minimum in the
definition~\eqref{eq:amplitude-modulus} of~$\mathcal{I}$ is~\(\nu( w\mathrm{e}^{-v} ),\)
because~$\nu$ is increasing. The substitution~\(s = w\mathrm{e}^{-v}\) gives
\begin{equation*}
 \mathcal{I}( \sqrt{h}, w ) = \int_{\sqrt{h}}^{w} \nu( s ) \,\frac{\mathrm{d} s}{s}
 = o( \log( 1 / h ) ),
\end{equation*}
since~\(\nu( s ) \to 0\) as~$s\to0.$ Thus~\eqref{sequence} holds
if~\begin{math} ( U^{-} )^{m / ( m - 1 )} \geq c \log( 1 / h ). \end{math}
As~$U \to-\infty,$ under~\eqref{sequence} the ratio in~\eqref{tails} converges
to~$\cos\lambda$ with its derivatives. The zeros of the cosine are simple, so the~$ j $th positive
crossing satisfies
\begin{math} M_* \varepsilon_j w/h=(j-\tfrac{1}{2}) \pi+o(1), \end{math} even
if more than two paths minimize.

On the section~\begin{math} \Sigma=x_*+\nu^\perp \end{math} of \S\ref{sec:second-jacobi-field} take a
nonnegative~$ R $-invariant cutoff~$\chi$ equal to one near~\(x_{*}.\) At the reference
point~$x_*,$ for~$\rho = 0,$ the gradients
of~\(d_-\) and~\begin{math} d_{+} \end{math} are~$v( 0 )$ and~\(-v( 0 ),\) hence
\begin{math} \partial_{\nu}( d_{-} - d_{+} ) = 2 |v( 0 )|. \end{math} By continuity of the gradients in~\(( x, \rho )\) we can choose the
support of~$\chi$ so small that this derivative is at least a positive constant on the support for
all small~$|\rho|.$
Consider the positive measure on~$\Sigma$ given by
\begin{equation}\label{eq:section-measure}
  \mathrm{d} \mathfrak{m}_{h} = 2 h \chi\,\partial_{\nu} \left ( d_{-} - d_{+} \right ) \,u_{-}
    u_{+}\,\mathrm{d} \sigma, \qquad N_{h} \coloneqq \int_{\Sigma} \mathrm{d} \mathfrak{m}_{h}.
\end{equation}
Here~\(u_ \pm >0\) are the zero-field ground states of the two wells.
Thus~\(\mathfrak{m}_{h} / N_{h}\) is a probability measure describing the distribution of the
zero-field current across the section. To leading order the signed gap divided by~$N_{h}$ is
the average of the magnetic phase factor against this measure. This is the content of the next
lemma. Recall that~\(\Theta = \theta_{-}-\theta_{+}\) is the difference of the two magnetic phases
in~\eqref{eq:phase-and-transport}, that~\(s_{h} = \omega( \sqrt{h} )\) is the error scale, and that~$w_{1}$ is
the interaction coefficient~\eqref{eq:local-flux} on the section~$\Sigma.$

\begin{lemma}\label{lem:current-on-section}
Suppose~\eqref{hyp:symmetry-and-regularity}--\eqref{hyp:eigenvalue-parameter} hold and
let~$w, \lambda$ be as above. As~$h \downarrow 0,$ $\rho \to 0,$ uniformly on compact sets
in~$\lambda \in \mathbb{C},$ the current \(\mathcal{J}_{h} \coloneqq - 2 w_{1}\) on the
section~$\Sigma$ satisfies
\begin{equation}\label{eq:current-on-section}
  \mathcal{J}_{h} = \int_{\Sigma} \exp \left ( -\mathrm{i} \varepsilon \Theta / h \right ) \left ( 1 +
    r_{h} \right ) \,\mathrm{d} \mathfrak{m}_{h}, \qquad \left \lvert r_{h} \right \rvert \leq C \left (
    s_{h} + h / w^{2} \right ).
\end{equation}
Here~$r_{h}$ is holomorphic in~$\lambda.$ For~$\lambda \in \mathbb{R}$
and~\(k \in \mathbb{N}_{0},\)
\begin{equation*}
  \partial_{\lambda}^{k} \left ( \Delta_{h}^{\mathrm{sgn}} - \mathcal{J}_{h} \right ) = \mathcal{O}_{k} \left (
    \exp \left ( -\tfrac{S_{\rho} + c}{h} \right ) \right ), \qquad \Delta_{h}^{\mathrm{sgn}} \left (
    \rho, 0 \right ) \sim N_{h}.
\end{equation*}
\end{lemma}
\begin{proof}
We insert the approximation~\eqref{eq:magnetic-approximation} of the two magnetic states by the
zero-field states into the surface integral~\eqref{eq:local-flux}. The phases of the two states
combine to~\(\exp( -\mathrm{i}\varepsilon\Theta / h ),\) and at the present small fields the quadratic
damping factors are close to one. Step~1 shows that the field is small on the scale~$\sqrt{h}.$ Step~2
proves the
formula for~$\mathcal{J}_{h}.$ Step~3 bounds~$N_{h}$ from below, and Step~4 compares
$\mathcal{J}_{h}$ with the signed gap.

\smallskip\noindent\emph{Step 1: the scales.} We claim that~\(\sqrt{h}\ll w\ll1.\)
Raise the definition of~$w$ to the power~$2m - 2$ if~$\rho\le0$ and to the power~$2$
if~$\rho\ge0,$ and recall that~\begin{math} U = \rho\,h^{-( 1 - 1 / m )}q_{2m}^{-1 / m}. \end{math} This gives
\begin{align*}
 \rho\le0:&\qquad w^{2m - 2} = ( h / q_{2m} )^{1 - 1 / m}( 1 + U^{-} ) \asymp h^{1 - 1 / m}+|\rho|, \\
 \rho\ge0:&\qquad w^{2} = \frac{( h / q_{2m} )^{1 / m}}{1 + U^{+}} \asymp 
 \frac{h^{1 / m}\,h^{1 - 1 / m}}{h^{1 - 1 / m} + \rho} = \frac{h}{h^{1 - 1 / m} + \rho}.
\end{align*}
For~$\rho\le0$ the first line shows~$w\to0$ and~\begin{math} w \geq c\,h^{1 / ( 2m )}\gg\sqrt{h}. \end{math}
For~\(\rho\ge0\) the second line shows~\(w^2 \leq C h^{1 / m}\to0\) and~\(w^{2} / h \rightarrow \infty.\)
Now put
\[
 z=\frac{\varepsilon}{\sqrt h}=\frac{\sqrt h\,\lambda}{M_*w},\qquad\text{so that}\qquad
 z^2=\frac{\varepsilon^2}{h}=\frac{\lambda^2}{M_*^2}\,\frac h{w^2}\longrightarrow0,
 \qquad \frac{\varepsilon}{h}M_*w=\lambda .
\]
Thus~\(|z|^{2} \leq C h/w^{2}\) for bounded~\(\lambda.\) The last identity says that the linear part of the
phase~\(\varepsilon\Theta / h\) can be of order one for displacements of order~\(w,\)
see~\eqref{eq:section-expansion}.
The phase therefore has to be kept, whereas~\(z^{2}\) is small.

\smallskip\noindent\emph{Step 2: the integral formula.} Write~\begin{math} u_{\pm,z} \end{math} for the one-well
Dirichlet ground states at field~\(\varepsilon=\sqrt h\,z,\) normalized as in
\S\ref{sec:single-well}. They are holomorphic in~$z,$ and for real~\( z \) we
have~\(\overline{u_{-,z}}=u_{-,-z}.\) We
use~\( u_{ -,-z } \) in place of the complex conjugate. This continues the
current~\eqref{eq:local-flux} holomorphically to complex~\(z.\) With~\(\varepsilon = \sqrt{h}\,z\) and the
covariant derivatives collected, \eqref{eq:local-flux} reads
\begin{equation}\label{eq:p4-current-bracket}
 w_1=-h\int_\Sigma\chi\,\nu\cdot\big[u_{-,-z}\,(h\nabla-\mathrm{i}z\sqrt h A)u_{+,z}
 -u_{+,z}\,(h\nabla+\mathrm{i}z\sqrt h A)u_{-,-z}\big]\,\mathrm d\sigma .
\end{equation}
Apply the approximation~\eqref{eq:magnetic-approximation} to~\(u_{+, z}\) with argument~$ z $ and
to~\( u_{-,-z} \) with argument~$-z.$ With~\begin{math} p_ \pm = \nabla d_ \pm \end{math} and~$z/\sqrt h=\varepsilon/h$ it gives,
uniformly on the support of~$\chi,$
\begin{align*}
 u_{+, z}&=u_{+}\mathrm{e}^{\mathrm{i}\varepsilon\theta_{+}/h}\big( \mathrm{e}^{-z^{2}q_{+}} + \mathcal{O}( s_{h} )\big ),&
 ( h\nabla - \mathrm{i}z\sqrt{h}A )u_{+, z}&=u_{+}\mathrm{e}^{\mathrm{i}\varepsilon\theta_{+}/h}\big( -p_{+}\mathrm
e^{-z^{2}q_{+}} + \mathcal{O}( s_{h} )\big ), \\
 u_{-,-z}&=u_{-}\mathrm{e}^{-\mathrm{i}\varepsilon\theta_{-}/h}\big( \mathrm{e}^{-z^{2}q_{-}} + \mathcal{O}( s_{h} )\big ),&
 ( h\nabla + \mathrm{i}z\sqrt{h}A )u_{-,-z}&=u_{-}\mathrm{e}^{-\mathrm{i}\varepsilon\theta_{-}/h}\big( -p_{-}\mathrm
e^{-z^{2}q_{-}} + \mathcal{O}( s_{h} )\big ).
\end{align*}
In the products the phases combine to~\begin{math} \exp( \mathrm{i}\varepsilon( \theta_{+}-\theta_{-} ) / h ) = \exp( -\mathrm
i\varepsilon\Theta / h ). \end{math}
Since~\begin{math} \nu\cdot( p_{-}-p_{+} ) = \partial_{\nu}( d_{-}-d_{+} ), \end{math} the normal component of the bracket
in~\eqref{eq:p4-current-bracket} equals
\begin{equation*}
 u_{-}u_{+}\,\mathrm{e}^{-\mathrm{i}\varepsilon\Theta / h}
 \Big( \partial_{\nu}( d_{-}-d_{+} )\,\mathrm{e}^{-z^{2}( q_{-}+q_{+} )} + \mathcal{O}( s_{h} )\Big ).
\end{equation*}
So far we have only used that~$z$ is bounded. The functions~$q_ \pm$ are bounded on the support
of~$\chi,$
so~\begin{math} \mathrm{e}^{-z^{2}( q_{-}+q_{+} )} = 1 + \mathcal{O}( |z|^{2} ) \end{math} for~\(|z|\le1.\) Dividing by
\begin{math} \partial_{\nu}( d_{-}-d_{+} ) \geq c>0 \end{math} we may therefore write the bracket as
\begin{equation}\label{eq:p4-rh}
 u_-u_+\,\mathrm e^{-\mathrm i\varepsilon\Theta/h}\,\partial_\nu(d_--d_+)\,(1+r_h),\qquad
 |r_h|\le C(s_h+|z|^2)\quad\text{for complex }z=\varepsilon/\sqrt h,\ |z|\le1 .
\end{equation}
This bound is uniform in~$\rho$ and does not require~$\lambda$ to be bounded. For
bounded~$\lambda$ we have~\(|z|^{2} \leq Ch / w^{2}\) by Step~1, which is the bound in the lemma.
Multiplication by~$-2$ and the definition~\eqref{eq:section-measure} of~$\mathfrak{m}_{h}$
turn~\eqref{eq:p4-current-bracket}
into~\eqref{eq:current-on-section}. The function~$r_{h}$ is holomorphic in~$\lambda,$ because it is the
quotient of the bracket, which is holomorphic in~\begin{math} z = \sqrt{h}\,\lambda / ( M_{*}w ), \end{math} by the entire function
\begin{math} u_{-}u_{+}\exp( -\mathrm{i}\varepsilon\Theta / h )\,\partial_{\nu}( d_{-}-d_{+} ) \end{math} without zeros, minus one.
At~$\lambda = 0$ the damping factor is exactly one, so that~\(|r_{h}| \leq Cs_{h}\) there.

\smallskip\noindent\emph{Step 3: a lower bound for~$N_{h}.$} We show that
\begin{equation}\label{eq:p4-lower-mass}
 \mathrm e^{S_\rho/h}N_h\ge h^{1/2+o(1)},\qquad\text{that is,}\qquad N_h\ge h^{1/2+o(1)}\,\mathrm
e^{-S_\rho/h},
\end{equation}
uniformly for small~$|\rho|.$
Put~\begin{math} x_{\rho} = \gamma_{\rho}( 0 ) \in \Sigma. \end{math} The two halves of~$\gamma_{\rho}$ are minimizing arcs from
the wells to~$x_{\rho}$ and their velocities match there. Hence~\(d_{-}+d_{+}\) has
the value~$S_{\rho}$ and zero gradient at~$x_{\rho},$ also when~$x_{\rho}$ is not a
minimum of this function on the section. The second derivatives of~$d_ \pm$ are bounded near~$x_{*},$
uniformly in~$\rho,$ so Taylor's formula gives
\[
 d_-+d_+\le S_\rho+Ch\qquad\text{on }\Sigma\cap B(x_\rho,\sqrt h).
\]
In terms of the amplitudes~\(b_{ \pm , h}\) of Lemma~\ref{lem:amplitude-estimates} we have
\begin{math} u_{-}u_{+}=h^{-n / 2}b_{-, h}b_{+, h}\,\mathrm{e}^{-( d_{-}+d_{+} ) / h}, \end{math} and~\begin{math} b_{ \pm , h} = h^{o( 1 )} \end{math}
by~\eqref{eq:logarithmic-derivative}. The ball in the~\(( n - 1 )\)-dimensional section has area of
order~\(h^{( n - 1 ) / 2}.\) Therefore
\begin{equation*}
  \mathrm{e}^{S_{\rho} / h} N_{h} \geq \mathrm{e}^{S_{\rho} / h}\,\mathfrak{m}_{h}( B( x_{\rho}, \sqrt{h} ) )
 \geq c\,h\cdot h^{-n / 2 + o( 1 )}\cdot h^{( n - 1 ) / 2} = h^{1 / 2 + o( 1 )} .
\end{equation*}

\smallskip\noindent\emph{Step 4: comparison with the signed gap.} Let~$\lambda$ be real.
We first check that~$w_{1}$ is real. The involution~$R$ maps~$\Sigma$ onto itself and preserves
the surface measure, since~$Rx_{*}=x_{*}$ and~\begin{math} R\nu=-\nu. \end{math} It exchanges the two
states, $u_{+, z} = u_{-, z}\circ R,$ because~$V_\rho,$ \begin{math} A \end{math} and the normalization in
\S\ref{sec:single-well} are invariant. By the chain rule and~\begin{math} R^{*}A=A \end{math} the covariant
normal derivative~\begin{math} \mathcal D_\nu=\partial_\nu - \mathrm i\varepsilon A\cdot\nu/h \end{math} satisfies
\begin{math} (\mathcal D_\nu u_{+,z})(x)=-(\mathcal D_\nu u_{-,z})(Rx). \end{math} With~\begin{math} \varphi=u_{-,z} \end{math} the surface integral is therefore
\begin{equation*}
 w_{1} = h^{2}\int_{\Sigma}\chi( x )\big[\,\overline{\varphi( x )}\,( \mathcal{D}_{\nu}\varphi )( Rx )
 +\varphi( Rx )\,\overline{( \mathcal{D}_{\nu}\varphi )( x )}\,\big]\,\mathrm{d}\sigma( x ).
\end{equation*}
The substitution~$x\mapsto Rx$ turns the integral of the first term into the complex conjugate of the
integral
of the second. Hence~$w_{1}$ is real and~\begin{math} \mathcal{J}_{h}=-2w_{1}=-2\operatorname{Re}w_{1}. \end{math}

For the family there is one section, so the off-diagonal entry~$w$ in the two-level
reduction~\eqref{eq:two-level-reduction} is~$w_{1},$ with~\(S = S_{\rho}.\) Thus
\begin{equation*}
 R_{h}\coloneqq\Delta_{h}^{\mathrm{sgn}} - \mathcal{J}_{h} = \mathcal{O}\big( \mathrm{e}^{-( S_{\rho} + c ) / h}\big ).
\end{equation*}
The interpolation inequality~\eqref{eq:interpolation}, applied as described there, gives the same
bound, with a smaller~$ c>0, $ for every
fixed number of derivatives in~$\varepsilon.$ Since~$\partial_{\lambda} = ( h / ( M_{*}w ) )\,\partial_{\varepsilon}$
and~\begin{math} h / w\to0, \end{math} it also holds for the derivatives in~$ \lambda. $ This is the asserted derivative estimate.

Finally let~\begin{math} \lambda = 0. \end{math} The phase in~\eqref{eq:current-on-section} is one and~\begin{math} r_h=\mathcal O(s_h), \end{math}
so~\begin{math} \mathcal J_h=N_h(1+\mathcal O(s_h)). \end{math} By the lower bound~\eqref{eq:p4-lower-mass} the
error~\begin{math} \mathcal{O}( \mathrm{e}^{-( S_{\rho} + c ) / h} ) \end{math} is at most~\begin{math} N_{h}\,h^{-1 / 2 + o( 1 )}\mathrm{e}^{-c / h} = o( N_{h} ). \end{math}
This proves \begin{math} \Delta_{h}^{\mathrm{sgn}}( \rho, 0 ) \sim N_{h}. \end{math}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smooth-quartic} and Proposition~\ref{prop:quartic-uniform}]
The assertions on shortest paths are contained in Proposition~\ref{prop:quartic-paths}. That the
lowest even and odd levels are the two lowest eigenvalues, each simple in its sector, was
shown in \S\ref{sec:common-reduction}. It remains to
evaluate the current~\eqref{eq:current-on-section}. In the
directions of~\(\mathcal{E} = \{\nu, e\}^{\perp}\) the function~\(d_{-}+d_{+}\) has a nondegenerate minimum and
the integral is Gaussian on
the scale~$\sqrt{h}.$ Along the direction~$ e $ the relevant scale is~$w\gg\sqrt {h}.$
We proceed as follows. Step~1 shows that (M) implies~\eqref{sequence}, which is all we use about the
moduli. Step~2 introduces the scaled coordinates, Step~3 reduces~\begin{math} \mathcal {J}_{h} \end{math} to an integral
over~$\mathbb R,$ and
Step~4 collects bounds for its integrand. Step~5 passes to the limit when~$ U $ is
bounded below and Step~6 when~\begin{math} U \to-\infty. \end{math} Step~7 deduces the uniform statements with derivatives,
and Step~8 treats
the crossings. The assertions on the zeros of~\begin{math} F_U \end{math} alone, and the last statement on multiple zeros
of the gap, are proved in the
paragraphs after this proof.

\smallskip\noindent\emph{Step 1: \textup{(M)} implies~\eqref{sequence}.}
In~\eqref{eq:amplitude-modulus} with~$\ell=\sqrt{h}$ substitute~\begin{math} u=\mathrm e^{-v} \end{math}:
\[
 \mathcal I(\sqrt h,w)=\int_{\sqrt h/w}^1\min\{\nu_{\mathrm w}(wu),\eta(u)\}\,\frac{\mathrm{d}u}u .
\]
For~\(u \le w\) bound the minimum by~\begin{math} \eta(u) \le \eta(w). \end{math} This part of the interval is empty
unless~\begin{math} \sqrt h/w<w, \end{math} and has logarithmic length at most~$\log^+(w^2/\sqrt h).$ For~$ u \geq w $
use~\begin{math} \nu_{\mathrm w}(wu) \le \nu_{\mathrm w}(w). \end{math} Hence
\begin{equation*}
  \mathcal{I}( \sqrt{h}, w ) \leq \eta( w ) \log^{+}( w^{2} / \sqrt{h} )
  + \int_{w}^{1} \min\{\nu_{\mathrm{w}}( w ), \eta( u )\} \,\frac{\mathrm{d} u}{u}.
\end{equation*}
Assume~\hyperref[DM]{\textup{(M)}}. Since~$w\to0,$ the last integral tends to zero. (The moduli are
constant past~$r_{0},$ and the part of the integral
beyond~$r_{0}$ is at most~\(C\nu_{\mathrm{w}}( w ).\)) For~$u \geq w$ both~$\eta( u )$
and~\(\nu_{\mathrm{w}}( w )\) are at least~\(\eta( w ),\) so the same integral is at least
\begin{math} \eta( w )\log( r_{0} / w ). \end{math} Consequently
\begin{equation*}
 \eta( w )\log( 1 / w )\longrightarrow0 .
\end{equation*}
It remains to bound the logarithm in the first term. By definition of~$w$ and~$d_{U},$
\begin{equation*}
 \frac{w^{m}}{\sqrt{h}} = \frac{q_{2m}^{-1 / 2}}{d_{U}^{\,m}} \leq C( 1 + U^{-} )^{m / ( 2m - 2 )}, \qquad
 \frac{w^{2}}{\sqrt{h}} = w^{-( m - 2 )}\,\frac{w^{m}}{\sqrt{h}},
\end{equation*}
so that
\begin{equation*}
  \log^{+}( w^{2} / \sqrt{h} ) \leq ( m - 2 ) \log( 1 / w ) + C_{m}( 1 + \log( 1 + U^{-} ) ).
\end{equation*}
Multiplying by~\(\eta( w )\to0\) we obtain
\begin{math} \mathcal{I}( \sqrt{h}, w ) = o( 1 ) + o( 1 + \log( 1 + U^{-} ) ), \end{math} which is~\begin{math} o( 1 + ( U^{-} )^{m / ( m - 1 )} ). \end{math} This
proves~\eqref{sequence}. From now on we assume only~\eqref{sequence}.

Without (M) we still have the weaker bound
\begin{math} \mathcal{I}( \sqrt{h}, w ) \leq \nu_{\mathrm{w}}( w ) \log( w / \sqrt{h} ) = o( \log( 1 / h ) ), \end{math} obtained by
taking the first entry in the minimum.

\smallskip\noindent\emph{Step 2: scaled coordinates.}
The direction~$e$ is the projection of the extra Jacobi field~\(\xi_{*}( 0 )\) onto
the section (\S\ref{sec:second-jacobi-field}). Recall from there that~\begin{math} X_{\rho}( r ) = x_{*}+re + Y( r, \rho ), \end{math}
$Y \in \mathcal{E},$ is
the point where~\(d_{-}+d_{+}\) is minimal on the slice of the section with~$e$-coordinate~$r,$ and
that~\(f( r, \rho )\) is the minimal value. Use the \hyperlink{width}{scale}~$w$ along~\begin{math} e \end{math}
and the Gaussian scale~$\sqrt h$ in the remaining directions. For~$x \in \mathbb R$
and~\begin{math} Z \in \mathcal {E} \end{math} write
\[
  X=X_\rho(w x)+\sqrt h Z=x_*+w x\,e+Y(w x,\rho)+\sqrt h Z.
\]
In the orthogonal decomposition~$\mathbb {R} e\oplus\mathcal {E}$ of~\begin{math} \nu^\perp \end{math} the derivative
of the map~\((x,Z)\mapsto X\) is block triangular: $ \partial_{x}X $ has the component~\(w|e|\)
along~\( e/|e| \) and
some component in~\(\mathcal E,\) and~\(\partial_{Z}X=\sqrt h\,I\) on~\(\mathcal {E}.\) The
component~\(w\partial_{r}Y \in \mathcal{E}\) does not enter the determinant. Thus
\begin{equation*}
  \mathrm{d} \sigma = |e|\, w\, h^{( n - 2 ) / 2}\,\mathrm{d} x\,\mathrm{d} Z, \qquad
  |e|\, w = \frac{|e|\, h^{1 / ( 2 m )}}{d_{U}\, q_{2 m}^{1 / ( 2 m )}}.
\end{equation*}

Write~\(D = d_{-}+d_{+}\) and~\begin{math} X^{0} = X_{\rho}( wx ), \end{math} so~\begin{math} D( X^{0} ) = f( wx, \rho ). \end{math} Since~$X^{0}$ minimizes
$D$ in the~$\mathcal{E}$ directions, the first order term in Taylor's formula vanishes and
\begin{equation*}
 \frac{D( X ) - f( wx, \rho )}h
 =\int_{0}^{1}( 1 - t )\,Z\cdot D''( X^{0} + t\sqrt{h} Z )Z\,\mathrm{d}t .
\end{equation*}
Here~$D''$ is the Hessian of this function~$D,$ which is continuous in the point and in~$\rho.$ For bounded~$x, Z$ the
argument~\(X^{0} + t\sqrt{h}Z\) tends to~$x_{*},$ so the Hessian
restricted to~$\mathcal{E}$ tends to~$B_{*},$ the positive Hessian at~$\rho = 0$ introduced in
\S\ref{sec:second-jacobi-field}. For the phase insert the first expansion
in~\eqref{eq:section-expansion} with~\(r=wx,\ y=\sqrt hZ\) and use~\(\varepsilon M_{*}w / h = \lambda\):
\begin{equation*}
 -\frac{\varepsilon\Theta( X )}h = \frac{\varepsilon}{h}\big( M_{*}wx + o( w|x| ) + \mathcal{O}( \sqrt{h}|Z| )\big )
 =\lambda x+|\lambda|\,o( |x| ) + \mathcal{O}\Big( |\lambda|\,\frac{\sqrt{h}}{w}\,|Z|\Big ).
\end{equation*}
As~\(\sqrt{h} / w \to 0,\) these two computations give
\begin{equation}\label{eq:scaled-section}
  \frac{d_{-} + d_{+} - f( w x, \rho )}{h} = \tfrac{1}{2} Z \cdot ( B_{*} + o( 1 ) ) Z, \qquad
  -\frac{\varepsilon \Theta}{h} = \lambda x + o( 1 )
\end{equation}
locally uniformly in~\(x, Z, \lambda.\)

We also need bounds on the whole support of~$\chi.$ If this support is small, $D''$ restricted
to~$\mathcal{E}$ is bounded below by a
positive constant on a convex neighborhood of it containing the
segments from~$X^{0}$ to~$X.$ The first quotient is then at least~\(c|Z|^{2}.\) Moreover~$ \Theta $
is Lipschitz uniformly in~$ \rho $
and vanishes at~\(X_{\rho}\lparen 0 \rparen \) by oddness, so~\begin{math}|\Theta( X )| \leq C( w|x|+\sqrt{h}|Z| ).\end{math}
With~\begin{math} |\varepsilon|/h=|\lambda|/( M_{*}w ) \end{math} the second quotient
is~\begin{math} \mathcal O(|x|+|Z|) \end{math} for bounded complex~\begin{math} \lambda. \end{math}

\smallskip\noindent\emph{Step 3: reduction to one dimension.}
Write~\(\beta_{h} \coloneqq b_{-, h} b_{+, h}\) for the product of the two amplitudes and set
\begin{equation}\label{eq:quartic-prefactor}
  K_h( \rho ) \coloneqq \frac{4 ( 2 \pi )^{( n - 2 ) / 2} |e|\,|v( 0 )|}{q_{2 m}^{1 / ( 2 m )} \sqrt{\det
B_*}}\,\beta_h( x_\rho ).
\end{equation}
This is positive. Choose~\begin{math} a>0 \end{math} small and~$\chi$ supported in~\(|r|<a,\) where~\begin{math} r \end{math} is the coordinate
along~\begin{math} e. \end{math} For~\begin{math} |w x| < a \end{math} put
\[
 g_{h}( x ) \coloneqq \frac {f( w x, \rho ) - S_{\rho}}{h}, \qquad
 B_{h}( x ) \coloneqq \frac {\beta_{h}( X_{\rho}( w x ) )}{\beta_{h}( x_{\rho} )} .
\]
Thus~\begin{math} g_{h} \end{math} measures the excess action in units of~\(h\) and~$B_h$ is the amplitude ratio along the
curve of section minima. By definition,
\begin{equation*}
 \mathrm d\mathfrak m_h=2h\chi a_\nu\,h^{-n/2}\beta_h\mathrm e^{-D/h}\,\mathrm d\sigma,\qquad
 a_\nu \coloneqq \partial_\nu(d_- - d_+).
\end{equation*}
Insert this and the formula for~$\mathrm d\sigma$ into~\eqref{eq:current-on-section}. The powers
of~\(h\) combine
to~$h^{1 - n / 2} h^{\lparen n - 2 \rparen / 2} = 1,$ and~$D(X)=S_{\rho}+hg_{h}(x)+(D(X) - D(X^{0})).$ We obtain
\begin{equation}\label{eq:one-dimensional-integral}
  \frac{d_{U} \exp( S_{\rho} / h )\, \mathcal{J}_{h}}{h^{1 / ( 2 m )} K_{h}( \rho )} = \int_{|w x| < a}
\mathrm{e}^{-g_{h}( x )} B_{h}( x ) A_{h}( x, \lambda ) \,\mathrm{d} x,
\end{equation}
where~$A_{h}$ is the integral over~$Z$ divided by the Gaussian mass
\begin{math} ( 2\pi )^{( n - 2 ) / 2} / \sqrt{\det B_{*}} = \int_{\mathcal{E}}\mathrm{e}^{-Z\cdot B_{*}Z / 2}\,\mathrm{d}Z \end{math}:
\begin{equation*}
  \begin{split}
    A_{h}(x, \lambda) = {} & \frac{\sqrt{\det B_{*}}}{(2 \pi)^{(n - 2)/2}} \int_{\mathcal{E}}
\mathrm{e}^{-(D(X) - D(X^{0}))/h - \mathrm{i} \varepsilon \Theta(X)/h} \\
    & \quad {} \times \chi(X)\, \frac{a_{\nu}(X)}{2 |v(0)|}\, \frac{\beta_{h}(X)}{\beta_{h}(X^{0})}\,
      (1 + r_{h}(X, \lambda)) \,\mathrm{d} Z.
  \end{split}
\end{equation*}
We extend the integrand by zero outside the support of~$\chi.$ The factor~\(4|v( 0 )|\)
in~\eqref{eq:quartic-prefactor} is the product of the factor two in the
measure and the normalization~\(2|v( 0 )|\) of~$a_{\nu}.$ For~$n = 2$ the integral is
evaluation at~$Z = 0,$ with~\(\det B_{*} = 1.\)

\smallskip\noindent\emph{Step 4: bounds for the three factors.}
\emph{The factor~$A_{h}.$} By the gradient bound~\begin{math} \sqrt{h}\,|\nabla\log b_{ \pm , h}| \leq Cs_{h} \end{math}
in~\eqref{eq:logarithmic-derivative}, integrated over the segment of
length~$\sqrt{h}|Z|$ from~$X^{0}$ to~$X,$
\begin{equation*}
 |\log( \beta_{h}( X ) / \beta_{h}( X^{0} ) )| \leq C s_{h} |Z|.
\end{equation*}
With the bounds on the support of~$\chi$ from Step~2, the integrand of~$A_{h}$ is at most
\begin{equation*}
 C\exp( -c|Z|^{2} + C|Z| + C|x| ),
\end{equation*}
whose integral over~$Z$ is at most~\(C\mathrm{e}^{C|x|}.\) Pointwise, by~\eqref{eq:scaled-section}, the
exponential converges to~\begin{math} \mathrm{e}^{-Z\cdot B_{*}Z / 2 + \mathrm{i}\lambda x}, \end{math} and the four remaining
factors converge to one. By dominated convergence
\begin{equation}\label{eq:p4-A}
 |A_h(x,\lambda)|\le C\mathrm e^{C|x|},\qquad A_h(x,\lambda)=\mathrm e^{\mathrm i\lambda x}+o(1)
 \quad\text{on compact sets of }(x,\lambda),\ \lambda\in\mathbb C .
\end{equation}

\emph{The factor~$B_{h}.$} The points~\(X_{\rho}( wx )\) and~\(x_{\rho} = X_{\rho}( 0 )\) have distance at most~\(Cw|x|.\)
The last statement of Lemma~\ref{lem:amplitude-estimates}, with~\(1 + C|x|\) in place of its~$z,$ gives
the first of the two bounds
\begin{equation}\label{eq:p4-B}
  |\log B_{h}( x )| \leq C\big( \mathcal{I}( \sqrt{h}, w ) + 1 + \log( 1 + |x| )\big ), \qquad
  \log B_{h}( x ) = o\big( 1 + ( U^{-} )^{m / ( m - 1 )}\big ),
\end{equation}
the second being locally uniform in~$x.$ To prove the second, let~$|x|$ be bounded and
choose~$A\ge1$ with~\(Cw|x| \leq Aw.\) By~\eqref{eq:amplitude-ratio} with~$Aw$ instead of~$w,$
\begin{math} |\log B_{h}( x )| \leq C\mathcal{I}( \sqrt{h}, Aw ) + o( 1 ). \end{math} In the
integral~\(\mathcal{I}( \sqrt{h}, Aw )\) the variable~$v$ runs up to~\begin{math} \log^{+}( Aw / \sqrt{h} ) = \log( w / \sqrt
h ) + \log A. \end{math}
On~\(0 \leq v \leq \log( w / \sqrt{h} )\) use~\begin{math} \nu_{\mathrm{w}}( Aw\mathrm{e}^{-v} ) \leq A\nu_{\mathrm{w}}( w\mathrm
e^{-v} ), \end{math} which holds since a concave modulus vanishing at
zero satisfies~\begin{math} \nu_{\mathrm{w}}( As ) \leq A\nu_{\mathrm{w}}( s ). \end{math} On the remaining interval of length~$\log A$
bound the integrand by~\(\nu_{\mathrm{w}}( Aw ).\) Thus
\begin{equation*}
 \mathcal{I}( \sqrt{h}, A w ) \leq A\, \mathcal{I}( \sqrt{h}, w ) + \nu_{\mathrm{w}}( A w ) \log A ,
\end{equation*}
and~\eqref{sequence} gives the second bound in~\eqref{eq:p4-B}.

\emph{The factor~\(\mathrm{e}^{-g_{h}}.\)}
Put~\begin{math} P_{U}( x ) = ( x / d_{U} )^{2 m} / ( 2 m ) + U ( x / d_{U} )^{2} / 2. \end{math}
The definitions of~$w$ and~$U$ give
\begin{equation*}
 \frac{q_{2m}w^{2m}}h = d_{U}^{-2m}, \qquad \frac{\rho
w^{2}}h = \frac{\rho}{h^{1 - 1 / m}q_{2m}^{1 / m}}\,d_{U}^{-2} = \frac U{d_{U}^{2}}.
\end{equation*}
Hence the second expansion in~\eqref{eq:section-expansion}, with~\(r=wx,\) becomes after division by~\(h\)
\begin{equation}\label{eq:p4-g}
  g_h(x)=P_U(x)+o\big((x/d_U)^{2 m}+|U| (x/d_U)^2\big) \qquad ((w x,\rho) \to (0,0)).
\end{equation}
In other words, for each~\begin{math} \delta>0 \end{math} the error is at most~$\delta((x/d_U)^{2m}+|U|(x/d_U)^2)$
for~\begin{math} |wx|<a, \end{math} provided~\(a\)
and~$ |\rho| $ are small enough. We fix~\begin{math} a \end{math} such that this holds with a small constant~$\delta$
depending only on~$m.$ On compact
$x$-sets~$wx\to0,$ and there the error is~\(o\lparen \cdot\rparen\) as~\(h\to0.\)

To prove the uniform statements it suffices to consider sequences~$h\to0,$ $\rho\to0,$ and
bounded~$\lambda \in \mathbb C$ along which either~$U \ge-C$ or~\begin{math} U \rightarrow-\infty, \end{math} since every sequence
has a subsequence of one of
these types.

\smallskip\noindent\emph{Step 5: $U$ bounded below.}
We first find a common integrable bound. If~\begin{math} -C \le U\le1, \end{math} then~\(d_U\asymp1,\) and the term of
degree~\(2m\) dominates the quadratic one for large~$|x|.$ If~$U \geq 1,$
then~\(d_{U}^{2} = 1 + U\) and the quadratic coefficient~\(U / ( 2 d_{U}^{2} )\) of~$P_{U}$ is at
least~$1 / 4,$ while both terms of~$P_{U}$ are nonnegative. By~\eqref{eq:p4-g} with small~$\delta,$
in either case both~$g_{h}$ and~$P_{U}$
are bounded below by~\(c x^{2} - C\) on~\(|w x| < a.\) They are also bounded on~\([-1, 1].\)
By~\eqref{sequence} the numbers~\(\mathcal{I}( \sqrt{h}, w )\) are bounded here, since~$U^{-}$ is bounded. The
first bound in~\eqref{eq:p4-B} then gives a polynomial bound for~$B_{h}.$ We record, for small~\(h,|\rho|\) and
under (M) or along a sequence satisfying~\eqref{sequence},
\begin{equation}\label{eq:p4-weight}
 g_h(x)\ge cx^2-C,\qquad C^{-1}(1+|x|)^{-C}\le B_h(x)\le C(1+|x|)^C,\qquad |wx|<a,\ U\ge-C_0,
\end{equation}
where~\(c, C>0\) depend on~$C_{0}$ but not on~$h, \rho.$ (For~$U \to - \infty$ these bounds are not
uniform, and Step~6 replaces them.) With~\eqref{eq:p4-A} the
integrand in~\eqref{eq:one-dimensional-integral} is bounded by
\begin{equation*}
 C( 1+|x| )^{C}\mathrm{e}^{-cx^{2} + C|x|},
\end{equation*}
and so is~\begin{math} \mathrm{e}^{-P_{U}( x ) + \mathrm{i}\lambda x}. \end{math}

Next we compare the integrands pointwise. The coefficients~\(d_{U}^{-2m}\) and~\(|U|d_{U}^{-2}\) are
bounded, so~\(g_{h} - P_{U}\to0\) locally uniformly by~\eqref{eq:p4-g}.
Also~\(B_{h}\to1\) by the second bound in~\eqref{eq:p4-B} and~\(A_{h} - \mathrm{e}^{\mathrm{i}\lambda x}\to0\)
by~\eqref{eq:p4-A}. Since~\(a / w \to \infty,\) dominated convergence allows
us to replace~\begin{math} ( g_{h}, B_{h}, A_{h} ) \end{math} by~\begin{math} ( P_{U}, 1, \mathrm{e}^{\mathrm{i} \lambda x} ) \end{math}
in~\eqref{eq:one-dimensional-integral} and to extend the integral to~$\mathbb{R}$ at a
cost~\(o( 1 ).\) Substituting~\(x = d_{U} t\) gives
\begin{equation*}
 \int_{\mathbb{R}} \mathrm{e}^{-P_{U}( x ) + \mathrm{i} \lambda x}\,\mathrm{d} x
 =d_{U}\int_{\mathbb{R}}\mathrm{e}^{-t^{2m} / ( 2m ) - Ut^{2} / 2}\,\mathrm{e}^{\mathrm{i}d_{U}\lambda t}\,\mathrm{d}t
 = d_{U} F_{U}( d_{U} \lambda ),
\end{equation*}
since the sine term is odd. Hence the left side of~\eqref{eq:one-dimensional-integral}
equals~\begin{math} d_{U}F_{U}( d_{U}\lambda ) + o( 1 ). \end{math}

For real~$\lambda$ we now replace~$\mathcal{J}_{h}$ by~\(\Delta_{h}^{\mathrm{sgn}}.\) By
Lemma~\ref{lem:current-on-section} the difference
is~\begin{math} \mathcal{O}( \mathrm{e}^{-( S_{\rho} + c ) / h} ). \end{math} Moreover~\(K_{h} = h^{o( 1 )}\)
by~\eqref{eq:logarithmic-derivative} and~$d_{U}$ is at most a power of~$1 / h,$ so after multiplication
by~\begin{math} d_{U}\mathrm{e}^{S_{\rho} / h} / ( h^{1 / ( 2m )}K_{h} ) \end{math} the error is~\(\mathcal{O}( \mathrm{e}^{-c'/h} ).\) Consequently
\begin{equation*}
  \frac{\exp( S_{\rho} / h )\, \Delta_{h}^{\mathrm{sgn}}}{h^{1 / ( 2 m )} K_{h}( \rho )} = F_{U}( d_{U} \lambda ) +
d_{U}^{-1} o( 1 ), \qquad U \geq - C.
\end{equation*}
For bounded~$U$ we have~\(d_{U}\lambda = \Lambda\) and~\(d_{U}\asymp1.\) This is~\eqref{law} with the
prefactor~\eqref{eq:quartic-prefactor}.

Assume \hyperref[DM]{\textup{(D)}}. Then (M) holds, and by Lemma~\ref{lem:amplitude-estimates}
the amplitudes~\(b_{ \pm , h}( x_{\rho} )\) differ by~\(o( 1 ),\) uniformly in~$\rho,$ from the limits given
by~\eqref{fr:eq:dini-limit-weight} at parameter~$\rho.$ In that formula the integrand converges
as~$\rho\to0$ for each~$t$ and is
bounded by~\(C\eta( C\mathrm{e}^{-ct} ),\) which is integrable by (D). Hence the limits at~$\rho$ tend to those
at~$\rho = 0,$ and~\(K_{h}( \rho ) \to K>0,\) where~$K$ is~\eqref{eq:quartic-prefactor}
with~\(\beta_{h}( x_{\rho} )\) replaced by the product of the two
limits at~$\rho = 0,$ \(x = x_{*}.\) We may therefore replace~\(K_{h}( \rho )\) by~$K$ in~\eqref{law}.

To obtain~\eqref{tails}, divide by the value at~\begin{math} \lambda = 0. \end{math} For~$|x|\le1$ we have~\(P_{U}( x ) \leq C,\) so
\begin{equation*}
 d_{U}F_{U}( 0 ) = \int_{\mathbb{R}}\mathrm{e}^{-P_{U}( x )}\,\mathrm{d}x \geq c>0 ,
\end{equation*}
and~\begin{math} |d_{ U }F_{ U }( d_{ U }\lambda )| \leq C \end{math} for bounded~$\lambda$ by the lower bound on~$P_{ U }.$ The quotient
of~\begin{math} d_{U}F_{U}( d_{U}\lambda ) + o( 1 ) \end{math}
by~\begin{math} d_{ U }F_{ U }( 0 ) + o( 1 ) \end{math} is thus~\begin{math} F_{U}( d_{U}\lambda ) / F_{U}( 0 ) + o( 1 ), \end{math}
which is~\eqref{tails}. If~\begin{math} U \rightarrow+\infty, \end{math} then~\(P_U(x) \to x^2/2\) for each~\(x,\)
since~\begin{math} d_U^2=1+U \to \infty. \end{math} By dominated convergence
\begin{equation*}
 \frac{F_{U}( d_{U}\lambda )}{F_{U}( 0 )}\longrightarrow
 \frac{\int_{\mathbb{R}}\mathrm{e}^{-x^{2} / 2 + \mathrm{i}\lambda x}\,\mathrm{d}x}{\int_{\mathbb{R}}\mathrm
e^{-x^{2} / 2}\,\mathrm{d}x} = \mathrm{e}^{-\lambda^{2} / 2}.
\end{equation*}

\smallskip\noindent\emph{Step 6: \(U \rightarrow - \infty.\)}
Put~\(L=|U|^{m/(m-1)} \to \infty.\) Here~\begin{math} d_{U} = ( 1+|U| )^{-1 / ( 2m - 2 )}, \end{math} so
\begin{equation*}
 d_{U}^{-2m} = ( 1+|U| )^{m / ( m - 1 )} \sim L, \qquad |U|\,d_{U}^{-2}=|U|( 1+|U| )^{1 / ( m - 1 )} \sim L .
\end{equation*}
Both terms of~$P_{U}$ are thus of size~$L.$ We show that the weight concentrates near the two
points~\begin{math} x = \pm1 \end{math} with equal masses. Define
\begin{equation*}
 W_{ h }( x ) = \frac{g_{ h }( x ) - \log B_{ h }( x )}L + \frac{m - 1}{2m}, \qquad
 W( x ) = \frac{x^{2 m}}{2 m} - \frac{x^{ 2 }}{2} + \frac{m - 1}{2 m}.
\end{equation*}
By~\eqref{eq:p4-g} the error in~$g_{ h }$ is~$o( L )$ on compact sets, and~\(\log B_{h} = o( L )\) there
by~\eqref{eq:p4-B}. Hence~\(W_h \to W\) locally uniformly.
The function~\(W\) is nonnegative. It vanishes only at~$\pm1,$ where~\begin{math} W''(\pm1)=2m-2>0. \end{math} For
large~$|x|$ in the domain~$|wx|<a$ we have, by~\eqref{eq:p4-g}
with small~\(\delta,\) \begin{math} g_{h}(x) \geq L(c|x|^{2m} - Cx^{2}),\end{math} whereas~\begin{math} |\log B_{h}( x )| \leq o( L ) + C + C\log( 1+|x| ) \end{math}
by~\eqref{eq:p4-B} and~\eqref{sequence}. Therefore~\begin{math}W_{h}( x ) \geq c|x|^{2m}\end{math} for~$|x| \geq C,$ with a
smaller~$c>0.$

Let~$\delta>0$ be small and fixed. We claim
\begin{displaymath}
  \frac{\int_{W > \delta} \mathrm{e}^{-L W_{h} + C|x|}\,\mathrm{d} x}{\int_{W < \delta / 4}
\mathrm{e}^{-L W_{h}}\,\mathrm{d} x} = \mathcal{O}_{\delta}( \mathrm{e}^{-\delta L / 2} ).
\end{displaymath}
Choose~\(R_{1}\ge2\) so large that~\begin{math} W_{h} \geq c|x|^{2m}\ge2\delta \end{math} for~\(|x| \geq R_{1},\) and then~$ h $ so small
that~\(|W_h - W|<\delta/8\) on~\(|x| \le R_1.\)
On~\(\{W>\delta,\ |x|\le R_1\}\) we have~\(W_h\ge7\delta / 8,\) so this part of the numerator is at
most~\begin{math} C_{\delta}\mathrm {e}^{-7\delta L / 8}. \end{math}
For~\(|x| \ge R_{1}\) write~\begin{math} \mathrm{e}^{-LW_{h}} \leq \mathrm{e}^{-\delta L}\mathrm{e}^{-cL|x|^{2m} / 2}, \end{math} which
contributes at most~$C\mathrm {e}^{-\delta L}.$ On~\(\{W<\delta / 4\}\) we
have~\(W_{h}\le3\delta / 8,\) so the denominator is at least~\begin{math} c_{\delta}\mathrm{e}^{-3\delta L / 8}. \end{math}
Since~\begin{math} 7/8-3/8=1/2, \end{math} the claim follows.

Because the two minima of~$W$ are nondegenerate, \(W( x ) \leq \delta\) implies~\(|x - \operatorname{sgn}
x| \leq C_{m} \sqrt{\delta}.\) There
\begin{equation*}
 A_{h}( x, \lambda ) = \mathrm{e}^{\mathrm{i}\lambda x} + o( 1 ) = \mathrm{e}^{ \pm \mathrm{i}\lambda} + \mathcal
O( \sqrt\delta ) + o( 1 ), \qquad \pm x>0 .
\end{equation*}
The weight~\(\mathrm{e}^{-g_{h}}B_{h}\) is even. Indeed~\(f( \cdot, \rho )\) is even, reflection exchanges the
two states, so that~\(\beta_{h}\circ R = \beta_{h},\) and~\begin{math} RX_{\rho}( wx ) = X_{\rho}( -wx ). \end{math} Hence
the two components of~$\{W \leq \delta\}$ near~$1$ and~$-1$ have equal mass. As~\(\mathrm
e^{-g_{h}}B_{h}\) is a constant multiple of~\(\mathrm{e}^{-LW_{h}},\) the claim and
the bound~\begin{math} |A_{h}| \leq C\mathrm{e}^{C|x|} \end{math} show that the set~$\{W>\delta\}$ contributes~$o( 1 )$ to the
following quotient, and
\begin{equation*}
  \frac{\int \mathrm{e}^{-g_{h}} B_{h} A_{h}\, \mathrm{d} x}{\int \mathrm{e}^{-g_{h}}
    B_{h}\, \mathrm{d} x} = \tfrac{1}{2} ( \mathrm{e}^{\mathrm{i} \lambda}+
    \mathrm{e}^{-\mathrm{i} \lambda} ) + \mathcal{O}( \sqrt{\delta} ) + o( 1 ).
\end{equation*}
Both integrals run over~\(|w x| < a.\) Let~$h\to0$ first and then
$\delta\to0.$ The quotient tends to~$\cos\lambda,$ and at zero field it tends to
one. Dividing these two statements we may replace the denominator by the
zero-field integral in~\eqref{eq:one-dimensional-integral}, so
\begin{equation*}
 \mathcal{J}_{h}( \lambda ) / \mathcal{J}_{h}( 0 )\longrightarrow\cos\lambda
\end{equation*}
uniformly on compact subsets of~$\mathbb{C}.$ The argument applies without change
to~\begin{math} ( P_{U}, 1, \mathrm{e}^{\mathrm{i} \lambda x} ) \end{math} in place of
\begin{math} ( g_{h}, B_{h}, A_{h} ) \end{math} and integration over~$\mathbb{R}.$ It
gives~\begin{math} F_{U}( d_{U}\lambda ) / F_{U}( 0 ) \to \cos\lambda, \end{math} again uniformly on compact subsets of~$\mathbb{C}.$

\emph{Exponential moments of the section measure.} We record a consequence of Steps~5 and~6 for later
use. For each~$\kappa\ge0$ there is~\begin{math} C_{\kappa} \end{math} such that, under (M) or along a sequence satisfying~\eqref{sequence}, for
small~$h,|\rho|$ and without restriction on~\begin{math} U, \end{math}
\begin{equation}\label{eq:p4-moments}
 \int_\Sigma\mathrm e^{\kappa|X-x_\rho|/w}\,\mathrm d\mathfrak m_h(X) \le C_\kappa N_h .
\end{equation}
Indeed~\begin{math} |X-x_{\rho}|/w \leq C(|x|+|Z|) \end{math} since~\begin{math} \sqrt h \le w. \end{math} Write both sides in the
coordinates~$( x, Z )$ as in Step~3, without the phase and without~\(r_h.\) As in Step~4 the integral
over~\(Z\) with the additional factor~$\mathrm e^{C\kappa|Z|}$ is at most~$C_\kappa,$ and without
it the integral tends
to one locally uniformly in~$x.$ It therefore suffices to show
\[
 \int_{|wx|<a}\mathrm e^{-g_h(x)}B_h(x)\,\mathrm e^{C\kappa|x|}\,\mathrm{d}x \le 
C_\kappa\int_{|x|\le2}\mathrm e^{-g_h(x)}B_h(x)\,\mathrm{d}x .
\]
If~\(U\) is bounded below, the left side is bounded by~\eqref{eq:p4-weight}. The right integral is
bounded below, since~\(g_h\) is bounded on~\begin{math} [-1,1] \end{math} and~\begin{math} B_h \ge c \end{math} there. If~\(U \rightarrow-\infty,\) the
claim of Step~6, with~\begin{math} C\kappa \end{math} as the constant in the exponent, bounds the part of the left
integral over~\begin{math} \{W>\delta\} \end{math} by the integral over~\begin{math} \{W<\delta / 4\}, \end{math} which lies in~\begin{math} |x|\le2 \end{math} for
small~$\delta.$ On~$\{W \le \delta\}$ we have~\begin{math} |x|\le2 \end{math} and the additional factor is at
most~$\mathrm e^{2C\kappa}.$

\smallskip\noindent\emph{Step 7: derivatives.}
Steps~5 and~6 show that in both cases
\[
 \frac{\mathcal J_h(\lambda)}{\mathcal J_h(0)} - \frac{F_U(d_U\lambda)}{F_U(0)}\longrightarrow0
\]
uniformly on compact subsets of the complex \begin{math} \lambda \end{math}-plane. The left side is holomorphic
in~\begin{math} \lambda. \end{math} By Cauchy's formula for
derivatives on circles of radius one, all its derivatives of fixed order tend to zero uniformly on
compact sets. The same argument applies to the
difference of~\eqref{eq:one-dimensional-integral} and~$d_{U}F_U(d_U\lambda)$ in Step~5. For
real~$\lambda,$ Lemma~\ref{lem:current-on-section}
and the lower bound~\eqref{eq:p4-lower-mass} show that
\begin{math} \partial_{\lambda}^{k}( \Delta_{h}^{\mathrm{sgn}} - \mathcal{J}_{h} ) / N_{h} = \mathcal{O}_{k}( \mathrm{e}^{-c'/h} ), \end{math}
and~\begin{math} \mathcal{J}_{h}( 0 ) \sim N_{h} \sim \Delta_{h}^{\mathrm{sgn}}( \rho, 0 ). \end{math}
This proves~\eqref{tails} in~$C^{k}$ and~\eqref{law} with every fixed number of~$\Lambda$
derivatives, and completes the proof of Proposition~\ref{prop:quartic-uniform}.

\smallskip\noindent\emph{Step 8: the crossings.}
We use two facts about~$F_{U}$ proved after this proof: it has infinitely many simple positive zeros,
and its zeros depend on~$U$ as described there.
Divide~\eqref{law} by its prefactor. The normalized gap, which has the same zeros
as\nobreakspace \begin{math} \Delta_{h}^{\mathrm {sgn}}, \end{math} is\nobreakspace \begin{math} F_{U}+e_{h}, \end{math} where~\begin{math} e_h=o(1) \end{math}
in\nobreakspace $C^{ 1 }$ on compact \(\Lambda\)-intervals by Step~7.

\emph{Near a simple zero.} Let\nobreakspace $a>0$ now denote a simple zero of\nobreakspace \begin{math} F_U, \end{math} not the radius of Step~3.
Choose an interval\nobreakspace \ensuremath{\mathcal N} around\nobreakspace \begin{math} a \end{math} on
which\nobreakspace $|F_U'| \ge c > 0.$ For small\nobreakspace \(h\) the derivative of\nobreakspace \(F_U+e_h\) has no zero on~$\mathcal
N,$ so\nobreakspace $F_{U} + e_{h}$ is strictly monotone there. At the endpoints~\begin{math} F_U \end{math} has opposite nonzero signs,
and\nobreakspace $F_U+e_h$ has the same signs for small\nobreakspace \begin{math} h. \end{math}
Its unique zero\nobreakspace \(a_h \in \mathcal N\) is therefore simple, and the mean value theorem gives
\[ 
  c |a_h - a| \le |F_U(a_h)|=|e_h(a_h)| \le \|e_h\|_\infty\longrightarrow0.
 \]

\emph{The first\nobreakspace $j$ crossings.} Suppose the first~\(j\) positive zeros of\nobreakspace $F_{U}$ are simple. Remove
from the interval\nobreakspace \begin{math} [0,\Lambda_j(U)] \end{math} small intervals\nobreakspace \begin{math} \mathcal {N} \end{math} as above around these
zeros. On the remaining compact set\nobreakspace $|F_U|$ is bounded below by a positive constant,
since\nobreakspace \begin{math} F_U( 0 ) >0, \end{math} so the normalized gap has no zero there. Hence its
first\nobreakspace \(j\) positive zeros are the\nobreakspace \begin{math} a_h \end{math} just found. Rewriting\nobreakspace $ \Lambda $ in terms
of~$\varepsilon$ gives~\eqref{first} and the simplicity of the crossings. By the implicit function
theorem the first\nobreakspace $j$
zeros stay simple and depend continuously on\nobreakspace \(U\) near a given such value, with common\nobreakspace \begin{math} \mathcal{N} \end{math}
and~$c.$ The convergence is therefore locally uniform in\nobreakspace \begin{math}U,\end{math} and uniform on
compact sets of such\nobreakspace \(U\) by a finite cover.

\emph{The scale of\nobreakspace \begin{math}\varepsilon_j\end{math} for bounded~\begin{math} U. \end{math}} Now let~$U_{0}$ be arbitrary, possibly a value
where\nobreakspace \begin{math} F_{U_{0}} \end{math} has a multiple zero. Choose any\nobreakspace $ j $ simple positive
zeros of\nobreakspace \begin{math} F_{U_0}. \end{math} For~\(U\) near\nobreakspace $U_0$ and small~$ h $ the normalized gap has a zero near each of
them, so its\nobreakspace \begin{math} j \end{math}th positive zero satisfies\nobreakspace \begin{math}\Lambda \le C.\end{math}
Conversely\nobreakspace \(F_{U_{0}}(0)>0,\) so the normalized gap is positive on some interval\nobreakspace $[0,c]$ with\nobreakspace \begin{math} c>0, \end{math}
and all positive zeros satisfy~\begin{math} \Lambda \ge c. \end{math} A finite cover of
the bounded range of~\(U\) by such neighborhoods gives\nobreakspace \begin{math} \varepsilon_j(h) \asymp h^{1-1/(2 m)}. \end{math}
For the numbering of the crossings in increasing order to make sense, their number on compact intervals
must be finite. Near a zero of\nobreakspace \(F_{U_{0}}\) of order\nobreakspace $ k $ the~$k$th derivative does not vanish. By
Step~7 this persists for the\nobreakspace \begin{math} k \end{math}th derivative of the normalized gap, and Rolle's
theorem then allows at most~$k$ zeros there. Away from the zeros of\nobreakspace \(F_{U_{0}}\) there are none.

As\nobreakspace \(U \to - \infty\) the same argument applies to the variable\nobreakspace $\lambda$ and the
limit~$ \cos\lambda $ in~\eqref{tails}, whose zeros are simple.
\end{proof}

\smallskip\noindent\emph{Zeros of the Fourier integral.}
We now prove the assertions of Theorem~\ref{thm:smooth-quartic} on the zeros of\nobreakspace \(F_U.\) We first
derive two differential equations
and use them to bound the multiplicity of a zero. We then treat~$U\le0,$ where all zeros are real,
describe how a multiple zero
splits when~$U$ changes, and show that for every~$U$ all large zeros are real and simple. Finally we study
the set of values of~$U$ with multiple zeros.

Write~\(F = F_{U}( \Lambda )\) in Theorem~\ref{thm:smooth-quartic}. Replacing the cosine
in~\eqref{quartic} by~$\mathrm{e}^{\mathrm{i}\Lambda x}$ gives the same function, since the sine is odd. As
\(x^{2m} / ( 2m )\) dominates every multiple of~$x^{2}$ and of~$|x|,$ the integral converges for all
complex~$\Lambda, U$ and
is entire in both variables. We may differentiate under the integral. We claim
(primes refer to~$\Lambda$)
\begin{equation}\label{eq:fourier-ode}
 ( -1 )^{m} F^{( 2m - 1 )} = \Lambda F + UF', \qquad \partial_{U} F = \tfrac{1}{2} F''.
\end{equation}
Write
\begin{equation*}
 \langle x^{k}\rangle = \int_{\mathbb{R}}x^{k}\,\mathrm{e}^{-x^{2m} / ( 2m ) - Ux^{2} / 2 + \mathrm{i}\Lambda x}\,\mathrm{d}x .
\end{equation*}
For the first identity integrate the $x$-derivative of the exponential over~$\mathbb{R}.$ The
integral is zero, which means
\begin{equation*}
 \langle x^{2m - 1}\rangle=-U\langle x\rangle + \mathrm{i}\Lambda\langle1\rangle = \mathrm{i}( UF'+\Lambda F ),
\end{equation*}
because~\(F'=\mathrm{i}\langle x\rangle.\) Since~\begin{math} F^{( 2m - 1 )} = \mathrm{i}^{2m - 1}\langle x^{2m - 1}\rangle \end{math}
and~\begin{math} \mathrm{i}^{2m - 1}\cdot\mathrm{i} = ( -1 )^{m}, \end{math} the
first identity follows. For the second, \begin{math} \partial_{U}F=-\tfrac{1}{2}\langle x^{2}\rangle = \tfrac{1}{2}F''. \end{math}

\emph{Multiplicity at most~$m - 1.$} Let~$a>0$ be a zero of~$F$ of order at least~$m - 1.$ The
function~$F$ is the Fourier transform of a Schwartz function, hence
Schwartz, and~\(F, \ldots, F^{( m - 2 )}\) vanish at~$a.$ Multiply the first identity in~\eqref{eq:fourier-ode}
by~$F$ and integrate over~\(( a, \infty ).\) On the right the
term~\begin{math} UFF'=\tfrac U2( F^{2} )' \end{math} integrates to zero since~\(F( a ) = 0.\) On the left integrate by
parts~$m - 1$ times. Each boundary term at~$a$ contains one
of the factors~\begin{math} F( a ), \ldots, F^{( m - 2 )}( a ) \end{math} and vanishes. This gives
\begin{equation*}
 0<\int_{a}^{\infty}\Lambda F^{2}\,d\Lambda = ( -1 )^{m}\int_{a}^{\infty} F^{( 2m - 1 )}F\,d\Lambda
 =-\int_{a}^{\infty} F^{( m - 1 )}F^{( m )}\,d\Lambda = \tfrac{1}{2} F^{( m - 1 )}( a )^{2},
\end{equation*}
where the sign in the third expression is~\begin{math} ( -1 )^{m}( -1 )^{m - 1}. \end{math} Hence~\begin{math} F^{( m - 1 )}( a )\ne0, \end{math} and the
multiplicity is at most~$m - 1.$

\emph{The case~$m = 2.$} In particular the positive zeros are simple for~$m = 2.$ We show directly that
there are infinitely many.
Otherwise~$F$ has no zero on some half-line~\(( \Lambda_{0}, \infty ),\) \(\Lambda_{0}\ge0.\) Let~$F>0$
there, changing the sign of~$F$ if necessary. Integrate the
first identity in~\eqref{eq:fourier-ode}, which now reads~\begin{math} ( F''-UF )'=\Lambda F, \end{math}
from~\(\Lambda>\Lambda_{0}\) to infinity. For~$c>0$ with~$c^{2} \geq U$ we get
\begin{equation*}
 F''-c^{2}F \leq F''-UF=-\int_{\Lambda}^{\infty} tF( t )\,dt<0 .
\end{equation*}
The derivative of~\begin{math} \mathrm{e}^{-c\Lambda}( F'+cF ) \end{math} is~\begin{math} \mathrm{e}^{-c\Lambda}( F''-c^{2}F )<0. \end{math} This
function therefore decreases, and since it tends to zero at infinity it is positive.
Hence~\begin{math} ( \mathrm{e}^{c\Lambda}F )'=\mathrm{e}^{c\Lambda}( F'+cF )>0, \end{math} so~$\mathrm{e}^{c\Lambda}F$
increases and~\(F \geq c'\mathrm{e}^{-c\Lambda}\) with~$c'>0$ for large~$\Lambda.$
On the other hand we can shift the contour in the definition of~$F$ from~$\mathbb{R}$ to~\(\mathbb
R + 2\mathrm{i}c,\) because~\begin{math} \operatorname{Re}( x + \mathrm{i}y )^{2m} \sim x^{2m} \end{math}
as~\(|x| \to \infty\) for bounded~$y.$ On the new contour~\begin{math} |\mathrm{e}^{\mathrm{i}\Lambda x}|=\mathrm
e^{-2c\Lambda}, \end{math} so~\begin{math} F = \mathcal{O}( \mathrm{e}^{-2c\Lambda} ). \end{math}
This is a contradiction.

\emph{Results on real zeros that we quote.}
For~$U \leq 0$ all zeros of~$F_{U}$ are real by P\'olya~\cite{Polya}, see de Bruijn~\cite[(1.1),
(1.5)]{deBruijn}. For~$m = 2$ this holds for all~$U$ by~\cite[(1.3)]{deBruijn}, or by the
Lee--Yang theorem of Simon and Griffiths~\cite[Theorems~1 and~3]{SG} applied
to~\begin{math} F_{U}( -\mathrm{i} z ) / F_{U}( 0 ). \end{math} This quotient is the Laplace transform~\begin{math} z\mapsto\int\mathrm
e^{zx}\,\mathrm{d}\mathbb{P}( x ) \end{math} of the probability measure~$\mathbb{P}$ with density
proportional to~\begin{math} \mathrm{e}^{-x^{4} / 4 - Ux^{2} / 2}, \end{math} and the theorem states that its zeros are purely imaginary.

\emph{Growth and Hadamard factorization.}
We now take~\(m>2.\) For any fixed real~\begin{math} U \end{math} Young's inequality absorbs~\begin{math} |\Lambda x| + |U|x^{2} / 2 \end{math} into
half the leading power, \begin{math} |\Lambda x|+|U|x^2 / 2 \leq x^{2m} / ( 4m ) + C_U( 1+|\Lambda|^{2m / ( 2m - 1 )} ). \end{math} Hence
\[
 \log|F(\Lambda)| \le C_U(1+|\Lambda|^{2 m/(2 m-1)}),\qquad\Lambda \in \mathbb C .
\]
In particular the order of the entire function~\(F\) is less than two. The same holds for all
derivatives by Cauchy's
estimate on discs of radius one. We recall Hadamard's theorem in the form used below. An entire
function~$G\not\equiv0$ of order less than two
with zeros~\begin{math}b\ne0\end{math} (counted with multiplicity) and a zero of order~\begin{math} k \end{math} at the origin
satisfies~$\sum_b|b|^{-2}<\infty$ and
\begin{equation}\label{eq:p4-hadamard}
 G(\Lambda)=\Lambda^k\,\mathrm{e}^{\alpha+\beta\Lambda}\prod_{b\ne0}\Big(1-\frac\Lambda b\Big)\mathrm
e^{\Lambda/b} .
\end{equation}
$F$ and each of its derivatives have infinitely many zeros. Otherwise~\eqref{eq:p4-hadamard} would be
a polynomial times the exponential of a linear
function. Such a function does not decay rapidly at both ends of the real axis, whereas~\begin{math} F \end{math} and its
derivatives are Schwartz and not identically zero.

\emph{Simplicity at~\(U=0.\)} Here we follow
Williams~\cite[pp.~10--11]{Williams}. At~$U = 0$ the zeros of~$F$ are real by P\'olya's theorem.
Since~$F$ is even and~\(F( 0 )>0,\) we can pair the zeros~$b$ and~$-b$
in~\eqref{eq:p4-hadamard}. The exponential factors of a pair cancel, and evenness forces~$\beta = 0,$ so
\begin{equation*}
 F( \Lambda ) = F( 0 )\prod_{b>0}( 1 - \Lambda^{2} / b^{2} ).
\end{equation*}
Thus~$F$ is a locally uniform limit of polynomials with only real zeros. By Rolle's theorem the
derivatives of such polynomials again have only real
zeros, and they converge locally uniformly to the derivatives of~$F.$ Hurwitz' theorem says that a
zero of the limit~\(G = F^{( k )}\not\equiv0\) is a limit of zeros of the approximating functions. Hence
every derivative~$G$ of~$F$ has only real zeros.
Taking the logarithmic derivative of~\eqref{eq:p4-hadamard} and differentiating once more gives, on the
real axis away from the
zeros~$b$ of~$G,$ counted with multiplicity and now including a possible zero at the origin,
\begin{equation*}
  \left ( G' / G \right )' \left ( x \right ) = -\sum_{b} \left ( x - b \right )^{-2} < 0 .
\end{equation*}
Here the sum converges and is positive since~$G$ has infinitely many zeros.

We conclude that a multiple zero~$y$ of~$G'$ is a zero of~$G.$ Indeed~$y$ is real.
If~\(G( y )\ne0,\) then~\begin{math} ( G'/G )'( y ) = ( G''G - ( G' )^{2} )( y ) / G( y )^{2} = 0 \end{math} because~\begin{math} G'( y ) = G''( y ) = 0, \end{math}
contradicting the strict inequality. If the order of~$y$ as a zero of~$G'$ is~$k\ge2,$ its order
as a zero of~$ G $ is then~$ k + 1. $

Now let~$ a>0 $ be a zero of~$F$ of order~\begin{math} k\ge2. \end{math} By~\eqref{eq:fourier-ode} with~$ U = 0, $
\begin{math} (-1)^{m}F^{(2m-1)}=\Lambda F,\end{math} so~$F^{(2m-1)}$ also vanishes to order
exactly~$ k $ at~\(a.\) Apply the preceding observation successively
to~$G=F^{(2m-2)},F^{(2m-3)},\ldots,F.$ It gives orders~\begin{math} k+1,k+2,\ldots, \end{math} and finally
order~\( k + 2m - 1 \) for~\begin{math} F. \end{math} This
contradicts the choice of~$k.$ All positive zeros of~$F_0$ are therefore simple.

\smallskip\noindent\emph{Splitting of a multiple zero.}
Suppose~$F_{U}$ vanishes to order~$k \geq 2$ at~$a > 0.$ We describe the zeros of~$F_{U \pm t}$
near~$a$ for small~$t>0.$ They have distance of order~$\sqrt{t}$ from~$a,$ and
after rescaling they converge to the zeros of a Hermite polynomial or to their multiples by~$\mathrm
i.$ For~$t \downarrow 0$ we have locally
uniformly in~$z \in \mathbb{C}$
\begin{equation*}
  \frac{F_{U \pm t} \left ( a + \sqrt{t}\,z \right )}{t^{k / 2}} \longrightarrow F_{U}^{\left ( k
    \right )} \left ( a \right ) \sum_{2 j + l = k} \frac{\left ( \pm 1 \right )^{j} z^{l}}{2^{j}
    j!\,l!}.
\end{equation*}
To see this expand the entire function~\begin{math} ( \sigma, y )\mapsto F_{U + \sigma}( a + y ) \end{math} at the origin. By the
heat equation
\(\partial_{U}F=\tfrac{1}{2}F''\) in~\eqref{eq:fourier-ode} the coefficient of~\( \sigma^{j}y^{l} \) is
\begin{equation*} 
 \frac{\partial_{U}^{j}\partial_{\Lambda}^{l}F_{U}( a )}{j!\,l!} = \frac{F_{U}^{( 2 j + l )}( a )}{2^{j} j!\,l!} .
 \end{equation*}
Insert~\begin{math} \sigma=\pm t, \end{math} \begin{math} y=\sqrt t\,z. \end{math} The term is of size~\(t^{\lparen 2j+l\rparen /2}\) and vanishes
for~\(2j + l<k.\) The terms with~\( 2 j + l = k \) give the limit, and the others are~$\mathcal O(t^{(k+1)/2})$
locally uniformly in~\(z.\)

For the minus sign the sum multiplied by~$k!$ is the monic Hermite polynomial
\[
 \mathrm{He}_k(z)=k!\sum_{ 2j+l=k }\frac{(-1)^{ j }z^l}{2^{ j }j!\,l!}
\]
of degree~$k.$ Its zeros are
real and simple by Gaussian orthogonality~\cite[(18.5.13), (18.7.11), \S18.2(vi)]{DLMF}. For
the plus sign the sum times~$k!$ is~\begin{math} \mathrm{i}^{-k}\mathrm{He}_k( \mathrm{i}z ). \end{math} As the zeros
of~\begin{math} \mathrm {He}_{k} \end{math} are symmetric about the origin, the zeros for the plus sign
are those of~\(\mathrm {He}_{k}\) multiplied by~$\mathrm i.$ Only the zero at the origin, present for
odd~\begin{math} k, \end{math} is real.

By Rouch\'e's theorem a small fixed disc
about~\begin{math} a, \end{math} on whose boundary~$F_U\ne0,$ contains exactly~$k$ zeros of~$F_{U \pm t}$ for
small~\begin{math} t. \end{math} Applying the theorem in the
variable~\begin{math} z \end{math} to disjoint small discs about the~$k$ simple zeros of the limit gives one zero
of~\begin{math} F_{U \pm t}\lparen a+\sqrt{t}\,z\rparen \end{math} in each of them. These are therefore
all the zeros in the fixed disc, and they are simple. Since~\begin{math} \overline{F_{U \pm 
t}\lparen \bar\Lambda\rparen }=F_{U \pm t}\lparen \Lambda\rparen , \end{math} nonreal zeros come in conjugate pairs. For a real root of the
limit choose the disc
symmetric about the real axis. The single zero in it equals its conjugate and is real. Near a nonreal
root the zero is nonreal. Thus the~\begin{math} k \end{math} zeros near~\begin{math} a \end{math} are simple, all of them are real for~\begin{math} U-t, \end{math} and
only~$ k \bmod 2 $ (that is, zero or one) are real for~\begin{math} U + t. \end{math}

This proves simplicity of the positive zeros for~$ U < 0. $ Suppose~\begin{math} F_U \end{math} had a zero of
order~\begin{math} k\ge2. \end{math} For small~\begin{math} t \end{math} with~\begin{math} 0 < t < -U \end{math} the function~\begin{math} F_{U + t} \end{math} would then
have~\begin{math} k - ( k\bmod2 )\ge2 \end{math} nonreal zeros, contrary to P\'olya's theorem for the parameter~\begin{math} U+t<0. \end{math}

\smallskip\noindent\emph{Large zeros.}
We now show that all sufficiently large zeros are real and simple, uniformly for~\begin{math} U \end{math} in a
compact interval. For~$ U = 0 $ see also Senouf~\cite{Senouf}. The method is steepest descent. We first
scale the integral and find
suitable contours, then show that a zero requires two saddle contributions of equal size, which forces
it to be close to the real axis, and finally use a
symmetry to show that it is real.

\emph{Step 1: scaling.} By evenness and conjugation we
may take \begin{math} \Lambda=R \mathrm e^{-\mathrm i \theta}, \end{math} \begin{math} 0 \le \theta \le \pi/2. \end{math}
Put~\begin{math} p=2 m, \end{math} \begin{math} L=R^{p/\lparen p-1\rparen } \end{math}
and~\begin{math} v = U R^{-( p - 2 ) / ( p - 1 )}. \end{math} (This~\begin{math} L \end{math} is not the one of Step~6 of the preceding proof.) Then~\begin{math} L \to \infty \end{math} and~$v\to0$ as~\begin{math} R \to \infty, \end{math} uniformly for
bounded~$U.$ The change of
variables~\begin{math} x = R^{1 / \lparen p - 1 \rparen } z \end{math} in~\eqref{quartic} turns~\begin{math} x^p, \end{math} \begin{math} Ux^2 \end{math} and~\begin{math} \Lambda x \end{math}
into~\begin{math} Lz^p, \end{math} \begin{math} Lvz^{2} \end{math} and~\begin{math} L\mathrm e^{-\mathrm i\theta}z, \end{math} so
\begin{equation*}
  R^{-1 / \left ( p - 1 \right )} F_{U} \left ( \Lambda \right ) = \int_{\mathbb{R}} \mathrm{e}^{L \phi
    \left ( z \right )}\,\mathrm{d} z, \qquad \phi \left ( z \right ) = -z^{p} / p - v z^{2} / 2 +
    \mathrm{i} \mathrm{e}^{-\mathrm{i} \theta} z.
\end{equation*}

\emph{Step 2: the horizontal line through a saddle for~\begin{math} v = 0. \end{math}}
Let~\begin{math} v = 0. \end{math} The equation~\begin{math} \phi'\lparen z \rparen =-z^{p - 1} + \mathrm{i}\mathrm{e}^{-\mathrm{i}\theta} = 0 \end{math} has the solution
\[
 z_+=\mathrm e^{\mathrm i \beta},\qquad \beta=\frac{\pi/2-\theta}{p-1} \in [0,\beta_0],\qquad
\beta_0=\frac{\pi}{2 p-2}.
\]
Put~\begin{math} y=\sin \beta \end{math} and shift the contour to the horizontal line~$\operatorname{Im}z = y$
through~$z_{+}.$ This is allowed since
\begin{math} \operatorname{Re} \phi( t + \mathrm{i} y ) \sim -|t|^{p} / p \end{math} as~\(|t| \to \infty\)
for bounded~$y,$ so that the vertical ends vanish. We claim that on this
line~$\operatorname{Re}\phi$ has its maximum at~$z_{+},$ that it is the only maximum if~$\theta>0,$
and that for~$\theta = 0$
there is exactly one more, at~\(z_{-}=-\bar{z}_{+}.\) The maxima are nondegenerate.

Since~\begin{math} \mathrm{i}\mathrm{e}^{-\mathrm{i}\theta} = \sin\theta + \mathrm{i}\cos\theta, \end{math} the real part on the
line is, up to the constant~\(-y\cos\theta,\)
\begin{equation*}
 \frac{f( t )}p + t \sin \theta, \qquad f( t ) = -\operatorname{Re}( t + \mathrm{i} y )^{p},
\end{equation*}
and~$f$ is even because~$p$ is even. First let~$y > 0$ and~$t \geq 0,$ and put~\begin{math} \alpha =
\arg( t + \mathrm{i} y ) \in ( 0, \pi / 2]. \end{math}
We have~\begin{math} f'( t ) = -p \operatorname{Re}( t + \mathrm{i} y )^{p - 1}. \end{math} At a zero of~$f'$ the
angle~\(( p - 1 )\alpha\) is an odd multiple of~$\pi / 2.$
Moreover~\(|t + \mathrm{i}y|=y / \sin\alpha,\)
and~\begin{math} \cos( p\alpha ) = \cos( ( p - 1 )\alpha + \alpha )=-( -1 )^{j}\sin\alpha \end{math} if~\begin{math} ( p - 1 )\alpha = ( 2j + 1 )\pi / 2. \end{math} Hence
at the zeros of~$f'$
\begin{equation*}
  \alpha = \left ( 2 j + 1 \right ) \beta_{0} \leq \pi / 2, \qquad f \left ( t \right ) = \left ( -1
    \right )^{j} y^{p} / \sin^{p - 1} \alpha.
\end{equation*}
The value is largest for~$j = 0,$ the smallest angle. Since~\(f( t ) \to - \infty\) as~$t \to \infty,$ the
function~$f$ on~\([0, \infty )\) has
its only maximum at~\(t_{0} = y \cot \beta_{0}.\)

For~$t \geq t_{0}$ we
have~\(\alpha \leq \beta_{0},\) so~\(( p - 2 ) \alpha < \pi / 2\)
and~\begin{math} f''( t )=-p( p - 1 )\operatorname{Re}( t + \mathrm{i}y )^{p - 2} < 0. \end{math} For~\(0 \leq t<t_{0}\) we
have~\(f( t )<f( t_{0} )\) and~\(t\sin\theta \leq t_{0}\sin\theta.\) The maximum
of~\(f( t ) / p + t \sin \theta\) over~$t\ge0$ must therefore lie in~\([t_{0}, \infty ),\) where this
function is strictly concave. It is attained
at the stationary point~\(t = \cos \beta,\) which belongs to this range because~\(\beta \leq \beta_{0}\)
gives~\begin{math} \cos\beta \geq \sin\beta\cot\beta_{0} = t_{0}. \end{math} The second derivative there is negative.
For~$y = 0,$ which means~\(\theta = \pi / 2\) and~\(z_{+}=1,\) we maximize~\(-t^{p} / p + t,\) and the same
conclusion holds.
Finally, for~$t<0$ the value at~$t$ is at most the value at~$-t,$ with equality only
if~$\theta = 0.$ This proves the claim.

\emph{Step 3: contours for small~$v$ and a zero is close to the real axis.} We claim that for large~$R$
\begin{equation*}
 F_{U}( \Lambda ) = 0\quad\Longrightarrow\quad
 L\theta \leq C, \qquad
 |\operatorname {Im}\Lambda| \leq R\theta \leq C R^{-1 / ( p - 1 )} .
\end{equation*}
Only the first implication needs proof, since~\(|\operatorname{Im}\Lambda|=R\sin\theta\)
and~\begin{math} R / L = R^{-1 / ( p - 1 )}. \end{math}

At~$v = 0$ we have~\begin{math} \phi''( z_{+} )=-( p - 1 )z_{+}^{p - 2}\ne0. \end{math} By the implicit function theorem and
compactness of~$[0, \pi / 2],$ the saddle~$z_+$ continues to a saddle~$z_+(\theta,v)$ for~$|v| \le 
v_0,$ analytic in both
variables. Likewise~$z_{ - }$ continues to~$z_-(\theta,v)$ for~$ \theta $ close to zero. For~$\theta$
in a small interval~$[0,\theta_1]$ deform the real line to
\[
 (-\infty,0]+\mathrm i\operatorname{Im}z_-,\qquad
 [\mathrm i\operatorname{Im}z_-,\mathrm i\operatorname{Im}z_+],
 \qquad [0,\infty)+\mathrm i\operatorname{Im}z_+ .
\]
At~\(\theta = v = 0\) the two imaginary parts agree and the middle segment reduces to the point
\begin{math} \mathrm{i}\sin\beta_{0}. \end{math} There the real part of the phase is strictly
smaller than at either saddle by Step~2, as~$\cos\beta_{0}>0.$ This strict inequality persists for
small~$\theta,\vert v\vert .$ For~$\theta \in [\theta_1,\pi/2]$ take instead
the horizontal line through~$z_+(\theta,v).$

Denote by~\begin{math} M_\phi \end{math} the maximum of~$\operatorname {Re}\phi$ on the contour. It is attained at one of
the indicated saddles. We claim that, with constants uniform in~\begin{math} \theta \end{math} and~\(|v| \le v_{0},\) outside
fixed small neighborhoods of these saddles
\begin{math} \operatorname{Re}\phi \le M_\phi - c, \end{math} and that~\begin{math} \operatorname{Re}\phi( z ) \le - c|z|^{p} \end{math} for
large~$|z|.$ The second statement follows from the leading term~\(-z^p/p.\) For~\begin{math} v = 0 \end{math}
and~\begin{math} \theta \in [\theta_1,\pi/2] \end{math}
the first follows from the uniqueness of the maximum in Step~2 and compactness of this interval.
For~\begin{math} \theta=v=0 \end{math} it follows from Step~2 with two maxima, and it persists on~\begin{math} [0,\theta_{1}] \end{math} for
small~$\theta_{1}$ by continuity. In both cases it persists for small~$ |v| $ because~$\phi$ and the
contours depend continuously on~$v,$ uniformly on compact sets. Inside the
neighborhoods~\begin{math} \phi'( z_ \pm ) = 0 \end{math} and~\(\operatorname{Re}\phi''(z_ \pm)<0,\) hence
\begin{equation}\label{eq:p4-local-descent}
 \operatorname{Re}\phi(z_\pm+s)\le\operatorname{Re}\phi(z_\pm)-cs^2,\qquad s\in\mathbb R\text{ small}.
\end{equation}

Write~$A_ \pm=\phi(z_ \pm)$ for the critical values. On substituting
\begin{math} z=z_\pm+t/\sqrt L \end{math} in the corresponding neighborhood we obtain the contribution
\begin{equation*}
 \frac{\mathrm e^{L A_\pm}}{\sqrt L}
 \left(\sqrt{\frac{2\pi}{-\phi''(z_\pm)}}+o(1)\right),
 \qquad\operatorname{Re}\sqrt{\frac{2\pi}{-\phi''(z_\pm)}}>0 .
\end{equation*}
After removal of~\begin{math} \mathrm e^{L A_\pm} \end{math} the integrand
converges to~\begin{math} \mathrm e^{\phi''(z_\pm)t^2/2} \end{math} uniformly on compact \begin{math} t \end{math}-sets, by Taylor's
formula with cubic remainder~\begin{math} \mathcal O(|t|^3/\sqrt L), \end{math}
and it is bounded by~\begin{math} \mathrm e^{-c t^2} \end{math} by~\eqref{eq:p4-local-descent}. Dominated convergence gives
the displayed formula. The root is the one with positive real part
because~\(\operatorname{Re}( -\phi'' )>0.\) The rest of the contour
contributes~\begin{math} \mathcal{O}( \mathrm{e}^{-cL}\mathrm{e}^{LM_{\phi}} ). \end{math}

For~\(\theta \geq \theta_{1}\) there is a single contribution, which is nonzero and dominates the rest.
Thus~\(F_{U}( \Lambda )\ne0\) for large~$R.$ For~\(\theta \leq \theta_{1}\) there are two
contributions of moduli comparable to~\begin{math} L^{-1 / 2}\mathrm{e}^{L\operatorname{Re}A_ \pm }. \end{math} If the integral
vanishes, they cancel up to the smaller remainder, so their moduli are comparable and
\begin{equation*}
 L\,|\operatorname{Re}( A_{+}-A_{-} )| \leq C .
\end{equation*}
We compute this difference near~$\theta = 0.$ At~$\theta = 0$ we have~\begin{math} \phi( -\bar
z ) = \overline{\phi( z )}, \end{math} hence~\begin{math} z_-=-\bar z_+ \end{math} and the two real
parts agree. Since~$\phi'( z_ \pm ) = 0,$ only the explicit dependence on~$\theta$ contributes to the
derivative of the critical values, and~$\partial_{\theta}\phi\lparen z \rparen = \mathrm{e}^{-\mathrm{i}\theta}z.$ Therefore
\[
 \left.\partial_\theta\operatorname{Re}(A_+ - A_-)\right|_{\theta=0}
=\left.\operatorname{Re}(z_+ - z_-)\right|_{\theta=0}
=2\operatorname{Re}z_+(0,v) \ge c>0 .
\]
After decreasing~\begin{math} \theta_1 \end{math} and~\begin{math} v_0 \end{math} this gives~$\operatorname {Re}( A_{+} - A_{-} ) \geq c'\theta$
for~\begin{math} 0 \le \theta \le \theta_1, \end{math} and so~$ L\theta \leq C $ at a zero. This proves the claim.

\emph{Step 4: a large zero is real and simple.}
We can now absorb the imaginary part of~$ \Lambda $ in the amplitude.
Write~\begin{math} \Lambda=s+\mathrm{i}u s^{-1/\lparen p-1\rparen } \end{math} with
\(s = \operatorname {Re}\Lambda.\) By Step~3 we have~$s/R\to1$ and~$ |u| \leq C $
at a large zero. From now on use~\begin{math} s \end{math} in place of~\begin{math} R \end{math} and~$\theta=0$ in the definitions of~\(L,v,
\phi.\) The substitution~\begin{math} x=s^{1/\lparen p-1\rparen }z \end{math} turns~$\mathrm i\Lambda x$
into~\(L\mathrm{i}z-uz,\) hence
\begin{equation*}
 s^{-1 / ( p - 1 )}F_{U}( \Lambda ) = \int_{\mathbb{R}}\mathrm{e}^{L\phi( z ) - uz}\,\mathrm{d}z .
\end{equation*}
Shift the contour to the line~\(\operatorname{Im}z = \operatorname{Im}z_{+},\) which contains both
saddles~$z_{+}$ and~\(z_{-}=-\bar{z}_{+},\) and put
\begin{equation*}
 I( u ) = \int_{0}^{\infty} \mathrm{e}^{L\phi( z ) - uz}\, \mathrm{d}t,
 \qquad z = t + \mathrm{i}\operatorname{Im}z_{+}.
\end{equation*}
This is the contribution of the right half of the line. On the left half write~\(z=-\bar\zeta\)
with~$\zeta$ on the right half.
Since~\begin{math} \phi( -\bar\zeta ) = \overline{\phi( \zeta )} \end{math} and~\(-u( -\bar\zeta ) = \overline{u\zeta}\) for
real~\begin{math} u, \end{math} this half contributes~\begin{math} \overline {I( -u )}, \end{math} and we have the exact identity
\[
 s^{-1/(p-1)} F_U(\Lambda)=I(u)+\overline{I(-u)}.
\]

The Gaussian evaluation of Step~3 applies to~$ I $ with the additional amplitude~\(\mathrm e^{-uz},\)
and to~\begin{math} I'( u ) \end{math} with the amplitude~$-z\mathrm e^{-uz}.$ Uniformly for bounded real~$u,$
\begin{equation*}
 I( u ) = \frac{\mathrm{e}^{LA_{+}}}{\sqrt{L}}\Big( \sqrt{\tfrac{2\pi}{-\phi''( z_{+} )}}\,\mathrm
e^{-uz_{+}} + o( 1 )\Big ), \qquad
 I'( u ) = \frac{\mathrm{e}^{LA_{+}}}{\sqrt{L}}\Big( -z_{+}\sqrt{\tfrac{2\pi}{-\phi''( z_{+} )}}\,\mathrm
e^{-uz_{+}} + o( 1 )\Big ).
\end{equation*}
Thus~\(I( u )\ne0\) for large~$s,$ and in the quotient the common factor cancels. As~\(z_{+} \to \mathrm
e^{\mathrm{i}\beta_{0}}\) for~$v\to0,$
\begin{equation*}
 \frac{\mathrm{d}}{\mathrm{d}u}\log|I( u )|
=\operatorname{Re}\frac{I'( u )}{I( u )}
=-\operatorname{Re}z_{+}+o( 1 )=-\cos\beta_{0} + o( 1 ) \leq - c<0 .
\end{equation*}
Integrating over~\([-|u|, 0]\) and over~\([0,|u|]\) gives~\begin{math} |I( -|u| )| \geq \mathrm{e}^{c|u|}|I( 0 )| \end{math}
and~\begin{math} |I(|u|)| \le \mathrm e^{-c|u|}|I(0)|. \end{math} In the identity for~\begin{math} F_U \end{math} the
two terms have the moduli~\begin{math} |I( u )| \end{math} and~\begin{math} |I(-u)|, \end{math} so for either sign of~$u$
\[
 s^{-1/(p-1)}|F_U(\Lambda)|
 \ge \left\lvert I(-|u|)\right\rvert-\left\lvert I(|u|)\right\rvert
 \ge |I(0)|\left(\mathrm e^{c|u|} - \mathrm e^{-c|u|}\right).
\]
At a zero the right side must vanish. Hence~\(u=0\) and~\begin{math} \Lambda \end{math} is real. The zero is simple.
Indeed at real part~\begin{math} s=\Lambda \end{math} the lower bound shows~\begin{math} |F_{U}( \Lambda + \mathrm{i}y )| \geq c_{\Lambda}|y| \end{math}
for small real~$y$ with
some~\(c_{\Lambda}>0,\) whereas at a multiple zero~\begin{math} F_{U}( \Lambda + \mathrm{i}y ) = \mathcal{O}( y^{2} ). \end{math}

We conclude that for every~$U$ there are infinitely many simple positive zeros. By the growth
argument above~$F_{U}$ has infinitely many zeros. Only finitely many lie in a given disc, so
infinitely many are large, hence real and simple, and by evenness infinitely many of these are
positive. For~$m = 2$ this was shown above.

\smallskip\noindent\emph{Exceptional values of~$U$.}
Denote the set of exceptional parameters by
\begin{equation*}
 \mathcal E=\{U\in\mathbb R:\ F_U(a)=F_U'(a)=0
                   \text{ for some }a>0\}.
\end{equation*}
(In this paragraph~$\mathcal{E}$ is this set, not the subspace~\(\{\nu, e\}^{\perp}.\)) We have
shown~$\mathcal E \subset (0,\infty),$ and~\(\mathcal E=\varnothing\) for~$m=2.$ We prove
that~\(\mathcal E\) has no finite accumulation point, and
that it is unbounded if~\begin{math} m>2. \end{math}

\emph{No finite accumulation point.} Suppose distinct~\(U_{j} \in \mathcal E\) tend to~$U_{ * },$ and
let~$a_j>0$ be a multiple zero of~$F_{U_j}.$
The~\begin{math} a_j \end{math} stay bounded, since large zeros are simple uniformly for~\(U\) in compact intervals.
Passing to a subsequence
we have~\begin{math} a_j \to a_*, \end{math} and by continuity~\begin{math} F_{U_*}( a_* ) = F_{U_*}'( a_* ) = 0. \end{math}
Here~\(a_{*}>0\) since~\(F_{U_{*}}( 0 )>0.\) By the local splitting
at~$a_{*},$ all zeros of~\(F_U\) in a fixed disc about~$ a_{*} $ are simple for~\(0<|U-U_*|\ll1.\)
This contradicts~\begin{math} F_{U_j}(a_j)=F_{U_j}'(a_j)=0 \end{math} for large~$ j. $

\emph{Unboundedness for~\(m>2\): strategy.} Newman's classification~\cite[(1.5), Theorem~2]{Newman}
gives nonreal zeros for some~\begin{math} U. \end{math} We need more, namely that their number is unbounded. Write~\begin{math} N( U ) \end{math}
for the number of nonreal zeros of~$F_{ U },$
counted with multiplicities. It is finite since large zeros are real. We show that~\(N\) is locally
constant on~\begin{math} \mathbb R\setminus\mathcal E, \end{math} and
that
\begin{equation*}
 N( U ) \ge c\, U^{m / ( m - 1 )}, \qquad U\gg1 .
\end{equation*}
If~\(\mathcal E\) were bounded above, \begin{math} N \end{math} would be constant on some half-line~$(U_1,\infty),$
contradicting this lower bound.

\emph{$ N $ is locally constant off~$\mathcal{E}.$} Fix~$U_0\notin\mathcal E.$ By the uniform
statement on large zeros one disc~$|\Lambda|<R_{0}$ contains all the nonreal zeros of~\begin{math} F_U \end{math} for
all~\(U\) near~\begin{math} U_0. \end{math}
Choose~\(R_{0}\) so that~\begin{math}F_{U_{0}}\end{math} has no zero on the boundary. Put disjoint small circles about the
individual zeros of~$F_{U_0}$ in the disc, symmetric about the real axis for real zeros and disjoint
from the real axis
for nonreal ones. By Rouch\'e's theorem, for~$ U $ near~$U_0$ the number of zeros inside each circle
is unchanged and there are no other zeros in the disc. The real zeros of~$F_{U_0}$ are simple. The
one zero in the
corresponding circle is equal to its conjugate and stays real. The zeros in the other circles stay
nonreal. Hence~$N\lparen U \rparen = N\lparen U_{0} \rparen .$

\emph{Lower bound for~$ N, $ first step: an asymptotic formula.}
From here on put~$L = U^{m / ( m - 1 )}.$ The
substitution~\(x = U^{1 / ( 2 m - 2 )} t\) turns~\(x^{2m}\) and~$ Ux^{2} $ into~$Lt^{2m}$ and~$Lt^2,$
and~$\Lambda x$ into~$ Lzt $ if~$\Lambda = U^{( 2m - 1 ) / ( 2m - 2 )}z.$ Therefore
\begin{equation*}
  H \left ( z \right ) = \frac{F_{U} \left ( U^{\left ( 2 m - 1 \right ) / \left ( 2 m - 2 \right )} z
    \right )}{F_{U} \left ( 0 \right )} = \frac{\int_{\mathbb{R}} \mathrm{e}^{L \psi_{z} \left ( t
    \right )}\, \mathrm{d} t}{\int_{\mathbb{R}} \mathrm{e}^{L \psi_{0} \left ( t \right )}\, \mathrm{d}
    t}, \qquad \psi_{z} \left ( t \right ) = -t^{2 m} / \left ( 2 m \right ) - t^{2} / 2 + \mathrm{i} z
    t.
\end{equation*}
For small complex~$z$ the equation~\(\psi_{z}'( t ) = 0,\) that is~\(t = \mathrm{i} z - t^{2 m - 1},\) has
by the implicit function theorem a unique solution~$t_{z}$ near zero, and~$t_{z}$ is analytic in~$z.$
Shift the contour of the numerator to the horizontal line through~$t_{z}.$ At~$z = 0$ this line
is~$\mathbb{R},$ and~$\psi_{0}$ has a unique, nondegenerate maximum at zero. By continuity and
the bound~\begin{math} \operatorname{Re}\psi_{z}( t ) \leq - c|t|^{2m} \end{math} for large~$|t|,$ for~$|z| \leq c$ the maximum
of the real part on the shifted line is still unique, nondegenerate, and located at~$t_{z}.$ We
have~\begin{math} -\psi_{z}''( t_{z} ) = 1 + ( 2m - 1 )t_{z}^{2m - 2}. \end{math}
The Gaussian evaluation used for the large zeros gives~\begin{math} \sqrt{2\pi / L}\,\mathrm
e^{L\psi_{z}( t_{z} )}( -\psi_{z}''( t_{z} ) )^{-1 / 2}( 1 + o( 1 ) ) \end{math} for the numerator and~\begin{math} \sqrt{2\pi / L}\,( 1 + o( 1 ) ) \end{math} for
the denominator. Hence, uniformly
on a fixed disc~\(|z| \leq c,\)
\begin{equation*}
  H \left ( z \right ) \mathrm{e}^{-L \psi_{z} \left ( t_{z} \right )} = \left ( 1 + \left ( 2 m - 1
    \right ) t_{z}^{2 m - 2} \right )^{-1 / 2} + o \left ( 1 \right ).
\end{equation*}
In particular~$H \neq 0$ there for large~$U,$ if~$c$ is small.

\emph{Second step: the logarithm of~$H.$} We compute the coefficients of~$z^{4}$ and~$z^{2 m}$
in~$\log H$ in two ways. Take the branch of the logarithm which is zero at the origin, where~\(H( 0 ) = 1.\)
Since~\begin{math} t_{z} - \mathrm{i} z = \mathcal{O}( z^{2 m - 1} ), \end{math} completing the square gives
\begin{align*}
 \psi_{z}( t_{z} )&=-\frac{t_{z}^{2m}}{2m} - \frac{( t_{z} - \mathrm{i}z )^{2}}2 + \frac{( \mathrm{i}z )^{2}}2
 =-\frac{z^{2}}2 - \frac{( \mathrm{i}z )^{2m}}{2m} + \mathcal{O}( z^{4m - 2} ).
\end{align*}
Therefore
\begin{equation*}
  \log H \left ( z \right ) = L \left ( -z^{2} / 2 - \left ( \mathrm{i} z \right )^{2 m} / \left ( 2 m
    \right ) + \mathcal{O} \left ( z^{4 m - 2} \right ) \right ) + \mathcal{O} \left ( 1 \right ) .
\end{equation*}
The last term is the logarithm of the left side of the preceding asymptotic formula. For small~$c$
that function is close to one, so its logarithm is holomorphic and bounded uniformly in~$U.$

On the other hand~$H$ is an even entire function of order less than two with~\(H( 0 ) = 1.\) Pairing opposite
zeros~$\zeta$ in the Hadamard product~\eqref{eq:p4-hadamard} as for~$F_{0}$ gives for~\(|z| < c\)
\begin{equation*}
  \log H \left ( z \right ) = \tfrac{1}{2} \sum_{\zeta} \log \left ( 1 - z^{2} / \zeta^{2} \right ) = 
    -\sum_{j \geq 1} \frac{z^{2 j}}{2 j} \sum_{\zeta} \zeta^{-2 j} .
\end{equation*}
Here the sums run over all zeros of~$H$ with multiplicity, so that each pair occurs twice, which
explains the factor~$\tfrac{1}{2}.$ We have~$ |\zeta| \geq c $ for every zero since~\(H\ne0\)
for~\begin{math} |z|<c, \end{math} and~\begin{math} \sum_{ \zeta }|\zeta|^{ -2 } < \infty. \end{math} These two facts justify the expansion of the
logarithms.

Compare coefficients. By Cauchy's estimate the bounded holomorphic term contributes~\begin{math} \mathcal O(1) \end{math}
to each fixed coefficient. Since~\begin{math} 2 m > 4, \end{math} the terms multiplied by~$L$ do not contribute to~$ z^{4}, $
and to~\(z^{2m}\) they contribute~\begin{math} -L(-1)^{m}/(2m). \end{math} This gives
\begin{displaymath}
  \sum_\zeta \zeta^{-4}=\mathcal O \left(1 \right),\qquad \sum_\zeta \zeta^{-2 m}=\left(-1
    \right)^m L+\mathcal O \left(1 \right).
\end{displaymath}

\emph{Third step: counting.}
For a real zero~\begin{math} \zeta \end{math} we have~\(|\zeta|^{-4}=\operatorname{Re}\zeta^{-4}.\) Hence only the~\(N\)
nonreal zeros can contribute to the following sum, each
at most~\(2 c^{ -4 }\):
\[
 2 c^{-4} N \ge \sum_\zeta (|\zeta|^{-4} - \operatorname{Re} \zeta^{-4}) .
\]
On the other hand~\begin{math} |\zeta| \ge c \end{math} implies~\begin{math} |\zeta|^{-4} \geq c^{2m-4}|\zeta|^{-2m},\end{math} and therefore
\begin{equation*}
 \sum_{\zeta}|\zeta|^{-4} \geq c^{2m - 4}\sum_{\zeta}|\zeta|^{-2m}
 \geq c^{2m - 4}\left|\sum_{\zeta}\zeta^{-2m}\right|.
\end{equation*}
Subtracting~$\operatorname{Re} \sum_\zeta \zeta^{-4}=\mathcal O(1)$ we obtain
\[
  2 c^{-4} N \ge c^{2 m-4} \Big\lvert \sum_\zeta \zeta^{-2 m} \Big\rvert-\mathcal O(1) \ge 
c^{2m-4}L-\mathcal O(1),
\]
whence~$N \ge c^{2 m} L/2-\mathcal O(1).$ This is the asserted lower bound, since~$H$ and~$F_{U}$
have the same number of nonreal zeros.

\smallskip\noindent\emph{Multiple zeros of the signed gap.}
We prove the statement of Theorem~\ref{thm:smooth-quartic} that near a multiple zero of the profile one
can tune~$\rho$ such that the gap and its field derivative vanish together. The idea is
to count zeros of the gap at two nearby values of~$U.$ The counts differ, and a count of simple zeros
can change only at a multiple zero.

Suppose~$F_{U_*}$ has a zero of order~$k\geq2$ at~$\Lambda_* > 0.$
Choose~\(a < \Lambda_{*} < b\) so close that this is the only zero
in~$[a, b].$ For small fixed~$t > 0$ consider the rectangle
\[
  \left[U_* - t,U_*+t \right] \times \left[a,b \right].
\]
Since~$F_{U_*}(a),F_{U_*}(b)\ne0,$ for small~$t$ there are no zeros of~$F_{U}$ on the
sides~$\Lambda = a$ and~$\Lambda = b.$ By the local splitting the only multiple zero in the rectangle is
\(( U_{*}, \Lambda_{*} ),\) and there are~$k$ simple zeros on the side~\(U=U_{*}-t\)
and~$k\bmod 2$ simple zeros on the side~\(U = U_{*}+t.\) By the~$C^{1}$ convergence in~\eqref{tails} and
Step~8 of the proof of Theorem~\ref{thm:smooth-quartic}, for~$h$ small the signed gap has no zeros on
the first two sides
and exactly~$k,$ respectively~$k\bmod2,$ zeros, all simple, on the last two.

\emph{Continuity in~\(( U, \Lambda ).\)} Fix such an~$h.$ Then~$U$ and~$\Lambda$ are fixed multiples
of~$\rho$ and~$\varepsilon.$ We show that the gap and its field derivative are continuous
in~\(( U, \Lambda ).\) On a fixed ball~$B$ the Dirichlet forms have a common domain, $\rho\mapsto
V_{\rho}$ is continuous in the supremum norm on~$B$ by (H1), and~$A$ is bounded there. By the
min--max principle the lowest Dirichlet
eigenvalue in each parity sector is continuous in~$(\rho,\varepsilon).$ As the balls exhaust space
these eigenvalues converge to~\begin{math} E_ \pm \end{math}
uniformly in~$(\rho,\varepsilon)$ by the cutoff argument for~\eqref{eq:dirichlet-approximation}. The sets
used there depend on~$ \rho $ through~$d_*,$ so we now cut off in~$ |x|. $ This preserves parity
since~$ R $ is orthogonal. The error is at most a constant times the integral of~$|u|^{2}$ over~$\vert x\vert \geq j$
for the normalized eigenfunction~$ u, $ where~\begin{math} j \end{math} is the cutoff radius. As~$d_*$ grows at least linearly at infinity and~$V_\rho$ is bounded
below there, both uniformly in~\begin{math} \rho, \end{math} the weighted estimate~\eqref{weighted-state} bounds this integral
by~$C_h\mathrm e^{-cj/h}.$ A uniform limit of continuous functions is continuous. For the derivative
write~$G(U,\Lambda)$ for the gap. Its second derivative in~$ \Lambda $ is bounded on the rectangle
by~\eqref{tails}, so the continuous
functions~\begin{math} (G(U,\Lambda+s) - G(U,\Lambda))/s \end{math} converge to~\begin{math} \partial_\Lambda G \end{math} uniformly
as~$s\to0.$ Thus~\(\partial_{\Lambda} G\) is continuous.

\emph{The count.} Consider a value of~$ U $ such that all zeros of the gap on~\begin{math} \{U\} \times [a,b] \end{math} are
simple. They are isolated, hence finite in number, and lie in~\begin{math} ( a, b ). \end{math} Take disjoint intervals about them
on which the field derivative is bounded away from zero, so that the gap has opposite signs at the ends
of each. These properties, and nonvanishing on the
compact complement of the interiors, persist for nearby~\begin{math} U \end{math} by continuity. Hence the number of zeros
is locally constant at such~\begin{math} U. \end{math}
If all zeros in the rectangle were simple, the number would be constant on~\begin{math} [U_{*} - t, U_{*} + t]. \end{math}
But~\begin{math} k \neq k\bmod 2. \end{math} Hence somewhere in the rectangle the gap
and its field derivative vanish together.

By~\eqref{tails} any limit
of such points as~$ h\to0 $ is a multiple zero of the profile in the rectangle,
necessarily~\begin{math} ( U_{*}, \Lambda_{*} ). \end{math} For~\begin{math} k=2 \end{math} we have~\begin{math} F_{U_*}''\lparen \Lambda_*\rparen \ne0, \end{math} and by
the~$C^{2}$ convergence in~\eqref{tails} we may shrink the
rectangle so that the second field derivative of the gap never vanishes. The contact is then quadratic.

\smallskip\noindent\emph{The quartic case.}
For~$ m = 2 $ each~$\Lambda_j$ is strictly increasing and strictly convex on~\begin{math} \mathbb{R}. \end{math} To prove
this we derive a differential equation for~\begin{math} \Lambda_{j} \end{math} and apply a simple maximum principle twice.

\emph{The equation.} All positive zeros of the quartic integral are simple, and~\(F_{U}( 0 )>0.\) By the
implicit function theorem the zeros move analytically with~$U.$ They cannot meet or pass through zero, so
\(y( U ) = \Lambda_{j}( U )\) is analytic. Put~\(p = y'.\)
Differentiate~\(F_{U}( y( U ) ) = 0\) twice
by applying~\(\partial_{U} + p\, \partial_{\Lambda}.\) The first derivative is~\begin{math} \partial_{U}F_{U} + pF_{U}'=0 \end{math}
and the second is
\begin{equation*}
 \partial_{U}^{2}F_{U} + 2p\,\partial_{U}F_{U}'+p^{2}F_{U}''+p'F_{U}'=0 .
\end{equation*}
By the heat equation in~\eqref{eq:fourier-ode},
\begin{math} \partial_{U}F_{U} = F_{U}''/2, \end{math} \begin{math} 2 p\, \partial_{U} F_{U}' = p F_{U}^{( 3 )} \end{math} and
\begin{math} \partial_{U}^{2} F_{U} = F_{U}^{( 4 )} / 4, \end{math} where primes on~$F_{U}$ denote
$\Lambda$-derivatives. Thus at~\(\Lambda = y( U ),\)
\begin{equation*}
  F_{U}'' = -2 p F_{U}', \qquad p' F_{U}' + p^{2} F_{U}'' + p F_{U}''' + F_{U}^{\left ( 4 \right )} /
    4 = 0.
\end{equation*}
For~$m = 2$ the first identity in~\eqref{eq:fourier-ode} is~\begin{math} F_{U}'''=\Lambda F_{U} + UF_{U}'. \end{math} At the
zero~$\Lambda = y$ it gives~\begin{math} F_{U}''' = U F_{U}', \end{math} and after one differentiation~\begin{math} F_{U}^{( 4 )} = U F_{U}'' +
y F_{U}'. \end{math}
Insert these and~\begin{math} F_{U}''=-2pF_{U}' \end{math} in the second equation and divide by~\(F_{ U }' \neq 0.\) The result
is~\begin{math} p'-2p^{3} + pU + \tfrac{1}{4}( -2pU + y ) = 0. \end{math} This is for all real~$U$
the equation of Hern\'andez-del-Valle~\cite[Theorem~4.2, (9)]{HdV} for~$U \geq 0.$ Together
with its derivative it reads
\begin{equation}\label{eq:zero-motion}
  p' = 2 p^{3} - U p / 2 - y / 4, \qquad p'' = \left ( 6 p^{2} - U / 2 \right ) p' - 3 p / 4.
\end{equation}

\emph{The maximum principle.} Let~$G$ be a~$C^{2}$ function on~$\mathbb{R}$
with~\(\limsup_{U \to \infty}G( U ) = \infty\) such that~\(G''<0\) at every stationary point. Then~$G'>0$
everywhere. Suppose
not. If~\(G'( U_{0} ) = 0,\) then~\(G''( U_{0} )<0\) and~$G'<0$ immediately to the right of~$U_{0}.$ So in any
case~\(G'( U_{1} )<0\) for some~$U_{1}.$ Choose~\(U_{2}>U_{1}\) with~\begin{math} G( U_{2} )>G( U_{1} ). \end{math} The minimum of~$G$
on~\([U_{1}, U_{2}]\)
is not attained at~$U_{1},$ where~$G$ decreases, nor at~$U_{2}.$ It is attained at an interior point,
which is stationary with~\(G''\ge0.\) This is a contradiction.

\emph{Monotonicity.} Apply this to~$G = y.$ By Step~5 of the proof of Theorem~\ref{thm:smooth-quartic}
we have~\begin{math} F_{U}( d_{U}\lambda ) / F_{U}( 0 ) \to \mathrm{e}^{-\lambda^{2} / 2} \end{math} uniformly on compact
$\lambda$-intervals as~$U \to \infty.$ The limit is
positive, so for every~$C$ we have~\begin{math} \Lambda_{j}( U ) \geq \Lambda_{1}( U )>Cd_{U} \end{math} for large~$U,$
and~\(y( U ) \to \infty.\) At a stationary point~$p = 0$
the first equation in~\eqref{eq:zero-motion} gives~\begin{math} y'' =p'= -y / 4 < 0. \end{math} Hence~$p > 0$ on~$\mathbb{R}.$

\emph{Convexity.} Apply the principle to~$G = p.$ If~$p$ were
bounded on~\([0, \infty ),\) then~\begin{math} p' = 2p^{3} - Up / 2 - y / 4 \leq C - y / 4 \to - \infty \end{math}
by~\eqref{eq:zero-motion}, since~$p>0.$ This contradicts~$p>0.$ Hence~$p$ is unbounded above
on~\([0, \infty ).\) At a point
with~$p' = 0$ the second equation in~\eqref{eq:zero-motion} gives~\begin{math} p'' = -3 p / 4 < 0. \end{math}
Thus~$p' > 0$ everywhere, i.e.,~$y$ is strictly convex.

\smallskip\noindent\emph{A criterion for convergence of the normalized gap.}
Returning to~\eqref{eq:current-on-section}, we see that for bounded~$U$ the ratio of the
signed gaps is, to leading order, the characteristic function of a real random variable~$X.$
To identify~$X$ we write the magnetic phase as~\(-\varepsilon \Theta / h = \Lambda X.\)

\begin{proposition}\label{prop:normalized-gap}
Assume~\eqref{hyp:symmetry-and-regularity}--\eqref{hyp:eigenvalue-parameter}
and~\(U \to U_{0} \in \mathbb{R}.\) Let~$\mathbb{P}_{h}$ denote the distribution of
\begin{math} X \coloneqq - q_{2 m}^{1 / \left ( 2 m \right )} \Theta / \left ( M_{*} h^{1 / \left ( 2 m \right )} \right ) \end{math}
for the probability measure~\(\mathfrak{m}_{h} / N_{h}.\) Then
\begin{equation*}
  \frac{\Delta_{h}^{\mathrm{sgn}} \left ( \rho, \varepsilon \right )}{\Delta_{h}^{\mathrm{sgn}} \left (
    \rho, 0 \right )} = \frac{F_{U} \left ( \Lambda \right )}{F_{U} \left ( 0 \right )} + o \left ( 1
    \right )
\end{equation*}
locally uniformly in real~$\Lambda$ if and only if
\begin{equation}\label{eq:weak-convergence}
  \mathbb{P}_{h} \longrightarrow F_{U_{0}} \left( 0 \right)^{-1} \exp \left( -x^{2m}/(2m) - U_{0} x^{2} / 2 \right) \,\mathrm{d} x \quad \text{weakly}.
\end{equation}
For each integer~$j \geq 1$ convergence in~\(C^{2 j}_{\mathrm{loc}} \left ( \mathbb{R} \right )\)
is equivalent to~\eqref{eq:weak-convergence} together with convergence of the moment of
order~$2 j$ to that of the limiting measure. For the simple crossings in~\eqref{first} it
suffices to add uniform integrability of~$\left \lvert X \right \rvert$
to~\eqref{eq:weak-convergence}.
\end{proposition}
\begin{proof}
We first express the derivatives of the gap ratio by moments of~$\mathbb{P}_{h}.$ The ratio itself is
then, up to a small error, the characteristic function of~$X,$ and the
proposition reduces to L\'evy's continuity theorem and an elementary fact on convergence of moments.

\smallskip\noindent\emph{Step 1: derivatives of the gap ratio.} We claim that for each~$k\ge0,$
\begin{equation*}
  \frac{\partial_{\Lambda}^{k} \Delta_{h}^{\mathrm{sgn}} \left ( \rho, \varepsilon
    \right )}{\Delta_{h}^{\mathrm{sgn}} \left ( \rho, 0 \right )} = \int \left ( \mathrm{i} x
    \right )^{k} \mathrm{e}^{\mathrm{i} \Lambda x}\,\mathrm{d} \mathbb{P}_{h} \left ( x \right ) +
    \mathcal{O}_{k} \left ( s_{h} \int \left ( 1 + \left \lvert x \right \rvert^{k} \right ) \,\mathrm{d}
    \mathbb{P}_{h} \left ( x \right ) \right )
\end{equation*}
locally uniformly in real~$\Lambda,$ where the derivatives are taken at fixed~$h, \rho.$ By the
definitions of~$\Lambda$ and~$X,$
\begin{equation*}
 -\frac{\varepsilon\Theta}h = \frac{M_{*}\varepsilon}{h^{1 - 1 / ( 2m )}q_{2m}^{1 / ( 2m )}}\cdot\Big( -\frac{q_{2m}^{1 / ( 2m )}\Theta}{M_{*}h^{1 / ( 2m )}}\Big ) = \Lambda X .
\end{equation*}
As~$U$ is bounded, \(d_{U}\asymp1\) and~\(w \asymp h^{1 / ( 2m )},\) so~\begin{math} h / w^{2} =
\mathcal{O}( h^{1 - 1 / m} ) = \mathcal{O}( \sqrt{h} ) = \mathcal{O}( s_{h} ) \end{math} because~$m\ge2$ and~\(\omega( r ) \geq r.\) The
formula~\eqref{eq:current-on-section} for the current becomes
\begin{equation*}
 \frac{\mathcal{J}_{h}}{N_{h}} = \int_{\Sigma}\mathrm{e}^{\mathrm{i}\Lambda X}( 1 + r_{h} )\,\frac{\mathrm{d}\mathfrak
m_{h}}{N_{h}}, \qquad |r_{h}| \leq Cs_{h} .
\end{equation*}
The bound on~$r_{h}$ holds on compact sets of complex~$\Lambda,$ and~$r_{h}$ is holomorphic. Cauchy's
inequalities give~\begin{math} \partial_{\Lambda}^{j} r_{h} = \mathcal{O}_{j}( s_{h} ) \end{math} for real~$\Lambda$ in a
compact set. Differentiate~\begin{math} k \end{math} times under the integral. This is permitted since~$X$ is bounded on
the support
of~\begin{math} \chi \end{math} for fixed~$ h. $ By Leibniz' rule the terms in which~\begin{math} r_h \end{math} is present are bounded
by~\begin{math} C_{k}s_h(1+|X|^k),\end{math} and the remaining term is~\begin{math} (\mathrm{i}X)^k\mathrm e^{\mathrm i\Lambda X}. \end{math}
Hence the formula holds for~$\partial_\Lambda^k\mathcal J_h/N_h.$
By Lemma~\ref{lem:current-on-section} and the lower bound~\eqref{eq:p4-lower-mass} the replacement
of~$\mathcal J_h$ by~$\Delta_h^{\mathrm{sgn}}$ costs~\begin{math} \mathcal{O}_{k}(\mathrm{e}^{-c/h}). \end{math} Finally
\begin{math} \Delta_{h}^{\mathrm{sgn}}( \rho, 0 ) / N_{h} = 1 + \mathcal{O}( s_{h} ), \end{math} again
by~\eqref{eq:current-on-section} at zero field, and division by this number changes the result only by
terms already included in the error.

\smallskip\noindent\emph{Step 2: notation.}
Let~$\mathbb{P}$ be the measure on the right of~\eqref{eq:weak-convergence}. Its characteristic
function is~\begin{math} F_{U_{0}} / F_{U_{0}}( 0 ). \end{math} Since~\(U \to U_{0},\) the functions~\(F_{U} / F_{U}( 0 )\) converge to it
in~$C^{k}$ on compact sets for every~$k.$ In the statement we may thus replace~$U$ by~$U_{0}.$
For~$j \geq 0$
put
\begin{equation*}
  \mathrm{d} \mu_{h} = \left ( 1 + x^{2 j} \right ) \,\mathrm{d} \mathbb{P}_{h}, \qquad \mathrm{d} \mu
    = \left ( 1 + x^{2 j} \right ) \,\mathrm{d} \mathbb{P}.
\end{equation*}
For~$j = 0$ these are~$2\mathbb{P}_{h}$ and~$2\mathbb{P}.$ Local uniform convergence is the
case~$j = 0$ of the convergence in~\(C^{2j}_{\mathrm{loc}}.\)

\smallskip\noindent\emph{Step 3: convergence of the gap ratio implies convergence of the measures.}
Suppose the gap ratio converges to~\begin{math} F_{U_{0}} / F_{U_{0}}( 0 ) \end{math}
in~\(C^{2 j}_{\mathrm{loc}}.\) The formula of Step~1 with~$k = 2j$ at~$\Lambda = 0$ reads
\begin{equation*}
 ( -1 )^{j}\,\frac{\partial_{\Lambda}^{2j}\Delta_{h}^{\mathrm{sgn}}( \rho, \varepsilon )}{\Delta_{h}^{\mathrm{sgn}}( \rho, 0 )}\Big|_{\Lambda = 0}
 =\int x^{2j}\,\mathrm{d}\mathbb{P}_{h} + \mathcal{O}_{j}( s_{h}\,\mu_{h}( \mathbb{R} ) ).
\end{equation*}
Adding one we get
\begin{equation*}
  \mu_{h} \left ( \mathbb{R} \right ) \left ( 1 + \mathcal{O}_{j} \left ( s_{h} \right ) \right ) = 1 + \left ( -1
    \right )^{j} \left. \frac{\partial_{\Lambda}^{2 j} \Delta_{h}^{\mathrm{sgn}} \left ( \rho,
    \varepsilon \right )}{\Delta_{h}^{\mathrm{sgn}} \left ( \rho, 0 \right )} \right|_{\Lambda = 0}
    \longrightarrow \mu \left ( \mathbb{R} \right ).
\end{equation*}
In particular the masses~\(\mu_{h}( \mathbb{R} )\) converge to~\(\mu( \mathbb{R} ).\) This is the convergence
of the moment of order~$2j.$
For~$k = 0$ the error in Step~1 is~\(\mathcal{O}( s_{h} ).\) Thus the characteristic functions
of~$\mathbb{P}_{h}$ converge pointwise to~\begin{math} F_{U_{0}} / F_{U_{0}}( 0 ), \end{math} the
characteristic function of~$\mathbb{P}.$ L\'evy's continuity theorem, which says that pointwise
convergence of characteristic functions to that of a probability measure implies weak convergence,
gives~\eqref{eq:weak-convergence}.

\smallskip\noindent\emph{Step 4: the converse.}
Suppose~\eqref{eq:weak-convergence} holds and~\begin{math} \mu_{h}( \mathbb{R} ) \to \mu( \mathbb{R} ). \end{math} For~$j = 0$ the
second condition is automatic. Let~$R \geq 1$ and~\(0 \leq k \leq 2 j.\)
The function~\begin{math} ( 1 + x^{2j} )\mathbf{1}_{[-R, R]} \end{math} is bounded and continuous except at~$\pm R,$ which are
not atoms of~$\mathbb{P}.$ Hence~\begin{math} \mu_{h}( [-R, R] ) \to \mu( [-R, R] ). \end{math} Since~\begin{math} |x|^{k}\le1 + x^{2j}, \end{math}
the tails satisfy
\begin{equation*}
  \limsup_{h \to 0} \sup_{\Lambda \in \mathbb{R}} \left \lvert \int_{\left \lvert x \right \rvert > R}
    \left ( \mathrm{i} x \right )^{k} \mathrm{e}^{\mathrm{i} \Lambda x}\,\mathrm{d} \mathbb{P}_{h}
    \right \rvert \leq \mu \left ( \mathbb{R} \right ) - \mu \left ( \left [ -R, R \right ] \right )
    \longrightarrow 0.
\end{equation*}
The last limit is taken as~$R \to \infty.$ On~\([-R, R]\) the integrals
\begin{equation*}
 \int_{[-R, R]}( \mathrm{i}x )^{k}\mathrm{e}^{\mathrm{i}\Lambda x}\,\mathrm{d}\mathbb{P}_{h}( x )
\end{equation*}
converge for each~$\Lambda$ to the same integral against~$\mathbb{P},$ again because the integrand
is bounded and is continuous except at~$\pm R.$ As functions of~$\Lambda$ they are Lipschitz
with constant~\(R^{k + 1},\) uniformly in~$h,$ so the convergence is locally uniform in~$\Lambda.$
Let first~$h\to0$ and then~$R \to \infty.$ We conclude that~\begin{math} \int( \mathrm{i}x )^{k}\mathrm{e}^{\mathrm
i\Lambda x}\,\mathrm{d}\mathbb{P}_{h} \end{math} converges
locally uniformly to~\begin{math} \int( \mathrm{i}x )^{k}\mathrm{e}^{\mathrm{i}\Lambda x}\,\mathrm{d}\mathbb{P}, \end{math}
the~$k$th derivative of~\begin{math} F_{U_{0}} / F_{U_{0}}( 0 ). \end{math} The error in Step~1 is~\begin{math} \mathcal{O}( s_{h}\mu_{h}( \mathbb
R ) ) = o( 1 ). \end{math} This proves convergence in~\(C^{2j}_{\mathrm{loc}}.\)

\smallskip\noindent\emph{Step 5: the crossings.}
Assume~\eqref{eq:weak-convergence} and uniform integrability of \(|X|\), so that
\[
 \sup_h\int_{|x|>R}|x|\,\mathrm d\mathbb P_h\longrightarrow0
 \qquad\text{as }R\to\infty.
\] Use this as the tail bound in
Step~4 for~\(k = 0, 1.\) The remaining argument there is unchanged and
gives convergence of the gap ratio in~\(C^{1}_{\mathrm{loc}}.\) Convergence in~\(C^{1}_{\mathrm{loc}}\) is
all that was used in Step~8 of the proof of Theorem~\ref{thm:smooth-quartic} to obtain~\eqref{first}
for simple zeros.
\end{proof}

\subsection{The transverse coefficient and examples}\label{sec:quartic-example}
\smallskip\noindent\emph{The coefficient~$q_{4}.$}
Why does computing the coefficient~$q_{4}$ in~\eqref{cost} involve the inverse of~$J$ on~$(\ker J)^\perp$?
A displacement of order~$r^2$ in this space already contributes at order~$r^4$ to the action.
The second term in the formula below comes from minimizing over these displacements.

Suppose~$V_0\in C^4$. As in \S\ref{sec:second-jacobi-field}, let~$\Pi_{0}$ denote the orthogonal
projection onto~$\mathcal{K} = \mathcal{K}_0 = (\ker J)^{\perp}$. The restriction
$J_{\mathcal{K}} = J|_{\mathcal{K}}$ has a bounded inverse. Put
\[
  \zeta = \tfrac{1}{2} \Pi_{0} D^{3} V_{0}(\gamma)[\xi_{*},\xi_{*},\cdot\,].
\]
Here~$\zeta \in L^{2}$ since~\(\xi_{*} \in L^{2} \cap L^{\infty}\) and~\(D^{3}V_{0}\) is bounded on the
closed arc. We claim
\begin{equation}\label{eq:fourth-variation}
  q_{4} = \tfrac{1}{12} \int_{\mathbb{R}} D^{4} V_{0} \left ( \gamma \right ) \left [ \xi_{*}^{4}
    \right ] \,\mathrm{d} s - \tfrac{1}{2} \left \langle \zeta, J_{\mathcal{K}}^{-1} \zeta
    \right \rangle,
\end{equation}
where~\(\xi_*^4\) denotes four entries equal to~$\xi_*.$

\emph{Expansion of the action.} Write~\(Q(u)=\langle Ju,u\rangle\) for the quadratic form of~\(J.\) For
a small displacement~$\eta \in H^{1},$ Taylor's formula for~\begin{math} V_{0} \end{math} at~$\gamma(s)$ and the equation
for~\(\gamma\) give
\begin{equation*}
 I_{V_{0}}( \gamma + \eta ) - S_{*}=\tfrac{1}{2}Q( \eta ) + \tfrac1{12}\int_{\mathbb{R}}D^{3}V_{0}( \gamma )[\eta^{3}]\,\mathrm{d}s
 +\tfrac1{48}\int_{\mathbb{R}}D^{4}V_{0}( \gamma )[\eta^{4}]\,\mathrm{d}s + o( \|\eta\|_{\infty}^{2}\|\eta\|_{2}^{2} ).
\end{equation*}
The coefficients are~$\tfrac{1}{2}\cdot\tfrac1{3!}$ and~$\tfrac {1}{2}\cdot\tfrac1{4!},$ since the action
contains~\begin{math} V_0/2. \end{math} Now insert
\[
 \eta=r \xi_*+r^2 w/2+\mathcal O_{H^1}(r^3),\qquad \eta-r\xi_* \in \mathcal K,\quad w \in 
H^1 \cap \mathcal K.
\]
(Here~$ w $ is a variation of the path, not the length scale of \S\ref{sec:current-on-section}.)
Since~\begin{math} J \xi_*=0, \end{math} the quadratic form sees only the component in~$\mathcal K,$
and~\begin{math} \tfrac{1}{2}Q(\eta)=\tfrac{1}{8}r^{4}Q(w)+\mathcal O(r^5). \end{math} The coefficient of~\begin{math} r^{3} \end{math} in the action
is~\begin{math} \tfrac1{12}\int D^{3}V_0(\gamma)[\xi_*^3]\,\mathrm{d}s. \end{math} It
vanishes, since~\begin{math} \gamma \end{math} is minimizing and the action would otherwise be smaller than~\(S_*\) for one
sign of~\begin{math} r. \end{math} In the cubic term the contribution of order~\begin{math} r^4 \end{math} comes from choosing~\begin{math} r^2 w/2 \end{math} in
one of the three slots. It is
\[
 \tfrac1{12}\cdot3\cdot\tfrac{r^4}2\int_{\mathbb R}D^{3}V_0(\gamma)[\xi_*,\xi_*,w]\,\mathrm
ds=\tfrac{r^4}4\langle\zeta,w\rangle .
\]
Multiplying the sum by~\begin{math} 4/r^4 \end{math} gives
\begin{equation*}
  \frac{4 \left ( I_{V_{0}} \left ( z \right ) - S_{*} \right )}{r^{4}} = \tfrac{1}{12}
    \int_{\mathbb{R}} D^{4} V_{0} \left ( \gamma \right ) \left [ \xi_{*}^{4} \right ] \,\mathrm{d} s +
    \left \langle \zeta, w \right \rangle + \tfrac{1}{2} Q \left ( w \right ) + o \left ( 1 \right ).
\end{equation*}

\emph{Minimization over~$w.$} With~\(b = J_{\mathcal{K}}^{-1} \zeta\) we
have~\(\langle\zeta, w\rangle = \langle Jb, w\rangle,\) and completing the square gives
\begin{equation*}
  \left \langle \zeta, w \right \rangle + \tfrac{1}{2} Q \left ( w \right ) = \tfrac{1}{2} Q \left ( w +
    b \right ) - \tfrac{1}{2} \left \langle \zeta, b \right \rangle.
\end{equation*}
As~$Q$ is nonnegative on~$\mathcal{K},$ the minimum is~\begin{math} -\tfrac{1}{2}\langle\zeta, J_{\mathcal
K}^{-1}\zeta\rangle, \end{math} attained at~\(w=-b.\)

\emph{The constrained minimizer.} It remains to see that the minimizer in~\eqref{hyp:quartic-minimum}
has this~$w.$ In \S\ref{sec:second-jacobi-field} it was
written as~\begin{math} z = \gamma + r\xi_{*}+u_{0}( r ), \end{math} where~\(u_{0}( r ) \in H^{2}\cap\mathcal{K}\) solves the projected equation
\begin{equation*}
 \Pi_{0}\big( -\ddot{z} + \tfrac{1}{2}\nabla V_{0}( z )\big ) = 0, \qquad u_{0}( 0 ) = u_{0}'( 0 ) = 0 .
\end{equation*}
For~\(V_{0} \in C^{4}\) the left side is a~$C^{3}$ function of~\(( r, u )\) with values in~$L^{2},$
since~\(H^{2} \subset L^{\infty}.\) Hence~$u_{0}$ is~$C^{3}$ by the implicit function theorem
and~\begin{math} u_{0}( r ) = r^{2}u_{0}''( 0 ) / 2 + \mathcal{O}_{H^{2}}( r^{3} ). \end{math} Differentiating the projected equation twice at~$r = 0$
gives~\begin{math} J u_{0}''( 0 ) + \zeta = 0. \end{math}
Thus~\begin{math} w = u_{0}''( 0 ) = -b \end{math} for the minimizer. The displayed expansion now
gives~\begin{math} 4( k_{0}( r ) - S_{*} ) / r^{4} \to \tfrac1{12}\int D^{4}V_{0}( \gamma )[\xi_{*}^{4}]\,\mathrm
ds - \tfrac{1}{2}\langle\zeta, b\rangle, \end{math} and this limit is~$q_{4}$ by~\eqref{hyp:quartic-minimum} with~$m = 2.$
This proves~\eqref{eq:fourth-variation}.

\smallskip\noindent\emph{The polynomial example.}
For the family~\eqref{polynomial} with~$R = -I$ we can compute~$q_{2 m}$ for every~$m \geq 2$
without differentiating the reduced action. The potential is, up to nonnegative terms, the square of a
gradient, and this allows us to complete the square in the action.
Put~\begin{math} P = x - x^{3} / 3 - x y^{2}. \end{math} For~$r = 1$ in
the model of Almeida, Bazeia and Losano~\cite[(11)--(14)]{ABL} the potential is
\(|\nabla P|^{2} / 2.\) Here we have two additional terms. Since~\begin{math} \nabla P = ( 1 - x^{2} - y^{2},-2xy ) \end{math} and
\begin{equation*}
 \int_{\mathbb{R}} \dot{z} \cdot \nabla P( z ) \,\mathrm{d} s = P( 1, 0 ) - P( -1, 0 ) = \tfrac{4}{3}
\end{equation*}
for~\(z = ( x, y )\) joining the wells, we obtain
\begin{equation}\label{eq:completion-of-squares}
  \begin{split}
    V_{\rho} & = \left\lvert \nabla P \right\rvert^{2} + \left( c - 1 \right) y^{2 m} + \rho y^{2},
      \\
    I_{V_{\rho}} \left( z \right) - \tfrac{4}{3} & = \tfrac{1}{2} \int_{\mathbb{R}} \big(\left\lvert
      \dot{z} - \nabla P \left( z \right) \right\rvert^{2} + \left( c - 1 \right) y^{2 m} + \rho
      y^{2} \big)\,\mathrm{d} s.
  \end{split}
\end{equation}
For the second line expand~\begin{math} |\dot{z} - \nabla P|^{2}=|\dot{z}|^{2}+|\nabla P|^{2} - 2\dot{z}\cdot\nabla P. \end{math}

\emph{Zeros of~$V_{\rho}.$} By the first line of~\eqref{eq:completion-of-squares} a zero at~$\rho = 0$
has~$y = 0$ and~\(1 - x^{2} = 0,\) so the only zeros
are~\(( \pm 1, 0 ).\) At these points~\(D^{2}P = \mp2I\) and~$D^{2}V_0=2(D^{2}P)^2=8I,$ so they are
nondegenerate and~\begin{math} M_ \pm=2I. \end{math} They remain the only zeros for small
\begin{math}|\rho|.\end{math} Indeed
\begin{equation*}
 V_\rho \ge (1-x^2 - y^2)^2 - |\rho| y^2
\end{equation*}
is positive outside a fixed ball. Near the wells the Hessians stay positive, and~\begin{math} V_\rho \end{math} and its
gradient vanish at~\begin{math} (\pm1,0), \end{math} so~\begin{math} V_{\rho}>0 \end{math} in punctured neighborhoods. On the remaining compact
set~\begin{math}V_0\end{math} is bounded below by a positive constant.

\emph{The reference path.} For~\begin{math} \rho \ge 0 \end{math} equality
in~\begin{math} I_{V_\rho} \ge 4/3 \end{math} forces~\begin{math} y=0 \end{math} and~\begin{math} \dot{x}=1-x^{2},\end{math} i.e.\
\begin{math} \gamma(s) = (\tanh s, 0) \end{math} up to translation.

\emph{The second Jacobi field.} To find the leading term at~\begin{math} \rho=0 \end{math} we look for competitors that
make the square
in~\eqref{eq:completion-of-squares} vanish. The
identity~\begin{math} \partial_{x} P \pm \partial_{y} P = 1 - ( x \pm y )^{2} \end{math} reduces
\begin{math} \dot z=\nabla P(z) \end{math} to the two independent scalar equations~\begin{math} \dot{q}_ \pm=1-q_ \pm ^2 \end{math}
for~\begin{math} q_ \pm = x \pm y. \end{math} Translating their
solutions in opposite directions gives
\begin{equation*}
  x \pm y=\tanh \left(s \pm \sqrt 3\,r/2 \right),\qquad \xi_*=\partial_r z \vert_{r=
    0}=\tfrac{\sqrt 3}{2} \left(0,\operatorname{sech}^2 s \right).
\end{equation*}
Linearize the square at~$\gamma.$ On the axis~$D^{2}P(\gamma)=-2\tanh s\,I,$ and the terms
with~$y^{2m},$ $ m\ge2, $ do not contribute to the second variation at~$\rho = 0.$ Hence
\[
 Q(u)=\| (\partial_s+2 \tanh s) u \|^2 .
\]
A null vector satisfies~$(\partial_s+2\tanh s)u=0,$ which is equivalent to~$\frac{\mathrm d}{\mathrm
ds}(u \cosh^2 s)=0$
componentwise. Thus all null vectors are
$( c_{1}, c_{2} ) \operatorname{sech}^{2} s.$ The first coordinate gives~\(v = \dot{\gamma},\)
see~\eqref{eq:geodesic}, and the second gives the field~$\xi_{*}$
in~\eqref{hyp:jacobi-fields}, so \(\ker J = \operatorname{span}\{v, \xi_{*}\}.\) The
normalization~\(\|\xi_{*}\|=1\) follows from
\begin{math} \int_{\mathbb{R}} \operatorname{sech}^{4} s\,\mathrm{d} s = \int_{-1}^{1}( 1 - u^{2} )\,\mathrm{d}u = 4 / 3. \end{math}

\emph{The constants~$M_{*}$ and~\(C_{\gamma_{\rho}}.\)} For~\(A = ( 0, x )\) the field tensor has the
entries~\begin{math} F_{21} = 1=-F_{12}. \end{math} Hence~\begin{math} g=-F\dot\gamma = ( 0,-\operatorname{sech}^{2}s )=-2 \xi_{*}/\sqrt{3} \end{math}
and~\begin{math} M_{*}=-\langle g, \xi_{*}\rangle = 2 / \sqrt{3}. \end{math} The term~$\rho y^{2}$ leaves the path fixed and
adds~$\rho$ to the
$yy$ entry of~\begin{math} \tfrac{1}{2}D^{2}V_{\rho}( \gamma ). \end{math} It therefore shifts the eigenvalue of~$\xi_{*}$ from
zero to~$\rho.$ For~$\rho > 0$ this gives
\begin{equation*}
 C_{\gamma_{\rho}} = \tfrac{1}{2}\langle g, J_{\perp}^{-1}g\rangle = \tfrac{1}{2}\cdot\tfrac{4}{3}\cdot\tfrac1\rho = \frac2{3\rho}
\end{equation*}
by~\eqref{eq:main-coefficient}.

\emph{The coefficient~\(q_{2m}.\)} At~$\rho = 0$ we bound~\(k_{0}( r ) - 4 / 3\) from below and above. For
the lower bound let~$(x,y)$ be the constrained minimizer. By \S\ref{sec:second-jacobi-field} it
is~\begin{math} \gamma+r\xi_*+o_{H^1}(|r|), \end{math} so
\begin{math}y / r \to ( \sqrt{3} / 2 ) \operatorname{sech}^{2} s\end{math}
in~\(H^{1}( \mathbb {R} ),\) hence in~\begin{math} L^{2 m}. \end{math} Dropping the square in~\eqref{eq:completion-of-squares}
gives~\begin{math} k_{0}(r) - \tfrac{4}{3} \geq \tfrac{c-1}2\int y^{2m}\,\mathrm{d}s. \end{math}

For the upper bound use the explicit curves above as competitors, with parameter~$ t $
instead of~\(r.\) Call them~\begin{math} z_{t} = ( x_{t}, y_{t} ). \end{math} The function~\(x_{t} - \tanh s\) is odd in~$s$
and~$\dot\gamma$ is even, so the translation constraint~\(z_{t} - \gamma\perp\dot\gamma\) holds exactly. The
function~$y_{t}$ is odd in~$t,$ so the component~\begin{math} \langle z_{t} - \gamma, \xi_{*} \rangle = t +
\mathcal{O}( t^{3} ) \end{math}
has derivative one at zero. By the inverse function
theorem we can choose~\(t = r + \mathcal{O}( r^{3} )\) such that this component is~$r.$ Then~$z_{t}$ is
admissible for~\(k_{0}( r ),\) the square in~\eqref{eq:completion-of-squares} vanishes,
and~\begin{math} k_{0}( r ) - \tfrac{4}{3} \leq \tfrac{c - 1}2\int y_{t}^{2m}\,\mathrm{d}s, \end{math} where~\(y_{t} / r\) has the same limit
as above. The two bounds agree to leading order. With~$u = \tanh s,$
\begin{math} \operatorname{sech}^{4m}s\,\mathrm{d}s = ( 1 - u^{2} )^{2m - 1}\,\mathrm{d}u, \end{math}
\begin{equation*}
  \lim_{r \to 0} \frac{k_{0} \left ( r \right ) - 4 / 3}{r^{2 m}} = \frac{c - 1}{2} \left ( \frac{3}{4}
    \right )^{m} \int_{-1}^{1} \left ( 1 - u^{2} \right )^{2 m - 1}\,\mathrm{d} u = \frac{q_{2 m}}{2
    m}, \qquad u = \tanh s.
\end{equation*}
The integrals are~\(32 / 35\) for~$m = 2$ and~\(512 / 693\) for~$m = 3.$ They give the
values~\begin{math} q_4=\tfrac{36}{35}(c-1) \end{math} and~\begin{math} q_{6}=\tfrac{72}{77}(c-1) \end{math} stated after~\eqref{cost}.
This verifies (H4), and (H5) follows from \S\ref{sec:second-jacobi-field}, since the path is fixed and
the perturbation is~\begin{math} \rho W \end{math} with~\(W=y^2.\)

\emph{The cost in terms of the midpoint height.} On the
section~$x = 0$ we have~$e = ( 0, \sqrt3 / 2 ),$ so the point with coordinate~\(r\) has height~$b=
\sqrt 3\,r/2.$ By
Lemma~\ref{lem:reduced-action} the leading cost at height~$ b $ is~\begin{math} q_{2m}r^{2m} / ( 2m ) \end{math}
with~\(r = 2b / \sqrt3,\) that is~\begin{math} \tfrac{c - 1}2\,b^{2m}\int_{-1}^{1}( 1 - u^{2} )^{2m - 1}\,\mathrm{d}u. \end{math} For~$c =
2$ this is~\(16 b^{4} / 35\)
for~$m = 2$ and~\(256 b^{6} / 693\) for~$m = 3.$ Keeping~$x = \tanh s$ fixed and
taking~\(y = b\operatorname{sech}^{2}s\) instead would
leave the component~\(\dot{x} - \partial_{x}P = y^{2}\) in the square and hence the additional
term~\(\tfrac{1}{2} \int y^{4}\,\mathrm{d} s,\) irrespective of~$m.$

\emph{The prefactor.} We compute the limits~\(b_{ \pm , 0}( 0 )\) in~\eqref{fr:eq:dini-limit-weight} at the
midpoint. Let~$x = \tanh s$ with~$s\le0.$ On the left half-line~$\sigma \leq s$ the Jacobi
field decaying at~$-\infty$ with~\(u( s ) = b\) is~\begin{math} u( \sigma ) = b\,\operatorname{sech}^{2}
\sigma / \operatorname{sech}^{2} s, \end{math} because~\begin{math} J = ( -\partial_{\sigma} + 2\tanh\sigma )( \partial_{\sigma} + 2\tanh\sigma ). \end{math}
Differentiating the formula~\eqref{eq:gradient-of-distance} for~$\nabla d_{-}$ with respect to the
endpoint gives
\begin{equation*}
 D^{2} d_{-}( x, 0 ) b = \dot{u}( s ) = -2 x b .
\end{equation*}
Thus~\(\Delta d_{-} = -4 x,\) while~\(M_{-} = 2 I\) has trace~$4.$ Along the flow~\(\dot{X}=-2\nabla
d_{-}\) from the midpoint
\begin{math} \mathrm{d} x / \mathrm{d} t = -2 ( 1 - x^{2} ), \end{math} and~$x$ decreases from~$0$ to~$-1.$ Hence
\begin{equation*}
 \int_{0}^{\infty} ( \Delta d_{-} - 4 ) \,\mathrm{d} t = \int_{-1}^{0}\frac{-4( 1 + x )}{2( 1 - x^{2} )}\,\mathrm{d}x =
-2 \int_{-1}^{0} \frac{\mathrm{d} x}{1 - x} = -2 \log2.
\end{equation*}
The constant in~\eqref{fr:eq:dini-limit-weight} is~\begin{math} \kappa_{a_{-}} = \pi^{-1 / 2}( \det
2I )^{1 / 4} = \sqrt{2 / \pi}. \end{math} By symmetry
\begin{math} b_{-, 0}( 0 ) = b_{+, 0}( 0 ) = \mathrm{e}^{2\log2}\sqrt{2 / \pi} = 4 \sqrt{2 / \pi}, \end{math}
and~\eqref{eq:quartic-prefactor} with~\(n=2,\) \begin{math} |e|=\sqrt 3/2, \end{math} \begin{math} |v(0)|=1 \end{math} and~\begin{math} \beta_h \end{math}
replaced by its limit~\begin{math} 32/\pi \end{math} gives
\(K=64 \sqrt 3/(\pi q_{2 m}^{1/(2 m)}).\)

\emph{Higher dimension.} In dimension~\begin{math} n > 2 \end{math}
add~\(|z|^2\) in the remaining coordinates $z \in \mathbb R^{n-2}$
and extend~\begin{math} A \end{math} by zero components. The operator is then a sum of two commuting operators in separate
variables. The added oscillator~\begin{math} -h^2\Delta_z+|z|^2 \end{math} has ground energy~\begin{math} (n-2)h, \end{math} which shifts both
levels equally, and its
excitation gap~\(2 h\) exceeds their splitting.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{agmon-matlab.pdf} \caption{Paths and actions
for~\eqref{polynomial} with~\begin{math} m=c=2. \end{math} Above, the numerically minimizing paths (blue) and
the trial paths \begin{math} y=a \left(1-x^{2} \right) \end{math} (dotted),
\begin{math}\left \lvert a \right \rvert = 0.16, 0.32.\end{math} Along
\begin{math} \left(\tanh s,a \operatorname{sech}^2 s \right) \end{math} the increment
in~\eqref{eq:completion-of-squares} is \begin{math} 2 \rho a^{2}/3+32 a^{4}/35. \end{math} Below,
\begin{math} F_\rho \left(b \right) \end{math} denotes the constrained action at midpoint height~$b.$ Locally it equals
$f \left(2 b/\sqrt 3,\rho \right).$ At~$\rho=0$ varying the longitudinal component
reduces the coefficient of~$b^4$ from~$32/35$ to~$16 / 35.$} \label{fig:agmon-transition}
\end{figure}

\smallskip\noindent\emph{Two crossings merging in the sextic example.}
Take~$m=3$ in~\eqref{polynomial}. Every multiple positive zero of the Fourier
integral~$F_U$ in~\eqref{quartic} is double by~\eqref{eq:fourier-ode}. At such a point the
heat equation gives~$\partial_U F_U=F_U''/2 \ne 0.$ Thus as~$ U $ increases, two
crossings meet and disappear from a neighborhood of the zero.

For the first two zeros one such contact lies in
\begin{equation*}
  3.51714662 < U < 3.51714664, \qquad 6.12140 < \Lambda < 6.12142.
\end{equation*}
\emph{Proof of the enclosure.} We evaluate~$F_{U}$ and its derivatives with rigorous error bounds at one test
point and on two intervals, and conclude by convexity.
Denote the two bounds on~$U$ by~\(U_{\pm}\) and put \begin{math}z = 6.12140887.\end{math} Using rational arithmetic, we obtain the following bounds throughout this parameter interval
\begin{equation*}
 \begin{split}
 F_U&>10^{-4}\ \text{on }[0,6],\qquad F_U''>10^{-2}\ \text{on }[6,6.2],
 \qquad |F_U'(z)|<3\cdot10^{-8},\\
 F_{U_-}(z)&<-6\cdot10^{-11},\qquad F_{U_+}(z)>9\cdot10^{-11}.
 \end{split}
\end{equation*}
The calculation runs as follows. Truncate the integral at~\(|x| = 5 / 2\) and
replace~\begin{math} \exp(-P) \end{math} and \(\cos(\Lambda x)\) by their Taylor
polynomials of degrees~\begin{math} 220, 100 \end{math} in~\begin{math} P = x^{6} / 6 + U x^{2} / 2 \end{math} and~$\Lambda x.$
On the truncated range~\(P \le 52\) and~\( |\Lambda x| \leq 16. \) By convexity
\begin{math} P( x ) \geq 40 + ( 5 / 2 )^5 ( |x| - 5 / 2 ) \end{math}
outside it. For \(k=0,1,2\) the error in the \(k\)th field derivative on this interval is bounded
pointwise by
\[
 (5/2)^k\left(\frac{52^{221}}{221!}
 +\left(1+\frac{52^{221}}{221!}\right)\frac{16^{101-k}}{(101-k)!}\right).
\]
The two tails together contribute at most
\(2\mathrm e^{-40}\int_0^\infty(5/2+s)^2\mathrm e^{-(5/2)^5s}\,\mathrm ds\).
Thus the integrated error is less than \(10^{-16}\) for each derivative, including \(k=0\).

For clarity, the following rational bounds suffice to reproduce the calculation.
Let \(H_U\) be the integral of the product of the two Taylor polynomials.
Integrate each even power \(x^{2j}\) by replacing it with \(2(5/2)^{2j+1}/(2j+1)\).
For \(H_U\) on \([0,6]\) and \(H_U''\) on \([6,6.2]\), map the interval affinely
to \([0,1]\) and write the resulting polynomial as \(\sum_{j=0}^n c_j s^j\),
with \(n=100\) and \(98\), respectively. Its Bernstein coefficients are
\[
 \beta_k=\sum_{j=0}^k c_j\binom{k}{j}\big/\binom{n}{j},\qquad 0\le k\le n.
\]
At both \(U_-\) and \(U_+\) their minima exceed \(0.000139\) and \(0.01378\),
respectively. These are lower bounds on the polynomials since the Bernstein
basis is nonnegative and sums to one. Direct substitution gives
\[
 -6.94<10^{11}H_{U_-}(z)<-6.93,\qquad
 10.13<10^{11}H_{U_+}(z)<10.14,\qquad
 |H_{U_\pm}'(z)|< 2.4\cdot10^{-10}.
\]
To pass between the endpoints~$U_ \pm$ use
\[
 |\partial_{U} F_{U}^{( k )}| \leq \tfrac {1}{2} \int_{\mathbb {R}} ( x^{2} + x^{4} )\, \mathrm {e}^{-3
x^{2} / 2}\, \mathrm {d} x < 1, \qquad 0 \leq k \leq 2 .
\]
This holds since~\(\partial_U\) produces the factor~$-x^{2} / 2,$ \(x^{2}\vert x\vert ^{k} \leq x^{2}+x^{4},\) and~\begin{math} P \geq 
Ux^{2} / 2\ge3x^{2} / 2. \end{math} The integral with its factor is~\(0.4824\ldots\)

The step from the test point to the
minimum uses only convexity. For~$x \in [6, 6.2],$ with~\(c = 10^{-2},\) Taylor's formula and
minimization of the quadratic in~$x-z$ give
\begin{equation*}
  F_{U} \left ( x \right ) \geq F_{U} \left ( z \right ) + F_{U}' \left ( z \right ) \left ( x - z \right ) +
    \tfrac {c}{2} \left ( x - z \right )^{2} \geq F_{U} \left ( z \right ) - \left \lvert F_{U}' \left ( z
    \right ) \right \rvert^{2} / \left ( 2 c \right ).
\end{equation*}
Also~\begin{math} F_{ U }'( 6 ) \leq F_{ U }'( z ) - c( z - 6 ) < 0 \end{math} and
\begin{math} F_{U}'( 6.2 ) \ge F_{U}'( z ) + c( 6.2 - z ) > 0. \end{math} Hence~$ F_{U} $ has a
unique minimum on~\( [6, 6.2], \) in the interior. Since~\begin{math} |F_{U}'( z )|<3\cdot10^{-8} \end{math} and~\(F_{U}''>c,\) the
minimizer is within~\begin{math} |F_{U}'( z )|/c<3 \cdot 10^{-6} \end{math} of~$z,$ and the minimal value
differs from~\(F_{U}( z )\) by at most
\(|F_U'(z)|^2/(2 \cdot 10^{-2})<5\cdot10^{-14}.\) By the last line of the display above, the
minimal value is negative at~$U_{-}$ and positive at~\begin{math} U_{+}. \end{math} On~\([6, 6.2]\) we
have~\begin{math}\partial_{U}F_{U} = F_{U}''/2>0,\end{math} so the minimal value is strictly increasing in~\(U\) and
passes through zero exactly once. At this~$U$ the minimizer is a double zero. It lies
within~\(3\cdot10^{-6}\) of~\(z,\) hence in the stated interval, and there is no zero in~$[0, 6].$

\emph{Consequence for the gap.}
By the convergence~\eqref{tails} in~$C^{2}$ the normalized signed gap is likewise positive up
to~\(\Lambda = 6\) and
strictly convex on~\([6, 6.2],\) with an interior minimum that is negative for~\(U = U_{-}\) and positive
for~\(U=U_+,\) if~$ h $ is small. The gap is continuous in~\(U\) for fixed~\(h,\) so the minimum
vanishes for some~\begin{math} U \end{math} in between. Hence the quadratic contact just proved is between the first two
crossings.
As~\(h\to0\) its position tends to the enclosed point~\((U_*,\Lambda_*).\) For~$c=2$ we
have~\(q_{6}=72/77\) and~\(M_*=2/\sqrt3.\) By the definition of the scaled parameters with~$ m = 3 $ the
contact occurs at
\begin{equation*}
  \rho_{h} \sim \left ( 72 / 77 \right )^{1 / 3} U_{*} h^{2 / 3}, \qquad \varepsilon_{h} \sim \left (
    \sqrt{3} / 2 \right ) \left ( 72 / 77 \right )^{1 / 6} \Lambda_{*} h^{5 / 6}.
\end{equation*}

\smallskip\noindent\emph{Bounded analytic double wells.}
There is also a bounded real analytic example for every order~$2 m.$ We replace the
polynomial in the completion of squares~\eqref{eq:completion-of-squares} by a function with
bounded gradient. Let $\beta > 0,$ \begin{math} g( y ) = y^{2} / ( 1 + y^{2} ), \end{math}
and put
\begin{equation*}
  P \left ( x, y \right ) = 2 \arctan x - x - \frac{\beta x}{1 + x^{2}} g \left ( y \right ), \qquad
    V_{\rho} = \left \lvert \nabla P \right \rvert^{2} + c \left ( x, y \right ) g \left ( y \right )^{m}
    + \rho g \left ( y \right ), \qquad A = \left ( 0, x \right ).
\end{equation*}
(Here~$g$ is this function, not the Lorentz force.)
Take~\(c( x, y )\) real analytic, invariant under inversion and bounded above and
below by positive constants. For example,
\begin{math} c( x, y ) = 1 + ( x + y )^{2} / ( 1 + ( x + y )^{2} ) \end{math}
breaks both separate reflection symmetries.

\emph{The wells.} At~$\rho = 0$ a zero has~\(g( y ) = 0,\) so~$y = 0,$
and~\begin{math} \partial_{x}P( x, 0 ) = ( 1 - x^{2} ) / ( 1 + x^{2} ) = 0. \end{math} The only zeros
are~\(( \pm 1, 0 ),\) with
\begin{math} D^{2} P( \pm 1, 0 ) = \mp \operatorname{diag}( 1, \beta ), \end{math} hence~\begin{math} D^{2}V_{0} = 2( D^{2}P )^{2}>0 \end{math} there.
For~\(|y| \geq 1\) we
have~\(g \geq 1 / 2,\) so~\(V_{0} \geq c g^{m}\) is bounded below by a positive constant. For~\(|y|\le1\) we
use~\(\partial_{x} P \to - 1\) uniformly in~$y$
as~\(|x| \to \infty.\) Thus~$V_{0}$ is bounded below at infinity. As~\(0 \leq g\le1,\) the term~$\rho
g$ is a small perturbation in the supremum norm, and it vanishes to second order at the wells. The
wells therefore persist as the only zeros for small~$|\rho|.$

\emph{The reference path and the kernel.} As in~\eqref{eq:completion-of-squares}, the action is at
least \begin{math} S_{*} = P( 1, 0 ) - P( -1, 0 ) = \pi - 2 \end{math}
at~$\rho = 0,$ with equality only if~\(g( y ) = 0\) and~\(\dot{z} = \nabla P( z ),\) that is, only on the axis. Write
\begin{math} \gamma(s)=(x(s),0). \end{math}
Then
\[
 \dot x=\partial_{x}P(x,0)=\frac{1-x^2}{1+x^2},\qquad s=2 \operatorname{arctanh} x-x .
\]
As~\begin{math} m\ge2, \end{math} the second variation at~\begin{math} \rho = 0 \end{math} is~\begin{math} \|\dot u - D^{2}P(\gamma)u\|^2,\end{math} and~$ \ker J $
consists of the solutions in~\begin{math} L^{2} \end{math} of~$\dot u=D^2 P(\gamma) u.$ This system separates
because~$\partial_{x}\partial_{y}P = 0$ on the axis. The first component gives~\begin{math} \dot\gamma. \end{math} For the
second we have
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} s} \log \left ( 1 - x^{2} \right )^{\beta} = -\frac{2 \beta x}{1 +
    x^{2}} = \partial_{y}^{2} P \left ( x, 0 \right ).
\end{equation*}
Hence the kernel is spanned
by\nobreakspace $\dot {\gamma}$ and\nobreakspace $\xi_*=(0,Y),$ where
\begin{math} Y=(1-x^2)^\beta/\|(1-x^2)^\beta\|_{L^2(\mathrm d s)}. \end{math}
We claim
\[
  M_*=\int_{\mathbb R} Y \dot x\,\mathrm d s > 0,\qquad q_{2 m}=m \int_{\mathbb R} c
    \left(x \left(s \right),0 \right) Y^{2 m}\,\mathrm d s > 0.
\]
For the first identity, \begin{math} -\langle g,\xi_*\rangle=\int Y\dot x\,\mathrm{d}s \end{math} for the Lorentz
force\nobreakspace \begin{math} ( 0,-\dot x ) \end{math} of\nobreakspace \begin{math} A=( 0,x), \end{math} as in the polynomial example. The integrand is positive.

\emph{The coefficient~\begin{math} q_{2m}. \end{math}}
Solve\nobreakspace $\dot z=\nabla P(z)$ from\nobreakspace \(z( 0)=( 0,b) .\)
For small~$b$ these curves join the wells. Indeed they enter fixed neighborhoods of the
endpoints in bounded forward and backward times, respectively, by continuous dependence on\nobreakspace \begin{math} b. \end{math}
Near\nobreakspace $(1,0)$ the matrix\nobreakspace \begin{math} D^{2} P \end{math} is negative definite and near\nobreakspace \((-1,0 )\) it is positive definite.
This gives uniform exponential contraction in the
corresponding time directions, for the solutions and for the variational
equation\nobreakspace $\dot\eta=D^{2}P(z)\eta,$ $\eta=\partial_{b}z.$ By dominated convergence the curves depend
continuously differentiably on~$b$ in\nobreakspace \(\gamma + H^1,\) with derivative\nobreakspace \(\xi_{*}/Y(0)\) at
zero, the solution of the variational equation on the axis with value~\(( 0, 1 )\) at\nobreakspace \begin{math} s=0. \end{math} Since~$P$
is odd in~$x,$ the curve\nobreakspace \((-x(-s),y(-s))\) solves the same equation with the same initial value.
Hence the first component is odd in time, and the translation constraint\nobreakspace \begin{math} z-\gamma\perp\dot\gamma \end{math}
holds exactly. The component along\nobreakspace $\xi_{*}$
has derivative~\(1/Y(0)\ne0\) in~$b.$ By the inverse function theorem we may choose\nobreakspace \(b=b(r)\) such
that it equals~$r.$

For these curves the square vanishes, and with\nobreakspace \begin{math} y/r \rightarrow Y \end{math} in~$L^{2m}$ we get
\begin{equation*}
 k_{0}\lparen r \rparen - S_{*} \leq \tfrac{1}{2}\int_{\mathbb{R}}c\lparen z \rparen \,g\lparen y \rparen ^{m}\,\mathrm{d}s = \frac{r^{2m}}2\Big( \int_{\mathbb
R}c\lparen x\lparen s \rparen , 0 \rparen \,Y^{2m}\,\mathrm{d}s + o\lparen 1 \rparen \Big ),
\end{equation*}
using\nobreakspace \begin{math} g\lparen y \rparen / y^{2} \rightarrow 1 \end{math} and uniform continuity of\nobreakspace \begin{math} c \end{math} near the closed arc. For the lower bound
drop the square for the constrained minimizer, which is\nobreakspace \begin{math} \gamma + r\xi_{*} + o_{H^{1}}\lparen \vert r\vert \rparen \end{math} by
\S\ref{sec:second-jacobi-field}. It gives the same limit from below. The common limit
is\nobreakspace \ensuremath{q_{2m} / \lparen 2m \rparen ,} which is the
stated coefficient. The term\nobreakspace \begin{math} \rho g\lparen y \rparen \end{math} keeps the axis fixed. Since\nobreakspace \ensuremath{g''\lparen 0 \rparen = 2,} it adds\nobreakspace \ensuremath{\rho}
to the \begin{math} yy \end{math} entry of\nobreakspace \begin{math} \tfrac{1}{2}D^{2}V_{\rho} \end{math} on the axis and shifts the transverse eigenvalue by
exactly\nobreakspace \ensuremath{\rho.} The fixed-path argument of \S\ref{sec:second-jacobi-field}
proves (H5).

\smallskip\noindent\emph{Regularity in the transverse direction.}
We now show that~\eqref{hyp:quartic-minimum} can hold even if\nobreakspace \begin{math}V\end{math} has no Taylor expansion of
order\nobreakspace \begin{math} 2 m \end{math} transverse to the axis. The idea is to add a term of order\nobreakspace \begin{math} y^{2m} \end{math} whose coefficient
oscillates as\nobreakspace \ensuremath{y\to0,} arranged so that its integral along the relevant paths cancels.
In~\eqref{polynomial} put\nobreakspace \begin{math} c=2, \end{math}
\begin{math} p\lparen x\rparen \coloneqq 1 - x^{2}, \end{math} and\nobreakspace \begin{math} \chi = \chi_{1} - \chi_{2}, \end{math} where
\ensuremath{\chi_{j} \in C_{c}^{\infty}\lparen -1 / 2, 1 / 2 \rparen} are distinct even functions
normalized by \begin{math} \int \chi_{j} p^{2 m - 1}\,\mathrm {d} x = 1. \end{math} To\nobreakspace \begin{math} V_{\rho} \end{math} add, on this
strip,
\begin{equation*}
  \delta \chi \left ( x \right ) y^{2 m} \Phi \big( \log \left ( \left \lvert y \right \rvert / p \left ( x
    \right ) \right ) \big ), \qquad \Phi \left ( s \right ) = \frac {\sin^{2} \left ( s / 2 \right )}{\log
    \left ( \mathrm {e} / \left \lvert \sin \left ( s / 2 \right ) \right \rvert \right )}, \qquad \Phi \left (
    2 \pi k \right ) = 0,
\end{equation*}
with value zero at\nobreakspace \ensuremath{y=0.} Since\nobreakspace \ensuremath{0 \leq \Phi\le1,} for small \begin{math} \vert \delta\vert > 0 \end{math} the
coefficient~\(1 + \delta\chi \Phi\)
of~$y^{2 m}$ outside the square in~\eqref{eq:completion-of-squares} remains positive. The axis is
therefore still the unique minimizer at~\begin{math}\rho = 0.\end{math} The added term is invariant under inversion
because~\begin{math} \chi \end{math} and~\begin{math} p \end{math} are even.

\emph{Regularity.} We have \(\Phi \in C^2(\mathbb R / 2 \pi \mathbb Z).\) Away from~\begin{math} 2\pi\mathbb Z \end{math} it
is smooth. Near~\begin{math} s=0, \end{math} $\Phi(s)$ behaves like~\begin{math}(s^2/4)/\log(1/|s|)\end{math} with corresponding derivatives.
Therefore~$\Phi,\Phi'$ vanish at zero and~\begin{math} \Phi''(s)\to0 \end{math} logarithmically. For
\begin{math}s = \log( |y|/p( x ) )\end{math} we have~\begin{math} \partial_{y}s=1/y. \end{math} Differentiating twice gives
\[
  \partial_y^2 \left(y^{2 m} \Phi \left(s \right) \right)=y^{2 m-2} \big(2 m \left(2 m-1
    \right) \Phi+\left(4 m-1 \right) \Phi'+\Phi'' \big) \left(s \right),\qquad \Phi'' \left(s \right)
 \sim \left(2 \log \left(1/\left\lvert s \right\rvert \right) \right)^{-1} \quad \left(s \to 
    0 \right).
\]
The \begin{math} x \end{math}-derivatives of~\begin{math} s \end{math} are bounded for~\begin{math} \vert x\vert \le1/2. \end{math} The Hessian of the perturbation is
therefore~$\mathcal O(y^{2 m-2}),$ which tends to zero at~\begin{math} y=0, \end{math} so the potential is~\begin{math} C^2. \end{math}
Its~\begin{math} y y \end{math} entry is not
H\"older of any positive order at~$y=p(x) \mathrm e^{2 \pi k},$ $ k \in \mathbb{Z}, $
if~$\chi(x) \ne 0.$ Indeed~$\Phi, \Phi'$ are Lipschitz, while~$\Phi''( s ) - \Phi''( 0 )$ is of
order~$1/\log(1/|s|).$ As~$k \to-\infty$ these
points approach~$y=0,$ where the coefficient of order~$2 m$ has no limit.

\emph{The integral along the minimizers.} Although this coefficient oscillates wherever~$\chi(x) \ne 
0,$ its integral along
the path has a limit. Denote the actions with and without the added term by $I^\delta,I^0$ and
let~$z_r=(x_r,y_r)$ be the constrained minimizer for either action
at~$\rho = 0.$ The Jacobi operator is unchanged, since the Hessian of the perturbation vanishes on
the axis. Hence \S\ref{sec:second-jacobi-field} gives
\begin{math} z_{r} = \gamma + r \xi_{*} + o_{H^{1}}( |r| ) \end{math} in both cases, and in particular uniformly in~$s.$
On the set where~\(x_{r}( s ) \in \operatorname{supp} \chi\) the time~$s$ stays bounded, and
there~\(p( x_{r} )\) tends to~\begin{math} 1 - \tanh^{2}s = \operatorname{sech}^{2}s, \end{math} which is bounded below.
Since~\begin{math} \xi_{*}=( 0, \tfrac{\sqrt3}2\operatorname{sech}^{2}s ), \end{math}
\begin{equation*}
 \frac{|y_{r}|}{p( x_{r} )} = \frac{\sqrt{3}}2\, |r|\, ( 1 + o( 1 ) )
\end{equation*}
uniformly on this set. Thus the argument of~$\Phi$ differs from
\(\log( \sqrt{3}|r|/2 )\) by~\(o( 1 ),\)
and this number does not depend on the position. Since~$\Phi$ is
uniformly continuous, we can pull it out of the integral with an error~\(o( 1 ).\) In the remaining
integral~\begin{math} y_{r}^{2m} = r^{2m}( ( 3 / 4 )^{m}p( x_{\gamma} )^{2m} + o( 1 ) ), \end{math} where~\(x_{\gamma} = \tanh s.\) Changing
variables by~$x = \tanh s,$
\(\mathrm{d} x = p( x ) \,\mathrm{d} s,\) we obtain
\begin{equation*}
  \frac{I^{\delta} \left ( z_{r} \right ) - I^{0} \left ( z_{r} \right )}{r^{2 m}} = \frac{\delta}{2}
    \left ( 3 / 4 \right )^{m} \Phi \big( \log \left ( \sqrt{3} \left \lvert r \right \rvert / 2 \right )
    \big ) \int \chi \left ( x \right ) p \left ( x \right )^{2 m - 1}\,\mathrm{d} x + o \left ( 1 \right )
    = o \left ( 1 \right ).
\end{equation*}
The integral vanishes by the normalization of~\(\chi_{1}, \chi_{2}.\)

\emph{Comparison of the minima.} Write~\(z_{r}^{j}\) for the minimizer of~$I^{j},$
\(j \in \{0, \delta\},\) at the same constraint~$r$
of~\eqref{hyp:quartic-minimum}. Testing each minimum at the other minimizer gives
\begin{equation*}
  \left ( I^{\delta} - I^{0} \right ) \left ( z_{r}^{\delta} \right ) \leq I^{\delta} \left (
    z_{r}^{\delta} \right ) - I^{0} \left ( z_{r}^{0} \right ) \leq \left ( I^{\delta} - I^{0} \right )
    \left ( z_{r}^{0} \right ).
\end{equation*}
Both outer terms are~\(o( r^{2m} )\) by the preceding calculation. The minima therefore differ
by~\(o( r^{2m} )\) and~$q_{2 m}$ is unchanged. So is~$K$ in~\eqref{eq:quartic-prefactor}.
By~\eqref{fr:eq:dini-limit-weight} it depends only on second derivatives of~$d_ \pm$ on the axis, and
the half-line Jacobi equations that determine them are the same. The fixed-path argument of
\S\ref{sec:second-jacobi-field} gives~\eqref{hyp:eigenvalue-parameter}.

We now turn to the case where \hyperref[DM]{\textup{(M)}} fails.
For~\(\eta = \nu_{\mathrm{w}} = \nu\) this means
that~\begin{math} \nu \left ( s \right ) \log \left ( 1 / s \right ) \end{math} does not tend to zero.

\begin{proposition}\label{prop:logarithmic-wells}
Suppose \hyperref[DM]{\textup{(M)}} fails for~$\eta,\nu_{\mathrm{w}}.$ There is a planar
family satisfying~\eqref{hyp:symmetry-and-regularity}--\eqref{hyp:eigenvalue-parameter} for
each fixed~\(m \ge 2\) with these moduli up to a constant and~\(A = \mleft ( 0, x \mright )\) with
the following property at~\begin{math} \rho=0. \end{math} For each~$N \geq 1$ the set of subsequential limits of
\begin{equation*}
  \frac{M_{*}}{q_{2 m}^{1/\left(2 m \right)} h^{1-1/\left(2 m \right)}} \left(
    \varepsilon_{1} \left(h \right),\ldots,\varepsilon_{N} \left(h \right) \right)
\end{equation*}
contains a neighborhood of
\begin{math} \left ( \Lambda_1 \left ( 0 \right ), \ldots, \Lambda_N \left ( 0 \right ) \right ). \end{math} Here we
use only sequences~$ h \downarrow 0 $ on which the first~\begin{math} N \end{math} positive crossings are simple.
\end{proposition}
\begin{proof}
We perturb the distance near the wells and recover the potential from the eikonal
equation~\(V = |\nabla d|^{2}.\) At~$\rho = 0$ the distance on the
section is unchanged, but its Laplacian enters the transport of the amplitude. By arranging
for small changes to accumulate over long times we obtain different weights in the same
integral~\eqref{quartic} along different sequences of~\begin{math} h. \end{math}

The proof has eight steps. Step~1 extracts scales~\begin{math} a_{i} = \mathrm {e}^{-L_{i}}\to0 \end{math} and cutoffs~\(\chi_i\)
from the failure of (M). Step~2 defines the
perturbed distance, Step~3 bounds its derivatives and moduli, and Step~4 verifies the hypotheses. In
Step~5 we follow the
trajectories from the section towards the well and in Step~6 we compute the amplitude along them.
Step~7 finds the limit of the normalized gap, which has an additional weight~$T_1'.$ Step~8 shows that
these weights move the first~$ N $ zeros independently.

In this proof~$\chi_i,\chi$ are functions unrelated to the cutoff on the section, $b_{i},c_{i}$ are
defined in Step~1, $T$ without an index is the final time of the trajectories and~$T_s$ denotes a flow on~$\mathbb R.$ Constants~$C_z$ and~$\mathcal O_{z}$
may depend on a point~$z \in \mathbb R$ but not on~$i.$

\smallskip\noindent\emph{Step 1: scales and cutoffs.}
We may take~$r_0\le1$ and extend the moduli constantly past~$r_{0}.$ This changes the integral in
(M) by~\(o( 1 ).\) With~\(s = \mathrm{e}^{-m L},\)
\(u = \mathrm{e}^{-v}\) in~\eqref{DM}, failure of \hyperref[DM]{\textup{(M)}} means that
\begin{equation*}
 \int_{0}^{mL}\min\{\nu_{\mathrm{w}}( \mathrm{e}^{-mL} ), \eta( \mathrm{e}^{-v} )\}\,\mathrm{d}v
\end{equation*}
does not tend to zero as~$L \to \infty.$ Hence there are~\(b_{*}>0\) and~\(L_{i} \to \infty\) for which
this integral is at least~$b_{*}.$ Replace~\begin{math} \nu_{\mathrm{w}}( \mathrm{e}^{-mL_{i}} ) \end{math} by a smaller
number~\(c_{i}>0.\) By continuity we can choose it such that
the integral is exactly~$b_{*}$:
\begin{equation*}
  c_{i} \leq \nu_{\mathrm{w}} \left ( \mathrm{e}^{-m L_{i}} \right ), \qquad b_{i} \left ( v \right )
    \coloneqq \min \left ( c_{i}, \eta \left ( \mathrm{e}^{-v} \right ) \right ), \qquad \int_{0}^{m
    L_{i}} b_{i} \left ( v \right ) \,\mathrm{d} v = b_{*} > 0.
\end{equation*}
The functions~$b_{i}$ are decreasing, and~\begin{math} c_{i} \leq \nu_{\mathrm{w}}( \mathrm{e}^{-mL_{i}} )\to0. \end{math} After
passing to a subsequence we have~\begin{math} L_{i} > 20 m L_{i - 1}, \end{math} \(c_{i} \downarrow 0\) and~\(c_{i} L_{i -
1} \to 0.\) Since~\(b_{i} \leq c_{i},\) the normalization also gives
\begin{equation}\label{eq:p4-ci}
 c_{i} \geq \frac{b_{*}}{mL_{i}} .
\end{equation}

Put \begin{math} I_{i} \coloneqq ( 2 m L_{i - 1} + 1, L_{i} / 2 - 1 ). \end{math} We claim
\begin{math} \int_{I_{i}} b_{i} \geq b_{*} / ( 2 m ) - o( 1 ). \end{math} Indeed~\([0, L_{i} / 2]\) is the
first fraction~\(1 / ( 2 m )\) of~\([0, m L_{i}]\) and carries at least this fraction
of the mass since~$b_{i}$ is decreasing. The parts of~\([0, L_{i} / 2]\) outside~$I_{i}$ have total
length~\(2mL_{i - 1} + 2\) and cost at most
\begin{math} ( 2 m L_{i - 1} + 2 ) c_{i} = o( 1 ). \end{math}
Convolve~\(\mathbf{1}_{I_{i}} b_{i}\) with a fixed smooth probability density supported
in~\(( -1, 1 )\) and multiply by a constant such that the mass becomes two. This constant is bounded, by
the claim. For large~$i$ we obtain
\begin{equation*}
  0 \leq \chi_{i} \in C_{c}^{\infty} \left ( \left ( 2 m L_{i - 1}, L_{i} / 2 \right ) \right ), \qquad
    \left \lvert \chi_{i}^{\left ( j \right )} \left ( v \right ) \right \rvert \leq C_{j} b_{i} \left ( v
    \right ).
\end{equation*}
For the last bound let the derivatives fall on the density. This gives~\begin{math} |\chi_{i}^{( j )}( v )| \leq 
C_{j}\sup_{|v'-v|<1}b_{i}( v' ) \leq C_{j}b_{i}( v - 1 ), \end{math} and~\begin{math} b_{i}( v - 1 ) \leq \mathrm{e}\, b_{i}( v ) \end{math}
since~\begin{math} \eta( \mathrm{e}\,u ) \leq \mathrm{e}\,\eta( u ) \end{math} by
concavity. We discard finitely many~$i$ and use only large indices below. The supports of
the~$\chi_{i}$ are disjoint because~\begin{math} L_{i} / 2<2mL_{i}. \end{math}

Let~$\mathcal{B}$ consist of real even
\begin{math} \varphi \in C_{c}^{\infty}( \{ 1 / 16 < |z| < 2 \} ) \end{math}
with~\begin{math} \|\varphi\|_{C^{4}} < 1. \end{math} This set is separable in~$C^{4},$ since
\begin{math} \varphi \mapsto ( \varphi, \ldots, \varphi^{( 4 )} ) \end{math} embeds it isometrically into the separable space
\begin{math} C([-2,2])^5 \end{math} and subsets of separable metric spaces are separable. We choose the
sequence~$\varphi_{i}$ by repeating each element of a countable
dense set infinitely often. Then every~$ \varphi \in \mathcal{B} $ is the limit in~$C^4$ of a subsequence.

\smallskip\noindent\emph{Step 2: the perturbed distance.}
For~\eqref{polynomial} with~$c=2$ let~\begin{math} d^{\circ} \end{math} be the distance from the left well~$(-1,0)$
at~$\rho=0.$ It is smooth near the well and near the axis. The
transverse Jacobi field is proportional to \(p=1-x^{2}.\) Thus~\(y/p\) measures the
transverse displacement relative to its linear decay towards the well.
With~$a_i=\mathrm e^{-L_i}$ we prescribe
\begin{equation}\label{eq:p4-perturbed-distance}
  d \coloneqq d^{\circ} + \delta \sum_{i} ( a_{i} p )^{2} \chi_{i}( -\log p )\,
    \varphi_{i}( y / ( a_{i} p ) ), \qquad - 1 < x < 0,
\end{equation}
extending~\(d - d^{\circ}\) by zero. Fix~$\delta > 0$ small. Change~$V_{0}$
to~\(|\nabla d|^{2}\) near~\(( -1, 0 ),\) reflect the result in~$x = 0$
and add~$\rho y^{2}.$ As~\(|\nabla d^{\circ}|^{2}\) is the original potential, nothing changes off the
supports of the summands and their reflections.

We locate the supports. On the support of the~$i$th summand~\begin{math} 2mL_{i - 1}<-\log p<L_{i} / 2, \end{math} that is
\begin{equation*}
 \sqrt{a_{i}} \leq p \leq a_{i - 1}^{2m}, \qquad \tfrac1{16}a_{i}p \leq |y|\le2a_{i}p .
\end{equation*}
In particular~$p$ is small and~$x<0,$ so all supports lie in the ball about the left well. They are
disjoint and accumulate only at~\(( -1, 0 ),\) and no support meets the axis.
Moreover~\begin{math} p = ( 1 + x )( 1 - x ) \end{math} satisfies~\(1 + x \leq p\le2( 1 + x )\) for~\(-1 \leq x\le0,\) so~$p$ is comparable
to the distance to the well at points of the supports.

\smallskip\noindent\emph{Step 3: derivative bounds and moduli.} We claim that on the~$i$th support, for
either change~\(q = d - d^{\circ}\) or
\begin{math} q = |\nabla d|^{2} - |\nabla d^{\circ}|^{2}, \end{math}
\begin{equation}\label{eq:profile-bounds}
  \left \lvert \partial_{ x }^{ j } \partial_{ y }^{ k } q \right \rvert \leq C \left \lvert \delta
    \right \rvert p^{ -j } \left ( a_{ i } p \right )^{ 2 - k } b_{ i } \left ( -\log p \right ), \qquad j + k
 \leq 3.
\end{equation}
Put~\begin{math} \Xi = d - d^{\circ}. \end{math} It is a product of~\begin{math} (a_{i}p)^2 \end{math} with functions of the variables~\begin{math} -\log p \end{math}
and~\begin{math} y/\lparen a_{i} p\rparen . \end{math} An \begin{math} x \end{math}-derivative of~\begin{math} p, \end{math} of~\begin{math} -\log p \end{math} or of~\begin{math} y/\lparen a_{i}p\rparen \end{math} produces at most a
factor~\begin{math} \mathcal{O}( 1 / p ), \end{math} since~\( |p'|\le2 \)
and~\begin{math} y / ( a_{i}p ) \end{math} is bounded. A \(y\)-derivative of~\begin{math} y/(a_{i}p) \end{math} is~\begin{math} 1 / ( a_{i}p ). \end{math} The derivatives
of~\begin{math} \chi_{i} \end{math} are bounded by~\begin{math} b_i. \end{math} This proves the bound for~$\Xi,$ in fact for all~\begin{math} j+k\le4. \end{math} For
the potential use
\begin{equation*}
  \left \lvert \nabla d \right \rvert^{ 2 } - \left \lvert \nabla d^{ \circ } \right \rvert^{ 2 } = 2
    d_{ x }^{ \circ } \Xi_{ x } + 2 d_{ y }^{ \circ } \Xi_{ y } + \left \lvert \nabla \Xi \right \rvert^{ 2 }.
\end{equation*}
On the axis~\begin{math} d_{x}^{\circ}( x, 0 ) = \dot x = p, \end{math} and evenness in~\begin{math} y \end{math} gives
\begin{math} d_{x}^{\circ}=p+\mathcal{O}(y^{2}) \end{math} and~\begin{math} d_{y}^{\circ} = \mathcal{O}\lparen y \rparen . \end{math} The bound
for~\(\Xi_x\) has the additional factor~\begin{math} p^{-1}, \end{math} which is compensated by~\begin{math} d_x^\circ=\mathcal{O}(p), \end{math}
and that for~\begin{math} \Xi_y \end{math} has the additional factor~\begin{math} \lparen a_{i}p \rparen ^{-1}, \end{math} which is compensated
by~\begin{math} d_{y}^{\circ} = \mathcal {O}( a_{i}p ). \end{math} Derivatives of the smooth functions~\begin{math} d_x^\circ,d_y^\circ \end{math} lose no
more than the allowed factors: each \begin{math} y \end{math}-derivative of~$d_y^\circ$ and each \begin{math} x \end{math}-derivative
of~$d_x^\circ$ is bounded, \begin{math} \partial_{y}d_x^\circ=\mathcal O(y) \end{math} and~\begin{math} \partial_{ x }^{ j }d_{ y }^{ \circ } = \mathcal
O( y ). \end{math} The quadratic term satisfies the bound
because~\begin{math} \Xi_{x}^{2} + \Xi_{y}^{2} \le C\delta^{2}( a_{i}p )^{2}b_{i}^{2}. \end{math} The product rule now
gives~\eqref{eq:profile-bounds} for the potential with at most four derivatives of~$\varphi_{ i }.$

\emph{Size of the Hessians.} For~$j + k = 2$ the right side of~\eqref{eq:profile-bounds} is at
most~\begin{math}C\delta b_{i}( -\log p ) \leq C\min\{c_{i}, \eta( p )\}.\end{math} Hence the Hessians
of both changes tend to zero at the accumulation point~\begin{math} ( -1, 0 ), \end{math} so~\begin{math} d \end{math} and the new potential
are~$C^{ 2 },$ and the Hessians at the well are unchanged. They differ from their values at the well by
at most~\begin{math} C\eta\lparen \vert X - \lparen -1,0\rparen \vert \rparen . \end{math}

\emph{Oscillation.} For~\(j + k = 3\) the right side of~\eqref{eq:profile-bounds} is at
most~\begin{math} C(a_{i}p)^{-1}b_{i} \leq Cc_{i}/a_{i}^{2}. \end{math} The Hessian of one summand, extended by zero, therefore
oscillates over distance~$s$ by at most
\begin{math} C c_{i} \min( 1, s / a_{i}^{2} ). \end{math} This is at most~\begin{math} C \nu_{\mathrm{w}}\lparen s \rparen . \end{math} Recall
that~\begin{math} c_{i} \leq \nu_{\mathrm{w}}\lparen a_{i}^{m} \rparen \leq \nu_{\mathrm{w}}\lparen a_{i}^{2} \rparen . \end{math} For~\begin{math} s \geq a_{i}^{2} \end{math} this suffices.
For~\begin{math} s<a_{i}^{2} \end{math} use~\begin{math} \nu_{\mathrm{w}}(s) \geq (s/a_{i}^{2})\nu_{\mathrm{w}}(a_{i}^{2}),\end{math} which holds by
concavity. At most two summands enter the difference between two points, because the supports are
disjoint. The moduli~\begin{math} C\eta \end{math} and~\begin{math} C\nu_{\mathrm {w}} \end{math} are thus admissible for the new family, since
they also bound the
smooth background by~\begin{math} \eta( s ), \nu_{\mathrm {w}}( s ) \geq s. \end{math}

\emph{A smaller modulus.} At the scales considered below we need a better bound than~\begin{math} \nu_{\mathrm
w}. \end{math} We can in fact use the modulus
\begin{equation*}
  \widetilde{\nu} \left ( s \right ) \coloneqq C \min \left\{ \nu_{\mathrm{w}} \left ( s \right ),
    \inf_{i} \left ( c_{i} + \mathrm{e}^{2 L_{i - 1}} s \right ) \right\}.
\end{equation*}
Indeed fix~$i.$ The summands with index~$k<i$ have Hessians with Lipschitz constant
\begin{math} \mathcal{O}( a_{k}^{-2} ) = \mathcal{O}( \mathrm{e}^{2 L_{i - 1}} ), \end{math} and those with~$k \geq i$ have disjoint
supports and Hessians
of size \(\mathcal{O}( c_{i} ).\) The function~$\widetilde\nu$ is increasing and concave as an infimum
of such functions, it is at least~$s$ for small~$s,$ and it tends to zero at zero
because~\(c_{i}\to0.\) In particular
\begin{equation}\label{eq:p4-nu-tilde}
 \widetilde{\nu}( a_{i} ) \leq C( c_{i} + \mathrm{e}^{2L_{i - 1} - L_{i}} ) = \mathcal{O}( c_{i} )
\end{equation}
since~\begin{math} L_{i - 1}<L_{i} / ( 20m ) \end{math} and~\begin{math} c_{i} \geq b_{*} / ( m L_{i} ) \end{math} by~\eqref{eq:p4-ci}. We apply the results of
\S\S\ref{sec:agmon-distance}--\ref{sec:weak-magnetic-fields} to the new family with~$\widetilde{\nu}$ as the
common modulus~$\omega$ in~\eqref{eq:endpoint-rate} and as the modulus~$\nu_{\mathrm{w}}$ at the
wells, and with the minimum of~$C \eta$
and~$\widetilde{\nu}$ in place of~$\eta.$ Away from the wells the family is smooth and the field is
constant, so~$\omega = \widetilde\nu$ is allowed after increasing~$C.$

\smallskip\noindent\emph{Step 4: the hypotheses.}
By Step~3 the two wells are unchanged. As no support meets the axis, neither is the Jacobi operator on
the axis.

We verify that~$d$ is the distance~$d_{-}$ from the left well near the section. Let~\(\mathcal {T}\) be
a tube about the axis from the left well to a neighborhood of the section, on which~\begin{math} d \end{math} is defined
and~$\vert \nabla d\vert ^{2}=V_{0}.$
Along any arc~$ \sigma $ in~$\mathcal T$ from the left well to a point~$X,$
\[
 \int\sqrt{V_0(\sigma)}\,|\dot\sigma|\,\mathrm{d}s=\int|\nabla d(\sigma)|\,|\dot\sigma|\,\mathrm
ds \ge \int\nabla d(\sigma)\cdot\dot\sigma\,\mathrm{d}s=d(X),
\]
so it has length at least~\(d(X).\) Equality holds for the curves of the flow of~$\nabla d.$ The
Hessian of~\(d\) near the well differs from that of~\begin{math} d^{\circ} \end{math} by~\(\mathcal O(\delta).\) For
small\nobreakspace \(\delta\) a well ball remains strictly convex for\nobreakspace \(d,\)
and the flow of\nobreakspace \(-2 \nabla d\) from the section still enters it and converges to the well. Every point
near the section thus has an arc in\nobreakspace \(\mathcal {T}\) of length\nobreakspace \(d( X ).\) It remains to exclude shorter
arcs leaving\nobreakspace \(\mathcal T.\) At\nobreakspace \( \delta=0 \) the minimizing segment to\nobreakspace \(\lparen 0,0\rparen\)
is unique. By the compactness statement in Lemma~\ref{lem:geodesic}, for small\nobreakspace \(\delta\) all
minimizing segments to points of the section near zero stay in\nobreakspace \(\mathcal {T}.\) Hence\nobreakspace \(d = d_{-}\) there.

The same compactness argument puts every minimizing
path between the wells through the part of the section near zero. There the perturbation vanishes,
so\nobreakspace \(d_{-} = d^{\circ}\) and by reflection\nobreakspace \begin{math} d_{+} \end{math} is unchanged as well. The function\nobreakspace \begin{math} d_{-} + d_{+} \end{math} on this
part of the section is therefore the one for~\eqref{polynomial}, with its only minimum at zero. Thus the axis
still uniquely minimizes, and the function\nobreakspace \begin{math} f\lparen r, 0\rparen \end{math} of Lemma~\ref{lem:reduced-action} is unchanged.
The equivalence at\nobreakspace \(\rho=0\) in that lemma gives~\eqref{hyp:quartic-minimum} with the same\nobreakspace \begin{math} q_{2m}, \end{math}
and~\eqref{hyp:eigenvalue-parameter}
follows from the fixed-path argument of
\S\ref{sec:second-jacobi-field}, since\nobreakspace \(\rho\) enters only through\nobreakspace \(\rho y^2.\) The remaining
hypotheses are clear from the construction. In particular the potential is even in each coordinate,
hence invariant under\nobreakspace \(R=-I,\) and\nobreakspace \(V_{\rho}\) is unchanged at infinity.

\smallskip\noindent\emph{Step 5: the trajectories.}
Fix\nobreakspace \(\varphi \in \mathcal {B}\) and take a subsequence\nobreakspace \begin{math} \varphi_{i} \to \varphi \end{math} in\nobreakspace \(C^4.\) All
limits below are along this subsequence.
At\nobreakspace \(\rho=0\) the \hyperlink{width}{section
scale} is\nobreakspace \(w = \lparen h / q_{2 m} \rparen ^{1 / \lparen 2 m \rparen }.\) Choose\nobreakspace \begin{math} h = h_{i} \end{math} so
that\nobreakspace \begin{math} a \coloneqq \sqrt{3}\,w / 2 = a_{i}. \end{math} Then\nobreakspace \(\ell = \sqrt {h} \asymp a^{m}.\)
Since\nobreakspace \(e = \lparen 0, \sqrt3 / 2 \rparen ,\) the point
of scaled section coordinate\nobreakspace \(z\) is\nobreakspace \(( 0, a z ).\)
Follow\nobreakspace \(X_{t}\lparen z \rparen = \lparen x\lparen t \rparen , y\lparen t \rparen \rparen\) from
this point by \(\dot{X} = -2 \nabla d\) up to\nobreakspace \(T = ( m - 1 ) L_{i} / 4.\)

\emph{Equations.} Put\nobreakspace \( u = y / p \) and\nobreakspace \( v = -\log p. \) Then\nobreakspace \( \dot{v} = 2 x \dot{x} / p \) and\nobreakspace \(\dot {u} =
\dot {y} / p + u \dot {v}.\)
Insert
\begin{equation*}
 \dot{x}=-2d_{x}, \quad \dot{y}=-2d_{y}, \qquad d_{x}^{\circ} = p + \mathcal{O}\lparen y^{2} \rparen , \qquad
d_{y}^{\circ} = -2 x y + \mathcal{O}\lparen y^{3} \rparen .
\end{equation*}
The coefficient\nobreakspace \begin{math} -2x \end{math} is the second derivative computed in \S\ref{sec:quartic-example}. Without the
perturbation\nobreakspace \begin{math} \dot{v}=-4x + \mathcal{O}\lparen y^{2} / p \rparen \end{math} and\nobreakspace \begin{math} \dot{y} / p = 4xu + \mathcal{O}\lparen \vert u\vert ^{3} \rparen , \end{math} so the two terms
linear in\nobreakspace \begin{math} u \end{math} cancel in\nobreakspace \begin{math} \dot {u} = \dot {y} / p + u\dot {v}. \end{math}
The perturbation adds~\begin{math} -2\Xi_{y} / p=-2\delta a_{k}\chi_{k}( v )\varphi_{k}'( u / a_{k} ) \end{math} to~$\dot{y} / p$ on the~$k$th
support, and~\begin{math} \Xi_{x} / p = \mathcal{O}( a_{k}^{2} ) = \mathcal{O}( u^{2} ) \end{math} there. Since~\begin{math} y^{2} / p = u^{2}p \leq u^{2}, \end{math} this gives
\begin{equation}\label{eq:profile-flow}
  \dot{v} = -4 x + \mathcal{O} \left ( u^{2} \right ), \qquad \dot{u} = -2 \delta \sum_{k} a_{k} \chi_{k} \left (
    v \right ) \varphi_{k}' \left ( u / a_{k} \right ) + \mathcal{O} \left ( \left \lvert u \right \rvert^{3}
    \right ).
\end{equation}

\emph{Size of~$u.$} Fix~$z \neq 0.$ Then~\begin{math} |u( 0 )|=a|z|. \end{math} Stop at the first time at which
\begin{math} |\log( |u|/|a z| )| = C_{z}, \end{math}
with~$C_{z}$ to be chosen. Until then~$|u|$ lies between fixed multiples of~\(a = a_{i}.\) On the~$k$th
support~$|u|$ is comparable to~$a_{k},$ and~\(a_{i\pm1} / a_{i}\) tends to~$0$ or~$\infty.$ So for
large~$i$ only~$k = i$ can contribute.
Where~\(\chi_{i}( v ) \neq 0\) we have~\begin{math} p \leq a_{i - 1}^{2m}\to0, \end{math} hence~$x \to - 1$ and \(\dot{v} = 4 +
o( 1 ).\) Moreover~\(\dot{x} \leq - p<0,\) so~$v$ passes through the support of~$\chi_{i}$ once, increasingly, and
\begin{equation*}
 \int_{0}^{t} \chi_{i}( v( \tau ) ) \,\mathrm{d} \tau \leq \int\chi_{i}( v )\,\frac{\mathrm{d}v}{4 + o( 1 )} \leq 1 .
\end{equation*}
By~\eqref{eq:profile-flow}, \begin{math} |( \log |u| )'| \leq C \chi_{i}( v ) + C u^{2}, \end{math} since~\(\varphi_{i}'( u / a ) = 0\)
unless~\(|u / a|\ge1 / 16.\) Integration gives
\begin{equation*}
 |\log( |u( t )|/|az| )| \leq C + C\mathrm{e}^{2C_{z}}z^{2}a^{2}T,
\end{equation*}
where the first~$C$ does not depend on~$C_{z}.$ Choose~$C_{z}$
larger than this constant plus one. As~\(a^{2}T\to0,\) for large~$i$ the stopping condition is never
met on~\([0, T].\) Thus \(|u| \asymp_{z} a\)
throughout.

\emph{Position at time~$t.$} By the contraction estimate~\eqref{eq:contraction-of-flow},
\begin{math} \int_{0}^{T} ( 1 + x ) \,\mathrm{d} t = \mathcal{O}( 1 ). \end{math} Integrating~\begin{math} \dot{v} = 4 - 4( 1 + x ) + \mathcal
O( u^{2} ) \end{math} with~\(v( 0 ) = 0\) gives
\begin{equation}\label{eq:p4-v}
v( t ) = 4 t + \mathcal{O}_{z}( 1 ), \qquad 1 + x \leq p = \mathrm{e}^{-v}\asymp_{z}\mathrm{e}^{-4t}.
\end{equation}
On the axis the trajectory is~\(x=-\tanh( 2t ).\) We compare with it. By~\(p = 1 - x^{2}\) the function
\begin{math} r( t ) = x( t ) + \tanh( 2 t ) \end{math} satisfies
\begin{equation*}
 \dot{r}=-2( 1 - x^{2} ) + 2( 1 - \tanh^{2}( 2t ) ) + \mathcal{O}( y^{2}+|\Xi_{x}| ) = 2 ( x - \tanh( 2 t ) )\, r +
\mathcal{O}_{z}( a^{2} p ), \qquad r( 0 ) = 0 .
\end{equation*}
By~\eqref{eq:p4-v} the coefficient~\begin{math} 2( x - \tanh( 2t ) )=-4 + 2( 1 + x ) + 2( 1 - \tanh( 2t ) ) \end{math} of~$r$
is~\begin{math} -4 + \mathcal{O}_{z}( \mathrm{e}^{-4 t} ). \end{math} Variation of constants gives
\begin{equation*}
 |r( t )| \leq C_{z}\int_{0}^{t}\mathrm{e}^{-4( t - \tau )}a^{2}\mathrm{e}^{-4\tau}\,\mathrm{d}\tau = C_{z}\, t\, a^{2}
\mathrm{e}^{-4 t}.
\end{equation*}
At~$t = T$ we have~\begin{math} \mathrm{e}^{-4T} = \mathrm{e}^{-( m - 1 )L_{i}} = a^{m - 1}, \end{math} so
\(p \asymp_{z} a^{m - 1}\) and~\begin{math} y = p u = \mathcal{O}_{z}( a^{m} ). \end{math} Also~\begin{math} r( T ) = \mathcal
O_{z}( Ta^{m + 1} ). \end{math} Hence
\begin{equation}\label{eq:p4-endpoints}
 |X_{T}( z ) - X_{T}( 0 )| = \mathcal{O}_{z}( \ell ).
\end{equation}

\emph{Limit of~$u / a.$}
Let~$T_{s}$ be the flow of~$-\delta \varphi'$ on~$\mathbb{R},$ i.e.,
\begin{math} \partial_{s}T_{s}( z )=-\delta\varphi'( T_{s}( z ) ) \end{math} and~\(T_{0}( z ) = z.\) Put
\begin{math} \mathsf s( t ) \coloneqq 2 \int_{0}^{t} \chi_{i}( v( \tau ) ) \,\mathrm{d} \tau. \end{math}
As~\begin{math} v( T ) = ( m - 1 ) L_{i} + \mathcal{O}_{z}( 1 )>L_{i} / 2, \end{math} the orbit has
traversed the support of~$\chi_{i}$ at time~$T.$ There~\(\dot{v} = 4 + o( 1 ),\) so
\begin{equation*}
 \mathsf s( T ) = 2\int\chi_{i}( v )\,\frac{\mathrm{d}v}{\dot{v}} = ( \tfrac{1}{2} + o( 1 ) ) \int \chi_{i} = 1 + o( 1 ).
\end{equation*}
This explains the choice of mass two. By~\eqref{eq:profile-flow},
\begin{equation*}
 \partial_{t}( u / a ) = -\delta \dot{\mathsf s}\,\varphi_{i}'( u / a ) + \mathcal{O}_{z}( a^{2} ), \qquad
 \partial_{t}T_{\mathsf s( t )}( z )=-\delta\dot{\mathsf s}\,\varphi'( T_{\mathsf s( t )}( z ) ),
\end{equation*}
and both functions equal~$z$ at~$t = 0.$
For~\begin{math} E( t ) = |u( t ) / a - T_{\mathsf s( t )}( z )| \end{math} we subtract the two integral equations and
insert~\(\pm \varphi'( u / a ).\) As~$\varphi'$ is Lipschitz with constant one,
\begin{equation*}
  E( t ) \leq C_{z} T a^{2} + \delta\, \mathsf s( T ) \|\varphi_{i}' - \varphi'\|_{\infty} + C \int_{0}^{t}
E( \tau ) \,\dot{\mathsf s}( \tau ) \,\mathrm{d} \tau.
\end{equation*}
Since~$\mathsf s( T )$ is bounded, Gronwall's inequality costs only the bounded factor~\(\exp( C \mathsf
s( T ) )\) and gives
\begin{equation}\label{eq:p4-gronwall}
  \sup_{0 \leq t \leq T} |u( t ) / a - T_{\mathsf s( t )}( z )| \leq C_{z}( T a^{2} + \|\varphi_{i}' -
\varphi'\|_{\infty} ) = o( 1 ).
\end{equation}

\smallskip\noindent\emph{Step 6: the amplitude.}
We compute the difference of~\(\psi = \log b_{-, h}\) at the points~\(( 0, az )\) and~\(( 0, 0 )\) by
integrating the transport equation along the two trajectories. The error in the averaged
equation~\eqref{eq:averaged-transport} is of
order~\(b_{i}( 4 t ),\) whose time integral does not tend to zero. We gain an extra small factor by
averaging against a Gaussian adapted to the well. This
cancels the linear part \begin{math} D^{2} d( -1, 0 ) Y = 2 Y \end{math} of the drift against the Laplacian. Let
\begin{equation*}
  P_{\ell} f \left ( X \right ) = \frac{\int f \left ( X + Y \right ) \zeta \left ( Y \right )
    \mathrm{e}^{-2 \left \lvert Y \right \rvert^{2} / h}\,\mathrm{d} Y}{\int \zeta \left ( Y \right )
    \mathrm{e}^{-2 \left \lvert Y \right \rvert^{2} / h}\,\mathrm{d} Y},
\end{equation*}
where~$\zeta$ is a smooth cutoff equal to one near zero with small support.

\emph{The averaged equation.} Put
\begin{math} R_{X}( X + Y ) = \nabla d( X + Y ) - \nabla d( X ) - 2 Y. \end{math} We claim that along~\(X = X_{t}( z )\)
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} t} P_{\ell} \psi \left ( X \right ) = P_{\ell} \Delta d \left ( X
    \right ) - \mu_{0} / h + P_{\ell} \left ( 2 R_{X} \cdot \nabla \psi - h \left \lvert \nabla \psi
    \right \rvert^{2} \right ) \left ( X \right ) + \mathcal{O} \left ( \mathrm{e}^{-c / h} \right ).
\end{equation*}
Since~\(\dot{X}=-2\nabla d( X ),\) differentiation under the integral gives
\begin{equation*}
 \frac{\mathrm{d}}{\mathrm{d}t}P_{\ell}\psi( X ) = P_{\ell}( -2\nabla d( X )\cdot\nabla\psi )( X ), \qquad
 -2\nabla d( X )=-2\nabla d( X + Y ) + 2R_{X}( X + Y ) + 4Y .
\end{equation*}
Now insert the equation~\eqref{eq:logarithmic-equation} for~$\psi$ at~$X + Y,$
\begin{equation*}
 -2\nabla d\cdot\nabla\psi = \Delta d - \mu_{0} / h - h|\nabla\psi|^{2} - h\Delta\psi .
\end{equation*}
Finally integrate by parts in~\begin{math} P_\ell\Delta\psi. \end{math} A derivative of the Gaussian produces~$-4Y / h,$ hence
\begin{equation*}
 h P_\ell \Delta \psi(X)=4 P_\ell((\cdot-X) \cdot \nabla \psi)(X)+\mathcal O(\mathrm e^{-c/h}),
\end{equation*}
where the error comes from the gradient of the cutoff, on whose support the Gaussian is exponentially
small. The term~\begin{math} 4P_{\ell}( Y\cdot\nabla\psi ) \end{math} from the drift cancels this one, and the claim follows.

\emph{The errors.} Put~\begin{math} b = b_{i}( 4 t ) = \min\{c_{i}, \eta( \mathrm{e}^{-4t} )\} \end{math} and~\begin{math} \eta_{t} =
\eta( \mathrm{e}^{-4 t} ). \end{math} By Step~5,
$\vert X - \lparen -1, 0 \rparen \vert + \ell = \mathcal{O}_{z}\lparen \mathrm{e}^{-4 t} \rparen$ for~\begin{math} t \leq T, \end{math} since~\(\ell \asymp a^{m} \leq 
\mathrm{e}^{-4T}.\) Also \begin{math} \widetilde{\nu}( \ell ) = \mathcal{O}( c_{i} ) \end{math} by~\eqref{eq:p4-nu-tilde}. The
gradient bound~\eqref{eq:logarithmic-derivative} with the moduli~\(\widetilde\nu, C\eta\) and concavity,
\begin{math} \eta( C_{z}\mathrm{e}^{-4t}+|Y| ) \leq C_{z}( 1+|Y|/\ell )\eta_{t}, \end{math} give the first of the bounds
\begin{displaymath}
  \ell \left \lvert \nabla \psi \left ( X + Y \right ) \right \rvert \leq C_{z} \left ( 1 + \left \lvert Y
    \right \rvert / \ell \right ) b, \qquad \left \lvert R_{X} \left ( X + Y \right ) \right \rvert \leq 
    C_{z} \left \lvert Y \right \rvert \left ( 1 + \left \lvert Y \right \rvert / \ell \right ) \eta_{t}.
\end{displaymath}
For the second, \begin{math} R_{X}\lparen X + Y \rparen \end{math} is the integral of~\begin{math} ( D^{2}d( X + \tau Y ) - 2I )Y \end{math} over~\begin{math} 0 \le \tau\le1, \end{math}
and~\begin{math} \|D^{2}d - 2I\| \leq C\eta( |\cdot - ( -1, 0 )| ) \end{math} by the size of the Hessians in Step~3. For bounded times,
when~\begin{math} X \end{math} need not be near the well, both bounds remain true. The first follows
from~\begin{math} \ell|\nabla\psi| \le Cs_{h} = C\widetilde\nu( \ell ) = \mathcal{O}( c_{i} ), \end{math}
because then~\begin{math} b \ge c\,c_i, \end{math} and the second because~\begin{math} \eta_t \ge c. \end{math}

The moments of~\begin{math} |Y|/\ell \end{math} under the Gaussian weight are bounded. Consequently
\begin{math} \vert P_{\ell} \psi-\psi\vert \lparen X\rparen =\mathcal{O}_{z}\lparen c_{i}\rparen , \end{math} and the average
involving~\begin{math} R_X \end{math} and~\begin{math} h|\nabla \psi|^{ 2 }=|\ell\nabla\psi|^{ 2 } \end{math} is
\begin{math} \mathcal{O}_{z}\lparen b \eta_{t}+b^{2}\rparen =\mathcal{O}_{z}\lparen b\eta_{t}\rparen , \end{math} since~\begin{math} b \leq \eta_{t}. \end{math} Its time integral
is~\begin{math} o( 1 ). \end{math} Indeed for each fixed~\begin{math} t_{0} \end{math}
\begin{equation*}
 \int_{0}^{T}b\,\eta_{t}\,\mathrm{d}t \leq t_{0}\,c_{i}\,\eta\lparen 1 \rparen + \sup_{t \geq t_{0}}\eta_{t}\int_{0}^{T}b\,\mathrm{d}t, \qquad
 \int_{0}^{T} b\,\mathrm{d} t = \tfrac{1}{4}\int_{0}^{\lparen m - 1 \rparen L_{i}}b_{i}\lparen v \rparen \,\mathrm{d}v \leq \tfrac{b_{*}}4 .
\end{equation*}
Let~\begin{math} i \to \infty \end{math} and then~\begin{math} t_{0} \to \infty. \end{math}

\emph{Difference of the two trajectories.}
Subtract the averaged equations at~\begin{math} X_{t}( z ) \end{math} and~\begin{math} X_{t}\lparen 0 \rparen . \end{math} The constant~\begin{math} \mu_{0} / h \end{math} drops out,
and we have to integrate
\begin{equation*} 
 P_{\ell}\Delta d( X_{t}( z ) ) - P_{\ell}\Delta d( X_{t}( 0 ) ), \qquad \Delta d = \Delta d^{\circ} + \Delta \Xi .
 \end{equation*}
The function~\begin{math} \Delta d^{\circ} \end{math} is Lipschitz and~\begin{math} \vert X_{t}\lparen z \rparen - X_{t}\lparen 0 \rparen \vert \leq \vert r\lparen t \rparen \vert +\vert y\lparen t \rparen \vert =\mathcal{O}_{z}\lparen a \rparen \end{math}
by Step~5, so its contribution is \begin{math} \mathcal O_{z}( T a ) = o( 1 ). \end{math}

In the terms with~\(\Delta \Xi\) restrict the average
to~\begin{math} |Y| \leq \ell L_{i}. \end{math} As~\begin{math} \Delta \Xi \end{math} is bounded, this costs
\begin{math} \mathcal{O}( T \mathrm{e}^{-c' L_{i}^{2}} ) = o( 1 ). \end{math} By~\eqref{eq:p4-v} we have~\begin{math} p \ge c_{z}a^{m-1} \end{math}
along both trajectories, which is much larger than~\begin{math} \ell L_{i} \asymp a^{m}L_{i}. \end{math} At the displaced
points~\begin{math} X + Y \end{math} therefore still~\begin{math} p \geq c_{z} a^{m - 1}, \end{math} and
\begin{math} |y|/p \le C_{z}( a + a^{m}L_{i} / a^{m - 1} ) \le C_{z}a L_{i}. \end{math} The second bound excludes the supports
with~\begin{math} k<i, \end{math} where~\begin{math} |y|/p \geq a_{i-1}/16. \end{math} The first excludes those
with~$ k > i, $ where~\(p \leq a_{i}^{2m}.\) Only the~\begin{math} i \end{math}th summand remains. By~\eqref{eq:profile-bounds}
with~\(j + k = 3\) the gradient of its Laplacian is~\begin{math} \mathcal{O}( ( a_{i}p )^{-1} ) = \mathcal{O}( a_{i}^{-3 / 2} ), \end{math}
since~\(p \geq \sqrt{a_{i}}\) on its support. We may thus replace this Laplacian by its value at~$Y =
0$ at cost
\begin{equation*}
 \mathcal{O}( T \ell L_{i}\, a_{i}^{-3 / 2} ) = \mathcal{O}( TL_{i}\,a^{m - 3 / 2} ) = o( 1 ).
\end{equation*}
The~$x x$ derivative is
\(\mathcal{O}( a_{i}^{2} )\) by~\eqref{eq:profile-bounds} and contributes~\(o( 1 ).\) The~$y y$
derivative is exactly
\begin{math} \delta \chi_{i}( v )\, \varphi_{i}''( u / a ). \end{math} It vanishes on the
axis, that is, for the trajectory~\(X_{t}( 0 ).\)

It remains to pass from~$P_{\ell}\psi$ to~$\psi,$ which costs~\(\mathcal{O}_{z}( c_{i} )\) at each end, and
to observe that the final difference~\begin{math} \psi( X_{T}( z ) ) - \psi( X_{T}( 0 ) ) \end{math} is~\(\mathcal{O}_{z}( c_{i} )\)
by~\eqref{eq:p4-endpoints} and the gradient bound~\eqref{eq:logarithmic-derivative}. Integrating
from~$T$ back to zero gives a minus sign,
\begin{equation*}
 \psi( 0, az ) - \psi( 0, 0 )=-\delta\int_{0}^{T}\chi_{i}( v )\,\varphi_{i}''( u / a )\,\mathrm{d}t + o( 1 ).
\end{equation*}
At zero field the potential is even in each coordinate, so~\begin{math} b_{+, h}( 0, y ) = b_{-, h}( 0, y ), \end{math} and the right well
contributes the same amount to~\begin{math} \log\beta_{h} = \log b_{-, h} + \log b_{+, h}. \end{math}
By~\begin{math} 2\chi_{i}( v )\,\mathrm{d}t = \mathrm{d}\mathsf s, \end{math} \(\mathsf s( T )\to1,\) the
approximation~\eqref{eq:p4-gronwall} and~\(\varphi_{i}'' \to \varphi''\) uniformly we conclude
\begin{equation*}
  \log \frac{\beta_{h} \left ( 0, a z \right )}{\beta_{h} \left ( 0, 0 \right )} = -2 \delta
    \int_{0}^{T} \chi_{i} \left ( v \right ) \varphi_{i}'' \left ( u / a \right ) \,\mathrm{d} t + o
    \left ( 1 \right ) \longrightarrow - \delta \int_{0}^{1} \varphi'' \left ( T_{s} \left ( z \right )
    \right ) \,\mathrm{d} s = \log T_{1}' \left ( z \right ).
\end{equation*}
For the last equality differentiate~\begin{math} \partial_{s} T_{s}( z ) = -\delta \varphi'( T_{s}( z ) ) \end{math} in~$z.$ This
gives
\begin{math} \partial_{s} \log T_{s}'( z ) = -\delta \varphi''( T_{s}( z ) ), \end{math}
with~\(T_{0}' = 1.\) For~$z = 0$ both sides are zero since~$\varphi$ vanishes near the origin.

\smallskip\noindent\emph{Step 7: the limit of the normalized gap.}
We insert the amplitude ratio in the one-dimensional integral~\eqref{eq:one-dimensional-integral}
at~$\rho = 0,$ where~$U = 0,$ \(d_{U} = 1,\) $\lambda = \Lambda$ and the variable is~$z.$
Then~\begin{math} B_{h}( z ) = \beta_{h}( 0, az ) / \beta_{h}( 0, 0 ) \to T_{1}'( z ) \end{math} for each~$z$ by Step~6. To apply dominated
convergence we need a bound for~$B_{h}.$ By~\eqref{eq:p4-nu-tilde} and concavity
\(\widetilde{\nu}( w ) \leq C c_{i},\) and
\begin{math} \log( w / \ell ) = ( m - 1 ) L_{i} + \mathcal{O}( 1 ) \leq mL_{i}. \end{math} The definition~\eqref{eq:amplitude-modulus}
with the new moduli gives
\begin{equation*}
 \mathcal{I}( \ell, w ) \leq C\int_{0}^{mL_{i}}\min\{c_{i}, \eta( \mathrm{e}^{-v} )\}\,\mathrm{d}v = C \int_{0}^{m
L_{i}} b_{i}( v ) \,\mathrm{d} v = Cb_{*} .
\end{equation*}
The first bound in~\eqref{eq:p4-B} then gives~\begin{math} B_{h}( z ) \leq C( 1+|z| )^{C}. \end{math}
Furthermore~\begin{math} \mathrm{e}^{-g_{h}( z )} \leq \mathrm{e}^{-c z^{2 m}} \end{math} on~\(|wz|<a_{0}\) by~\eqref{eq:p4-g}
with~$U = 0,$ where~$a_{0}$ is the radius called~$a$ in~\eqref{eq:one-dimensional-integral},
and~\begin{math} \mathrm{e}^{-g_{h}} \to \mathrm{e}^{-z^{2m} / ( 2m )}. \end{math}
Finally~$A_{h}$ satisfies~\eqref{eq:p4-A}. By dominated convergence the integral tends to~\begin{math} \int\mathrm
e^{-z^{2m} / ( 2m ) + \mathrm{i}\Lambda z}\,T_{1}'( z )\,\mathrm{d}z, \end{math} uniformly for~$\Lambda$ in compact
subsets of~$\mathbb{C}.$ As~$\varphi'$ is odd, $T_{1}$ is odd and~$T_{1}'$ is even, so only the
cosine contributes. By Cauchy's formula and Lemma~\ref{lem:current-on-section}, as in Step~7 of the
proof of Theorem~\ref{thm:smooth-quartic},
locally in~$C^{1}$ for real~$\Lambda,$
\begin{equation*}
  \frac{\Delta_{h}^{\mathrm{sgn}} \left ( 0, \varepsilon \right )}{\Delta_{h}^{\mathrm{sgn}} \left ( 0,
    0 \right )} \longrightarrow \frac{I_{\varphi} \left ( \Lambda \right )}{I_{\varphi} \left ( 0
    \right )}, \qquad I_{\varphi} \left ( \Lambda \right ) \coloneqq \int_{\mathbb{R}}
    \mathrm{e}^{-z^{2 m} / \left ( 2 m \right )} \cos \left ( \Lambda z \right ) T_{1}' \left ( z \right )
    \,\mathrm{d} z.
\end{equation*}

\smallskip\noindent\emph{Step 8: moving the zeros.}
We show that the first~$N$ zeros of~$I_{\varphi}$ fill a neighborhood
of~\begin{math} ( \Lambda_{1}( 0 ), \ldots, \Lambda_{N}( 0 ) ) \end{math} when~$\varphi$ varies in a suitable~$N$-dimensional family.
By the simplicity proved after~\eqref{eq:fourier-ode} the positive zeros~\(\Lambda_{j}( 0 )\)
of~$F_{0}$ in~\eqref{quartic} satisfy~\begin{math} F_{0}'( \Lambda_{j}( 0 ) )\ne0. \end{math}
Put~\begin{math} f_{j}( z ) = \mathrm{e}^{-z^{2 m} / ( 2 m )} \cos( \Lambda_{j}( 0 ) z ). \end{math}

\emph{First variation.} For small~$\varphi$ the implicit function theorem gives a unique
zero~\(\Lambda_{j}^{\varphi}\) of~$I_{\varphi}$
near~\(\Lambda_{j}( 0 ).\) Replacing~$\varphi$ by~$t \varphi$ changes the time-one
map to \begin{math} T_{1}( z ) = z - t \delta \varphi'( z ) + \mathcal{O}_{C^{1}}( t^{2} ), \end{math}
hence~\begin{math} T_{1}'=1 - t\delta\varphi''+\mathcal{O}( t^{2} ). \end{math}
Differentiating~\begin{math} I_{t \varphi}( \Lambda_{j}^{t \varphi} ) = 0 \end{math} at~$t = 0$ and
using~\(I_{0} = F_{0}\) gives~\begin{math} F_{0}'( \Lambda_{j}( 0 ) )\,\partial_{t}\Lambda_{j}^{t\varphi}|_{t = 0} - \delta\int
f_{j}\varphi''\,\mathrm{d}z = 0. \end{math} Two integrations by parts yield
\begin{equation*}
  F_0' \left ( \Lambda_j \left ( 0 \right ) \right ) \left. \frac{\mathrm{d}}{\mathrm{d} t}
    \Lambda_j^{t \varphi} \right|_{t = 0} = \delta \int f_j \varphi''\,\mathrm{d} z = \delta
    \int f_j'' \varphi\,\mathrm{d} z.
\end{equation*}

\emph{The family.} Take a nonzero even~\begin{math} \chi \ge 0 \end{math} in
\begin{math} C_{c}^{\infty}( \{ 1 / 16 < |z| < 2 \} ) \end{math}
and~\begin{math} \varphi_{c} = \chi \sum_{k = 1}^{N} c_{k} f_{k}'' \end{math} with~\(c \in \mathbb{R}^{N}\) close to zero. These
functions are even, and they lie in~$\mathcal{B}$ for small~$c.$
By the first variation the derivative at~$c = 0$ of the map
\begin{equation*}
 c \mapsto ( \Lambda_{1}^{\varphi_{c}}, \ldots, \Lambda_{N}^{\varphi_{c}} )
\end{equation*}
is the Gram matrix
\begin{math} ( \int \chi f_{j}'' f_{k}''\,\mathrm{d}z )_{j, k = 1}^{N} \end{math} multiplied on the left by the diagonal
matrix with the nonzero entries
\begin{math} \delta / F_{0}'( \Lambda_{j}( 0 ) ). \end{math}

\emph{The Gram matrix is invertible.} Let~$c$ be a null
vector. Then~\begin{math} \int\chi( \sum_{k}c_{k}f_{k}'' )^{2}\,\mathrm{d}z = 0, \end{math} so~\begin{math} \sum_{k}c_{k}f_{k}''=0 \end{math} on~\(\{\chi>0\}.\)
The entire function~\(\sum c_{k} f_{k}\) is therefore affine on an open set, hence
affine everywhere. Since it decays at infinity it is zero, and after division by the exponential
\begin{math} \sum_{k} c_{k} \cos( \Lambda_{k}( 0 ) z ) \equiv 0. \end{math} The derivatives of order~\(0, 2, \ldots, 2N - 2\) at zero
give the system~\begin{math} \sum_{k}c_{k}\Lambda_{k}( 0 )^{2l} = 0, \end{math} \(0 \leq l<N.\) Its matrix is a Vandermonde matrix in the
distinct numbers~\(\Lambda_{k}( 0 )^{2},\) so~$c = 0.$

\emph{Conclusion.} The map~\(c\mapsto(\Lambda_j^{\varphi_c})_{j \le N}\) is continuously differentiable,
because the flow~$T_1$ and~\(I_{\varphi_c}(\Lambda)\) depend smoothly on~\begin{math} (c,\Lambda). \end{math} By the
inverse function theorem it is a local
diffeomorphism at zero, and its image contains a neighborhood
of~\begin{math} (\Lambda_1(0),\ldots,\Lambda_N(0)). \end{math} Let~\begin{math} c \end{math} be small. On the interval from zero
to~\begin{math} (\Lambda_N(0)+\Lambda_{N+1}(0))/2 \end{math} the function~\begin{math} I_{\varphi_c} \end{math} is close to~$F_0$
in~\begin{math} C^{1}, \end{math} so its zeros there are exactly
the~$N$ simple zeros~$\Lambda_j^{\varphi_c}.$ By the~$ C^{1} $ convergence in Step~7, along the
subsequence with~$\varphi_i \to \varphi_c$ and~\begin{math} h=h_i, \end{math} the first~\begin{math} N \end{math} positive crossings are simple
and their scaled positions converge
to~$\Lambda_j^{\varphi_c}.$ The potential was fixed before we
chose~$\varphi.$ Only the subsequence realizing $\varphi_{i} \to \varphi$ depends on the
prescribed limits.
\end{proof}

\subsection{Singular perturbations in the barrier}\label{sec:singular-perturbations}
We give sufficient conditions for perturbations in the barrier to preserve the asymptotics of
the first crossings. For that we use the product of the two well states as a weight.
Put~\(\ell=\sqrt h.\) Choose reflected domains in~\eqref{eq:well-domains}
with~$r < S_{*}/16.$ Write~\(\Delta_{h, 0}^{\mathrm {sgn}}\) for the unperturbed signed gap.
With~\begin{math} u_\pm \end{math} the zero-field states and \(p_{ \pm } = \nabla d_{ \pm },\) put
\begin{equation*}
  g_{0} \coloneqq \Delta_{h, 0}^{\mathrm{sgn}} \left ( \rho, 0 \right ), \qquad \mathrm{d} \nu_{h}
    \coloneqq \frac{h u_{-} u_{+}}{g_{0}}\,\mathrm{d} X.
\end{equation*}
Write the sum of the two Agmon distances as~\(\Psi \coloneqq d_{-} + d_{+}.\) Take small
closed~$R$-invariant cylinders \(K_{0} \subset \operatorname{int} K_{1}\) about~$x_{*}$ with
axis~$\nu,$ contained in both tubes, with~\(d_ \pm > S_{*} / 3\)
and~\begin{math} \Psi < S_{*} + S_{*} / 32. \end{math} We restrict~$\nu_{h}$ to~$K_{1}.$ This is a volume measure,
whereas~$\mathfrak{m}_{h}$ in~\eqref{eq:section-measure} is a surface measure. Unweighted
$L^{p}$ norms of perturbations below use Lebesgue measure on~$K_{0}.$ We
write~\begin{math} \rho_{+} = \max \left ( \rho, 0 \right ). \end{math}

\begin{proposition}\label{prop:singular-perturbations}
Under the hypotheses of~\eqref{tails} replace~\(V_{\rho}, A\) by~\(V_{\rho} + W, A + B\)
with~$W \geq 0,$ $W \circ R = W$ and~\(R^{*} B = B.\) The measurable function~$W$ and real
one-form~$B$ have support in~$K_{0}$ and may depend on~$h, \rho.$ They are fixed
as~$\varepsilon$ varies. If
\begin{equation}\label{eq:perturbation-condition}
  \mathfrak{e}_{h} \coloneqq \frac{\left \lVert W \right\rVert_{L^{1} \left ( \mathrm{d} \nu_{h}
    \right )}}{h} + \frac{\left \lVert \left ( p_{-} - p_{+} \right ) \cdot B \right\rVert_{L^{1} \left (
    \mathrm{d} \nu_{h} \right )}}{w} + \frac{\sqrt{h}}{w} \left \lVert B \right\rVert_{L^{2} \left (
    \mathrm{d} \nu_{h} \right )} = o \left ( 1 \right ),
\end{equation}
then, writing~\(\Delta_{h, 1}^{\mathrm{sgn}}\) for the perturbed signed gap, we have on
compact~$\lambda$ intervals, for some~$c > 0,$
\begin{equation*}
  \frac{\left \lvert \Delta_{h, 1}^{\mathrm{sgn}} - \Delta_{h, 0}^{\mathrm{sgn}} \right \rvert
    }{g_{0}} + \frac{\left \lvert \partial_{\lambda} \left ( \Delta_{h, 1}^{\mathrm{sgn}} - \Delta_{h,
    0}^{\mathrm{sgn}} \right ) \right \rvert }{g_{0} \log \left ( 1 / \sigma_{h} \right )} \leq C
    \sigma_{h}, \qquad \sigma_{h} \coloneqq \mathfrak{e}_{h} + \mathrm{e}^{-c / h}.
\end{equation*}
In particular the simple crossings in~\eqref{first} persist. The middle term
of~\eqref{eq:perturbation-condition} can be omitted if~\(B \cdot p_{-} = 0\)
or~\(B \cdot p_{+} = 0\) a.e.

For~$2 \leq p \leq \infty$ the size of the last term is determined by a one-dimensional
density. Let~\(\pi_{h} \left ( r \right )\) be proportional to
\begin{math} \left ( u_{-} u_{+} \right ) \left ( X_{\rho} \left ( r \right ) \right ), \end{math} with integral one on a
fixed small interval~\(\left \lvert r \right \rvert < r_{0}'.\) For~\(1 / q = 1 - 2 / p\) we have
\begin{equation}\label{eq:singular-magnetic-bound}
  N_{p, h} \coloneqq \sup_{\left \lVert B \right\rVert_{p} \leq 1} \frac{\ell}{w} \left \lVert B
    \right\rVert_{L^{2} \left ( \mathrm{d} \nu_{h} \right )} \asymp \frac{\ell}{w} \ell^{- \left ( n -
    2 \right ) / p} \left \lVert \pi_{h} \right\rVert_{q}^{1 / 2} \leq C \frac{\ell}{w} \ell^{- \left (
    n - 1 \right ) / p}.
\end{equation}
If~$U$ is bounded below, or if \hyperref[DM]{\textup{(M)}} holds and~\(\partial_{r}^{2 m} f\)
is continuous in~\(\left ( r, \rho \right ),\) then
\begin{equation}\label{eq:magnetic-norm}
  N_{p, h} \asymp \frac{\ell}{w} \left ( \frac{\sqrt{h^{1 - 1 / m} + \left \lvert \rho \right \rvert
    }}{\ell^{n - 1}} \right )^{1 / p}.
\end{equation}
The last term in~\eqref{eq:perturbation-condition} tends to zero for all fixed~$B \in L^{p}$
if and only if~\begin{math} N_{p, h} = \mathcal{O} \left ( 1 \right ), \end{math} and uniformly on the unit ball if and only
if~\begin{math} N_{p, h} = o \left ( 1 \right ). \end{math} For bounded~$U$ the two conditions
are~\begin{math} p \geq \left [ m \left ( n - 2 \right ) + 1 \right ] / \left ( m - 1 \right ) \end{math}
and~\begin{math} p > \left [ m \left ( n - 2 \right ) + 1 \right ] / \left ( m - 1 \right ), \end{math} respectively.
For~\(n = p = 2\) and arbitrary~$U$ they are \begin{math} \rho_{+} = \mathcal{O} \left ( h^{1 / 3} \right ) \end{math}
and~\begin{math} \rho_{+} = o \left ( h^{1 / 3} \right ), \end{math} respectively. These equivalences concern only
the last term.
\end{proposition}

\begin{proof}
The proof has three parts. Steps 1--7 concern the density of~$\nu_{h}$ alone. We compute
its~$L^{q}$ norms, first on the section and then, by means of a flow that preserves~$\Psi,$ on a
cylinder around the section. This gives all assertions about~\(N_{p, h}.\) Step 8 records two consequences
of the hypothesis~\eqref{eq:perturbation-condition}. In Steps 9--12 we show that the perturbed well states are
bounded by constant multiples of~$u_ \pm$ on~$K_{1},$ and we bound the gradient of the quotients. In Steps
13--18 we introduce the perturbation with coefficients that vary from zero to their final values and
differentiate the signed gap in these coefficients. The derivative in the magnetic field is then
controlled by Cauchy's estimate, applied to a holomorphic function that agrees with the gap up to an
exponentially small error.

Some conventions are used throughout the proof. The hypotheses of~\eqref{tails} are (H1)--(H5) together
with \textup{(M)}, or with~\eqref{sequence} instead of \textup{(M)}. The
letter~$w$ denotes the length scale of
\S\ref{sec:current-on-section}. We have~\(\ell\ll w\ll1.\) The number~$\mu_{0}$ is the common energy of
the two zero-field states~$u_ \pm .$ As in \S\ref{sec:single-well} we write
\begin{equation*}
  u_ \pm = h^{-n / 4}\mathrm{e}^{-d_ \pm / h}b_{ \pm , h}, \qquad \psi_ \pm = \log b_{ \pm , h},
\end{equation*}
and recall from~\eqref{eq:logarithmic-derivative} that~\begin{math} b_{ \pm , h} = h^{o( 1 )} \end{math}
and~\begin{math} \ell\,\lvert\nabla\psi_ \pm \rvert \leq C s_{h} \end{math} on~$K_{1},$ where~\(s_{h} = \omega( \sqrt{h} )\) is the error scale.
Write~\begin{math} m_{h} = h u_{-} u_{+} / g_{0} \end{math} for the density of~$\nu_{h}$ with respect to Lebesgue measure. It is
normalized using the unperturbed zero-field gap~$g_{0},$ and
\begin{equation}\label{eq:p5-density}
  m_{h} = \frac{h^{1 - n / 2}}{g_{0}}\,\mathrm{e}^{-\Psi / h}\,\mathrm{e}^{\psi_{-}+\psi_{+}}.
\end{equation}
Since~\(u_{+}=u_{-}\circ R,\) the density~$m_{h}$ is invariant under~$R.$ The integer~$m$ in the exponents is the
order in~\eqref{hyp:quartic-minimum} and is unrelated to~$m_{h}.$ Finally
put~\(D_{j} = K_{j} \cap \Sigma,\) \(j = 0, 1.\) We choose~$K_{1}$ so small that~\begin{math} \partial_{\nu}( d_{-}-d_{+} ) \geq c>0 \end{math}
on it.

\smallskip\noindent\emph{Step 1: mass on the section and decay away from~$x_{*}.$}
We show that
\begin{equation}\label{eq:p5-mass}
  \int_{D_j}m_h\,\mathrm d\sigma\asymp1\quad(j=0,1),\qquad
  m_h\leq\mathrm e^{-c_\delta/h}\ \text{ on }D_1\setminus B(x_*,\delta)
\end{equation}
for each fixed~$\delta>0$ and small~$h, \rho.$
By~\eqref{eq:section-measure} the section measure is
\begin{equation*}
  \mathrm{d}\mathfrak{m}_{h} = 2g_{0}\,\chi\,\partial_{\nu}( d_{-}-d_{+} )\,m_{h}\,\mathrm{d}\sigma .
\end{equation*}
Its total mass~$N_{h}$ satisfies~\(N_{h} \sim g_{0}\) by Lemma~\ref{lem:current-on-section}. That lemma holds for
every admissible cutoff~$\chi,$ in other words, for every small section disc about~$x_{*}.$ A cutoff supported
in~$D_{0}$ gives the lower bound~\begin{math} \int_{D_{0}}m_{h}\,\mathrm{d}\sigma \geq c. \end{math} A cutoff equal to one on~$D_{1}$ gives the
upper bound~\begin{math} \int_{D_{1}}m_{h}\,\mathrm{d}\sigma \leq C. \end{math} This is the first assertion.

For the second assertion take first~$\rho = 0.$ A point~$x$ of~$\Sigma$ with~\(\Psi( x ) = S_{*}\) lies on a
shortest arc between the wells. By~\eqref{hyp:jacobi-fields} the only such arc is~$\gamma,$ which crosses the
section transversally at~$x_{*}.$ Thus, for a small patch, \(\Psi>S_{*}\) on the compact
set~\begin{math} \overline{D_{1}}\setminus B( x_{*}, \delta ), \end{math} and the minimum there is at least~\(S_{*}+2c_{\delta}.\)
By the uniform convergence of the distances as~$\rho\to0$ we have~\(\Psi \geq S_{*}+c_{\delta}\) for small~$\rho.$
Moreover
\begin{equation}\label{eq:p5-gzero}
  g_{0} = \exp\big( -( S_{*}+o( 1 ) ) / h\big ).
\end{equation}
Indeed~\(g_{0} \sim N_{h}.\) The lower bound~\eqref{eq:p4-lower-mass} for the mass
is~\begin{math} N_{h} \geq h^{1 / 2 + o( 1 )}\mathrm{e}^{-S_{\rho} / h}, \end{math} uniformly for small~$\rho,$ and~\(S_{\rho} \to S_{*}.\) The upper bound follows from~\begin{math} b_{ \pm , h} = h^{o( 1 )} \end{math}
and~\(\inf_{D_{1}}\Psi \to S_{*}.\) Inserting~\eqref{eq:p5-gzero} and~\(\Psi \geq S_{*}+c_{\delta}\)
in~\eqref{eq:p5-density} gives the second assertion with~\(c_{\delta} / 2\) in place of~$c_{\delta}.$

We shall use~\eqref{eq:p5-mass} in the following form. Let~$D, D'$ be two subsets of~$D_{1},$ or of a slightly larger
patch, that contain a fixed neighborhood of~$x_{*}.$ Then for~$1 \leq q \leq \infty$
\begin{equation}\label{eq:p5-change-disc}
  \lVert m_{h}\rVert_{L^{q}( D )} \leq \lVert m_{h}\rVert_{L^{q}( D' )} + \mathrm{e}^{-c / h}\leq2\lVert m_{h}\rVert_{L^{q}( D' )}.
\end{equation}
The first inequality holds since~$m_{h}$ is exponentially small on~$D\setminus D'.$ The second holds
because~\begin{math} \lVert m_{h}\rVert_{L^{q}( D' )} \geq c, \end{math} by H\"older's inequality and the lower bound for the mass.

\smallskip\noindent\emph{Step 2: the norms on the section.}
We claim that
\begin{equation}\label{eq:density-slice}
  \left \lVert m_{h} \right\rVert_{L^{q} \left ( K_{j} \right )} \asymp \left \lVert m_{h}
    \right\rVert_{L^{q} \left ( D_{j} \right )} \asymp \ell^{- \left ( n - 2 \right ) \left ( 1 - 1 / q
    \right )} \left \lVert \pi_{h} \right\rVert_{q}, \qquad 1 \leq q \leq \infty,
\end{equation}
and prove here the second comparison. The first one is proved in Steps 3 and 4.
Write points of the section as~\(Y = X_{\rho} ( r ) + \ell Z\) with~\(\lvert r\rvert<r_{0}'\)
and~$Z \in \mathcal{E},$ \(\ell\lvert Z\rvert<\delta_{0},\) in the notation of~\eqref{eq:scaled-section}. For~$n = 2$ there is
no variable~$Z.$ Since~$X_\rho(r)$ is a critical point of~$\Psi$ in the directions~\begin{math} \mathcal {E}, \end{math} Taylor's formula
gives
\[
  \frac{\Psi(Y) - \Psi(X_\rho(r))}{h}=\int_0^1(1-t)\,Z\cdot D^2\Psi\big(X_\rho(r)+t\ell Z\big)Z\,\mathrm{d}t .
\]
The Hessian of~$ \Psi $ restricted to~$\mathcal {E}$ is close to the positive matrix~$B_*$ when~\begin{math} r_{0}', \delta_{0}, \rho \end{math} are small. The
right hand side therefore lies between~$c\lvert Z\rvert^{2}$ and~$C\lvert Z\rvert^{2}.$ By the gradient
bound~\eqref{eq:logarithmic-derivative} the exponent~\begin{math} \psi_-+\psi_+ \end{math} changes by at most~\begin{math} Cs_h\lvert Z\rvert \end{math}
over the distance~$\ell\lvert Z\rvert.$ Hence
\begin{equation*}
  c \mathrm{e}^{-C \left \lvert Z \right \rvert^{2}} \leq \frac{m_{h} \left ( Y \right )}{m_{h} \left (
    X_{\rho} \left ( r \right ) \right )} \leq C \mathrm{e}^{-c \left \lvert Z \right \rvert^{2}}.
\end{equation*}
The surface measure is~\begin{math} \mathrm{d}\sigma = \lvert e\rvert\,\ell^{n - 2}\,\mathrm{d}r\,\mathrm{d}Z, \end{math} as computed in the
proof of Proposition~\ref{prop:quartic-uniform}. Integrate the last display. The integral in~$Z$ is
bounded above and below by positive constants. The set of all these points~$Y$ contains a fixed neighborhood of~$x_{*},$ so the total mass is
comparable to one by Step 1. Thus
\begin{equation*}
  1\asymp\ell^{n-2}\int_{\lvert r\rvert<r_0'}m_h(X_\rho(r))\,\mathrm dr,
  \qquad\text{hence}\qquad
  m_{h} ( X_{\rho} ( r ) ) \asymp \ell^{2 - n} \pi_{h} ( r ),
\end{equation*}
since~$\pi_{h}$ is the multiple of~\(m_{h}( X_{\rho}( \cdot ) )\) with integral one. For~$q<\infty$ it follows that
\begin{equation*}
  \lVert m_{h}\rVert_{L^{q}}^{q} \asymp \ell^{n - 2}\int m_{h}( X_{\rho}( r ) )^{q}\Big( \int\mathrm{e}^{-cq\lvert Z\rvert^{2}}\,\mathrm{d}Z\Big )\mathrm{d}r
 \asymp \ell^{( n - 2 ) - ( n - 2 )q}\lVert\pi_{h}\rVert_{q}^{q} .
\end{equation*}
Here~$c$ is replaced by~\(C\) in the lower bound. Taking the~\begin{math} q \end{math}th root gives the exponent~\begin{math} -(n-2)(1-1/q). \end{math}
For~$q=\infty$ take suprema instead. Passing to~$D_j$
by~\eqref{eq:p5-change-disc} we obtain the second comparison in~\eqref{eq:density-slice}.

We also need
\begin{equation}\label{eq:p5-sup}
  \ell\,\lVert\pi_h\rVert_\infty \leq C .
\end{equation}
Let~$\pi_h$ be maximal at~$ \widehat r. $ By Step 1 the values of~$\pi_h$ near the ends of the interval are
exponentially small up to a power of~\(h,\) while the maximum is at least the mean value. Hence~\(\widehat r\)
is an interior point. There the derivative of
\begin{equation*}
  \log\pi_{h}( r ) = \mathrm{const} - f( r, \rho ) / h + ( \psi_{-}+\psi_{+} )( X_{\rho}( r ) )
\end{equation*}
vanishes, so~\begin{math} \lvert f_{r}( \widehat r, \rho )\rvert \leq Ch\,s_{h} / \ell = C\ell s_{h}. \end{math} The function~$f$ is of class~$C^{2}$
in~$r$ with bounded second derivative. Indeed~\begin{math} f_{r}( r, \rho ) = \partial_{r}\psi_{\rho}( r, Y( r, \rho ) ) \end{math} in the notation of
\S\ref{sec:second-jacobi-field}, because the derivative in~$y$ vanishes there, and both factors of this composition are~$C^{1}$
in~$r.$ For~\(\lvert r - \widehat r\rvert \leq \ell\) Taylor's formula gives
\begin{equation*}
  \frac{\lvert f( r, \rho ) - f( \widehat r, \rho )\rvert}{h} \leq \frac{C\ell s_{h}\cdot\ell + C\ell^{2}}{h} \leq C,
\end{equation*}
and the amplitude changes by a bounded factor by~\eqref{eq:logarithmic-derivative}. Thus~\begin{math} \pi_h(r) \ge c\,\pi_h(\widehat r) \end{math}
on an interval of length at least~$ \ell. $ Since~\(\int\pi_h=1,\) this proves~\eqref{eq:p5-sup}.

\smallskip\noindent\emph{Step 3: a flow that preserves~$\Psi.$}
To compare~\(K_j\) with~$D_j$ use the flow~$\Phi_t$ of the vector field~\begin{math} \mathcal V=p_- - p_+. \end{math} It is of
class~\begin{math} C^1, \end{math} and it is transversal to~$\Sigma$ since~\begin{math} \mathcal{V}\cdot\nu = \partial_{\nu}( d_{-}-d_{+} ) \geq c. \end{math}
Since~\(\lvert p_ \pm \rvert^{2} = V_{\rho}\) by~\eqref{eq:gradient-of-distance},
\begin{equation*}
  \mathcal{V} \cdot \nabla \Psi = ( p_{-}-p_{+} )\cdot( p_{-}+p_{+} ) = \lvert p_{-} \rvert^{2} - \lvert p_{+} \rvert^{2} = 0 .
\end{equation*}
Thus~$\Psi$ is constant along the flow, and so is the factor~\(\mathrm{e}^{-\Psi / h}\) in~\eqref{eq:p5-density}. Only
the amplitudes change. We show that, for~$Y \in \Sigma$ near~$x_{*}$ and small~$\lvert t \rvert,$
\begin{equation}\label{tube-density}
  \left \lvert \log \frac{m_{h} \left ( \Phi_{t} Y \right ) J_{t} \left ( Y \right )}{m_{h} \left ( Y
    \right )} \right \rvert \leq C s_{h} \left ( 1 + a \left ( Y \right ) \right ), \quad J_{t} = \det D
    \Phi_{t}, \quad a \left ( Y \right ) = \left \lvert \nabla_{\Sigma} \Psi \left ( Y \right )
    \right \rvert / \ell.
\end{equation}
Here~$\nabla_{\Sigma}$ is the gradient along the section.

Let the bar denote the average at scale~$\ell$ used in~\eqref{eq:averaged-transport}. By the
gradient bound~\eqref{eq:logarithmic-derivative},
\begin{equation*}
  \lvert\bar\psi_ \pm - \psi_ \pm \rvert \leq Cs_{h}, \qquad \lvert\nabla\bar\psi_ \pm \rvert \leq Cs_{h} / \ell .
\end{equation*}
Equation~\eqref{eq:averaged-transport} gives the derivative of~$\bar\psi_ \pm$ along the flow of~\(-2p_ \pm .\) At
time zero it reads
\begin{equation*}
  2 p_{ \pm } \cdot \nabla \bar{\psi}_{ \pm } = \mu_{0} / h - \operatorname{div} p_{ \pm } + \mathcal{O} \left (
    s_{h} \right ).
\end{equation*}
Subtract the equation with sign~$+$ from the one with sign~$-.$ The constant~\(\mu_{0} / h\) cancels. On inserting
\(2 p_{ \pm } = \nabla \Psi \mp \mathcal{V}\) we obtain, at~\(X = \Phi_{t} Y,\)
\begin{equation*}
  \mathcal{V} \cdot \nabla \mleft( \bar{\psi}_{-} + \bar{\psi}_{+} \mright ) + \operatorname{div}
    \mathcal{V} = \nabla \Psi \cdot \nabla \mleft( \bar{\psi}_{+} - \bar{\psi}_{-} \mright ) + \mathcal{O} \mleft(
    s_{h} \mright ).
\end{equation*}
The left hand side is a derivative in~$t.$ Indeed, differentiating the equation for the flow
gives~\begin{math} \partial_{t} D \Phi_{t} = D \mathcal{V} ( \Phi_{t} ) D \Phi_{t}. \end{math} The rule~\begin{math} \partial_{t}\log\det M = \operatorname{tr}( \dot{M}M^{-1} ) \end{math}
then yields~\begin{math} \partial_{t} \log J_{t} = \operatorname{div} \mathcal{V} ( \Phi_{t} ). \end{math}
Thus the left hand side equals
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} t} \big( \mleft( \bar{\psi}_{-} + \bar{\psi}_{+} \mright ) \mleft(
    \Phi_{t} Y \mright ) + \log J_{t} \mleft( Y \mright ) \big ).
\end{equation*}

To bound the right hand side, let~\(X\mapsto Y( X )\) be the second component of the inverse of~\(( t, Y )\mapsto\Phi_{t}Y.\)
By transversality this inverse has a bounded derivative. As~\begin{math} \Psi( X ) = \Psi( Y( X ) ), \end{math} the chain rule gives
\begin{equation*}
  \lvert\nabla\Psi( X )\rvert \leq C\lvert\nabla_{\Sigma}\Psi( Y )\rvert = C\ell\,a( Y ).
\end{equation*}
With~\begin{math} \lvert\nabla\bar\psi_ \pm \rvert \leq Cs_{h} / \ell \end{math} the right hand side is at most~\begin{math} C s_{h} ( 1 + a ( Y ) ). \end{math}
We integrate from~$0$ to~$t$ and replace~$\bar\psi_ \pm$ by~$\psi_ \pm ,$ which costs another~$Cs_{h}.$ This
proves~\eqref{tube-density}.

\smallskip\noindent\emph{Step 4: from the section to the cylinder.}
The factor~\(a(Y)\) in~\eqref{tube-density} need not be bounded. It is large only where~\begin{math} \Psi \end{math} is steep. There a short
step down the gradient increases~\(m_{h}\) by a factor that is Gaussian in~\(a,\) and this factor absorbs the error.
Put~\(T Y=Y-\delta \nabla_\Sigma \Psi (Y)\) for a small fixed~\(\delta > 0.\) As the Hessian of~$ \Psi $ is
bounded, the derivative of~\(T\) differs from the identity by at most~\(C\delta\leq1 / 2.\) Hence~$ T $ is a
diffeomorphism from a section disc onto its image, with Jacobian comparable to one. Taylor's formula gives
\begin{equation*}
  \Psi ( T Y ) \leq \Psi ( Y ) - \delta\lvert\nabla_{\Sigma}\Psi( Y )\rvert^{2} + C\delta^{2}\lvert\nabla_{\Sigma}\Psi( Y )\rvert^{2}
 \leq \Psi( Y ) - \delta h a ( Y )^{2} / 2 .
\end{equation*}
The amplitude exponent changes by at most~\begin{math} ( Cs_{h} / \ell )\cdot\delta\ell a( Y ) \end{math}
by~\eqref{eq:logarithmic-derivative}. Therefore
\begin{equation}\label{eq:p5-descent}
  m_{h} \mleft( T Y \mright ) \geq m_{h} \mleft( Y \mright ) \exp \mleft( \delta a \mleft( Y \mright )^{2} / 2
    - C \delta s_{h} a \mleft( Y \mright ) \mright ).
\end{equation}
Now use~\begin{math} \lvert\mathrm{e}^{y} - 1\rvert \leq \lvert y\rvert\mathrm{e}^{\lvert y\rvert} \end{math} with~$y$ the logarithm in~\eqref{tube-density}.
Together with~\eqref{eq:p5-descent} and the elementary inequality
\begin{equation*}
  ( 1 + a )\, \mathrm{e}^{C s_{h} ( 1 + a ) + C\delta s_{h}a} \leq C_{\delta}\, \mathrm{e}^{\delta a^{2} / 4}\qquad( a\geq0 )
\end{equation*}
this gives
\begin{equation*}
  \left \lvert m_{h} \left ( \Phi_{t} Y \right ) J_{t} \left ( Y \right ) - m_{h} \left ( Y \right )
    \right \rvert \leq C s_{h}( 1 + a )\mathrm{e}^{Cs_{h}( 1 + a )}m_{h}( Y ) \leq C' s_{h} m_{h} \left ( T Y \right ).
\end{equation*}
Let~$D$ be a small section disc about~$x_{*}.$ Taking~$L^{q}$ norms and changing variables by~$T$ we find
\begin{equation*}
  \left \lVert m_{h} \left ( \Phi_{t} \cdot \right ) J_{t} - m_{h} \right\rVert_{L^{q} \left ( D
    \right )} \leq C s_{h} \left \lVert m_{h} \right\rVert_{L^{q} \left ( T D \right )} \leq C' s_{h}
    \left \lVert m_{h} \right\rVert_{L^{q} \left ( D \right )} .
\end{equation*}
The last inequality is~\eqref{eq:p5-change-disc}, since for small~$\delta$ both~$D$ and~$T D$ contain a fixed
neighborhood of~$x_{*}.$

In the coordinates~\(( t, Y )\) Lebesgue measure is
\begin{equation*}
  \mathrm{d} X = J_{t} ( Y ) \, ( \mathcal{V} ( Y ) \cdot \nu ) \,\mathrm{d} t\,\mathrm{d} \sigma ( Y ),
\end{equation*}
because the Jacobian at~$t=0$ is~$ \mathcal{V}\cdot\nu $ and~\(D\Phi_{t}\) contributes~$J_{t}.$ Both factors are bounded above
and below by positive constants. For small~$ K_{1} $ there are fixed~\begin{math} 0<c<C \end{math} and
discs~\begin{math} D \subset D' \end{math} about~\(x_*\) with
\begin{equation*}
  (-c,c) \times D \subset \{(t,Y): \Phi_t Y \in K_j \} \subset (-C,C) \times D' .
\end{equation*}
For each~\(t\) the norm comparison gives~\begin{math} \lVert m_h(\Phi_t\cdot)\rVert_{L^q(D)} \asymp \lVert m_h\rVert_{L^q(D)}, \end{math} and the same
for~\(D'.\) Integrating the~$q$th powers in~$t,$ or taking suprema if~$q = \infty,$ we
get
\begin{equation*}
  c\lVert m_{h}\rVert_{L^{q}( D )} \leq \lVert m_{h}\rVert_{L^{q}( K_{j} )} \leq C\lVert m_{h}\rVert_{L^{q}( D' )} .
\end{equation*}
By~\eqref{eq:p5-change-disc} both ends are comparable to~\begin{math} \lVert m_{h}\rVert_{L^{q}( D_{j} )}. \end{math} This completes the proof
of~\eqref{eq:density-slice}. For~$q = 1$ it says in particular that
\begin{equation}\label{eq:p5-total-mass}
  \nu_{h}( K_{0} ) \asymp \nu_{h}( K_{1} )\asymp1 .
\end{equation}

For~$q = 1$ we can also identify the limiting measure. The probability measures~\(\mathfrak{m}_{h} / N_{h}\)
concentrate at~$x_{*}$ by Step 1, and~\(g_{0} \sim N_{h}.\) By the formula for~$\mathfrak{m}_{h}$ in Step 1, with
\begin{math} \partial_{\nu}( d_{-}-d_{+} ) = \mathcal{V}\cdot\nu, \end{math} this means that~\begin{math} 2 m_{h} ( \mathcal{V} \cdot \nu ) \,\mathrm{d} \sigma \to \delta_{x_{*}} \end{math}
weakly on~$D'.$ At~$\rho = 0$ we have~\begin{math} p_{-}( \gamma( s ) ) = \dot\gamma( s ) \end{math} and~\begin{math} p_{+}( \gamma( s ) )=-\dot\gamma( s ), \end{math}
so~\begin{math} \mathcal{V} ( \gamma ( s ) ) = 2 \dot{\gamma} ( s ). \end{math} Hence the integral curve through~\begin{math} x_{*} \end{math}
is~\(t\mapsto\gamma(2t),\) and~\begin{math} \Phi_t x_* \to \gamma ( 2 t ) \end{math} as~$\rho \to 0$ by continuous dependence. The factor~$1 / 2$ in the
section mass and the change~$s = 2 t$ give, for~\(b \in C_{c} ( \operatorname{int} K_{1} ),\)
\begin{equation*}
  \int b\,\mathrm{d} \nu_{h} = \int b \left ( \Phi_{t} Y \right ) m_{h} \left ( Y \right ) \mathcal{V}
    \left ( Y \right ) \cdot \nu\,\mathrm{d} t\,\mathrm{d} \sigma \left ( Y \right ) + \mathcal{O}_{b} \left (
    s_{h} \right ) \longrightarrow \tfrac{1}{4} \int_{\mathbb{R}} b \left ( \gamma \left ( s \right )
    \right ) \,\mathrm{d} s.
\end{equation*}
The error comes from the norm comparison with~$q = 1.$

\smallskip\noindent\emph{Step 5: duality.}
We show that
\begin{equation}\label{eq:p5-duality}
  N_{p, h} = \frac {\ell}{w}\,\lVert m_{h} \rVert_{L^{q} ( K_{0} )}^{1 / 2}, \qquad \frac1q = 1 - \frac2p .
\end{equation}
The exponents~$p / 2$ and~\begin{math} q \end{math} are dual. H\"older's inequality gives
\begin{equation*}
  \lVert B\rVert_{L^{2}( \mathrm{d}\nu_{h} )}^{2} = \int_{K_{0}}\lvert B\rvert^{2}m_{h}\,\mathrm{d}X
 \le \big\lVert\lvert B\rvert^{2}\big\rVert_{p / 2}\lVert m_{h}\rVert_{L^{q}( K_{0} )}
  =\lVert B\rVert_{p}^{2}\,\lVert m_{h}\rVert_{L^{q}( K_{0} )},
\end{equation*}
which is the upper bound. For the lower bound we must respect the symmetry~$R^{*}B=B.$
By duality there are functions~\(f\geq0\) on~\(K_0\) with~\(\lVert f\rVert_{p / 2}\leq1\) and~\(\int fm_h\) arbitrarily close
to~\begin{math} \lVert m_{h}\rVert_{L^{q}( K_{0} )}. \end{math} Replace~$f$ by~$( f + f\circ R ) / 2.$ This does not increase the norm, and it leaves
the integral unchanged since~\(m_{h}\circ R = m_{h}.\) For such an invariant~$f$ put
\begin{equation*}
  B=\sqrt{f}\,\nu \operatorname{sgn} (\nu \cdot (X-x_{*})),
\end{equation*}
so that~\(\lvert B\rvert^{2} = f\) a.e. Since~\(R\nu=-\nu\) and~\(Rx_{*}=x_{*},\) the sign changes under~$ X\mapsto RX. $ The
matrix~\(R\) in~\begin{math} R^{*}B( X ) = R^{T}B( RX ) \end{math} changes it back, hence~\(R^{*}B = B.\) This proves~\eqref{eq:p5-duality}.

Insert~\eqref{eq:density-slice} in~\eqref{eq:p5-duality}. As~\begin{math} 1-1/q=2/p, \end{math} this gives the
comparison in~\eqref{eq:singular-magnetic-bound}. For the upper bound there interpolate,
using~\(\lVert\pi_{h}\rVert_{1} = 1\) and~\eqref{eq:p5-sup},
\begin{equation*}
  \lVert\pi_{h}\rVert_{q}^{1 / 2} \leq \big( \lVert\pi_{h}\rVert_{\infty}^{1 - 1 / q}\,\lVert\pi_{h}\rVert_{1}^{1 / q}\big )^{1 / 2}
 \leq C\ell^{-1 / p}.
\end{equation*}

\smallskip\noindent\emph{Step 6: the width of the peaks and~\eqref{eq:magnetic-norm}.}
Put~\begin{math} a_{h} \coloneqq \ell / \sqrt{h^{1 - 1 / m} + \lvert \rho \rvert }. \end{math} Under the additional hypotheses
of~\eqref{eq:magnetic-norm} we show that
\begin{equation}\label{eq:p5-width}
  \lVert \pi_{h} \rVert_{q} \asymp a_{h}^{1 / q - 1}.
\end{equation}
Since~\begin{math} ( 1 / q - 1 ) / 2=-1 / p, \end{math} inserting this in~\eqref{eq:singular-magnetic-bound} gives
\begin{equation*}
  N_{p, h} \asymp \frac\ell w\,\ell^{-( n - 2 ) / p}a_{h}^{-1 / p}
  =\frac\ell w\bigg( \frac{\sqrt{h^{1 - 1 / m} + \lvert\rho\rvert}}{\ell^{n - 1}}\bigg )^{1 / p},
\end{equation*}
which is~\eqref{eq:magnetic-norm}. By passing to subsequences it suffices to treat the two cases in which~$U$ is bounded
below and in which~$U \rightarrow - \infty.$

\emph{First case: $U$ is bounded below.} Then~$w^{2} \asymp h / ( h^{1 - 1 / m} + \rho_{+} ) \asymp a_{h}^{2}.$ With the functions
of~\eqref{eq:one-dimensional-integral},
\begin{equation*}
  w\,\pi_{h}( wx ) = \frac{\mathrm{e}^{-g_{h}( x )}B_{h}( x )}{\int\mathrm{e}^{-g_{h}}B_{h}\,\mathrm{d}x}.
\end{equation*}
Since~$U$ is bounded below, the bounds~\eqref{eq:p4-weight} apply. They
give~\(g_{h}( x ) \geq cx^{2} - C\) and two-sided polynomial bounds for~$B_{h}.$ On~\([-1, 1]\) also~\(g_{h} \leq C,\)
by~\eqref{eq:section-expansion} with~\(r = wx,\) because~\begin{math} q_{2m}w^{2m} / h\leq1 \end{math} and~\(\lvert\rho\rvert w^{2} / h \leq C.\)
Thus the denominator lies between positive constants, and
\begin{equation*}
  c \mathbf{1}_{[ -1, 1 ]} ( x ) \leq w \pi_{h} ( w x ) \leq C\mathrm{e}^{-c x^{2}}.
\end{equation*}
Taking~$L^{q}$ norms gives~\eqref{eq:p5-width}.

\emph{Second case: \(U \to - \infty.\)} Here~$\rho<0,$ \textup{(M)} holds and~\(\partial_{r}^{2m}f\) is continuous.
Put~\begin{math} b = ( \lvert \rho \rvert / q_{2 m} )^{1 / ( 2 m - 2 )}, \end{math} so that~\begin{math} \lvert\rho\rvert b^{2} = q_{2m}b^{2m}. \end{math} By~\eqref{eq:section-expansion},
\begin{equation}\label{eq:p5-double-well}
 G_\rho(t)\coloneqq\frac{f(bt,\rho)-S_\rho}{|\rho|b^2}\longrightarrow G(t)\coloneqq
 \frac{t^{2m}}{2m}-\frac{t^2}{2}\quad\text{in }C^2_{\mathrm{loc}}.
\end{equation}
Uniform convergence on compact sets is the expansion itself. To obtain convergence of two derivatives,
write~\(f = T_{\rho} + E_{\rho}\) with~$T_{\rho}$ the Taylor polynomial of~\(f( \cdot, \rho )\) at zero of degree~$2m.$ For~$j\leq2$
Taylor's formula gives
\begin{equation*}
  \lvert E_{\rho}^{( j )}( r )\rvert \leq C\lvert r\rvert^{2m - j}\sup_{\lvert s\rvert \leq \lvert r\rvert}
  \lvert\partial_{r}^{2m}f( s, \rho ) - \partial_{r}^{2m}f( 0, \rho )\rvert = o( \lvert r\rvert^{2m - j} ).
\end{equation*}
Hence the~$j$th derivative of~\begin{math} E_{\rho}( bt ) / ( q_{2m}b^{2m} ) \end{math} in~$t$ is~$o( 1 )$ on compact sets. The remaining
polynomials~\begin{math} ( T_{\rho}( bt ) - S_{\rho} ) / ( \lvert\rho\rvert b^{2} ) \end{math} have degree at most~$2m$ and converge uniformly on compact
intervals. In a finite-dimensional space of polynomials this implies convergence of the coefficients, hence
of all derivatives.

The limit~$G$ satisfies~\(G''( 0 )=-1,\) $G'<0$ on~\(( 0, 1 ),\) $G'>0$ on~\(( 1, \infty )\)
and~\begin{math} G''( 1 ) = 2m - 2>0. \end{math} Since~$f$ is even, \(G_{\rho}'( 0 ) = 0.\) By~\eqref{eq:p5-double-well} we therefore
have~\(G_{\rho}'<0\) on~\(( 0, 1 - \delta],\) \(G_{\rho}''>0\) near~$1$ and~\(G_{\rho}'>0\) on~\([1 + \delta, t_{1}],\) for each
fixed~$\delta>0$ and~$t_{1}.$ If~$t_{1}$ is large, then for~\(r \geq t_{1}b\) the quadratic term
in~\eqref{eq:section-expansion} is at most a small multiple of~\(r^{2m},\) so that
\begin{equation}\label{eq:p5-large-r}
  f ( r, \rho ) - S_{\rho} \geq c r^{2 m}, \qquad r \geq t_{1}b .
\end{equation}
Consequently~\(f( \cdot, \rho )\) has a unique minimum on the positive half of the section interval, at a
point~\(r_{\rho} \sim b.\)

We now show, for~\begin{math} r = r_{\rho} + a_{h} x \geq 0 \end{math} in the section interval,
\begin{equation}\label{eq:p5-gaussian}
  \frac{f ( r, \rho ) - f ( r_{\rho}, \rho )}{h} \geq c x^{2},\qquad
  \frac{f ( r, \rho ) - f ( r_{\rho}, \rho )}{h}\leq C\ \text{ if }\lvert x\rvert\leq1 .
\end{equation}
As~$U \to - \infty$ we have~\(\lvert\rho\rvert\gg h^{1 - 1 / m},\) hence~\(\lvert\rho\rvert a_{h}^{2} \sim h.\) With~\(t = r / b\)
and~\(t_{\rho} = r_{\rho} / b\) the numerator is~\begin{math} \lvert\rho\rvert b^{2}( G_{\rho}( t ) - G_{\rho}( t_{\rho} ) ), \end{math} and
\begin{equation*}
  \lvert\rho\rvert b^{2}( t - t_{\rho} )^{2} = \lvert\rho\rvert a_{h}^{2}x^{2} \sim hx^{2} .
\end{equation*}
It is therefore enough to prove~\begin{math} G_{\rho}( t ) - G_{\rho}( t_{\rho} ) \geq c( t - t_{\rho} )^{2}. \end{math} Near~$t = 1$ this follows from strict
convexity. On the rest of~\([0, t_{1}]\) the left side is bounded below by a positive constant. For~$t \geq t_{1}$ it follows
from~\eqref{eq:p5-large-r}, since~\begin{math} t^{2m} \geq c( t - t_{\rho} )^{2}. \end{math} For the upper bound observe that
\begin{equation*}
  \frac{b^{2}}{a_{h}^{2}} \sim \frac{\lvert\rho\rvert b^{2}}{h} = \lvert U\rvert^{m / ( m - 1 )}\longrightarrow\infty .
\end{equation*}
Thus~\(a_{h}\ll b,\) the points with~$\lvert x\rvert\leq1$ satisfy~$t\to1,$ and~\(G_{\rho}''\) is bounded there.

It remains to bound the amplitudes. Apply the last statement of Lemma~\ref{lem:amplitude-estimates} with~$a_{h}$ in place of the
width. The amplitude ratio relative to~$r_{\rho}$ is bounded by~\(C ( 1 + \lvert x \rvert )^{C},\) and it is bounded below
on~\(\lvert x \rvert \leq 1,\) provided the quantity~\eqref{eq:amplitude-modulus} satisfies~\begin{math} \mathcal{I}( \ell, a_{h} ) = o( 1 ). \end{math}
To check this, substitute~\(u = \mathrm{e}^{-v}\) in~\eqref{eq:amplitude-modulus} and split the integral at~\(u = a_{h}.\)
For~$u \leq a_{h}$ bound the minimum by~\(\eta( a_{h} ).\) For~$u \geq a_{h}$
use~\begin{math} \nu_{\mathrm{w}}( a_{h}u ) \leq \nu_{\mathrm{w}}( a_{h} ). \end{math} This gives
\begin{equation*}
  \mathcal{I}( \ell, a_{h} ) \leq \eta( a_{h} )\log^{+}( a_{h}^{2} / \ell ) + \int_{a_{h}}^{1}\min\{\nu_{\mathrm{w}}( a_{h} ), \eta( u )\}\,\frac{\mathrm{d}u}u .
\end{equation*}
The integral tends to zero by \hyperref[DM]{\textup{(M)}} with~\(s = a_{h}.\) The part over~\(u>r_{0},\) where the moduli are
extended constantly, is~\begin{math} \mathcal{O}( \nu_{\mathrm{w}}( a_{h} ) ). \end{math} It is at least~\begin{math} \eta( a_{h} )\log( r_{0} / a_{h} ), \end{math}
because~\begin{math} \eta( a_{h} ) \leq \nu_{\mathrm{w}}( a_{h} ) \end{math} and~$\eta$ is increasing. Hence~\begin{math} \eta( a_h )\log( 1 / a_h )\to0. \end{math}
Finally~$a_h^2 \le h^{1/m},$ that is, \( a_{h}^{m} \leq \ell, \) so~\begin{math} \log^{+}(a_{h}^{2}/\ell) \leq (m-2)\log(1/a_{h}) \end{math} and the first
term also tends to zero.

Combining the bounds for the exponent and the amplitude, on the positive half we
have~\begin{math} \pi_h(r_\rho+a_{h}x)/\pi_h(r_\rho) \le C\mathrm e^{-c'x^2}, \end{math} with a positive lower bound
for~\begin{math} \lvert x\rvert\leq1. \end{math} By reflection~\begin{math} \pi_h \end{math} is even, so the positive half carries mass~\(1 / 2.\) Hence
\begin{math} a_h\pi_h( r_\rho )\asymp1, \end{math} and~\eqref{eq:p5-width} follows by taking~\(L^{q}\) norms on the two halves.

\smallskip\noindent\emph{Step 7: the equivalences for the last term of~\eqref{eq:perturbation-condition}.}
Up to~$\ell = \sqrt h$ this term is the norm of~\(T_{ h }B,\) where~$T_{h}B=\lparen \ell/w\rparen m_{h}^{1/2}B$ maps the space of
invariant forms in~\(L^p(K_0)\) to~$ L^{2}. $ The operator norm is~\(N_{p,h}\) by definition. Uniform convergence on the unit
ball therefore means~\begin{math} N_{p, h}\to0. \end{math}

Suppose~\(T_{ h }B\to0\) for each fixed~\begin{math} B. \end{math} Then the norms are bounded along every sequence~\begin{math} h_{j}\to0 \end{math} by the uniform
boundedness principle, so~\(N_{p, h} = \mathcal{O}( 1 ).\) Conversely, let~\(N_{p, h} = \mathcal{O}( 1 ).\) For bounded~$B$
\begin{equation*}
  \lVert T_{h}B\rVert_{2} \leq \frac\ell w\,\lVert B\rVert_{\infty}\,\nu_{h}( K_{1} )^{1 / 2} \leq C\,\frac\ell w\,\lVert B\rVert_{\infty}\longrightarrow0
\end{equation*}
by~\eqref{eq:p5-total-mass}. This settles~$p = \infty.$ For~$p<\infty$ bounded invariant forms are dense, since we may set~$B$ equal to zero
where~\(\lvert B\rvert>M,\) an invariant set, and let~$M \to \infty.$ If~$B'$ is bounded
and~\(\lVert B - B'\rVert_{p} \leq \delta,\) then~\(\limsup\lVert T_{h}B\rVert \leq C\delta.\)

We evaluate the conditions. For bounded~$U$ we have~\(\lvert\rho\rvert \leq Ch^{1 - 1 / m}\) and~\(w \asymp h^{1 / ( 2m )}.\)
The right hand side of~\eqref{eq:magnetic-norm} is then comparable to
\begin{equation*}
  h^{\frac{m - 1}{2m}}\,h^{-\frac{1 + m( n - 2 )}{2mp}} = h^{\left ( \left ( m - 1 \right ) p - m \left ( n - 2 \right ) - 1 \right ) / \left ( 2 m p \right )}
\end{equation*}
for finite~$p,$ and to~\begin{math} h^{( m - 1 ) / ( 2m )} \end{math} for~$p = \infty.$ It is bounded, respectively tends to zero, exactly under the two
conditions on~$p$ in the proposition.

Let~\(n = p = 2.\) Passing to subsequences we may again assume that~$U$ is bounded below or tends to~$-\infty.$ If~$U$ is bounded below,
then~\begin{math} \ell / w \asymp ( h^{1 - 1 / m} + \rho_{+} )^{1 / 2}, \end{math} and~\eqref{eq:magnetic-norm} becomes
\begin{equation*}
  N_{2, h} \asymp ( h^{1 - 1 / m} + \rho_{+} )^{3 / 4} / h^{1 / 4}.
\end{equation*}
As~\begin{math} 1 - 1 / m\geq1 / 2>1 / 3, \end{math} this is bounded precisely when~\begin{math} \rho_{+} = \mathcal{O} ( h^{1 / 3} ) \end{math} and tends to zero precisely
when~\begin{math} \rho_{+} = o ( h^{1 / 3} ). \end{math} If~\(U \to - \infty,\) then~\(\rho_{+}=0\) and~\begin{math} w \asymp h^{1 / ( 2m )}\lvert U\rvert^{1 / ( 2m - 2 )}. \end{math} The upper
bound in~\eqref{eq:singular-magnetic-bound} gives
\begin{equation*}
  N_{2, h} \leq C\frac{\ell^{1 / 2}}w = \mathcal{O} \big( h^{1 / 4 - 1 / ( 2 m )} \lvert U \rvert^{-1 / ( 2 m - 2 )} \big ) = o ( 1 ),
\end{equation*}
since~$m\geq2.$ Both conditions on~$\rho_{+}$ hold in this case as well. This proves all assertions about~\(N_{p, h}.\)

\smallskip\noindent\emph{Step 8: two consequences of the hypothesis.}
First we show that the hypothesis~\eqref{eq:perturbation-condition} implies the crude bound
\begin{equation}\label{eq:p5-crude}
  \lVert W \rVert_{L^{1}( \mathrm{d}X )} + \lVert B \rVert_{L^{2}( \mathrm{d}X )}^{2} \leq \exp \left ( \tfrac{S_{*}}{16 h} \right )
\end{equation}
for small~$h.$ This is the only unweighted bound we shall need. On~$K_{1}$ we have~\begin{math} \Psi<S_{*}+S_{*}/32. \end{math}
By~\eqref{eq:p5-density} and~\eqref{eq:p5-gzero},
\begin{equation*}
  m_{h} = h^{1 - n / 2 + o( 1 )}\,\frac{\mathrm{e}^{-\Psi / h}}{g_{0}} \geq \exp\Big( -\frac{S_{*}/32 + o( 1 )}h\Big ).
\end{equation*}
Hence the unweighted norms are at most~\begin{math} \exp( ( S_{*}/32 + o( 1 ) ) / h ) \end{math} times the weighted ones. The latter satisfy~\begin{math} \lVert W\rVert_{L^{1}( \mathrm{d}\nu_{h} )} \leq h\,\mathfrak{e}_{h} \end{math}
and~\begin{math} \lVert B\rVert_{L^{2}( \mathrm{d}\nu_{h} )}^{2} \leq ( w^{2} / h )\,\mathfrak{e}_{h}^{2}. \end{math} This gives~\eqref{eq:p5-crude}.

Second, we prove the last sentence of the first paragraph of the proposition, that is, that the middle term
of~\eqref{eq:perturbation-condition} can be omitted if~\(B\cdot p_{-}=0\) or~\(B\cdot p_{+}=0.\) Repeat the
argument for~\eqref{eq:p5-descent} with the full gradient, i.e., with~\(T Y = Y - \delta \nabla \Psi ( Y )\)
and~\begin{math} a ( Y ) = \lvert \nabla \Psi ( Y ) \rvert / \ell \end{math} for~\(Y \in K_{0}.\) For small~$\delta$ this map sends~$K_{0}$ into~$K_{1},$
its Jacobian is comparable to one, and the same Taylor expansion gives~\eqref{eq:p5-descent}. Therefore
\begin{equation*}
  \int_{K_{0}} \exp \Big( \frac{\delta\lvert \nabla \Psi \rvert^{2}}{4h} \Big ) \mathrm{d}\nu_{h}
 \leq C\int_{K_{0}}m_{h}( TY )\,\mathrm{d}Y \leq C'\nu_{h}( K_{1} ) \leq C'' .
\end{equation*}
In particular
\begin{equation*}
  \lVert \nabla \Psi \rVert_{L^{2} ( K_{0}, \mathrm{d} \nu_{h} )} \leq C \ell .
\end{equation*}
If~\(p_{+} \cdot B = 0,\) then~\begin{math} ( p_{-}-p_{+} )\cdot B = p_{-}\cdot B = ( p_{-}+p_{+} )\cdot B = \nabla\Psi\cdot B. \end{math} If~\(p_{-}\cdot B = 0,\) the same holds up to
sign. By the Cauchy--Schwarz inequality
\begin{equation*}
  \frac1w\,\lVert( p_{-}-p_{+} )\cdot B\rVert_{L^{1}( \mathrm{d}\nu_{h} )} \leq \frac1w\,\lVert\nabla\Psi\rVert_{L^{2}( K_{0}, \mathrm{d}\nu_{h} )}\lVert B\rVert_{L^{2}( \mathrm{d}\nu_{h} )}
 \leq \frac{C\ell}w\,\lVert B\rVert_{L^{2}( \mathrm{d}\nu_{h} )} .
\end{equation*}
Thus the middle term is bounded by a constant times the last one.

\smallskip\noindent\emph{Step 9: three independent coefficients.}
We vary the electric perturbation~$W$ and the two vector potentials~$A, B$ separately, using
\hypertarget{independent-parameters}{coefficients}~\(a, z, \beta,\) respectively. This keeps
the possibly singular term~$\beta B$ real when we continue the coefficient~$z$ of~$A$ to
complex values. From now on~$a$ denotes this coefficient, and not the function in~\eqref{tube-density}. Fix an~$R$-invariant
\(\chi \in C_{c}^{\infty} ( \operatorname{int} K_{1} )\) with~\(0 \leq \chi \leq 1\) and
$\chi = 1$ near~$K_{0}.$ For~$0 \leq a \leq 1$ and bounded real~$z, \beta,$ let
\begin{equation*}
  \mathcal{D} \coloneqq - \mathrm{i} h \nabla - \left ( h / w \right ) \left ( z A + \beta B \right ),
    \qquad P \coloneqq \mathcal{D}^{2} + V_{\rho} + a W, \qquad g \left ( z, \beta, a \right )
    \coloneqq E_{-} \left ( P \right ) - E_{+} \left ( P \right ).
\end{equation*}
By the definition of~$\lambda$ the field strength is~\begin{math} \varepsilon = h\lambda / ( M_{*}w ). \end{math} At~\(z = \lambda / M_{*}\) the two gaps to compare are therefore
\begin{equation*}
  \Delta_{h, 0}^{\mathrm{sgn}} = g ( z, 0, 0 ), \qquad \Delta_{h, 1}^{\mathrm{sgn}} = g ( z, z, 1 ).
\end{equation*}
We use the form realization of \S\ref{sec:common-reduction}. It is available since~$B \in L^{2}$ and~$W \in L^{1}$
by~\eqref{eq:p5-crude}.

Both the decay estimate~\eqref{weighted-state} and the asymptotics~\eqref{oscillator-levels} hold for~$P$ with the
same~$d_{ \pm }$ and the same oscillators, uniformly in~\(a, \beta, z.\) Indeed~$aW\geq0$ only increases the left hand side
of the Agmon identity~\eqref{eq:agmon-identity}. The real potential~$\beta B$ enters that identity only
through the nonnegative term~\(\lVert D_{\alpha} v\rVert^{2}.\) Finally~$B$ and~$W$ vanish near the wells. The trial functions for the
upper bounds, and the localized forms compared with the oscillators, are therefore unchanged. In particular
every operator below has a spectral gap of size at least~$ch$ above its lowest eigenvalue on~$U_ \pm ,$ and
on~$\mathbb{R}^{n}$ in either parity space.

Let~$v_{-}$ be the normalized Dirichlet ground state of~$P$ on~$U_{-},$ with the phase
of \S\ref{sec:single-well}, and put~\(v_{+} = v_{-} \circ R.\) The claim of Steps 10--12 is, for real~$z,$
\begin{equation}\label{eq:perturbed-state}
  \left\lvert v_{\pm} \right\rvert \leq C u_{\pm} \quad \text{on } K_{1}, \qquad \int_{K_{0}} \left\lvert \mathcal{D} f_{\pm} \right\rvert^{2}\,\mathrm{d} \nu_{h} \leq C h, \qquad f_{\pm} \coloneqq v_{\pm} / u_{\pm}.
\end{equation}

\smallskip\noindent\emph{Step 10: continuation in~$z$ and the well energy.}
Only~$z$ will take complex values. Fix a real~$z_{0}$ and put~\(Q \coloneqq P ( z_{0} ) + h\) on either well domain. We have
\begin{equation}\label{eq:p5-momentum-bounds}
  \left \lVert \mathcal{D} \left ( z_{0} \right ) Q^{-1 / 2} \right \rVert \leq 1, \qquad \left \lVert
    \left ( \mathcal{D} \left ( z \right ) - \mathcal{D} \left ( z_{0} \right ) \right ) Q^{-1 / 2}
    \right \rVert \leq C \left \lvert z - z_{0} \right \rvert \,\ell / w.
\end{equation}
The first bound holds since~\begin{math} \lVert\mathcal{D}( z_{0} )u\rVert^{2} \leq \langle u, Qu\rangle. \end{math} For the second one, the
difference is multiplication by~\begin{math} -( h / w )( z - z_{0} )A. \end{math} Here~$A$ is bounded on the bounded well domain
and~\begin{math} \lVert Q^{-1 / 2}\rVert \leq h^{-1 / 2}. \end{math} The product is at most~\begin{math} C( h / w )\lvert z - z_{0}\rvert h^{-1 / 2}. \end{math}

We repeat the resolvent estimate in the proof of Lemma~\ref{lem:parity-eigenvalues} in this notation. For~\(\lvert z - z_{0}\rvert<1\) expand the product of the two momenta in the form of~\(P( z ).\)
By~\eqref{eq:p5-momentum-bounds}
\begin{equation*}
  \big\lVert Q^{-1 / 2}( P( z ) - P( z_{0} ) )Q^{-1 / 2}\big\rVert \leq C\,\ell / w = o( 1 ).
\end{equation*}
On a circle of radius~$ch$ about the lowest eigenvalue of~\(P( z_{0} )\) the
operator~\begin{math} Q^{1 / 2}( P( z_{0} ) - \zeta )^{-1}Q^{1 / 2} \end{math} is bounded, by the spectral theorem and the gap. The Neumann series shows that the
circle stays in the resolvent set of~$P( z )$ and that
\begin{equation*}
  \lVert( P( z ) - \zeta )^{-1} - ( P( z_{0} ) - \zeta )^{-1}\rVert \leq \frac{C}{h}\cdot\frac\ell w .
\end{equation*}
Integrating over the circle, of length~$2\pi ch,$ we see that the Riesz projection~$\mathcal{P}_{z}$ is holomorphic in~$z$
for~\(\lvert z - z_{0}\rvert<1\) and changes by~\begin{math} \mathcal{O} ( \ell / w ) = o ( 1 ). \end{math} It has rank
one, and its eigenvalue~\(\mu = \mu( z )\) is holomorphic with~\(\lvert\mu( z )\rvert \leq Ch.\) As in \S\ref{sec:single-well} define
\begin{equation*}
  v_ \pm ( z ) = \frac{\mathcal{P}_{z}G}{\langle G, \mathcal{P}_{z}G\rangle^{1 / 2}},
\end{equation*}
where~$G$ is the cut-off normalized Gaussian~\(G_{h}^{a}\) at the well. The denominator stays away from zero.
Indeed~\(W = B = 0\) on the support of~$G,$ and there the coefficients of~$P / h$ in the variables~\(Y = ( x - a_ \pm ) / \ell\) converge to those of the
oscillator, since~\(\ell / w\to0.\) Hence~\begin{math} \lVert( 1 - \mathcal{P}_{z_{0}} )G\rVert = o( 1 ) \end{math} and~\begin{math} \langle G, \mathcal{P}_{z}G\rangle = 1 + o( 1 ). \end{math}
In the Neumann series the resolvent has the form~\begin{math} Q^{-1 / 2}K_{z}Q^{-1 / 2} \end{math} with~$K_{z}$ bounded and holomorphic in~$z.$
Hence~\(Q^{1 / 2}\mathcal{P}_{z}G\) is holomorphic in~$L^{2},$ and so is~\(\mathcal{D}( z )\mathcal{P}_{z}G\) by~\eqref{eq:p5-momentum-bounds}.
Thus~$v_ \pm$ are holomorphic with values in the form domain and~\begin{math} \lVert v_ \pm ( z )\rVert = 1 + o( 1 ). \end{math} The formula does not depend on~$z_{0},$ so
the continuations for different~$z_{0}$ agree. The identity~\(v_{+}=v_{-}\circ R\) persists by holomorphy.

The two wells have the same energy~$\mu.$ We claim that
\begin{equation}\label{eq:p5-energy}
  \lvert\mu( z ) - \mu_{0}\rvert \leq Ch( h / w )^{2} + \mathcal{O}( \mathrm{e}^{-c / h} ) = \mathcal{O}( h^{2} ), \qquad\lvert z - z_{0}\rvert<\tfrac{1}{4} .
\end{equation}
Let~$ \mathsf B $ be a small fixed ball about the well on which~\(W = B = 0,\) and let~$\mu_{\mathsf B}( z )$ be the lowest Dirichlet
eigenvalue of~\(P(z)\) on~\(\mathsf B.\) For real~$ z $ domain monotonicity gives~$\mu \le \mu_{\mathsf B}.$ Conversely use~\(\chi_{\mathsf B}v\)
as a trial function, where~\(v\) is the ground state on the well domain and~$\chi_{\mathsf B}$ is a cutoff supported in~$ \mathsf B $ and equal to one near the
well. By the cutoff identity and the decay~\eqref{weighted-state},
\begin{equation*}
  \mu_{\mathsf B} \leq \mu + h^{2}\,\frac{\lVert v\nabla\chi_{\mathsf B}\rVert^{2}}{\lVert\chi_{\mathsf B}v\rVert^{2}} \leq \mu + \mathrm{e}^{-c / h}.
\end{equation*}
Thus~\begin{math} \mu - \mu_{\mathsf B} = \mathcal{O}( \mathrm{e}^{-c / h} ) \end{math} for real~\begin{math} z. \end{math} Both functions are holomorphic and~\begin{math} \mathcal O(h) \end{math}
for~\begin{math} \lvert z-z_{0}\rvert<1. \end{math} The two-constants estimate~\eqref{eq:two-constants} with factor~\begin{math} 7/16 \end{math} shows
that the difference is still~\begin{math} \mathcal O(\mathrm e^{-c'/h}) \end{math} for~\(\lvert z - z_{0}\rvert<1 / 4.\) The same comparison at zero field
relates~\begin{math} \mu_{0} \end{math} to~\begin{math} \mu_{\mathsf B}(0). \end{math} On~\begin{math} \mathsf B \end{math} the operator contains neither~\begin{math} W \end{math} nor~\begin{math} B. \end{math} The proof
of~\eqref{eq:one-well-energy} applies to any bounded domain containing just this well. With~\begin{math} \varepsilon = ( h / w )z \end{math} it gives
\begin{equation*}
  \lvert\mu_{\mathsf B}( z ) - \mu_{\mathsf B}( 0 )\rvert \leq Ch\,\lvert( h / w )z\rvert^{ 2 } .
\end{equation*}
Since~\begin{math} w \ge \ell, \end{math} this is~\(\mathcal{O}( h^{2} ).\) This proves~\eqref{eq:p5-energy}.

\smallskip\noindent\emph{Step 11: the pointwise bound.}
Recall that~$\theta_ \pm$ are the phases~\eqref{eq:phase-and-transport} of the two wells, that bars denote averages at
scale~\begin{math} \ell, \end{math} and that~\begin{math} A_{\ell}=A-\nabla\bar\theta_ \pm . \end{math} We show that, on a neighborhood of~\begin{math} K_{1} \end{math} and for~\begin{math} \lvert z - z_{0}\rvert<1 / 4, \end{math}
\begin{equation}\label{eq:phase-removed}
  \left \lvert \widetilde{v}_{ \pm } \right \rvert \leq C u_{ \pm }, \qquad \widetilde{v}_{ \pm } \coloneqq
    \exp \left ( -\tfrac{\mathrm{i} z \bar{\theta}_{ \pm }}{w} \right ) v_{ \pm }.
\end{equation}
For real~\(z\) the exponential has modulus one, and this is the first bound in~\eqref{eq:perturbed-state}.

The method is that of Lemma~\ref{lem:dirichlet-state}: \begin{math} \lvert\widetilde v_ \pm \rvert \end{math} is a subsolution
of a real equation, and we compare it with the supersolution constructed there. Removing the phase
replaces~\begin{math} A \end{math} by~\begin{math} A_\ell, \end{math} so~\begin{math} \widetilde v_ \pm \end{math} solves the equation with vector
potential~\begin{math} \lparen h / w \rparen \lparen z A_{\ell} + \beta B \rparen . \end{math} Its imaginary part is~\begin{math} \lparen h / w \rparen \lparen \operatorname{Im} z \rparen A_{ \ell }. \end{math}
Kato's inequality~\eqref{eq:kato-inequality} applies with
\begin{equation*}
  A_{0} = \lparen h / w\rparen \big( \lparen \operatorname{Re}z\rparen A_{\ell} + \beta B\big ) \in L^{2}_{\mathrm{loc}}, \qquad B'=A_{\ell}, \qquad b = \lparen h / w\rparen \operatorname{Im} z,
\end{equation*}
and with~\begin{math} V_{\rho} + aW \end{math} in place of~\begin{math} V. \end{math} Let~\begin{math} L \end{math} be the operator in~\eqref{eq:kato-inequality} formed with~\begin{math} V_{\rho} \end{math} alone. Then
\begin{equation*}
  L \lvert \widetilde{v}_{\pm} \rvert \leq-a W \lvert \widetilde{v}_{\pm} \rvert \leq 0 .
\end{equation*}
The singular coefficients have disappeared from the inequality.

We compare on~\begin{math} \Omega\cap\{d>\mathsf r^{2}h\},\end{math} where~\begin{math} d=d_ \pm, \end{math} the constant~\begin{math}\mathsf r\end{math} is large, and\nobreakspace \begin{math} \Omega,\Phi \end{math} are chosen
as in~\eqref{eq:boundary-weight} for a compact neighborhood\nobreakspace \begin{math} K \end{math} of\nobreakspace \begin{math}K_1.\end{math} In the notation of \S\ref{sec:magnetic-transport} the
field variable is now\nobreakspace \begin{math} ( \ell / w )z = o( 1 ). \end{math} By~\eqref{eq:p5-energy} the energy
satisfies\nobreakspace \begin{math} \mu - \mu_{0} = \mathcal {O}( h^{2} ), \end{math} as was used there. Hence~\eqref{eq:comparison-function} holds, and\nobreakspace \begin{math} L( u_ \pm f )\geq0 \end{math}
for the bounded function\nobreakspace \begin{math} f = ( 1 + \sqrt {d} ) \mathrm {e}^{k d}\geq1. \end{math} As shown in \S\ref{sec:single-well}, also\nobreakspace \begin{math} L( \mathrm {e}^{-\Phi / h} )>0 \end{math} in this region. It remains to
compare the boundary values.

\emph{Inner boundary\nobreakspace \begin{math} d=\mathsf r^{ 2 }h. \end{math}} Here\nobreakspace \begin{math} \lvert x - a_ \pm \rvert \leq C\ell. \end{math} In the variable\nobreakspace \begin{math} Y = \lparen x - a_ \pm \rparen / \ell \end{math} the equation for\nobreakspace \begin{math} v_ \pm \end{math} has bounded coefficients.
The interior estimate~\eqref{eq:interior-estimate} gives\nobreakspace \begin{math} \lvert v_ \pm \rvert \le Ch^{-n/4}. \end{math} By~\eqref{eq:harmonic-approximation} at zero field,
\begin{math} u_ \pm  \geq ch^{-n / 4} \end{math} there. Since\nobreakspace \begin{math} \theta_ \pm \end{math} is Lipschitz and vanishes at the well,
$\lvert\bar\theta_ \pm \rvert/w \le C\ell/w\to0.$ Thus\nobreakspace \begin{math} \lvert\widetilde v_ \pm \rvert \leq Cu_ \pm . \end{math}

\emph{Outer boundary\nobreakspace \ensuremath{\partial\Omega.}} This set has positive distance from\nobreakspace \begin{math} K_0, \end{math} so\nobreakspace \(W=B=0\) near it.
The decay~\eqref{weighted-state} and the interior estimate~\eqref{eq:interior-estimate} on balls of radius\nobreakspace \begin{math} h \end{math}
give\nobreakspace \begin{math} \lvert v_ \pm \rvert \le h^{-N}\exp(-(1-\delta')d/h) \end{math} for every fixed\nobreakspace \begin{math} \delta'>0. \end{math} The phase factor is at
most\nobreakspace \begin{math} \mathrm{e}^{C / w}. \end{math} As\nobreakspace \begin{math} 1/w\ll1/h \end{math} and\nobreakspace \begin{math} \Phi \leq d - c \end{math} on\nobreakspace \begin{math} \partial\Omega, \end{math} for small\nobreakspace \begin{math} \delta' \end{math} the product is at
most\nobreakspace \begin{math} h^{-N}\mathrm e^{-\Phi/h}. \end{math}

The comparison principle after~\eqref{eq:kato-inequality} therefore gives
\begin{equation*}
  \lvert\widetilde v_\pm\rvert\leq Cu_\pm f+h^{-N}\mathrm e^{-\Phi/h}\quad\text{in }\Omega\cap\{d>\mathsf r^2h\}.
\end{equation*}
On\nobreakspace $ K $ we have~$\Phi \ge d+c,$ so the last term is at most\nobreakspace \begin{math} \mathrm e^{-c/(2h)}u_ \pm \end{math} because\nobreakspace \begin{math} b_{\pm,h}=h^{o(1)}. \end{math}
This proves~\eqref{eq:phase-removed}. All constants are uniform for\nobreakspace \begin{math} 0 \le a\leq1 \end{math} and bounded\nobreakspace $\beta.$

\smallskip\noindent\emph{Step 12: the gradient of the quotient.}
In this step~$ z $ is real. We prove the second bound in~\eqref{eq:perturbed-state}. The idea is to
write\nobreakspace \begin{math} v_{-}=u_{-}f_{-} \end{math} and to subtract the scalar equation for\nobreakspace \begin{math} u_- \end{math} from the equation for\nobreakspace \begin{math} v_-. \end{math} This would naturally
produce the weight~\(u_{-}^{2}.\) To obtain the weight~\(u_{-}u_{+}\) of~$\nu_{h}$ we take the test function
\begin{equation*}
  \eta v_-,\qquad \eta = \chi u_{+} / u_{-},\qquad\text{so that}\qquad \eta u_{-}^{2} = \chi u_{-} u_{+}.
\end{equation*}

For a real positive~$u$ the product rule reads~\begin{math} \mathcal{D}( uf ) = u\mathcal{D}f - \mathrm{i}hf\nabla u. \end{math} The vector potential is real, so
\begin{math} \operatorname{Re}\big( \overline{\mathcal{D}f}\cdot( -\mathrm{i}hf )\big ) = \tfrac{1}{2}h^{2}\nabla\lvert f\rvert^{2}. \end{math} Expanding the
square we get
\begin{equation}\label{eq:p5-product-rule}
  \left \lvert \mathcal{D} \left ( u f \right ) \right \rvert^{2} = u^{2} \left \lvert \mathcal{D} f
    \right \rvert^{2} + h^{2} \nabla u \cdot \nabla \left ( u \left \lvert f \right \rvert^{2} \right ).
\end{equation}
Write~\(u = u_{-},\) \(f = f_{-},\) \(v = v_{-}.\) On~$K_{1}$ the function~$u$ is~$C^{1}$ and positive. The function~$f$ is bounded by Step 11
and lies in~$H^{1}.$ The form domain therefore contains~$\eta v.$ Testing the equation~\(( P - \mu )v = 0\) against~$\eta v$ and taking real
parts gives
\begin{equation*}
  \int\eta\lvert\mathcal{D}v\rvert^{2} + \frac{h^{2}}2\int\nabla\eta\cdot\nabla\lvert v\rvert^{2} + \int( V_{\rho} + aW - \mu )\,\eta\lvert v\rvert^{2} = 0,
\end{equation*}
since~\begin{math} \operatorname{Re}( \mathrm{i}h\bar{v}\,\mathcal{D}v ) = \tfrac{1}{2}h^{2}\nabla\lvert v\rvert^{2}. \end{math} Testing the
equation~\begin{math} ( -h^{2} \Delta + V_{\rho} ) u = \mu_{0} u \end{math} against~\(\eta u\lvert f\rvert^{2}\) gives
\begin{equation*}
  h^{2}\int\eta\,\nabla u\cdot\nabla( u\lvert f\rvert^{2} ) + h^{2}\int u\lvert f\rvert^{2}\,\nabla u\cdot\nabla\eta + \int( V_{\rho} - \mu_{0} )\,\eta u^{2}\lvert f\rvert^{2} = 0 .
\end{equation*}
Insert~\eqref{eq:p5-product-rule} in the first identity and subtract the second. The terms with~$V_{\rho}$ cancel.
Since~\begin{math} \tfrac{1}{2}\nabla( u^{2}\lvert f\rvert^{2} ) = u\lvert f\rvert^{2}\nabla u + \tfrac{1}{2}u^{2}\nabla\lvert f\rvert^{2}, \end{math} the terms
with~\(u\nabla u\cdot\nabla\eta\) cancel too. What remains is the first of the following two lines.
\begin{align*}
  \int \eta u_{-}^{2} \big( \left \lvert \mathcal{D} f_{-} \right \rvert^{2} + \left ( a W + \mu_{0} -
    \mu \right ) \left \lvert f_{-} \right \rvert^{2} \big )\,\mathrm{d} X & = -\frac{h^{2}}{2} \int
    u_{-}^{2} \nabla \eta \cdot \nabla \left \lvert f_{-} \right \rvert^{2}\,\mathrm{d} X, \\
  \operatorname{div} \left ( u_{-}^{2} \nabla \eta \right ) & = u_{-} u_{+} \left ( \Delta \chi + 2
    \nabla \log u_{+} \cdot \nabla \chi \right ).
\end{align*}
For the second line write~\begin{math} u_{-}^{2}\nabla\eta = u_{-}u_{+}\nabla\chi + \chi( u_{-}\nabla u_{+}-u_{+}\nabla u_{-} ) \end{math} and take the
divergence. The term~\begin{math} \chi( u_{-} \Delta u_{+} - u_{+} \Delta u_{-} ) \end{math} vanishes, because~$u_{+}$ and~$u_{-}$ solve the same equation with
the same energy~$\mu_{0}.$ The other terms add up to the right hand side.

Integrate the first line by parts. There is no boundary term, as~$\chi$ has compact support in~$\operatorname{int}K_{1}.$ Multiply by~\(h / g_{0}\)
and recall~\begin{math} \mathrm{d}\nu_{h} = ( hu_{-}u_{+}/g_{0} )\,\mathrm{d}X. \end{math} We obtain
\begin{equation*}
  \int\chi\big( \lvert\mathcal{D}f_{-}\rvert^{2} + ( aW + \mu_{0} - \mu )\lvert f_{-}\rvert^{2}\big )\,\mathrm{d}\nu_{h}
  =\frac{h^{2}}2\int\lvert f_{-}\rvert^{2}( \Delta\chi + 2\nabla\log u_{+}\cdot\nabla\chi )\,\mathrm{d}\nu_{h} .
\end{equation*}
Since~\(h \lvert \nabla \log u_{+} \rvert \leq C,\) the right hand side is at most~\begin{math} C h \int_{K_{1}} \lvert f_{-} \rvert^{2}\,\mathrm{d} \nu_{h} \leq C' h \end{math}
by the pointwise bound of Step 11 and~\eqref{eq:p5-total-mass}. On the left~\(a W \geq 0,\) and by~\eqref{eq:p5-energy} the term
with~\(\mu_{0} - \mu\) is~\(\mathcal{O}( h^{2} ).\) As~$\chi = 1$ on~$K_{0},$ this proves~\eqref{eq:perturbed-state} for~$f_{-}.$
Reflection gives it for~\(f_{+} = f_{-}\circ R,\) since~$K_{0}$ and~$\nu_{h}$ are invariant.

\smallskip\noindent\emph{Step 13: differentiation of the eigenvalues.}
For a smooth electric perturbation supported away from the wells at zero field see
Simon~\cite[(1.6), Theorem~1.4]{SimonIV}. Here we explain why the Feynman--Hellmann
formula~\cite{Feynman} applies even for~\(B \in L^{2},\) \(W \in L^{1}.\) Fix~$h$ and a real~$z,$ and choose one of the two
parity spaces. Let~$q_{t},$ $E_{t},$ $\psi_{t}$ be the form, the lowest eigenvalue and a normalized ground state
at~\(t = ( \beta, a ).\) Constants~$C_{h}$ may depend on~$h.$ We show that~$E_{t}$ is differentiable and
\begin{equation}\label{eq:p5-feynman}
  \nabla_{t} E_{t} = \left ( \nabla_{t} q_{t} \right ) \left ( \psi_{t} \right ),
\end{equation}
with one-sided derivatives in~$a$ at the ends~\(a = 0, 1.\) The derivatives of the form are
\begin{equation}\label{eq:p5-form-derivatives}
  \partial_{\beta} q_{t}( \psi )=-2 ( h / w ) \operatorname{Re} \langle B \psi, \mathcal{D} \psi \rangle, \qquad
  \partial_{a}q_{t}( \psi ) = \int W \lvert \psi \rvert^{2}\,\mathrm{d}X .
\end{equation}

\emph{Bounded eigenfunctions.} Kato's inequality~\eqref{eq:kato-inequality} with~$b = 0$
gives~\begin{math} -\Delta \lvert \psi_{t} \rvert \leq C_{h} \lvert \psi_{t} \rvert. \end{math} Hence the function~\begin{math} \lvert \psi_{t} ( X ) \rvert\,\mathrm{e}^{\sqrt{C_{h}} y} \end{math} of the~$n + 1$
variables~\(( X, y )\) is subharmonic. The mean value inequality on a ball bounds its value at~\(( X, 0 )\) by the~$L^{2}$ norm
of~$\psi_{t}.$ Thus~\begin{math} \lVert \psi_{t} \rVert_{L^{\infty} ( K_{1} )} \leq C_{h} \end{math} uniformly in~$t.$ In
particular~\(B \psi_{t} \in L^{2}.\) From~\(\mathcal{D}\psi_{t} \in L^{2}\) we conclude~\(\nabla\psi_{t} \in L^{2}_{\mathrm{loc}}.\)

\emph{A common domain.} We show that~$\psi_{t}$ belongs to the domain of every~$q_{s}.$ Take an~$R$-invariant cutoff~$\zeta$ equal to one near~$K_{0}.$
Off~$K_{0}$ the two forms agree, so~\(( 1 - \zeta )\psi_{t}\) is in both domains. The function~$\zeta\psi_{t}$ is
bounded, compactly supported and in~$H^{1}.$ Its radial mollifications preserve the parity. They converge
in~$H^{1},$ they are uniformly bounded, and a subsequence converges almost everywhere. By dominated convergence they converge
in~\begin{math} L^{2} ( ( \lvert B \rvert^{2} + W ) \,\mathrm{d} X ) \end{math} as well, and hence in the form norm of~$q_{s}.$

\emph{Two-sided bound for the increments.} We may now use each ground state as a trial function for the other form,
\begin{equation*}
  \left ( q_{s} - q_{t} \right ) \left ( \psi_{s} \right ) \leq E_{s} - E_{t} \leq \left ( q_{s} - q_{t}
    \right ) \left ( \psi_{t} \right ).
\end{equation*}
For~\(s = ( \beta', a' )\) and~\(t = ( \beta, a )\) the difference of the forms is
\begin{equation*}
  ( q_{s} - q_{t} )( \psi )=-\frac{2h}w( \beta'-\beta )\operatorname{Re}\langle B\psi, \mathcal{D}( t )\psi\rangle
  +\frac{h^{2}}{w^{2}}( \beta'-\beta )^{2}\lVert B\psi\rVert^{2} + ( a'-a )\int W\lvert\psi\rvert^{2}\,\mathrm{d}X .
\end{equation*}
By the supremum bound and~\begin{math} \lVert \mathcal{D} ( j ) \psi_{j} \rVert \leq \sqrt{E_{j}} \end{math} for~\(j = s, t,\) both bounds
are~\(\mathcal{O}_{h} ( \lvert s - t \rvert ).\) Therefore~\(E_{s} \to E_{t}\) and~\begin{math} q_{t} ( \psi_{s} ) = E_{s} - ( q_{s} - q_{t} )( \psi_{s} ) \to E_{t} \end{math} as~$s \to t.$

\emph{Convergence of the ground states.} Let~\begin{math} c_{s} = \langle\psi_{t}, \psi_{s}\rangle \end{math} and choose the phase of~$\psi_{s}$ with~\(c_{s}\geq0.\) If~\(E_{t}'>E_{t}\)
is the next level in the parity space, then~\begin{math} q_{t}( \psi_{s} ) \geq c_{s}^{2}E_{t} + ( 1 - c_{s}^{2} )E_{t}'. \end{math} Since~\begin{math} q_{t}( \psi_{s} ) \to E_{t}, \end{math} it follows that~\(c_{s}\to1,\)
so~\(\psi_{s} \to \psi_{t}\) in~$L^{2}.$ Moreover~\begin{math} q_{t}( \psi_{s} - \psi_{t} ) = q_{t}( \psi_{s} ) - 2c_{s}E_{t} + E_{t}\to0, \end{math} which is convergence in form norm. The
convergence also holds in~\begin{math} L^{2}( ( \lvert B\rvert^{2} + W )\,\mathrm{d}X ). \end{math} Indeed, on the set
where~\(\lvert B \rvert^{2} + W \leq M\) the squared norm is at most~\begin{math} M\lVert\psi_{s} - \psi_{t}\rVert^{2}. \end{math} On the complement it is at
most~$C_{h}$ times the integral of~\(\lvert B\rvert^{2} + W\) over that set. Let first~$s \to t$ and then~$M \to \infty.$

Consequently~\begin{math} \langle B\psi_{s}, \mathcal{D}( t )\psi_{s}\rangle \end{math} and~\(\int W\lvert\psi_{s}\rvert^{2}\) converge to their values
at~$\psi_{t}.$ Both variational bounds have the same first order expansion in~$s - t.$ This proves~\eqref{eq:p5-feynman}. In
particular~$E_{t}$ is differentiable jointly in~\(( \beta, a ),\) and the derivatives are bounded for fixed~$h.$

\smallskip\noindent\emph{Step 14: the derivatives of the signed gap.}
We take the odd energy minus the even one. The claim is
\begin{equation}\label{eq:gap-derivative}
  \begin{split}
    \partial_{\beta} g & = \frac{2 h}{w} \operatorname{Re} \int B \cdot \left( \bar{v}_{-}
      \mathcal{D} v_{+} + \overline{\mathcal{D} v_{-}}\,v_{+} \right) \,\mathrm{d} X + \mathcal{O} \left( \exp
      \left( -\tfrac{S_{*} + c}{h} \right) \right), \\
    \partial_{a} g & = -2 \operatorname{Re} \int W \bar{v}_{-} v_{+}\,\mathrm{d} X + \mathcal{O} \left( \exp
      \left( -\tfrac{S_{*} + c}{h} \right) \right).
  \end{split}
\end{equation}
The main terms are obtained by replacing the even and odd ground states~$\psi^ \pm$ in~\eqref{eq:p5-feynman}
by~\begin{math} \sigma_ \pm \coloneqq( v_{-} \pm v_{+} ) / \sqrt2. \end{math} For~$\sigma_ \pm$
\begin{equation*}
  \operatorname{Re}\langle B\sigma_ \pm , \mathcal{D}\sigma_ \pm \rangle = \tfrac{1}{2}\operatorname{Re}\big( \langle Bv_{-}, \mathcal{D}v_{-}\rangle + \langle Bv_{+}, \mathcal{D}v_{+}\rangle\big )
 \pm \tfrac{1}{2}\operatorname{Re}\big( \langle Bv_{-}, \mathcal{D}v_{+}\rangle + \langle Bv_{+}, \mathcal{D}v_{-}\rangle\big ).
\end{equation*}
In the difference odd minus even the diagonal terms cancel, and the mixed terms appear with coefficient~$-1.$ Multiplying by~\(-2h / w\) gives the first line, because
\begin{math} \operatorname{Re}( \bar{v}_{+}\mathcal{D}v_{-} ) = \operatorname{Re}( \overline{\mathcal{D}v_{-}}\,v_{+} ). \end{math} The electric term is treated in the same way.

We estimate the error of the replacement. In \S\ref{sec:common-reduction} take~\(r<S_{*}/16\) and~\(r<r' < S_{*} / 8,\) and
let both cutoffs~$\chi_ \pm$ of that section equal one on~$K_{1}.$ This is possible since~\begin{math} d_ \pm  \leq \Psi - S_{*}/3 \leq \tfrac{3}{4}S_{*} \end{math} on~$K_{1}.$ Recall~\begin{math} \mathfrak{r} = \exp( -( S_{\rho} - r' ) / h ). \end{math} Put
\begin{equation*}
  e_{ \pm } \coloneqq \psi^{ \pm } - \sigma_ \pm .
\end{equation*}
With suitable phases of~$\psi^ \pm$ we have
\begin{equation}\label{eq:p5-parity-error}
  \left \lVert e_{ \pm } \right\rVert_{L^{2} \left ( K_{1} \right )} + \left \lVert \mathcal{D} e_{ \pm }
    \right\rVert_{L^{2} \left ( K_{1} \right )} \leq C h^{-N} \mathfrak{r}, \qquad
    \left \lvert E_{ \pm } - \mu \right \rvert \leq C \mathfrak{r} .
\end{equation}
Indeed the function~\begin{math} \widehat\psi_ \pm = \chi_{-}v_{-} \pm \chi_{+}v_{+} \end{math} has parity~$\pm1$ and squared
norm~\(2+\mathcal O(\mathfrak r).\) By \S\ref{sec:common-reduction} it satisfies~$\lVert(P-\mu)\widehat\psi_ \pm \rVert \le C\mathfrak r.$ As~\begin{math} \mu \end{math} lies within~\(o(h)\) of~\(E_ \pm\) and the next level of the
same parity is higher by~$ch,$ the spectral theorem gives~$\lvert E_ \pm-\mu\rvert \le C\mathfrak r.$ It also shows that the component of~$\widehat\psi_ \pm$ orthogonal
to~$\psi^ \pm $ has norm at most~\begin{math} C\mathfrak r/h. \end{math} The quadratic form of~\begin{math} P \end{math} on this component is at most~\(C\mathfrak r^2/h,\) which bounds its momentum. After
division by~\begin{math} \sqrt2 \end{math} and correction of the norm we obtain~\eqref{eq:p5-parity-error}, since~\(\widehat\psi_ \pm / \sqrt2 = \sigma_ \pm\) on~$K_{1}.$

Next we bound~$e_ \pm$ in~\(L^{\infty}( K_{0} ).\) On~$K_{1}$
\begin{equation*}
  \left ( P - E_{ \pm } \right ) e_{ \pm } = \left ( E_{ \pm } - \mu \right ) \left ( v_{-} \pm v_{+} \right ) /
    \sqrt{2} .
\end{equation*}
Consider balls of radius~$2h$ centered in~$K_{0}$ and dilate them by~$1 / h.$ By Kato's
inequality~\eqref{eq:kato-inequality} the modulus~$u$ of the dilated function~$e_ \pm$ satisfies~\(-\Delta u \leq C u + D\)
with the constant~\begin{math} D = \sup\lvert( P - E_ \pm )e_ \pm \rvert. \end{math} We may take~$C\geq1.$ Then~\begin{math} -\Delta( u + D ) \leq C( u + D ), \end{math} and the mean
value argument of Step 13 gives
\[
  \sup_{B \lparen 0,1\rparen } u \leq C' \left(\left\lVert u \right\rVert_{L^{2} \lparen B \lparen 0,2\rparen \rparen }+D \right).
\]
Applied first to~\begin{math} v_{ \pm }, \end{math} for which~\begin{math} D = 0, \end{math} this gives~\begin{math} \lvert v_ \pm \rvert \leq Ch^{-n/2}. \end{math} Hence~\(D \le Ch^{-n/2}\mathfrak r\) for~\begin{math} e_ \pm, \end{math}
and~$\lVert e_\pm\rVert_{L^\infty(K_0)} \le Ch^{-N}\mathfrak r$ with a larger~$ N. $

On~\begin{math} K_{1} \end{math} we have~\(d_ \pm >S_{*}/3.\) The decay~\eqref{weighted-state} and the local supremum bound just proved therefore show that~\begin{math} \lVert v_ \pm \rVert_{L^{\infty}(K_{0})} \end{math}
and~\begin{math} \lVert\mathcal{D}v_ \pm \rVert_{L^{ 2 }( K_{ 0 } )} \end{math} are at most~\(C \exp (-S_*/(4 h)).\)
Every product in the error contains at least one factor~$e_ \pm$ or~$ \mathcal{D}e_ \pm . $ The other factor is a well state, or its momentum, or again~$e_ \pm$ or~\(\mathcal {D}e_ \pm ,\) for which the
bound is even smaller. By~\eqref{eq:p5-crude} the perturbation contributes at most~$\lVert B\rVert_{2} + \lVert W\rVert_{1}\leq2\exp( S_{*} / ( 16h ) ).$ Altogether the errors are at most
\begin{equation*}
  C h^{-N} \mathfrak{r} \exp \Big( \frac{S_{*}}{16h} - \frac{S_{*}}{4h} \Big )
  =Ch^{-N}\exp\Big( -\frac{S_{\rho} - r'+3S_{*}/16}h\Big ) = \mathcal{O} \mleft ( \exp \mleft ( -\tfrac{S_{*} + c}{h} \mright ) \mright ).
\end{equation*}
In the last step we used~$r'<S_*/8$ and~\(S_\rho \to S_*.\) This proves~\eqref{eq:gap-derivative}.

\smallskip\noindent\emph{Step 15: the bound for the derivatives in~$\beta$ and~$a.$}
We show that, for real~$z,$
\begin{equation}\label{eq:singular-derivative}
  \frac{\left \lvert \partial_{\beta} g \right \rvert + \left \lvert \partial_{a} g \right \rvert
    }{g_{0}} \leq C \sigma_{h}.
\end{equation}
By~\eqref{eq:p5-gzero} the exponential errors in~\eqref{eq:gap-derivative} are at most~\(\mathrm{e}^{-c / h}g_{0}\) after
decreasing~$c.$ In the electric term use~\(\lvert v_ \pm \rvert \leq Cu_ \pm .\) Then
\begin{equation*}
  \frac2{g_{0}}\int W\lvert v_{-}v_{+}\rvert\,\mathrm{d}X \leq \frac{C}{g_{0}}\int Wu_{-}u_{+}\,\mathrm{d}X = \frac{C}{h}\int W\,\mathrm{d}\nu_{h} \leq C\mathfrak{e}_{h} .
\end{equation*}
For the magnetic term write~\(v_ \pm = u_ \pm f_ \pm .\) Since~\begin{math} \nabla\log u_ \pm =-p_ \pm / h + \nabla\psi_ \pm , \end{math} the product
rule and~\eqref{eq:logarithmic-derivative} give
\begin{equation*}
  \frac{\mathcal{D} v_{ \pm }}{u_{ \pm }} = \mathcal{D} f_{ \pm } - \mathrm{i}hf_ \pm \nabla\log u_ \pm = \mathcal{D} f_{ \pm } + \mathrm{i} \left ( p_{ \pm } + \mathcal{O} \left ( \ell
    s_{h} \right ) \right ) f_{ \pm }.
\end{equation*}
On conjugation~$\mathrm{i}p_{-}$ changes sign, and therefore
\begin{equation*}
  \bar{v}_{-}\mathcal{D}v_{+}+\overline{\mathcal{D}v_{-}}\,v_{+}=u_{-}u_{+}\Big( \bar{f}_{-}\mathcal{D}f_{+}+\overline{\mathcal{D}f_{-}}\,f_{+}
  +\mathrm{i}( p_{+}-p_{-} )\bar{f}_{-}f_{+}+\mathcal{O}( \ell s_{h} )\lvert f_{-}f_{+}\rvert\Big ).
\end{equation*}
Insert this in~\eqref{eq:gap-derivative} and divide by~$g_{0}.$ As~\(\lvert f_ \pm \rvert \leq C,\) the term with~\(p_{+}-p_{-}\) contributes at most
\begin{equation*}
  \frac Cw\lVert( p_{-}-p_{+} )\cdot B\rVert_{L^{1}( \mathrm{d}\nu_{h} )} \leq C\mathfrak{e}_{h} .
\end{equation*}
By the Cauchy--Schwarz inequality and~\(\nu_{h}( K_{0} ) \leq C\) the remaining terms are bounded by
\begin{equation*}
  \frac{C}{w} \left \lVert B \right\rVert_{L^{2} \left ( \mathrm{d} \nu_{h} \right )} \left ( \ell +
    \sum_{ \pm } \left \lVert \mathcal{D} f_{ \pm } \right\rVert_{L^{2} \left ( K_{0}, \mathrm{d} \nu_{h}
    \right )} \right ) \leq \frac{C\ell}w\lVert B\rVert_{L^{2}( \mathrm{d}\nu_{h} )} \leq C \mathfrak{e}_{h},
\end{equation*}
where we used the gradient bound in~\eqref{eq:perturbed-state}. This proves~\eqref{eq:singular-derivative}.

\smallskip\noindent\emph{Step 16: a holomorphic substitute for the gap.}
It remains to control the derivative in~$z.$ We want to apply Cauchy's estimate, so we need a holomorphic function
of~$z$ that is close to~$g$ on the real axis and of size~$g_{0}$ on a complex disc. The current through the section is the natural
candidate. For~$B \in L^{2}$ it need not have a trace on the section. We therefore average the current in~\eqref{eq:matrix-entry}, with
momentum~$\mathcal{D},$ over a strip of width~$2 h.$ Put~\(t = \nu \cdot ( X - x_{*} )\) and let
\begin{math} \kappa \in C_{c}^{\infty} ( ( -1, 1 ) ) \end{math} be an even probability density. Define
\begin{equation*}
  \mathcal{J} \left ( z, \beta, a \right ) = \frac{2}{h} \int \chi \left ( X \right ) \kappa \left ( t /
    h \right ) \mathbf{j} \left [ v_{-}, v_{+} \right ] \cdot \nu\,\mathrm{d} X, \qquad
    \mathbf{j}[u, v] = \mathrm{i}h\big( \bar{u}\,\mathcal{D}v + \overline{\mathcal{D}u}\,v\big ),
\end{equation*}
where the conjugated factors are evaluated at~$\bar{z}.$ Then~$\mathcal{J}$ is holomorphic for~\(\lvert z - z_{0} \rvert < 1 / 4,\)
since the integrand is a sum of products of two holomorphic~$L^{2}$-valued functions.

For real~$z$ the function~$\mathcal{J}$ is real. To see this change variables by~$R.$ We have~\begin{math} \overline{\mathbf{j}[v_{-}, v_{+}]}=-\mathbf{j}[v_{+}, v_{-}] \end{math} by
inspection. Moreover~\begin{math} \mathcal{D}( u\circ R ) = R\,( \mathcal{D}u )\circ R, \end{math} hence~\begin{math} \mathbf{j}[v_{-}, v_{+}]\circ R = R\,\mathbf{j}[v_{+}, v_{-}]. \end{math}
As~\(R\nu=-\nu,\) while~$\chi$ and~\(\kappa( t / h )\) are invariant, the integral of~\begin{math} \mathbf{j}[v_{-}, v_{+}]\cdot\nu \end{math} equals that of~\begin{math} -\mathbf{j}[v_{+}, v_{-}]\cdot\nu, \end{math}
which is its complex conjugate.

\emph{Bound on the disc.} We claim that throughout the disc~\(\lvert z - z_{0}\rvert<1 / 4\)
\begin{equation}\label{eq:current-in-strip}
  \left \lvert \mathcal{J} \right \rvert \leq C \int_{K_{1} \cap \left\{\left \lvert t \right \rvert < 2
    h \right\} } E u_{-} u_{+}\,\mathrm{d} X \leq C h \int_{\Sigma \cap K_{1}} E u_{-}
    u_{+}\,\mathrm{d} \sigma \leq C g_{0}, \qquad E = \mathrm{e}^{C' \left \lvert X - x_{\rho}
    \right \rvert / w}.
\end{equation}
Here~\(x_{\rho} = \gamma_{\rho}( 0 ),\) and the weight~$E$ accounts for the growth of the phase factors at complex~$z.$

We begin with the second inequality. By~\eqref{eq:logarithmic-derivative} and~$h \leq w,$
\begin{equation*}
  h \left \lvert \nabla \log \left ( E u_{-} u_{+} \right ) \right \rvert \leq C .
\end{equation*}
Hence~\(Eu_{-}u_{+}\) changes by a bounded factor when a point of the strip is moved along~$\nu$ to the section. The point stays in the
cylinder~$K_{1},$ whose axis is~$\nu.$ Integration over~\(\lvert t\rvert<2h\) gives the factor~$h.$

For the third inequality use the coordinates~\(X = X_{\rho}( wx ) + \ell Z\) on~$\Sigma.$ Since~\(x_{\rho} = X_{\rho}( 0 )\)
and~$\ell \leq w,$
\begin{equation*}
  \lvert X - x_{\rho} \rvert / w \leq C ( \lvert x \rvert + \lvert Z \rvert ).
\end{equation*}
Choose the cutoff in~$\mathfrak{m}_{h}$ equal to one on~\(\Sigma\cap K_{1}.\) The exponential moment
bound~\eqref{eq:p4-moments} with~$\kappa = C'$ holds without restriction on~$U.$ Its proof uses the last inequality: the
Gaussian weight in~$Z$ absorbs~\(\mathrm{e}^{C\lvert Z\rvert},\) and the one-dimensional weight in~$x$
absorbs~\(\mathrm{e}^{C\lvert x\rvert}.\) As~\begin{math} \partial_{\nu}( d_{-}-d_{+} ) \geq c \end{math} in~\eqref{eq:section-measure}, we obtain
\begin{equation*}
  h\int_{\Sigma\cap K_{1}}Eu_{-}u_{+}\,\mathrm{d}\sigma \leq C\int E\,\mathrm{d}\mathfrak{m}_{h} \leq C''N_{h} \leq C'''g_{0} .
\end{equation*}

It remains to prove the first inequality in~\eqref{eq:current-in-strip}. Remove the phases as in~\eqref{eq:phase-removed}. With
\begin{equation*}
  \mathcal{D}_{ \pm } = \mathcal{D} + ( h z / w ) \nabla \bar{\theta}_{ \pm }
\end{equation*}
we have~\begin{math} \mathcal{D}v_ \pm = \exp( \mathrm{i}z\bar\theta_ \pm / w )\,\mathcal{D}_ \pm \widetilde v_ \pm . \end{math} As the conjugated factors are taken
at~$\bar{z},$ the common phase left in the current is~\(\exp ( -\mathrm{i} z \bar{\Theta} / w )\) with~\(\Theta = \theta_{-}-\theta_{+}.\) Its modulus is at most~$C E$
since~$\Theta$ is Lipschitz, \(\Theta ( x_{\rho} ) = 0\) by oddness, and~\begin{math} \lvert \bar{\Theta} - \Theta \rvert \leq C \ell s_{h} \leq Cw. \end{math} Hence
\begin{equation}\label{eq:p5-current-split}
  \lvert\mathcal{J}\rvert \leq C\int\chi\,\kappa( t / h )\,E\,\big( \lvert\widetilde v_{-}\rvert\,\lvert\mathcal{D}_{+}\widetilde v_{+}\rvert + \lvert\mathcal{D}_{-}\widetilde v_{-}\rvert\,\lvert\widetilde v_{+}\rvert\big )\,\mathrm{d}X .
\end{equation}

We need a weighted bound for~\(\mathcal{D}_ \pm \widetilde v_ \pm .\) Let~$\chi_{h}$ be a cutoff supported in~\begin{math} K_{1}\cap\{\lvert t\rvert<2h\}, \end{math} equal to one
on~\(\operatorname{supp} \chi \cap \{\lvert t \rvert < h \},\) with~\(\lvert \nabla \chi_{h} \rvert \leq C / h.\) Put
\begin{equation*}
  \eta_{\pm} = \chi_{h} \left( E u_{\mp} / u_{\pm} \right)^{1 / 2},\qquad\text{so that}\qquad
  \eta_\pm+h\lvert\nabla\eta_\pm\rvert\leq C(Eu_\mp/u_\pm)^{1/2}.
\end{equation*}
Write~\(v = \widetilde v_ \pm ,\) \(\eta = \eta_ \pm ,\) and split~\(\mathcal{D}_ \pm = D_{\mathrm{r}} - \mathrm{i}bA_{\ell}\) into the momentum~$D_{\mathrm{r}}$ with real vector
potential and the remainder, with~\(b = ( h / w )\operatorname{Im}z.\) Test the equation for~$v$ against~\(\eta^{2}v.\) The algebra that led
to~\eqref{eq:agmon-identity}, with~$\eta$ in place of~\(\mathrm{e}^{\phi / h},\) gives
\begin{equation*}
  \lVert D_{\mathrm{r}}( \eta v )\rVert^{2} + \int( V_{\rho} + aW - \operatorname{Re}\mu )\,\eta^{2}\lvert v\rvert^{2}\,\mathrm{d}X
  =\int\lvert h\nabla\eta - bA_{\ell}\eta\rvert^{2}\lvert v\rvert^{2}\,\mathrm{d}X .
\end{equation*}
Since~\begin{math} \eta\mathcal{D}_ \pm v = D_{\mathrm{r}}( \eta v ) + \mathrm{i}( h\nabla\eta - bA_{\ell}\eta )v \end{math} and~$bA_{\ell}$ is bounded, we obtain
\begin{equation*}
  \left \lVert \eta_{ \pm } \mathcal{D}_{ \pm } v \right \rVert^{2} \leq C \int \left ( \eta_{ \pm }^{2} +
    h^{2} \left \lvert \nabla \eta_{ \pm } \right \rvert^{2} \right ) \left \lvert v
    \right \rvert^{2}\,\mathrm{d} X \leq C \int_{K_{1} \cap \left\{\left \lvert t \right \rvert < 2 h
    \right\} } E u_{-} u_{+}\,\mathrm{d} X.
\end{equation*}
In the last step~\(\lvert v\rvert \leq Cu_ \pm\) by~\eqref{eq:phase-removed}. The same bound holds for~\(\lVert\eta_ \pm v\rVert^{2}.\)
On the support of the integrand in~\eqref{eq:p5-current-split} we have~\(\eta_{-} \eta_{+} = E.\) Hence
\begin{equation*}
  E\,\lvert\widetilde v_{-}\rvert\,\lvert\mathcal{D}_{+}\widetilde v_{+}\rvert = ( \eta_{-}\lvert\widetilde v_{-}\rvert )( \eta_{+}\lvert\mathcal{D}_{+}\widetilde v_{+}\rvert ),
\end{equation*}
and likewise for the other product. These bounds hold at~$z$ and at~$\bar{z},$ which lies in the same disc because~$z_{0}$ is real. The Cauchy--Schwarz inequality
proves~\eqref{eq:current-in-strip}.

\emph{Comparison with the gap.} We show that on the real axis
\begin{equation}\label{eq:p5-gap-current}
  g = \mathcal{J} + \mathcal{O}_{C^{1}_{z}} \left ( \exp \left ( - \left ( S_{*} + c \right ) / h \right ) \right ).
\end{equation}
In the derivation of~\eqref{eq:matrix-entry} the overlap was split by a function~$\vartheta$ that jumps from one to zero across the section.
Replace~\(\mathbf{1}_{\{ t < 0 \} }\) there by~\begin{math} \int_{t / h}^{\infty} \kappa ( s ) \,\mathrm{d} s \end{math} and use~$\chi$ as the cutoff near the
section. In other words, take
\begin{equation*}
  \vartheta = \chi\int_{t / h}^{\infty}\kappa( s )\,\mathrm{d}s + ( 1 - \chi )\vartheta_{0},
\end{equation*}
where~$\vartheta_{0}$ is one near the half of the reference arc from~$a_{-},$ zero near the other half, and smooth on the support of~$1 - \chi.$ The gradient of~$\vartheta$ contains the
term~\begin{math} -\chi\,\kappa( t / h )\,\nu / h. \end{math} It replaces the surface measure on the section, so that the interaction term becomes~\(-\mathcal{J} / 2.\) The rest
of the gradient is~\(\mathcal{O}( 1 / h ).\) It vanishes near the reference arc: outside the strip the two prescriptions agree there, and in the strip
the support of~$\nabla\chi$ has positive distance from the arc. Thus~\begin{math} d_{-}+d_{+}>S_{*}+c \end{math} on the support of this rest. It also vanishes near~$K_{0},$ where~$\chi = 1.$ The estimates after~\eqref{eq:matrix-entry} apply without change. Since~$\mathcal{J}$ is real,
the second formula in~\eqref{eq:two-level-reduction} gives~\begin{math} g = \mathcal{J} + \mathcal{O}( \exp( -( S_{*}+c ) / h ) ). \end{math}

For the derivative we use the interpolation inequality~\eqref{eq:interpolation} for the variable~$z.$ We need polynomial bounds in~$1 / h$
for higher derivatives. For~$\mathcal{J}$ they follow from~\eqref{eq:current-in-strip} and Cauchy's estimate. For~$g$ the proof of
Lemma~\ref{lem:parity-eigenvalues} applies, with the field~$\beta B$ kept fixed in the real momentum. As the field is~\(\varepsilon = ( h / w )z,\) it
gives~\begin{math} \lvert \partial_{z}^{k} g \rvert \leq C_{k} h ( h / w )^{k} \end{math} for each fixed~$k.$ With~$k$ large, as explained
after~\eqref{eq:interpolation}, the first derivative of~$g - \mathcal{J}$ is~\begin{math} \mathcal{O}( \exp( -( S_{*}+c' ) / h ) ). \end{math} This is~\eqref{eq:p5-gap-current}.

\smallskip\noindent\emph{Step 17: the derivative in~$z.$}
For the \hyperlink{independent-parameters}{three-parameter} signed gap write
\begin{equation*}
  \delta g = g ( z, \beta, a ) - g ( z, 0, 0 ), \qquad \delta\mathcal{J} = \mathcal{J}( z, \beta, a ) - \mathcal{J}( z, 0, 0 ).
\end{equation*}
We show, for real~$z_{0}$ in a compact set, bounded real~$\beta$ and~\(0 \leq a\leq1,\)
\begin{equation}\label{eq:p5-dz}
  \lvert\delta g( z_{0} )\rvert \leq Cg_{0}\sigma_{h}, \qquad\lvert\partial_{z}\delta g( z_{0} )\rvert \leq Cg_{0}\,\sigma_{h}\log( 1 / \sigma_{h} ).
\end{equation}
For the first bound integrate~\eqref{eq:singular-derivative} along the segment from~\(( 0, 0 )\) to~\(( \beta, a ).\)

For the second bound we use that~$\delta\mathcal{J}$ is very small on the real axis and not large off it.
By~\eqref{eq:p5-gap-current}, \(\lvert\delta \mathcal{J}\rvert \leq Cg_{0}\sigma_{h}\) on the diameter of the disc~\(\lvert z - z_{0}\rvert<1 / 4.\)
By~\eqref{eq:current-in-strip}, \(\lvert\delta\mathcal{J}\rvert \leq Cg_{0}\) on the whole disc. Rescale it to the unit disc
by~\begin{math} \zeta = 4( z - z_{0} ) = x + \mathrm{i}y. \end{math} For~\(0<r\leq1\) and~\(\lvert z - z_{0}\rvert \leq r / 8\) we have~\(\lvert\zeta\rvert \leq r / 2,\) and the factor in parentheses
in~\eqref{eq:two-constants} satisfies
\begin{equation*}
  1 - x^{2} + y^{2} - 2\lvert y\rvert\geq1 - r^{2} - 2 r \geq 1 - 3 r .
\end{equation*}
In that estimate take~\(\log( Cg_{0} )\) and~\(\log( Cg_{0}\sigma_{h} )\) for the constants denoted there by~$A$ and~$a,$ and choose~\begin{math} r = 1 / \log ( 1 / \sigma_{h} ), \end{math}
so that~\begin{math} \sigma_{h}^{-3 r} = \mathrm{e}^{3}. \end{math} This gives the first bound in
\begin{equation*}
  \sup_{\left \lvert z - z_{0} \right \rvert \leq r / 8} \left \lvert \delta \mathcal{J} \right \rvert
 \leq C g_{0} \sigma_{h}^{1 - 3 r} = C \mathrm{e}^{3} g_{0} \sigma_{h}, \qquad \left \lvert
    \partial_{z} \delta g \left ( z_{0} \right ) \right \rvert \leq C g_{0} \sigma_{h} / r .
\end{equation*}
The second one follows from Cauchy's inequality on the disc of radius~\begin{math} r / 8 \end{math} and from~\eqref{eq:p5-gap-current}. The exponential error
there is at most~\begin{math} g_0\mathrm e^{-c/h} \le g_0\sigma_h \end{math} after decreasing~$ c $ in the definition of~\begin{math} \sigma_{h} \end{math} if necessary. This proves~\eqref{eq:p5-dz}.

\smallskip\noindent\emph{Step 18: differentiation along the diagonal and conclusion.}
For the perturbed gap~\begin{math} \Delta_{h,1}^{\mathrm{sgn}}=g(z,z,1) \end{math} both~\begin{math} z \end{math} and~\(\beta\) vary with~\(\lambda.\)
Suppress~\begin{math} a=1 \end{math} and write the diagonal increment as
\[
  g \left(z+t,\beta+t \right) - g \left(z,\beta \right)=\big[g \left(z+t,\beta+t
    \right) - g \left(z,\beta+t \right) \big]+\big[g \left(z,\beta+t \right) - g \left(z,
    \beta \right) \big].
\]
Divided by~\begin{math} t, \end{math} the second bracket tends to~$\partial_\beta g(z,\beta)$ by Step 13. For fixed~\begin{math} h \end{math} the bound on~\(\partial_z^2 g\)
shows that the first bracket is~\begin{math} t\,\partial_{z}g(z,\beta+t)+\mathcal{O}_{h}(t^{2}). \end{math} We need continuity of~\(\partial_z g\) in~\(\beta.\) The
difference quotients of~$g$ in~$z$ are continuous in~$\beta,$ since~$g$ is differentiable in~$\beta.$ By the same
bound on~\(\partial_{z}^{2}g\) they converge to~$\partial_{z}g$ uniformly in~$\beta.$ The limit is therefore continuous.
Hence~$g$ is differentiable along the diagonal with derivative~\(\partial_{z}g + \partial_{\beta} g.\) At~$a = 1,$ \(z = \beta = \lambda / M_{*}\) we obtain
\begin{equation*}
  \partial_{\lambda} \left ( \Delta_{h, 1}^{\mathrm {sgn}} - \Delta_{h, 0}^{\mathrm {sgn}} \right ) =
    \frac{\partial_{z} \delta g + \partial_{\beta} g}{M_{*}},
\end{equation*}
where~$\delta g$ is taken at this fixed value of~$\beta.$ By~\eqref{eq:singular-derivative} and~\eqref{eq:p5-dz} this is at
most~\begin{math} Cg_{0}\sigma_{h}\log( 1 / \sigma_{h} ). \end{math} The difference of the gaps itself is~\begin{math} \delta g = \mathcal{O}( g_{0}\sigma_{h} ). \end{math} This is the estimate of
the proposition.

Since~\begin{math} \sigma_{h} \log ( 1 / \sigma_{h} ) \to 0, \end{math} the two gaps divided by~$g_{0}$ are close in~$C^{1}$ on each compact~$\lambda$ interval. By~\eqref{tails} the
unperturbed quotient is close in~$C^{1}$ to its limiting profile. Near a simple zero of the profile the perturbed quotient is
therefore strictly monotone and changes sign. This is the simple-zero argument in the
proof of Theorem~\ref{thm:smooth-quartic}, and it gives persistence of the simple crossings in~\eqref{first}.
\end{proof}

\section{The critical field and the first crossings}\label{sec:critical-field}
We first treat the quartic case, where a single polynomial normal form describes all small
fields. In \S\ref{sec:higher-threshold} we determine the first transition for every~$m.$ At a
fixed field the contributions to~\eqref{eq:local-flux} can cancel to exponential accuracy
in~$1 / h.$ An error smaller than any power of $h$ relative to the zero-field gap can then
exceed the gap itself. For analytic data we obtain exponentially small errors. For smooth
data we shall also use the transport equations at imaginary fields, where the phase equation
is real.

\subsection{The WKB construction and the interaction matrix}\label{sec:analytic-flux}
For the one-well WKB construction see~\cite[\S\S3--4]{HS1} at zero field
and~\cite[Propositions~2.4, 2.5, 2.7 and Corollary~2.8]{HSB} in a magnetic field. We need
uniform estimates as a second Jacobi field appears.

The WKB method looks for an approximate eigenfunction of the form~\(\mathrm{e}^{-\Psi / h}\) times a power series in~$h.$ Inserting this
form in the eigenvalue equation and ordering by powers of~$h$ gives a nonlinear equation for the phase~$\Psi$ and a sequence of linear first
order equations, the transport equations, for the coefficients. The construction, which ends with the proof of Theorem~\ref{cor:spectral-tunneling}, proceeds as
follows. In Steps 1--4 we construct the phase as a critical value of the action, study the flow of its gradient, and
compare its real part with the Agmon distance. In Step 5 we show that the critical points of the total phase on the section correspond to the critical curves of
Theorem~\ref{thm:main}. In Step 6 we solve the transport equations. In Step 7 we show that an approximate solution is close to the true ground state, relative to
its own size, at every point of a tube. In Steps 8 and 9 we prove factorial bounds for the coefficients for analytic data, so that a truncation after~\(c_{0} / h\) terms has an
exponentially small error. Step 10 is the analytic stationary phase formula, and Step 11 normalizes the state. The proof of the theorem then
consists of inserting the result in the surface integral~\eqref{eq:local-flux}.

Notation in this subsection: $a$ is a well, $a_{0}$ and~$a_{k}$ are amplitudes, $Z$ is the complex velocity
in~\eqref{eq:one-well-phase}, and~\(E=h\sum_{j}h^{j}e_{j}\) is a formal energy. The letter~$N$ is a truncation index, except in the norm~\(N( \varepsilon, h )\)
of Step 11 and in the suprema~\(N_{j}( r )\) of Step 8. The matrix~$M_a=(D^{2}V(a)/2)^{1/2}$ is as in~\eqref{eq:oscillator-energies}.

\smallskip\noindent\emph{Step 1: the phase.}
Starting from a well~$a$ in the gauge~\(A \left ( a \right ) = 0,\) we seek a state with
exponential factor~$\mathrm e^{-\Psi^\varepsilon/h}.$ Let~\(K_a\) be the union of the
closed arcs from~$ a $ to the sections. For~$x$ near~$K_{a}$ define the phase by the critical
value
\[
  \Psi^\varepsilon \left(x \right)=\operatorname{crit}_{z \left(0 \right)=x}
    \int_{-\infty}^0 \left(\tfrac{1}{2} \dot z^2+\tfrac{1}{2} V \left(z \right) -
    \mathrm i \varepsilon A \left(z \right) \cdot \dot z \right) \mathrm d s.
\]
Here~$\operatorname {crit}$ means the value at the stationary path near the minimizing
arc~$z_x$ of \S\ref{sec:distance-from-one-well}
in~$a+H^{2} \left(\mathbb{R}_{-} \right).$ We check that this path exists and is unique. The Euler--Lagrange
equation, with the variation of the line integral computed in~\eqref{eq:line-variation}, and the endpoint condition are
\begin{equation}\label{eq:p5-one-well-equation}
  -\ddot{z}+\tfrac{1}{2}\nabla V(z)+\mathrm{i}\varepsilon F(z)\dot{z}=0,\qquad z(0)=x .
\end{equation}
The left hand sides define a map from~\(u=z-a \in H^2(\mathbb R_-)\) to~\(L^2( \mathbb R_- ) \times \mathbb C^n\) that depends on the
parameters~$x,\varepsilon.$ At~\(\varepsilon=0\) and real~\(x\) its derivative in~\(u\) is the operator~\( L_x \) of \S\ref{sec:distance-from-one-well}, which is invertible
because the second variation with fixed endpoint is coercive by Lemma~\ref{lem:coercivity}. As
in the proof of~\eqref{eq:gradient-of-distance}, the implicit function theorem gives a unique solution near~\(z_x\) for small~\begin{math} \varepsilon, \end{math} and by
compactness of~$K_{ a }$ the neighborhoods can be chosen uniformly. For analytic data the map is holomorphic in~$\lparen u,x,\varepsilon\rparen ,$ since~\begin{math} H^2 \subset L^\infty \end{math}
and the paths stay in the domain of analyticity. The solution and~$\Psi^{\varepsilon}$ then depend holomorphically
on~$x, \varepsilon,$ also for complex\nobreakspace $x$ near~$K_{a}.$ For smooth data the equation is real when~\begin{math} \mathrm {i}\varepsilon \end{math} is real, and the
dependence on real~\begin{math} x,\mathrm i\varepsilon \end{math} is smooth. By uniqueness the solutions constructed near different points agree on
overlaps. This includes the constant path at\nobreakspace \begin{math} a, \end{math} which is the solution for\nobreakspace $x = a.$

\smallskip \noindent \emph{Step 2: the equation for the phase and its expansion.}
We prove
\begin{equation}\label{eq:one-well-phase}
  \begin{split}
    Z & \coloneqq \nabla \Psi^{\varepsilon} + \mathrm{i} \varepsilon A = \dot{z} \left( 0 \right),
      \qquad Z^{2} = V, \qquad \Psi^{\varepsilon} \left( a \right) = 0, \\
    \Psi^{\varepsilon} & = d - \mathrm{i} \varepsilon \theta + \varepsilon^{2} q + \mathcal{O} \left(
      \varepsilon^{3} \right).
  \end{split}
\end{equation}
As in Theorem\nobreakspace \ref{thm:main}, squares and dot products are complex bilinear, so~\begin{math} Z^{2}=\sum_{k}Z_{k}^{2}. \end{math}

When the endpoint~\begin{math} x \end{math} moves by\nobreakspace \begin{math}\delta x,\end{math} the interior part of the first variation vanishes
by\nobreakspace \eqref{eq:p5-one-well-equation}. The boundary term
is\nobreakspace \begin{math}\lparen \dot{z} \lparen 0\rparen - \mathrm{i} \varepsilon A \lparen x\rparen \rparen \cdot \delta x.\end{math} Hence~\begin{math} \nabla\Psi^{ \varepsilon }( x ) = \dot {z}( 0 ) - \mathrm {i}\varepsilon A( x ), \end{math} which is the
first identity. Next take the dot product of~\eqref{eq:p5-one-well-equation} with~\begin{math} \dot{z}. \end{math} The magnetic term vanishes
since~\begin{math} F^{T}=-F. \end{math} What remains is~\begin{math} \partial_s (\dot z^2 - V (z))=0. \end{math}
As~$s \rightarrow - \infty$ we have\nobreakspace \(\dot {z}\to0\) and~\begin{math} V\lparen z\rparen \rightarrow V\lparen a\rparen =0, \end{math} so the constant is zero. At~$s = 0$ this is~$Z^{2} = V.$ The constant path has action
zero, so~\begin{math} \Psi^\varepsilon(a)=0. \end{math}

For the expansion, \(\Psi^{0} = d\) by the definition of~$d.$ Because the path is stationary, the derivative of the critical value
in~$\varepsilon$ is the partial derivative of the action. At~$\varepsilon = 0$ this is~\begin{math} -\mathrm{i}\int A( z_{x} )\cdot\dot{z}_{x}\,\mathrm{d}s=-\mathrm{i} \theta( x ) \end{math}
by the definition~\eqref{eq:phase-and-transport} of~$\theta.$ Let~$q$ denote for the moment the
coefficient of~$\varepsilon^{2}.$ Taking the gradient, we get with~$p = \nabla d$
\begin{equation*}
  Z = p + \mathrm{i} \varepsilon \left ( A - \nabla \theta \right ) + \varepsilon^{2} \nabla q + \mathcal{O}
  \left ( \varepsilon^{3} \right ).
\end{equation*}
The coefficient of~$\varepsilon^{2}$ in~\(Z^{2} = V\) gives~\begin{math} 2 p \cdot \nabla q = \lvert A - \nabla \theta \rvert^{2}. \end{math} Along
the \hyperlink{flow}{flow}~\begin{math} \dot{X}_{t}=-2p( X_{t} ) \end{math} this reads
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d}t}q( X_{t}x )=-\lvert( A - \nabla\theta )( X_{t}x )\rvert^{2} .
\end{equation*}
As~\(X_{t}x \to a\) and~\(q ( a ) = 0,\) integration over~\(( 0, \infty )\) recovers the integral defining~$q$ in~\eqref{eq:phase-and-transport}. The
notation is therefore consistent.

\smallskip\noindent\emph{Step 3: the flow of~$-2Z$ contracts to the well.}
Let~$Y_{t}$ be the flow of~$-2 Z.$ At zero field it is precisely the \hyperlink{flow}{flow}~$X_{t}.$ We claim that for~\(x\) near~\begin{math} K_{a}, \end{math} also
complex in the analytic case,
\begin{equation}\label{eq:complex-flow}
  \left\lvert Y_t x-a \right\rvert \le C \mathrm e^{-2 c t} \left\lvert x-a \right\rvert,
    \qquad \left\lVert D Y_t \left(x \right) \right\rVert \le C \mathrm e^{-2 c t}.
\end{equation}
We have~\begin{math} Z (a)=0 \end{math} for every~\begin{math} \varepsilon, \end{math} since the path at~$ a $ is constant. At zero field~\begin{math} D Z ( a ) = M_{ a } > 0. \end{math} By
continuity there is a small ball about~\(a\) on which, for small fields, \begin{math} D Z+D Z^{*} \geq 2 c I \end{math} as Hermitian matrices.
Suppose~\begin{math} Y_{t}x \end{math} lies in the ball, and put~\begin{math} \mathsf w = Y_{t} x - a. \end{math} From
\[
  \dot{\mathsf w}=-2Z (a+\mathsf w)=-2\int_0^1 D Z (a+s \mathsf w) \mathsf w\,\mathrm d s
\]
we obtain
\[
  \partial_t\lvert\mathsf w\rvert^2=-2\int_0^1\langle\mathsf w,(DZ+DZ^*)(a+s\mathsf w)\mathsf w\rangle\,\mathrm{d}s \le-4c\lvert\mathsf w\rvert^2 .
\]
In particular the ball is invariant, and~\begin{math} \lvert\mathsf w\rvert \end{math} decays like~$\mathrm e^{-2ct}.$ The vector~\(\mathsf w = D Y_{t} ( x ) v\) solves~\begin{math} \dot{\mathsf w}=-2DZ( Y_{t}x )\mathsf w \end{math} and
satisfies the same inequality. This proves~\eqref{eq:complex-flow} in the ball.

At zero field a point of~$K_{a}$ moves along its arc towards~$a$ and enters the smaller concentric ball after a time bounded on
the compact set~$K_{a}.$ By continuous dependence on the initial point and on~$\varepsilon,$ every trajectory that starts near~$K_{a}$ enters the ball
in bounded time, with bounded derivative~\(DY_{t}.\) This finite time only changes the constant~$C.$ For points~$x$ outside the ball~$\lvert x - a\rvert$ is bounded below, which
gives the first bound in the form stated.

\smallskip\noindent\emph{Step 4: the real part of the phase.}
Let the data be analytic and~$x, \varepsilon$ real. We show
\begin{equation}\label{real-phase}
  0 \leq \operatorname{Re} \Psi^{\varepsilon} \left ( x \right ) - d \left ( x \right )=
    \int_{0}^{\infty} \left \lvert \operatorname{Im} Z \left ( W_{t} x \right )
    \right \rvert^{2}\,\mathrm{d} t \leq C \varepsilon^{2} d \left ( x \right ),
\end{equation}
where~$W_{ t }$ is the flow of the real vector field~$-p-\operatorname{Re} Z.$ The derivative of this field at~$a$ is close to~\(-2M_a,\) and at zero field the
flow is~\begin{math} X_t. \end{math} The proof of Step 3 therefore gives~\eqref{eq:complex-flow} for~$W_t$ as well.

Since~$ A $ and~\(\varepsilon\) are real, $\nabla\operatorname{Re}\Psi^\varepsilon=\operatorname{Re}Z.$ The real part of~\(Z^{2} = V\)
is~\begin{math} \lvert\operatorname{Re}Z\rvert^{2} - \lvert\operatorname{Im}Z\rvert^{2} = V, \end{math} and~\(\lvert p\rvert^{2} = V.\) Hence
\begin{equation*}
  \left ( p + \operatorname{Re} Z \right ) \cdot \nabla \left ( \operatorname{Re} \Psi^{\varepsilon} -
  d \right ) = ( p + \operatorname{Re} Z )\cdot( \operatorname{Re}Z - p ) = \left \lvert \operatorname{Re} Z \right \rvert^{2} - V = \left \lvert \operatorname{Im} Z
  \right \rvert^{2}.
\end{equation*}
Along the flow this says
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} t} \left ( \operatorname{Re} \Psi^{\varepsilon} - d \right ) \left (
  W_{t} x \right ) = -\left \lvert \operatorname{Im} Z \left ( W_{t} x \right ) \right \rvert^{2}.
\end{equation*}
As~\(W_{t} x \to a,\) where~\(\operatorname{Re}\Psi^{\varepsilon} - d\) vanishes, integration over~\(( 0, \infty )\) gives the equality
in~\eqref{real-phase}, and with it the lower bound. For the upper bound we use that~$\operatorname{Im}Z$ vanishes for~$\varepsilon = 0$
and for~$x = a.$ By smoothness~\begin{math} \lvert \operatorname{Im} Z ( x ) \rvert \leq C \lvert \varepsilon\rvert \,\lvert x - a \rvert. \end{math} With the decay of~\(W_{t}x - a\) the
integral is at most~\(C\varepsilon^{2}\lvert x - a\rvert^{2},\) and~\(\lvert x - a \rvert^{2} \asymp d ( x )\) near~$K_{a}$ by~\eqref{eq:local-distance}.

\smallskip\noindent\emph{Step 5: the critical points on the section.}
We now combine the phases of the two wells, marked by the indices~$\pm .$ For real fields and real~$ x $ complex conjugation of the action
replaces~$\varepsilon$ by~\(-\varepsilon.\) In the surface integral~\eqref{eq:local-flux} the left state is conjugated. Thus the
phase of the integrand is
\begin{equation}\label{eq:phase-on-section}
  \phi = \Psi_-^{-\varepsilon} + \Psi_+^\varepsilon, \qquad \nabla \phi = Z_- + Z_+,
    \qquad Z_{ \pm } = \nabla \Psi_{ \pm }^{ \pm \varepsilon} \pm \mathrm{i} \varepsilon A.
\end{equation}
By~\eqref{eq:one-well-phase}, $Z_-$ and~$Z_+$ are the final velocities of the paths from the
two wells to~$ x. $ The first path carries the line integral with the factor~\begin{math} +\mathrm i\varepsilon, \end{math} the second one with~\begin{math} -\mathrm i\varepsilon. \end{math} Traversing the second path
backwards changes the sign of its line integral. Hence\nobreakspace \(\phi\lparen x \rparen\) is the value of the action~\eqref{eq:action} on the joined path from\nobreakspace \begin{math} a_{-} \end{math} through\nobreakspace \(x\) to\nobreakspace \(a_{ + }.\)

Let\nobreakspace \( x \) be a critical point of\nobreakspace \(\phi\) on\nobreakspace \begin{math} \Sigma. \end{math} The tangential derivatives vanish, so\nobreakspace \(Z_{-} + Z_{+} = \lambda \nu\) for some\nobreakspace \begin{math} \lambda \in \mathbb {C}. \end{math} Since\nobreakspace \(Z_ \pm ^{2} = V,\)
\begin{equation*}
  \lambda \nu \cdot \left(Z_{-} - Z_{+} \right) = \lparen Z_{-}+Z_{+}\rparen \cdot\lparen Z_{-}-Z_{+}\rparen = Z_{-}^{2} -
    Z_{+}^{2} = 0.
\end{equation*}
At zero field and at the midpoint\nobreakspace \(\nu\cdot\lparen Z_{-}-Z_{+}\rparen = 2\lvert v\lparen 0\rparen \rvert.\) For small fields and nearby\nobreakspace \begin{math} x \end{math} this factor is therefore not zero, and\nobreakspace \begin{math} \lambda = 0. \end{math} Thus\nobreakspace \(Z_{-}=-Z_{+}.\)
The right hand side is the velocity of the second path when traversed backwards. The two arcs join with equal position and velocity. Each solves the second order
equation~\eqref{eq:magnetic-trajectory} with\nobreakspace \(t=\mathrm{i}\varepsilon,\) since reversal of time changes the sign of\nobreakspace \(\dot {z}\) in~\eqref{eq:p5-one-well-equation}.
Hence the joined path is a solution on the whole line, that is, a critical curve of the action near\nobreakspace \begin{math} \gamma. \end{math}

Let\nobreakspace \begin{math} \gamma \end{math} be nondegenerate. At zero field the Hessian of\nobreakspace \begin{math} \phi = d_{-} + d_{+} \end{math} on\nobreakspace \begin{math} \Sigma \end{math} at the midpoint is positive definite
by~\eqref{eq:second-variation-on-section}. By the implicit function theorem\nobreakspace \begin{math} \phi \end{math} has exactly one critical point on\nobreakspace \(\Sigma\) near the midpoint for small\nobreakspace \(\varepsilon.\) By
Theorem~\ref{thm:main} all critical curves near\nobreakspace \(\gamma\) have the action\nobreakspace \(S\lparen \varepsilon\rparen .\) Therefore
\begin{equation}\label{eq:p5-critical-value}
  \operatorname {crit}_{ \Sigma } \phi = S \left ( \varepsilon \right ).
\end{equation}
For imaginary fields the equations are real, and both implicit function arguments apply to smooth data.

\smallskip\noindent\emph{Step 6: the transport equations.}
Write\nobreakspace \begin{math} P = \lparen -\mathrm{i}h\nabla - \varepsilon A \rparen ^{2} + V. \end{math} Conjugating the magnetic momentum by\nobreakspace \begin{math} \mathrm{e}^{-\Psi^{\varepsilon}/h} \end{math}
gives
\begin{equation*}
  \mathrm {e}^{\Psi^{\varepsilon} / h}( -\mathrm {i}h\nabla - \varepsilon A )\mathrm {e}^{-\Psi^{\varepsilon} / h}=-\mathrm {i}h\nabla + \mathrm {i}\nabla\Psi^{\varepsilon} - \varepsilon A= -\mathrm {i} h \nabla + \mathrm {i} Z .
\end{equation*}
Its square applied to\nobreakspace \begin{math} f \end{math} is\nobreakspace \(-h^{2}\Delta f + h\operatorname{div}\lparen Zf\rparen + hZ\cdot\nabla f - Z^{2}f.\) Since\nobreakspace \(Z^2=V,\) the potential cancels and
\begin{equation}\label{eq:p5-conjugation}
  h^{-1} \mathrm{e}^{\Psi^{\varepsilon} / h} P \mathrm{e}^{-\Psi^{\varepsilon} / h} = 2 Z \cdot
    \nabla + \operatorname{div} Z - h \Delta.
\end{equation}

\emph{The solution operator.} We must solve equations of the form\nobreakspace \(2Z\cdot\nabla F = f.\) Since\nobreakspace \begin{math} Z\lparen a\rparen =0, \end{math} the left hand side vanishes at\nobreakspace \(a.\) The constant\nobreakspace \(f( a )\) must therefore be
subtracted from\nobreakspace \(f.\) Put
\begin{equation*}
 \mathcal{T} f( x ) = \int_{0}^{\infty}\big( f( Y_{t} x ) - f( a )\big )\, \mathrm{d} t .
\end{equation*}
By the group law of the flow
\begin{equation*}
 \mathcal{T} f( Y_{s} x ) = \int_{s}^{\infty}\big( f( Y_{t} x ) - f( a )\big )\, \mathrm{d} t,
 \qquad
 2Z\cdot\nabla\mathcal{T} f( x )=-\left.\partial_{s}\mathcal{T} f( Y_{s} x )\right|_{s = 0}
 = f( x ) - f( a ).
\end{equation*}
Also~\(\mathcal{T}f( a ) = 0.\) By~\eqref{eq:complex-flow} the integrand is bounded by~\(C\mathrm{e}^{-2ct},\) locally uniformly in~$x.$
For holomorphic data~$\mathcal{T} f$ is therefore holomorphic, as a locally uniform limit of holomorphic functions.

For smooth data we show that one may differentiate under the integral. Let~$\mathsf w$ be a derivative of~$Y_{t}x$ of some order in~\begin{math} (x,\mathrm i \varepsilon). \end{math} Differentiating the
equation of the flow gives
\[
  \dot{\mathsf w}+2 D Z \left(Y_t \right) \mathsf w=\mathsf g .
\]
Each term of~\(\mathsf g\) either contains a derivative of~\begin{math} Y_t \end{math} of lower positive order, or is a parameter derivative
of~$Z$ evaluated at~\begin{math} Y_t. \end{math} The latter vanishes at~$ a, $ because~$Z(a)=0$ for all~\(\varepsilon.\) By induction and~\eqref{eq:complex-flow},
$\lvert\mathsf g\rvert \leq C\mathrm{e}^{-c_{1}t}$ with some~\(c_1<2c.\) The homogeneous equation has a propagator from time~$ s $ to~\begin{math} t \end{math} bounded by~\begin{math} C\mathrm{e}^{-2c(t-s)},\end{math}
by the proof of Step 3. Variation of constants gives~\begin{math} \lvert\mathsf w\rvert \leq C\mathrm e^{-c_{1}t}. \end{math} If~$ f $ itself depends on~\(\varepsilon,\) a parameter derivative also produces the
term~$(\partial f)(Y_{t}x) - (\partial f)(a),$ which is again~\begin{math} \mathcal O(\mathrm e^{-2ct}). \end{math} Hence all differentiated integrals converge uniformly.

\emph{The recursion.} We seek a solution of~\(\lparen P-E\rparen u=0\) in formal series
\begin{equation*}
  u = h^{-n / 4} \exp \left ( -\tfrac{\Psi^{ \varepsilon }}{h} \right ) a_{ 0 } \sum_{j \geq 0} h^{ j }
    f_{ j }, \qquad E = h \sum_{j \geq 0} h^{ j } e_{ j }, \qquad f_{ 0 } = 1, \quad f_{ j } \left ( a \right )
    = 0 \quad \left ( j > 0 \right ).
\end{equation*}
By~\eqref{eq:p5-conjugation} the equation is
\begin{equation}\label{eq:p5-formal-equation}
  \Big( 2Z\cdot\nabla + \operatorname{div}Z - h\Delta - \sum_{k\geq0}h^{k}e_{k}\Big )\Big( a_{0}\sum_{j\geq0}h^{j}f_{j}\Big ) = 0 .
\end{equation}
The coefficient of~$h^{0}$ gives~\begin{math} 2 Z \cdot \nabla \log a_{ 0 } = e_{ 0 } - \operatorname {div} Z. \end{math} At~$a$ the left hand side vanishes. With
the normalization~\(a_{0} ( a ) = 1\) we obtain
\begin{equation*}
  e_{ 0 } = \operatorname {div} Z \left ( a \right ), \qquad a_{ 0 } = \exp \left ( -\mathcal {T} \left (
    \operatorname {div} Z \right ) \right ).
\end{equation*}
Let~$j\geq1$ and put~\begin{math} \mathcal {L} f = a_{ 0 }^{ -1 } \Delta \left ( a_{ 0 } f \right ). \end{math} In the coefficient of~$h^{j}$ in~\eqref{eq:p5-formal-equation} the
equation for~$a_{0}$ turns~\begin{math} ( 2Z\cdot\nabla + \operatorname{div}Z - e_{0} )( a_{0}f_{j} ) \end{math} into~\begin{math} a_{0}\,2Z\cdot\nabla f_{j}. \end{math} After division by~$a_{0}$
\begin{equation*}
  2 Z \cdot \nabla f_{ j } = \mathcal {L} f_{j - 1} + \sum_{k = 1}^{ j } e_{ k } f_{j - k}.
\end{equation*}
At~$a$ the left hand side vanishes, and only~\(e_{ j } f_{ 0 } = e_{ j }\) survives in the sum. This determines~$e_{j}.$ Applying~$\mathcal {T}$ then gives~$f_{j},$ and
the constant~$e_{j}$ does not contribute since~$\mathcal{T}$ annihilates constants. Thus
\begin{equation}\label{eq:transport-recursion}
  e_{j} = - \left ( \mathcal{L} f_{j - 1} \right ) \left ( a \right ), \qquad f_{j} = \mathcal{T} \left (
    \mathcal{L} f_{j - 1} + \sum_{k = 1}^{j - 1} e_{k} f_{j - k} \right ).
\end{equation}

\smallskip\noindent\emph{Step 7: from an approximate solution to the ground state.}
Here is the estimate needed to pass from a finite sum to the Dirichlet ground state in the
barrier. We allow a small imaginary part of the field for later use.

\emph{Hypotheses.} Choose a cutoff~$\chi$ in the tube, equal to one near~$K_{a}.$ Let~$\mu$ be the lowest eigenvalue of the Dirichlet operator~$P$ on the well domain, continued
to complex fields as in \S\ref{sec:single-well}, and denote its spectral projection by~$\mathcal{P}.$
We take~$\varepsilon$ small, with~\(b = \operatorname{Im} \varepsilon = o ( \sqrt{h} ),\) \(b A \cdot p = 0\) on the
tube and~$A$ bounded on the well domain. This includes small real fields. Put
\begin{math} U_{*} \coloneqq h^{-n / 4} \mathrm{e}^{-d / h} b_{0} \end{math} with~$b_{0}$
from~\eqref{fr:eq:dini-limit-weight}. Let~$E$ be a number and~$u$ a smooth function on the tube such that~\(E / h, \mu / h\) are close
to~$\operatorname{tr} M_{a},$ \(\lVert \chi u \rVert \asymp 1\) and
\begin{equation}\label{eq:p5-quasimode}
\left \lvert u \right \rvert + h \left \lvert \nabla u \right \rvert \leq C U_{*}, \qquad
\left \lvert \left ( P - E \right ) u \right \rvert \leq h r_{h} U_{*}, \qquad
r_{h} = o \left ( 1 \right ).
\end{equation}

\emph{Claim.} On a smaller tube about~$K_{a},$ for~\(v \coloneqq \mathcal{P} \chi u - u,\)
\begin{equation}\label{eq:projection-error}
  \left \lvert v \right \rvert + h \left \lvert \nabla v \right \rvert \leq C h^{-1} R_{h}' U_{*},
    \qquad R_{h}' \coloneqq r_{h} + \mathrm{e}^{-c / h}.
\end{equation}

The proof first gives a bound in~$L^{2},$ which contains no information about the exponential weight~\(\mathrm{e}^{-d / h}\) in~$U_{*}.$ The weight is then restored by comparison
with a supersolution. The constant~$c$ in~$R_{h}'$ may decrease from line to line.

\emph{The~$L^{2}$ bound.} Put~\(\varrho = ( P - E ) \chi u.\) We have~\begin{math} \varrho = \chi( P - E )u+[P, \chi]u. \end{math} The commutator is supported on~$\operatorname{supp}\nabla\chi$ and bounded there
by~\begin{math} Ch( \lvert h\nabla u\rvert + \lvert u\rvert ) \leq ChU_{*}. \end{math} On this set~\(d \geq c>0,\) so~\(U_{*} \leq \mathrm{e}^{-c / h}\) after decreasing~$c.$ Since~\(d \geq c\lvert x - a\rvert^{2},\)
the Gaussian integral gives~\begin{math} \lVert U_{*} \rVert_{L^{2} ( \operatorname{supp} \chi )} = \mathcal{O} ( 1 ). \end{math} Together
\begin{equation*}
  \lVert \varrho \rVert \leq C h R_{h}' .
\end{equation*}

The resolvent of~$P$ on the complementary space~\(\operatorname{ran}( 1 - \mathcal{P} )\) is~\(\mathcal{O} ( 1 / h )\) at the point~$E.$ For real fields this
follows from the spectral theorem, because by Lemma~\ref{lem:common-spectral} the rest of the spectrum is at distance at least~$ch$ from~\(h\operatorname{tr}M_{a}.\) For complex fields
write the momentum as the one at the field~$\operatorname{Re}\varepsilon$ minus~$\mathrm{i}bA.$ With~\(Q = P_{\operatorname{Re}\varepsilon} + h\) we have~\begin{math} \lVert bAQ^{-1 / 2}\rVert \leq C\lvert b\rvert h^{-1 / 2} = o( 1 ). \end{math} By the
Neumann series used in \S\ref{sec:single-well}, the resolvent is~\(\mathcal{O}( 1 / h )\) on a circle of radius~$c_{0} h$ about~\(h \operatorname{tr} M_{a},\) and~$\mathcal{P},$ its contour integral, is bounded.
The function~\begin{math} \zeta\mapsto( P - \zeta )^{-1}( 1 - \mathcal{P} ) \end{math} is holomorphic inside the circle, since~$1 - \mathcal{P}$ removes the pole at~$\mu.$ By the maximum principle it
is~\(\mathcal{O}( 1 / h )\) inside, in particular at~$E.$

Both~$\mathcal{P}$ and~$1 - \mathcal{P}$ commute with~$P,$ and~$P = \mu$ on the one-dimensional range of~$\mathcal{P}.$ Hence
\begin{equation*}
( 1 - \mathcal{P} )\chi u = \big( ( P - E )|_{\operatorname{ran}( 1 - \mathcal{P} )}\big )^{-1}( 1 - \mathcal
P )\varrho, \qquad ( \mu - E )\mathcal{P}\chi u = \mathcal{P} \varrho .
\end{equation*}
This gives
\begin{equation*}
  \left \lVert \left ( 1 - \mathcal{P} \right ) \chi u \right \rVert \leq C R_{h}', \qquad \left \lvert
    \mu - E \right \rvert \,\left \lVert \mathcal{P} \chi u \right \rVert \leq C h R_{h}', \qquad
    \left \lVert \mathcal{P} \chi u \right \rVert \geq c > 0 .
\end{equation*}
The last bound follows from the first,
as~\begin{math} \lVert \mathcal{P} \chi u \rVert \geq \lVert \chi u \rVert - \mathcal{O}( R_{h}' ). \end{math} Thus~\(\lvert\mu - E\rvert \leq ChR_{h}'.\)

\emph{The equation for~$v.$} On the interior of~\(\{ \chi = 1 \}\) we have~\(P\mathcal{P}\chi u = \mu\mathcal{P}\chi u,\) so
\begin{equation}\label{eq:p5-v-equation}
  \left ( P - \mu \right ) v = \left ( \mu - E \right ) u - \left ( P - E \right ) u = \mathcal{O} \left ( h R_{h}'
  U_{*} \right ).
\end{equation}

\emph{Near the well.} Fix a large constant~$ R $ and let~$d \le R^2 h.$ Substitute~\begin{math} x = a + \sqrt{h}y. \end{math} Since~\begin{math} A (a)=0 \end{math}
and~\begin{math} V = \mathcal {O} ( d ), \end{math} the operator~\begin{math} h^{-1} ( P - \mu ) \end{math} becomes~\begin{math} -\Delta_y \end{math} plus lower order terms with bounded coefficients, as
in~\eqref{eq:interior-estimate}. By~\eqref{eq:p5-v-equation} its value on~$ v $ is~\begin{math} \mathcal O(R_h'U_*)=\mathcal O(h^{-n/4}R_h'). \end{math} The~$L^2$ norm in~\begin{math} y \end{math} is~\begin{math} h^{-n / 4} \end{math} times the one
in~$x,$ hence at most~\(Ch^{-n/4}R_h'\) by the first step. The interior estimate yields
\[
  \left \lvert v \right \rvert + \sqrt{h}\,\lvert\nabla v\rvert \leq C_{R} h^{-n / 4} R_{h}' \leq C_{R}' R_{h}' U_{*},
\]
because~\begin{math} \mathrm e^{-d/h} \ge \mathrm e^{-R^2} \end{math} and~\begin{math} b_{0} \end{math} is bounded below.

\emph{Away from the well.} Let~\begin{math} L \end{math} be the real operator in Kato's inequality~\eqref{eq:kato-inequality} with~$B'=A$ and~\begin{math} b = \operatorname {Im}\varepsilon. \end{math} Then~\begin{math} L\lvert v\rvert \leq \lvert(P-\mu)v\rvert \leq ChR_{h}'U_{*} \end{math}
by~\eqref{eq:p5-v-equation}. We need a function on which~\begin{math} L \end{math} is at least~$chU_*.$ For~$U_{ * }$ alone the main terms cancel. A direct computation
with~$\lvert p\rvert^2=V$ and~$bA\cdot p=0$ gives
\[
  \frac{LU_*}{hU_*}=\Delta d+2p\cdot\nabla\log b_0 - \operatorname{Re}\frac\mu h+\mathcal O\Big(h+\lvert b\rvert+\frac{b^2}h\Big),
\]
and~$2 p \cdot \nabla \log b_0=\operatorname{tr} M_a - \Delta d$ by the definition of~$b_0.$ To obtain a
strict supersolution multiply by
\begin{displaymath}
  f=d/(R^2 h) \ge 1,\qquad 2 p \cdot \nabla \log f=2\lvert p\rvert^2/d=2 V/d .
\end{displaymath}
By~\eqref{eq:conjugated-operator} with amplitude~$b_{0},$ and since~\(\lvert\nabla\log f\rvert \leq C / \sqrt{d}\) and~\(\lvert\Delta f\rvert \leq Cf / d,\)
\begin{equation*}
  \frac{L \left ( U_{*} f \right )}{h U_{*} f} = \frac{2 V}{d} + \operatorname{tr} M_{a} -
    \operatorname{Re} \frac{\mu}{h} + \mathcal{O} \left ( \frac{h}{d} + \frac{h + \left \lvert b \right \rvert
    }{\sqrt{d}} + \frac{b^{2}}{h} \right ) \geq c .
\end{equation*}
The last inequality holds for~\(d \geq R^{2}h,\) large~$R,$ small~$h$ and small fields. Indeed~$V \asymp d,$ the difference~\(\operatorname{tr}M_{a} - \operatorname{Re}\mu / h\) is small, and the error is at most~\(C / R^{2} + o( 1 )\)
because~\(b = o( \sqrt{h} ).\)

Take a domain~$\Omega$ with~\(\overline{\Omega} \subset \{ \chi = 1 \}^{\circ}\) and a function~$\Phi$ as in~\eqref{eq:boundary-weight}, with~$K$ the closure of the smaller tube.
On~$\partial \Omega$ use the bound~\(\lvert u\rvert \leq CU_{*}\) for~$u.$ For the multiple~$\mathcal{P} \chi u$ of the ground state use the decay~\eqref{weighted-state}, which follows
from~\eqref{eq:agmon-identity}, and the interior estimate. As~$\Phi \leq d - c$ there, for some fixed power~$M$
\begin{equation*}
  \left\lvert v \right\rvert \leq h^{-M} \exp \left( -\tfrac{\Phi}{h} \right)\qquad\text{on }\partial\Omega .
\end{equation*}
On the inner boundary~\(d = R^{2}h\) we have~$f = 1$ and the bound already proved. As shown after~\eqref{eq:boundary-weight}, \(\mathrm{e}^{-\Phi / h}\) is a supersolution
for~\(d \geq R^{2}h.\) The comparison principle gives
\begin{equation*}
  \left\lvert v \right\rvert \leq C R_{h}' U_{*} f + h^{-M} \exp \left( -\tfrac{\Phi}{h} \right)
  \qquad\text{in }\Omega\cap\{d\geq R^2h\}.
\end{equation*}
On the smaller tube~\(\Phi \geq d + c,\) so the last term is at most~\begin{math} \mathrm{e}^{-c / ( 2h )}U_{*}, \end{math} which is included in~\(R_{h}'U_{*}\) after decreasing~$c.$ Moreover~\(f = \mathcal{O} ( 1 / h ).\) This is the bound for~$v$
in~\eqref{eq:projection-error}. For the gradient apply~\eqref{eq:interior-estimate} to~\eqref{eq:p5-v-equation} on balls of radius~$h,$ on which~$U_*$ varies by a bounded factor.

\smallskip\noindent\emph{Step 8: factorial bounds for the coefficients.}
We next estimate how many terms can be retained in the analytic case. The
operator~$\mathcal {L}$ in~\eqref{eq:transport-recursion} takes two derivatives. By Cauchy's estimates two derivatives cost two powers of the distance to the boundary of the domain
of holomorphy. Integration
along the contracting flow~$ Y_{t} $ of~\eqref{eq:complex-flow} recovers one of them, because the flow
moves into the interior of a complex neighborhood. The loss of a single power per step leads to a bound of the form~$C^{j}j!$ for the~$j$th coefficient.

\emph{The domains.} All points are now complex and close to~$K_{ a }.$ To measure the distance to the boundary along the flow, put
\begin{equation*}
  m \left ( x \right ) \coloneqq \sup_{s \geq 0} \mathrm{e}^{c s} \operatorname{dist} \left ( Y_{s} x,
    K_{a} \right ), \qquad \Omega_{r} \coloneqq \left\{ m < r \right\}, \qquad \left \lVert f
    \right\rVert_{r} \coloneqq \sup_{\Omega_{r}} \left \lvert f \right \rvert.
\end{equation*}
The function~$m$ has the following properties.
\begin{itemize}
\item It is Lipschitz along segments in the neighborhood where~\eqref{eq:complex-flow} holds, because there each
function~\begin{math} x\mapsto\mathrm{e}^{cs}\operatorname{dist}( Y_{s}x, K_{a} ) \end{math} has Lipschitz
constant at most~\(C\mathrm{e}^{-cs}.\) Since~\(a \in K_{a},\) the part of the supremum with~$s > T$ is bounded by~\(C \mathrm{e}^{-c T}.\)
\item It decreases along the flow,
\begin{equation*}
  m( Y_{t}x ) = \sup_{s\geq0}\mathrm{e}^{cs}\operatorname{dist}( Y_{s + t}x, K_{a} ) \leq \mathrm{e}^{-ct}m( x ), \qquad t\geq0 .
\end{equation*}
In particular the flow maps~$\Omega_{r}$ into itself.
\item For fixed small~\(r_{*} > 0\) and all sufficiently small fields, \(\Omega_{r_{*}}\) contains a fixed neighborhood of~$K_{a}.$ At zero field the flow maps~$K_{a}$ into itself,
so~$m = 0$ on~$K_{a}.$ On~\([0, T]\) the flow depends continuously on~$\varepsilon,$ and the tail of the supremum is uniformly small.
\item Taking~$s = 0$ gives~\begin{math} \operatorname{dist}( x, K_{a} ) \leq m( x ). \end{math} Hence for~\(r<R_{0}\) with~$R_{0}$ small, $\Omega_{r}$ lies in a fixed small neighborhood of~$K_{a},$ where all data are holomorphic.
\end{itemize}

\emph{The operator~$\mathcal{T}\mathcal{L}.$} Let~\begin{math} r_{*} \leq r < r' < R_{0}. \end{math} We show that
\begin{equation}\label{eq:p5-loss-of-one}
  \left \lVert \mathcal{T} \mathcal{L} f \right\rVert_{r} \leq C \left \lVert f \right\rVert_{r'} /
    \left ( r' - r \right ), \qquad \left \lVert \mathcal{T} f \right\rVert_{r} \leq C \left \lVert f
    \right\rVert_{r} .
\end{equation}
Take~\(x \in \Omega_{r}.\) By continuity~$m = r'$ on~\(\partial\Omega_{r'}.\) The segment from~$Y_{t}x$ to a nearest boundary point lies in~\begin{math} \overline {\Omega_{r'}}. \end{math} The Lipschitz bound on it and the decrease along the flow
give, for~\(0 \le t \le T,\)
\begin{displaymath}
  \operatorname{dist} \left(Y_t x,\partial \Omega_{r'} \right) \ge C^{-1} \left(r' - r
    \mathrm e^{-c t} \right)=C^{-1}\big((r'-r)+r(1-\mathrm e^{-ct})\big) \ge c_T \left(r' - r+t \right),
\end{displaymath}
since~\begin{math} r \ge r_*>0. \end{math} The operator~\begin{math} \mathcal {L} \end{math} has order two and holomorphic coefficients. Cauchy's inequalities on a ball of this radius give
\begin{equation*}
\left \lvert \left ( \mathcal{L} f \right ) \left ( Y_{t} x \right ) \right \rvert \leq C_{T}
\left \lVert f \right\rVert_{r'} \left ( r' - r + t \right )^{-2}, \qquad0 \leq t \leq T .
\end{equation*}
Choose~$T$ so large that for~$t \geq T$ the points~$Y_{t} x$ lie in a fixed ball centered
at~$a$ and compactly contained in~\(\Omega_{r_{*}}.\) In this ball
\begin{math} \lvert \nabla \mathcal{L} f \rvert \leq C \lVert f \rVert_{r_{*}}. \end{math} By~\eqref{eq:complex-flow}
\begin{equation*}
  \int_{T}^{\infty}\lvert( \mathcal{L}f )( Y_{t}x ) - ( \mathcal{L}f )( a )\rvert\,\mathrm{d}t \leq C\lVert f\rVert_{r_{*}}\int_{T}^{\infty}\lvert Y_{t}x - a\rvert\,\mathrm{d}t \leq C'\lVert f\rVert_{r_{*}} .
\end{equation*}
On the initial interval~\begin{math} \int_{0}^{T} ( r' - r + t )^{-2}\,\mathrm{d} t \leq ( r' - r )^{-1}. \end{math} The constant~\(( \mathcal{L}f )( a )\) contributes at most~\(CT\lVert f\rVert_{r_{*}}.\) As~$r'-r$ is bounded, the
sum of these terms gives the first estimate in~\eqref{eq:p5-loss-of-one}. For the second one no derivative has to be estimated on the initial interval, and it
suffices that~\(Y_{t} x \in \Omega_{r}\) there. The tail is treated in the same way with~$f$ in place of~$\mathcal{L}f.$

\emph{The induction.} Put~\begin{math} N_{j} ( r ) \coloneqq \lVert f_{j} \rVert_{r}. \end{math} The recursion~\eqref{eq:transport-recursion}
and~\eqref{eq:p5-loss-of-one} give
\begin{equation*}
  \left \lvert e_{j} \right \rvert \leq C N_{j - 1} \left ( r_{*} \right ), \qquad N_{j} \left ( r
    \right ) \leq \frac{C N_{j - 1} \left ( r' \right )}{r' - r} + C \sum_{k = 1}^{j - 1} N_{k - 1}
    \left ( r_{*} \right ) N_{j - k} \left ( r \right ).
\end{equation*}
We claim that for a large constant~$C_{0}$
\begin{equation}\label{eq:p5-factorial}
  N_{j} \left ( r \right ) \leq C_{0}^{j}\, j! \,/ \left ( R_{0} - r \right )^{j}, \qquad r_{*} \leq r<R_{0}, \quad j\geq0 .
\end{equation}
For~$j = 0$ we have~\(N_{0} = 1.\) Let~$j\geq1$ and assume the claim for smaller indices. Take
\begin{equation*}
  r' = r + \frac{R_{0} - r}{ j + 1 },\qquad\text{so that}\qquad R_0-r'=\frac{j}{j+1}(R_0-r).
\end{equation*}
Divide the two terms on the right hand side of the inequality for~$N_{j}$ by the proposed bound. The first quotient is at most
\begin{equation*}
  C\,\frac{C_{0}^{j - 1}( j - 1 )!}{( R_{0} - r' )^{j - 1}}\cdot\frac{j + 1}{R_{0} - r}\cdot\frac{( R_{0} - r )^{j}}{C_{0}^{j}j!}
  =\frac C{C_{0}}\Big( \frac{j + 1}j\Big )^{j - 1}\frac{j + 1}j = \frac C{C_{0}}\Big( 1 + \frac1j\Big )^{j} .
\end{equation*}
In the second term use~\begin{math} R_{0} - r_{*} \geq R_{0} - r. \end{math} The ratio of the right side to the proposed bound is altogether at most
\begin{equation*}
  \frac{C}{C_{0}} \left ( \left ( 1 + \frac{1}{j} \right )^{j} + \left ( R_{0} - r \right ) \sum_{k =
    1}^{j - 1} \frac{\left ( k - 1 \right )! \left ( j - k \right )!}{j!} \right ) \leq \frac{C}{C_{0}}
    \left ( \mathrm{e} + R_{0} \right ) < 1
\end{equation*}
for~$C_{0}$ large. Here each of the~$j - 1$ summands is at most~\begin{math} ( j - 1 )!/j!=1 / j. \end{math} This proves~\eqref{eq:p5-factorial}.

\smallskip\noindent\emph{Step 9: truncation after~\(c_{0} / h\) terms.}
The factorial bound is useful even without convergence of the series. The size of~\(h^{j}j!\,C^{j}\) decreases geometrically as long as~$j$ is at most a small multiple of~$1 / h.$ Precisely,
if~\begin{math} h C_{0} N / ( R_{0} - r ) \leq 1 / 4, \end{math} then~\(j! \leq j^{j}\) and~\eqref{eq:p5-factorial} give, for~$1 \leq j \leq N,$
\begin{equation*}
  h^{j} N_{j} \left ( r \right ) \leq \left ( \frac{h C_{0} j}{R_{0} - r} \right )^{j} \leq 4^{-j} .
\end{equation*}
Taking~$N$ proportional to~$h^{-1}$ makes~\begin{math} 4^{-N} \end{math} exponentially small. Only finitely many
coefficients are used.

Fix~$c_{0}>0$ small, put~\(N=\lfloor c_{0}/h \rfloor\) and
\[
  u=h^{-n/4}\mathrm e^{-\Psi^\varepsilon/h}a_0\sum_{0 \le j<N}h^{j}f_j,\qquad E=h\sum_{0 \le j<N}h^{j}e_j .
\]
Derivatives of~\begin{math} f_j \end{math} on a smaller neighborhood are bounded by~\begin{math} \lVert f_j\rVert_r \end{math} by Cauchy's estimates, and~\begin{math} e_j \end{math} by~$\lVert f_{j - 1}\rVert_{r_{*}}.$ If~\(c_0\) is small then
\begin{equation}\label{eq:p5-geometric}
  h^{j} \left ( \left \lvert e_{j} \right \rvert + \left \lVert f_{j} \right\rVert_{C^{2}} \right ) \leq 
C4^{-j}\quad( 0 \leq j<N ), \qquad
  \sum_{1 \leq j<N}h^{j}\left ( \left \lvert e_{j} \right \rvert + \left \lVert f_{j} \right\rVert_{C^{2}} \right ) \leq Ch .
\end{equation}
For the second bound observe that the quotient of consecutive terms of the sequence~\(h^{j}C^{j}j!\) is~\begin{math} hC( j + 1 )\leq1 / 4, \end{math} so its sum over~$j\geq1$ is at most twice the first term.

\emph{The residual.} Insert the truncated sums in~\eqref{eq:p5-formal-equation}. The recursion~\eqref{eq:transport-recursion} cancels all terms of degree less than~$N.$
There remain the term~\begin{math} -h^{N}\Delta( a_{0}f_{N - 1} ) \end{math} and the products~\begin{math} -h^{k+l}e_{k}a_{0}f_{l} \end{math} with~$k, l<N$ and~\begin{math} k+l \ge N. \end{math} For given~\begin{math} j=k+l \end{math} there are at most~\begin{math} j + 1 \end{math} such products.
By~\eqref{eq:p5-geometric}, for real fields,
\[
  \left\lvert \left(P-E \right) u \right\rvert \le C h^{1-n/4} \exp \left(
    -\operatorname{Re} \Psi^\varepsilon/h \right) \sum_{j \ge N} \left(j+1 \right) 4^{-j}.
\]
The sum is~$\mathcal O(2^{-N}).$ Since~$\operatorname{Re}\Psi^{\varepsilon} \geq d$ by~\eqref{real-phase} and~\begin{math} b_0 \end{math} is bounded below, the second
condition in~\eqref{eq:p5-quasimode} holds with~\begin{math} r_{h} = \mathcal{O} ( 2^{-N} ). \end{math}

\emph{The other hypotheses of Step 7.} The first bound in~\eqref{eq:p5-quasimode} follows from~\eqref{eq:p5-geometric} in the same way. By the second bound in~\eqref{eq:p5-geometric}, \begin{math} E / h = e_{0} + \mathcal{O}( h ), \end{math} and~\(e_{0} = \operatorname{div}Z( a )\)
is close to~$\operatorname{tr}M_{a}$ for small fields. The same is true for~$\mu / h$ by Lemma~\ref{lem:common-spectral}.
Next, \(\lvert u\rvert \leq CU_{*}\) gives~\(\lVert\chi u\rVert \leq C.\) On the ball~\(\lvert x - a\rvert \leq \sqrt{h}\) we have~\(\operatorname{Re}\Psi^{\varepsilon} \leq Cd \leq C'h,\)
and~\begin{math} \lvert\sum_{j<N}h^{j}f_{j}\rvert\geq1 - Ch. \end{math} Hence~\(\lvert u\rvert \geq ch^{-n / 4}\) there and~\(\lVert\chi u\rVert \geq c.\)

\emph{Conclusion.} We may apply~\eqref{eq:projection-error}. It bounds~$\mathcal{P}\chi u - u$ relative to~$U_{*},$ which
contains~\(\mathrm{e}^{-d / h}.\) We want a bound relative to the possibly smaller modulus~\(\exp( -\operatorname{Re}\Psi^{\varepsilon} / h ).\) Let~$c$ be smaller
than both~\(c_{0} \log2\) and the exponent in~\(R_{h}'.\) By~\eqref{real-phase} we can decrease the field interval so that
\begin{equation*}
\operatorname{Re} \Psi^{\varepsilon} - d \leq C \varepsilon^{2} < c / 2
\end{equation*}
on the tube. Dividing by~\(\exp ( -\operatorname{Re} \Psi^{\varepsilon} / h )\) instead
of~\(\mathrm{e}^{-d / h}\) costs at most the factor~\(\exp ( c / ( 2 h ) ),\) so the
relative error remains exponentially small. For real~\(\lvert\varepsilon\rvert \leq \varepsilon_{0},\) after decreasing~$c,$
\begin{equation}\label{eq:p5-relative-error}
  \lvert\mathcal{P}\chi u - u\rvert + h\lvert\nabla( \mathcal{P}\chi u - u )\rvert \leq C\mathrm{e}^{-c / h}\,h^{-n / 4}\exp( -\operatorname{Re}\Psi^{\varepsilon} / h )
\end{equation}
on the smaller tube.

\smallskip\noindent\emph{Step 10: analytic stationary phase.}
We recall the analytic stationary phase formula of Sj\"ostrand~\cite[Theorem~2.8, (2.16),
Remark~2.10, pp.~16--18]{SjostrandAnalytic}. For a version with analytic amplitudes see
Deleporte~\cite[Definition~3.2 and Proposition~3.11]{Deleporte}. We include the argument because we need bounds that are uniform in parameters.

By an analytic symbol we mean a holomorphic amplitude~\(a( y;h )\) with coefficients~\(a_{k}( y )\) that satisfy the factorial bounds in
Theorem~\ref{cor:spectral-tunneling},
\begin{equation}\label{eq:p5-symbol-bounds}
  \lVert a_{k}\rVert \leq C^{k + 1}k!, \qquad\Big\lVert a( \cdot;h ) - \sum_{k<N}h^{k}a_{k}\Big\rVert \leq C^{N + 1}N!\,h^{N}, \qquad1 \leq N \leq c_{*}/h .
\end{equation}
By~\eqref{eq:p5-factorial} the truncated sums of Step 9 are analytic symbols with~\(a_{k} = a_{0}f_{k}.\) Indeed the difference in~\eqref{eq:p5-symbol-bounds} is then a sum of consecutive terms, whose sizes
decrease geometrically by the remark after~\eqref{eq:p5-geometric}. An error~\(\mathcal{O}( \mathrm{e}^{-c / h} )\) may be added to an
analytic symbol without changing its coefficients. Indeed~\(N! \geq ( N / \mathrm{e} )^{N},\) and the minimum of~\(( CNh / \mathrm{e} )^{N}\) over~$N>0$ is attained
at~\(Nh = 1 / C,\) so that~\begin{math} C^{N}N!\,h^{N} \geq \mathrm{e}^{-1 / ( Ch )} \geq \mathrm{e}^{-c / h} \end{math} if~\(C\geq1 / c.\) The symbol~$P$ in this step is a phase function, and not the Schr\"odinger operator. Let~$P$ be holomorphic, varying near~$P_{\mathrm{ref}}$
in the supremum norm on a complex neighborhood of~\(0 \in \mathbb{C}^{m},\)
with~$P_{\mathrm{ref}}$ real on~$\mathbb{R}^{m}$ and having a nondegenerate minimum at zero.
For~$m = 1$ we also allow \(P_{\mathrm{ref}}' ( 0 ) = 0,\)
\(\operatorname{Re} P_{\mathrm{ref}}'' ( 0 ) > 0\)
with~\(P_{\mathrm{ref}} ( 0 )\) real. Denote by~$y_{c}$ the nearby critical point
of~$P.$ For an analytic symbol~$a$ and a cutoff~$\chi$ supported near zero, one on a smaller
neighborhood, we have
\begin{equation}\label{eq:analytic-stationary-phase}
  \left ( 2 \pi h \right )^{-m / 2} \int \chi a \mathrm{e}^{-P / h}\,\mathrm{d} y = \exp \left (
    -\tfrac{P \left ( y_{c} \right )}{h} \right ) b \left ( h \right ) + \mathcal{O} \left ( \exp \left (
    -\tfrac{P_{\mathrm{ref}} \left ( 0 \right ) + c}{h} \right ) \right ), \qquad b_{0} = \frac{a_{0}
    \left ( y_{c} \right )}{\sqrt{\det P'' \left ( y_{c} \right )}}.
\end{equation}
Here~$b$ is again an analytic symbol, with bounds uniform for~$P$ near~$P_{\mathrm{ref}},$ and it depends holomorphically on parameters on which~$P$ and~$a$ depend holomorphically.

\emph{Change of variables.} Taylor's formula at the critical point~$y_{c}$ gives
\begin{equation*}
  P( y ) - P( y_{c} ) = \tfrac{1}{2}( y - y_{c} )\cdot\mathsf M( y )( y - y_{c} ), \qquad \mathsf M( y ) = 2\int_{0}^{1}( 1 - t )P''( y_{c} + t( y - y_{c} ) )\,\mathrm{d}t .
\end{equation*}
The matrix~$\mathsf M$ is symmetric. For~$P$ near~$P_{\mathrm{ref}}$ and~$y$ near zero its spectrum lies in the right half-plane. Let~\(\mathsf M^{1 / 2}\) be the square
root with spectrum in the right half-plane. It is holomorphic in~$y$ and symmetric, hence
\begin{equation*}
  P \left ( y \right ) = P \left ( y_{c} \right ) + z^{2} / 2, \qquad z = \left ( 2 \int_{0}^{1} \left ( 1
    - t \right ) P'' \left ( y_{c} + t \left ( y - y_{c} \right ) \right ) \,\mathrm{d} t \right )^{1 / 2}
    \left ( y - y_{c} \right ).
\end{equation*}
The derivative of~\(z\) at~\(y_{c}\) is~\begin{math} P''(y_c)^{1/2}, \end{math} which is invertible. So~$ y\mapsto z $ is biholomorphic near zero.

\emph{Change of contour.} Consider first a real reference phase, and let~\(z_{\mathrm{ref}}\) be its coordinate, which is real for real~$ y. $
Restrict the integral to the real set~$\{\lvert z_{\mathrm{ref}}( y )\rvert \leq \rho_{0}\}$ with~\begin{math} \rho_0 \end{math} so small that~\begin{math} \chi=1 \end{math} on it. On the discarded part of the support
of~$ \chi $ we have~\(P_{\mathrm{ref}} \ge P_{\mathrm{ref}}(0)+2c,\) hence~\(\operatorname{Re}P \geq P_{\mathrm{ref}}(0)+c\) for nearby~\begin{math} P. \end{math} It contributes to the error
in~\eqref{eq:analytic-stationary-phase}. In the coordinate~\begin{math} z \end{math} of~$P$ the remaining contour is close to the real ball~$\{\lvert z\rvert \le \rho_0\}.$ Deform it to this ball by
the linear interpolation~\begin{math} (1-\tau)z(y)+\tau z_{\mathrm{ref}}(y),\end{math} \(0 \le \tau\leq1.\) The integrand times~\(\mathrm{d}z_1\wedge\dots\wedge\mathrm{d}z_m\) is a closed form, as it is holomorphic. By Stokes' theorem the
two integrals differ by the integral over the surface swept out by the boundary. There~$z$ is close to the real sphere of radius~$\rho_{0},$ so~\begin{math} \operatorname{Re} z^{2} \geq \rho_{0}^{2} / 2. \end{math}
As~\(P( y_{c} )\) is close to~\(P_{\mathrm{ref}}( 0 ),\) this contribution is also of the size of the error in~\eqref{eq:analytic-stationary-phase}.

In one dimension with complex Hessian take a small real interval about zero. Outside it, on the support of~$\chi,$
\begin{math} \operatorname{Re}P_{\mathrm{ref}}( y ) \geq P_{\mathrm{ref}}( 0 ) + cy^{2}. \end{math} Since~\(\operatorname{Re}P_{\mathrm{ref}}''( 0 )>0,\) the argument of its square root is less than~$\pi / 4$ in modulus.
The image of the interval in the coordinate~$z$ therefore has
ends in~\(\lvert \arg ( \pm z ) \rvert < \pi / 4.\) Interpolate linearly between this curve and the real interval~\([-\rho_{0}, \rho_{0}].\) The ends move in the two
convex sectors, where~\(\operatorname{Re}z^{2}>0,\) and stay away from zero. The same estimate follows.

\emph{Expansion of the Gaussian integral.} After the deformation the main term is~\begin{math} \exp( -P( y_{c} ) / h )\,b( h ) \end{math} with
\begin{equation*}
  b( h ) = \int_{\lvert z\rvert \leq \rho_{0}}\widetilde a( z;h )\,\mathrm{d}\mu_{h}, \qquad
  d \mu_{h} = \left ( 2 \pi h \right )^{-m / 2} \mathrm{e}^{-z^{2} / \left ( 2 h \right )}\,\mathrm{d} z .
\end{equation*}
Here~\begin{math} \widetilde{a}_{k} ( z ) = a_{k} ( y ( z ) ) \det D y ( z ), \end{math} and~$\widetilde a$ is defined from~$a$ in the same way. We show that
\begin{equation*}
  b_{j} = \sum_{k + p = j} \frac{\Delta^{p} \widetilde{a}_{k} \left ( 0 \right )}{2^{p} p!}, \qquad
    \int \mathrm{e}^{v \cdot z}\,d \mu_{h} = \mathrm{e}^{h v^{2} / 2}.
\end{equation*}
The second identity is obtained by completing the square. Differentiating it at~$v = 0$ gives
\begin{equation}\label{eq:p5-polynomials}
\int \mathsf q\,\mathrm{d} \mu_{h} = \left ( \mathrm{e}^{h \Delta / 2} \mathsf q \right ) \left ( 0 \right )
\end{equation}
for every polynomial~$\mathsf q.$ Applying this to the Taylor polynomials of~$\widetilde{a}_{k}$ and collecting powers of~$h$ gives the first identity. In particular,
\begin{equation*}
  b_{0} = \widetilde{a}_{0} \left ( 0 \right ) = \frac{a_{0} \left ( y_{c} \right )}{\det D_{y} z \left (
    y_{c} \right )}, \qquad b_{1} = \widetilde{a}_{1} \left ( 0 \right ) + \tfrac{1}{2} \Delta
    \widetilde{a}_{0} \left ( 0 \right ),
\end{equation*}
where~\begin{math} D_{y} z ( y_{c} ) = P'' ( y_{c} )^{1 / 2} \end{math} fixes the branch
in~\eqref{eq:analytic-stationary-phase}.

\emph{The bounds for~$b.$} By Cauchy's estimates~\begin{math} \lvert\Delta^{p}\widetilde a_{k}( 0 )\rvert \leq C^{p + k + 1}( 2p )!\,k!. \end{math} As~\begin{math} ( 2p )!\leq4^{p}( p! )^{2} \end{math} and~\(k!\,p! \leq j!\) for~\(k + p = j,\) the formula for~$b_{j}$ gives~\begin{math} \lvert b_{j}\rvert \leq C^{j + 1}j!. \end{math}

For the remainder of order~$N$ replace, for each~$k < N,$ the function~$\widetilde a_{k}$ by its Taylor polynomial~$\mathsf q_{k}$ of
degree~\(2 p - 1,\) where~\(p = N - k.\) By Cauchy's inequalities the error on the ball~\(\lvert z\rvert \leq \rho_{0}\) is at most~\begin{math} C^{N + 1} k! \lvert z \rvert^{2 p}. \end{math} Outside the ball~\begin{math} \lvert z\rvert^{l} \leq \rho_{0}^{l - 2p}\lvert z\rvert^{2p} \end{math}
for~\(l<2p,\) so the polynomial itself satisfies the same bound there. In polar coordinates
\begin{equation*}
  \int \left \lvert z \right \rvert^{2 p}\,d \mu_{h} = h^{p} \prod_{r = 0}^{p - 1} \left ( m + 2 r \right ) \leq ( 2m )^{p}p!\,h^{p} .
\end{equation*}
Hence the error including the factor~$h^{k}$ is~\begin{math} \mathcal{O} ( C_{1}^{N} k!\,p!\,h^{N} ), \end{math} which is at most~\begin{math} \mathcal{O}( C_{1}^{N}N!\,h^{N} ). \end{math} By~\eqref{eq:p5-polynomials} the integral
of~\(h^{k}\mathsf q_{k}\) over~$\mathbb{R}^{m}$ is exactly the sum of the terms~\begin{math} h^{k + l}\Delta^{l}\widetilde a_{k}( 0 ) / ( 2^{l}l! ) \end{math} with~\(l<N - k.\) Summing over~$k<N$ gives~\begin{math} \sum_{ j<N }h^{ j }b_{ j }. \end{math}
There are~\begin{math} N\leq2^N \end{math} error terms, and the remainder of~$ a $ itself is of the required size by~\eqref{eq:p5-symbol-bounds}. Thus
\[
  \Big\lvert b(h) - \sum_{j<N}h^{j}b_j\Big\rvert \le C_2^{N+1}N!\,h^N .
\]
All constants are uniform for~\(P\) near~$ P_{\mathrm{ref}}. $ For smooth real data the same computation with~\begin{math} N \end{math} fixed gives the usual Laplace expansion.

\emph{Functions of a symbol.} We will use that~\(F (b)\) is an analytic symbol whenever~$ b $ is one and~\(F\) is holomorphic near
the range of~$b_{0}.$ Put~\begin{math} b^{( N )} ( z ) = \sum_{j < N} z^{j} b_{j} \end{math} for complex~\(\lvert z \rvert \leq c_{1} / N.\) As~\(j! \leq N^{j}\) for~$j<N,$
\begin{equation*}
  \lvert b^{( N )} ( z ) - b_{0} \rvert \leq \sum_{1 \leq j<N}C^{j + 1}j!\,( c_{1} / N )^{j} \leq \sum_{j\geq1}C( Cc_{1} )^{j} \leq C' c_{1}
\end{equation*}
for small~$c_{1}.$ Thus~\begin{math} z\mapsto F( b^{( N )}( z ) ) \end{math} is bounded and holomorphic for~\(\lvert z\rvert<c_{1} / N.\) Its Taylor coefficients of order less than~$N$ are those of the formal
composition and do not depend on~$N.$ Cauchy's formula bounds the coefficient of order~$k$ by~\(C( N / c_{1} )^{k}.\) With~\(N = k + 1\) this is at most~\(C^{k + 1}k!.\) For~\(N h \leq c_{1} / 2\) the Taylor remainder of
\(F ( b^{( N )} ( h ) )\) before order~$N$ is at most
\begin{equation*}
C \left ( N h / c_{1} \right )^{N} \leq C \left ( e / c_{1} \right )^{N} N!h^{N}
\end{equation*}
by Cauchy's formula and~\(N^{N} \leq e^{N}N!.\) Replacing~\(b^{( N )} ( h )\) by~$b ( h )$ costs
\begin{math} \mathcal{O} ( \lvert b^{( N )} ( h ) - b ( h ) \rvert ), \end{math} which is of the same form. Products of analytic symbols are treated in the same way.

\smallskip\noindent\emph{Step 11: normalization.}
Write~\begin{math} u^{\varepsilon} \end{math} for the truncated sum of Step 9. For real fields and real~\begin{math} x \end{math}
\[
u^{-\varepsilon}=\overline{u^\varepsilon} .
\]
Indeed~$\Psi^{-\varepsilon}=\overline{\Psi^\varepsilon}$ by conjugation of the action, and~\eqref{eq:transport-recursion} for~$-\varepsilon$ is the complex conjugate of the recursion
for~$\varepsilon.$ The squared norm of~$\chi u^\varepsilon$ is therefore
\begin{equation*}
  N \left ( \varepsilon, h \right ) \coloneqq \int \chi^{2} u^{\varepsilon}
    u^{-\varepsilon}\,\mathrm{d} x, \qquad N_{0} \left ( \varepsilon \right ) = \frac{\pi^{n /
    2}}{\sqrt{\det D^{2} \operatorname{Re} \Psi^{\varepsilon} \left ( a \right )}} \quad \left (
    \varepsilon \in \mathbb{R} \right ).
\end{equation*}
The integral is defined and holomorphic for complex~$\varepsilon$ near the real interval. It is an analytic symbol
by~\eqref{eq:analytic-stationary-phase} for the phase~\(P = \Psi^{\varepsilon} + \Psi^{-\varepsilon}\) in~$m = n$ variables. The critical point is~$a,$ with~\(P( a ) = 0,\) and the amplitude at~$a$ has
leading coefficient~\(a_{0} ( a )^{2} = 1.\) Away from~$a$ the real part of~$P$ is uniformly positive by
continuity from zero field, where~\(P = 2d,\) so this part of the integral is exponentially small. For real~$\varepsilon$ we have~\begin{math} D^{2}P( a ) = 2D^{2}\operatorname{Re}\Psi^{\varepsilon}( a ). \end{math} The
factor~\(( 2\pi h )^{n / 2}\) in~\eqref{eq:analytic-stationary-phase} times the factor~\(h^{-n / 2}\) from the two states gives
\begin{equation*}
  \frac{( 2\pi )^{n / 2}}{\sqrt{\det( 2D^{2}\operatorname{Re}\Psi^{\varepsilon}( a ) )}} = N_{0}( \varepsilon ).
\end{equation*}

We choose the normalized ground state
\begin{equation*}
\varphi = \mathcal{P} \chi u^{\varepsilon} / \left \lVert \mathcal{P} \chi u^{\varepsilon}\right \rVert .
\end{equation*}
By the~$L^{2}$ bound in Step 7 the denominator is~\begin{math} \sqrt{N( \varepsilon, h )} + \mathcal{O} ( \mathrm{e}^{-c / h} ). \end{math} So the amplitude of~$\varphi$ is obtained, up to a relative error that is
exponentially small by~\eqref{eq:p5-relative-error}, by dividing the amplitude of~$u^{\varepsilon}$ by~\(\sqrt{N( \varepsilon, h )}.\) By Step 10 the result is an analytic symbol. At zero field its leading coefficient is
\begin{equation*}
  \frac{a_{0}( x )}{\sqrt{N_{0}( 0 )}} = \frac{( \det M_{a} )^{1 / 4}}{\pi^{n / 4}}\exp\big( -\mathcal{T}( \Delta d )( x )\big ),
\end{equation*}
which is~\eqref{fr:eq:dini-limit-weight}.

\begin{proof}[Proof of Theorem~\ref{cor:spectral-tunneling}]
We insert the states constructed above in the surface integral~\eqref{eq:local-flux}, evaluate the integral by analytic stationary phase, and then use the two-level
reduction~\eqref{eq:two-level-reduction}.

\smallskip\noindent\emph{Step A: the integrand.}
Take the normalized states~$\varphi_ \pm$ of Step 11 for the two wells, and consider the
path\nobreakspace \begin{math} \gamma_j. \end{math} We claim that
\begin{equation}\label{eq:analytic-current}
  w_{j} = h^{1 - n / 2} \int \chi_{j} a\,\exp \left ( -\tfrac{\phi}{h} \right ) \,\mathrm{d} \sigma +
    \mathcal{O} \left ( \exp \left ( -\tfrac{S_{0} + c}{h} \right ) \right ),
\end{equation}
with\nobreakspace \begin{math} \phi \end{math} as in~\eqref{eq:phase-on-section} and an analytic symbol\nobreakspace \begin{math} a \end{math} that is holomorphic in\nobreakspace \begin{math} \varepsilon. \end{math} Let\nobreakspace \begin{math} a_ \pm \end{math} denote the normalized amplitudes in\nobreakspace \begin{math} h^{-n/4}a_ \pm \exp\lparen -\Psi_ \pm ^{\varepsilon}/h\rparen . \end{math}
For real\nobreakspace \begin{math} \varepsilon \end{math} the conjugate of the left state has the phase\nobreakspace \begin{math} \Psi_{-}^{-\varepsilon}. \end{math} In~\eqref{eq:local-flux} a derivative that falls on an exponential produces a factor\nobreakspace \begin{math} 1/h. \end{math} Thus
\begin{equation*}
  a = \overline{a_{-}}\,a_{+}\big( \partial_{\nu}( \Psi_{+}^{\varepsilon} - \Psi_{-}^{-\varepsilon} ) + 2\mathrm{i}\varepsilon A\cdot\nu\big ) - h\big( \overline{a_{-}}\,\partial_{\nu} a_{+}-a_{+}\,\partial_{\nu}\overline{a_{-}}\big ).
\end{equation*}
The power of~\begin{math} h \end{math} is\nobreakspace \begin{math} h^{2 - 1}\cdot h^{-n / 4}\cdot h^{-n / 4} = h^{1 - n / 2}. \end{math} For complex~$\varepsilon$ we continue
conjugates as\nobreakspace \begin{math} \overline{f (\bar z)}. \end{math} For the normalized leading amplitudes\nobreakspace \begin{math} a_{ \pm , 0} \end{math} this gives
\begin{equation*}
  a_{0} = \overline{a_{-, 0}} a_{+, 0} \left ( \partial_{\nu} \left ( \Psi_{+}^{\varepsilon} -
    \Psi_{-}^{-\varepsilon} \right ) + 2 \mathrm{i} \varepsilon A \cdot \nu \right ).
\end{equation*}
By~\eqref{eq:p5-relative-error} the error of replacing the ground states and their gradients by the WKB sums is at
most\nobreakspace \begin{math} h^{-M}\mathrm e^{-c / h}\exp( -\operatorname{Re}\phi / h ) \end{math} on the disc for some\nobreakspace \begin{math} M. \end{math} By~\eqref{real-phase}
\begin{equation*}
\operatorname {Re} \phi \geq d_{-} + d_{+} \geq S_{0} .
\end{equation*}
This proves~\eqref{eq:analytic-current} after decreasing\nobreakspace \begin{math} c. \end{math}

\smallskip\noindent\emph{Step B: evaluation of the integral.}
Let\nobreakspace \begin{math} y \end{math} be orthonormal coordinates on the section centered at the midpoint\nobreakspace \begin{math} x_{ j }, \end{math} and let\nobreakspace \begin{math} y_\varepsilon \end{math} be the
critical point of\nobreakspace \begin{math} \phi. \end{math} By~\eqref{eq:p5-critical-value} we have\nobreakspace \begin{math} \phi \lparen y_{\varepsilon}\rparen =S_{j} \lparen \varepsilon\rparen . \end{math}
Apply~\eqref{eq:analytic-stationary-phase} in\nobreakspace \begin{math} m = n - 1 \end{math} variables. The reference phase is\nobreakspace \begin{math} d_{ - }+d_{ + }, \end{math} the value of\nobreakspace \begin{math} \phi \end{math} at zero field. It is real, and on\nobreakspace \begin{math} \Sigma_{j} \end{math} it has a
nondegenerate minimum of value\nobreakspace \begin{math} S_{ 0 } \end{math} at\nobreakspace \begin{math} x_{j}, \end{math} by~\eqref{eq:second-variation-on-section} and nondegeneracy of\nobreakspace \begin{math} \gamma_{j}. \end{math} For\nobreakspace \begin{math} \varepsilon \end{math} in a small complex neighborhood of the real interval\nobreakspace \begin{math} \phi \end{math}
is close to it. The powers of~\begin{math} h \end{math} combine to
\begin{displaymath}
h^{1 - n / 2} h^{( n - 1 ) / 2} = \sqrt{h} .
\end{displaymath}
This gives~\eqref{eq:uniform-spectral-input} with
\begin{equation}\label{eq:leading-flux-symbol}
  b_{j, 0} \left ( \varepsilon \right ) = \left ( 2 \pi \right )^{\left ( n - 1 \right ) / 2} \frac{a_{0}
    \left ( y_{\varepsilon}, \varepsilon \right )}{\sqrt{\det D_{y}^{2} \phi \left ( y_{\varepsilon},
    \varepsilon \right )}}.
\end{equation}
The symbol bounds and the holomorphy in\nobreakspace \begin{math}\varepsilon\end{math} are those of Step 10. There are finitely many paths, so all constants can be chosen independently of\nobreakspace \begin{math} j. \end{math}

\smallskip\noindent\emph{Step C: the leading coefficient.}
At zero field the function\nobreakspace \begin{math} u^{0} \end{math} and the projection are real, so~\begin{math} \varphi_ \pm \end{math} is a real multiple of the positive ground state. The factor is positive, because the ground state is positive
and\nobreakspace \begin{math} \chi u^0\geq0. \end{math} Indeed\nobreakspace \begin{math} u^{0}=h^{-n/4}\mathrm{e}^{-d/h}a_{0}\lparen 1+\mathcal{O}\lparen h\rparen \rparen \end{math} by~\eqref{eq:p5-geometric}, with\nobreakspace \begin{math} a_0>0 \end{math} at zero field. Hence\nobreakspace \begin{math} \varphi_ \pm \end{math} is the positive ground state, and~\begin{math} -2 w_{j} \lparen h,0\rparen =t_{j} \lparen h\rparen . \end{math} Dividing~\eqref{eq:uniform-spectral-input} at~\begin{math} \varepsilon=0 \end{math}
by~\begin{math} \sqrt{h}\,\mathrm{e}^{-S_{0}/h} \end{math} and letting~\begin{math} h\to0 \end{math} we obtain the stated value of~\begin{math} b_{j,0} (0). \end{math} It is negative by~\eqref{eq:leading-flux-symbol}: the
amplitudes~\begin{math} a_{ \pm , 0} \end{math} are positive at zero field and the
normal derivative~\begin{math}\partial_{\nu}( d_{+}-d_{-} )\end{math} at~\begin{math} x_{j} \end{math} is~\begin{math} -2 \lvert v \lparen 0 \rparen \rvert. \end{math} By continuity~\begin{math} \lvert b_{j,0}\lparen \varepsilon\rparen \rvert \end{math} has a uniform positive lower bound for small fields.

\smallskip\noindent\emph{Step D: the gap.}
Let~\begin{math} w = \sum_{j}w_{j}. \end{math} By~\eqref{eq:two-level-reduction} the gap is~\begin{math} \sqrt{\delta_h^2+4\lvert w\rvert^2} \end{math} up to an error~\begin{math} \mathcal {O}( \mathrm {e}^{-( S_{0} + c ) / h} ). \end{math} The function~\begin{math} s\mapsto\sqrt{\delta_{h}^{2} + 4s^{2}} \end{math}
has Lipschitz constant two. We may therefore insert~\eqref{eq:uniform-spectral-input} for each~\begin{math} w_j \end{math} at the cost of an error of the same form. This gives~\eqref{eq:analytic-gap}.

For one path at resonance~\begin{math} \delta_{h} = 0, \end{math} and the main term is~\begin{math} 2\sqrt{h}\,\lvert b_{1}( \varepsilon, h )\rvert\,\mathrm{e}^{-\operatorname{Re}S_{1} / h}. \end{math} The lower bound on
\begin{math} \lvert b_{1,0} \rvert \end{math} makes the relative error at
most~\begin{math} C h^{-1 / 2} \exp ( - ( S_{0} + c - \operatorname{Re} S_{1} ) / h ). \end{math}
This is exponentially small since~\(\operatorname{Re} S_{1} - S_{0} < c / 2\) for small fields. Moreover~\begin{math} b_1=b_{1,0}+\mathcal O(h). \end{math} This gives the last formula of the theorem
with~\begin{math} a = 2\lvert b_{1, 0}\rvert>0. \end{math}

It remains to show that~$a$ is even and real analytic. Complex conjugation at real~$ \varepsilon $ and real~\(y\) replaces~\begin{math} \varepsilon \end{math} by~$-\varepsilon$
in~\(\phi\) and~\(a_0.\) By holomorphy in~\begin{math} y \end{math}
\begin{equation*} 
  \phi( \bar{y},-\varepsilon ) = \overline{\phi( y, \varepsilon )}, \qquad a_{0}( \bar{y},-\varepsilon ) = \overline{a_{0}( y, \varepsilon )} .
 \end{equation*}
Hence~\(y_{-\varepsilon}=\overline{y_{\varepsilon}}\) and~\begin{math} b_{1, 0}( -\varepsilon ) = \overline{b_{1, 0}( \varepsilon )}. \end{math} So~\(\lvert b_{1, 0}\rvert\) is even,
and~\begin{math} \lvert b_{1, 0}( \varepsilon )\rvert^{2} = b_{1, 0}( \varepsilon )b_{1, 0}( -\varepsilon ) \end{math} is real analytic and positive. Its square root is real analytic.
\end{proof}

Only the last integration used nondegeneracy of the full path. Consider the family with degenerate reference path
under~\eqref{hyp:analytic-extension}. Steps 1--4 and 6--11 and Step A apply to each well, with constants uniform for small~$\rho.$
On the section~\begin{math} \operatorname{Re}\phi \geq d_{-}+d_{+} \geq S_{*}-o( 1 ) \end{math} as~$\rho\to0,$ by continuity of the distances. Hence~\eqref{eq:analytic-current} holds with error
\begin{math} \mathcal{O} \left ( \exp \left ( -\tfrac{S_{*} + c}{h} \right ) \right ) \end{math} for small~$\rho.$

\smallskip\noindent\emph{Replacing a truncated symbol by a holomorphic function of~$h.$}
The truncation index~\(\left \lfloor c_{0} / h \right \rfloor\) jumps as~$h$ varies. Before
differentiating in~$h$ we replace a symbol with coefficients~$a_{j}$ by a holomorphic function
of~$h$ having the same expansion. We use
\begin{equation}\label{eq:analytic-symbol}
  h^{-1} \int_{0}^{r} \mathrm{e}^{-s / h} B \left ( s \right ) \,\mathrm{d} s, \qquad B \left ( s
    \right ) \coloneqq \sum_{j \geq 0} a_{j} s^{j} / j!, \qquad \left \lvert a_{j} \right \rvert / j!
 \leq C \left ( 2 r \right )^{-j}.
\end{equation}
The last condition holds for small~$r$ by the factorial bounds. The idea is that~\begin{math} h^{-1}\int_{0}^{\infty}\mathrm{e}^{-s / h}s^{j}\,\mathrm{d}s / j!=h^{j}, \end{math} so that integration of the whole series would give back the formal sum. We estimate the
difference between~\eqref{eq:analytic-symbol} and~\begin{math} \sum_{j<m}a_{j}h^{j}. \end{math} By this identity, which holds for~$\operatorname{Re} h > 0,$ the difference is
\begin{equation*}
  h^{-1}\int_{0}^{\infty}\mathrm{e}^{-s / h}\Big( \mathbf{1}_{[ 0, r ]}( s ) B ( s ) - \sum_{j < m} \frac{a_{j} s^{j}}{j!}\Big )\,\mathrm{d}s .
\end{equation*}
The function in parentheses is at most~\(2 C ( s / r )^{m}\) in modulus. For~$s \leq r$ it is the tail of the series, bounded by~\begin{math} C\sum_{j \geq m}( s / 2r )^{j}\leq2C( s / 2r )^{m}. \end{math} For~$s>r$ it is the finite sum, bounded
by~\begin{math} C\sum_{j<m}2^{-j}( s / r )^{j}\leq2C( s / r )^{m}. \end{math} For~\(\lvert \arg h \rvert \leq \pi / 2 - \delta\) we have~\begin{math} \operatorname{Re}( 1 / h ) \geq \sin\delta / \lvert h\rvert. \end{math} Since
\begin{equation*}
\int_{0}^{\infty} \mathrm{e}^{-s \operatorname{Re}( 1 / h )} s^{m}\,\mathrm{d} s = m!\,\big( \operatorname{Re}( 1 / h )\big )^{-m - 1},
\end{equation*}
the difference is bounded by
\begin{equation*}
2 C m! \left ( \left \lvert h \right \rvert / r \right )^{m} \left ( \sin \delta \right )^{-m - 1}, \qquad \left \lvert \arg h \right \rvert \leq \pi / 2 - \delta .
\end{equation*}
On the positive axis take~\begin{math} m = \left \lfloor c_{0} / h \right \rfloor \end{math} with~\(c_0 > 0\) small. Then~\begin{math}m!( h / r )^{m} \leq ( mh / r )^{m} \leq ( c_{0} / r )^{m},\end{math} which is exponentially small in~\begin{math} 1 / h. \end{math} The original symbol differs
from the same finite sum by at most~\begin{math} C^{m + 1}m!\,h^{ m }, \end{math} which is exponentially small for the same reason. Thus~\eqref{eq:analytic-symbol} agrees with the original symbol up
to~\begin{math} \mathcal O \left(\mathrm e^{-c/h} \right) \end{math} on the positive axis.

\subsection{The quartic normal form and the critical field}\label{sec:quartic-normal-form}
Throughout this subsection~\begin{math} m=2. \end{math} For a bounded \hyperlink{scaled-fields}{scaled
parameter}~\begin{math} U \end{math} the displacements in \S\ref{sec:current-on-section} are of order~\begin{math} h^{1/4}, \end{math}
so~\begin{math} r^6/h \to 0. \end{math} A term of degree six in the phase then has no effect in the limit. At a
fixed nonzero field the situation is different. The critical point may stay away from zero
as~\begin{math} h \rightarrow 0, \end{math} and even a term of degree six can change the exponential rate. We therefore
reduce the phase \emph{exactly} to a quartic by a change of variable.

\smallskip\noindent\emph{The reduced phase and its symmetries.}
We use the notation of \S\ref{sec:second-jacobi-field}. The section~$\Sigma$ passes
through~$x_*=\gamma(0),$ the vector~$e$ is the direction in~$\Sigma$ in which the action
degenerates, and~$\mathcal E$ is the orthogonal complement of~$e$ in the directions
of~$\Sigma.$ Points of~$ \Sigma $ near~$x_*$ are written~$x=x_*+r e+y$
with~$r \in \mathbb {R},$ $y \in \mathcal{E}.$ The phase on~$\Sigma$ is
$\phi=\Psi_-^{-\varepsilon}+\Psi_+^\varepsilon$ from~\eqref{eq:phase-on-section}. At
$\rho = \varepsilon = 0$ it equals~$d_-+d_+,$ and its Hessian in~$ y $ at the
point~$x_{*}$ is~$B_* > 0.$ The implicit function theorem therefore gives, for
small~$r,\rho,\varepsilon,$ a unique small solution~$Y=Y(r,\rho,\varepsilon)$
of~$\partial_y \phi(r,Y)=0.$ We put
\begin{math} f \left ( r, \rho, \varepsilon \right ) = \phi \left ( r, Y \right ). \end{math} This extends the
functions~\begin{math} Y,f \end{math} of \S\ref{sec:second-jacobi-field}, defined there at zero field. The
extension is holomorphic in~\begin{math} r,\varepsilon \end{math} and smooth in~\(\rho,\) since~$\phi$ has these
properties under~\eqref{hyp:analytic-extension}. For real parameters we claim that
\begin{equation*}
  f \left(-r,\rho,\varepsilon \right)=f \left(r,\rho,-\varepsilon \right)=\overline{f
    \left(\bar r,\rho,\varepsilon \right)},\qquad f_\varepsilon \left(r,\rho,0 \right)=
    \mathrm i \Theta \left(X_\rho \left(r \right) \right).
\end{equation*}
For the first equality, recall that the involution~\begin{math} R \end{math} exchanges the wells and preserves~\(V_{\rho}, A.\)
Hence~\begin{math} \Psi_ \pm ^{\varepsilon}( R x ) = \Psi_{\mp}^{\varepsilon}( x ) \end{math} and
\begin{equation*}
  \phi( R x; \varepsilon ) = \Psi_{-}^{-\varepsilon}( R x ) + \Psi_{+}^{\varepsilon}( R x )
  = \Psi_{+}^{-\varepsilon}( x ) + \Psi_{-}^{\varepsilon}( x ) = \phi( x; -\varepsilon ).
\end{equation*}
Since~\(R x_{*} = x_{*},\) \(R e = -e\) and~\(R \mathcal{E} = \mathcal{E},\) the map~$R$ sends the
fibre over~$r$ to the fibre over~$-r.$ The critical values on these two fibres agree after
reversing the field. For the second equality, conjugating the definition of~$\Psi^{\varepsilon}$ for
real~$\varepsilon$ replaces~$-\mathrm{i} \varepsilon$ by~$\mathrm i \varepsilon,$
so~\begin{math} \overline{\Psi_ \pm ^{\varepsilon}(\bar{x})}=\Psi_ \pm ^{-\varepsilon}(x). \end{math} Conjugation therefore
reverses the field in~$\phi$ and in its critical values. For the last identity differentiate
\begin{math} f=\phi(r,Y) \end{math} in~$ \varepsilon. $ The term~\begin{math} \partial_y \phi \cdot \partial_\varepsilon Y \end{math}
vanishes by stationarity. At zero field the expansion~\eqref{eq:one-well-phase}
gives~\begin{math}\partial_{\varepsilon} \Psi_{-}^{-\varepsilon} = \mathrm{i} \theta_{-}\end{math}
and~\begin{math} \partial_\varepsilon \Psi_+^\varepsilon = -\mathrm{i} \theta_+. \end{math} Their sum is
\begin{math} \mathrm{i} \theta_{-} - \mathrm{i} \theta_{+} = \mathrm{i} \Theta, \end{math} evaluated
at~\(X_{\rho} \left ( r \right ).\)

For the local reduction of an analytic phase to a polynomial see Levinson~\cite{Levinson},
and for asymptotics with several coalescing saddle points see Ursell~\cite{Ursell}. We give
the change of variable since the dependence on~$\rho$ is only smooth and we need the
symmetries of the coefficients.
\begin{lemma}\label{lem:quartic-normal-form}
Under~\eqref{hyp:symmetry-and-regularity}--\eqref{hyp:analytic-extension} there are
real~\(\mathcal{S}, u, \beta\) depending smoothly on~$\rho$ and analytically on~$\varepsilon$
such that
\begin{equation}\label{eq:quartic-integral}
  \begin{split}
    \Delta_{h}^{\mathrm{sgn}} & = \exp \left( -\tfrac{\mathcal{S}}{h} \right) \left(
      \int_{-r_{0}}^{r_{0}} \exp \left( -P \left( z \right) / h \right) a \left( z, \rho,
      \varepsilon, h \right) \,\mathrm{d} z + \mathcal{O} \left( \mathrm{e}^{-c / h} \right) \right), \\
    P \left( z \right) & \coloneqq z^{4} / 4 + u z^{2} / 2 - \mathrm{i} \beta z.
  \end{split}
\end{equation}
Here~\(r_{0} > 0\) is fixed, $a$ is an analytic symbol in~$z, \varepsilon,$
\begin{math} a \left ( -\bar{z} \right ) = \overline{a \left ( z \right )} \end{math} for real parameters
and~\begin{math} a_{0} \left ( 0, 0, 0 \right ) = K > 0. \end{math} Moreover
\begin{equation}\label{eq:normal-form-coefficients}
  \begin{split}
    u & = \rho / \sqrt{q_{4}} + \mathcal{O} \left( \rho^{2} + \varepsilon^{2} \right), \qquad \mathcal{S} =
      S_{\rho} + \mathcal{O} \left( \varepsilon^{2} \right), \\
    \beta & = \varepsilon \left( M_{*} q_{4}^{-1 / 4} + \mathcal{O} \left( \left\lvert \rho \right\rvert +
      \varepsilon^{2} \right) \right).
  \end{split}
\end{equation}
\end{lemma}
\begin{proof}
The lemma says that the current through~$\Sigma,$ an integral over~$n - 1$ variables, equals
up to an exponentially small relative error a one-dimensional integral whose phase is a quartic
polynomial with three real parameters. We first find the coordinate~$z$ in which the reduced
phase~$f$ is $\mathcal{S} + P$ (Steps 1--2). We then read off the symmetries and the leading
coefficients (Steps 3--4). Finally we integrate over the~$n - 2$ nondegenerate directions and
insert the coordinate~$z$ (Steps 5--7). In this proof~$\chi$ denotes a change of coordinate and
$\chi_{\Sigma}$ the cutoff written~$\chi_{j}$ in~\eqref{eq:analytic-current}.

\smallskip\noindent\emph{Step 1: the coordinate at the reference parameter.}
At~\(\rho = \varepsilon = 0\) the function~\(f( \cdot, 0, 0 )\) is holomorphic and even, and
\begin{math} f( r, 0, 0 ) = S_{*} + q_{4} r^{4} / 4 + \mathcal{O}( r^{6} ) \end{math} by the expansion~\eqref{eq:section-expansion}
of the reduced action. Therefore
\begin{math} 4 ( f( r, 0, 0 ) - S_{*} ) / r^{4} \end{math} extends to an even holomorphic function near zero with the positive
value~$q_{4}$ at~$r = 0,$ and it has a holomorphic fourth root there. The odd analytic coordinate
\begin{math} z = r \left ( 4 \left ( f \left ( r, 0, 0 \right ) - S_{*} \right ) / r^{4} \right )^{1 / 4} \end{math} has
derivative~\(q_{4}^{1 / 4}\) at zero. Its inverse~$\chi$ is odd, real on the real axis,
satisfies~\begin{math} \chi'( 0 ) = q_{4}^{-1 / 4} \end{math} and
\begin{equation*}
  f \left ( \chi \left ( z \right ), 0, 0 \right ) = S_{*} + z^{4} / 4.
\end{equation*}

\smallskip\noindent\emph{Step 2: the coordinate at nearby parameters.}
For other parameters we look for a coordinate close to~$\chi.$ Replacing~$z$
by~\(z + p( z )\) with small~$p$ changes~\(z^{4} / 4\) by~\(z^{3} p( z )\) to first order. Such a change
can remove every perturbation divisible by~$ z^{3}, $ but no others. The constant, linear and
quadratic terms must therefore be allowed to vary separately. We solve
\begin{equation}\label{eq:change-of-coordinate}
  f \left(\chi \left(z+p \left(z \right) \right),\rho,\varepsilon \right)=\mathcal{S}+P
    \left(z \right)
\end{equation}
for \begin{math} \left(p,\mathcal S,u,\beta \right) \in \mathcal A \times \mathbb C^3,\end{math}
where~\begin{math} P \end{math} is the quartic in~\eqref{eq:quartic-integral} with coefficients~\begin{math} u,\beta. \end{math}
Here~\(\mathcal A\) is the Banach space of continuous functions
on~\(\left \lvert z \right \rvert \leq r_{ 0 }\) holomorphic in the interior, with the supremum
norm.

We use the implicit function theorem in Banach spaces, and first check that the map is
differentiable. Take~$r_{0}$ so small that
\begin{math} F( w; \rho, \varepsilon ) \coloneqq f( \chi( w ), \rho, \varepsilon ) \end{math} is holomorphic and bounded
by a constant~$M$ on~\(\left \lvert w \right \rvert < 2 r_{0}\) for all small parameters.
For~\(\left \lvert z \right \rvert \leq r_{0}\) Cauchy's estimate on discs of radius
less than~$r_{0}$ gives~\begin{math} \lvert \partial_{w}^{k} F( z ) \rvert / k! \leq M r_{0}^{-k}. \end{math} Hence
\begin{equation*}
  F( z + p( z ); \rho, \varepsilon ) = \sum_{k \geq 0} \frac{\partial_{w}^{k} F( z; \rho, \varepsilon )}{k!}\, p( z )^{k}
\end{equation*}
converges in~$\mathcal{A},$ uniformly for~\(\left \lVert p \right \rVert \leq r_{0} / 2.\) The left hand side
of~\eqref{eq:change-of-coordinate} is thus holomorphic in~\(( p, \varepsilon )\) and smooth
in~$\rho$ with values in~$\mathcal{A}.$ The right hand side is affine
in~\(( \mathcal{S}, u, \beta ).\) By Step 1 the equation holds at~\(\rho = \varepsilon = 0\)
with~\begin{math} ( p, \mathcal{S}, u, \beta ) = ( 0, S_{*}, 0, 0 ). \end{math}

The derivative of the difference of the two sides with respect to the unknowns at this point is
\begin{equation*}
  \left ( \dot{p}, \dot{\mathcal{S}}, \dot{u}, \dot{\beta} \right ) \longmapsto z^{3} \dot{p} -
    \dot{\mathcal{S}} - \dot{u}\,z^{2} / 2 + \mathrm{i} \dot{\beta}\,z .
\end{equation*}
It is an isomorphism from~\(\mathcal{A} \times \mathbb{C}^{3}\) onto~$\mathcal{A}.$ To see this,
prescribe~$g \in \mathcal{A}.$ Comparing the Taylor coefficients of degree zero, one and two
forces
\begin{equation*}
  -\dot{\mathcal{S}} = g \left ( 0 \right ), \qquad \mathrm{i} \dot{\beta} = g' \left ( 0 \right ),
  \qquad - \dot{u} = g'' \left ( 0 \right ),
\end{equation*}
and these numbers are bounded by~$C \lVert g \rVert$ by Cauchy's estimate. What remains is
\begin{math} g_{3}( z ) \coloneqq g( z ) - g( 0 ) - g'( 0 ) z - g''( 0 ) z^{2} / 2, \end{math} which vanishes at zero to order at least three.
Thus~\(\dot{p} = g_{3} / z^{3}\) is holomorphic in the open disc and continuous up to its boundary, and
this is the only choice. By the maximum principle
\begin{equation*}
  \left \lVert g_{3} / z^{3} \right \rVert = \max_{\lvert z \rvert = r_{0}} \lvert g_{3}( z ) \rvert / r_{0}^{3}
 \leq r_{0}^{-3} \left \lVert g_{3} \right \rVert \leq C \lVert g \rVert .
\end{equation*}
The inverse is therefore bounded. The implicit function theorem gives a unique
small solution~\begin{math} ( p, \mathcal{S} - S_{*}, u, \beta ) \end{math} of~\eqref{eq:change-of-coordinate}, holomorphic
in~$\varepsilon,$ smooth in~$\rho$ and vanishing at~\(\rho = \varepsilon = 0.\)

The map~\(z \mapsto z + p( z )\) is a change of variable on a smaller disc. Indeed~$\lVert p \rVert$ is
small for small parameters, so~\(\lvert p' \rvert < 1 / 2\) on a smaller disc by Cauchy's estimate.
For~$z, w$ in this smaller disc, integration of~$p'$ along the segment from~$w$ to~$z$ gives
\begin{equation*}
  \left \lvert z + p \left ( z \right ) - w - p \left ( w \right ) \right \rvert \geq \left ( 1 -
    \left \lVert p' \right\rVert_{\infty} \right ) \left \lvert z - w \right \rvert \geq \left \lvert z -
    w \right \rvert / 2.
\end{equation*}
The map is therefore injective with nonvanishing derivative. This justifies
using~\eqref{eq:change-of-coordinate} as a change of variable throughout a fixed neighborhood of
zero. We decrease~$r_{0}$ so that everything holds for~\(\lvert z \rvert \leq 2 r_{0}.\)

\smallskip\noindent\emph{Step 3: symmetries of the coefficients.}
Since~$\chi$ is odd and real, the symmetries of~$f$ give
\begin{equation*}
  F( -w; \rho, \varepsilon ) = F( w; \rho, -\varepsilon ), \qquad
  \overline{F( \bar{w}; \rho, \varepsilon )} = F( w; \rho, -\varepsilon )
  \qquad ( \varepsilon \in \mathbb{R} ).
\end{equation*}
Replace~$z$ by~$-z$ in~\eqref{eq:change-of-coordinate}. By the first symmetry the equation becomes
\begin{equation*}
  F \big( z - p( -z; \rho, \varepsilon ); \rho, -\varepsilon \big )
  = \mathcal{S}( \rho, \varepsilon ) + z^{4} / 4 + u( \rho, \varepsilon ) z^{2} / 2 + \mathrm{i} \beta( \rho, \varepsilon ) z .
\end{equation*}
This is~\eqref{eq:change-of-coordinate} at the field~$-\varepsilon$ with the
unknowns~\begin{math} ( -p( -z ), \mathcal{S}, u, -\beta ). \end{math} By uniqueness of the small solution
\begin{equation*}
  p \left( -z; \rho, -\varepsilon \right) = -p \left( z; \rho, \varepsilon \right), \quad \mathcal{S}, u \text{ even in } \varepsilon, \quad \beta \text{ odd}.
\end{equation*}
Next evaluate~\eqref{eq:change-of-coordinate} at~$-\bar{z}$ for real~$\varepsilon$ and take complex conjugates.
The two symmetries of~$F$ together give~\begin{math} \overline{F( -\bar{w}; \rho, \varepsilon )} = F( w; \rho, \varepsilon ), \end{math} so
\begin{equation*}
  F \big( z - \overline{p( -\bar{z} )}; \rho, \varepsilon \big )
  = \overline{\mathcal{S}} + z^{4} / 4 + \bar{u}\, z^{2} / 2 - \mathrm{i} \bar{\beta} z .
\end{equation*}
By uniqueness again~\(\mathcal{S}, u, \beta\) are real for real parameters,
and~\begin{math} p( z ) = -\overline{p( -\bar{z} )}. \end{math}

\smallskip\noindent\emph{Step 4: the leading coefficients.}
First let~$\varepsilon = 0.$ Then~$\beta = 0$ and~$p$ is odd by Step 3. In particular~\(p( 0 ) = 0,\)
and~\eqref{eq:change-of-coordinate} at~$z = 0$
gives~\begin{math} \mathcal{S} = f( 0, \rho, 0 ) = S_{\rho}. \end{math} The function~\(f( \cdot, \rho, 0 )\) is even, so
its first derivative at zero vanishes. Taking two derivatives of~\eqref{eq:change-of-coordinate} at~$z = 0$ we get
\begin{equation*}
  u = f_{r r} \left ( 0, \rho, 0 \right ) \chi' \left ( 0 \right )^{ 2 } \left ( 1 + p' \left ( 0 \right )
    \right )^{ 2 } = \left ( \rho + \mathcal{O} \left ( \rho^{ 2 } \right ) \right ) q_{ 4 }^{-1 / 2} \left ( 1 + \mathcal{O} \left (
    \rho \right ) \right ).
\end{equation*}
Here we used that~\begin{math} f_{rr}( 0, \rho, 0 ) = \rho + \mathcal{O}( \rho^{2} ). \end{math} Indeed dividing the second
line of~\eqref{eq:section-expansion} by~$r^{2}$ and letting~$r \to 0$ at fixed~$\rho$
gives~\begin{math} f_{rr}( 0, \rho, 0 ) = \rho + o( \lvert \rho \rvert ), \end{math} and this function
is smooth. Also~\(p'( 0 ) = \mathcal{O}( \rho ),\) since~$p$ is smooth in~$\rho$ and vanishes
at~$\rho = 0.$ As~$\mathcal{S}$ and~$u$ are even and analytic in~$\varepsilon,$ a nonzero field changes
them by~\(\mathcal{O}( \varepsilon^{2} ).\) This proves the first two formulas
in~\eqref{eq:normal-form-coefficients}.

The coefficient~$\beta$ is odd in~$\varepsilon,$ so
\begin{math} \beta = \varepsilon ( \partial_{\varepsilon} \beta( \rho, 0 ) + \mathcal{O}( \varepsilon^{2} ) )
= \varepsilon ( \partial_{\varepsilon} \beta( 0, 0 ) + \mathcal{O}( \lvert \rho \rvert + \varepsilon^{2} ) ). \end{math} To
find~\(\partial_{\varepsilon} \beta( 0, 0 ),\) differentiate~\eqref{eq:change-of-coordinate}
in~$\varepsilon$ at~\(\rho = \varepsilon = 0.\) Since~\begin{math} \partial_{w} F( z; 0, 0 ) = z^{3}, \end{math}
\begin{equation*}
  f_{\varepsilon}( \chi( z ), 0, 0 ) + z^{3} \partial_{\varepsilon} p( z )
  = \partial_{\varepsilon} \mathcal{S} + \partial_{\varepsilon} u\, z^{2} / 2 - \mathrm{i} \partial_{\varepsilon} \beta\, z .
\end{equation*}
We compare the terms linear in~$z.$ The variation of~$p$ contributes only from degree three on.
By the first line of~\eqref{eq:section-expansion},
\begin{math} f_{\varepsilon}( r, 0, 0 ) = \mathrm{i} \Theta( X_{0}( r ) ) = -\mathrm{i} M_{*} r + o( r ), \end{math} and~\begin{math} \chi( z ) = q_{4}^{-1 / 4} z + \mathcal{O}( z^{3} ). \end{math}
Hence \begin{math} -\mathrm {i} \partial_{\varepsilon} \beta = -\mathrm {i} M_{*} q_{4}^{-1 / 4}, \end{math}
proving~\eqref{eq:normal-form-coefficients}.

\smallskip\noindent\emph{Step 5: separation of the nondegenerate directions.}
By~\eqref{eq:two-level-reduction} the signed gap is~\(-2 \operatorname{Re} w_{1}\) up to
\begin{math} \mathcal{O}( \mathrm{e}^{-( S_{*} + c ) / h} ), \end{math} and by~\eqref{eq:analytic-current} the interaction
coefficient~$w_{1}$ equals, up to an error of the same form,
\begin{equation}\label{eq:p6-current}
  h^{1 - n / 2} \int_{\Sigma} \chi_{\Sigma}\, a_{\Sigma}\, \mathrm{e}^{-\phi / h}\,\mathrm{d} \sigma,
\end{equation}
where~$a_{\Sigma}$ is an analytic symbol. As stated after the proof of Theorem~\ref{cor:spectral-tunneling},
this holds also at the degenerate path. For fixed~$r$ the point~$Y$ is a nondegenerate
critical point of~\(y \mapsto \phi( r, y ).\) Taylor's formula at~$Y$ with integral remainder gives
\begin{equation*}
  \phi( r, y ) = f( r ) + \tfrac{1}{2} ( y' )^{2}, \qquad
  y' = \Big( 2 \int_{0}^{1} ( 1 - t )\, \partial_{y}^{2} \phi \big( r, Y + t ( y - Y ) \big )\,\mathrm{d} t \Big )^{1 / 2} ( y - Y ) .
\end{equation*}
The square root is the one with spectrum in the right half-plane. This is the change of variable used
for the analytic stationary phase formula~\eqref{eq:analytic-stationary-phase}. Combined with
Step 2, the coordinates~\(( z, y' )\) satisfy
\[
  \phi=\mathcal S+P \left(z \right)+\left(y' \right)^2/2 .
\]

At the reference parameter~\(\rho = \varepsilon = 0\) all functions are real on real points,
and~$\phi=S_*+z^4/4+(y')^2/2.$ Let~\(N_{0} \subset \Sigma\) be the real neighborhood
of~$x_{*}$ mapped by~$(z,y')$ at the reference parameter onto the product
\[
  \Pi \coloneqq \left[-r_0,r_0 \right] \times \left\{\left\lvert y' \right\rvert \le r_0 \right\} .
\]
We choose the support of the cutoff and~$r_{0}$ so that~$\chi_{\Sigma}=1$ on~\(N_{0}.\)
On the rest of the support of~$\chi_{\Sigma}$ we have~$\phi \geq S_{*}+2c$ at the reference parameter.
By continuity~\(\operatorname{Re} \phi \geq S_{*} + c\) there for nearby parameters, and this part of the integral
is absorbed in the error. We are left with the integral over~$N_0.$

For nearby parameters the coordinates are complex. They map~\(N_0\) onto a surface~$\Pi'$
in~\(\mathbb{C}^{n - 1}\) that is a small perturbation of~$\Pi.$ The integrand is a
holomorphic function times~$\mathrm d z \wedge \mathrm d y',$ hence a closed form. By Stokes' theorem the
integrals over~$\Pi'$ and~$\Pi$ differ by the integral over the surface swept out by the boundary when
we interpolate linearly between the two parametrizations. On the boundary of~$\Pi$ the function
\(z^4/4+\left\lvert y' \right\rvert^2/2\) is strictly positive. By continuity
\(\operatorname{Re}(\mathcal S+P(z)+(y')^2/2) \ge S_*+c\) on the swept surface, for some~\begin{math} c > 0 \end{math} and all nearby
parameters. We may therefore replace~\(\Pi'\) by~$ \Pi $ with an error of the admitted size.

\smallskip\noindent\emph{Step 6: the amplitude.}
On~\(\Pi\) we integrate first in the~$n-2$ variables~$y',$ with phase~\(( y' )^{2} / 2\) and
with~$z$ as a parameter. By~\eqref{eq:analytic-stationary-phase} the result is~\begin{math} ( 2 \pi h )^{( n - 2 ) / 2} \end{math}
times an analytic symbol, up to a relative error~\begin{math} \mathcal{O}\lparen \mathrm{e}^{-c / h} \rparen . \end{math} The
power~\begin{math} h^{\lparen n - 2 \rparen / 2} \end{math} cancels the factor~\begin{math} h^{1-n/2} \end{math} in~\eqref{eq:p6-current}. Multiplication
by~\begin{math} -2 \end{math} and taking the real part gives
\begin{equation*} 
  \Delta_{h}^{\mathrm{sgn}} = \operatorname{Re} \Big( \mathrm{e}^{-\mathcal{S} / h} \int_{-r_{0}}^{r_{0}} \mathrm{e}^{-P( z ) / h} a( z )\,\mathrm{d} z \Big )
  + \mathcal{O} \big( \mathrm{e}^{-( S_{*} + c ) / h} \big )
 \end{equation*}
with an analytic symbol~$ a. $ To see the symmetry of~$a,$ recall that~\(\mathcal{S}, u, \beta\) are
real, so~\begin{math} P \left ( -\bar{z} \right ) = \overline{P \left ( z \right )}. \end{math} For real~$z,$
conjugating the integral and substituting~\begin{math} z \rightarrow - z \end{math} gives the same integral
with~$\overline{a\lparen -\bar{z} \rparen }$ in place of~\(a( z ).\) Hence the real part is obtained on replacing~$a( z )$
by the average of~\begin{math} a\lparen z\rparen \end{math} and~\begin{math} \overline{a \left ( -\bar{z} \right )}. \end{math} This average is again an
analytic symbol, and it has the symmetry stated in the lemma. We call it~$a$ from now on.

It remains to compute~$a_{0}\lparen 0, 0, 0 \rparen .$ The factors at the reference point are the following.
\begin{enumerate}
\item By the formula for the leading amplitude after~\eqref{eq:analytic-current}, $a_\Sigma$ is the
product of the two normalized zero-field amplitudes and the normal
derivative~\begin{math} \partial_{\nu}( d_{+} - d_{-} ) = -2 \left \lvert v \left ( 0 \right ) \right \rvert. \end{math} The
factor~\begin{math} -2 \end{math} in~\eqref{eq:two-level-reduction} turns the latter into~\(4 \lvert v( 0 ) \rvert.\)
\item The surface measure is~\begin{math} \mathrm{d} \sigma = \mleft \lvert e \mright \rvert\,\mathrm{d} r\,\mathrm{d} y. \end{math}
\item The change from~$r$ to~\begin{math} z \end{math} gives~\begin{math} \chi'( 0 ) = q_{4}^{-1 / 4}. \end{math}
\item The Gaussian gives~\begin{math} \left ( 2 \pi \right )^{\left ( n - 2 \right ) / 2} / \sqrt{\det B_{*}}. \end{math}
\end{enumerate}
Their product is the limit\nobreakspace \(K\) of the prefactor in\nobreakspace \eqref{eq:quartic-prefactor}, which is positive.

\smallskip \noindent \emph{Step 7: size of the error and its derivatives.}
Before the factor $\exp \left(-\tfrac{\mathcal S}{h} \right)$ is extracted, the error is
\(\mathcal O \left(\exp \left(-\tfrac{S_*+c}{h} \right) \right).\) As~$\mathcal S \to S_*$ when the
parameters tend to zero, extraction leaves~$\mathcal O(\mathrm e^{-c/(2h)}).$ This
is\nobreakspace \eqref{eq:quartic-integral} after renaming~$c.$

We shall also differentiate in~$\varepsilon$ and in~$1/h.$ The truncation index of the
symbol~$a$ jumps with~$h,$ so we first replace~$a$ by the function~\eqref{eq:analytic-symbol},
which is holomorphic in~$h$ and differs from~$a$ by\nobreakspace $\mathcal O(\mathrm e^{-c/h}).$ On the real interval
$\operatorname{Re} \left(\mathcal S+P \right) \ge S_* - o \left(1 \right)$ as the
parameters tend to zero, so the replacement changes the integral only by an error of the admitted size. Now
let~\(R_h\) be the difference between~$\Delta_h^{\mathrm{sgn}}$ and the explicit integral. We
have\nobreakspace $R_h=\mathcal O(\mathrm e^{-(S_*+c)/h}).$ Any fixed derivative of~$R_{h}$ is bounded by a power of~$ 1 / h. $ For the
eigenvalues this is Lemma~\ref{lem:parity-eigenvalues}, and for the explicit integral one differentiates
under the integral sign. The interpolation inequality\nobreakspace \eqref{eq:interpolation} then
gives\nobreakspace \begin{math} \partial^{j} R_{h} = \mathcal O( \mathrm e^{-( S_{*} + c_{j} ) / h} ) \end{math} with\nobreakspace $c_j > 0$ for each fixed~$j.$ Hence the error
in~\eqref{eq:quartic-integral} stays exponentially small after any fixed number of derivatives
in\nobreakspace $ \varepsilon $ or\nobreakspace $ 1 / h. $
\end{proof}

\smallskip \noindent\emph{The saddle point method.}
The integral\nobreakspace \eqref{eq:quartic-integral} has a complex phase, and its size cannot be read off
on the real axis. There the modulus of the integrand is largest where\nobreakspace \begin{math} \operatorname {Re} P \end{math} is
smallest, but the factor\nobreakspace \begin{math} \mathrm {e}^{-\mathrm {i} \operatorname {Im} P / h} \end{math} oscillates rapidly and the
contributions cancel. The remedy is to deform the path of integration in the complex plane, which
does not change the integral of a holomorphic function. One looks for a path on which the minimum
of\nobreakspace \begin{math} \operatorname{Re} P \end{math} is attained only at points where also\nobreakspace \begin{math} \operatorname {Im} P \end{math} is
stationary. Such points are zeros of\nobreakspace \begin{math} P', \end{math} called saddles. Near them there is no cancellation, and the
integral is given by Gaussian integration. A saddle contributes to the asymptotics only if such a path
passes through it at the minimal height of\nobreakspace \begin{math} \operatorname {Re} P. \end{math} The other zeros of~\begin{math} P' \end{math} play no role,
whatever the value of\nobreakspace $\operatorname{Re} P$ there. To decide which saddles contribute one therefore has to exhibit the path. We shall do this
several times and record the evaluation of the resulting integrals once.
\begin{lemma}\label{lem:p6-saddle}
Let\nobreakspace $ \Gamma $ be a compact oriented piecewise\nobreakspace $C^2$ path in\nobreakspace $\mathbb C,$ let~$ P $ be holomorphic
near~\(\Gamma,\) and let~$a(z,\eta)=a_0(z)+a_1(z)/\eta+\mathcal O(\eta^{-2})$ be holomorphic in~$z$ near~$ \Gamma $ with a uniform
error as~$\eta \to \infty.$ Suppose that there are finitely many points~$z_j$ in~$\Gamma,$ none of
them an endpoint or a corner, such that~$P'(z_j)=0,$ that for a parametrization~$\gamma$ of~\(\Gamma\)
with~$\gamma(\sigma_j)=z_j,$ $\gamma'(\sigma_j) \ne 0$ the second derivative of~$\operatorname{Re} P(\gamma(\sigma))$ at\nobreakspace $\sigma_j$ is
positive, and that~$\operatorname{Re} P > \min_i \operatorname{Re} P(z_i)$ on~$\Gamma$ away from the points~\(z_{j}.\) Then for
some~$c > 0$
\begin{equation}\label{eq:p6-saddle}
  \int_{\Gamma} a\, \mathrm{e}^{-\eta P}\,\mathrm{d} z = \sqrt{\frac{2 \pi}{\eta}} \sum_{j} \mathrm{e}^{-\eta P( z_{j} )}
  \Big( \frac{a_{0}( z_{j} )}{\sqrt{P''( z_{j} )}} + \frac{b_{j}}{\eta} + \mathcal{O}( \eta^{-2} ) \Big )
  + \mathcal{O} \big( \mathrm{e}^{-\eta ( \min_{i} \operatorname{Re} P( z_{i} ) + c )} \big ).
\end{equation}
The root is the one with~\begin{math} \operatorname{Re} ( \sqrt{P''( z_{j} )}\, \gamma'( \sigma_{j} ) ) > 0. \end{math} The constants are uniform when~\begin{math} P, a, \gamma \end{math} and the
points~$z_{j}$ depend continuously on a parameter in a compact set and the hypotheses hold for each
value. If~\begin{math} a \end{math} is holomorphic in\nobreakspace \begin{math} \eta \end{math} with the same expansion in a sector about
the positive axis, the formula holds in a smaller sector, and it may be differentiated in\nobreakspace \begin{math} \eta. \end{math}
\end{lemma}
\begin{proof}
Outside small discs about the points\nobreakspace \begin{math} z_{ j } \end{math} the hypothesis and compactness
give\nobreakspace \begin{math} \operatorname{Re} P \geq \min_{i} \operatorname{Re} P\lparen z_{i}\rparen + c. \end{math} This part is contained in the last error. Consider one point\nobreakspace \begin{math} z_{j}. \end{math} As\nobreakspace \begin{math} P'\lparen z_{j}\rparen = 0, \end{math}
the function\nobreakspace \begin{math} v\lparen z\rparen = \sqrt{2 \lparen P\lparen z\rparen - P\lparen z_{j}\rparen \rparen }, \end{math} with derivative\nobreakspace \begin{math} \sqrt{P''\lparen z_{j}\rparen } \end{math} at\nobreakspace \begin{math} z_{j}, \end{math} is a
holomorphic coordinate near\nobreakspace \begin{math} z_{j}, \end{math} and\nobreakspace \begin{math} P = P\lparen z_{j}\rparen + v^{2} / 2. \end{math}
The second derivative of\nobreakspace \begin{math} \operatorname{Re} P \end{math} along~\begin{math} \Gamma \end{math} at\nobreakspace \begin{math} z_{j} \end{math} is\nobreakspace \begin{math} \operatorname{Re} \lparen P''\lparen z_{j}\rparen \gamma'\lparen \sigma_{j}\rparen ^{2}\rparen . \end{math} Since it is
positive, the tangent of the image curve in the~\begin{math} v \end{math} plane makes an angle less than~\begin{math} \pi/4 \end{math} with the
positive axis, for the stated choice of the root. In a small disc the image curve therefore lies in the double sector
\begin{math} \lvert \arg(\pm v) \rvert < \pi/4-c', \end{math} where~\begin{math} \operatorname {Re} v^{2} \geq c'' \lvert v \rvert^{2}. \end{math}
We deform it to a real interval~\begin{math} [-r, r], \end{math} joining the ends inside the sector by arcs, on
which~\begin{math} \operatorname {Re} v^{2} \geq c'' r^{2}. \end{math} The arcs contribute an error~\begin{math} \mathcal O(\mathrm e^{-\eta (\operatorname {Re} P(z_j)+c)}). \end{math} On the interval the integral is
\begin{equation*}
  \mathrm{e}^{-\eta P( z_{j} )} \int_{-r}^{r} \mathrm{e}^{-\eta v^{2} / 2} G( v, \eta )\,\mathrm{d} v, \qquad
  G( v, \eta ) = a( z( v ), \eta )\, z'( v ) .
\end{equation*}
Expand the two coefficients of~\begin{math} G = G_{0} + G_{1} / \eta + \mathcal{O}( \eta^{-2} ) \end{math} in Taylor series at~\begin{math} v = 0, \end{math}
to degree three for\nobreakspace \begin{math} G_{0} \end{math} and to degree one for~\begin{math} G_{1}. \end{math}
Odd powers integrate to zero. Extending the remaining Gaussian integrals to\nobreakspace \begin{math} \mathbb{R} \end{math} costs an exponentially small error, and
\begin{math} \int v^{2} \mathrm{e}^{-\eta v^{2} / 2}\,\mathrm{d} v = \sqrt{2 \pi / \eta}\, / \eta, \end{math}
\begin{math} \int v^{4} \mathrm{e}^{-\eta v^{2} / 2}\,\mathrm{d} v = 3 \sqrt{2 \pi / \eta}\, / \eta^{2}. \end{math} The leading
coefficient is~\begin{math} G_{0}( 0 ) = a_{0}( z_{j} ) / \sqrt{P''( z_{j} )}. \end{math} This proves~\eqref{eq:p6-saddle}. All
choices can be made uniformly under small changes of~\(P, a, \gamma, z_{j},\) and compactness gives the uniformity.

For complex~$\eta$ with~$\lvert \arg \eta \rvert$ small the same proof applies.
On the interval~\begin{math} \lvert \mathrm{e}^{-\eta v^{2} / 2} \rvert = \mathrm{e}^{-\operatorname{Re} \eta\, v^{2} / 2}, \end{math}
and on the remaining parts~\begin{math} \operatorname{Re} ( \eta ( P - P( z_{j} ) ) ) \geq \operatorname{Re} \eta\, \operatorname{Re} ( P - P( z_{j} ) ) - C \lvert \operatorname{Im} \eta \rvert \end{math}
is still at least~\(c \lvert \eta \rvert / 2\) wherever we used the bound~\begin{math} \operatorname{Re} ( P - P( z_{j} ) ) \geq c. \end{math} The error terms are holomorphic in~$\eta.$ Cauchy's
estimate on the disc of radius one about~$\eta$ bounds their derivatives by the same powers
of~$1 / \eta.$
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transition} for~$m = 2$]
We evaluate the integral~\eqref{eq:quartic-integral} by moving the path of integration to a
horizontal line. For the quartic polynomial~$P$ a horizontal line suffices, and its height can
be computed explicitly. Step 1 records the phase on such a line. Step 2 defines the critical
field, as the field at which two saddles on the imaginary axis merge. Steps 3 and 4 treat fixed
fields below and above it. Step 5 locates the late crossings at a fixed field. At the critical
field the two merging saddles are described by the Airy function. Steps 6--8 carry this out
uniformly in small~$\rho$ and at the same time locate the first crossings when the field increases at
fixed~\(h.\) By evenness of the signed gap we take~$ \varepsilon \geq 0, $ so~$\beta \ge 0$
by~\eqref{eq:normal-form-coefficients}.

\smallskip\noindent\emph{Step 1: the phase on a horizontal line.}
Expanding~\((x+\mathrm i s)^4\) and~$(x+\mathrm i s)^2$ for real~\(x,s\) and collecting powers of~\begin{math} x \end{math} we have
\begin{equation}\label{eq:shifted-contour}
  P \left ( x + \mathrm{i} s \right ) = P \left ( \mathrm{i} s \right ) + x^{4} / 4 + \left ( u - 3 s^{2}
    \right ) x^{2} / 2 + \mathrm{i} \left ( s x^{3} - \left ( \beta - u s + s^{3} \right ) x \right ).
\end{equation}
Moreover~\begin{math} P( \mathrm{i} s ) = s^{4} / 4 - u s^{2} / 2 + \beta s \end{math} is real. We replace~\([-r_{0}, r_{0}]\)
in~\eqref{eq:quartic-integral} by the vertical segment from~$-r_{0}$ to~\(-r_{0} + \mathrm{i} s,\) the horizontal segment
to~\(r_{0} + \mathrm{i} s\) and the vertical segment down to~$r_{0}.$ The integrand is holomorphic, so the
integral does not change. For small~\(u, \beta, s\) we have~\(\operatorname{Re} P \geq r_{0}^{4} / 8\) on both
vertical sides. The critical values that occur below tend to zero with~$\rho, \varepsilon.$ For small parameters
their real parts are therefore less than~\(r_{0}^{4} / 16\) and less than half the constant~$c$ in the error
of~\eqref{eq:quartic-integral}. The vertical sides and this error are then exponentially smaller than the
contributions of the saddles, and we have to study the horizontal segment only.

\smallskip\noindent\emph{Step 2: the critical field.}
The saddles are the zeros of~\begin{math} P'( z ) = z^{3} + u z - \mathrm{i} \beta. \end{math} A saddle~$\mathrm{i} s$ on the
imaginary axis satisfies
\begin{math} P' \left ( \mathrm{i} s \right ) = \mathrm{i} \left ( u s - s^{3} - \beta \right ) = 0. \end{math}
For~$s \geq 0,$ the maximum of~\(u s - s^{3}\) is~\begin{math} 2 \left ( u / 3 \right )^{3 / 2} \end{math}
at~\(s = \sqrt{u / 3}\) if~$u > 0,$ and zero if~$u \leq 0.$ Thus a saddle with~$s \geq 0$ exists
exactly when~$\beta$ does not exceed this maximum. The sign to consider
for~$\varepsilon \geq 0$ is that of
\begin{equation*}
  D \left ( \rho, \varepsilon \right ) \coloneqq \beta - 2 \left ( u_{+} / 3 \right )^{3 / 2}, \qquad
    u_{+} = \max \left ( u, 0 \right ).
\end{equation*}
The function~\(x_{+}^{3 / 2}\) is~$C^{1}$ with derivative~\(\tfrac{3}{2} x_{+}^{1 / 2},\) which vanishes at zero. As~\(u( 0, 0 ) = 0,\) the
expansion~\eqref{eq:normal-form-coefficients} of~$\beta$ gives
\begin{math} \partial_{\varepsilon} D \left ( 0, 0 \right ) = \partial_{\varepsilon} \beta( 0, 0 ) = M_{*} q_{4}^{-1 / 4} > 0. \end{math} By continuity~$\partial_{\varepsilon} D$ is
positive for all small~$\rho, \varepsilon,$ so~$D$ is strictly increasing in~$\varepsilon.$

If~$\rho \leq 0,$ then~\(u( \rho, 0 ) \leq 0\) and~\(\beta( \rho, 0 ) = 0,\) hence
\(D \left ( \rho, 0 \right ) = 0,\) and~$D$ is positive for all small positive fields.
Let~$\rho > 0.$ Then~\(u( \rho, 0 ) > 0\) and \(D \left ( \rho, 0 \right ) < 0.\)
Put~\(\varepsilon = \rho^{3 / 2} t.\) By~\eqref{eq:normal-form-coefficients} we
have~\begin{math} \beta = \rho^{3 / 2} t ( M_{*} q_{4}^{-1 / 4} + \mathcal{O}( \rho ) ) \end{math}
and~\begin{math} u = \rho q_{4}^{-1 / 2} ( 1 + \mathcal{O}( \rho ) ), \end{math} so locally uniformly in~$t$
\begin{equation*}
  \rho^{-3 / 2} D \left ( \rho, \rho^{3 / 2} t \right ) = M_{*} q_{4}^{-1 / 4} t - 2 / \left ( 3
    \sqrt{3}\,q_{4}^{3 / 4} \right ) + \mathcal{O} \left ( \rho \right ).
\end{equation*}
The right hand side changes sign near~\begin{math} t = 2 / ( 3 \sqrt3\, M_{*} q_{4}^{1 / 2} ), \end{math} at a distance~\(\mathcal{O}( \rho ).\)
Since~$D$ is increasing in~$\varepsilon,$ it has a unique small positive
zero~\(\varepsilon_{c} \left ( \rho \right ),\) and
\begin{equation*}
  \varepsilon_{c}( \rho ) = \rho^{3 / 2} \Big( \frac{2}{3 \sqrt3\, M_{*} \sqrt{q_{4}}} + \mathcal{O}( \rho ) \Big ).
\end{equation*}
This is~\eqref{threshold}, because~\begin{math} \varepsilon_{\rho} = \rho^{3 / 2} / ( M_{*} \sqrt{q_{4}} ), \end{math}
\(a_{\rho}^{2} = \rho / q_{4}\) and~\begin{math} \kappa_{2} = b_{2} - b_{2}^{3} = 2 / ( 3 \sqrt3 ) \end{math} with~\(b_{2} = 3^{-1 / 2}\) for~$p = 4.$ The equation~$D = 0$
for the critical field contains no~$h.$ We have~$D < 0$ for~\(0 \leq \varepsilon < \varepsilon_{c}( \rho )\) and~$D > 0$ for small~\(\varepsilon > \varepsilon_{c}( \rho ).\)

\smallskip\noindent\emph{Step 3: fixed fields below the critical field.}
Fix~$\rho, \varepsilon$ as~$h \to 0.$ We look for a horizontal line on
which the minima of the real part of~$P$ are also stationary points of its imaginary part. By~\eqref{eq:shifted-contour}, completing the square
in~$x^{2}$ gives
\begin{equation*}
  \operatorname{Re} \left ( P \left ( x + \mathrm{i} s \right ) - P \left ( \mathrm{i} s \right ) \right )
    = \tfrac{1}{4} \big( \left ( x^{2} + u - 3 s^{2} \right )^{2} - \left ( u - 3 s^{2} \right )^{2}
    \big ).
\end{equation*}
The variable here is~\(x^{2} \geq 0.\) The minimum is attained at~\begin{math} x^{2} = \left ( 3 s^{2} - u \right )_{+}. \end{math} So
there is one minimum, at~$x = 0,$ if~\(3 s^{2} \leq u,\) and there are two if~\(3 s^{2} > u.\) We still
have to choose~$s$ so that the imaginary part is stationary at the same points.

If~$D < 0,$ then~$u > 0,$ and~\(u s - s^{3}\) increases strictly from
zero to~\begin{math} 2 \left ( u / 3 \right )^{3 / 2} > \beta \end{math} on~\(\left [ 0, \sqrt{u / 3} \right ].\) Let~$s$ be the
unique root of~\(u s - s^{3} = \beta\) in this interval. It is smaller than~$\sqrt{u / 3}.$ Then \(P' \left ( \mathrm {i} s \right ) = 0\)
and~\begin{math} P'' \left ( \mathrm i s \right ) = u - 3 s^{2} > 0. \end{math} The linear term in~\eqref{eq:shifted-contour} vanishes, and
\(\operatorname{Re} (P(x+\mathrm i s) - P(\mathrm i s))=x^4/4+(u-3 s^2) x^2/2\) has
its sole minimum at~\(x = 0.\) Thus only the saddle~\(\mathrm i s\) contributes. The equation~\begin{math} P'=0 \end{math} has a
second root~$\mathrm i s'$ with~\begin{math} s' > \sqrt{u/3} \end{math} and a third one on the negative imaginary axis. The path does not pass
through them, and they do not enter. At~\begin{math} \mathrm i s' \end{math} we have~$P'' < 0,$ so a horizontal line
through~$\mathrm{i} s'$ would meet a maximum of~$\operatorname{Re} P$ there. Lemma~\ref{lem:p6-saddle} with~\(\eta = 1 / h\) gives
the first line in Theorem~\ref{thm:transition} with
\begin{equation*}
  T = \mathcal{S} + P \left ( \mathrm{i} s \right ), \qquad
  C = \sqrt{2 \pi}\,a_{0} \left ( \mathrm{i} s \right ) / \sqrt{u - 3 s^{2}} .
\end{equation*}
The symmetry~\(a( -\bar{z} ) = \overline{a( z )}\) at~\(z = \mathrm{i} s = -\bar{z}\) shows that~\(a_{0} \left ( \mathrm{i} s \right )\) is real. For
small parameters it is close to~$K > 0.$ Hence~$C > 0,$ the signed gap is positive for small~$h,$ and the ground state is even.

\smallskip\noindent\emph{Step 4: fixed fields above the critical field.}
For~$D > 0$ there is no saddle~$\mathrm{i} s$ with~$s \geq 0.$ We take~\(s > \sqrt{u_{+} / 3}.\) The real part in~\eqref{eq:shifted-contour} has
minima at~\(x = \pm x_{0},\) \begin{math} x_{0} = \sqrt{3 s^{2} - u}. \end{math} The derivative of the imaginary part at these
points is~\begin{math} 3 s x_{0}^{2} - ( \beta - u s + s^{3} ). \end{math} It vanishes if \begin{math} \beta - u s + s^{3} = 3 s x_{0}^{2} = 9 s^{3} - 3 u s, \end{math} i.e., if
\begin{equation*}
  \beta = 8 s^{3} - 2 u s .
\end{equation*}
The right hand side has derivative~\(24 s^{2} - 2 u > 0\) for~\(s > \sqrt{u_{+} / 3}.\) It increases from its
value~\begin{math} 2 \left ( u_{+} / 3 \right )^{3 / 2} \end{math} at~\(s = \sqrt{u_{+} / 3}\) to infinity. As~$D > 0,$ there is a
unique such~$s.$ It is positive, and it tends to zero with the parameters. Put~\(z_ \pm = \pm x_{0} + \mathrm{i} s\). The derivative of~$P$ along the line is~$P',$ and its
real and imaginary parts vanish at~$z_ \pm .$ So~$z_ \pm$ are saddles. Substituting
\begin{math} u - 3s^{2}=-x_{0}^{2} \end{math} and~\begin{math} \beta - us + s^{3} = 3sx_{0}^{2} \end{math} in~\eqref{eq:shifted-contour} gives
\begin{equation*}
 P( x + \mathrm{i} s ) - P( \mathrm{i} s )
 =\tfrac{1}{4}( x^{2} - x_{0}^{2} )^{2} - \tfrac{1}{4} x_{0}^{4} + \mathrm{i} s x( x^{2} - 3x_{0}^{2} ).
\end{equation*}
Thus the real parts at~\(z_ \pm\) are equal, and the imaginary parts are~\begin{math} \mp2s x_{0}^{3} \end{math}. Also
\begin{math} P''(z_ \pm)=3 z_ \pm ^2+u=2 x_0^2 \pm 6 \mathrm i s x_0, \end{math} so~$\operatorname {Re}P''( z_ \pm ) = 2x_{0}^{2}>0$. On the line the minimum of the real part is attained only
at~\begin{math} z_ \pm, \end{math} and both minima are nondegenerate. Exactly these two saddles contribute. The third zero of~$P'$ is~$-2 \mathrm{i} s,$ as the three zeros add
up to zero. It lies below the real axis and is not met by the path. Lemma~\ref{lem:p6-saddle} gives two terms with common exponential rate~$T,$ where
\begin{equation*}
  T = \mathcal{S} + P \left ( \mathrm{i} s \right ) - x_{0}^{4} / 4, \quad \Omega=-\operatorname{Im}
    P \left ( z_{+}\right ) = 2 s x_{0}^{3}, \quad B = \frac{\sqrt{2 \pi}\,a_{0} \left ( z_{+}
    \right )}{\sqrt{3 z_{+}^{2} + u}},
\end{equation*}
and the root has positive real part. Since~\(z_{-} = -\overline{z_{+}},\) the symmetries of~$P$ and~$a$ show that the
contribution of~$z_{-}$ is the complex conjugate of that of~$z_{+}.$ The two leading
terms after division by~\(\sqrt{h}\,\mathrm{e}^{-T / h}\) add to
\begin{equation*}
  B \mathrm {e}^{\mathrm {i} \Omega / h} + \overline {B} \mathrm {e}^{-\mathrm {i} \Omega / h} = 2
    \left \lvert B \right \rvert \cos \left ( \Omega / h + \arg B \right ).
\end{equation*}
Thus~\(C = 2 \left \lvert B \right \rvert\) and $\theta = \arg B,$ with~$\Omega > 0$ since~\(s, x_{0} > 0,\) and~$B \neq 0$ since~\(a_{0}( z_{+} )\)
is close to~$K.$ This is the second line in Theorem~\ref{thm:transition}. It holds for all small fields with~$D > 0.$
For~$\rho > 0$ these are all small fields above~\(\varepsilon_{c}( \rho ),\) without exception, and for~$\rho \leq 0$ all small positive
fields. As~$h \to 0$ the cosine takes both values~$\pm 1$ infinitely often, so the parity of the
ground state changes infinitely often.

Both values of~$T$ are positive by continuity from~\(S_{*} > 0.\) It remains to consider~$\rho \leq 0$ at zero field.
For~$\varepsilon = 0$ and~$u < 0$ we stay on the real axis, where~\begin{math} P = z^{4} / 4 + u z^{2} / 2 \end{math} is real. Its
two minima~$\pm \sqrt{-u}$ give conjugate contributions with~$\Omega = 0$ and~\(P'' = -2 u > 0.\) Both have positive real part, as~$a_{0}$
is close to~$K,$ and this is the first formula of the theorem. The case~\(\rho = \varepsilon = 0\)
follows from~\eqref{law}, since~\(F_{0}( 0 ) > 0.\)

\smallskip\noindent\emph{Step 5: spacing of the crossings at a fixed field above~\(\varepsilon_{c}\).}
Fix~\begin{math} \rho,\varepsilon \end{math} with~\(D > 0\) and put~\(\eta=1/h.\) Let~$B_1$ be the second
coefficient in the expansion~\eqref{eq:p6-saddle} at~$z_+,$ including the factor~\begin{math} \sqrt {2 \pi}. \end{math} We claim
\begin{equation}\label{eq:spacing}
  \sqrt{\eta}\,\mathrm e^{T \eta} \Delta_h^{\mathrm{sgn}}=2 \operatorname{Re} \left(
    \mathrm e^{\mathrm i \Omega \eta} \left(B+B_1/\eta \right) \right)+\mathcal O_{C^1_\eta}
    \left(\eta^{-2} \right).
\end{equation}
The subscript means that the error and its~$ \eta $ derivative have this size. To differentiate, we
take for~\(a\) the representative~\eqref{eq:analytic-symbol}. It is holomorphic in~$h$ and has the same expansion
in every sector~\(\lvert \arg h \rvert \leq \pi / 2 - \delta.\) The last assertion of Lemma~\ref{lem:p6-saddle} then
applies to both saddles. It gives an expansion of the form
\begin{math} \mathrm{e}^{\mathrm{i} \Omega \eta} ( B + B_{1} / \eta + r( \eta ) ) \end{math} with~\begin{math} r, r' = \mathcal{O}( \eta^{-2} ) \end{math} and its
conjugate. The exponentially small error in~\eqref{eq:quartic-integral} may be differentiated by
Step 7 in the proof of Lemma~\ref{lem:quartic-normal-form}.

The zeros of the leading term~\(2 \lvert B \rvert \cos( \Omega \eta + \theta )\) are
\begin{math} \eta_{j}^{0} = \left ( \left ( j + 1 / 2 \right ) \pi - \theta \right ) / \Omega. \end{math} We claim that for
large~$j$ the zeros~$\eta_{j}$ of the signed gap are simple, one near each~\(\eta_{j}^{0},\) and that
\begin{equation}\label{eq:p6-root}
  \eta_{j} = \eta_{j}^{0} - \frac{\operatorname{Im} \left ( B_{1} / B \right )}{\Omega \eta_{j}^{0}}+
    \mathcal{O} \left ( j^{-2} \right ).
\end{equation}
Consider the intervals \begin{math} \left \lvert \eta - \eta_{j}^{0} \right \rvert < \pi / \left ( 4 \Omega \right ). \end{math}
Outside all of them \begin{math} \lvert \cos( \Omega \eta + \theta ) \rvert \geq \sin( \pi / 4 ), \end{math} so the leading term is bounded away from
zero. On each of them the derivative of the leading term is at least~\(\sqrt2\, \Omega \lvert B \rvert\) in modulus, and
the values at the two ends have opposite signs. By~\eqref{eq:spacing} the left hand side of~\eqref{eq:spacing} differs from the leading term
by~\begin{math} \mathcal{O}( 1 / \eta ) \end{math} together with its derivative. For large~\begin{math} j \end{math} it therefore has no zero outside the
intervals and exactly one zero in each of them, which is simple. By the mean value theorem
\begin{math} \eta_{ j } - \eta_{ j }^{ 0 } = \mathcal{O} \left ( 1 / j \right ). \end{math} For the next term write
\begin{equation*}
  \begin{aligned}
  2\operatorname{Re}\big(\mathrm e^{\mathrm i\Omega\eta}(B+B_1/\eta)\big)
    &=2\big|B+B_1/\eta\big|\cos\big(\Omega\eta+\theta+\alpha(\eta)\big),\\
  \alpha(\eta)&=\arg\Big(1+\frac{B_1}{B\eta}\Big)
    =\frac{\operatorname{Im}(B_1/B)}{\eta}+\mathcal O(\eta^{-2}).
  \end{aligned}
\end{equation*}
At the zero~\begin{math} \eta_j \end{math} the argument of the cosine equals~$\lparen j+1/2\rparen \pi+\mathcal O\lparen j^{-2}\rparen .$ Replacing~$1/\eta_j$ by~$1 / \eta_{j}^{0}$ changes it
by~$\mathcal{O}\lparen j^{-3}\rparen ,$ and solving for~$\eta_j$ gives~\eqref{eq:p6-root}.
The corrections~$\operatorname{Im}\lparen B_1/B\rparen /\lparen \Omega \eta_j^0\rparen$ for~$j$ and~$j+1$ differ
by~$\mathcal O \left(j^{-2} \right).$ Hence~$\eta_{j + 1} - \eta_{j} = \pi / \Omega + \mathcal{O}( j^{-2} ),$ proving the spacing.

\smallskip\noindent\emph{Step 6: the scale of the Airy function.}
At~$D = 0,$ $ \rho > 0 $ the saddles~$\mathrm i s, \mathrm i s'$ of Step 3 merge at~$\mathrm {i} \sqrt {u / 3},$ and so do the
saddles~$z_ \pm $ of Step 4, as~$x_0=0.$ By~\eqref{eq:change-of-coordinate} the corresponding points on the section, hence also the trajectories,
coalesce. The Airy approximation for two coalescing saddle points goes
back to Chester, Friedman and Ursell~\cite{CFU}, see also~\cite[\S2.4(v)]{DLMF}. For the
oscillatory Pearcey integral near the caustic see Kaminski~\cite{Kaminski}. We now
fix~$h, \rho$ and increase~$\varepsilon$ through~\(\varepsilon_{c} \left ( \rho \right ),\)
looking for the \emph{first} zeros in the field. The estimates are uniform
for~\(0 < \rho \leq \rho_{0},\) $\sqrt{h} \ll \rho,$ where~$\rho_{0}$ is small.

At the height~\(s = \sqrt{u / 3}\) the quadratic term in~\eqref{eq:shifted-contour}
vanishes, and since~\(u s = 3 s^{3}\) the coefficient of the linear term is~\begin{math} \beta - u s + s^{3} = \beta - 2 s^{3} = D. \end{math} To
give the cubic term~\(s x^{3} / h\) the form~\(t^{3} / 3,\) write~$x = b t$ and
set
\begin{equation*}
  s = \sqrt{u / 3}, \quad b = \left ( h / \left ( 3 s \right ) \right )^{1 / 3}, \quad \delta = b /
    \left ( 12 s \right ), \quad \zeta = D / \left ( 3 s h^{2} \right )^{1 / 3}, \qquad A_{0} \left (
    \zeta \right ) = \operatorname{Ai} \left ( -\zeta \right ).
\end{equation*}
From here on~\(s, b, \delta\) have this meaning. The variable~$\zeta$ measures the distance to the critical field.
Since~\(s b^{3} / h = 1 / 3,\) \begin{math} b^{4} / \left ( 4 h \right ) = b / ( 12 s ) = \delta \end{math}
and~\(D b / h = \zeta,\) the formula~\eqref{eq:shifted-contour} becomes
\begin{equation*}
  \frac {P \left ( \mathrm {i} s + b t \right ) - P \left ( \mathrm {i} s \right )}{h} = \delta t^{4} +
    \mathrm {i} \left ( t^{3} / 3 - \zeta t \right ).
\end{equation*}
The linear term on this scale has size~\(\left \lvert D \right \rvert b / h,\) which is of order one
precisely when~\begin{math} \left \lvert D \right \rvert \asymp \left ( 3 s \right )^{1 / 3} h^{2 / 3}. \end{math} This
gives the Airy scale. As~\(s \asymp \sqrt{\rho},\) we have~\begin{math} \delta \asymp ( h / \rho^{2} )^{1 / 3} \to 0, \end{math} so
the quartic term is a small perturbation.

We need to know how~\(s, b, \delta\) vary with~$\zeta.$
Use the subscript~$c$ for evaluation at the critical
field~\(\varepsilon_{c} \left ( \rho \right ).\) Put~\(\tau = \varepsilon / \rho^{3 / 2}.\) As~$u$ is even in~$\varepsilon$ and vanishes at the
origin, \begin{math} u = U_{1}( \rho, \varepsilon^{2} ) = U_{1}( \rho, \rho^{3} \tau^{2} ) \end{math} with~$U_{1}$ smooth and~\(U_{1}( 0, 0 ) = 0.\) This function
of~\(( \rho, \tau )\) vanishes at~$\rho = 0,$ so~$u / \rho$ is smooth in~$\rho, \tau$ for bounded~$\tau.$ As~$\beta$ is odd,
\begin{math} \beta = \varepsilon \beta_{1}( \rho, \varepsilon^{2} ) \end{math} with~$\beta_{1}$ smooth, and~\begin{math} \beta / \rho^{3 / 2} = \tau \beta_{1}( \rho, \rho^{3} \tau^{2} ) \end{math} is
smooth too. At~$\rho = 0$ the two functions equal
\(q_{4}^{-1 / 2}\) and \begin{math} M_{*} q_{4}^{-1 / 4} \tau \end{math} by~\eqref{eq:normal-form-coefficients}. Consequently
\begin{math} D / \rho^{3 / 2} = \beta / \rho^{3 / 2} - 2 ( u / ( 3 \rho ) )^{3 / 2} \end{math} is smooth
in~$\rho, \tau,$ vanishes at~\begin{math} \tau_{c} = \varepsilon_{c} / \rho^{3 / 2}, \end{math} and at~$\rho = 0$ equals~\begin{math} M_{*} q_{4}^{-1 / 4} ( \tau - \tau_{c}( 0 ) ). \end{math} Factoring
out~\(\tau - \tau_{c}\) and using~\(3 s / \sqrt{\rho} = \sqrt{3 u / \rho}\) we get
\begin{equation*}
  \left ( \frac{ h }{ \rho^{ 2 } } \right )^{ 2 / 3 } \zeta = \frac{ D / \rho^{ 3 / 2 } }{ \left ( 3 s / \sqrt{ \rho }
    \right )^{ 1 / 3 } } = \frac{ M_{ * } q_{ 4 }^{ -1 / 4 } }{ \left ( 3 / \sqrt{ q_{ 4 } } \right )^{ 1 / 6 } } \left (
    \tau - \tau_{ c } \right ) \left ( 1 + \mathcal{ O } \left ( \rho \right ) \right )
\end{equation*}
with smooth remainder. By the inverse function theorem~\(\tau - \tau_{c}\) is a smooth function of~\begin{math} ( h / \rho^{2} )^{2 / 3} \zeta \end{math} vanishing at
zero. Consequently on compact~$\zeta$ intervals
\begin{math} \left \lVert \tau - \tau_{ c } \right\rVert_{ C^{ 1 }_{ \zeta } } = \mathcal{ O } \left ( \left ( h / \rho^{ 2 }
\right )^{ 2 / 3 } \right ) = \mathcal{ O } \left ( \delta_{ c }^{ 2 } \right ). \end{math}
Since~$s / \sqrt{\rho}$ is a smooth function of~$\rho, \tau,$ bounded away from zero, and~$b$ is proportional to~\(s^{-1 / 3},\) $\delta$ to~\(s^{-4 / 3}\)
at fixed~$h,$ we obtain
\begin{equation*}
  \partial_{\zeta} \log b = -\tfrac{1}{3} \partial_{\zeta} \log s = \tfrac{1}{4} \partial_{\zeta}
    \log \delta = \mathcal{O} \left ( \delta_{c}^{2} \right ).
\end{equation*}
In particular~\(s, b, \delta\) differ from~\(s_{c}, b_{c}, \delta_{c}\) by relative errors~\(\mathcal{O}( \delta_{c}^{2} )\) on compact~$\zeta$ intervals.

\smallskip\noindent\emph{Step 7: the Airy approximation for bounded~$\zeta$.}
On the real~$t$ axis the modulus of the integrand is~\(\mathrm{e}^{-\delta t^{4}},\) which
gives decay only for~\(\lvert t \rvert \gg \delta^{-1 / 4}.\) To expand the quartic exponential under the integral, we rotate the two
ends so that the cubic exponential decays on each ray. We integrate from left to right on
\begin{math} \Gamma = \mathrm{e}^{\mathrm{i} \varphi} \mathbb{R}_{-} \cup \mathrm{e}^{-\mathrm{i} \varphi} \mathbb{R}_{+}, \end{math}
\(0 < \varphi < \pi / 8,\) writing \(v = \left \lvert t \right \rvert.\) Both rays point below the real axis. On the right
ray~\(t = v \mathrm{e}^{-\mathrm{i} \varphi},\) on the left ray~\(t = -v \mathrm{e}^{\mathrm{i} \varphi},\) and in both cases
\begin{equation}\label{eq:p6-ray-decay}
  \operatorname{Re} \left ( -\mathrm{i} t^{3} / 3 \right ) = -\tfrac{1}{3} v^{3} \sin( 3 \varphi ), \qquad
  \operatorname{Re} t^{4} = v^{4} \cos( 4 \varphi ) \geq 0, \qquad
  \lvert \mathrm{e}^{\mathrm{i} \zeta t} \rvert \leq \mathrm{e}^{\lvert \zeta \rvert v} .
\end{equation}
So on~$\Gamma$ the cubic exponential~\begin{math} \mathrm{e}^{-\mathrm{i}( t^{3} / 3 - \zeta t )} \end{math} is
\begin{math} \mathcal{O} \left ( \mathrm{e}^{-c v^{3} + C v} \right ) \end{math} for bounded~$\zeta.$

We compare the two paths at~\(\lvert t \rvert = r_{0} / b,\) the end of the interval in~\eqref{eq:quartic-integral}. On the
arc~\begin{math} t = ( r_{0} / b ) \mathrm{e}^{-\mathrm{i} \theta}, \end{math} \(0 \leq \theta \leq \varphi,\) the real part of the exponent
\begin{math} \delta t^{4} + \mathrm{i}( t^{3} / 3 - \zeta t ) \end{math} is at least
\begin{equation*}
  \delta ( r_{0} / b )^{4} \cos( 4 \varphi ) - \lvert \zeta \rvert r_{0} / b = \frac{r_{0}^{4} \cos( 4 \varphi )}{4 h} - \lvert \zeta \rvert r_{0} / b ,
\end{equation*}
because~\begin{math} \operatorname{Re}( \mathrm{i} t^{3} ) = \lvert t \rvert^{3} \sin( 3 \theta ) \geq 0. \end{math} As~\begin{math} 1 / b = \mathcal{O}( h^{-1 / 3} ) \end{math} the arcs are exponentially small in~$1 / h,$ and the left
arc is the mirror image. The part of~$\Gamma$ with~\(v > r_{0} / b\) contributes~\begin{math} \mathcal{O}( \mathrm{e}^{-c ( r_{0} / b )^{3}} ), \end{math} and~\begin{math} ( r_{0} / b )^{3} = 3 r_{0}^{3} s / h \geq c h^{-3 / 4}. \end{math} This
is smaller than any power of~$\delta_{c}.$

The moments of the cubic exponential on~$\Gamma$ are
\begin{equation}\label{eq:airy-moments}
  \frac{1}{2 \pi} \int_{\Gamma} t^{k} \mathrm{e}^{-\mathrm{i} \left ( t^{3} / 3 - \zeta t
    \right )}\,\mathrm{d} t = \left ( -\mathrm{i} \right )^{k} A_{0}^{\left ( k \right )} \left ( \zeta
    \right ), \qquad k \geq 0.
\end{equation}
For~$k = 0$ rotate the rays back to the real axis. At radius~$v$ the arcs cost
\begin{equation*}
  \mathcal{O} \left ( v \int_{0}^{\varphi} \mathrm{e}^{-c v^{3} \theta}\,\mathrm{d} \theta \right ) = \mathcal{O} \left ( v^{-2} \right ),
\end{equation*}
since~\(\sin( 3 \theta ) \geq c \theta\) there and the factor~\(\mathrm{e}^{\lvert \zeta \rvert v \sin \theta}\) is absorbed for large~$v.$ Letting~$v \to \infty$ we obtain
the conditionally convergent integral \begin{math} \tfrac{1}{2 \pi} \int_{\mathbb{R}} \mathrm{e}^{-\mathrm{i}( t^{3} / 3 - \zeta t )}\,\mathrm{d} t = \tfrac{1}{\pi} \int_{0}^{\infty} \cos( t^{3} / 3 - \zeta t )\,\mathrm{d} t, \end{math}
which is~\(\operatorname{Ai}( -\zeta )\) by~\cite[(9.5.1)]{DLMF}. For~$k > 0$ differentiate the case~$k = 0$ in~$\zeta$ under the
integral on~$\Gamma.$ Each derivative brings down a factor~$\mathrm{i} t,$ and the cubic decay justifies the differentiation.

We insert the expansion of the amplitude. On~$\Gamma,$ for~\(v \leq r_{0} / b,\)
\begin{equation*}
  a( \mathrm{i} s + b t ) = a_{0} \left ( \mathrm{i} s \right ) + b t\,a_{0}' \left ( \mathrm{i} s \right ) + \mathcal{O} ( b^{2} v^{2} + h ), \qquad
  \lvert \mathrm{e}^{-\delta t^{4}} - 1 + \delta t^{4} \rvert \leq \delta^{2} v^{8} / 2 .
\end{equation*}
Here~\begin{math} a_{0}' = \partial_{z} a_{0}. \end{math} The second estimate is~\begin{math} \lvert \mathrm{e}^{-w} - 1 + w \rvert \leq \lvert w \rvert^{2} / 2 \end{math} for~$\operatorname{Re} w \geq 0,$
which follows from Taylor's formula with integral remainder. Multiplying the two expansions and
using the moments~\eqref{eq:airy-moments} for~\(k = 0, 4, 1,\) namely~$A_{0},$ \(A_{0}^{( 4 )}\) and~\(-\mathrm{i} A_{0}',\) gives, with~\(\mathrm{d} z = b\,\mathrm{d} t,\)
\begin{equation}\label{eq:airy-approximation}
  \frac{\Delta_{h}^{\mathrm{sgn}} \exp \left ( \left ( \mathcal{S} + P \left ( \mathrm{i} s \right )
    \right ) / h \right )}{2 \pi b} = a_{0} \left ( \mathrm{i} s \right ) \left ( A_{0} - \delta
    A_{0}^{\left ( 4 \right )} \right ) - \mathrm{i} b\,a_{0}' \left ( \mathrm{i} s \right ) A_{0}' +
    \mathcal{O}_{C^{1}_{\zeta}} \left ( \delta_{c}^{2} \right ).
\end{equation}
The terms left out are of order~\begin{math} \delta^{2} + b \delta + b^{2} + h. \end{math} Since~\(b = 12 s \delta\) and~\(h = 3 s b^{3},\) their sum
is~\(\mathcal{O} \left ( \delta_{c}^{2} \right ).\) The error~\(\mathcal{O}( \mathrm{e}^{-c / h} )\) in~\eqref{eq:quartic-integral} and the vertical sides are
multiplied by~\(\mathrm{e}^{P( \mathrm{i} s ) / h} / b.\) They stay exponentially small, as~\begin{math} P( \mathrm{i} s ) = 3 s^{4} / 4 + D s \end{math} is small compared with~$c$
for~\(\rho \leq \rho_{0}.\)

The estimate also holds with one derivative in~$\zeta.$ The remainder is an integral over~$\Gamma$ of
\begin{equation*}
  \mathrm{e}^{-\mathrm{i}( t^{3} / 3 - \zeta t )} \big( \mathrm{e}^{-\delta t^{4}} a( \mathrm{i} s + b t ) - ( 1 - \delta t^{4} ) a_{0}( \mathrm{i} s ) - b t\, a_{0}'( \mathrm{i} s ) \big ) ,
\end{equation*}
whose second factor is~\begin{math} \mathcal{O}( \delta_{c}^{2} ( 1 + v )^{8} ). \end{math} Differentiating the exponential introduces the factor~$\mathrm{i} t.$ The second factor depends
on~$\zeta$ only through~\(\delta, b, s, \varepsilon.\) By Step 6 their~$\zeta$ derivatives
are~\(\mathcal{O}( \delta_{c}^{2} ),\) so its derivative is~\begin{math} \mathcal{O}( \delta_{c}^{2} ( 1 + v )^{4} ). \end{math} In
both cases we only introduce additional powers of~$v$
against~\(\mathrm{e}^{-c v^{3} + C v}.\)

Taking~$\zeta = 0$ at fixed~$\rho$ gives the value at the critical
field in Theorem~\ref{thm:transition} with~\(T = \mathcal{S} + P( \mathrm{i} s_{c} )\) and
\begin{math} C = 2 \pi \left ( 3 s_{c} \right )^{-1 / 3} a_{0} \left ( \mathrm{i} s_{c} \right ) \operatorname{Ai}
\left ( 0 \right ) > 0, \end{math} since~\begin{math} b_{c} = h^{1 / 3} ( 3 s_{c} )^{-1 / 3}. \end{math} This explains the power~\(h^{1 / 3}.\)

\smallskip\noindent\emph{Step 8: no earlier crossings.}
The local Airy approximation alone does not exclude crossings at fields far below
threshold. Suppose~$\varepsilon \geq 0$ and~\(\zeta \to - \infty,\) in particular~$D < 0.$ As in Step 3 we use the smaller root~\(s_{0} \in [0, s )\)
of~\begin{math} u s_{0} - s_{0}^{3} = \beta. \end{math} Since~\(u = 3 s^{2},\) we have~\begin{math} -D = 2 s^{3} - 3 s^{2} s_{0} + s_{0}^{3}, \end{math} and hence
\begin{equation*}
  -D = \left ( s - s_{0} \right )^{2} \left ( 2 s + s_{0} \right ), \qquad A \coloneqq u - 3 s_{0}^{2} \asymp 
    s^{2 / 3} h^{1 / 3} \sqrt{\left \lvert \zeta \right \rvert }.
\end{equation*}
For the second relation note that~\(2 s + s_{0} \asymp s\) gives~\begin{math} s - s_{0} \asymp ( \lvert D \rvert / s )^{1 / 2}, \end{math}
so \begin{math} A = 3 ( s - s_{0} )( s + s_{0} ) \asymp ( s \lvert D \rvert )^{1 / 2}, \end{math} and~\begin{math} \lvert D \rvert = \lvert \zeta \rvert ( 3 s h^{2} )^{1 / 3}. \end{math}
At height~$s_{0}$ the linear term in~\eqref{eq:shifted-contour} vanishes.
Putting~\(x = \sqrt{h / A}\,y\) gives
\begin{equation*}
  \frac {P \left ( x + \mathrm {i} s_{0} \right ) - P \left ( \mathrm {i} s_{0} \right )}{h} =
    \frac {y^{2}}{2} + \frac {\mathrm {i} s_{0} \sqrt {h}}{A^{3 / 2}} y^{3} + \frac {h}{4 A^{2}} y^{4}.
\end{equation*}
By the size of~$A$ and~\begin{math} \delta \asymp h^{1 / 3} s^{-4 / 3}, \end{math} the last two coefficients are \begin{math} \mathcal{O} \left ( \left \lvert \zeta \right \rvert^{-3 / 4} \right ) \end{math} and
\begin{math} \mathcal{O} \left ( \delta / \left \lvert \zeta \right \rvert \right ). \end{math} They tend to zero. The cubic term is purely imaginary and the quartic term is positive,
so the integrand is bounded by~\(C \mathrm{e}^{-y^{2} / 2}.\) The amplitude tends to~\(a_{0}( \mathrm{i} s_{0} )\) for each~$y,$ as~\begin{math} h / A \asymp ( h / s )^{2 / 3} \lvert \zeta \rvert^{-1 / 2} \to 0. \end{math} Dominated convergence thus gives
\begin{equation*}
  \mathrm{e}^{\left ( \mathcal{S} + P \left ( \mathrm{i} s_{0} \right ) \right ) / h}
  \Delta_{h}^{\mathrm{sgn}} \sim \sqrt{2 \pi h / A}\,a_{0} \left ( \mathrm{i} s_{0} \right ) > 0 .
\end{equation*}
Here positivity of~\(a_{0}( \mathrm{i} s_{0} )\) holds as in Step 3 for~\(\rho \leq \rho_{0}.\) Arguing by contradiction with sequences, we see that there is a constant~$Z$ such that the signed gap is positive for
all~$\varepsilon \geq 0$ with~\(\zeta \leq - Z,\) once~$h$ and~\(h / \rho^{2}\) are small.

\smallskip\noindent\emph{Step 9: the first crossings.}
On~\begin{math} [-Z, \zeta_{j} + c_{j}] \end{math} with~\begin{math} 0 < c_{j} < \zeta_{j + 1} - \zeta_{j} \end{math} we use~\eqref{eq:airy-approximation}. The function~$A_{0}$ is positive for~\(\zeta < \zeta_{1},\) and its
zeros~$\zeta_{j}$ are simple~\cite[\S9.9(i)]{DLMF}. By convergence in~$C^{1}$ the signed gap has one simple zero near each~$\zeta_{i},$ $i \leq j,$ and none between
them. Write the coordinate of the~$j$th one as~\(\zeta_{j} + \Delta \zeta,\) where
\begin{math} \Delta \zeta = \mathcal{O}_{j} \left ( \delta_{c} \right ) \end{math} by the mean value theorem.

To compute~$\Delta \zeta,$ differentiate the Airy equation~\(A_{0}'' = -\zeta A_{0}\) twice. This gives
\begin{math} A_{0}^{( 4 )} = -\zeta A_{0}'' - 2 A_{0}', \end{math} and as~\begin{math} A_{0}'' ( \zeta_{j} ) = -\zeta_{j} A_{0}( \zeta_{j} ) = 0 \end{math} we get
\begin{math} A_{0}^{\left ( 4 \right )} \left ( \zeta_{j} \right ) = -2 A_{0}' \left ( \zeta_{j} \right ). \end{math} Also~\begin{math} A_{0}( \zeta_{j} + \Delta \zeta ) = A_{0}'( \zeta_{j} ) \Delta \zeta + \mathcal{O}( \Delta \zeta^{3} ). \end{math}
We insert this in~\eqref{eq:airy-approximation}, replace~\(s, b, \delta\) by~\(s_{c}, b_{c}, \delta_{c}\) at a relative cost~\(\mathcal{O}( \delta_{c}^{2} ),\) and divide
by~\begin{math} a_{0} \left ( \mathrm{i} s_{c} \right ) A_{0}' \left ( \zeta_{j} \right ). \end{math} The result is
\begin{equation*}
  \Delta \zeta + 2 \delta_{c} - \mathrm{i} b_{c} \frac{a_{0}' \left ( \mathrm{i} s_{c} \right )}{a_{0}
    \left ( \mathrm{i} s_{c} \right )} = \mathcal{O}_{j} \left ( \delta_{c}^{2} \right ).
\end{equation*}
Finally we return to the field. By definition~\begin{math} D = ( 3 s h^{2} )^{1 / 3} \zeta. \end{math} As~\(D / \rho^{3 / 2}\) is smooth in~$\tau$ and~\begin{math} \tau - \tau_{c} = \mathcal{O}( \delta_{c}^{2} ), \end{math}
\begin{math} D = \partial_{\varepsilon} D( \rho, \varepsilon_{c} ) ( \varepsilon - \varepsilon_{c} ) ( 1 + \mathcal{O}( \delta_{c}^{2} ) ). \end{math} Inverting gives
\begin{equation}\label{airyexact}
  \varepsilon_{j} = \varepsilon_{c} + \frac {\left ( 3 s_{c} \right )^{1 / 3} h^{2 /
    3}}{\partial_{\varepsilon} D \left ( \rho, \varepsilon_{c} \right )} \left ( \zeta_{j} - 2
    \delta_{c} + \mathrm {i} b_{c} \frac {a_{0}' \left ( \mathrm {i} s_{c} \right )}{a_{0} \left (
    \mathrm {i} s_{c} \right )} + \mathcal {O}_{j} \left ( \delta_{c}^{2} \right ) \right ).
\end{equation}
The amplitude is evaluated at~$\varepsilon_{c}.$ The correction is real. Indeed for~\begin{math} G( x ) = a_{0}( \mathrm{i} s_{c} + x ) \end{math} the
symmetry in Lemma~\ref{lem:quartic-normal-form} reads~\(G( -x ) = \overline{G( x )}\) for real~$x,$ so~$G( 0 )$ is real and~\begin{math} G'( 0 ) = a_{0}'( \mathrm{i} s_{c} ) \end{math} is
imaginary. The error in parentheses is
\begin{math} \mathcal {O}_{\rho, j} \left ( h^{2 / 3} \right ) \end{math} for fixed~$\rho,$ because~\begin{math} \delta_{c}^{2} \asymp ( h / \rho^{2} )^{2 / 3}. \end{math}
\end{proof}

\subsection{Smooth coefficients}\label{sec:smooth-coefficients}
For smooth coefficients we cannot in general evaluate~$V, A$ on a complex path. The way around this is to take
first an imaginary field~\(\varepsilon = -\mathrm {i} s,\) $s \in \mathbb {R}.$
Then~\(\mathrm{i} \varepsilon = s,\) and the action~\eqref{eq:action} equals \(I_{V} + s \int A \cdot \mathrm {d} x,\) which is real on real paths. Near a nondegenerate
minimizing Agmon geodesic~$\gamma_{j}$ fix translation as in Theorem~\ref{thm:main}. The real
implicit function theorem gives a smooth critical value~\(\mathcal {S}_{j} \left ( s \right ),\)
with Taylor coefficients given by Proposition~\ref{prop:all-order-recursion}. For analytic data~\begin{math} \mathcal{S}_{j}( s ) = S_{j}( -\mathrm{i} s ). \end{math} For the
physical field~$\varepsilon \in \mathbb {R}$ we substitute~$s = \mathrm {i} \varepsilon$ only
in finite Taylor polynomials. This is accurate for the small fields considered here, where every power
of~$\varepsilon$ is small. Put
\begin{math} T_{m} f \left ( s \right ) = \sum_{r = 0}^{m} f^{\left ( r \right )} \left ( 0 \right ) s^{r} / r!. \end{math}
\begin{proposition}\label{prop:smooth-flux}
In Theorem~\ref{thm:endpoint} assume~$V, A$ smooth near the closed minimizing geodesics.
Choose \begin{math} \varphi_ \pm \left ( a_ \pm \right ) > 0. \end{math} For fixed~$M,$
\begin{math} \left \lvert \varepsilon \right \rvert \leq M \sqrt{h \log \left ( 1 / h \right )} \end{math} and any
integer~$N \geq 1$ we have, with~\(s = \mathrm{i} \varepsilon,\)
\begin{equation}\label{eq:smooth-flux}
  \frac{w_{j} \left ( h, \varepsilon \right )}{\sqrt{h}} \exp \left ( \frac{T_{2 N + 2} \mathcal{S}_{j}
    \left ( s \right )}{h} \right ) = \sum_{k = 0}^{N} h^{k} T_{2 N - 2 k} \beta_{j, k} \left ( s
    \right ) + \mathcal{O}_{M, N} \left ( h^{N + 1 / 2} \left ( 1 + \left \lvert \varepsilon / \sqrt{h}
    \right \rvert \right )^{2 N + 3} \right ).
\end{equation}
Here~\(\beta_{j, k}\) are the real Laplace coefficients specified below,
with~\begin{math} \beta_{j, 0} \left ( 0 \right ) = -a_{j} / 2 \end{math} in the notation
of~\eqref{eq:fixed-prefactors}.

Under the regularity and geometric assumptions of Theorem~\ref{thm:log-window}
put~\begin{math} \rho_{-} = \max \left ( -\rho, 0 \right ), \end{math} \(p = 2 m.\) Fix~\(N, C > 0.\) Uniformly for
\begin{math} \rho_{-}^{p / \left ( p - 2 \right )} + \varepsilon^{2} \leq C h \log \left ( 1 / h \right ), \end{math} we
have
\begin{equation}\label{eq:smooth-higher-integral}
  \mathrm{e}^{S_{\rho} / h} \Delta_{h}^{\mathrm{sgn}} = \int_{-r_{0}}^{r_{0}} \widetilde{a} \left (
    r, \rho, \varepsilon, h \right ) \mathrm{e}^{- \left ( f \left ( r, \rho, \varepsilon \right ) -
    S_{\rho} \right ) / h}\,\mathrm{d} r + \mathcal{O}_{N, C} \left ( h^{N} \right ).
\end{equation}
The reduced phase~$f$ and amplitude~$\widetilde{a}$ are obtained by eliminating the~$n - 2$
nondegenerate directions as in \S\ref{sec:quartic-normal-form}, after Taylor approximation in
the field and the section variables to sufficiently high order. They are analytic
in~$r, \varepsilon,$ smooth in~$\rho,$
with~\begin{math} \widetilde{a} = \widetilde{a}_{0} + h \widetilde{a}_{1} + \cdots \end{math} a finite sum and
\begin{math} \widetilde{a}_{0} \left ( 0, 0, 0 \right ) = q_{2 m}^{1 / p} K. \end{math} For~$m = 2$ one may further
write
\begin{equation}\label{eq:smooth-quartic-integral}
  \mathrm{e}^{S_{\rho} / h} \Delta_{h}^{\mathrm{sgn}} = \int_{-r_{0}}^{r_{0}} a \left ( z, \rho,
    \varepsilon, h \right ) \exp \left ( -\frac{\mathcal{S} - S_{\rho} + P \left ( z \right )}{h}
    \right ) \,\mathrm{d} z + \mathcal{O}_{N, C} \left ( h^{N} \right ).
\end{equation}
Here~$P$ is the quartic of~\eqref{eq:quartic-integral}. For each~$N, C$ the symbols and
coefficients can be chosen as in Lemma\nobreakspace \ref{lem:quartic-normal-form},
with\nobreakspace \eqref{eq:normal-form-coefficients} unchanged. We may prescribe any fixed number
of~\begin{math} \varepsilon \end{math} derivatives in the error estimate.
\end{proposition}

\begin{proof}
At an imaginary field all phases are real, and the interaction coefficient has an ordinary Laplace expansion. This
defines the coefficients\nobreakspace $\beta_{j,k}$ (Step 1). We then replace all functions of\nobreakspace $s$ by Taylor polynomials, put\nobreakspace \begin{math} s=\mathrm i \varepsilon \end{math} and show that the
resulting function is an approximate eigenfunction at the physical field, with an error smaller than any
prescribed power of\nobreakspace \begin{math} h \end{math} (Steps 2--3). Next we estimate the phase on the section from below and replace it by a polynomial also in the section
variables (Step 4). After this all integrands are analytic and the methods for analytic data apply.
Steps 5 and 6 derive\nobreakspace \eqref{eq:smooth-flux} and the two integral formulas, and Step 7 treats field derivatives.
In Steps 1--4 the index\nobreakspace \begin{math} J \end{math} is a truncation order, chosen large at the end depending on\nobreakspace $ N $ and the constants.

\smallskip \noindent \emph{Step 1: Laplace expansion at imaginary fields.}
For real \begin{math} s \end{math} let\nobreakspace \begin{math} \Psi^{-\mathrm i s}, \end{math} \begin{math} a_0, \end{math} \begin{math} f_k \end{math} be the one-well phase and the coefficients
from\nobreakspace \eqref{eq:transport-recursion} at the field\nobreakspace \begin{math} -\mathrm {i} s. \end{math} They are real and smooth in\nobreakspace \begin{math} x, s. \end{math} With a cutoff\nobreakspace \begin{math} \chi \end{math} near the arcs we normalize the sum
\begin{equation*}
  U_{J} \left( s \right) \coloneqq h^{-n / 4} \mathrm{e}^{-\Psi^{-\mathrm{i} s} / h} a_{0} \sum_{k = 0}^{J} h^{k} f_{k} \quad \text{by} \quad n_{J} \left( s \right) \coloneqq \left( \int \chi^{2} U_{J} \left( -s \right) U_{J} \left( s \right) \,\mathrm{d} x \right)^{1 / 2}
\end{equation*}
with\nobreakspace \begin{math} n_{J} > 0. \end{math} We pair opposite signs of\nobreakspace \begin{math} s \end{math} for the following reason. At the physical field the norm is the integral
of\nobreakspace \begin{math} \overline{U} U. \end{math} The Taylor coefficients in\nobreakspace \begin{math} s \end{math} are real, so complex conjugation at\nobreakspace \begin{math} s = \mathrm{i} \varepsilon \end{math}
replaces\nobreakspace \begin{math}s\end{math} by\nobreakspace \begin{math} -s. \end{math} The product\nobreakspace \begin{math} U_{J}( -s ) U_{J}( s ) \end{math} is the expression that continues to\nobreakspace \begin{math} \overline{U} U. \end{math}

Use\nobreakspace \begin{math} U_J \left(s \right)/n_J \left(s \right) \end{math} for each well
in the surface integral\nobreakspace \eqref{eq:local-flux}, with\nobreakspace \begin{math} -s \end{math} in the conjugated factors and\nobreakspace \ensuremath{\varepsilon=-\mathrm{i} s.} All terms are real. At a nondegenerate path the
phase on the section is\nobreakspace \begin{math} \Psi_-^{\mathrm i s}+\Psi_+^{-\mathrm i s},\end{math} and it has the nondegenerate minimum \(\mathcal{S}_{j} \left ( s \right )\)
by the discussion after~\eqref{eq:phase-on-section}. The phases\nobreakspace \begin{math} \Psi^{\mathrm{i} s}+\Psi^{-\mathrm{i} s} \end{math} in\nobreakspace \begin{math} n_{J}^{2} \end{math} have their nondegenerate minima at the wells,
with value zero. The version of~\eqref{eq:analytic-stationary-phase} for real smooth phases gives for this current the expansion
\begin{equation}\label{eq:real-laplace-integral}
  \sqrt{h} \exp \left ( -\tfrac{\mathcal{S}_{j} \left ( s \right )}{h} \right ) \left ( \sum_{k = 0}^{J}
    h^{k} \beta_{j, k} \left ( s \right ) + \mathcal{O}_{J} \left ( h^{J + 1} \right ) \right ).
\end{equation}
This defines the functions~\(\beta_{j, k}.\) They are smooth in~$s,$ since each is a finite combination of derivatives at the critical point. They
do not depend on~$J \geq k,$ since the terms~\(h^{k} f_{k}\) with~$k > J$ contribute only
from order~\(h^{J + 1}\) on.

\smallskip\noindent\emph{Step 2: continuation to the physical field.}
In~$U_{J}$ replace the phase and the amplitude by their Taylor polynomials $T_{J}$ at~$s = 0$ and
put~\(s = \mathrm{i} \varepsilon,\) leaving the exponential of the polynomial phase intact.
Denote the result by $\widetilde{U}_{J}.$ We apply the same prescription to the energy and call the
result~$E.$ To estimate field derivatives later by Cauchy's formula we work in a thin complex strip. Let~$\mathcal{P}$ be the spectral projection
of the one-well operator from~\eqref{eq:projection-error}. We claim that for
\begin{math} \left \lvert \varepsilon \right \rvert \leq C \sqrt{h \log \left ( 1 / h \right )}, \end{math}
\(\left \lvert \operatorname{Im} \varepsilon \right \rvert \leq h^{2},\)
\begin{equation}\label{eq:p6-projected}
  v \coloneqq \left(\mathcal P - 1 \right) \chi \widetilde{U}_J,\qquad \left\lVert v
    \right\rVert_{L^2}+\sup \frac{\left\lvert v \right\rvert+h \left\lvert \nabla v
    \right\rvert}{U_*}=\mathcal O \left(h^{N'} \right)
\end{equation}
for any fixed~\begin{math} N' \end{math} if~\begin{math} J \end{math} is large. The supremum is over a smaller tube about~$K_{ a },$ and
\begin{math} U_{*}=h^{-n/4} \mathrm{e}^{-d/h} b_{0} \end{math} is the zero-field comparison function in~\eqref{eq:projection-error}.

We want to apply~\eqref{eq:projection-error}. It requires that~\(( \operatorname{Im} \varepsilon ) A \cdot p = 0\) on the
tube, where~$p = \nabla d.$ This is a condition on the gauge, and we arrange it as follows. Let~$\theta$ be the line integral of~$A$ from the
well, as in~\eqref{eq:phase-and-transport}, extended smoothly by a cutoff outside the tube. Conjugation by multiplication
with~\(\mathrm{e}^{-s \theta / h},\) \(s = \mathrm{i} \varepsilon,\) replaces~$A$ in the magnetic momentum by~\(A - \nabla \theta,\) since
\begin{equation*}
  \left ( -\mathrm{i} h \nabla - \varepsilon A \right ) \big( \mathrm{e}^{\mathrm{i} \varepsilon \theta / h} w \big )
  = \mathrm{e}^{\mathrm{i} \varepsilon \theta / h} \left ( -\mathrm{i} h \nabla - \varepsilon ( A - \nabla \theta ) \right ) w .
\end{equation*}
On the tube~$A - \nabla \theta$ is the field~$B$ in~\eqref{eq:skew-symmetry}. It has the form~$\mathsf{R} p$ with~$\mathsf{R}$ skew, so~\(B \cdot p = 0.\) The conjugation is harmless: as~\(s = \mathrm{i} \varepsilon,\)
\begin{math} \left \lvert \mathrm {e}^{ \pm s \theta / h} \right \rvert = \mathrm{e}^{\mp \operatorname{Im} \varepsilon\, \theta / h} \leq \mathrm {e}^{h \left \lVert \theta
\right\rVert_{\infty}}. \end{math}

Next we compare the size of the conjugated function with~$U_{*}.$ By~\eqref{eq:one-well-phase} the first terms of the phase are
\begin{math} \Psi^{-\mathrm{i} s} = d - s \theta - s^{2} q + \mathcal{O}( s^{3} ). \end{math} With~\(s^{2} = -\varepsilon^{2}\) the new phase satisfies
\begin{equation*}
  \operatorname{Re} \left ( T_{J} \Psi^{-\mathrm{i} s} + s \theta \right ) = d + \operatorname{Re}
    \left ( \varepsilon^{2} \right ) q + \mathcal{O}_{J} \left ( \left \lvert \varepsilon \right \rvert^{3} \right )
 \geq d - \mathcal{O}_{J} \left ( h^{4} + \left \lvert \varepsilon \right \rvert^{3} \right ) = d - o \left ( h
    \right ).
\end{equation*}
The inequality uses~$q \geq 0$ and~\begin{math} \operatorname{Re} ( \varepsilon^{2} ) \geq - ( \operatorname{Im} \varepsilon )^{2} \geq - h^{4}, \end{math} and the last step uses~\begin{math} \lvert \varepsilon \rvert^3=\mathcal O((h \log(1/h))^{3/2}). \end{math} So
the conjugated function and~$h$ times its gradient are bounded by~$C U_*.$

\smallskip\noindent\emph{Step 3: the residual.}
For every real~\begin{math} s \end{math} the eikonal equation \begin{math} (\nabla \Psi^{-\mathrm i s}+s A)^2=V \end{math} and the
transport equations hold. Both sides are smooth in~\(s,\) so their Taylor coefficients at~\begin{math} s=0 \end{math} agree through every order. If we insert the Taylor
polynomials of degree~$J,$ all coefficients through degree~\(J\) still cancel, as these coefficients involve only field derivatives through order~$ J $ at zero. What remains
is a polynomial in~$s$ with terms of degree at least~$J + 1,$ and it may be evaluated at~\(s = \mathrm{i} \varepsilon.\) In the conjugated operator divided by~$h$ the eikonal
equation is multiplied by~$1 / h.$ The truncation of the series in~$h$ leaves a term of order~\(h^{J + 1}.\)
In~\eqref{eq:projection-error} we may thus take
\begin{equation*}
  r_{h} = \mathcal {O}_{J} \left ( h^{J + 1} + \left \lvert s \right \rvert^{J + 1} / h \right ).
\end{equation*}
Since~\begin{math} \left \lvert s \right \rvert \leq C \sqrt {h \log \left ( 1 / h \right )}, \end{math}
\begin{equation*}
  r_{h} / h = \mathcal {O}_{J} \big( h^{J} + h^{\left ( J - 3 \right ) / 2} \log^{\left ( J + 1 \right ) / 2} \left (
    1 / h \right ) \big ).
\end{equation*}
This is\nobreakspace \(\mathcal{O}\lparen h^{N'}\rparen\) for large\nobreakspace \(J.\) The other hypotheses of~\eqref{eq:projection-error} hold, since~\(E/h\) is close to~\(\operatorname{tr} M_a\) and~\( \lVert \chi \widetilde{U}_{J} \rVert \asymp 1 \) by dilation.
The estimate~\eqref{eq:projection-error} and the\nobreakspace \(L^{2}\) bound in its proof give the claim\nobreakspace \eqref{eq:p6-projected} for the conjugated function, hence for~\(\widetilde{U}_J.\)

By~\eqref{eq:p6-projected} we may use the projected functions~\(\mathcal{P} \chi \widetilde{U}_{J}\) as eigenfunctions. We check their normalization and phase.
Projection changes the paired normalization, i.e.\ the integral of the product of the functions at~\(-s\) and~\(s,\) by~\(\mathcal {O} \left ( h^{N'} \right ).\)
This integral tends by the dilation~\( x = a + \sqrt{h}\,X \) to\nobreakspace \(\int \mathrm{e}^{-X \cdot M_{a} X}\,\mathrm{d} X = \pi^{n / 2} / \sqrt {\det M_{a}}.\) We take its holomorphic square
root with positive real part. At the well\nobreakspace \(\widetilde{U}_{J} \left ( a \right ) = h^{-n / 4},\) because the phase vanishes there,
\(a_{0}\lparen a \rparen = f_{0}\lparen a \rparen = 1\) and~\(f_{k}\lparen a\rparen =0\) for~\(k \geq 1.\) By~\eqref{eq:p6-projected} at\nobreakspace \(x = a\) the
argument of the projected state at~\(a\) is~\(\mathcal {O} \left ( h^{N'} \right )\) for real fields. The proposition prescribes\nobreakspace \(\varphi_ \pm \lparen a_ \pm \rparen > 0,\) so
this phase convention changes\nobreakspace \(w_{j}\) only by a relative error~\(\mathcal{O}( h^{N'} ).\)
In\nobreakspace \eqref{eq:smooth-higher-integral} the two states are exchanged by reflection. Their phases then agree and cancel in~\(\overline{\varphi_{-}} \varphi_{+}.\)

\smallskip\noindent\emph{Step 4: Taylor polynomials in the section variables.}
We prepare~\eqref{eq:smooth-higher-integral}. After Step 3 the phase~\(\phi\) on the section is a polynomial in the field, but it is only smooth in the section
coordinates. We replace this dependence by Taylor polynomials before deforming any contour. Write~\(X=X_{\rho} \left(r \right)+y,\)
\(y \in \mathcal {E},\) and~\(p = 2 m.\) By Young's
inequality with exponents\nobreakspace \(p / 2\) and\nobreakspace \(p / \lparen p - 2 \rparen ,\)
\begin{equation*}
  \rho_{-} r^{2} \leq c r^{p} + C_{c} \rho_{-}^{p / \left ( p - 2 \right )} .
\end{equation*}
At zero field~\eqref{eq:section-expansion} and positivity of the Hessian in\nobreakspace \(y\) bound\nobreakspace \begin{math} \phi - S_{\rho} \end{math} from below by\nobreakspace \begin{math} 2c ( r^{ p } + \lvert y \rvert^{ 2 } ) - C \rho_{ - } r^{ 2 }. \end{math} The linear
field term is\nobreakspace \begin{math} \mathrm {i} \varepsilon \Theta. \end{math} Its real part vanishes for real fields and is\nobreakspace \begin{math} \mathcal {O} \left ( h^{2} \right ) \end{math} in the
strip since\nobreakspace \begin{math} \left \lvert \operatorname {Im} \varepsilon \right \rvert \leq h^{2}. \end{math} The higher terms are\nobreakspace \begin{math} \mathcal{O}\lparen \lvert \varepsilon \rvert^{2} \rparen . \end{math}
Consequently, for some\nobreakspace \begin{math} c > 0, \end{math}
\begin{equation*}
  \operatorname {Re} \phi - S_{\rho} \geq c \mleft ( r^{p} + \mleft \lvert y \mright \rvert^{2} \mright ) - C'
    \mleft ( \rho_{-}^{p / \mleft ( p - 2 \mright )} + \mleft \lvert \varepsilon \mright \rvert^{2} + h^{2}
    \mright ) \geq c \mleft ( r^{p} + \mleft \lvert y \mright \rvert^{2} \mright ) - C'' h \log \mleft ( 1 / h
    \mright ).
\end{equation*}
Let\nobreakspace $\phi_J$ be the Taylor polynomial of\nobreakspace \begin{math} \phi \end{math} at\nobreakspace \begin{math} ( r, y ) = 0 \end{math} and set
\begin{math} q = |r|+|y|. \end{math} For\nobreakspace \begin{math} J \ge p \end{math} we have locally
\begin{equation*}
 |\phi - \phi_{J}| \leq C_{J} q^{J + 1} = o( r^{p}+|y|^{2} ),
 \qquad r^{p}+|y|^{2} \geq c' q^{p},
\end{equation*}
the second because\nobreakspace \begin{math} \lvert y \rvert^2 \ge \lvert y \rvert^p \end{math} for\nobreakspace \begin{math}\lvert y \rvert \leq 1.\end{math}
Thus the lower bound with\nobreakspace \begin{math} c/2 \end{math} in place of\nobreakspace \begin{math} c \end{math} holds for every point of the segment
joining\nobreakspace \begin{math} \phi \end{math} and\nobreakspace \begin{math} \phi_{J}. \end{math} After extraction of
\begin{math} \mathrm {e}^{-S_{\rho} / h} \end{math} the last negative term in
the bound costs a factor\nobreakspace \begin{math} h^{ -C'' }. \end{math} Split at\nobreakspace \begin{math} q_h=h^{1/p}\sqrt {\log(1/h)}. \end{math}

On\nobreakspace \begin{math} q \leq q_{h} \end{math} we use\nobreakspace \begin{math} \lvert \mathrm e^{-\alpha} - \mathrm e^{-\beta} \rvert \le \lvert \alpha-\beta \rvert \sup \lvert \mathrm e^{-\cdot} \rvert, \end{math} with the supremum over
the segment from\nobreakspace \begin{math} \alpha \end{math} to\nobreakspace \begin{math} \beta, \end{math} and get
\begin{align*} 
 \mleft|\mathrm{e}^{-\lparen \phi - S_{\rho} \rparen / h}
       -\mathrm{e}^{-\lparen \phi_{J} - S_{\rho} \rparen / h}\mright|
 & \leq h^{-C''}\frac{C_{J} q_{h}^{J + 1}}{h}\\
 &=C_{J} h^{\lparen J + 1 \rparen / p - 1 - C''}\log^{\lparen J + 1 \rparen / 2}\lparen 1 / h \rparen .
 \end{align*}
On\nobreakspace \begin{math}q \geq q_{h}\end{math} within the Taylor neighborhood both exponentials
are\nobreakspace \begin{math} \mathcal{O}\lparen \exp\lparen - c_{1}\log^{2}\lparen 1 / h\rparen \rparen \rparen \end{math} since
\begin{math}q_{ h }^{ p } / h = \log^{p / 2}( 1 / h )\end{math} and\nobreakspace \begin{math} p\geq4. \end{math} This is smaller than every power of\nobreakspace \begin{math} h. \end{math} We may therefore attain
any prescribed accuracy\nobreakspace \begin{math} \mathcal O\lparen h^{N'}\rparen \end{math} by choosing
\begin{math} J + 1>p\lparen N'+1 + C''\rparen . \end{math} The amplitudes are replaced by Taylor polynomials in the same way, with error\nobreakspace \begin{math} \mathcal{O}\lparen q_{h}^{J+1}\rparen \end{math} times a fixed
negative power of\nobreakspace \begin{math} h \end{math} on\nobreakspace \begin{math} q \le q_{h}, \end{math} and we increase\nobreakspace \begin{math} J \end{math} further to absorb such powers.

The argument used only a lower bound of the form\nobreakspace \begin{math}c q^{ p } - C'' h \log\lparen 1 / h \rparen \end{math} for the phase minus its zero-field minimum. At the wells
the phase in the normalization integral is\nobreakspace \begin{math} 2 d + \mathcal{O}\lparen \lvert \varepsilon \rvert^{2} + h^{2}\rparen \end{math} with\nobreakspace \begin{math} d \asymp \lvert x-a \rvert^2, \end{math} and at a nondegenerate section minimum
it is\nobreakspace \begin{math} S_{0} + \mathcal{O}\lparen \lvert \varepsilon \rvert^{2} + h^{2} \rparen \end{math} plus a term bounded below by\nobreakspace \begin{math} c \lvert y \rvert^{2}. \end{math} So the replacement by polynomials is justified there too, with
exponent\nobreakspace \begin{math} 2 \end{math} in place of\nobreakspace \begin{math} p, \end{math} \begin{math} q_h = h^{1 / 2} \log(1 / h), \end{math} and with the zero-field actions\nobreakspace \begin{math} 0 \end{math} and\nobreakspace \begin{math}S_0\end{math} in place of\nobreakspace \begin{math} S_\rho. \end{math}

\smallskip\noindent\emph{Step 5: proof of~\eqref{eq:smooth-flux}.}
At a nondegenerate path the integral with polynomial phase and amplitude is analytic in the section variables and in~\begin{math} s, \end{math}
and at\nobreakspace \begin{math} s = 0 \end{math} the phase is real with a nondegenerate minimum. The formula~\eqref{eq:analytic-stationary-phase} applies for complex\nobreakspace \begin{math} s \end{math}
near zero and gives
\begin{displaymath}
  \sqrt h\,\mathrm e^{-\widetilde{\mathcal S}_j\lparen s\rparen /h} \Big(\sum_{k=0}^N h^k \widetilde{\beta}_{j,k}\lparen s\rparen +\mathcal O\lparen h^{N+1}\rparen \Big)
\end{displaymath}
with holomorphic~\ensuremath{\widetilde{\mathcal S}_j,\widetilde{\beta}_{j,k}.} For~\ensuremath{J} large their Taylor coefficients at~\ensuremath{s=0} agree to
any given order with those of~\ensuremath{\mathcal S_j,\beta_{j,k}} in~\eqref{eq:real-laplace-integral}. Indeed
the critical value is found by implicit differentiation at the critical point, and each~\ensuremath{\beta_{j, k}} from finitely many Gaussian moments. Both involve only finitely
many derivatives of phase and amplitude at\nobreakspace \ensuremath{s=0} and at the zero-field critical point, and these are unchanged by the Taylor approximations.

At~\ensuremath{s = \mathrm{i} \varepsilon} we therefore have
\begin{equation*} 
  \widetilde{\mathcal{S}}_{j}( s ) = T_{2N + 2} \mathcal{S}_{j}( s ) + \mathcal{O}( \lvert s \rvert^{2N + 3} ), \qquad
  \widetilde{\beta}_{j, k}( s ) = T_{2N - 2k} \beta_{j, k}( s ) + \mathcal{O}( \lvert s \rvert^{2N + 1 - 2k} ) .
 \end{equation*}
As\nobreakspace \ensuremath{N \geq 1,} \ensuremath{\lvert s \rvert^{2N+3}/h} tends to zero, so replacing~\ensuremath{\widetilde{\mathcal {S}}_{j}} in the
exponent costs a factor~\ensuremath{1 + \mathcal {O}( \lvert s \rvert^{2N + 3} / h ).} The errors of Steps 2--4 are absolute, of size~\ensuremath{h^{N' - C} \mathrm{e}^{-S_{0} / h}.} Since
\ensuremath{\operatorname{Re} T_{2 N+2} \mathcal S_j \left(\mathrm i \varepsilon \right)=S_0+\mathcal O
\left(h \log \left(1/h \right) \right),}
the modulus of the exponential in~\eqref{eq:smooth-flux} divided by \ensuremath{\mathrm e^{S_0/h}}
lies between~$h^{C}$ and~\ensuremath{h^{-C},} and these errors remain negligible after multiplication by it if~$N'$ is large. Altogether the error in~\eqref{eq:smooth-flux} is
\begin{equation*}
  \mathcal {O}_{M, N} \Big( \frac{\left \lvert s \right \rvert^{2 N + 3}}{h} + \sum_{k = 0}^{N} h^{k} \left \lvert s
  \right \rvert^{2 N + 1 - 2 k} + h^{N + 1} \Big ) .
\end{equation*}
Substituting~\begin{math} \left \lvert s \right \rvert = \sqrt {h}\, \left \lvert \varepsilon / \sqrt {h} \right \rvert \end{math} turns the first
term into~\begin{math} h^{N + 1 / 2} \lvert \varepsilon / \sqrt{h} \rvert^{2N + 3} \end{math} and the~$k$th term of the sum into~\begin{math} h^{N + 1 / 2} \lvert \varepsilon / \sqrt{h} \rvert^{2N + 1 - 2k}. \end{math} This
is the claimed bound. The value~\begin{math} \beta_{j, 0}( 0 ) = -a_{j} / 2 \end{math} follows from~\begin{math} -2 w_{j}( h, 0 ) = t_{j}( h ) \end{math} and~\eqref{eq:fixed-prefactors}.

\smallskip\noindent\emph{Step 6: the two integral formulas.}
The Taylor polynomials preserve the two symmetries of the phase, since these are identities between Taylor coefficients. They also preserve its derivatives through
degree~$p$ at zero, so~\eqref{eq:section-expansion} holds for them. Hence Steps 5 and 6 in the proof of
Lemma~\ref{lem:quartic-normal-form} apply. We integrate over the~$n - 2$ variables~$y'$ and leave~$r$ unchanged. This
gives~\eqref{eq:smooth-higher-integral} with
the reduced phase~$f$ and with an amplitude~$\widetilde{a}$ that we may truncate to a finite sum in~$h.$ The normalization factors~$n_{J}$ of the two wells have ordinary expansions in powers of~$h$ by the same
calculation at the wells, where the phase is nondegenerate, and are included in~$\widetilde{a}.$ By Step 4 the truncation error, multiplied by~\(\mathrm{e}^{S_{\rho} / h},\)
is~\(\mathcal {O} \left ( h^{N'} \right )\) for any fixed~$N'.$ The constant~$K$ contains the
Jacobian~\(q_{2 m}^{-1 / p}\) from rescaling~$r,$ see~\eqref{eq:quartic-prefactor}. Here this rescaling is absent,
so \begin{math} \widetilde{a}_{0} \left ( 0, 0, 0 \right ) = q_{2m}^{1 / p} K. \end{math} For~$m = 2$ the change of coordinate in Steps 1--4 of the proof of
Lemma~\ref{lem:quartic-normal-form}, applied to the polynomial phase, yields~\eqref{eq:smooth-quartic-integral}
and~\eqref{eq:normal-form-coefficients}.

\smallskip\noindent\emph{Step 7: field derivatives.}
The error made in replacing the exact interaction coefficient by the integral is holomorphic in the strip~\(\lvert \operatorname{Im} \varepsilon \rvert < h^{2}.\) Cauchy's estimate on discs of
radius~\(h^{2} / 2\) bounds its $j$th
derivative by its supremum times \begin{math} \mathcal {O}_{j} \left ( h^{-2 j} \right ). \end{math} We choose~\(N' > N + 2 j.\) The remaining
error is the difference between~\(\Delta_{h}^{\mathrm{sgn}}\) and~\(-2 \operatorname{Re} w_{1}.\) It is exponentially smaller than~\(\mathrm{e}^{-S_{\rho} / h}\)
by~\eqref{eq:two-level-reduction}, and so are its derivatives by the interpolation inequality~\eqref{eq:interpolation}.
\end{proof}

\smallskip\noindent\emph{The first correction to the Gaussian.}
We apply~\eqref{eq:smooth-flux} to a single path and assume resonance at~$0$ and~$\tau \sqrt {h}.$ Put
\begin{math} C_{4} = \mathcal {S}_{1}^{\left ( 4 \right )} \left ( 0 \right ) / 24 \end{math} and
\begin{math} c_{\gamma} = -\tfrac{1}{2} \left ( \log \left \lvert \beta_{1, 0} \right \rvert \right )'' \left ( 0
\right ). \end{math}
We obtain for~\begin{math} \left \lvert \tau \right \rvert \leq M \sqrt{\log \left ( 1 / h \right )}, \end{math}
cf.~\cite[Remark~3.17]{HSB},
\begin{equation}\label{eq:gaussian-correction}
  \mathrm{e}^{C_{\gamma} \tau^{2}} \frac{\Delta_{h} \left ( \tau \sqrt{h} \right )}{\Delta_{h} \left (
    0 \right )} = 1 + h \left ( c_{\gamma} \tau^{2} - C_{4} \tau^{4} \right ) + \mathcal{O}_{M} \left ( h^{2}
    \left ( 1 + \tau^{8} \right ) \right ).
\end{equation}
To prove this, note that at resonance~\eqref{eq:two-level-reduction} gives~\(\Delta_{h} = 2 \lvert w_{1} \rvert\) up to an
exponentially small relative error. We divide the moduli in~\eqref{eq:smooth-flux} for~$N = 2$
at~\(s = \mathrm{i} \tau \sqrt{h}\) and at zero. The error there is~\begin{math} \mathcal{O}( h^{5 / 2} ( 1 + \lvert \tau \rvert )^{7} ) = \mathcal{O}( h^{2} ( 1 + \tau^{8} ) ). \end{math} There
are two contributions, from the amplitude and from the exponential.

\emph{Amplitude.} Near~$s = 0$ on the real axis~\(\beta_{1, 0} < 0,\) and we put~\begin{math} b = \beta_{1, 1} / \beta_{1, 0}. \end{math} Factor out the leading amplitude and
use~\begin{math} \log \left ( 1 + z \right ) = z + \mathcal{O} \left ( z^{2} \right ). \end{math} The logarithm
of the amplitude ratio is
\begin{equation*}
  \operatorname{Re} \left ( T_{4} \log \left ( -\beta_{1, 0} \right ) \left ( s \right ) - \log \left (
    -\beta_{1, 0} \left ( 0 \right ) \right ) + h \left ( T_{2} b \left ( s \right ) - b \left ( 0 \right )
    \right ) \right ) + \mathcal{O}_{M} \left ( h^{2} \left ( 1 + \tau^{4} \right ) \right ).
\end{equation*}
Here replacing~\(\log T_{4} \beta_{1, 0}\) by the Taylor polynomial of the logarithm costs~\begin{math} \mathcal{O}( \lvert s \rvert^{5} ) = \mathcal{O}( h^{5 / 2} \lvert \tau \rvert^{5} ), \end{math} which is contained in the error as~\(\sqrt{h}\, \lvert \tau \rvert\)
is bounded. Only the Taylor polynomials are evaluated at the imaginary number~$s.$ Their coefficients are real, so odd powers of~$s$ are imaginary and
drop out. The term involving~$b$ is
\begin{math} \mathcal{O} \left ( h \left \lvert s \right \rvert^{2} \right ) = \mathcal{O} \left ( h^{2} \tau^{2} \right ). \end{math}
Since~\(s^{2} = -h \tau^{2},\) the quadratic term of the logarithm is~\(h c_{\gamma} \tau^{2},\) and the quartic term is~\(\mathcal{O}( h^{2} \tau^{4} ).\) Exponentiating gives
the factor \begin{math} 1 + h c_{\gamma} \tau^{2} + \mathcal{O}_{M} \left ( h^{2} \left ( 1 + \tau^{4} \right ) \right ). \end{math}

\emph{Exponential.} By Theorem~\ref{thm:main}, or by Proposition~\ref{prop:all-order-recursion} for smooth data, the quadratic Taylor coefficient of~$\mathcal{S}_{1}$ in~$s$ is~\(-C_{\gamma}.\) Hence
\begin{equation*}
  \operatorname{Re} T_{6} \mathcal{S}_{1} \left ( \mathrm{i} \tau \sqrt{h} \right ) = S_{0} + h
    C_{\gamma} \tau^{2} + h^{2} C_{4} \tau^{4} + \mathcal{O} \left ( h^{3} \tau^{6} \right ).
\end{equation*}
After division by~$h$ and removal of the Gaussian the exponential therefore
contributes the factor~\begin{math} \exp( -h C_{4} \tau^{4} + \mathcal{O}( h^{2} \tau^{6} ) ) = 1 - h C_{4} \tau^{4} + \mathcal{O}_{M} \left ( h^{2} \left ( 1 + \tau^{8} \right ) \right ). \end{math}
Multiplying the two expansions proves~\eqref{eq:gaussian-correction} and the estimate at the end of
\S\ref{sec:why-gaussian}.

\smallskip\noindent\emph{The example of Figure~\ref{fig:numerical-gap}.}
In Figure~\ref{fig:numerical-gap} we have~\(c_{\gamma} = 0,\) and~\(C_{4} = -64 / 35\) was computed in
\S\ref{sec:flux-proof}, so the correction
is~\(64 h \tau^{4} / 35.\) We check that~\(c_{\gamma} = 0.\) The potential is~\begin{math} V = ( 1 - x^{2} )^{2} + 4 y^{2}. \end{math} Changing the gauge, we subtract
\begin{math} \nabla \left ( \left ( 6 x - 2 x^{3} \right ) y \right ) \end{math} from~$A.$ Put~\(p = 1 - x^{2}\) and
\(b = 1 + x.\) In the left well we have \begin{math} A = \left ( -6 p y, 0 \right ) \end{math}
and~\begin{math} d_{-} = x - x^{3} / 3 + 2 / 3 + y^{2}. \end{math} Writing \(\Psi_{s} = \Psi_{-}^{-\mathrm{i} s},\)
we claim
\begin{align*}
  \Psi_{s} & = d_{-} + 2 s b p y + s^{2} \left ( D + Q y^{2} \right ) + \mathcal{O} \left ( s^{3} \right ), \\
  \log a_{0} & = \log \frac{2}{1 - x} + \frac{2 s y}{1 - x} + s^{2} \left ( b^{2} + Q / 4 \right ) + \mathcal{O}
    \left ( s^{2} y^{2} + \left \lvert s \right \rvert^{3} \right ),
\end{align*}
where the functions~$D, Q$ of~$x$ solve~\(D' = -2 b^{2} p,\) \begin{math} p Q' + 4 Q = -8 b^{2}, \end{math}
\begin{math} D \left ( -1 \right ) = Q \left ( -1 \right ) = 0. \end{math}

For the first line insert~\(Z = \nabla \Psi_{s} + s A\) in the eikonal equation~\(Z^{2} = V.\) We have
\begin{equation*}
  Z_{x} = p + s \left ( 2 ( b p )' y - 6 p y \right ) + s^{2} ( D' + Q' y^{2} ) + \mathcal{O}( s^{3} ), \qquad
  Z_{y} = 2 y + 2 s b p + 2 s^{2} Q y + \mathcal{O}( s^{3} ) .
\end{equation*}
With~\(p = b ( 2 - b )\) one finds~\begin{math} ( b p )' = p + b p' = p - 2 x b \end{math} and~\begin{math} 2 ( b p )' - 6 p = -4 p - 4 x b = -4 b. \end{math} The coefficient of~$s$
in~$Z^{2}$ is~\begin{math} 2 p ( -4 b y ) + 4 y ( 2 b p ) = 0. \end{math} The coefficient of~$s^{2}$ is
\begin{equation*}
  2 p ( D' + Q' y^{2} ) + 16 b^{2} y^{2} + 4 b^{2} p^{2} + 8 Q y^{2}
  = 2 p ( D' + 2 b^{2} p ) + 2 y^{2} ( p Q' + 4 Q + 8 b^{2} ) = 0 .
\end{equation*}
For the second line insert these expansions in the transport equation
\begin{math} 2 Z \cdot \nabla \log a_{0} = 4 - \operatorname{div} Z. \end{math} The number~$4$ is~$\operatorname{div} Z$ at the well, up to~\(\mathcal{O}( s^{3} ),\) since~\begin{math} D''( -1 ) = Q( -1 ) = 0. \end{math} At order
zero~\begin{math} 2 p / ( 1 - x ) = 2 b = 4 - ( p' + 2 ). \end{math} At order one both sides equal~$4 y,$ as
\begin{equation*}
  2 \Big( -4 b y \cdot \frac{1}{1 - x} + p \cdot \frac{2 y}{( 1 - x )^{2}} + 2 y \cdot \frac{2}{1 - x} \Big ) = \frac{2 y ( 4 - 2 b )}{1 - x} = 4 y, \qquad
  -\partial_{x} ( -4 b y ) = 4 y .
\end{equation*}
At order two and~$y = 0$ the left side is
\begin{equation*}
  2 \Big( \frac{D'}{1 - x} + p \big( 2 b + Q' / 4 \big ) + \frac{4 b p}{1 - x} \Big )
  = -4 b^{3} + 4 b p + p Q' / 2 + 8 b^{2},
\end{equation*}
and the right side is~\begin{math} -D'' - 2 Q = 4 b p + 2 b^{2} p' - 2 Q. \end{math} Here~\begin{math} 2 b^{2} p' = -4 x b^{2} = 4 b^{2} - 4 b^{3}. \end{math} The two sides are equal since~\begin{math} p Q' / 2 = -2 Q - 4 b^{2}. \end{math} By~\eqref{eq:transport-recursion} the coefficients are determined uniquely along the zero-field
flow, which proves both expansions.

We now evaluate the leading amplitude of the current at the critical point of the phase on the section~$x = 0.$ As~\begin{math} D'' \left ( -1 \right ) = Q \left ( -1 \right ) = 0, \end{math}
the well Hessian, hence the normalization, has no correction through order two. The reflection~$x \to - x$ exchanges the wells and reverses the sign of~$A,$
and~$y \to - y$ reverses the sign of~$A$ as well. Thus the phase at~$x = 0$ is \begin{math} \Psi_{-}^{\mathrm{i} s} + \Psi_{+}^{-\mathrm{i} s} = 2 \Psi_{s} \left ( 0, -y \right ). \end{math} Its critical point solves
\begin{equation*}
  4 y - 4 s + \mathcal{O} \left ( s^{2} \left \lvert y \right \rvert + \left \lvert s \right \rvert^{3} \right ) = 0,
\end{equation*}
i.e.\ \begin{math} y = s + \mathcal{O} \left ( s^3 \right ), \end{math} and its second derivative there is~\begin{math} 4 ( 1 + s^{2} Q( 0 ) ) + \mathcal{O}( s^{3} ). \end{math} At the critical point~\begin{math} Z_{ y } \left ( 0, -y \right ) = 0, \end{math} and the eikonal
equation gives \begin{math} Z_{x} \left(0,-y \right)=\sqrt{1+4 y^{2}}. \end{math}
By~\eqref{eq:leading-flux-symbol} the amplitude is proportional to~\begin{math} Z_{x} \end{math} times the square of~\begin{math} a_0, \end{math} divided by the root of the second derivative. Thus
\begin{equation*}
  \log \left| \frac{\beta_{1,0} \left(s \right)}{\beta_{1,0} \left(0 \right)} \right|=
    \tfrac{1}{2} \log \left(1+4 y^2 \right)+2 \log \frac{a_0 \left(0,-y \right)}{2} -
    \tfrac{1}{2} \log \left(1+s^2 Q \left(0 \right) \right)+\mathcal O \left(s^3 \right).
\end{equation*}
With~\(y=s+\mathcal O(s^3)\) and~\begin{math} \log ( a_{ 0 }( 0, -y ) / 2 ) = -2 s y + s^{ 2 } ( 1 + Q( 0 ) / 4 ) + \mathcal{O}( \lvert s \rvert^{ 3 } ), \end{math} the coefficient of~$s^{2}$ is
\begin{math} 2 + 2 \left ( -2 + 1 + Q \left ( 0 \right ) / 4 \right ) - Q \left ( 0 \right ) / 2 = 0. \end{math} Hence~\begin{math} c_{\gamma}=0. \end{math}

\smallskip\noindent\emph{The Airy transition for~\(m = 2\).}
For the rest of this subsection we take~\(m = 2.\) When~\(U\) is large and positive, \(F_{U}\) is
exponentially small near its first zero. We therefore estimate the error on the horizontal
line on which the maximum of~\(\left \lvert \mathrm{e}^{-Q} \right \rvert\) is smallest. Writing
this maximum as~\(\mathrm{e}^{-\mu_{Q}},\) we have
\[
  Q \left ( z \right ) \coloneqq z^{4} / 4 + U z^{2} / 2 - \mathrm {i} \Lambda z, \qquad \mu_{Q}
    \coloneqq \max_{s \in \mathbb {R}} \min_{y \in \mathbb {R}} \operatorname {Re} Q \left ( y +
    \mathrm {i} s \right ).
\]
\begin{proposition}\label{prop:log-expansion}
For the smooth family in Proposition~\ref{prop:smooth-flux} with~\(m = 2,\) on
\begin{math} U^2+\left\lvert \Lambda \right\rvert^{4/3} \le L \log \left(1/h \right) \end{math} with~\begin{math} L \end{math}
fixed, there are real polynomials~$P_{k a}$ such that for every~$N \geq 0,$
\begin{equation}\label{eq:smooth-expansion}
  \mathcal{G}_{ h } \coloneqq \frac{\mathrm{e}^{S_{ \rho } / h} \Delta_{ h }^{\mathrm{sgn}}}{K h^{1 / 4}}
    = F_{ U } \left ( \Lambda \right ) + \sum_{k = 1}^{ N } h^{k / 2} \sum_{a = 0}^{ 2 } P_{k a} \left ( U,
    \Lambda \right ) F_{ U }^{\left ( a \right )} \left ( \Lambda \right ) + R_{ N }.
\end{equation}
For
\(B \coloneqq 1 + \sqrt{\left \lvert U \right \rvert } + \left \lvert \Lambda \right \rvert^{1 / 3}\)
and~$j \ge 0$ we have
\begin{math} \left \lvert \partial_{\Lambda}^{j} R_{N} \right \rvert \leq C_{N, j, L} h^{\left ( N + 1 \right ) /
2} B^{6 \left ( N + 1 \right ) + j} \mathrm {e}^{-\mu_{Q}}. \end{math}
\end{proposition}
\begin{proof}
We rescale~\eqref{eq:smooth-quartic-integral} so that the phase becomes~$Q$ plus a small remainder, move the
path to the horizontal line that is optimal for~$Q,$ and expand the amplitude and the small remainder. The difficulty is
uniformity, since~$U, \Lambda$ and the integration variable may grow. A scaling argument handles this (Step 3). The higher moments are reduced to three in Step 4.

\smallskip\noindent\emph{Step 1: scaling and symmetrization.}
Put~\(t = h^{1 / 4},\) \(\rho = t^2 \sqrt{q_4} U,\)
\begin{math} \varepsilon = t^{3} q_{4}^{1 / 4} \Lambda / M_{*}, \end{math} $ z = t x $
in~\eqref{eq:smooth-quartic-integral}. This is the definition of the scaled parameters~\begin{math} U,\Lambda \end{math} for~$m = 2.$ We first average
\begin{math} a \left(z,\rho,\varepsilon,h \right) \end{math} with~\begin{math}a \left ( -z, \rho, -\varepsilon, h \right ).\end{math}
This leaves~\eqref{eq:smooth-quartic-integral} valid. Indeed~\(\Delta_{h}^{\mathrm {sgn}}\) is
even in the field by conjugation, and since \begin{math} \mathcal {S}, u \end{math} are even and~\(\beta\) is odd in~\(\varepsilon,\) the phase~$\mathcal{S} + P$
is unchanged when~\( ( z, \varepsilon ) \) is replaced by~\( ( -z, -\varepsilon ). \) The integral at~\(-\varepsilon,\) after the substitution~\(z \to - z,\) is therefore the integral
at~$ \varepsilon $ with the second amplitude.

\smallskip\noindent\emph{Step 2: the optimal horizontal line.}
Choose~$ s $ maximizing
\begin{equation}\label{eq:minimum-on-contour}
  \min_{y \in \mathbb{R}} \operatorname{Re} Q \left ( y + \mathrm{i} s \right ) = Q \left ( \mathrm{i}
    s \right ) - b^{ 2 } / 4, \qquad b = \left ( 3 s^{ 2 } - U \right )_{ + }.
\end{equation}
The formula follows from~\eqref{eq:shifted-contour} with~\(( u, \beta ) = ( U, \Lambda )\) and the completed square
\begin{equation*}
  \operatorname{Re} \left ( Q( y + \mathrm{i} s ) - Q( \mathrm{i} s ) \right ) = \tfrac{1}{4} \big( ( y^{2} + U - 3 s^{2} )^{2} - ( U - 3 s^{2} )^{2} \big ),
\end{equation*}
which is minimal at~\(y^{2} = b.\) For~\(3 s^{2} \geq U\) the right hand side of~\eqref{eq:minimum-on-contour} is \begin{math} -2 s^{4} + U s^{2} + \Lambda s - U^{2} / 4. \end{math}
It tends to~$-\infty$ as~\(\lvert s \rvert \to \infty,\) so a maximum exists. We compare the maximal value~$\mu_{Q}$ with the value at~$s = 0,$ which is at least~\(-U^{2} / 4.\) If the maximizer
satisfies~\(3 s^{2} \geq U,\) this gives~\begin{math} 2 s^4 \leq \lvert U \rvert s^2 + \lvert \Lambda \rvert \lvert s \rvert. \end{math} Otherwise~\(s^{ 2 } < U / 3.\) In both
cases \begin{math} \left\lvert s \right\rvert=\mathcal O \left(B \right), \end{math} and then
\begin{math} \left \lvert \mu_Q \right \rvert \leq C B^4 \leq C_L \log \left ( 1 / h \right ) \end{math} in the range of the proposition.
Thus~$\mathrm e^{\pm \mu_Q}$ is at most a fixed power of~\begin{math} 1 / h. \end{math} An error~\begin{math} \mathcal O(h^{N'}) \end{math}
in~\eqref{eq:smooth-quartic-integral} with~$ N' $ large is therefore admissible, also after division by~\(\mathrm{e}^{-\mu_{Q}}\) and after derivatives in~$\Lambda.$

We shift the path in~\eqref{eq:smooth-quartic-integral} to~\(x = y + \mathrm {i} s,\) \(\lvert y \rvert \leq r_{0} / t,\) after any fixed number
of~$\Lambda$ derivatives. By~\eqref{eq:normal-form-coefficients} the coefficients of~\(P( tx ) / h\) are~\begin{math} u / t^{2} = U + \mathcal{O}( 1 ) \end{math} and~\begin{math} \beta / t^{3} = \Lambda ( 1 + o( 1 ) ), \end{math}
and~\begin{math} ( \mathcal{S} - S_{\rho} ) / h = \mathcal{O}( \varepsilon^{2} / h ) = o( 1 ). \end{math} Hence for~\(x = y + \mathrm{i} \sigma\) with~\(\lvert \sigma \rvert \leq \lvert s \rvert\)
\begin{equation*}
  \operatorname{ Re } \left ( \mathcal{ S } - S_{ \rho } + P \left ( t x \right ) \right ) / h \geq c y^{ 4 } - C B^{ 4 } .
\end{equation*}
The vertical segments at~\(\lvert y \rvert = r_{0} / t\) and the part~\begin{math} \left \lvert y \right \rvert > \log^{ 2 } \left ( 1 / h \right ) \end{math} of the line thus give
\(\mathcal{O} \left ( h^{p} \right )\) for every~$p,$ since there~$c y^{4}$ exceeds~\(c \log^{8}( 1 / h )\) whereas~\begin{math} B^{4} = \mathcal{O}( \log( 1 / h ) ). \end{math}

We shall use the following estimate on the line, where~\(x = y + \mathrm{i} s\):
\begin{equation}\label{eq:p6-weighted}
  \int_{ \mathbb{ R } } \left ( B + \left \lvert x \right \rvert \right )^{ k } \mathrm{ e }^{ -\operatorname{ Re }
    Q \left ( x \right ) }\,\mathrm{ d } y \leq C_{ k } B^{ k } \mathrm{ e }^{ -\mu_{ Q } }.
\end{equation}
To prove it, distinguish~\(3 s^{2} \geq U\) and~\(3 s^{2} < U\) in the completed square. In both cases
\begin{equation*}
  4 \left ( \operatorname{ Re } Q \left ( y + \mathrm{ i } s \right ) - \mu_{ Q } \right ) = \left ( y^{ 2 } - b
    \right )^{ 2 } + 2 \left ( U - 3 s^{ 2 } \right )_{ + } y^{ 2 } \geq \left ( \left \lvert y \right \rvert -
    \sqrt{ b } \right )^{ 4 },
\end{equation*}
because~\begin{math} \lvert y^{2} - b \rvert = \lvert \lvert y \rvert - \sqrt{b} \rvert ( \lvert y \rvert + \sqrt{b} ) \geq ( \lvert y \rvert - \sqrt{b} )^{2}. \end{math}
On each half-line put~\(w = \left \lvert y \right \rvert - \sqrt{b}.\)
Since~\begin{math} \left \lvert s \right \rvert + \sqrt{b} = \mathcal{O} \left ( B \right ) \end{math} and~$B \geq 1,$ we
have~\begin{math} B + \left \lvert x \right \rvert \leq C B \left ( 1 + \left \lvert w \right \rvert \right ). \end{math}
The bound follows by integration against~\begin{math} \mathrm{ e }^{ -w^{ 4 } / 4 }\,\mathrm{ d } w. \end{math}

\smallskip\noindent\emph{Step 3: expansion of the amplitude and the remainder.}
Let
\begin{math} R = \left ( \mathcal{ S } - S_{ \rho } + P \left ( t x \right ) \right ) / t^{ 4 } - Q \left ( x \right ) \end{math}
be the difference between the exact and the limiting exponent. Explicitly
\begin{equation*}
  R = \frac{\mathcal{S} - S_{\rho}}{t^{4}} + \Big( \frac{u}{t^{2}} - U \Big ) \frac{x^{2}}{2} - \mathrm{i} \Big( \frac{\beta}{t^{3}} - \Lambda \Big ) x .
\end{equation*}
By~\eqref{eq:normal-form-coefficients} we have~\begin{math} \mathcal{S} - S_{\rho} = \mathcal{O}( \varepsilon^{2} ), \end{math} \begin{math} u - \rho / \sqrt{q_{4}} = \mathcal{O}( \rho^{2} + \varepsilon^{2} ) \end{math} and
\begin{math} \beta - \varepsilon M_{*} q_{4}^{-1 / 4} = \varepsilon\, \mathcal{O}( \lvert \rho \rvert + \varepsilon^{2} ), \end{math} with smooth functions on the right. Since~\(\rho = \mathcal{O}( t^{2} )\)
and~\(\varepsilon = \mathcal{O}( t^{3} )\) for bounded~$U, \Lambda,$ each correction in
\begin{math} \mathcal{ S } - S_{ \rho } + P \left ( t x \right ) - t^{ 4 } Q \left ( x \right ) \end{math} is of order at
least~$t^{ 6 }$ for bounded~\(x, U, \Lambda.\) Thus~\begin{math} R = t^{ 2 } r \left ( t, x, U, \Lambda \right ) \end{math}
with $r$ smooth there.

For growing arguments let~\(A = B + \left \lvert x \right \rvert.\) The function~$t^{4} R$ depends only on~\(z = t x,\) $\rho$ and~$\varepsilon.$ We
replace~\(\left ( t, x, U, \Lambda \right )\) by
\begin{math} \left ( t A, x / A, U / A^{ 2 }, \Lambda / A^{ 3 } \right ). \end{math} This leaves~\(z, \rho, \varepsilon\) unchanged, as~$\rho$ is a multiple of~$t^{2} U$ and~$\varepsilon$ of~\(t^{3} \Lambda.\) It
divides~$R$ by~$A^{4}.$ Thus, with~\(v = t A^{3},\)
\begin{equation*}
  R = A^{4} ( t A )^{2}\, r \left ( t A, x / A, U / A^{2}, \Lambda / A^{3} \right ) = v^{ 2 } r \left ( v / A^{ 2 }, x / A, U / A^{ 2 }, \Lambda / A^{ 3 } \right ).
\end{equation*}
By the definition of~$B$ the arguments~\begin{math} x / A, U / A^{2}, \Lambda / A^{3} \end{math} are bounded by one in modulus. For~\begin{math} \left \lvert y \right \rvert \leq \log^{2} \left ( 1 / h \right ) \end{math} we
have~\begin{math} A = \mathcal{O}( \log^{2}( 1 / h ) ), \end{math} hence~\(v = o \left ( 1 \right ).\) So~$r$ is evaluated in a fixed compact set.

Truncate the symbol~$a$ after~$h^{N}.$ As a function of~\begin{math} ( v, x / A, U / A^{2}, \Lambda / A^{3}, 1 / A ) \end{math} the amplitude is smooth too, since
\begin{math} z = ( v / A^{2} )( x / A ), \end{math} $\rho, \varepsilon$ are multiples of~\begin{math} ( v / A^{2} )^{2} U / A^{2} \end{math} and~\begin{math} (v/A^2)^3 \Lambda/A^3,\end{math} and~$h=(v/A^3)^4.$ Therefore all derivatives
of~$a \mathrm e^{-R}$ in~\(v,\Lambda\) with~$A$ fixed are bounded. The function is even in~$v.$ Indeed~$ v \mapsto - v $ means~$t \mapsto - t,$ which reverses~\begin{math} z,\varepsilon \end{math} and fixes~\begin{math} \rho,h, \end{math}
and both the phase and the averaged amplitude are invariant by Step 1. Taylor's formula in~\begin{math} v \end{math} at~\begin{math} v=0 \end{math} contains only even powers, and~\(v^{2k} = t^{2k} A^{6k}.\) Thus
\begin{equation*}
  a \mathrm{ e }^{ -R } / K = \sum_{ k = 0 }^{ N } t^{ 2 k } p_{ k } \left ( x, U, \Lambda \right ) + \mathcal{ O } \left (
    \left ( t A^{ 3 } \right )^{ 2 N + 2 } \right )
\end{equation*}
also after fixed~$\Lambda$ derivatives. This is at the same time the Taylor expansion in~$t$ at fixed~\(x, U, \Lambda.\) There each
of~\(z, \rho, \varepsilon, h\) is a monomial in~\(t, x, U, \Lambda,\) so the~$p_{k}$ are
polynomials. Moreover~\begin{math} p_{0} = a_{0}( 0, 0, 0 ) / K = 1, \end{math} and~\begin{math} p_{k} = \mathcal{O}( A^{6k} ). \end{math}

We integrate the remainder against~$\mathrm{e}^{-Q}$ and use~\eqref{eq:p6-weighted} with~\(k = 6 N + 6.\) As~\begin{math} t^{2 N + 2} = h^{\left ( N + 1 \right ) / 2}, \end{math} this gives the claimed bound
on~$R_{N}$ for~$j = 0.$ Each~$\Lambda$ derivative falling on~$\mathrm{e}^{-Q}$ contributes the factor~$\mathrm{i} x,$ hence one more power of~$B.$

\smallskip\noindent\emph{Step 4: reduction to three moments.}
Write the polynomial contributions in terms of the moments
\begin{math} M_{j} = \int_{\mathbb{R} + \mathrm{i} s} x^{j} \mathrm{e}^{-Q \left ( x \right )}\,\mathrm{d} x. \end{math} They
satisfy
\begin{equation*}
  M_{0} = F_{U}, \quad M_{1} = -\mathrm{i} F_{U}', \quad M_{2} = -F_{U}'', \qquad M_{j + 3} = j M_{j
    - 1} - U M_{j + 1} + \mathrm{i} \Lambda M_{j}, \quad j \geq 0,
\end{equation*}
where the first term is omitted for~$j = 0.$ For the first three identities translate the line back
to~$\mathbb{R},$ where~\begin{math} M_{0} = \int \mathrm{e}^{-x^{4} / 4 - U x^{2} / 2 + \mathrm{i} \Lambda x}\,\mathrm{d} x = F_{U}( \Lambda ), \end{math} and differentiate in~$\Lambda.$ The recurrence follows by
integrating \begin{math} \left ( x^{j} \mathrm{e}^{-Q} \right )' = ( j x^{j - 1} - x^{j} ( x^{3} + U x - \mathrm{i} \Lambda ) ) \mathrm{e}^{-Q}. \end{math}
By induction every~$M_{j}$ is a combination of~\begin{math} F_{U}, F_{U}', F_{U}'' \end{math} with coefficients polynomial in~$U, \Lambda.$ Since~$\mathcal{G}_{h}$ is~\begin{math} \int a \mathrm{e}^{-R - Q}\,\mathrm{d} x / K \end{math} up
to the negligible errors, and~\(\mathcal{G}_{h}, F_{U}^{( a )}\) are real, taking real parts gives~\eqref{eq:smooth-expansion} with real polynomials~\(P_{ka}.\)
\end{proof}

\begin{proposition}\label{prop:airy-shift}
Under the assumptions of Theorem~\ref{thm:log-window} with~$m = 2$ put
\begin{math} c_{U} = 1 / \left ( 4 \left ( 3 U \right )^{2 / 3} \right ). \end{math} The first positive crossings are
simple and, for each fixed~$j \geq 1,$
\begin{equation}\label{eq:airy-correction}
  \varepsilon_{j} = \frac{2 \rho^{3 / 2}}{3 \sqrt{3} M_{*} \sqrt{q_{4}}} + \frac{\left ( 3 q_{4} \rho
    \right )^{1 / 6}}{M_{*}} h^{2 / 3} \left ( \zeta_{j} - 2 c_{U} + 4 \zeta_{j}^{2} c_{U}^{2} + \mathcal{O}_{j}
    \left ( c_{U}^{3} \right ) \right ).
\end{equation}
The expansion in parentheses continues to all orders in~$c_{U}.$
\end{proposition}

\begin{proof}
We first show that near the critical field both~$F_{U}$ and the normalized signed gap have an expansion in Airy functions in powers of the small
parameter~$c_{U}$ (Steps 1--2). We then exclude zeros at smaller fields (Step 3) and solve for the zeros (Step 4). Here~$U \to \infty$ with~\begin{math} U^{2} = \mathcal{O}( \log( 1 / h ) ), \end{math}
by~\begin{math} L = U^{m / ( m - 1 )} = U^{2} \end{math} in~\eqref{eq:transition-scales}.

\smallskip\noindent\emph{Step 1: the expansion of~$F_{U}$.}
Put~\(s_{c} \coloneqq \sqrt{U / 3},\) \(\Lambda_{c} \coloneqq 2 s_{c}^{3},\)
\begin{math} \zeta = \left ( \Lambda - \Lambda_{c} \right ) / \left ( 3 s_{c} \right )^{1 / 3} \end{math} and
\begin{math} A_{0} \left ( \zeta \right ) = \operatorname{Ai} \left ( -\zeta \right ). \end{math}
At~\(\Lambda = \Lambda_{c}\) the first two derivatives of~$Q$ vanish at~$\mathrm{i} s_{c}.$ We use~\eqref{eq:shifted-contour} for~$Q$ at the height~$s_{c}.$ The quadratic term vanishes, and the
coefficient of the linear term is~\begin{math} \Lambda - U s_{c} + s_{c}^{3} = \Lambda - \Lambda_{c}. \end{math}
For~\begin{math} x = \left ( 3 s_{c} \right )^{-1 / 3} y \end{math} we have~\begin{math} s_{c} x^{3} = y^{3} / 3 \end{math} and~\begin{math} x^{4} / 4 = y^{4} / ( 4 ( 3 s_{c} )^{4 / 3} ) = c_{U} y^{4}, \end{math} as~\begin{math} 3 s_{c} = ( 3U )^{1 / 2}. \end{math} Hence, exactly,
\begin{equation*}
  Q \left ( \mathrm{i} s_{c} + x \right ) - Q \left ( \mathrm{i} s_{c} \right ) = c_{U} y^{4} +
    \mathrm{i} \left ( y^{3} / 3 - \zeta y \right ).
\end{equation*}
This has the form used in Step 7 of the proof of Theorem~\ref{thm:transition} for~$m = 2,$ with~$c_{U}$ in place of~$\delta.$ We rotate the ends to the path~$\Gamma$ in~\eqref{eq:airy-moments} as there. We claim that for
both~\(J = F_{U}\) and the normalized signed gap \(J = \mathcal{G}_{h}\)
of~\eqref{eq:smooth-expansion}, uniformly in~$C^{1}$ on compact~$\zeta$-intervals,
\begin{equation}\label{eq:p6-airy-series}
  \frac{\left ( 3 s_{c} \right )^{1 / 3} \mathrm{e}^{Q \left ( \mathrm{i} s_{c} \right )}}{2 \pi} J
    \left ( \Lambda \right ) = \sum_{k = 0}^{N} \frac{\left ( -c_{U} \right )^{k}}{k!} A_{0}^{\left ( 4 k
    \right )} \left ( \zeta \right ) + \mathcal{O}_{N} \left ( c_{U}^{N + 1} \right ).
\end{equation}
Consider~\(J = F_{U}.\) On the rays~\(\operatorname{Re} y^{4} \geq 0,\) so Taylor expansion
of~\(\mathrm{e}^{-c_{U} y^{4}}\) has error at most
\begin{math} \left ( c_{U} \left \lvert y \right \rvert^{4} \right )^{N + 1} / \left ( N + 1 \right )!. \end{math}
The~$k$th term contains the moment of order~$4k$ in~\eqref{eq:airy-moments}, which is~\(A_{0}^{( 4k )}\) since~\(( -\mathrm{i} )^{4k} = 1.\) The error is integrated against the cubic exponential,
which decays since
\begin{math} \operatorname{Re} \left ( -\mathrm{i} y^{3} \right ) \leq - c \left \lvert y \right \rvert^{3} \end{math} on the rays. A derivative in~$\zeta$ only adds a factor~$\mathrm{i} y.$

\smallskip\noindent\emph{Step 2: the expansion of~$\mathcal{G}_{h}$.}
We compare~$\mathcal{G}_{h}$ with~$F_{U}$ by Proposition~\ref{prop:log-expansion} with~$N = 0,$ which bounds~$R_{0}$ and~\(\partial_{\Lambda} R_{0}\)
by~\begin{math} C \sqrt{h}\, B^{7} \mathrm{e}^{-\mu_{Q}}. \end{math} As~\(3 s_{c}^{2} = U\), the number~$b$ in~\eqref{eq:minimum-on-contour} vanishes at~\(s = s_{c},\) so
\begin{math} \mu_{Q} \geq Q \left ( \mathrm{i} s_{c} \right ). \end{math} After the normalization in~\eqref{eq:p6-airy-series} the error contains the
product~\begin{math} \mathrm{e}^{Q( \mathrm{i} s_{c} )} \mathrm{e}^{-\mu_{Q}} \leq 1. \end{math} The derivative~\begin{math} \partial_{\zeta} = ( 3 s_{c} )^{1 / 3} \partial_{\Lambda} \end{math} and the derivative of~\(\mathrm{e}^{Q( \mathrm{i} s_{c} )}\) cost only powers of~$U.$ The normalized error in~$C^{1}$
is~\begin{math} \mathcal{O} \left ( \sqrt{h}\,U^{C} \right ). \end{math} It is smaller than any fixed power of~$c_{U}$
since~\begin{math} U^{2} = \mathcal{O} \left ( \log \left ( 1 / h \right ) \right ). \end{math} This proves~\eqref{eq:p6-airy-series} for~\(J = \mathcal{G}_{h}.\)

\smallskip\noindent\emph{Step 3: no earlier zeros.}
For~\(0 \leq \Lambda < \Lambda_{c}\) let~$s'$ be the root
of~\begin{math} U s' - \left ( s' \right )^{3} = \Lambda \end{math} in~\([0, s_{c} ).\) We claim
\begin{math} \mu_{Q} = Q \left ( \mathrm{i} s' \right ). \end{math} In~\eqref{eq:minimum-on-contour} we may
take~$s \geq 0,$ since~$\Lambda \geq 0$ and only the term~$\Lambda s$ is odd in~$s.$ On~\(\left [ 0, s_{c} \right ]\) we have~$b = 0,$ and the derivative
of the function~\begin{math} Q( \mathrm{i} s ) = s^{4} / 4 - U s^{2} / 2 + \Lambda s \end{math} is~\(s^{3} - U s + \Lambda.\) It decreases from~$\Lambda$ to~\(\Lambda - \Lambda_{c} < 0\) and vanishes at~$s'.$ For~$s \geq s_{c}$ the
derivative is \(\Lambda + 2 U s - 8 s^{3}.\) It equals~\(\Lambda - \Lambda_{c} < 0\) at~$s_{c}$ and decreases thereafter. So the maximum is attained at~$s'.$

By the Gaussian calculation in Step 8 of the proof of Theorem~\ref{thm:transition} for~$m = 2,$ with
\begin{math} \left ( h, u, \beta \right ) = \left ( 1, U, \Lambda \right ) \end{math} and amplitude one, we have for~\(\zeta \to - \infty,\)
\begin{equation*}
  \mathrm{e}^{\mu_{Q}} F_{U} \left ( \Lambda \right ) \sim \sqrt{\frac{2 \pi}{U - 3 \left ( s'
    \right )^{2}}} \geq \sqrt{\frac{2 \pi}{U}} .
\end{equation*}
That calculation needs only that the coefficients~\(\mathcal{O}( \lvert \zeta \rvert^{-3 / 4} )\) and~\(\mathcal{O}( c_{U} / \lvert \zeta \rvert )\) of the cubic and quartic terms tend to zero.
The normalized error~\begin{math} \mathrm{e}^{\mu_{Q}} R_{0} = \mathcal{O}( \sqrt{h}\, B^{6} ) \end{math} in~\eqref{eq:smooth-expansion} is much smaller than~\(U^{-1 / 2},\)
since~\(B = \mathcal{O} \left ( \sqrt{U} \right )\)
and~\begin{math} U^{2} = \mathcal{O} \left ( \log \left ( 1 / h \right ) \right ). \end{math} We may take the constant~$L$ in Proposition~\ref{prop:log-expansion} so large
that~\eqref{eq:smooth-expansion} holds for all~$\Lambda$ from~$0$ up to any fixed~$\zeta.$ Hence there is~$Z$ such that~\(\mathcal{G}_{h} > 0\) for~$\Lambda \geq 0,$ \(\zeta \leq - Z,\) and small~$h.$
On~\([-Z, \zeta_{1} )\) the leading term~$A_{0}$ of~\eqref{eq:p6-airy-series} is positive, so there are no zeros except near~$\zeta_{1}.$

\smallskip\noindent\emph{Step 4: the zeros.}
As~\begin{math} A_{0}' \left ( \zeta_{j} \right ) \neq 0, \end{math} the $C^{1}$ convergence in~\eqref{eq:p6-airy-series} gives a unique simple
zero~\(\zeta_{j} + d\) near~$\zeta_{j}$ and excludes zeros between these neighborhoods.
We insert \begin{math} d = \sum_{k = 1}^{N} D_{k} c_{U}^{k} \end{math} in the truncated expansion. The coefficient of~\(c_{U}^{k}\) is~\begin{math} A_0'( \zeta_j ) D_k \end{math} plus terms
containing only~\begin{math} D_1,\ldots,D_{k-1}. \end{math} Setting it to zero determines~\begin{math} D_k \end{math} successively. At this approximate zero the left side of~\eqref{eq:p6-airy-series}
is~\begin{math} \mathcal {O}_{j, N} \left ( c_{U}^{N + 1} \right ), \end{math} and its derivative is bounded away from zero, so by the mean value theorem the distance to the exact zero is
\begin{math} \mathcal O_{j,N} \left(c_U^{N+1} \right). \end{math} This gives an expansion to all orders.

For the first two coefficients differentiate the Airy equation~\begin{math} A_{0}'' = -\zeta A_{0}. \end{math} By Leibniz' rule, for~$k \geq 1,$
\begin{equation*}
  A_{0}^{\left ( k + 2 \right )} = -\zeta A_{0}^{\left ( k \right )} - k A_{0}^{\left ( k - 1 \right )},
    \qquad \frac{\left ( A_{0}^{\left ( 4 \right )}, A_{0}^{\left ( 5 \right )}, A_{0}^{\left ( 8 \right )}
    \right )}{A_{0}'} \left ( \zeta_{j} \right ) = \left ( -2, \zeta_{j}^{2}, -12 \zeta_{j}^{2} \right ).
\end{equation*}
Indeed at~$\zeta_{j}$ the derivatives of orders~\(0, 2, 3, 4, 5, 6\) are~\begin{math} 0, 0, -\zeta_{j}, -2, \zeta_{j}^{2}, 6 \zeta_{j} \end{math} times~\(A_{0}',\) and
\begin{math} A_{0}^{( 8 )} = -\zeta_{j} A_{0}^{( 6 )} - 6 A_{0}^{( 5 )}. \end{math}
Truncating the expansion at order two gives
\begin{math} A_{0} - c_{U} A_{0}^{\left ( 4 \right )} + c_{U}^{2} A_{0}^{\left ( 8 \right )} / 2 \end{math}
at~\(\zeta_{j} + d.\) Since~\begin{math} d = \mathcal{O}_{j} \left ( c_{U} \right ) \end{math}
and~\begin{math} A_{0} \left ( \zeta_{j} \right ) = A_{0}'' \left ( \zeta_{j} \right ) = 0, \end{math} its value is
\begin{equation*}
  dA_{0}' - c_{U} \big( A_{0}^{\left ( 4 \right )} + d A_{0}^{\left ( 5 \right )} \big ) + \tfrac{1}{2}
    c_{U}^{2} A_{0}^{\left ( 8 \right )} + \mathcal{O}_{j} \left ( c_{U}^{3} \right ),
\end{equation*}
with all derivatives now taken at the Airy zero~$\zeta_{j}$ of Theorem~\ref{thm:log-window}.
Dividing by~$A_{0}'$ we get
\begin{math} d + 2 c_{U} - \zeta_{j}^{2} c_{U} d - 6 \zeta_{j}^{2} c_{U}^{2} = \mathcal{O}_{j} \left ( c_{U}^{3} \right ). \end{math}
Inserting~\begin{math} d = -2 c_{U} + \mathcal{O}_{j} \left ( c_{U}^{2} \right ) \end{math} in the third term gives
\begin{math} d = -2 c_{U} + 4 \zeta_{j}^{2} c_{U}^{2} + \mathcal{O}_{j} \left ( c_{U}^{3} \right ). \end{math}

It remains to return
to~\begin{math} \Lambda = \Lambda_{c} + \left ( 3 s_{c} \right )^{1 / 3} \left ( \zeta_{j} + d \right ) \end{math} and
then to the field by the scaling~\begin{math} \varepsilon = h^{3 / 4} q_{4}^{1 / 4} \Lambda / M_{*}, \end{math} \begin{math} U = \rho / ( h q_{4} )^{1 / 2} \end{math} before~\eqref{quartic}. We have
\begin{equation*}
  \frac{h^{3 / 4} q_{4}^{1 / 4}}{M_{*}} \cdot 2 \Big( \frac{U}{3} \Big )^{3 / 2} = \frac{2 \rho^{3 / 2}}{3 \sqrt3\, M_{*} \sqrt{q_{4}}}, \qquad
  \frac{h^{3 / 4} q_{4}^{1 / 4}}{M_{*}} ( 3 U )^{1 / 6} = \frac{( 3 q_{4} \rho )^{1 / 6}}{M_{*}} h^{2 / 3} ,
\end{equation*}
which gives~\eqref{eq:airy-correction}.
\end{proof}

This proves Theorem~\ref{thm:log-window} for~$m = 2.$ Indeed divide~\eqref{eq:airy-correction} by~\begin{math} \varepsilon_{\rho} = \rho^{3 / 2} / ( M_{*} \sqrt{q_{4}} ). \end{math} The first term
becomes~\begin{math} \kappa_{2} = 2 / ( 3 \sqrt3 ). \end{math} With~\begin{math} L = \rho^{2} / ( q_{4} h ) \end{math} the factor in front of the parenthesis becomes~\begin{math} 3^{1 / 6} L^{-2 / 3}, \end{math} which is~\begin{math} ( ( p - 2 ) / ( 2 b_{2} ) )^{1 / 3} L^{-2 / 3} \end{math} for~$p = 4,$ \(b_{2} = 3^{-1 / 2}.\) The
corrections are~\begin{math} \mathcal{O}_{j}( c_{U} L^{-2 / 3} ) = \mathcal{O}_{j}( L^{-1} ), \end{math} as~\begin{math} c_{U} \asymp U^{-2 / 3} = L^{-1 / 3}. \end{math} For finite regularity see
Proposition~\ref{prop:finite-airy}.

\smallskip\noindent\emph{Spacings of the zeros of~$F_{U}$ for~$m = 2$.}
We record a consequence for the zeros~\(\Lambda_{j}( U )\) of~$F_{U}.$ With~\(\Lambda_{0} \equiv 0\)
and~\begin{math} d_{j} \coloneqq \Lambda_{j} - \Lambda_{j - 1}, \end{math} the spacings~$d_{j}$ increase strictly
in~$U.$ For~\(k > j \geq 1\) both~\(d_{k} / d_{j}\) and~\(\Lambda_{k} / \Lambda_{j}\) decrease
strictly. In particular
\begin{equation*}
  1 < \frac{\Lambda_{k}}{\Lambda_{j}} < \frac{2 k - 1}{2 j - 1}, \qquad \frac{\zeta_{k} - \zeta_{k -
    1}}{\zeta_{j} - \zeta_{j - 1}} < \frac{d_{k}}{d_{j}} < 1 \quad \left ( j \geq 2 \right ).
\end{equation*}
All bounds are sharp. For~$k > 1$ the spacing~$d_{k}$ equals~$d_{1}$ at precisely one value
of~$U.$

We first compute the limits at~$\pm \infty.$ By~\eqref{tails},
\begin{math} \sqrt{\left \lvert U \right \rvert } \Lambda_{j} \to \left ( j - \tfrac{1}{2} \right ) \pi \end{math}
as~\(U \to - \infty,\) these being the zeros of the limiting cosine. As~$U \to + \infty$ the expansion~\eqref{eq:p6-airy-series} for~$F_{U}$ gives
\begin{math} \Lambda_{j} \sim 2 \left ( U / 3 \right )^{3 / 2} \end{math} and
\begin{math} d_{j} \sim \left ( 3 U \right )^{1 / 6} \left ( \zeta_{j} - \zeta_{j - 1} \right ) \end{math}
for~$j \geq 2.$ Hence~\(\Lambda_{k} / \Lambda_{j}\) has the limits~\begin{math} ( 2k - 1 ) / ( 2j - 1 ) \end{math} and~$1.$ For~$j \geq 2$ the ratio~\(d_{k} / d_{j}\) has the limits~$1$ and~\begin{math} ( \zeta_{k} - \zeta_{k - 1} ) / ( \zeta_{j} - \zeta_{j - 1} ). \end{math}
Finally~\(d_{k} / d_{1}\) has the limits~\(\pi / ( \pi / 2 ) = 2\) and~$0,$ respectively. All assertions thus follow from the claimed strict monotonicity, which we now prove.

Put~\(p_{j} \coloneqq \Lambda_{j}'.\) Subtracting the equation~\begin{math} \Lambda_{j}'' = 2 p_{j}^{3} - U p_{j} / 2 - \Lambda_{j} / 4 \end{math} in~\eqref{eq:zero-motion} for~$j$ and~$j - 1$ (for~\(\Lambda_{0} = 0\) it is trivially true) and
factoring~\begin{math} p_{j}^{3} - p_{j - 1}^{3} \end{math} we get
\begin{equation*}
  d_{j}'' = A_{j} d_{j}' - d_{j} / 4, \qquad A_{j} \coloneqq 2 \left ( p_{j}^{2} + p_{j} p_{j - 1} +
    p_{j - 1}^{2} \right ) - U / 2.
\end{equation*}
At a stationary point of~$d_{j}$ we have~\begin{math} d_{j}'' = -d_{j} / 4 < 0, \end{math} so every stationary point is a strict maximum. A function with this property that tends to~$\infty$ at~$+\infty$ has no stationary point and no
point of negative derivative, since otherwise it would have to pass through a local minimum before rising. Thus~\(d_{j}' > 0,\) i.e.\ \begin{math} p_{j} > p_{j - 1} \geq 0. \end{math} For~$k > j$ this gives~\(p_{k} > p_{j}\) and~\begin{math} p_{k - 1} \geq p_{j} > p_{j - 1}, \end{math}
so~\(A_{k} > A_{j}.\)

Let~$k > j$ and~\begin{math} W = d_{j}' d_{k} - d_{j} d_{k}'. \end{math} In~\begin{math} W' = d_{j}'' d_{k} - d_{j} d_{k}'' \end{math} the terms~\(d_{j} d_{k} / 4\) cancel, and
\begin{equation*}
  W' - A_{k} W = \left ( A_{j} - A_{k} \right ) d_{j}' d_{k} < 0.
\end{equation*}
Hence~\begin{math} \exp( -\int_{0}^{U} A_{k} )\, W \end{math} is strictly decreasing. We show that it tends to zero at~$+\infty.$
For~$i \geq 1$ we have~\(p_{i} > 0\) and~\(p_{i}' > 0\) by the discussion after~\eqref{eq:zero-motion}, so the first equation in~\eqref{eq:zero-motion} gives~\begin{math} p_{i} ( 2 p_{i}^{2} - U / 2 ) > \Lambda_{i} / 4 > 0, \end{math} that is~\(4 p_{i}^{2} > U.\)
Since~$k \geq 2,$ this applies to~$p_{k}$ and~\(p_{k - 1},\) and~\begin{math} A_{k} > 2 \cdot 3 U / 4 - U / 2 = U \end{math} for~$U > 0.$ As~$\Lambda_{i}$ is convex and positive,
\begin{math} \Lambda_{i}( 2U ) \geq \Lambda_{i}( U ) + U p_{i}( U ), \end{math} so
\begin{equation*}
  p_{i} \left ( U \right ) \leq \Lambda_{i} \left ( 2 U \right ) / U = \mathcal{O} \left ( \sqrt{U} \right )
\end{equation*}
as~$U \to \infty.$ With~\begin{math} d_{i} = \mathcal{O}( U^{3 / 2} ) \end{math} this gives~\(W = \mathcal{O} \left ( U^{2} \right ).\) Multiplication
by~\begin{math} \exp \left ( -\int_{0}^{U} A_{k} \right ) \leq \mathrm{e}^{-U^{2} / 2} \end{math} for~$U > 0$
therefore gives a strictly decreasing product with limit zero. Hence~$W > 0$ on~$\mathbb{R}$
and~\begin{math} \left ( d_{k} / d_{j} \right )' = -W / d_{j}^{2} < 0. \end{math}

For the ratios~\(\Lambda_{k} / \Lambda_{j}\) sum the inequalities~\begin{math} d_{i}' d_{l} - d_{i} d_{l}' > 0 \end{math} over~\(1 \leq i \leq j < l \leq k.\) Since~\(\sum_{i \leq j} d_{i} = \Lambda_{j}\) and~\begin{math} \sum_{j < l \leq k} d_{l} = \Lambda_{k} - \Lambda_{j}, \end{math} this
gives
\begin{equation*}
  \Lambda_{j}' ( \Lambda_{k} - \Lambda_{j} ) - \Lambda_{j} ( \Lambda_{k}' - \Lambda_{j}' ) = \Lambda_{j}' \Lambda_{k} - \Lambda_{j} \Lambda_{k}' > 0,
\end{equation*}
proving the assertion for~\(\Lambda_{k} / \Lambda_{j}.\)

\subsection{The first transition at higher order}\label{sec:higher-threshold}
For~$m > 2$ the first crossings in Theorems~\ref{thm:transition}
and~\ref{thm:log-window} depend on the parity of~$m.$
Consider analytic data with~$\rho > 0$ small and fixed.
When~$m$ is even the first crossings are simple and occur a distance
of order~\(h^{2 / 3}\) above~$\varepsilon_{c}.$ When~$m$ is odd
the corresponding distance is~\(\mathcal{O}_{j} \left ( h \right )\) and the first
coincidence can be a quadratic contact along a sequence~$h\downarrow0.$

This subsection contains the proofs of these statements, of Theorem~\ref{thm:transition} for~$m > 2$ and of Theorem~\ref{thm:log-window} for~$m > 2.$ The plan is as follows.
We rescale the reduced phase, so that near the transition it is a small perturbation of the polynomial~$P_{t}$ in~\eqref{eq:transition-phase}. For~$P_{t}$ we construct explicit paths on which the minimum of the
real part is attained only at saddles, first for even and then for odd~$m.$ For even~$m$ two saddles on the imaginary axis merge at~\(t = \kappa_{m},\) as in the quartic case. For odd~$m$ the saddle on the imaginary axis
persists and is overtaken by two saddles off the axis. From these paths we read off the asymptotics of the signed gap for~$t$ near~$\kappa_{m}$ and below. The remaining fields are treated at the end.

\smallskip\noindent\emph{The phase on the scale of the transition.}
The choice of units in~\eqref{eq:transition-scales} balances three
terms of the section phase. Indeed, for~\(p = 2 m,\)
\(r = a_{\rho} z\) and~\(\varepsilon = \varepsilon_{\rho} t,\)
\begin{equation*}
 \frac{1}{h}\left ( \frac{q_{2m}r^{p}}{p} + \frac{\rho r^{2}}{2}
                  -\mathrm{i}M_{*}\varepsilon r\right )
 =L P_{t}( z ), \qquad
 L = \frac{\rho a_{\rho}^{2}}{h}, \qquad
 P_{t}( z ) = \frac{z^{p}}{p} + \frac{z^{2}}{2} - \mathrm{i}tz.
\end{equation*}
Here we used~\begin{math} \rho = q_{2 m} a_{\rho}^{p - 2} \end{math} and
\(M_{*} \varepsilon_{\rho} = \rho a_{\rho},\) cf.~\eqref{eq:transition-phase}. The large parameter is~$L.$ For fixed~$\rho$ it is a multiple of~$1 / h.$

For analytic data the
Gaussian integration in Steps 5--7 of the proof of Lemma~\ref{lem:quartic-normal-form}, which did not use~$m = 2$ except in the choice of the coordinate~$z,$
gives~\eqref{eq:smooth-higher-integral} with the exact reduced phase~$f$ and the variable~$r.$ The error is
exponentially small, also after differentiation,
since at the reference parameter the real part of the phase exceeds~$S_{*}$ on the boundary.
For smooth data we use Proposition~\ref{prop:smooth-flux}. In either case we average the amplitude with its reflected conjugate~\(\overline{\widetilde{a}( -\bar{r} )}.\) For bounded~$z, t$ we claim
\begin{equation}\label{eq:scaled-higher}
  Q_{t} \left ( z \right ) = \frac{f \left ( a_{\rho} z, \rho, \varepsilon_{\rho} t \right ) -
    S_{\rho}}{\rho a_{\rho}^{2}} = P_{t} \left ( z \right ) + \mathcal{O} \left ( a_{\rho}^{2} \right ), \qquad
    Q_{t} \left ( -\bar{z} \right ) = \overline{Q_{t} \left ( z \right )} \quad \left ( t \in \mathbb{R}
    \right ).
\end{equation}
The estimate holds with derivatives in~$z, t.$ The symmetry is the one of~$f$ in \S\ref{sec:quartic-normal-form}. For the estimate consider first zero field. By~\eqref{eq:section-expansion}, smoothness and evenness in~$r,$ the error after the two terms
in~\eqref{cost} is \begin{math} \mathcal{O} \left ( r^{p + 2} + \rho r^{4} + \rho^{2} r^{2} \right ). \end{math} The field enters through~\begin{math} \varepsilon f_{\varepsilon}( r, \rho, 0 ) = \mathrm{i} \varepsilon \Theta( X_{\rho}( r ) ), \end{math} which is odd in~$r$ with leading
term~\(-\mathrm{i} M_{*} \varepsilon r,\) and through terms of order~$\varepsilon^{2}.$ So the field adds
\begin{equation*}
  -\mathrm{i} M_{*} \varepsilon r + \mathcal{O} \left ( \left \lvert \varepsilon r \right \rvert \left ( \rho+
  r^{2} \right ) + \varepsilon^{2} \right ).
\end{equation*}
Divide by~\(\rho a_{\rho}^{2}\) and substitute the above expressions for
$r, \varepsilon.$ For bounded~$z, t$ the five error terms, in order,
are bounded by constants times
\begin{equation*}
  \frac{a_{\rho}^{p}}{\rho}, \qquad a_{\rho}^{2}, \qquad \rho, \qquad \rho + a_{\rho}^{2}, \qquad
    \rho.
\end{equation*}
Since~\begin{math} \rho = q_{2m} a_{\rho}^{p - 2} \end{math} and~$p \geq 6,$ each is~\(\mathcal{O} \left ( a_{\rho}^{2} \right ),\) proving~\eqref{eq:scaled-higher}. By Cauchy's estimate it holds with~$z$ derivatives, and the~$t$ derivatives are treated in the same way.
The same Taylor expansions show that~\(Q_{t}( z )\) depends smoothly on~$a_{\rho}$ down to~$a_{\rho}=0,$ where it equals~\begin{math}P_t(z).\end{math}

After~$r = a_\rho z$ the exponent is~\(-L Q_t \left(z \right).\) The interval of integration is~$\lvert z \rvert \leq r_0/a_\rho,$ which grows as~\(\rho \rightarrow 0.\) On its real points the error terms above, at zero field, are at
most~\begin{math} C r_0^2 ( \lvert z \rvert^p+z^2 ), \end{math} because~$ a_\rho \lvert z \rvert \le r_0. $ The field contributes to the real part only~\begin{math} \mathcal O(\varepsilon^2), \end{math} since~\begin{math} \operatorname{Re} f \end{math} is even in~$ \varepsilon $ on the real axis. For small~$r_0$ therefore
\begin{equation}\label{eq:p6-tail}
  \operatorname{Re} Q_t \left( z \right) \geq (1 - \vartheta) \Big( \frac{\lvert z \rvert^p}{p} + \frac{z^2}{2} \Big) - C \rho \qquad ( z \in \mathbb{R},\ \lvert z \rvert \leq r_0 / a_\rho )
\end{equation}
with a small constant~$\vartheta > 0.$ We thus need only a large
fixed interval in~\begin{math} z. \end{math} The contour changes below take place in a bounded region, and the paths are joined to the real tails
where the real part is large.

In Theorem~\ref{thm:log-window} the data are smooth and $L=\mathcal{O} \left(\log \left(1/h \right) \right).$ We check that~\eqref{eq:smooth-higher-integral} is accurate enough. Since~\begin{math} \varepsilon=\mathcal O(\rho a_\rho) \end{math} for bounded~$t,$
\(\varepsilon^{2} = \mathcal{O} \left ( \rho h L \right ),\) so the condition of Proposition~\ref{prop:smooth-flux} holds. The integral is of size~\(\mathrm{e}^{-L q}\) with a bounded critical
value~$q,$ up to powers of~$h.$ Extraction of this factor multiplies the error by at most~\begin{math} \mathrm{e}^{L \lvert q \rvert} = h^{-\mathcal{O} \left ( 1 \right )}. \end{math}
Thus~\eqref{eq:smooth-higher-integral} suffices to any fixed precision, also with
derivatives, by choosing~$N$ large. Moreover~\(a_{\rho}^{2}\) is then smaller than any fixed
power of~$1 / L$ since \begin{math} q_{2 m} a_{\rho}^{p} = h L. \end{math} The difference between~$P_{t}$ and~$Q_{t}$ is then negligible in~\eqref{eq:higher-first}.

\smallskip\noindent\emph{From~$P_{t}$ to~$Q_{t}$.}
We construct paths for~$P_{t}$ along which only critical points minimize the real part, with positive second derivative there. We now explain once how such a path is modified for~$Q_{t}.$ Let~$\gamma( \sigma )$ parametrize the path for~$P_{t}$ and let~\(z_{0} = \gamma( 0 )\) be a simple saddle on it. By~\eqref{eq:scaled-higher}
and the implicit function theorem~$Q_{t}$ has a unique saddle~$z_{0}'$ near~$z_{0},$ with~\begin{math} z_{0}' - z_{0} = \mathcal{O}( a_{\rho}^{2} ). \end{math} Take a cutoff~\(\chi_{0}( \sigma )\) equal to one near~$\sigma = 0$ and put
\begin{equation*}
  \widetilde{\gamma}( \sigma ) = \gamma( \sigma ) + \chi_{0}( \sigma ) ( z_{0}' - z_{0} ) .
\end{equation*}
The function~$\operatorname{Re} Q_t(\widetilde{\gamma}(\sigma))$ is stationary at~$\sigma = 0$ and close in~\begin{math} C^2 \end{math} to~\(\operatorname{Re} P_t(\gamma(\sigma)),\) whose second derivative at zero is positive. So it has a nondegenerate strict local minimum at zero, on an interval that does not depend on~$\rho.$ On the remaining compact part the
strict inequality persists by uniform convergence, and the tails are controlled by the
bound~\eqref{eq:p6-tail}. If~$ z_{0} $ lies on the imaginary axis, so does~\(z_0',\) by the symmetry in~\eqref{eq:scaled-higher} and uniqueness. All this is uniform for~$ t $ in compact sets on which the saddles used are simple. Lemma~\ref{lem:p6-saddle} with~\(\eta=L\) then applies.

Small~$ t $ need no special path. For~$t=0$ the only minimum of~\begin{math} P_{0} = z^{p} / p + z^{2} / 2 \end{math} on the real axis is zero, and it is nondegenerate. For small~$t$ the same argument
applies on the horizontal line through the continued saddle~$\mathrm{i} b,$ $b \approx t.$

\smallskip\noindent\emph{Even~$m$.}
The saddles~$\mathrm{i} b$ of~$P_{t}$ in~\eqref{eq:transition-phase} on the positive imaginary axis satisfy~\(t = b - b^{p - 1}.\) The right hand side increases on~\([0, b_{m}]\) to its maximum~$\kappa_{m}$ and then decreases. For~\(0 < t \leq \kappa_{m}\) we use the saddle with
\(0 < b \leq b_{m},\) so that~\begin{math} ( p - 1 ) b^{p - 2} \leq 1. \end{math} Follow the real axis from the left to~$-b,$ replace~\(\left [ -b, b \right ]\) by the upper
semicircle of radius~$b,$ and continue on the real axis.
For~\begin{math} z = b \mathrm{e}^{\mathrm{i} \left ( \pi / 2 - \theta \right )}, \end{math} \(\lvert \theta \rvert \leq \pi / 2,\) put
\begin{math} s = \cos \theta \in \left [ 0, 1 \right ]. \end{math} Then
\begin{equation*}
  \operatorname{Re} z^{p} = b^{p} \cos( p \pi / 2 - p \theta ) = b^{p} \cos( p \theta ), \qquad \operatorname{Re} z^{2} = b^{2} ( 1 - 2 s^{2} ), \qquad \operatorname{Re}( -\mathrm{i} t z ) = t b s .
\end{equation*}
Subtract the values at~$\theta = 0$ and insert~\(t = b - b^{p - 1}.\) We get
\begin{equation*}
  \operatorname{Re} \big( P_{t} \left ( z \right ) - P_{t} \left ( \mathrm{i} b \right ) \big ) = b^{2}
    \left ( 1 - s \right ) \left ( s + b^{p - 2} \right ) - \frac{b^{p}}{p} \left ( 1 - \cos \left ( p
    \theta \right ) \right ).
\end{equation*}
This is strictly positive off the saddle, even at~\(b = b_{m}.\) To see this, note that~\(k = p / 4\) is an integer for even~$m,$ and~\(\lvert \sin( k x ) \rvert \leq k \lvert \sin x \rvert\) for integers~$k.$ With~$x = 2 \theta$
this gives~\begin{math} \left \lvert \sin \left ( p \theta / 2 \right ) \right \rvert \leq \left ( p / 4 \right ) \left \lvert
\sin \left ( 2 \theta \right ) \right \rvert. \end{math}
Consequently, for~\(0 \leq s < 1,\)
\begin{equation*}
  \frac{1 - \cos( p \theta )}{p} = \frac{2 \sin^{2}( p \theta / 2 )}{p} \leq \frac{p}{8} \sin^{2}( 2 \theta )
  = \frac{p}{2} \left ( 1 - s^{2} \right ) s^{2} < \left ( 1 - s \right ) \left ( 1 + \left ( p - 1 \right ) s \right ) .
\end{equation*}
The last inequality holds since~\begin{math} ( 1 + s ) s^{2} / 2 \leq s^{2}, \end{math} and~\begin{math} 1 + ( p - 1 ) s - p s^{2} = ( 1 - s )( 1 + p s ) > 0. \end{math}
Multiplying by~$b^{p}$ and using~\begin{math} \left ( p - 1 \right ) b^{p - 2} \leq 1 \end{math} we find that the subtracted term is less than~\begin{math} b^{2} ( 1 - s )( b^{p - 2} + s ). \end{math} On both real tails the real part~\begin{math} \lvert z \rvert^{p} / p + z^{2} / 2 \end{math}
increases outwards. Thus~$\mathrm{i} b$ is the unique minimum on the path. For~\(b < b_{m}\) it is nondegenerate: the second derivative along the horizontal direction is~\begin{math} P_{t}''( \mathrm{i} b ) = 1 - ( p - 1 ) b^{p - 2} > 0. \end{math}

\emph{The double saddle.} At~\(t = \kappa_{m}\) the saddle is double. For~$Q_{t}$ we have to solve
\begin{math} Q_{t}' \left ( \mathrm{i} b \right ) = Q_{t}'' \left ( \mathrm{i} b \right ) = 0 \end{math} for~$b, t,$
where primes denote~$z$-derivatives. By~\eqref{eq:scaled-higher}~$Q_{t}$ is real on the imaginary axis. Hence~\(Q_{t}'( \mathrm{i} b )\) is purely imaginary and~\(Q_{t}''( \mathrm{i} b )\) is
real, and we have two real equations for two real unknowns. At~\(a_{\rho} = 0\) they hold at~\(( b_{m}, \kappa_{m} ).\) There \(\partial_{t} P_{t}' = -\mathrm{i},\) \(\partial_{t} P_{t}'' = 0\)
and, since~\begin{math} ( p - 1 ) b_{m}^{p - 2} = 1 \end{math} and~\(\mathrm{i}^{p - 3} = \mathrm{i}\) for~\(p \in 4 \mathbb{N},\)
\begin{equation*}
  P_{t}''' \left ( \mathrm{i} b_{m} \right ) = ( p - 1 )( p - 2 ) ( \mathrm{i} b_{m} )^{p - 3} = \mathrm{i} \left ( p - 2 \right ) / b_{m} \neq 0 .
\end{equation*}
So the first equation has zero derivative in~$ b $ and nonzero derivative in~$t,$ the second has nonzero derivative in~$b,$ and the Jacobian is invertible. The
implicit function theorem gives a unique nearby
solution~\(z_{c} = \mathrm{i} b_{c},\ t_{c} = \kappa_{m} + \mathcal{O} \left( a_{\rho}^{2} \right).\)
Define~\begin{math} d,c > 0 \end{math} by
\[
  \partial_t Q_{t_c}' \left(z_c \right)=-\mathrm i d,\qquad Q_{t_c}''' \left(z_c
    \right)=2 \mathrm i c^3,\qquad d=1+\mathcal O \left(a_\rho^2 \right),\quad 2 c^3=
    \left(p-2 \right)/b_m+\mathcal O \left(a_\rho^2 \right).
\]
Here and below~\begin{math} \partial_t \end{math} is taken before evaluation at~\begin{math} t_{ c }. \end{math}

\emph{The path near the double saddle.} The semicircle is tangent to the horizontal at~\(z_c.\) There the quadratic term vanishes at~\begin{math} t = t_{c} \end{math} and the cubic term~\begin{math} (\mathrm{i} c^3/3)(z-z_c)^3 \end{math} is imaginary on the horizontal, so it gives no decay. We turn
the path downwards. Near~\begin{math} z_{ c } \end{math} take two rays pointing downwards at a small fixed angle \begin{math} \varphi > 0 \end{math} to the
horizontal. At the
limiting double saddle the real part of the phase, minus its value at~\begin{math} z_{c}, \end{math} at displacement
\begin{math} r \mathrm e^{-\mathrm i \theta} \end{math} to the right is
\begin{equation}\label{eq:p6-cubic}
  \operatorname{Re} \Big(\frac{\mathrm i c^3}{3} r^3 \mathrm e^{-3 \mathrm i \theta} \Big)+\mathcal O(r^4)=\frac{c^3 r^3}{3} \sin(3 \theta)+\mathcal O(r^4),
\end{equation}
which is at least~\begin{math} c' r^{3} \end{math} on the ray~$\theta = \varphi.$ The rays join the semicircle at a small fixed radius~\begin{math} r_{1} \end{math} within the region of strict inequality. Indeed the angular derivative of the real part is
\(c^3 r^3 \cos \left(3 \theta \right)+\mathcal O \left(r^4 \right) > 0\) between the
semicircle, where~\begin{math} \theta=\mathcal O(r), \end{math} and the ray. So on the arc of radius~\begin{math} r_{1} \end{math} connecting them the real part is at least its value on the semicircle, which is strictly larger than the value at~$z_{c}.$ For the left ray reflect
in the imaginary axis. For~\(Q_{t_{c}}\) translate this piece of the path by~\begin{math} z_{c} - \mathrm{i} b_{m} = \mathcal{O}( a_{\rho}^{2} ). \end{math} Since~\(Q_{t_{c}}'\) and~\(Q_{t_{c}}''\) vanish
at~$z_{c},$ \eqref{eq:p6-cubic} holds with the exact constant~$c,$ and the strict inequalities on the rest of the path persist for small~$\rho.$

\emph{Below the critical field.} Let~\(t < t_{c}\) be close to~$t_{c}$ and write~\(\delta = t_{c} - t.\) Taylor
expansion of~$Q_{t}'$ at~\(( z_{c}, t_{c} )\) gives
\begin{equation*}
  Q_{t}'( z ) = \mathrm{i} d \delta + \mathrm{i} c^{3} ( z - z_{c} )^{2} + \mathcal{O} \big( \delta^{2} + \delta \lvert z - z_{c} \rvert + \lvert z - z_{c} \rvert^{3} \big ) .
\end{equation*}
So there are two saddles~\begin{math} z_{c} \pm \mathrm{i} \sqrt{d \delta / c^{3}} + \mathcal{O}( \delta ) \end{math} on the imaginary axis. The one with~\(b < b_{m}\) is the lower one,
\begin{math} z_{-} = z_{c} - \mathrm {i} \sqrt {d \delta / c^{3}} + \mathcal {O} \left ( \delta \right ). \end{math}
Translate the rays to this saddle. The second derivative there is real and equal to~\begin{math} Q_{t}''( z_{-} ) = 2 \mathrm{i} c^{3} ( z_{-} - z_{c} ) + \mathcal{O}( \delta ) = 2 \sqrt{c^{3} d\, \delta} + \mathcal{O}( \delta ). \end{math}
At displacement~\begin{math} w=r \mathrm e^{-\mathrm i \varphi} \end{math} the quadratic term has real part~\begin{math} \tfrac{1}{2} Q_t''(z_-) r^2 \cos(2 \varphi) \end{math} and the cubic term~\(\tfrac{1}{3} c^3 r^3 \sin(3 \varphi) (1+\mathcal O(\sqrt\delta)).\) Both are positive. For
small~\begin{math} r \end{math} and~\begin{math} \delta \end{math} this gives a lower bound
\begin{math} c'(\sqrt\delta\,r^2+r^3) \end{math} for the increase of the real part.
Multiply by~\begin{math} L \end{math} and put~\(r=(L\sqrt\delta)^{-1/2}u.\) Then
\[
 L\sqrt\delta\,r^2=u^2,\qquad
 Lr^3=(L^{2/3}\delta)^{-3/4}u^3.
\]
Thus when~\begin{math} L^{2/3}\delta \rightarrow+\infty \end{math} the cubic term tends to zero
on bounded sets in~\begin{math} u, \end{math} and the integrand is bounded by a Gaussian~$\mathrm e^{-c' u^2}$
on both rays. By dominated convergence the integral over the two rays, normalized by its value at~\begin{math}z_-,\end{math} is asymptotic to
the integral of~\begin{math}\exp(-\tfrac{1}{2} L Q_t''(z_-) w^2).\end{math} The rays can be rotated to the real line, as~\begin{math} \cos(2 \theta) > 0 \end{math} for~\begin{math} 0 \le \theta \le \varphi. \end{math} This gives the positive leading term~\begin{math} ( 2 \pi / ( L Q_{t}''( z_{-} ) ) )^{1 / 2} a_{\rho} \widetilde{a}_{0}. \end{math} The amplitude is close to~\begin{math} \widetilde{a}_{0}( 0, 0, 0 ) > 0. \end{math} For~$\delta$ bounded below, i.e.\ for~\(0 \leq t \leq t_{c} - \delta_{0},\)
Lemma~\ref{lem:p6-saddle} on the semicircle, or on the horizontal line for small~$t,$ gives the same conclusion uniformly in~$t.$

At a fixed~\(t < t_{c}\) close to~$t_{c}$ we also need the relative error~\(\mathcal{O}( 1 / L )\) stated in Theorem~\ref{thm:transition}. Lemma~\ref{lem:p6-saddle} does not allow a corner of the path at the
saddle, so we round it off. Follow the horizontal line through~$z_{-}$ up to a small distance~$r_{2}$ that may depend on~$t,$ then the arc of radius~$r_{2}$ about~$z_{-}$ down to the ray, and take the mirror image on the left. By the symmetry in~\eqref{eq:scaled-higher} \(Q_t''(z_-)\) is real and~\(Q_{t}'''(z_{-})\) is purely imaginary.
At the displacement~\begin{math} r \mathrm{e}^{-\mathrm{i} \theta}, \end{math} $0 \le \theta \le \varphi,$ the real part therefore increases by
\begin{equation*}
  \tfrac{1}{2} Q_{t}''( z_{-} ) r^{2} \cos( 2 \theta ) + \tfrac{1}{6} \lvert Q_{t}'''( z_{-} ) \rvert r^{3} \sin( 3 \theta ) + \mathcal{O}( r^{4} )
 \geq \tfrac{1}{4} Q_{t}''( z_{-} ) \cos( 2 \varphi ) r^{2} > 0 \qquad ( 0 < r \leq r_{2} )
\end{equation*}
if~$r_{2}$ is small. Thus~$z_{-}$ is the only minimum on the new path, it is nondegenerate, and the lemma applies.

Together:
\begin{equation}\label{eq:p6-positive}
  \Delta_h^{\mathrm{sgn}} > 0 \quad \text{for } 0 \leq t \leq t_c - Z L^{-2/3}, \quad \text{if } Z \text{ and } L \text{ are large and } \rho \text{ is small.}
\end{equation}

\emph{The Airy scale.} To see the two scales at the transition, write~\(\Delta z = z - z_{c}\) and~\(\Delta t = t - t_{c}.\) Subtracting
the value at~$z_{c}$ at the \emph{same}~$t$ cancels all terms depending on~$t$ alone. By the
double-root equations the terms~$\Delta z$ and~\(( \Delta z )^{2}\) are absent at~\(t = t_{c},\) and
\begin{equation*}
  Q_{t} \left ( z \right ) - Q_{t} \left ( z_{c} \right ) = -\mathrm {i} d\, \Delta t\, \Delta z +
    \tfrac {\mathrm {i} c^{3}}{3} \left ( \Delta z \right )^{3} + \mathcal {O} \big( \left \lvert \Delta z
    \right \rvert^{4} + \left \lvert \Delta t \right \rvert \, \left \lvert \Delta z \right \rvert^{2} +
    \left \lvert \Delta t \right \rvert^{2} \left \lvert \Delta z \right \rvert \big ).
\end{equation*}
After multiplication by~$L$ both leading terms are of order one if~\(L \left \lvert \Delta z \right \rvert^{3} \asymp 1\)
and~\begin{math} L \left \lvert \Delta t\, \Delta z \right \rvert \asymp 1. \end{math} For bounded~$\zeta$ we therefore put
\begin{equation*}
  t = t_{c} + \left ( c / d \right ) L^{-2 / 3} \zeta, \qquad z = z_{c} + v / \left ( c L^{1 / 3}
    \right ).
\end{equation*}
Then
\begin{equation*}
  L \left ( Q_{t} \left ( z \right ) - Q_{t} \left ( z_{c} \right ) \right ) = \mathrm {i} \left (
v^{3} / 3 - \zeta v \right ) + \mathcal {O} \left ( L^{-1 / 3} \left ( \left \lvert v \right \rvert + \left \lvert
v \right \rvert^{2} + \left \lvert v \right \rvert^{4} \right ) \right ),
\end{equation*}
also after one~$\zeta$ derivative. On the rays the cubic term gives the
bound~\begin{math} C \exp \left ( -c' \left \lvert v \right \rvert^{3} + C \left \lvert v \right \rvert \right ) \end{math} for the integrand,
if the fixed neighborhood of~$z_{c}$ is small, because there~\begin{math} L^{-1 / 3} \lvert v \rvert^{4} = c \lvert \Delta z \rvert\, \lvert v \rvert^{3} \end{math} is a small multiple of~\(\lvert v \rvert^{3}.\) The bound holds also when the Taylor remainder
is multiplied by any number in~\(\left [ 0, 1 \right ].\) We can therefore write the difference between the integrand and its cubic approximation as an integral along the segment between the exponents, and integrate it over the rays with an
error~\(\mathcal{O}( L^{-1 / 3} ).\) The amplitude varies by~\begin{math} \mathcal{O}( a_{\rho} L^{-1 / 3} \lvert v \rvert ) \end{math} and has corrections of order~$h.$ Outside the neighborhood the integrand is exponentially small in~$L.$ As~\begin{math} \mathrm{d} r = a_{\rho}\,\mathrm{d} z = a_{\rho}\,\mathrm{d} v / ( c L^{1 / 3} ), \end{math}
the case~$k = 0$ of~\eqref{eq:airy-moments} gives
\begin{equation*}
  \frac {c L^{1 / 3} \mathrm {e}^{S_{\rho} / h + L Q_{t} \left ( z_{c} \right )}
    \Delta_{h}^{\mathrm {sgn}}}{2 \pi a_{\rho} \widetilde{a}_{0} \left ( a_{\rho} z_{c}, \rho,
    \varepsilon_{\rho} t_{c} \right )} = \operatorname {Ai} \left ( -\zeta \right ) + \mathcal {O}_{C^{1}} \left (
    L^{-1 / 3} \right ).
\end{equation*}
The denominator is real by symmetry and positive by continuity.

This has three consequences. First, at~$\zeta = 0$ and fixed~$\rho$ we obtain the critical formula in Theorem~\ref{thm:transition} for even~$m,$ with~\(\varepsilon_{c} = \varepsilon_{\rho} t_{c},\) \begin{math} T = S_{\rho} + \rho a_{\rho}^{2} Q_{t_{c}}( z_{c} ) \end{math} and the power~\(h^{1 / 3}\) from~\(L^{-1 / 3}.\)
Second, the signed gap is positive for~$\zeta \leq - Z$ by~\eqref{eq:p6-positive}, after changing~$Z$ by a constant factor, and on~\([-Z, \zeta_{1} )\) the Airy function is positive, so there are no zeros before the one near~$\zeta_{1}.$ Third, the zeros of~\(\operatorname{Ai}( -\zeta )\) are simple, so by~$C^{1}$ convergence the~$j$th crossing is simple and
\begin{equation*}
  \varepsilon_{j} / \varepsilon_{\rho} = t_{c} + \left ( c / d \right ) \zeta_{j} L^{-2 / 3} + \mathcal {O}_{j}
  \left ( L^{-1} \right ).
\end{equation*}
For smooth data~\begin{math} t_{c} = \kappa_{m} + \mathcal{O}( a_{\rho}^{2} ) \end{math} and~\begin{math} c / d = ( ( p - 2 ) / ( 2 b_{m} ) )^{1 / 3} + \mathcal{O}( a_{\rho}^{2} ), \end{math} where~\(a_{\rho}^{2}\) is smaller than any power of~$1 / L.$ This is~\eqref{eq:higher-first} for even~$m.$

\emph{Slightly above the critical field.} Let~\(\tau = t - t_{c} > 0\) be small and fixed. Now the two saddles near~$z_{c}$ are approximately~\(z_{c} \pm \sqrt{d \tau / c^{3}},\) at the same height to leading order. Put~\(z = z_{c} + \ell v,\) \(\ell = \sqrt {d \tau / c^{3}},\)
so that~\(c^{3} \ell^{3} = d \tau \ell.\)
After subtraction of~\(Q_{t} \left ( z_{c} \right )\) and division by~$d \tau \ell$ the phase is
\begin{math} \mathrm {i} \left ( v^{3} / 3 - v \right ) + \mathcal {O} \left ( \sqrt {\tau} \right ) \end{math} on compact sets, with derivatives. The saddles of the cubic part are~\(v = \pm 1,\) with values~\(\mp 2 \mathrm{i} / 3.\) We need a path through both on which they are the only minima. For
$\lvert x \rvert \leq 2$ take
\begin{equation*}
  v = x - \mathrm {i} \eta \left ( x^{2} - 1 \right )
\end{equation*}
with small~\begin{math} \eta > 0. \end{math} It lies above the horizontal between the saddles and below it outside. With~\begin{math} w=\eta (x^2 - 1) \end{math} and~\begin{math} v=x-\mathrm{i} w \end{math} we have
\[
  \operatorname{Re} \big(\mathrm i (v^3/3-v) \big)=-\operatorname{Im} (v^3/3-v)=x^2 w-w-w^3/3
=\eta \left(x^2 - 1 \right)^2 \left(1-\eta^2 \left(x^2 - 1 \right)/3 \right) .
\]
For~\begin{math} \lvert x \rvert \leq 2 \end{math} and small~$ \eta $ the last factor is positive. So there are
just two minima, at~$ \pm 1,$ and they are nondegenerate. For~\begin{math} \left\lvert x \right\rvert \geq 2 \end{math} continue by the rays
$v=x-3 \mathrm i \eta \left\lvert x \right\rvert/2,$ which match at~\begin{math} \lvert x \rvert=2. \end{math} They have the angle~\begin{math} \varphi \end{math} with~\begin{math} \tan \varphi=3 \eta/2, \end{math} and we choose the rays used before with this~$\varphi.$ There~$w = 3 \eta \lvert x \rvert / 2,$ and the real
part~\begin{math} w ( x^2 - 1 ) - w^3 / 3 \end{math} is bounded below by~$c' \left \lvert x \right \rvert^{3}.$ The perturbation
is~\begin{math} \mathcal O \left(\sqrt{\tau}\,\left\lvert x \right\rvert^4 \right),\end{math} by the displayed error terms. Up to a small fixed
distance from~$z_c$ the quantity~\begin{math} \sqrt\tau\, \lvert x \rvert \leq C \ell \lvert v \rvert = C \lvert z - z_{c} \rvert \end{math} is small, so the perturbation is at most~\(\tfrac{1}{2} c' \lvert x \rvert^{3}.\) Beyond that distance we follow the semicircle and the real axis as before, where the real part is larger by a fixed constant if~$\tau$ is small.

The exact saddles are near~\(v = \pm 1,\) and we translate the path to them as explained for~$Q_{t}.$ They are exchanged by~\(z \to - \bar{z},\) so they have the same height. Thus the two continued saddles dominate. The imaginary parts of the critical values are opposite and nonzero,
since~\(Q_{t}( z_{c} )\) is real and the cubic values are~\(\mp 2 \mathrm {i} / 3.\)

\smallskip\noindent\emph{Odd~$m$.}
Now~\(( \mathrm{i} b )^{p} = -b^{p}\) and the equation for a saddle~$\mathrm{i} b$ is~\(t = b + b^{p - 1}.\) The right hand side is increasing, so there is one such saddle for each~$t > 0,$ and it stays simple:
\begin{math} P_{t}''( \mathrm{i} b ) = 1 + ( p - 1 ) b^{p - 2} > 0. \end{math} We locate the
two saddles that compete with it. We shall see that the transition occurs before~\(b^{p - 2}\) reaches~\(7 / 10.\) It therefore suffices to take \begin{math} 0 < b^{p - 2} \leq 7 / 10, \end{math} which is a range~\(0 < t \leq t_{\max}\) of~$t.$ Write
\begin{equation*}
  G \left ( R, \theta \right ) = \operatorname {Re} P_{t} \left ( R \mathrm {e}^{\mathrm {i} \theta}
    \right ) = R^{2} \left ( 1 / 2 - s^{2} \right ) + t R s + R^{p} \cos \left ( p \theta \right ) / p,
    \qquad s = \sin \theta.
\end{equation*}

\emph{The path.} In the first quadrant take the arc of radius~$b$ from the angle~$\pi / 2$ down to $\pi / 4,$ go out radially
to a radius~$R \geq b,$ follow the circle of radius~$R$ down to the angle~\(\gamma = \pi / \left ( 2 p \right ),\) then go
out along this ray. Complete by reflection across the imaginary axis. The radius~$R$ of the outer arc will be chosen later. The value at the axial saddle is
\begin{equation}\label{eq:p6-axial}
  P_{t}( \mathrm{i} b ) = -\frac{b^{p}}{p} - \frac{b^{2}}{2} + t b = \frac{b^{2}}{2} + \Big( 1 - \frac1p \Big ) b^{p} .
\end{equation}
Inserting~\(t = b + b^{p - 1}\) in~$G,$ the first arc has
\begin{equation*}
  G \left ( b, \theta \right ) - P_{t} \left ( \mathrm {i} b \right ) = b^{2} \left ( 1 - s \right ) \left (
    s - b^{p - 2} \right ) + b^{p} \left ( 1 + \cos \left ( p \theta \right ) \right ) / p > 0 \qquad
    \left ( \pi / 4 \leq \theta < \pi / 2 \right ),
\end{equation*}
since~\begin{math} s \geq 1 / \sqrt2 > 7 / 10 \geq b^{p - 2}. \end{math}
At the angles~$\pi / 4$ and~$\gamma$ of the two radial pieces~\(\cos \left ( p \theta \right ) = 0,\) the first because~\(p / 4 = m / 2\) is half an odd integer. There~\begin{math} G = R^{2} ( 1 / 2 - s^{2} ) + t R s \end{math} with~\(s^{2} \leq 1 / 2,\) which increases with~$R.$ So both radial pieces increase outwards. We can
return from the last ray to the real axis on a large circle
since~\(\cos \left ( p \theta \right ) \geq 0\) and~\(\cos \left ( 2 \theta \right ) > 0\)
for~\(0 \leq \theta \leq \gamma,\) so the real part is large there.

It follows that the minimum of~$\operatorname{Re} P_{t}$ on the first arc and the first radial piece is attained only at~$\mathrm{i} b.$ On the outer arc and the last ray it is the minimum over the outer arc. It remains to choose~$R$ and study the outer arc~\(\gamma \leq \theta \leq \pi / 4.\)
Put \begin{math} \alpha_{0} = 3 \pi / \left ( 4 p - 6 \right ) \end{math} and
\begin{math} R_{0} = \left ( 2 - 2 \sin \alpha_{0} \right )^{1 / \left ( 2 p - 4 \right )}. \end{math} As~$p \geq 6$ we have~\(\alpha_{0} \leq \pi / 6.\)

\emph{The outer arc for~$t \leq R_{0}$.} Here take~$R = t,$ which is at least~$b.$ We claim
\begin{equation*}
  G \left ( t, \theta \right ) > t^{2} / 2 \geq P_{t} \left ( \mathrm{i} b \right ) \qquad ( \gamma \leq \theta \leq \pi / 4 ) .
\end{equation*}
The second inequality follows from~\begin{math} t^{2} / 2 = b^{2} / 2 + b^{p} + b^{2p - 2} / 2 \end{math} and~\eqref{eq:p6-axial}. For the first,
\begin{equation*}
  G( t, \theta ) - t^{2} / 2 = t^{2} s ( 1 - s ) + t^{p} \cos( p \theta ) / p \geq \frac{t^{2}}{p} \big( p s ( 1 - s ) - R_{0}^{p - 2} \big ) .
\end{equation*}
We show~\begin{math} p s \left ( 1 - s \right ) > R_{0}^{p - 2} = \sqrt{2 - 2 \sin \alpha_{0}}. \end{math} The left side is concave in~$s,$ so it is enough to check the endpoints~$s = \sin \gamma$ and~\(s = 1 / \sqrt2.\)
For~$p = 6$ we have~\(\alpha_{0} = \pi / 6,\) and the right hand side is one, while the left side is~\begin{math} 6 \sin 15^{\circ} ( 1 - \sin 15^{\circ} ) > 1.15 \end{math} and~\begin{math} 6 ( \sqrt2 - 1 ) / 2 > 1.24. \end{math}
For~$p \geq 10$ the right side is less than~$\sqrt{2}.$ At~\(s = 1 / \sqrt2\) the left side is at least~\begin{math} 10 ( \sqrt2 - 1 ) / 2 > 2. \end{math} At~$s = \sin \gamma$ we use \(\sin \alpha_{0} > \sin \gamma\) and
\begin{equation*}
  p \sin \gamma \sqrt{1 - \sin \gamma} > \sqrt{2} .
\end{equation*}
Its left hand side equals~\begin{math} \tfrac{\pi}{2} \tfrac{\sin \gamma}{\gamma} \sqrt{1 - \sin \gamma} \end{math} and increases with~$p$ from its value~\(1.436\ldots\) at~\(p = 10,\) and~\(\sqrt2 = 1.414\ldots.\) Therefore
\begin{math} p \sin \gamma ( 1 - \sin \gamma ) > \sqrt{2 ( 1 - \sin \gamma )} > \sqrt{2 - 2 \sin \alpha_{0}}. \end{math} So for~$t \leq R_{0}$ the only minimum on the path is~$\mathrm{i} b.$

\emph{The outer saddle for~$t \geq R_{0}$.} Here we choose~$R$ so that the outer arc passes through a saddle
\(w = R \mathrm{e}^{\mathrm{i} \alpha}\) of the model phase~$P_{t}$
in~\eqref{eq:transition-phase}. We solve the saddle equation \(w^{p - 1} + w = \mathrm{i} t\) with~$\alpha$ as parameter. Its real part gives~\begin{math} R^{p - 2} = -\cos \alpha / \cos( ( p - 1 ) \alpha ), \end{math} and its imaginary part divided by~$R$ gives~\begin{math} t / R = \sin \alpha + R^{p - 2} \sin( ( p - 1 ) \alpha ). \end{math} Dividing
the equation by~$w$ gives
\begin{equation}\label{eq:p6-power}
  w^{p - 2} = R^{p - 2} \mathrm{e}^{\mathrm{i} ( p - 2 ) \alpha} = \nu \sin \alpha - 1 + \mathrm{i} \nu \cos \alpha, \qquad \nu = t / R .
\end{equation}
Taking the modulus we obtain
\begin{equation}\label{eq:outer-saddle}
  \nu = t / R = \sin \alpha - \cos \alpha \tan \left ( \left ( p - 1 \right ) \alpha \right ), \quad D =
    R^{p - 2} = \left ( 1 + \nu^{2} - 2 \nu \sin \alpha \right )^{1 / 2}, \quad \frac{\pi}{2 \left ( p
    - 1 \right )} < \alpha \leq \alpha_{0}.
\end{equation}
In this range~\begin{math} ( p - 1 ) \alpha \in ( \pi / 2, \pi ), \end{math} so the cosine is negative, as needed for~\(R^{p - 2} > 0,\) and~\begin{math} \tan( ( p - 1 ) \alpha ) < 0. \end{math}
At~\(\alpha = \alpha_{0}\) we have~\begin{math} ( p - 1 ) \alpha_{0} = 3 \pi / 4 + \alpha_{0} / 2 \end{math} and~\begin{math} \tan( ( p - 1 ) \alpha_{0} ) = -\tan( \pi / 4 - \alpha_{0} / 2 ) = -( 1 - \sin \alpha_{0} ) / \cos \alpha_{0}, \end{math} so~$\nu = 1.$ As~$\alpha$ decreases to~\(\pi / ( 2p - 2 ),\) $\nu$ increases strictly to infinity, since
\begin{equation*}
  \frac{\mathrm{d} \nu}{\mathrm{d} \alpha} = \cos \alpha + \sin \alpha \tan( ( p - 1 ) \alpha ) - \frac{( p - 1 ) \cos \alpha}{\cos^{2}( ( p - 1 ) \alpha )} < 0 .
\end{equation*}
Then~\begin{math} D^{2} = 1 + \nu ( \nu - 2 \sin \alpha ) \end{math} increases too, as~\(2 \sin \alpha \leq 1 \leq \nu\) and~$\sin \alpha$ decreases. Hence~$D, R$ and~$t = \nu R$ increase strictly, starting at \begin{math} R_{0}^{p - 2}, R_{0}, R_{0}, \end{math} respectively. For
each~$t \geq R_{0}$ there is thus exactly one such~$\alpha.$ In particular~\(R \geq R_{0} \geq 1 > b,\) where~\(R_{0} \geq 1\) since~\(\sin \alpha_{0} \leq 1 / 2.\)

\emph{The minimum on the outer arc.} We verify that for~$R = \lvert w \rvert$ the minimum of~\(G( R, \cdot )\) on~\([\gamma, \pi / 4]\) is attained only at~$\theta = \alpha,$ that is at~$w.$
First let~\begin{math} \theta \in \left [ \gamma, \pi / p \right ]. \end{math} We have~\(\gamma < \alpha \leq \alpha_{0} \leq \pi / p\) for~$p \geq 6.$ The angular derivative of~$G$ divided by~$R^{2}$ is
\begin{equation*}
  B \left ( \theta \right ) - D \sin \left ( p \theta \right ), \qquad B \left ( \theta \right ) = \nu
    \cos \theta - \sin \left ( 2 \theta \right ) = \cos \theta\, ( \nu - 2 \sin \theta ).
\end{equation*}
At~$\gamma$ it is negative. Indeed~\(\sin( p \gamma ) = 1\) and
\begin{equation*}
  D \geq \nu - \sin \alpha > \nu - 2 \sin \gamma \geq B( \gamma ) .
\end{equation*}
The first inequality is~\begin{math} D^{2} \geq ( \nu - \sin \alpha )^{2}, \end{math} and the second holds since~\(\alpha \leq \alpha_{0} \leq 2 \gamma\) and~\(\sin( 2 \gamma ) < 2 \sin \gamma.\) In the
open interval~$B > 0,$ as~\(\nu \geq 1 > 2 \sin \theta\) for~\(\theta < \pi / 6.\) So the angular derivative has the sign of~\(1 - D q( \theta )\) with~\(q = \sin( p \theta ) / B.\) We claim that~$q$ has at most one turning point, a
maximum. The numerator of its derivative is~\begin{math} N = p \cos( p \theta ) B - \sin( p \theta ) B', \end{math} and
\begin{equation*}
  N' = -\sin \left ( p \theta \right ) \left ( p^{2} B + B'' \right ) < 0, \qquad
  p^{2} B + B'' = \cos \theta \big( ( p^{2} - 1 ) \nu - 2 ( p^{2} - 4 ) \sin \theta \big ) > 0 ,
\end{equation*}
since \(\nu \geq 1 \geq 2 \sin \theta.\) So~$N$ changes sign at most once, from positive to negative, and~$q$ first increases and then decreases, or is monotone. At~$\gamma$ we have~\(D q > 1.\) If~\(B( \pi / p ) > 0,\) then~\(q( \pi / p ) = 0.\) In this case~$D q - 1$ changes sign exactly once in~\(( \gamma, \pi / p ),\) from
positive to negative. So~\(G( R, \cdot )\) decreases and then increases, with a unique minimum on the interval. The angular derivative vanishes at~$\alpha,$ because~$w$ is a saddle. Hence the minimum is at~$\alpha.$ If~\(B( \pi / p ) = 0,\) then~$p = 6$ and~$\nu = 1,$ so~\begin{math} \alpha = \alpha_{0} = \pi / 6 = \pi / p. \end{math} Here~\(N( \pi / p ) = 0,\) so~$N > 0$ before and~$q$ increases on the whole interval. Then~$D q > 1$ throughout, \(G( R, \cdot )\) decreases up to~$\pi / p,$ and the minimum is again at~$\alpha.$

The second derivative at~$\alpha$ divided by~$R^{2}$ is~\begin{math} B'( \alpha ) - p D \cos( p \alpha ). \end{math} By~\eqref{eq:p6-power},
\begin{math} D \cos( p \alpha ) = \operatorname{Re} ( w^{p - 2} \mathrm{e}^{2 \mathrm{i} \alpha} ) = -\cos( 2 \alpha ) - \nu \sin \alpha. \end{math} With~\begin{math} B'( \alpha ) = -\nu \sin \alpha - 2 \cos( 2 \alpha ) \end{math} the second derivative becomes
\begin{equation*}
  \left ( p - 2 \right ) \cos \left ( 2 \alpha \right ) + \left ( p - 1 \right ) \nu \sin \alpha > 0 .
\end{equation*}
This includes the endpoint~\(\alpha = \pi / p\) when~\(p = 6, \nu = 1.\) So the minimum is nondegenerate.

Next let~\(\pi / p < \theta \leq \pi / 4\) and put~\begin{math} s_{0} = \sin \left ( \pi / p \right ). \end{math} The increase of~\(G( R, \cdot )\)
from~$\pi / p$ to~$\theta$ divided by~$R^{2}$ is
\begin{equation*}
  \left ( s - s_{0} \right ) \left ( \nu - s - s_{0} \right ) + D \left ( 1 + \cos \left ( p \theta
    \right ) \right ) / p.
\end{equation*}
We show that it is positive. The second term is nonnegative, $\nu \geq 1$ and~$D \geq 1.$
\begin{itemize}
\item For~\(p \geq 14,\) \begin{math} s + s_{0} \leq 1 / \sqrt2 + \sin( \pi / 14 ) < 0.93 < 1, \end{math} so the first term is positive.
\item For~$p = 10$ we have~\begin{math} s_{0} = \sin 18^{\circ} < 0.31. \end{math} Up to
\begin{math} \theta = 3 \pi / \left ( 2 p \right ) = 27^{\circ} \end{math} still~\(s + s_{0} < 1.\) Beyond it~\(\cos( p \theta ) \geq 0\) up to~$\pi / 4,$ so the second term is at least~\(1 / 10,\) while the first term is greater than~\(-1 / 10,\) as~\(0 < s - s_{0} < 1 / 2\) and~\begin{math} 1 - s - s_{0} > -1 / 10. \end{math}
\item For~$p = 6$ we have~\(s_{0} = 1 / 2,\) and the first term is at
least~\begin{math} - \left ( s - 1 / 2 \right )^{2}. \end{math} As~\begin{math} 1 + \cos( 6 \theta ) = 2 \cos^{2}( 3 \theta ) \end{math} and~\begin{math} \cos( 3 \theta ) = \cos \theta ( 1 - 4 s^{2} ), \end{math} the second is
\begin{equation*}
  \tfrac{1}{3} D \left ( 1 - s^{2} \right ) \left ( 1 - 4 s^{2} \right )^{2} = \tfrac{16}{3} D ( 1 - s^{2} ) ( s + \tfrac{1}{2} )^{2} ( s - \tfrac{1}{2} )^{2} > \left ( s - 1 / 2 \right )^{2},
\end{equation*}
because~\(1 - s^{2} \geq 1 / 2\) and~\(s + 1 / 2 > 1.\)
\end{itemize}
This proves the claim. For~$t \geq R_{0}$ the minimum of~$\operatorname{Re} P_{t}$ on the outer arc and the last ray is thus attained only at~$w.$ On the whole path the candidates are~$\mathrm{i} b,$ $w$ and~$-\bar{w},$ and the asymptotics are decided by comparing~\(P_{t}( \mathrm{i} b )\) with~\(\operatorname{Re} P_{t}( w ).\)

\emph{Comparison of the two heights.} For any differentiable branch~\(z \left ( t \right )\) of critical points of the model
phase~\eqref{eq:transition-phase},
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} t} P_{t} \left ( z \left ( t \right ) \right ) = -\mathrm{i} z \left ( t
    \right ) + P_{t}' \left ( z \left ( t \right ) \right ) z' \left ( t \right ) = -\mathrm{i} z \left ( t
    \right ).
\end{equation*}
The real part therefore changes at rate~\(\operatorname{Im} z \left ( t \right ).\) This compares
two exponential rates even when the saddles remain distinct. The
difference~\begin{math} \operatorname{Re} P_{t} \left ( w \right ) - P_{t} \left ( \mathrm{i} b \right ) \end{math} has
derivative~\begin{math} \operatorname{Im} w - b = R \sin \alpha - b < 0, \end{math} since~\(\sin \alpha \leq 1 / 2\)
and
\begin{equation*}
  \frac{b}{R} = \frac{\nu b}{t} = \frac{\nu}{1 + b^{p - 2}} \geq \frac{1}{1.7} > \frac{1}{2} .
\end{equation*}
At~\(t = R_{0}\) the difference is positive, by the result for~\(R = t = R_{0},\) which includes the point~\(\theta = \alpha_{0}.\)

At the other end~\(b^{p - 2} = 7 / 10\) we have~\begin{math} t = 17 b / 10 \geq R_{0}, \end{math} as~\begin{math} t^{p - 2} = \tfrac{7}{10} ( 17 / 10 )^{p - 2} > 5 > R_{0}^{p - 2}. \end{math} We show that the difference is negative there. Put~\(u = R / b \geq 1.\) Then~\begin{math} \nu = t / R = 17 / ( 10 u ) \leq 17 / 10, \end{math} so
\begin{math} D \leq \sqrt{1 + \nu^{2}} \leq \sqrt{1 + \left ( 17 / 10 \right )^{2}} < 2, \end{math} and~\begin{math} D = b^{p - 2} u^{p - 2} = \tfrac{7}{10} u^{p - 2} \end{math} gives
\begin{math} 1 \leq u \leq \left ( 2 / \left ( 7 / 10 \right ) \right )^{1 / 4} < 17 / 10. \end{math} As~$w$ minimizes~\(G( R, \cdot )\) on~\([\gamma, \pi / 4],\) we may bound~\(\operatorname{Re} P_{t}( w )\) by~\(G( R, \pi / p ).\) By~\eqref{eq:p6-axial} this gives, with~\begin{math} s_{0} = \sin( \pi / p ) \leq 1 / 2, \end{math}
\begin{equation*}
  \frac{\operatorname{Re} P_{t} \left ( w \right ) - P_{t} \left ( \mathrm{i} b \right )}{b^{2}} \leq \frac{u^{2}}{2} - u^{2} s_{0}^{2} + \frac{17}{10} u s_{0} - \frac{6}{5} - \frac{7}{10} \cdot \frac{u^{p} - 1}{p} .
\end{equation*}
The function~\begin{math} -u^{2} s^{2} + 17 u s / 10 \end{math} of~$s$ increases up to~\(s = 1 / 2,\) as~\(u < 17 / 10,\) and
\begin{math} \left ( u^{p} - 1 \right ) / p = \int_{1}^{u} x^{p - 1}\,\mathrm{d} x \geq \left ( u^{6} - 1 \right ) / 6. \end{math} Hence
\begin{equation*}
  \frac{\operatorname{Re} P_{t} \left ( w \right ) - P_{t} \left ( \mathrm{i} b \right )}{b^{2}} \leq 
    \frac{u^{2}}{4} + \frac{17 u}{20} - \frac{6}{5} - \frac{7}{10} \frac{u^{6} - 1}{6} < 0.
\end{equation*}
Indeed the last polynomial has
value~\(-1 / 10\) and slope~\(13 / 20\) at one and second derivative~\begin{math} \tfrac{1}{2} - \tfrac{7}{2} u^{4} \leq - 3 \end{math} thereafter, so it is at most~\begin{math} -\tfrac1{10} + \tfrac{13}{20} x - \tfrac{3}{2} x^{2} < 0 \end{math} with~\(x = u - 1.\)
By strict monotonicity there is exactly one~$t$ at which the two heights agree. This proves existence and uniqueness of~$\kappa_{m},$ and
\begin{math} R_{0} < \kappa_{m} < t_{\max}. \end{math} For~\(t < \kappa_{m}\) only~$\mathrm{i} b$ contributes, for~\(\kappa_{m} < t \leq t_{\max}\) only~\(w, -\bar{w},\) and at~\(t = \kappa_{m}\) all three.

For~$p = 6$
this gives \begin{math} 1.4291748618 < \kappa_{3} < 1.4291748620. \end{math} To check the bounds, write
\(w = x \left ( 1 + \mathrm{i} v \right ).\) The real and imaginary parts of~\(w^{5} + w = \mathrm{i} t\) give \begin{math} x^{-4} = 10 v^{2} - 5 v^{4} - 1 \end{math}
and~\begin{math} t = 4 x^{5} v \left ( 1 - v^{4} \right ). \end{math} At~\begin{math} v = 0.509048125043 \end{math} and~\begin{math} 0.509048125042, \end{math}
respectively, the difference~\begin{math} \operatorname{Re} P_{t}( w ) - P_{t}( \mathrm{i} b ) \end{math} is positive and negative. These signs and the bounds on~$t$
follow by rational bisection. Bisect \([0,2]\) for \(x\) and then for the root of
\(b+b^5=t\) at each endpoint of the resulting interval for \(t\).
After 110 bisections for each root, both values of \(t\) lie in
\((1.42917486190,1.42917486191)\). Substituting these root enclosures into
\[
 \frac{x^2(1-v^2)+b^2}{3}+\frac{5t}{6}(vx-b)
\]
bounds the two height differences, in the same order, in
\(10^{-12}(1.43,1.44)\) and \(10^{-12}(-2.11,-2.10)\).

At~\(t = \kappa_{m}\) the three saddles are simple. For~$\mathrm{i} b$ this was noted above, and for~$w$ it follows from the nondegenerate minimum. Moreover the critical value at~$w$ is not real. Using~\(w^{p - 1} = \mathrm{i} t - w\) we have
\begin{math} P_{t}( w ) = ( \tfrac{1}{2} - \tfrac1p ) w^{2} - ( 1 - \tfrac1p ) \mathrm{i} t w, \end{math} so
\begin{equation}\label{eq:p6-im}
\operatorname{Im} P_{t} \left ( w \right ) = \operatorname{Re} w\, \left ( \left ( p - 2 \right )
\operatorname{Im} w - \left ( p - 1 \right ) t \right ) / p < 0,
\end{equation}
since~\(\operatorname{Im} w < R \leq \nu R = t.\)

\smallskip\noindent\emph{Asymptotics of the signed gap.}
We pass to~$Q_{t}$ and collect the results. For odd~$m$ continue the three saddles to~$Q_{t}.$ The difference of the two heights is a smooth function of~\(( t, a_{\rho} )\) whose~$t$ derivative at~\(( \kappa_{m}, 0 )\) is not zero. The implicit function theorem
gives a unique nearby equality at \begin{math} t_{c} = \kappa_{m} + \mathcal{O} \left ( a_{\rho}^{2} \right ). \end{math} For
both parities of~$m$ set \(\varepsilon_{c} = \varepsilon_{\rho} t_{c}\) for the exact analytic
phase. This is~\eqref{threshold}. At any fixed simple dominant saddle~$z,$ Lemma~\ref{lem:p6-saddle} with~$\eta = L$ gives the contribution
\begin{equation*}
  a_{\rho} \sqrt{2 \pi / L}\, \frac{\widetilde{a}_{0} \left ( a_{\rho} z, \rho, \varepsilon_{\rho} t
    \right )}{\sqrt{Q_{t}'' \left ( z \right )}} \exp \left ( -S_{\rho} / h - L Q_{t} \left ( z \right )
    \right ) \big( 1 + \mathcal{O} \left ( L^{-1} \right ) \big ),
\end{equation*}
where the square root follows the oriented contour. For fixed~$\rho,$ \(L^{-1} = \mathcal{O}( h )\) and~\begin{math} a_{\rho} L^{-1 / 2} = ( h / \rho )^{1 / 2}, \end{math} which explains the power~\(h^{1 / 2}.\) On the imaginary axis~\(Q_{t}''\) and~$\widetilde{a}_{0}$ are real and positive, so the coefficient is
positive. This gives the first line in Theorem~\ref{thm:transition} for~\(0 \leq \varepsilon < \varepsilon_{c}.\) The terms from two saddles~$z, -\bar{z}$ are conjugate and their coefficients are nonzero. As in the quartic case they add up to a cosine. Taking
\begin{math} T = S_{\rho} + \rho a_{\rho}^{2} \operatorname{Re} Q_{t} \left ( z \right ) > 0 \end{math} and
\begin{math} \Omega = -\rho a_{\rho}^{2} \operatorname{Im} Q_{t} \left ( z \right ) > 0 \end{math} for the right
saddle gives the second line in Theorem~\ref{thm:transition} for~\begin{math} \varepsilon_{c} < \varepsilon < \varepsilon_{c} + \delta \varepsilon_{\rho}, \end{math} where~$\delta$ does not depend on~$\rho.$ The sign of~$\Omega$ was found above in both cases. As~\(( \rho, \varepsilon ) \to 0\) the rate~$T$ tends to~$S_{*}.$ So~$T$ is positive and less than~\(S_{*} + c / 2,\) where~\begin{math} \mathcal{O}( \mathrm{e}^{-( S_{*} + c ) / h} ) \end{math} is the error
in the integral formula, and this error is negligible. The same holds for the fields treated below. As for~$m = 2$ we take for the amplitude the representative~\eqref{eq:analytic-symbol}, which is holomorphic in~$h.$ Lemma~\ref{lem:p6-saddle} may then be differentiated in~$1 / h,$ so the spacing
argument in Step 5 of the proof for~$m = 2,$ which only used an expansion of the form~\eqref{eq:spacing}, applies unchanged.

At
equality for odd~$m$ one adds all three terms. This gives the last formula of the theorem, with~\(C_{0} > 0\) from~$\mathrm{i} b$ and~$C$ from the pair. As~$\rho \downarrow 0$ the amplitudes~$\widetilde{a}_{0}$ at the three saddles have the same limit, so by~\begin{math} P_{t}''( z ) = 1 + ( p - 1 ) z^{p - 2} \end{math}
\begin{equation*}
  \lim_{\rho \downarrow 0} \frac{C}{C_{0}} = 2 \left ( \frac{1 + \left ( p - 1 \right ) b^{p -
    2}}{\left \lvert 1 + \left ( p - 1 \right ) w^{p - 2} \right \rvert } \right )^{1 / 2} \quad \left ( t
    = \kappa_{m} \right ).
\end{equation*}
If~\(C > C_{0},\) the sum~\begin{math} C_{0} + C \cos( \Omega / h + \theta ) \end{math} changes sign infinitely often, and if~\(C < C_{0}\) it is positive.

\emph{The ratio for~$p = 6$ exceeds one.} We need~\begin{math} 4 ( 1 + 5 b^{4} ) > \lvert 1 + 5 w^{4} \rvert. \end{math} First~\(b^{4} > 3 / 10,\) since otherwise~\begin{math} t = b ( 1 + b^{4} ) \leq ( 3 / 10 )^{1 / 4} \cdot 13 / 10 < 1, \end{math} whereas~\begin{math} t = \kappa_{3} > R_{0} = 1. \end{math} So the left side is greater than~$10.$ Next, \(1 \leq \nu \leq 17 / 10\) since~\begin{math} \nu = ( b / R )( 1 + b^{4} ) \end{math} with~$b < R,$ and~\begin{math} \alpha > \pi / 10 > \pi / 12. \end{math}
By~\eqref{eq:outer-saddle}, \begin{math} D^{2} \leq 1 + \nu^{2} - 2 \nu \sin( \pi / 12 ). \end{math} The right side is convex in~$\nu,$ and its value at~$\nu = 1$ is smaller than at~\(\nu = 17 / 10.\) Thus
\begin{equation*}
  D^{2} \leq 1 + \left ( 17 / 10 \right )^{2} - 2 \left ( 17 / 10 \right ) \sin \left ( \pi / 12 \right )
< \left ( 9 / 5 \right )^{2},
\end{equation*}
and~\begin{math} \lvert 1 + 5 w^{4} \rvert \leq 1 + 5 D < 10. \end{math} Thus the sextic example has
infinitely many changes of parity even at the exact critical field for fixed
small~$\rho > 0.$

\emph{The ratio tends to zero for odd~$m \to \infty$.} At~\(t = \kappa_{m}\) we have~\(b^{p - 2} \leq 7 / 10\) and~$D \leq 2,$ so~$b < 1$ and~\begin{math} 1 \leq R \leq 2^{1 / ( p - 2 )} \to 1. \end{math} Since~\begin{math} b + b^{p - 1} = t \geq 1, \end{math} also~$b \to 1:$ if~\(b \leq 1 - c\) along a sequence, then~\(b^{p - 1} \to 0\) and~\(b + b^{p - 1} < 1\) eventually. Moreover~\(\alpha \leq \alpha_{0} \to 0,\) and~$t$ is bounded. By the formula for~\(P_{t}( w )\) before~\eqref{eq:p6-im},
\begin{math} \operatorname{Re} P_{t} \left ( w \right ) = ( \tfrac{1}{2} - \tfrac1p ) R^{2} \cos( 2 \alpha ) + ( 1 - \tfrac1p ) t R \sin \alpha \to 1 / 2. \end{math} At the transition this equals
\begin{math} b^2/2+\left(1-1/p \right) b^p \end{math} by~\eqref{eq:p6-axial}. As~\(b \to 1,\) this forces~$b^{p-2} \rightarrow 0,$
whereas~\begin{math} \lvert w^{p-2} \rvert=D \ge 1. \end{math} In the ratio the denominator is at least~$(p-1) D-1 \ge p-2$ and the numerator is~\(1+(p-1)\,o(1),\) so the ratio tends to zero. Hence for each sufficiently
large odd~\(m\) and then sufficiently small fixed~$\rho > 0$ the ground state at the critical
field is eventually even.

\smallskip\noindent\emph{The first crossings for odd~\begin{math} m \end{math}.}
Finally take odd~\begin{math} m \end{math} and resolve the neighborhood of the transition on the
scale~\begin{math} u=L \left(t-t_{c} \right), \end{math} on which the ratio of the two exponentials is of order one. Divide the signed gap by the positive leading term from the
imaginary saddle at~$t.$ On bounded~\begin{math} u \end{math} intervals the result is
\begin{equation}\label{eq:higher-contact}
  1+B\,\mathrm e^{du} \cos \left(L \omega+\theta+X u \right)+\mathcal O_{C^2_u} \left(L^{-1}
    \right)
\end{equation}
with constants~\begin{math} B,d,\omega,X > 0 \end{math} and~$\theta \in \mathbb R,$ which we now identify. Write \(q_0 \left ( t \right )\) for the critical value of~\begin{math} Q_t \end{math} on
the imaginary axis and \(q_{ + } \left ( t \right )\) for the one at the continued right
saddle. Put
\begin{equation*}
  D \left ( t \right ) = q_{0} \left ( t \right ) - \operatorname{Re} q_{+} \left ( t \right ), \qquad
    \Omega \left ( t \right ) = -\operatorname{Im} q_{+} \left ( t \right ).
\end{equation*}
(These functions of~$t$ should not be confused with~\(D = R^{p - 2}\) above and with the frequency in~$1 / h.$) The contributions of~$w, -\bar{w}$ divided by that of~$\mathrm{i} b$ are a relative amplitude times~\begin{math} \mathrm{e}^{L D( t )} \cos( L \Omega( t ) + \cdots ). \end{math}
At $t_{c}$ we have \(D \left ( t_{c} \right ) = 0\) and \begin{math} \Omega \left ( t_{c} \right ) \eqqcolon \omega > 0. \end{math}
Since~\(t - t_{c} = u / L,\) Taylor's formula gives for bounded $u,$
\begin{equation*}
  L D \left ( t \right ) = d u + \mathcal{O} \left ( L^{-1} \right ), \qquad L \Omega \left ( t \right ) =
    L \omega + X u + \mathcal{O} \left ( L^{-1} \right ), \qquad d = D' \left ( t_{c} \right ), \quad X
    = \Omega' \left ( t_{c} \right ).
\end{equation*}
Both slopes are positive for small~$\rho.$ For the limiting polynomial the rule~\begin{math} \tfrac{\mathrm{d}}{\mathrm{d} t} P_{t}( z( t ) ) = -\mathrm{i} z( t ) \end{math} gives
\(D' = b - \operatorname{Im} w > 0\) and \(\Omega' = \operatorname{Re} w > 0.\)
Let $B > 0$ and $\theta$ be the modulus and argument of the relative amplitude at $t_{c}.$ The amplitude at~$t$ differs from it by~\(\mathcal O(L^{-1}).\) This
gives~\eqref{eq:higher-contact}. The error may be differentiated twice in~$u.$ To see this,
translate each moving saddle to the origin and subtract its critical
value. The constant and linear Taylor coefficients of the phase then vanish identically
in the parameter, and the phase is~\begin{math}L\end{math} times a function of size~\begin{math} \mathcal O(\lvert x \rvert^2) \end{math} with parameter derivatives of the same size. Each differentiation of the exponential in~\( t \) thus produces a factor~\begin{math} \mathcal{O}\lparen L \lvert x \rvert^{2}\rparen , \end{math} a polynomial in the Gaussian variable~$\sqrt L\, x.$ So the centered integrals and their expansions have bounded~$ t $ derivatives, and~$\partial_u=L^{-1} \partial_t.$

\emph{Location of the first crossings.} Since~$D(t_{c})=0$ and~\begin{math} D' > 0,\end{math} on the left of the transition~$L D( t ) \le-c \lvert u \rvert.$ This holds for all~\begin{math} t \le t_{c} \end{math} for which~\begin{math}w\end{math} lies on the path, and for smaller~\begin{math} t \end{math} only~$\mathrm {i} b$ contributes. So the ratio of the outer exponential to the
axial one is at most $\exp \left ( -c \left \lvert u \right \rvert \right ),$ and the gap is positive for~$t \ge 0$ and sufficiently
negative $ u,$ if~$L$ is large. On the right divide~\eqref{eq:higher-contact} by
$ B \mathrm e^{du} $ to get
\[ 
  \cos \left(L \omega+\theta+X u \right)+B^{-1} \mathrm e^{-d u}+\mathcal O_{C^2_u}(L^{-1}) .
 \]
First choose a fixed interval far enough to the right
that \(B^{-1} \mathrm{e}^{-d u}\) is small in $C^{1},$ and long enough to contain
$j$ full periods of the cosine. Then take $L$ large. The sum is a small~$C^{1}$ perturbation of the cosine, so at least $j$
simple zeros persist, whatever the phase~\(L \omega + \theta.\) Consequently the~$j$th crossing satisfies~\(\lvert u \rvert \leq C_{j},\) i.e.\ \begin{math} \varepsilon_{j} / \varepsilon_{\rho} = t_{c} + \mathcal{O}_{j}( L^{-1} ). \end{math} For smooth data in Theorem~\ref{thm:log-window} we have~\begin{math} t_{c} - \kappa_{m} = \mathcal{O}( a_{\rho}^{2} ) = \mathcal{O}( L^{-1} ), \end{math} which proves
\eqref{eq:higher-first} for odd $m.$ For fixed analytic data it is the
analogous estimate about~$t_{c},$ with distance~\(\mathcal{O}_{j}( h ).\)

\emph{A bound for the number of crossings.} We also bound the number of zeros on compact~$u$ intervals from above. Put \(\alpha = L \omega + \theta\) and
\begin{math} G \left ( u \right ) = 1 + B \mathrm{e}^{du} \cos \left ( \alpha + X u \right ). \end{math} As~\(\mathrm{e}^{du} \cos( \alpha + X u )\) is the real part of an exponential with exponent~\(( d + \mathrm{i} X ) u,\)
\begin{equation*}
  G'' - 2 d G' + \left ( d^{2} + X^{2} \right ) \left ( G - 1 \right ) = 0.
\end{equation*}
A common zero of $G, G'$ therefore satisfies \begin{math} G'' = d^{2} + X^{2} > 0, \end{math} and~$G$ has no zero of order three.
Near each zero of~$G$ either the first or the second derivative
stays away from zero, also under small \begin{math} C^{2} \end{math} perturbations.
By Rolle's theorem a perturbed function has at most one, respectively two zeros there. Away from the zeros of~$G$ the perturbed function does not vanish. This gives a bound for the number of zeros on a compact interval, as in \S\ref{sec:current-on-section},
uniformly in~$\alpha$ by compactness of the phase circle.

\emph{Quadratic contacts.} For fixed analytic data the phase~$\alpha=L \omega+\theta$ rotates as $1/h$ increases. We show that for suitable~$h$ the first zero is a double one. At a minimum of~$ G $ we have~$d \cos(\alpha+X u)=X \sin(\alpha+X u)$ with negative cosine, so
the cosine equals~$-X/\sqrt{X^2+d^2}.$ The value of~\(G\) at a minimum~\(u\) is therefore
\begin{equation}\label{eq:p6-minima}
  1-\frac{B X}{\sqrt{X^2+d^2}}\,\mathrm e^{d u},
\end{equation}
which decreases strictly in~\(u\) and vanishes at a unique~$ u_{*}. $ At a critical point~\begin{math} G''=(d^2+X^2)(1-G), \end{math} which is positive at the minima.
Choose the phase~$\alpha_{ * }$ so that one minimum lies at~$u_{*}.$ There~$G = 0.$ Every earlier minimum is positive by~\eqref{eq:p6-minima}, so~\begin{math} G > 0 \end{math} for~\begin{math} u < u_*. \end{math} When~\begin{math} \alpha \end{math} varies, the location of the minimum changes with slope~\(-1/X,\) since~$ \alpha + X u $ is constant there. By~\eqref{eq:p6-minima} the minimal value then changes sign strictly
as~\(\alpha\) passes~$\alpha_*.$

Now consider the actual normalized gap. Each time~$\alpha$ passes~\(\alpha_{*} + 2 \pi \mathbb{Z}\) as~$1 / h$ increases, its local minimum near~$u_{*}$ is unique by strict convexity and depends continuously on~$h.$ By~\eqref{eq:higher-contact} its value has opposite signs at~$\alpha_{*} \pm c$ modulo~$2 \pi$ for each sufficiently late turn. By continuity it vanishes for some~$h$ in between. At this~$h$ the gap has
an exact quadratic contact near~$u_{*}.$ There is no earlier zero, because~$G$ is bounded below by a positive constant for~\(u \leq u_{*} - c'\) on compact intervals, by strict convexity in between, and by the estimate for sufficiently negative~$u.$ This happens along a sequence~$h \downarrow 0$ and proves the assertion
at the start of the subsection.

\smallskip\noindent\emph{The other fixed fields.}
We finish the proof of Theorem~\ref{thm:transition} for~$m > 2.$ It remains to treat~$\rho \leq 0,$ and for~$\rho > 0$ the fields with~\(t \geq \kappa_{m} + \delta.\) First take~$\rho \leq 0$ with
\begin{math} \left ( \rho, \varepsilon \right ) \neq \left ( 0, 0 \right ), \end{math} or~$\rho > 0$ with
\(t = \varepsilon / \varepsilon_{\rho}\) sufficiently large. Here a different scaling is appropriate. Choose~$a > 0$
by~\begin{math} q_{2 m} a^{p - 1} = \left \lvert \rho \right \rvert a + M_{*} \varepsilon. \end{math} There is exactly one solution, since~\begin{math} q_{2m} a^{p - 2} = \lvert \rho \rvert + M_{*} \varepsilon / a \end{math} has an increasing left side and a nonincreasing right side, and it tends to zero with~\(( \rho, \varepsilon ).\) Put
\begin{math} u = -\rho / \left ( q_{2 m} a^{p - 2} \right ), \end{math}
\begin{math} \lambda = M_{*} \varepsilon / \left ( q_{2 m} a^{p - 1} \right ). \end{math} As
in~\eqref{eq:scaled-higher}, subtracting~$S_{\rho},$ setting~$r = a z$ and dividing
by~\(q_{2 m} a^{p}\) gives
\begin{equation}\label{eq:p6-other-phase}
  z^{p} / p - u z^{2} / 2 - \mathrm{i} \lambda z + \mathcal{O} \left ( a^{2} \right ), \qquad \left \lvert u
    \right \rvert + \lambda = 1.
\end{equation}
The error is estimated as there, now with~\begin{math} \lvert \rho \rvert \leq q_{2m} a^{p - 2} \end{math} and~\begin{math} M_{*} \varepsilon \leq q_{2m} a^{p - 1}. \end{math} For~$\rho \leq 0$ we have~$u \geq 0.$ For~$\rho > 0$ we have~\begin{math} \left \lvert u \right \rvert = \left ( a_{\rho} / a \right )^{p - 2}, \end{math} which is small when~\(\varepsilon / \varepsilon_{\rho}\) is large. So we have to consider~\(u \in [0, 1]\) and small negative~$u.$

\emph{The saddle for~\(u, \lambda > 0\).} The equation for a saddle~\(w = R \mathrm{e}^{\mathrm{i} \alpha}\) of the leading phase is~\begin{math} w^{p - 1} = u w + \mathrm{i} \lambda. \end{math} Its real and imaginary parts give
\begin{equation*}
  R^{p - 2} = u \cos \alpha / \cos \left ( \left ( p - 1 \right ) \alpha \right ), \qquad \lambda = u R
    \big( \cos \alpha \tan \left ( \left ( p - 1 \right ) \alpha \right ) - \sin \alpha \big ).
\end{equation*}
Take~\begin{math} 0 < \alpha < \pi / \left ( 2 p - 2 \right ). \end{math} Both right sides increase strictly in~$\alpha.$ The logarithmic derivative of the first is~\begin{math} -\tan \alpha + ( p - 1 ) \tan( ( p - 1 ) \alpha ) > 0. \end{math} The derivative of the parenthesis in the second is, with~\(\beta = ( p - 1 ) \alpha,\)
\begin{equation*}
  \cos \alpha \Big( \frac{p - 1}{\cos^{2} \beta} - 1 \Big ) - \sin \alpha \tan \beta \geq \cos \alpha\, \Big( \frac{p - 2}{\cos^{2} \beta} - \tan \beta \Big ) > 0,
\end{equation*}
as~$\tan \alpha \leq 1$ and~\(\tan \beta \leq 1 / \cos^{2} \beta.\) The parenthesis increases from zero to infinity, so there is exactly one~$\alpha$ in this range for given~\(u, \lambda > 0.\)

\emph{The path.} We use the horizontal line through~$w.$ Put~\(y = \operatorname{Im} w > 0\) and
\begin{math} x_{0} = y \cot \left ( \pi / \left ( 2 p - 2 \right ) \right ). \end{math} Up to constants the real part of the leading phase on this line is~\begin{math} \operatorname{Re} ( x + \mathrm{i} y )^{p} / p - u x^{2} / 2, \end{math} which is even in~$x.$ On~$x \geq 0$ the first term has its minimum at~$x_{0}$ by the
calculation of the maximum of~\(-\operatorname{Re}( t + \mathrm{i} y )^{p}\) in Step 2 of the paragraph \emph{Large zeros} in \S\ref{sec:current-on-section}. As~$-u x^{2} / 2$ decreases, the sum on~\begin{math} [0,x_0] \end{math} is at least its value at~\begin{math} x_0. \end{math} On~$x \geq x_0$ its derivative is
\[
  \operatorname{Re} \left(x+\mathrm i y \right)^{p-1} - u x=x \Big(\left\lvert x+\mathrm i y \right\rvert^{p-2} \frac{\cos \left(\left(p-1 \right) \theta \right)}{\cos \theta} - u \Big),\qquad \theta=\arg \left(x+\mathrm i y \right).
\]
Here~\begin{math} \theta \end{math} decreases from~\(\pi/(2p-2)\) to zero as~\begin{math} x \end{math} increases from~$x_{0},$ and~\begin{math} \cos( ( p - 1 ) \theta ) / \cos \theta \end{math} increases as~$\theta$ decreases. So the first term in the parenthesis increases strictly from zero
to infinity. The derivative vanishes exactly once, and this must be at~$\operatorname{Re} w,$ where the full phase is stationary. The sum decreases before and increases after it. Thus~$w$ and~$-\bar{w}$ are the only minima on the line. They are nondegenerate, as the parenthesis has positive derivative.

\emph{Boundary cases and perturbation.} For~$u = 0$ we have~\(w^{p - 1} = \mathrm{i},\) so~\begin{math} w = \mathrm{e}^{\mathrm{i} \pi / \left ( 2 p - 2 \right )} \end{math} and~\(\operatorname{Re} w = x_{0}.\) The second derivative there is~\begin{math} ( p - 1 ) \cos( ( p - 2 ) \pi / ( 2p - 2 ) ) > 0. \end{math} For~$\lambda = 0$ the path is the real axis and the
minima are~$\pm 1.$ The family with~\(u \in [0, 1],\) \(\lambda = 1 - u\) is compact and the saddles depend continuously on~$u.$ By compactness the conclusion persists for the phase~\eqref{eq:p6-other-phase} with~$a$ small and for small
negative~$u,$ after the translation of the path to the exact saddles described for~$Q_{t}.$ Only a large bounded piece of the horizontal line is used. We join it by vertical segments to the real axis, where, as in the
proof of~\eqref{eq:p6-tail}, the real part of~\eqref{eq:p6-other-phase} is at least~\begin{math} ( 1 - \vartheta ) \lvert z \rvert^{p} / p - z^{2} - C \end{math} for~\(\lvert z \rvert \leq r_{0} / a.\) Lemma~\ref{lem:p6-saddle} applies with~\begin{math} \eta = q_{2m} a^{p} / h. \end{math} The exact saddles are exchanged by~$z \to - \bar{z}$ and have equal height.

\emph{The frequency.} At~$w$ the leading phase equals~\begin{math} -( \tfrac{1}{2} - \tfrac1p ) u w^{2} - ( 1 - \tfrac1p ) \mathrm{i} \lambda w, \end{math} by substitution of~\begin{math} w^{p - 1} = u w + \mathrm{i} \lambda. \end{math} For~$\lambda > 0$ its imaginary part
\begin{equation*}
  - \Big( 1 - \frac2p \Big ) u \operatorname{Re} w \operatorname{Im} w - \Big( 1 - \frac1p \Big ) \lambda \operatorname{Re} w
\end{equation*}
is negative, also for small negative~$u,$ where~$\lambda$ is close to one. For the exact phase this persists when~$\lambda$ is bounded below. Near~$\lambda = 0$ the imaginary part of the exact critical value vanishes at~$\lambda = 0,$ where the phase is real on the real axis, and its derivative in~$\lambda$ at
fixed~$a, u$ is close to~\(\operatorname{Im}( -\mathrm{i} w ) = -\operatorname{Re} w,\) hence to~$-1.$ So it is negative for all small~$\lambda > 0.$
This gives the single cosine formula, with positive frequency, for~$\rho \leq 0$ at every small positive field and for~$\rho > 0$ at~\(t \geq t_{1},\) where~$t_{1}$ does not depend on~$\rho.$ At zero field and~$\rho < 0$ the critical values at the two saddles are real and equal, and the coefficients are conjugate with positive real part, since~$\widetilde{a}_{0}$ is close to~\begin{math} \widetilde{a}_{0}( 0, 0, 0 ) > 0 \end{math} and the second derivatives are close to~\(p - 2 > 0.\) This gives the first formula. At~\(\rho = \varepsilon = 0\) the statement follows from~\eqref{law}.

\smallskip\noindent\emph{Intermediate fields.}
It remains to consider~\(\rho > 0\) and~\begin{math} t \end{math} in the compact interval~$[\kappa_m+\delta,t_1].$ Here we do not know explicitly which saddles contribute. We show that some pair off the imaginary axis does, that the axial saddle does not, and that the leading term changes sign even if several pairs contribute at the same height. The path is obtained by moving each point of the real axis along the curve on which~\(\operatorname{Im} Q_{t}\) is constant and~\(\operatorname {Re} Q_{t}\) increases, until a saddle is met.

\emph{Preparations for~$ P_{t} $.} All the
saddles of~\begin{math} P_t \end{math} are simple here. Indeed~$P_t''=0$ means~\begin{math} z^{p-2}=-1/(p-1). \end{math} Inserting this in~\begin{math} P_{t}' = z^{p - 1} + z - \mathrm{i} t = 0 \end{math} gives
\begin{math} z = \mathrm{i} t \left ( p - 1 \right ) / \left ( p - 2 \right ). \end{math} For such imaginary~$z$ the equation~\begin{math} z^{p - 2} = -1 / ( p - 1 ) \end{math} forces~$m$ even, \(z = \mathrm{i} b_{m}\)
and~\(t = \kappa_{m},\) which is excluded. On the positive imaginary axis
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} y} P_{t}( \mathrm{i} y ) = t - y + ( -1 )^{m} y^{p - 1} .
\end{equation*}
For even~$m$ this is positive for all~$y \geq 0,$ as~\begin{math} t > \kappa_{m} = \max ( y - y^{p - 1} ). \end{math} So \(P_{t} \left ( \mathrm{i} y \right )\) increases strictly to
infinity. For odd~$m$ it increases up to~\(y = b \left ( t \right ),\) where we now
continue the solution~$b( t )$ of~\(t = b + b^{p - 1}\) to all~$t > 0.$

\emph{A separating ray for odd~$m$.} For odd~$m$ there is a ray from zero
separating the positive real and imaginary axes on
which~\begin{math} \operatorname{Re} P_{t} < P_{t} \left ( \mathrm{i} b \left ( t \right ) \right ). \end{math} Let~$\alpha$ be the angle of~$w$ at~\(t = \kappa_{m}\) in~\eqref{eq:outer-saddle}. On this ray the radial derivative of~$\operatorname{Re} P_{t}$ is
\begin{equation*}
  r^{p - 1} \cos( p \alpha ) + r \cos( 2 \alpha ) + t \sin \alpha .
\end{equation*}
As~\(\cos( p \alpha ) < 0\) and~\(\cos( 2 \alpha ) > 0,\) it has just one positive zero, which one sees after division by~\(r^{p - 1}.\) So~$\operatorname{Re} P_{t}$ has a single maximum on the ray. For~\(t = \kappa_{m}\) it is attained at the saddle~$w$ and equals~\(P_{t}( \mathrm{i} b )\) by definition of~$\kappa_{m}.$ Hence the inequality holds at~$\kappa_{m},$ with equality only at~$w.$
To increase~$t$ write~\(z = b v \mathrm{e}^{\mathrm{i} \alpha},\)
$v \geq 0,$ and use~\(\beta = b^{p - 2}\) as parameter. With~\(t / b = 1 + \beta\) and~\eqref{eq:p6-axial} we have
\begin{equation*}
  \frac{\operatorname{Re} P_{t} ( z ) - P_{t} ( \mathrm{i} b )}{b^{2}} = \frac{v^{2} \cos( 2 \alpha )}{2} + ( 1 + \beta ) v \sin \alpha + \beta \frac{v^{p} \cos( p \alpha )}{p} - \frac{1}{2} - \Big( 1 - \frac1p \Big ) \beta .
\end{equation*}
Its derivative
in~$\beta$ at fixed~$v$ is
\begin{equation*}
  v \sin \alpha + v^{p} \cos \mleft( p \alpha \mright ) / p - \mleft( 1 - 1 / p \mright ) < 0.
\end{equation*}
To check the sign put~\(\varsigma = -\cos( p \alpha ) > 0.\) The maximum of~\(v \sin \alpha - \varsigma v^{p} / p\) over~$v \geq 0$ is attained at~\(v^{p - 1} = \sin \alpha / \varsigma\) and equals~\begin{math} ( 1 - \tfrac1p ) ( ( \sin \alpha )^{p} / \varsigma )^{1 / ( p - 1 )}. \end{math} So we need~\(( \sin \alpha )^{p} < \varsigma.\)
As~\begin{math} p \alpha \in ( \tfrac{\pi}{2} + \tfrac{\pi}{2p - 2}, \pi ], \end{math}
\begin{equation*}
\varsigma = -\cos \mleft( p \alpha \mright ) \geq \sin \mleft( \pi / \mleft( 2 p - 2 \mright ) \mright ) \geq \frac{1}{p - 1} > 2^{-p} \geq \mleft( \sin
\alpha \mright )^{p} .
\end{equation*}
Since~$b( t )$ increases with~$t,$ the strict inequality holds on the whole ray for~\(t > \kappa_{m}.\)

\emph{Set-up of the lift.} Fix~$R\gg1$ and take~$\rho$ sufficiently small. Write
\[
 Q=Q_t=U+\mathrm i V,\qquad
 D=\{x+\mathrm i y:x,y\ge0,\ x^2+y^2\le4R^2\}
\]
for the real and imaginary parts of the phase and for a quarter disc. By~\eqref{eq:scaled-higher} $Q$ is close to~$P_{t}$ on~$D$ with derivatives, uniformly for~\begin{math} t \in [\kappa_{m} + \delta, t_{1}]. \end{math} So the strict inequalities above persist on~$D.$ In particular we can choose
\(0<\theta<\pi / 2\) and~$H$ with
\begin{equation}\label{eq:p6-H}
 \max_{0 \leq r\le2R} U( re^{\mathrm{i}\theta} )<H \leq U( R ).
\end{equation}
For even~$m$ take~\begin{math} ( \theta, H ) = ( \pi / p, U( R ) ). \end{math} On this ray~\(\operatorname{Re} z^{p} = -r^{p},\) so the
maximum is~$O( 1 )$ as~$R \to \infty,$ while~\(U( R ) \approx R^{p} / p.\) For odd~$m$ take~$\theta = \alpha$
and~$H$ strictly below the continued axial critical value and above the maximum on the ray.
Thus on the imaginary axis we can ascend from zero to height~$H$ without meeting a saddle.

We do the same starting at~\(x \in [0, R]\) on the real axis. We look for a curve~$z( s )$ with~\(z( 0 ) = x\) along which~$Q$ moves horizontally in the~$Q$ plane,
\begin{equation*}
 Q( z( s ) ) = w_{x}( s )\coloneqq Q( x ) + s, \qquad 0 \leq s \leq s_{x} = \max\{H - U( x ), 0\}.
\end{equation*}
Differentiating, this is equivalent to the ordinary differential equation
\begin{equation*}
 z'( s ) = \frac{1}{Q'( z( s ) )} = \frac{\overline{Q'( z( s ) )}}{|Q'( z( s ) )|^{2}}, \qquad z( 0 ) = x ,
\end{equation*}
as long as~\(Q'\ne0.\) We call~$z( s )$ the lift of~$w_{x}.$ Along it~\(V = V( x )\) is constant and~$U$ increases at unit speed.

\emph{The lifts stay in~$D$.} By the symmetry in~\eqref{eq:scaled-higher}, $Q'$ is imaginary on the imaginary axis, so this axis is invariant and the other lifts cannot cross it. On the positive real axis~\(V' ( x ) = \operatorname{Im} Q'( x )\) is close to~\(-t < 0,\) so
the vector~\(\overline{Q'} / \lvert Q' \rvert^{2}\) points upwards. Hence the lifts cannot leave~$D$ through the real axis. To exclude the arc~\(\lvert z \rvert = 2R\) we compare values. On~\([-R, R]\) the function~$U$ is even and strictly convex, since this holds for~\begin{math} \operatorname{Re} P_{t} = x^{p} / p + x^{2} / 2. \end{math} So~\begin{math} U( 0 ) \leq U( x ) \leq U( R ), \end{math} and by~\eqref{eq:p6-H}
\begin{equation*}
 U( 0 ) \leq \operatorname{Re}w_{x}( s ) \leq U( R ), \quad
 |w_{x}( s )| \leq U( R ) + \max_{[0, R]}|V| + \lvert U( 0 ) \rvert <\min_{|z| = 2R}|Q( z )|.
\end{equation*}
For the last inequality compare the leading terms: the left side is~\begin{math} R^{p} / p + \mathcal{O}( R^{2} ) \end{math} and the right side is~\begin{math} ( 2R )^{p} / p - \mathcal{O}( R^{2} ), \end{math} up to small errors. Thus the lift stays in~$D$ until it reaches the height~\(\max \{ H, U( x ) \}\) or runs into a saddle. (If~$s$ increases to a finite value at which the solution cannot be continued, then every accumulation point of~$z( s )$ in~$D$ is a zero of~$Q',$ and there are finitely many, so~$z( s )$ converges to one of them.)

\emph{Some lift meets a saddle.} Suppose that all lifts reached their ends~\(E( x ) = z( s_{x} )\) at regular points. By continuous dependence of solutions on the initial value~$E( x )$ would be continuous on~\([0, R].\) For~$x = 0$ the lift runs on the imaginary axis, and for~$x = R$ it is constant, as~\(H \leq U( R ).\) So
\begin{equation*}
 \arg E( 0 ) = \pi / 2, \quad\arg E( R ) = 0, \quad U( E( x ) ) \geq H.
\end{equation*}
By the intermediate value theorem~\(\arg E( x ) = \theta\) for some~$x.$ This contradicts~\eqref{eq:p6-H}.
Hence some lift from~$x>0$ meets a saddle. The saddle is not on the imaginary axis, since
$V$ decreases strictly from zero on~\([0, R],\) is constant along the lift
and vanishes on the imaginary axis.
Take the least height~\(U( z_{j} ) \eqqcolon H_{*}\) among the finitely many saddles met by lifts in~$D.$
Then~\(H_{*} \leq H,\) and for odd~$m$ it is below the axial critical value.

\emph{The path.} Move each~\(x \in [0, R]\) along its lift to the height~\(\max \{ H_{*}, U( x ) \}.\) For each saddle~\begin{math} z_j \end{math} met at the height~\(H_*\) let~$x_j$ be the starting point. The equation
$V(x_j)=V(z_j)$ determines it uniquely. The lifts of the points~$ x $ near~\(x_j\) pass close to~$ z_{j}, $ and we have to see on which side.
Since~$z_{ j }$ is simple, there is a local holomorphic coordinate~\begin{math} v=a+\mathrm i b \end{math} with
\[
 Q(z)-Q(z_j)=v^2,\qquad a=0,\ b>0
 \quad\text{on the incoming lift}.
\]
Indeed on the incoming lift~\(Q - Q( z_j )\) is real and negative, so~\(v\) is imaginary there, and we fix the sign of~$ v. $ (The letters~\(a,b\) are local here.)
On a neighboring lift the imaginary part of~\begin{math} Q \end{math} is constant, so~\begin{math} 2ab = V( x ) - V( x_{j} ). \end{math} As~$V$ is strictly decreasing on~\([0, R],\) this is positive for~\(x < x_{j}\) and negative for~\(x > x_{j}.\) The product does not vanish, so~$b$ cannot change sign and stays positive.
Thus~$a>0$ for~\(x<x_{j}\) and~$a<0$ for~\(x>x_{j}.\) Continue these lifts to a height slightly above~$H_{*}.$ There~\begin{math} a^{2} - b^{2} = U - H_{*} > 0, \end{math} so the endpoints for~$x$ on the two sides of~$x_{j}$
lie in the opposite sectors~\(a>|b|\) and~\(a<-|b|.\)
Join each of them within its sector to the real~$v$ axis and follow this axis
through zero. On this piece~\begin{math} U - H_{*} = \operatorname{Re} v^{2} \geq 0, \end{math} with equality only at~$v = 0.$

For~$x$ in the compact remainder no saddle is met up to height~$H_{ * },$ and by local inversion of~$ Q $ we can continue the lifts slightly further. So we raise this part of the contour to a height slightly above~$H_{ * },$ where it is not above already. The result is a path~\(\Gamma_+\) from a point on the imaginary axis to~$R.$ Its only minima of~\begin{math} U \end{math} are the saddles~\(z_j\) of height~$H_*,$ and they are quadratic
since~\begin{math} U-U(z_j)=a^2 \end{math} near each on the contour. Reflection~$z \to-\bar z$ gives
the other half, and the two halves meet on the imaginary axis. The path is homotopic to~$[-R, R]$ through the lifts, with fixed ends~$ \pm R, $ in the domain of holomorphy. On the remaining real points~$ \lvert z \rvert \geq R $ we have~\(U \geq U( R ) \geq H \geq H_{*}\) by~\eqref{eq:p6-tail}, uniform convergence and monotonicity of~$\operatorname{Re} P_t$ on the positive real axis, if~\begin{math} \vartheta \end{math} is small. For odd~$ m $ the inequality is strict. For even~$m$ also~\begin{math} H_* < H \end{math} can be assumed after increasing~\begin{math} R, \end{math} as the saddles of~\(P_{t}\) are bounded.
Lemma~\ref{lem:p6-saddle} now applies. The signed gap is given to leading order by the sum over the saddles~$z_j$ of the terms~\begin{math} 2 \lvert B_j \rvert \cos( \Omega_j / h + \theta_j ) \end{math} with~\begin{math} B_j \ne 0 \end{math} and
$\Omega_j=-\rho a_\rho^2 V(z_j) > 0.$

\emph{One pair except at finitely many fields.} At two distinct saddles~\begin{math} z, w \end{math} of~\(P_t\) with positive real parts the critical values are different, since by the formula~\begin{math} P_{t}(z)=(\tfrac{1}{2} - \tfrac1p) z^{2} - (1-\tfrac1p) \mathrm{i} t z \end{math} their
difference is
\begin{displaymath}
  \left(z-w \right) \big(\left(p-2 \right) \left(z+w \right)/2-\left(p-1 \right)
    \mathrm{i} t \big)/p,
\end{displaymath}
and the second factor has positive real part.
If the real parts of the two critical values agree, their derivatives in~$t$ differ. Indeed these derivatives
are~$\operatorname{Im} z, \operatorname{Im} w.$ If both were equal to~\begin{math} y, \end{math} the equality of~\begin{math} \operatorname{Re} P_{t} = ( \tfrac{1}{2} - \tfrac1p ) ( x^{2} - y^{2} ) + ( 1 - \tfrac1p ) t y \end{math} at~$z$ and~$w$ would force equal
positive real parts~$x,$ and~$z = w.$ So the difference of two heights has only simple zeros in~$t.$ These properties persist for~$Q_{t}$ by compactness
and simplicity of the saddles. For each sufficiently small fixed~$\rho$ there are therefore only
finitely many fields at which heights of two right saddles coincide. At all other fields one pair contributes. This gives the single cosine formula, and the spacing of the crossings follows as before.

\emph{Change of sign at the exceptional fields.} At an exceptional field write
\begin{math} f( \eta ) = \sum_{j} C_{j} \cos( \Omega_{j} \eta + \theta_{j} ), \end{math} \(\eta = 1 / h,\) for the resulting sum of cosines, with~\(C_{j} \neq 0.\) The frequencies are
positive, and they are distinct because the critical values are distinct and have equal real parts. We show that~$f$ takes values of both signs, bounded away from zero, for arbitrarily large~$\eta.$ Averages over long intervals~\([\eta_{0}, \eta_{0} + \ell]\) converge as~$\ell \to \infty,$ uniformly in~$\eta_{0}.$ The mean
of~$f$ is zero, and that of~$f^{2}$ is~\begin{math} \tfrac{1}{2} \sum_{j} C_{j}^{2} > 0. \end{math} Since
\begin{math} f^{2} \leq \|f\|_{\infty} |f|, \end{math} the mean of~$\lvert f \rvert$ is bounded below by a positive constant. Hence both~\(( |f| \pm f ) / 2,\) the positive and negative parts of~$f,$ have averages
bounded away from zero on long intervals, and each of them exceeds a fixed positive constant somewhere in every such interval. The relative error~$\mathcal{O}( h )$ in Lemma~\ref{lem:p6-saddle}
cannot prevent infinitely many changes of parity as~\(1 / h \to \infty.\) This completes the proof of Theorem~\ref{thm:transition}.

\subsection{Perturbations in the barrier}\label{sec:flat-perturbation}
Fix~$\rho > 0$ and a positive field. We now count crossings as $1/h$ runs from~$ H $
to~$ 2 H. $ Here~$ H $ denotes the left endpoint of the counting interval, so~\begin{math} H \to \infty \end{math}
corresponds to~\(h \downarrow 0.\) We first give an example with a sublinear count. We then
prove Theorem~\ref{thm:stability} and use its overlap estimate to establish the linear count
in Theorem~\ref{thm:flat-bumps}.

\begin{proposition}\label{prop:flat-count}
For~\eqref{polynomial} with~$c=2$ and any fixed~$m \ge 2,$ let~\(N \left(H \right)\) count
the zeros of~$\Delta_h^{\mathrm{sgn}}$ in~$H \le 1/h \le 2 H$ with multiplicities
and~\(N_1 \left ( H \right )\) the simple zeros.
Given~\begin{math} Q_{0} \left ( H \right ) = o \left ( H \right ) \end{math} as~$H \to \infty,$ there exist a
nonnegative \begin{math} W \in C_{c}^{\infty} \left ( \mathbb{R}^{2} \right ) \end{math} even in both coordinates and
flat on~$y = 0,$ a function~\(q \left ( H \right ) \downarrow 0\) and~\(c_{0} > 0\) with the
following properties. The potentials~\(V_{\rho} + W\)
satisfy~\eqref{hyp:symmetry-and-regularity}--\eqref{hyp:eigenvalue-parameter}. For each
sufficiently small fixed~$\rho > 0$ and each fixed~\(0 < \varepsilon \leq c_{0} \sqrt{\rho}\)
the counts for~\(V_{\rho} + W\) satisfy
\begin{equation}\label{eq:crossing-count}
  N_{1} \left ( H \right ) \sim N \left ( H \right ) \sim \frac{\alpha_{\rho, \varepsilon}}{\pi} H q
    \left ( H \right ), \qquad \left \lvert Q_{0} \left ( H \right ) \right \rvert = o \left ( H q \left ( H
    \right ) \right ), \qquad \alpha_{\rho, \varepsilon} = \varepsilon \left ( 4 / 3 + \mathcal{O} \left ( \rho
    \right ) \right ).
\end{equation}
In fact
\begin{math} N \left(H \right) - N_1 \left(H \right)=\mathcal O_{\rho,\varepsilon} \left(1 \right) \end{math} and
the multiplicities are at most three for large~\begin{math} H. \end{math} Along a sequence~\begin{math} H_n \to \infty \end{math}
independent of~\(\rho,\varepsilon\) all crossings in~$\left[H_n,2 H_n \right]$ are
simple for large~\begin{math}n.\end{math}
\end{proposition}

\begin{proof}
In~\cite[Proposition~2.14, (2.32), and Theorem~2.15]{FSWZero}, moving a perturbation changes
the phase of a cosine in the hopping coefficient. For a fixed potential,
see~\cite[Theorems~7.2 and~8.5]{BFGHSW} for the oscillatory hopping coefficient and the
signed splitting. Here we place pairs of small discs on~\begin{math} x=0,\end{math} where the two states have
equal modulus. Cancellation along this line makes the unperturbed gap exponentially small. On
a sufficiently small disc the phase varies little, so a perturbation there can dominate the
gap. A reflected pair gives two conjugate terms. We arrange that on each interval
$\left[H,2 H \right]$ at most two pairs contribute to leading order, and count the zeros
even when their contributions nearly cancel.

The proof has the following steps. In Steps~1 and~2 we compute the product of the two one-well
states on the line~$x=0.$ In Step~3 we bound the unperturbed gap by moving a contour. In
Step~4 we define the discs, and in Step~5 we compute the first variation of the signed gap
under the perturbation. Step~6 selects the discs that matter for a given~$ h. $ Steps~7 and~8
give a formula for the signed gap, a sum of at most two cosines with slowly varying weights, with
an error that is small together with four derivatives. In Steps~9 to~12 we count the zeros of
this formula, and in Step~13 we collect the conclusions.

Until the end of Step~6 the constants~$c,C > 0$ and the numbers~$r_0,c_0,n_0$ do not
depend on~$\rho$ or~$\varepsilon.$ This is needed because~$W$ has to be the same for all these
parameters. From Step~7 on, $ \rho $ and~$\varepsilon$ are fixed and constants may depend on them.

\smallskip\noindent\emph{Step 1: the two states and their product on~$x=0.$}
Let~$P^{0}$ denote the operator for~\eqref{polynomial} in the
gauge~\(A = \left ( -y, 0 \right ).\) This amounts to subtracting~\(\nabla \left ( x y \right )\)
from~\(\left ( 0, x \right ).\) The gauge transformation preserves parity under~\(X \mapsto - X,\)
\(X = \left ( x, y \right ),\) since~$x y$ is even under inversion. In particular the signed gap is
unchanged. Recall that~\begin{math} \Delta_{h}^{\mathrm{sgn}} = E_{-} - E_{+}, \end{math} where~$E_{+}$ and~$E_{-}$ are the
lowest eigenvalues on even and odd functions. Put~\(S = 4 / 3,\) the action of the axial path for every~$\rho.$ Let~$u$
and~\begin{math} v = u \left ( -\,\cdot\, \right ) \end{math} be the cut-off states of
\S\ref{sec:common-reduction}, $u$ coming from the well~\(\left ( -1, 0 \right ).\) Each is the
Dirichlet ground state of one well multiplied by a cutoff. By reflection they have the same
energy~\begin{math} \mu, \end{math} the Dirichlet ground energy. In \S\ref{sec:common-reduction} the residuals
\begin{math} \lparen P^{0} - \mu\rparen u, \end{math} \begin{math} ( P^{0} - \mu ) v \end{math} and the overlap~\begin{math} \langle u, v \rangle \end{math} were bounded by a
multiple of~\begin{math} \exp \lparen -\lparen S-r'\rparen /h\rparen \end{math} with a number~\begin{math} r' < S/4. \end{math} Thus, with~\begin{math} d=S-r' > S/2, \end{math}
the residuals and the overlap are \begin{math} \mathcal O \left ( \mathrm e^{-d / h} \right ), \end{math} and the squared
norms are \begin{math} 1+\mathcal O \left(\mathrm e^{-2 d/h} \right). \end{math}

By \S\ref{sec:analytic-flux}, near the origin
\begin{equation*}
  u \mleft ( X \mright ) = h^{-1 / 2} \exp \mleft ( -\Psi \mleft ( X \mright ) / h \mright ) \mleft ( p \mleft ( X,
    h \mright ) + \mathcal{O} \mleft ( \mathrm{e}^{-c / h} \mright ) \mright ), \qquad p = p_{0} + \mathcal{O} \mleft ( h \mright ),
    \qquad p_{0} \mleft ( 0 \mright ) \neq 0,
\end{equation*}
where~\begin{math}\Psi\end{math} is the complex phase~\eqref{eq:one-well-phase} of the left well
and~\begin{math} p \left(X,h \right) \end{math} denotes the normalized analytic symbol with leading
coefficient~\begin{math} p_{0}. \end{math} Here a symbol is a finite sum~\begin{math} p=\sum_{i < N} h^{i} p_{i} \end{math} with~\begin{math} N \end{math}
proportional to~$1 / h$ whose coefficients satisfy factorial bounds, so that for each fixed~$k$ the
terms with~\begin{math} i \ge k \end{math} add up to~\begin{math} \mathcal{O} \lparen h^{k}\rparen . \end{math} Both~\(\Psi\) and~\begin{math} p \end{math} are holomorphic in a fixed
complex neighborhood of the origin, and all bounds are uniform for small~$\rho$ and~\(\varepsilon.\)
Moreover~\begin{math} p_{0} \end{math} is continuous in~\begin{math} ( X, \rho, \varepsilon ) \end{math} up to~\begin{math} \rho = \varepsilon = 0 \end{math} and real
analytic in~\begin{math} \varepsilon. \end{math} Indeed, by the transport equation in \S\ref{sec:analytic-flux} it is the
exponential of an integral of~\begin{math} \operatorname {div} Z - \operatorname {div} Z ( a ), \end{math}
\begin{math} Z=\nabla \Psi+\mathrm i \varepsilon A, \end{math} along a flow that contracts uniformly to the
well~\begin{math} a=(-1,0), \end{math} divided by a normalizing factor that depends only on the Hessian
of~\begin{math} \operatorname {Re} \Psi \end{math} at~\begin{math} a. \end{math} In particular~\begin{math} \lvert p_0 (0) \rvert \end{math} has a positive lower bound
that does not depend on~\begin{math} \rho,\varepsilon. \end{math}

The state has a further symmetry. Reflection in~\begin{math} y \end{math} followed by complex conjugation maps
\begin{math} -\mathrm {i} h \partial_{x} + \varepsilon y \end{math} to
$\mathrm i h \partial_x-\varepsilon y,$ whose square is the same operator.
Since~\begin{math} V_{\rho} \end{math} is even in~\begin{math} y, \end{math} this operation preserves~\(P^0,\) and it fixes the left well.
We choose the well domain and the cutoff symmetric in~\(y.\) The Dirichlet ground state is simple
and its phase is normalized at the well, which lies on the axis. Hence
\(u ( x,-y ) = \overline {u ( x, y )}\) and, by uniqueness of the phase and of the coefficients of
the symbol,
\begin{equation*}
  \Psi \left(x,-y \right)=\overline{\Psi \left(x,y \right)}, \qquad p (x, -y, h) = \overline{p (x, y,
    h)} \qquad (x, y \text{ real}).
\end{equation*}
Since~\(v (0,y)=u (0,-y)=\overline{u (0,y)},\) we get
\(\left\lvert u \left(0,y \right) \right\rvert=\left\lvert v \left(0,y \right) \right\rvert.\)

A perturbation~\(W\) enters the off-diagonal matrix element through the integral
of~\begin{math} W \bar {u} v. \end{math} By the expansion of~\(u\) the product is
\begin{equation*}
  \bar{u} ( X ) v ( X ) = h^{-1} \exp \Big( -\frac{\overline{\Psi ( X )} + \Psi ( -X )}{h} \Big ) \big(
    \overline{p ( X, h )}\,p ( -X, h ) + \mathcal{O} ( \mathrm{e}^{-c / h} ) \big ).
\end{equation*}
On~\(x = 0\) its exponential factor is \begin{math} \exp \left(-f \left(y \right)/h \right),\end{math} where
\begin{equation*}
  f \left ( y \right ) \coloneqq \overline{\Psi \left ( 0, y \right )} + \Psi \left ( 0, -y \right ) = F
    \left ( y \right ) + \mathrm{i} \vartheta \left ( y \right ), \qquad D = F \left ( 0 \right ) = S + \mathcal{O}
    \left ( \varepsilon^{2} \right ).
\end{equation*}
Here~\begin{math} F \end{math} and~\(\vartheta\) are the real and imaginary parts for real~\begin{math} y. \end{math} By the reflection
symmetry
\begin{equation*}
  F ( y ) = 2 \operatorname{Re} \Psi ( 0, y ), \qquad \vartheta ( y ) = -2 \operatorname{Im} \Psi ( 0, y ),
\end{equation*}
so the \hypertarget{overlap-phase}{decay rate}~\begin{math} F \end{math} is even and the phase~\begin{math} \vartheta \end{math} is
odd in~$y.$ The value of~\begin{math} D \end{math} follows from~\eqref{eq:one-well-phase}, since
\begin{math} 2 d_{-} \lparen 0\rparen =S \end{math} at zero field.

\smallskip\noindent\emph{Step 2: expansion of the decay rate and of the phase.}
We show that
\begin{align*}
  F \left ( y \right ) - D & = \left ( 2 \rho / 3 + \mathcal{O} \left ( \rho^{2} + \varepsilon^{2} \right ) \right )
    y^{2} + \tfrac{1}{2} y^{2 m} \int_{\mathbb{R}} \operatorname{sech}^{4 m} s\,\mathrm{d} s + \mathcal{O}
    \big( \left ( \rho + \varepsilon^{2} \right ) y^{4} + y^{2 m + 2} \big ), \\
  \vartheta' \left ( y \right ) & = \varepsilon \left ( -4 / 3 + \mathcal{O} \left ( \rho + \varepsilon^{2} +
    y^{2} \right ) \right ).
\end{align*}
Changing the sign of~$\varepsilon$ conjugates the phase~$\Psi$ at real points. Thus~$F$ is even
and~$\vartheta$ is odd in~$\varepsilon.$ Both are analytic in~$\varepsilon,$ so~$F$ is a function
of~$\varepsilon^{2}.$ Since~$F$ is also even and analytic in~$y,$ we can write
\begin{math} F ( y ) - D = y^{2} g ( y^{2}, \rho, \varepsilon^{2} ) \end{math} with a function~$g$ analytic in its first and
smooth in all its arguments. We use two pieces of information about~$g$ at zero field.

At zero field~\begin{math} F ( y ) = d_{-} ( 0, y ) + d_{+} ( 0, y ) \end{math} is the least action of a path through~\(( 0, y ).\)
This is the section minimum~\(f ( r, \rho )\) of~\eqref{eq:section-expansion} (the letter~$f$ has
another meaning there). By \S\ref{sec:quartic-example} the second Jacobi field has
\begin{math} \xi_{*} ( 0 ) = ( 0, \sqrt{3} / 2 ), \end{math} so the parameter~$r$ of~\eqref{eq:section-expansion} is given
by~\(r ( \sqrt{3} / 2 ) = y,\) that is,~\(r = 2 y / \sqrt{3}.\) Hence \begin{math} \rho r^{2} / 2 = 2 \rho y^{2} / 3, \end{math}
and with the value of~$q_{2 m}$ for~$c = 2$
\begin{equation*}
  \frac{q_{2 m} r^{2 m}}{2 m} = \frac{1}{2 m} \cdot m \Big( \frac{3}{4} \Big )^{m} \int_{\mathbb{R}}
    \operatorname{sech}^{4 m} s\,\mathrm{d} s \cdot \Big( \frac{4}{3} \Big )^{m} y^{2 m} = \frac{1}{2} y^{2 m}
    \int_{\mathbb{R}} \operatorname{sech}^{4 m} s\,\mathrm{d} s.
\end{equation*}
First take~$\rho = 0.$ Then~\eqref{eq:section-expansion} says that~\(g ( \cdot, 0, 0 )\) has the leading
term \begin{math} \tfrac{1}{2} y^{2 m - 2} \int \operatorname{sech}^{4 m}. \end{math} As~$g$ is analytic in~$y^{2},$ the
remainder is~\(\mathcal{O} ( y^{2 m} ).\) Next fix~$\rho > 0,$ divide~\eqref{eq:section-expansion} by~$y^{2}$
and let~$y \to 0.$ This gives \begin{math} g ( 0, \rho, 0 ) = 2 \rho / 3 + o ( \rho ), \end{math} and the remainder
is~$\mathcal O (\rho^2)$ by smoothness. The mean value theorem in~\begin{math} (\rho,\varepsilon^2) \end{math} gives
\[
  g (Y,\rho,e)=g (Y,0,0)+\big(g (0,\rho,e) - g (0,0,0) \big)+\mathcal O \big((\rho+e)
    \lvert Y \rvert \big),\qquad g (0,\rho,e)=\tfrac{2}{3} \rho+\mathcal O (\rho^2+e).
\]
With~\begin{math} Y=y^{2}, \end{math} \begin{math} e=\varepsilon^{2} \end{math} and~\begin{math} g ( 0, 0, 0 ) = 0 \end{math} this is the first expansion.

For the phase, \eqref{eq:one-well-phase} gives
\begin{math} \operatorname{Im} \Psi=-\varepsilon \theta+\mathcal O (\varepsilon^3), \end{math} where
$\theta (X)=\int A \cdot \mathrm d X$ is the line integral along the shortest arc from the
left well to~\begin{math} X. \end{math} Thus~\begin{math} \vartheta (y)=2 \varepsilon \theta (0,y)+\mathcal O (\varepsilon^3). \end{math}
At~\begin{math} \rho=0 \end{math} move the endpoint~\begin{math} (0,0) \end{math} vertically with unit speed. The arc then moves
by the decaying transverse Jacobi field with value one at the endpoint, which at abscissa~\begin{math} t \end{math}
equals~\begin{math} 1-t^{2} \end{math} by \S\ref{sec:quartic-example}. Since~\(A \cdot \mathrm d X=-y\,\mathrm d x\)
vanishes on the axis,
\begin{equation*}
  \partial_{y} \theta ( 0, 0 ) = -\int_{-1}^{0} ( 1 - t^{2} )\,\mathrm{d} t = -\frac{2}{3}.
\end{equation*}
Hence~\(\vartheta' ( 0 ) = -4 \varepsilon / 3\) to leading order. As~$\vartheta' / \varepsilon$ is a
smooth function of~\(\rho, \varepsilon^{2}, y^{2},\) this proves the second expansion.

Both expansions come from convergent Taylor series in~$y$ and may be differentiated. For
\(0 < \varepsilon \leq c_{0} \sqrt{\rho}\) with~$c_{0}$ small, the term~\(\mathcal{O} ( \varepsilon^{2} ) y^{2}\)
is at most a small multiple of~$\rho y^{2}.$ We therefore obtain
\begin{equation}\label{eq:p7-rate-derivatives}
  F' \left ( y \right ) \asymp \rho y + y^{2 m - 1}, \qquad - \vartheta' \left ( y \right ) \asymp \varepsilon
    \qquad ( 0 < y < r_{0} )
\end{equation}
with~\(r_{0}, c_{0}\) small. Integrating the first relation gives
\begin{math} F ( y ) - D \asymp \rho y^{2} + y^{2 m}. \end{math} Thus~$F$ controls the magnitude of the product and
$-\vartheta$ its frequency as a function of~$1 / h.$

\smallskip\noindent\emph{Step 3: the unperturbed gap.}
The unperturbed gap~\(\Delta_{h, 0}^{\mathrm{sgn}}\) has an additional exponential decay compared
with the product at zero. We claim that for some~$\kappa > 0$ independent
of~$\rho, \varepsilon,$
\begin{equation}\label{eq:unperturbed-interaction}
  \left \lvert \Delta_{h, 0}^{\mathrm{sgn}} \right \rvert \leq C \exp \left ( -\tfrac{D + c'}{h}
    \right ), \qquad c' \coloneqq \kappa \min \big( \varepsilon^{2} / \rho, \varepsilon^{2 m / \left (
    2 m - 1 \right )} \big ).
\end{equation}
The reason is that the integrand of the interaction coefficient oscillates in~$y$ with
frequency~$\varepsilon / h.$ For an analytic integrand this produces a factor
\(\exp ( -c \varepsilon s / h )\) when the contour is moved to height~$s.$ The height is limited by the
growth of the real part~$F.$

By the reduction~\eqref{eq:two-level-reduction} to two levels the signed gap is
$-2 \operatorname{Re} w$ up to~\begin{math} \mathcal{O} ( \mathrm{e}^{-( S + c ) / h} ), \end{math} where~$w$ is the
interaction coefficient. By~\eqref{eq:analytic-current}, whose error under the present
hypotheses is \begin{math} \mathcal{O} ( \mathrm{e}^{-( S + c ) / h} ) \end{math} as stated after its proof, and
by~$n = 2,$ for which the prefactor~\(h^{1 - n / 2}\) is one,
\begin{equation*}
  w = \int \chi_{1} ( y )\,a ( y, h )\,\mathrm{e}^{-f ( y ) / h}\,\mathrm{d} y + \mathcal{O} \big(
    \mathrm{e}^{-( S + c ) / h} \big ).
\end{equation*}
Here~$\chi_{1}$ is a cutoff equal to one for~\(\lvert y \rvert \leq r_{1}\) with a fixed small~$r_{1},$
and~$a$ is a symbol that is holomorphic and bounded near~\([-r_{1}, r_{1}].\) The phase
in~\eqref{eq:phase-on-section} is the function~$f$ of Step~1. We only have to estimate this
integral. For~\(\lvert y \rvert \geq r_{1}\) in the support of~$\chi_{1}$ the lower bound for~$F - D$
gives \(F \geq S + c,\) so this part belongs to the error.

We move the segment~\([-r_{1}, r_{1}]\) to height
\begin{equation*}
  s = \kappa_{0} \min \left ( \varepsilon / \rho, \varepsilon^{1 / \left ( 2 m - 1 \right )} \right ),
\end{equation*}
where~\(\kappa_{0} > 0\) is a small constant to be chosen. As \(\varepsilon \leq c_{0} \sqrt{\rho}\) is
small, so is~$s.$ Extend~$F, \vartheta$ separately by analyticity. For small complex~$z$ the
representation \begin{math} F ( z ) - D = z^{2} g ( z^{2}, \rho, \varepsilon^{2} ) \end{math} of Step~2 and Cauchy's estimates
give \begin{math} \left \lvert F'' \left ( z \right ) \right \rvert \leq C \left ( \rho + \varepsilon^{2} + \left \lvert z
\right \rvert^{2 m - 2} \right ). \end{math} Here~\(\varepsilon^{2} \leq c_{0}^{2} \rho,\) so
\begin{equation*}
  \left \lvert F'' \left ( z \right ) \right \rvert \leq C \left ( \rho + \left \lvert z \right \rvert^{2 m - 2}
    \right ), \qquad \left \lvert \vartheta^{\left ( 3 \right )} \left ( z \right ) \right \rvert \leq C \varepsilon.
\end{equation*}
We now estimate the real part of~\(f = F + \mathrm{i} \vartheta\) at~$y + \mathrm{i} s$ for real~$y.$
Taylor's formula with integral remainder gives
\begin{equation*}
  F ( y + \mathrm{i} s ) = F ( y ) + \mathrm{i} s F' ( y ) - \int_{0}^{s} ( s - \sigma ) F'' ( y + \mathrm{i}
    \sigma )\,\mathrm{d} \sigma,
\end{equation*}
and the linear term is purely imaginary. For the phase,
\begin{equation*}
  \mathrm i \vartheta \left(y+\mathrm i s \right)=\mathrm i \vartheta (y) - s \vartheta' (y) -
    \tfrac{\mathrm i}{2} s^2 \vartheta'' (y)+\mathcal O (\varepsilon s^3),
\end{equation*}
whose quadratic term is also purely imaginary. Using \begin{math} F (y) \ge D+c y^{2 m} \end{math} and
\begin{math} -\vartheta' (y) \ge c \varepsilon \end{math} we get
\begin{equation*}
  \operatorname{Re} f \left ( y + \mathrm{i} s \right ) \geq D + c \left ( y^{2 m} + \varepsilon s
    \right ) - C s^{2} \left ( \rho + y^{2 m - 2} + s^{2 m - 2} \right ) - C \varepsilon s^{3}.
\end{equation*}
By Young's inequality with exponents~$m$ and~\(m / ( m - 1 ),\)
\begin{math} C s^{2} y^{2 m - 2} \leq c y^{2 m} / 2 + C_{1} s^{2 m}. \end{math} By the choice of~$s,$
\begin{equation*}
  \rho s^{2} = ( \rho s ) s \leq \kappa_{0} \varepsilon s, \qquad s^{2 m} = s^{2 m - 1} s \leq 
    \kappa_{0}^{2 m - 1} \varepsilon s.
\end{equation*}
Take~$\kappa_{0}$ so small that these negative terms together are at most~\(c \varepsilon s / 4.\) The
term~$C \varepsilon s^{3}$ is at most~$c \varepsilon s / 4$ since~$s$ is small. Therefore
\begin{equation*}
  \operatorname{Re} f \left ( y + \mathrm{i} s \right ) \geq D + \tfrac{1}{2} c \varepsilon s, \qquad
    \varepsilon s = \kappa_{0} \min \big( \varepsilon^{2} / \rho, \varepsilon^{2 m / ( 2 m - 1 )} \big ),
\end{equation*}
and the integral over the shifted segment satisfies~\eqref{eq:unperturbed-interaction}
if~\(\kappa \le c \kappa_0/2.\)

By Cauchy's theorem the original and the shifted integral differ by the integrals over the
two vertical segments at~\(y = \pm r_1.\) The lower bound for~\begin{math} \operatorname {Re} f \end{math} holds
there with~$ s $ replaced by any smaller height, and the term~\begin{math} c y^{2 m}/2=c r_{1}^{2 m}/2 \end{math}
remains. The vertical ends and the error in~\eqref{eq:analytic-current} are thus
\begin{math} \mathcal{O} \left ( \exp \left ( -\tfrac{S + c}{h} \right ) \right ) \end{math} for some fixed~$c > 0,$
whereas~\(D + c' \to S\) as~$\rho \to 0.$ For small~$\rho$ we have~\(D + c' < S + c,\) which
proves~\eqref{eq:unperturbed-interaction}. We keep~$\rho$ so small in what follows.

The constant~$C$ in~\eqref{eq:unperturbed-interaction} is also independent of~$\rho$ and~$\varepsilon.$
More precisely, there are~\(\rho_{0}, h_{0} > 0\) such that the bound holds with the same~$C, \kappa$ for
all~\(0 < \rho \leq \rho_{0},\) \(0 \leq \varepsilon \leq c_{0} \sqrt{\rho}\) and~\(0 < h \leq h_{0}.\) Indeed the
lengths of the contours are bounded, the symbol~$a$ is bounded uniformly on a fixed complex neighborhood
of~\([-r_{1}, r_{1}],\) and the errors in~\eqref{eq:two-level-reduction} and~\eqref{eq:analytic-current} are
uniform for small~$\rho, \varepsilon.$ Finally~\begin{math} c' \leq \kappa \varepsilon^{2 m / ( 2 m - 1 )} \end{math} and~\(D - S =
\mathcal{O} ( \varepsilon^{2} )\) with~\(\varepsilon \leq c_{0} \sqrt{\rho},\) so one~$\rho_{0}$
gives~\(D + c' < S + c\) for all these parameters. For~$\varepsilon = 0$ we have~$c' = 0$ and no shift is made.

\smallskip\noindent\emph{Step 4: the perturbation.}
Since~\(-\vartheta \left ( t \right ) \asymp \varepsilon t\) near zero, a pair of discs with
centers \(\left ( 0, \pm t \right )\) produces an oscillation of frequency of order~$\varepsilon t$
in~$1 / h.$ To make the count sublinear the centers
\(\left ( 0, \pm t_{n} \right )\) must approach the axis, but slowly enough to give the prescribed
number of crossings. We take the radii~$r_{n}$ much smaller than the separation of successive
heights. For~$n \geq n_{0}$ large put
\begin{equation*}
  a_{n} \coloneqq \mathrm{e}^{n^{2}}, \quad r_{n} \coloneqq a_{n + 1}^{-8}, \quad d_{n} \coloneqq
    \left ( \sup_{H \geq a_{n}} \frac{\left \lvert Q_{0} \left ( H \right ) \right \rvert }{H} \right )^{1
    / 2}, \quad t_{n} \coloneqq \frac{1 + \max_{n_{0} \leq j \leq n} j d_{j}}{n}, \quad X_{n}
    \coloneqq \left ( 0, t_{n} \right ).
\end{equation*}
The number~\(\mathrm{e}^{-a_{n}}\) will be the height of the bumps of the~$n$th pair, $r_{n}$ their
radius and~$\pm X_{n}$ their centers. The sequence~$d_{n}$
(not to be confused with the exponent~$d$ of Step~1) decreases to zero since~\begin{math} Q_{0} ( H ) = o ( H ). \end{math}

We check the behavior of the heights. Put
\begin{math} \tau_{n} = \max_{n_{0} \leq j \leq n} j d_{j} / n, \end{math} so that~\begin{math} t_{n} = 1 / n + \tau_{n}. \end{math} Then
\begin{equation*}
  \tau_{n + 1} = \max \Big( \frac{n \tau_{n}}{n + 1}, d_{n + 1} \Big ) \leq \tau_{n},
\end{equation*}
because~\begin{math} d_{n + 1} \leq d_{n} = n d_{n} / n \leq \tau_{n}. \end{math} Moreover~\(\tau_{n} \to 0.\) Indeed, for any
fixed~$N \geq n_{0}$ and~$n > N,$
\begin{equation*}
  \tau_{n} \leq \frac{1}{n} \max_{n_{0} \leq j \leq N} j d_{j} + \max_{N < j \leq n} \frac{j}{n} d_{j} \leq 
    \frac{1}{n} \max_{n_{0} \leq j \leq N} j d_{j} + d_{N},
\end{equation*}
and we let first~$n$ and then~$N$ tend to infinity. Since~\begin{math} n t_{n} = 1 + \max_{n_{0} \leq j \leq n} j
d_{j} \end{math} does not decrease in~$n,$ we obtain
\begin{equation*}
  t_{n} \downarrow 0, \quad t_{n} - t_{n + 1} \geq \frac{1}{n \left ( n + 1 \right )}, \quad
    \frac{n}{n + 1} \leq \frac{t_{n + 1}}{t_{n}} \leq 1, \quad q \left ( H \right ) \coloneqq t_{n}
    \quad \left ( a_{n} \leq H < a_{n + 1} \right ).
\end{equation*}
This defines\nobreakspace \begin{math} q ( H ) \end{math} for\nobreakspace \begin{math} H \ge a_{n_0}. \end{math} For\nobreakspace \begin{math} a_n \le H < a_{n+1} \end{math} we have
\begin{math} \left\lvert Q_0 (H) \right\rvert \le H d_n^2 \le H t_n^2,\end{math} hence
\begin{equation}\label{eq:p7-prescribed-count}
  \left \lvert Q_{0} \left ( H \right ) \right \rvert \leq H q \left ( H \right )^{2}.
\end{equation}

Take a radial probability density
\begin{math} \chi \in C_{c}^{\infty} \left(B \left(0, 1 \right) \right) \end{math} and put
\begin{equation}\label{eq:flat-discs}
  W \left ( X \right ) \coloneqq \sum_{ n \geq n_{ 0 } } \mathrm{ e }^{ -a_{ n } } \sum_{ \pm } \chi \left ( \left (
    X \mp X_{ n } \right ) / r_{ n } \right ).
\end{equation}
The radius\nobreakspace \begin{math}r_n = \mathrm{e}^{-8 ( n + 1 )^2}\end{math} is much smaller than\nobreakspace \begin{math} t_{n} \geq 1 / n \end{math} and
than\nobreakspace \begin{math} t_{n} - t_{n + 1}. \end{math} We may therefore take\nobreakspace \begin{math} n_0 \end{math} so large that the discs are disjoint, do not
meet the axis~\begin{math} y=0 \end{math} and are contained in the neighborhood of the origin where the expansions
of Steps~1 and~2 hold.

The sum converges in every\nobreakspace \(C^j.\) Indeed the $ j $th derivatives of the~\(n\)th term are bounded
by a constant times\nobreakspace $\mathrm e^{-a_n} r_n^{-j},$ and
\begin{math}-a_n+j \log \left(1/r_n \right)=-\mathrm e^{n^2}+8 j \left(n+1 \right)^2.\end{math}
Hence\nobreakspace \begin{math} W \in C_c^\infty. \end{math} Each summand vanishes near the axis. Uniform convergence of all
derivatives therefore gives vanishing of every derivative of~$ W $ on the axis, even at the
accumulation point\nobreakspace \ensuremath{(0,0)} of the centers. The function is even in both variables, since~$\chi$ is
radial and the centers are\nobreakspace \ensuremath{(0,\pm t_n).}

We verify the hypotheses for\nobreakspace \begin{math} V_\rho+W \end{math} with\nobreakspace $R=-I.$ Regularity and invariance
in~\eqref{hyp:symmetry-and-regularity} hold since\nobreakspace \begin{math} W \end{math} is smooth and even under inversion. The zeros are the same
as those of\nobreakspace \begin{math} V_{\rho}, \end{math} with the same Hessians, because\nobreakspace \begin{math} W \ge 0 \end{math} is supported near the origin,
where\nobreakspace \begin{math} V_\rho > 0. \end{math} Adding\nobreakspace \(W \geq 0\) keeps the bounds in~\eqref{hyp:confinement}. The
perturbation does not decrease the Agmon length of a path and does not change the length of the
axis, so the axis remains the unique minimizer at~\begin{math} \rho=0. \end{math} All derivatives of the potential along the
axis are unchanged. In particular the Jacobi operator is the same, which
gives~\eqref{hyp:jacobi-fields}. The action is a smooth function of the displacement in\nobreakspace \begin{math} H^1, \end{math}
and its derivatives of all orders at the axial path involve only derivatives of the potential on
the axis. Differentiating the equation that defines the constrained minimizer implicitly, we see
that the reduced action\nobreakspace \begin{math} k_0 (r) \end{math} has the same Taylor coefficients at\nobreakspace \begin{math} r=0 \end{math} as without\nobreakspace \begin{math} W. \end{math}
This gives~\eqref{hyp:quartic-minimum} with the same\nobreakspace \begin{math} q_{2 m}. \end{math} The extra eigenvalue of the
Jacobi operator is still exactly\nobreakspace \begin{math} \rho, \end{math} and the family is smooth in\nobreakspace \begin{math} \rho \end{math} and\nobreakspace $X.$
Therefore~\eqref{hyp:eigenvalue-parameter} follows from the sufficient condition verified in
\S\ref{sec:second-jacobi-field}.

\smallskip\noindent\emph{Step 5: the first variation of the signed gap.}
We compare the gaps\nobreakspace \begin{math} \Delta_h^{\mathrm{sgn}} \end{math} and\nobreakspace \begin{math} \Delta_{h, 0}^{\mathrm {sgn}} \end{math} directly.
Write
\begin{equation*}
  J_h \coloneqq \left\langle u,W v \right\rangle,\qquad M_\ell \coloneqq \int_{\mathbb R^2}
    W^\ell \left(\left\lvert u \right\rvert^2+\left\lvert v \right\rvert^2 \right)
    \,\mathrm d X,\quad \ell=1,2.
\end{equation*}
Then\nobreakspace \begin{math} J_h \end{math} is real: the substitution~\begin{math} X \mapsto-X \end{math} exchanges\nobreakspace \begin{math} u \end{math} and\nobreakspace \begin{math} v, \end{math} preserves\nobreakspace \begin{math} W \end{math}
and turns\nobreakspace \begin{math} \int \bar {u} W v \end{math} into its conjugate. We claim that, for some\nobreakspace \begin{math} c > 0, \end{math}
\begin{equation}\label{eq:linear-perturbation}
  \Delta_h^{\mathrm{sgn}} - \Delta_{h,0}^{\mathrm{sgn}}=-2 J_h+\mathcal O \left(h^{-1} M_2+\exp
    \left(-\tfrac{S+c}{h} \right) \right).
\end{equation}
The even and odd functions\nobreakspace \begin{math} u+v \end{math} and\nobreakspace \begin{math} u - v \end{math} are trial states for the lowest level in
each parity sector. We first show that their Rayleigh quotients differ from the true energies
only by the error in~\eqref{eq:linear-perturbation}. Then we compute the quotients.

\smallskip\noindent\emph{Size of~$M_{\ell}.$}
On the line~\(x=0\) we have~\begin{math} 2 \operatorname{Re} \Psi ( 0, \pm t_{ k } ) = F ( t_{ k } ) \geq D + c ( \rho
t_{ k }^{ 2 } + t_{ k }^{2 m} ) \end{math} by Step~2. On the $ k $th pair of discs the phase differs from its value
at the center by at most \begin{math} \mathcal {O} \left ( r_{k} \right ) = o \left ( t_{k}^{2 m} \right ), \end{math} since
\(t_{k} \geq 1 / k.\) After increasing~\(n_0\) and decreasing~$c$ we get on this pair
\begin{equation*}
  2 \operatorname{Re} \Psi \left ( \pm X \right ) \geq D + c \left ( \rho t_{k}^{2} + t_{k}^{2 m} \right ).
\end{equation*}
As~\begin{math} \left \lvert u \right \rvert^{2} \leq C h^{-1} \mathrm{e}^{-2 \operatorname{Re} \Psi / h} \end{math} near the
origin, it follows that
\begin{math} M_{\ell} = \mathcal{O} \left ( h^{-1} \mathrm{e}^{-D / h} \right ). \end{math}

\smallskip\noindent\emph{The trial energies and the next level.}
Let~\(E_{+}, E_{-}\) be the lowest eigenvalues of~\(P^{0} + W\) on even and odd functions,
and~\(\lambda_{+}, \lambda_{-}\) the Rayleigh quotients of~$u + v$ and~$u - v$ for~\(P^{0} + W.\) Then
\begin{equation*}
  \lambda_{ \pm } - \mu = \frac{N_{ \pm }}{\left \lVert u \pm v \right \rVert^{2}}, \qquad N_{ \pm } = \left \langle u
 \pm v, ( P^{0} - \mu ) ( u \pm v ) \right \rangle + \left \langle u \pm v, W ( u \pm v ) \right \rangle.
\end{equation*}
By the bounds of Step~1 for residuals, norms and overlap, and by
\begin{math} \left \lvert u \pm v \right \rvert^{2} \leq 2 ( \left \lvert u \right \rvert^{2} + \left \lvert v
\right \rvert^{2} ), \end{math}
\begin{equation}\label{eq:p7-trial-size}
  \left \lVert u \pm v \right \rVert^{2} = 2 + \mathcal{O} \left ( \mathrm{e}^{-d / h} \right ), \qquad N_{ \pm } =
    \mathcal{O} \left ( \mathrm{e}^{-d / h} + M_{1} \right ).
\end{equation}
Hence \begin{math} \lambda_{ \pm } = \mu + o \left ( h \right ). \end{math} For~$P^{0}$ there are two levels below~$h E_{*}$
with~$E_{*}$ as in Lemma~\ref{lem:common-spectral}, one in each sector
by~\eqref{eq:two-level-reduction}, and~\(\mu \leq h ( E_{*} - c ).\) The second level of~$P^{0}$ in
either sector is therefore at least~\(\mu + c h.\) By the min--max principle and~$W \geq 0$ the same
lower bound holds for the second level of~\(P^{0} + W\) in either sector.

\smallskip\noindent\emph{Temple's inequality.}
In this situation Temple's inequality~\cite[Theorem~4.13, (4.38)]{TeschlQM} gives
\begin{equation*}
  0 \leq \lambda_{ \pm } - E_{ \pm } \leq \frac{\left \lVert \left ( P^{0} + W - \mu \right ) \left ( u \pm 
    v \right ) \right \rVert^{2}}{\left \lVert u \pm v \right \rVert^{2} \left ( \mu + c h -
    \lambda_{ \pm } \right )} \leq C h^{-1} \left ( \mathrm{e}^{-2 d / h} + M_{2} \right ).
\end{equation*}
We recall the argument. The cutoffs are smooth and~$W$ is bounded, so~$u \pm v$ is in the
domain of~\(P^{0} + W.\) Consider the spectral measure of the normalized trial
state in its parity sector, and let brackets denote the mean with respect to this probability
measure. It is supported in~\begin{math} \{ E_{ \pm } \} \cup [ \mu + c h, \infty ), \end{math} where
\begin{math} \left ( s - E_{ \pm } \right ) \left ( s - \mu - c h \right ) \geq 0. \end{math} Its mean~$\langle s \rangle$
is~$\lambda_{ \pm }.$ Integrating the last inequality gives
\begin{equation*}
  0 \leq \langle s^{2} \rangle - ( E_{ \pm } + \mu + c h ) \lambda_{ \pm } + E_{ \pm } ( \mu + c h ) =
    \operatorname{Var} ( s ) - ( \lambda_{ \pm } - E_{ \pm } ) ( \mu + c h - \lambda_{ \pm } ),
\end{equation*}
and the variance is at most~\begin{math} \left \langle \left ( s - \mu \right )^{2} \right \rangle. \end{math} Therefore
\begin{equation*}
  \left ( \lambda_{ \pm } - E_{ \pm } \right ) \left ( \mu + c h - \lambda_{ \pm } \right ) \leq 
    \operatorname{Var} \left ( s \right ) \leq \left \langle \left ( s - \mu \right )^{2} \right \rangle =
    \frac{\left \lVert \left ( P^{0} + W - \mu \right ) \left ( u \pm v \right ) \right \rVert^{2}}{\left \lVert
    u \pm v \right \rVert^{2}}.
\end{equation*}
For the last bound use~\begin{math} \mu + c h - \lambda_{ \pm } \geq c h / 2, \end{math} the residual bound~\(\mathcal{O} (
\mathrm{e}^{-d / h} )\) and \begin{math} \left \lVert W ( u \pm v ) \right \rVert^{2} \leq 2 M_{2}. \end{math}

\smallskip\noindent\emph{The difference of the trial energies.}
Replacing the denominator~\(\left \lVert u \pm v \right \rVert^{2}\) of~\(\lambda_{ \pm } - \mu\) by two
introduces by~\eqref{eq:p7-trial-size} an error~\begin{math} \mathcal{O} \left ( \mathrm{e}^{-2 d / h} +
\mathrm{e}^{-d / h} M_{1} \right ). \end{math} Since $2 d > S$ and~\(D + d > S,\) this is
\begin{math} \mathcal{O} ( \mathrm{e}^{-( S + c ) / h} ). \end{math} Thus
\begin{equation*}
  \lambda_{-} - \lambda_{+} = \tfrac{1}{2} ( N_{-} - N_{+} ) + \mathcal{O} \big( \mathrm{e}^{-( S + c ) / h}
    \big ).
\end{equation*}
All this holds in particular for~$W = 0.$ We subtract the unperturbed quotients. The terms with
\(P^{0} - \mu\) cancel, and the diagonal terms~\(\langle u, W u \rangle,\) \(\langle v, W v \rangle\)
cancel in the difference of odd and even energies, since
\begin{equation*}
  \tfrac{1}{2} \big( \left \langle u - v, W \left ( u - v \right ) \right \rangle - \left \langle u + v, W
    \left ( u + v \right ) \right \rangle \big ) = -2 \operatorname{Re} \left \langle u, W v
    \right \rangle = -2 J_{h}.
\end{equation*}
Together with Temple's inequality for~$W$ and for~$W = 0$ this
proves~\eqref{eq:linear-perturbation}.

\smallskip\noindent\emph{Uniformity.}
The formula~\eqref{eq:linear-perturbation} holds with the same~$c,$ the same constant in the error and the same
range~\(0 < h \leq h_{0}\) for all~\(0 < \rho \leq \rho_{0}\) and~\(0 \leq \varepsilon \leq c_{0} \sqrt{\rho}.\) So~$\rho$
and~$\varepsilon$ may also depend on~$h.$ To see this we go through the constants used. The exponent~\(d = S - r'\) is fixed, since~\(S = 4 / 3\)
for all~$\rho.$ The bounds for residuals, norms and overlap and the distance~$c h$ to the next level come from the weighted
estimate~\eqref{weighted-state} and Lemma~\ref{lem:common-spectral}, which are uniform for the family. By~\eqref{real-phase}
we have~$D \geq S,$ so~\(D + d - S \geq d\) and~$2 d - S$ have positive lower bounds. The
bound for~$M_{\ell}$ uses only~\(2 \operatorname{Re} \Psi ( \pm X ) \geq D\) on the discs and the uniform bound for~$p.$
It gives~\begin{math} \lambda_{ \pm } - \mu = \mathcal{O} ( \mathrm{e}^{-c / h} ) \end{math} uniformly, which fixes~$h_{0}$ in Temple's inequality.

For later use we record what was needed about the perturbation. The
formula~\eqref{eq:linear-perturbation} only requires disjoint discs
with~\begin{math} r_{k} = o \left ( t_{k}^{2 m} \right ) \end{math}
and~\begin{math} \sum_{k} \mathrm{e}^{-a_{k}} r_{k}^{-j} < \infty \end{math} for all~$j.$

\smallskip\noindent\emph{Step 6: the discs that contribute.}
Write~\(\eta = 1 / h.\) We decide which pairs of discs in~\eqref{eq:flat-discs} contribute
to~$J_{h}$ and~$M_{\ell}.$ Close to the axis the overlap is largest but the bumps are smallest.
As~$\eta$ grows, the overlap matters more, and the dominant pair moves towards the axis.

With~$F$ the \hyperlink{overlap-phase}{decay rate} on~$x = 0,$ the~$k$th pair contributes at
most \begin{math} C m_{k} \mathrm{e}^{C \eta r_{k} - \left ( \ell - 1 \right ) a_{k}} \end{math} to~$M_{\ell},$ where
\begin{equation*}
  m_{k} = \eta \mathrm{e}^{-L_{k}}, \quad L_{k} = A_{k} + \eta F_{k}, \quad A_{k} = a_{k} + 2 \log
    \left ( 1 / r_{k} \right ), \quad F_{k} = F \left ( t_{k} \right ).
\end{equation*}
Indeed the area of the discs gives~\(r_{k}^{2},\) the factor~$W^{\ell}$ is at most
\(C \mathrm{e}^{-\ell a_{k}},\) and on either disc
\begin{math} \left \lvert u \right \rvert^{2} + \left \lvert v \right \rvert^{2} \leq C \eta \exp ( -\eta F_{k} + C \eta
r_{k} ), \end{math} because \begin{math} 2 \operatorname{Re} \Psi \left ( \pm X \right ) = F_{k} + \mathcal{O} \left ( r_{k}
\right ) \end{math} there. The product of these bounds is as stated, since
\begin{math} m_{k} = \eta r_{k}^{2} \mathrm{e}^{-a_{k} - \eta F_{k}}. \end{math}

Thus the largest~$m_{k}$ corresponds to the smallest of the affine
functions~\(L_{k} \left ( \eta \right ).\) Their intercepts~$A_{k}$ increase in~$k$ while their
slopes~$F_{k}$ decrease. Consecutive lines meet at
\begin{equation*}
  T_{k} = \frac{A_{k + 1} - A_{k}}{F_{k} - F_{k + 1}}, \qquad c a_{k + 1} \leq T_{k} \leq C k^{2 m +
    1} a_{k + 1}.
\end{equation*}
For these bounds, \begin{math} A_{k + 1} - A_{k} = a_{k + 1} - a_{k} + 16 ( k + 2 )^{2} - 16 ( k + 1 )^{2} \asymp a_{k +
1} \end{math} and~\(F_{k} - F_{k + 1} \leq C.\) By~\eqref{eq:p7-rate-derivatives}, \begin{math} t_{k + 1} \geq 1 / ( k + 1 ) \end{math}
and the lower bound for~\(t_{k} - t_{k + 1},\)
\begin{equation*}
  F_{k} - F_{k + 1} \geq c t_{k + 1}^{2 m - 1} \left ( t_{k} - t_{k + 1} \right ) \geq c' / k^{2 m + 1}.
\end{equation*}
Consequently
\begin{equation*}
  \frac{T_{k + 1}}{T_{k}} \geq \frac{c\,a_{k + 2}}{C k^{2 m + 1} a_{k + 1}} = \frac{c\,\mathrm{e}^{2 k +
    3}}{C k^{2 m + 1}} \longrightarrow \infty,
\end{equation*}
uniformly in~$\rho, \varepsilon.$ Taking~$n_{0}$ large, we may assume~\(T_{k + 1} > 8 T_{k}\) for
all~\(k \geq n_{0}.\) Then the~$T_{k}$ increase and at most one lies in~\(\left [ H / 2, 4 H \right ].\)
For all~$j$ we have the identity
\begin{equation}\label{eq:p7-line-difference}
  L_{j} - L_{j + 1} = \left ( \eta - T_{j} \right ) \left ( F_{j} - F_{j + 1} \right ).
\end{equation}
Hence for~\(T_{k - 1} \leq \eta \leq T_{k}\) the sequence~$L_{j}$ decreases in~$j$ up to~$j = k$
and increases afterwards, so that~\(L_{k} \leq L_{j}\) for every~$j.$

Now let~$H$ be large and take~$n$ such that~\begin{math} T_{n - 1} < H / 2 \leq T_{n}. \end{math} We retain the
indices~\(\mathcal{I} = \left\{ n, n + 1 \right\}\) if~\(T_{n} \leq 4 H,\) and
\(\mathcal{I} = \left\{ n \right\}\) otherwise. For~\(H - 1 \leq \eta \leq 2 H + 1\) the
number~$\eta$ lies between~\(T_{n - 1}\) and~\(T_{\max \mathcal{I}}.\) So the
minimum~$L$ of the~$L_{k}$ occurs in~$\mathcal{I}.$ For the other indices
\begin{equation*}
  L_{k} - L \geq
  \begin{cases}
    \left( \eta - T_{k} \right) \left( F_{k} - F_{k + 1} \right) \geq c H / k^{2 m + 1}, & k < n, \\
    \left( 1 - \eta / T_{k - 1} \right) \left( A_{k} - A_{k - 1} \right) \geq c a_{k}, & k > \max
      \mathcal{I}.
  \end{cases}
\end{equation*}
In the first line we used~\(L \leq L_{k + 1},\) the identity~\eqref{eq:p7-line-difference}
and~\begin{math} T_{k} \leq T_{n - 1} < H / 2. \end{math} In the second line we used~\(L \leq L_{k - 1}\) and
\begin{math} ( T_{k - 1} - \eta ) ( F_{k - 1} - F_{k} ) = ( 1 - \eta / T_{k - 1} ) ( A_{k} - A_{k - 1} ), \end{math} together
with~\begin{math} T_{k - 1} \geq T_{\max \mathcal{I}} > 4 H. \end{math}

The term~$C \eta r_{k}$ in the bound for the $k$th pair is absorbed in either line by
taking~$n_{0}$ large. For~$k < n$ this holds because~\begin{math} r_{k} k^{2 m + 1} \to 0. \end{math} For~$k > \max
\mathcal{I}$ we have \begin{math} \eta r_{k} \leq C T_{k - 1} r_{k} \leq C' k^{2 m + 1} r_{k} a_{k}, \end{math} which is an arbitrarily
small multiple of~$a_{k}$ for large~$n_{0}.$

We record four consequences of the choice of~$n.$
\begin{equation}\label{eq:p7-selected-index}
  a_{n} = o ( H ), \qquad H \leq C n^{2 m + 1} a_{n + 1}, \qquad \log H \asymp n^{2}, \qquad H r_{n} =
    \mathcal{O} \left ( H^{-6} \right ).
\end{equation}
For the first, \begin{math} H / 2 > T_{n - 1} \geq c a_{n} / ( F_{n - 1} - F_{n} ) \end{math} and~\begin{math} F_{n - 1} - F_{n} = o
\left ( 1 \right ). \end{math} The second follows from~\(H / 2 \leq T_{n}.\) The first two give \begin{math} n^{2} \leq \log H \leq ( n
+ 1 )^{2} + \mathcal{O} ( \log n ) \end{math} for large~$H.$ Finally
\begin{equation*}
  H^{7} r_{n} \leq C n^{7 ( 2 m + 1 )} a_{n + 1}^{7} a_{n + 1}^{-8} \longrightarrow 0 .
\end{equation*}
For large~$H$ we also have~\(a_{n} \leq H < a_{n + 2},\) so~$q ( H )$ is~$t_{n}$ or~\(t_{n + 1}.\) Since
\begin{math} t_{n + 1} / t_{n} \to 1, \end{math}
\begin{equation}\label{eq:p7-heights-count}
  t_{j} \sim q \left( H \right) \qquad ( j \in \mathcal{I},\ H \to \infty ).
\end{equation}

\smallskip\noindent\emph{Step 7: the contribution of the retained pairs.}
From now on~$\rho$ and~$\varepsilon$ are fixed. Put
\begin{math} m_{\mathcal{I}} = \sum_{j \in \mathcal{I}} m_{j}, \end{math} so that
\(m_{\mathcal{I}} \geq \eta \mathrm{e}^{-L}.\) We show that all terms
in~\eqref{eq:linear-perturbation} except the contribution of the retained pairs to~$J_{h}$ are
negligible compared with~$m_{\mathcal{I}},$ and then evaluate this contribution. Throughout
\(H - 1 \leq \eta \leq 2 H + 1.\)

\smallskip\noindent\emph{Discarded pairs.}
After division by~$m_{\mathcal{I}}$ the terms of~$M_{1}$ with~$k \notin \mathcal{I}$ are at most
\begin{equation*}
  C \sum_{n_{0} \leq k < n} \mathrm{e}^{-c H / k^{2 m + 1}} + C \sum_{k > \max \mathcal{I}} \mathrm{e}^{-c
    a_{k}} = \mathcal{O} \left ( n \mathrm{e}^{-c H / n^{2 m + 1}} + \mathrm{e}^{-c a_{n + 1}} \right ).
\end{equation*}
By~\eqref{eq:p7-selected-index} this is~\(\mathcal{O}_{N} ( H^{-N} )\) for every~$N.$ The discarded terms
in~$J_{h}$ satisfy the same bound by
\begin{math} 2 \left \lvert u v \right \rvert \leq \left \lvert u \right \rvert^{2} + \left \lvert v \right \rvert^{2}. \end{math}

\smallskip\noindent\emph{Quadratic and exponential errors.}
The quadratic term has an extra factor~\begin{math} \mathrm e^{-a_j} \end{math} for each retained~$ j, $ and
\begin{math} a_j \ge a_n=\mathrm e^{n^2},\end{math} which is larger than any multiple of~\begin{math} \log H \asymp n^{2}. \end{math}
Hence \begin{math} M_{2} / m_{\mathcal I} = \mathcal O_{N} \left ( H^{-N} \right ) \end{math} for all~$ N, $ and so
is~\begin{math} h^{-1} M_{2} / m_{\mathcal I}. \end{math} By~$L \le L_n$ and the
bound~\eqref{eq:unperturbed-interaction} for the unperturbed gap,
\begin{equation*}
  \frac{\left \lvert \Delta_{h, 0}^{\mathrm{sgn}} \right \rvert}{m_{\mathcal{I}}} \leq \frac{C}{\eta} \exp
    \big( A_{n} - \eta ( D + c' - F_{n} ) \big ).
\end{equation*}
This is exponentially small in~$H$ since~$F_{n} \to D$
and~\(A_{n} = o \left ( H \right ).\) The same argument applies to~\(\mathrm{e}^{-( S + c ) / h},\)
because~\(S + c > D\) for small~$\rho.$

\smallskip\noindent\emph{The retained pairs.}
In the integral for~$J_{h}$ over the discs of index~$j \in \mathcal{I}$
substitute~\begin{math} X = \pm \left ( X_{j} + r_{j} Z \right ). \end{math} On the disc centered at~$X_{j}$ the
expansion of~$\bar{u} v$ in Step~1 gives
\begin{equation*}
  \eta r_{j}^{2} \mathrm{e}^{-a_{j}} \int \chi ( Z ) \exp \Big( -\eta \big( \overline{\Psi} ( X_{j} + r_{j}
    Z ) + \Psi ( -X_{j} - r_{j} Z ) \big ) \Big ) \big( \overline{p} ( X_{j} + r_{j} Z ) p ( -X_{j} - r_{j} Z ) +
    \mathcal{O} ( \mathrm{e}^{-c \eta} ) \big )\,\mathrm{d} Z .
\end{equation*}
At the center the phase is~\begin{math} f ( t_{j} ) = F_{j} + \mathrm{i} \vartheta ( t_{j} ). \end{math} It varies
by~\(\mathcal{O} ( r_{j} )\) on the disc, and so does the amplitude. Replacing both by their values at
the centers gives an error \(\mathcal{O} \left ( H r_{n} \right )\) after
division by~$m_{\mathcal{I}}.$ Since~\(\int \chi = 1,\) the disc centered at~$X_{j}$
contributes the leading term
\begin{equation*}
  \underbrace{\eta r_{j}^{2} \mathrm{e}^{-a_{j} - \eta F_{j}}}_{m_{j}} \overline{p_{0} \left ( X_{j}
    \right )} p_{0} \left ( -X_{j} \right ) \,\mathrm{e}^{-\mathrm{i} \eta \vartheta \left ( t_{j}
    \right )}.
\end{equation*}
The reflected disc contributes its conjugate, because~$X \mapsto - X$ conjugates~$\bar{u} v.$ The
two together give twice the real part. The factor~$-2$
in~\eqref{eq:linear-perturbation} thus gives
\begin{equation}\label{eq:two-pairs}
  -\frac{\Delta_{1 / \eta}^{\mathrm{sgn}}}{4 m_{\mathcal{I}}} = \operatorname{Re} \sum_{j \in 
    \mathcal{I}} \frac{m_{j}}{m_{\mathcal{I}}} b_{j} \mathrm{e}^{\mathrm{i} \omega_{j} \eta} +
    \mathcal{O}_{C^{4}_{\eta}} \left ( H^{-1} \right ), \quad b_{j} = \overline{p_{0} \left ( X_{j} \right )}
    p_{0} \left ( -X_{j} \right ), \quad \omega_{j} = -\vartheta \left ( t_{j} \right ).
\end{equation}
The amplitudes are defined and bounded uniformly in the parameters. In fact~$ b_{j} $ is the value at~\begin{math} y=t_j \end{math}
of~\begin{math} \overline{p_0 (0,y)}\,p_0 (0,-y),\end{math} which by Step~1 is continuous in~\(( y, \rho, \varepsilon )\)
for~\(\lvert y \rvert \leq r_{0}\) and small~\(\rho, \varepsilon \geq 0,\) including~\(\rho = \varepsilon = 0.\) Its derivative
in~$y$ is uniformly bounded, so
\begin{equation}\label{eq:p7-amplitude}
  b_{j} = \left \lvert p_{0} ( 0 ) \right \rvert^{2} + \mathcal{O} ( t_{j} )
\end{equation}
with a constant independent of~\(j, \rho, \varepsilon.\) In particular~$\lvert b_{j} \rvert$ is bounded below
for~\(j \geq n_{0},\) if~$n_{0}$ is large. The error in~\eqref{eq:two-pairs}, in contrast, is estimated
for fixed~$\rho, \varepsilon$ only.

So far we have~\eqref{eq:two-pairs} with an error that is small in the supremum norm. The
notation~\(\mathcal{O}_{C^{4}_{\eta}}\) means that the error and its first four derivatives in~$\eta$ have
this size on~\([H, 2 H].\) This is the content of the next step.

\smallskip\noindent\emph{Step 8: derivatives of the error.}
We extend the error to complex~$\eta,$ where it is at most exponentially large, and
interpolate with the small bound on the real axis by the two-constants
estimate~\eqref{eq:two-constants}. Cauchy's estimate then bounds the derivatives. For this
we first need a smaller error on the real axis.

Use~\(p \left ( \cdot, h \right )\) through order four in place of~$p_{0}.$ That is, let
\begin{math} p = \sum_{i = 0}^{4} h^{i} p_{i} + \mathcal{O} ( h^{5} ) \end{math} be the expansion of the symbol and put
\begin{equation*}
  B_{j} ( \eta ) = \sum_{i = 0}^{4} \eta^{-i} \sum_{k + l = i} \overline{p_{k} ( X_{j} )}\,p_{l} ( -X_{j} ),
    \qquad B_{j} = b_{j} + \mathcal{O} ( \eta^{-1} ).
\end{equation*}
Let~$\mathcal{E} ( \eta )$ be the difference between the left side of~\eqref{eq:two-pairs} and
\begin{equation*}
  \tfrac{1}{2} \sum_{j \in \mathcal{I}} \frac{m_{j} ( \eta )}{m_{\mathcal{I}} ( \eta )} \Big( B_{j} ( \eta )
    \mathrm{e}^{\mathrm{i} \omega_{j} \eta} + \overline{B_{j} ( \bar{\eta} )}\,\mathrm{e}^{-\mathrm{i}
    \omega_{j} \eta} \Big ).
\end{equation*}
For real~$\eta$ the last expression is the real part of~\begin{math} \sum_{j} ( m_{j} / m_{\mathcal{I}} ) B_{j}
\mathrm{e}^{\mathrm{i} \omega_{j} \eta}. \end{math} By Step~7 and~\begin{math} H r_{n} = \mathcal{O} ( H^{-6} ) \end{math} all errors are
at most of the order of the truncation of~$p,$ so
\begin{equation*}
  \mathcal{E} ( \eta ) = \mathcal{O} \left ( H^{-5} \right ) \qquad ( H - 1 \leq \eta \leq 2 H + 1 ).
\end{equation*}

\smallskip\noindent\emph{Holomorphic extension.}
Fix~\begin{math} \eta_{0} \in \left [ H, 2 H \right ]. \end{math} We show that~$\mathcal{E}$ is holomorphic and bounded
by~$\mathrm{e}^{C H}$ on the disc~\(\lvert \eta - \eta_{0} \rvert < 1.\) The exponentials
and~$B_{j}$ are holomorphic there and at most~$C.$ It remains to consider the energies
and~$m_{\mathcal{I}}.$

First we have the bound
\begin{equation*}
  \left\lvert A \right\rvert^2 = y^2 \leq C \left( V_\rho + W \right) \qquad \text{on } \mathbb{R}^{2}.
\end{equation*}
Near the wells it follows from the positive Hessians of~$V_\rho$ at the points~$\lparen \pm 1, 0 \rparen ,$ at
infinity from~\begin{math} V_\rho \geq ( 1 - x^2 - y^2 )^2, \end{math} and in the remaining compact set
from~\( V_{\rho} > 0. \) Recall that~\begin{math} W \ge 0. \end{math} Because of this bound the resolvent argument in
Lemma~\ref{lem:parity-eigenvalues} applies on the whole space, without exhaustion by bounded sets.
We repeat it. Let~\(h_0=1/\eta_0\) and~\begin{math} h=1/\eta=h_0 (1+t), \end{math} so
\(\lvert t \rvert \leq 2 / H.\) In one parity sector let~\begin{math} P \lparen t\rparen \end{math} denote~\(P^0 + W\) at~\begin{math} h, \end{math}
let~\begin{math} D (t)=-\mathrm i h \nabla-\varepsilon A \end{math} be the magnetic momentum, and put
\(Q=P \lparen 0\rparen +h_{0}.\) Then
\[
  D (t)=(1+t) D (0)+\varepsilon t A,\qquad \lVert D (0) Q^{-1/2} \rVert \le 1,\qquad
    \lVert A Q^{-1/2} \rVert \le C.
\]
Expanding the form~\begin{math} \langle D ( \bar {t} ) f, D ( t ) g \rangle \end{math} we get
\begin{math} \lVert Q^{-1 / 2} ( P ( t ) - P ( 0 ) ) Q^{-1 / 2} \rVert \leq C \lvert t \rvert. \end{math} Let~$\zeta$ lie on
the circle of radius~\(c h_{0} / 3\) about the lowest eigenvalue in the sector. By Step~5 the next
eigenvalue is at distance at least~\(c h_{0},\) after decreasing~$c,$ and the lowest one is~\(\mathcal{O} ( h_{0} ).\) Hence
\begin{equation*}
  \lVert Q^{1 / 2} ( P ( 0 ) - \zeta )^{-1} Q^{1 / 2} \rVert = \sup_{\sigma} \frac{\sigma +
    h_{0}}{\lvert \sigma - \zeta \rvert} \leq C,
\end{equation*}
where~$\sigma$ runs over the spectrum of~\(P ( 0 ).\) For small~$\lvert t \rvert$ the Neumann series
shows that the circle stays in the resolvent set of~\(P ( t ),\) and that the spectral projection
for its interior is holomorphic in~$t$ and has rank one. The enclosed eigenvalue is therefore
holomorphic and bounded by~\(C h_{ 0 }.\) For real~$ t $ it is the lowest eigenvalue in the sector, because the same
Neumann series applies for real~$\zeta$ below the circle and shows that there is no spectrum there. So it agrees
with~$E_+$ or~\(E_{-}\) at~$ h. $ Since~\begin{math} \lvert t \rvert \le 2/H, \end{math} this applies on the
disc for large~$ H. $ In particular the signed gap is a real analytic function of~\(\eta,\) and
multiplicities of its zeros are defined.

For the weights, the arguments of the two complex numbers~\(m_n ( \eta )\) and~$m_{n+1} (\eta)$
differ on the disc by at most \begin{math} \left\lvert F_n - F_{n+1} \right\rvert \lvert \operatorname{Im} \eta \rvert=o
\left(1 \right). \end{math} Their sum therefore does not vanish, and it has modulus at
least~\(\lvert m_{n} ( \eta ) \rvert.\) Since~\(A_{n} = o ( H ),\)
\begin{equation*}
  \lvert m_{\mathcal{I}} ( \eta ) \rvert \geq \lvert \eta \rvert \exp ( -A_{n} - F_{n} \operatorname{Re} \eta
    ) \geq \mathrm{e}^{-C H},
\end{equation*}
and~\(\lvert m_{j} / m_{\mathcal{I}} \rvert \leq 1\) for~$j \in \mathcal{I}.$ Thus~$\mathcal{E}$
is holomorphic with~\(\lvert \mathcal{E} \rvert \leq \mathrm{e}^{C H}\) on the unit disc
about~$\eta_{0}.$

\smallskip\noindent\emph{Interpolation.}
Apply~\eqref{eq:two-constants} to~\(z \mapsto \mathcal{E} ( \eta_{0} + z ),\) with~$C H$ as the
upper bound for the logarithm on the disc and~\(\log ( C H^{-5} )\) as the bound on the real
diameter. For~\(\lvert z \rvert \leq 1 / H\) the last factor in~\eqref{eq:two-constants} is at
least~\(1 - 3 / H.\) Hence
\begin{equation*}
  \log \lvert \mathcal{E} ( \eta_{0} + z ) \rvert \leq \log ( C H^{-5} ) + \frac{3}{H} \big( C H - \log
    ( C H^{-5} ) \big ) \leq \log ( C H^{-5} ) + C',
\end{equation*}
so~$\mathcal{E}$ is still~\(\mathcal{O} \left ( H^{-5} \right )\) on the disc of radius~$1 / H.$
Cauchy's estimate bounds the fourth derivative at~$\eta_{0}$ by~\begin{math} 4!H^{4} \mathcal{O} \left ( H^{-5} \right )
= \mathcal{O} \left ( H^{-1} \right ), \end{math} and the lower derivatives by less.

It remains to return from~$B_{j}$ to~$b_{j}.$ The terms of~$B_{j}$ beyond~$b_{j}$ carry a
factor~$\eta^{-i}$ with~\(1 \leq i \leq 4.\) They are multiplied by~\(\mathrm{e}^{ \pm \mathrm{i}
\omega_{j} \eta}\) and by~\(m_{j} / m_{\mathcal{I}},\) which for two indices equals
\begin{math} ( 1 + m_{k} / m_{j} )^{-1}, \end{math} $k \neq j,$ with
\begin{math} m_{n + 1} / m_{n} = \exp ( A_{n} - A_{n + 1} + \eta ( F_{n} - F_{n + 1} ) ). \end{math} All derivatives of
these functions are bounded. The terms beyond~$p_{0}$ are
thus~\begin{math} \mathcal{O}_{C^{4}} \left ( H^{-1} \right ), \end{math} proving~\eqref{eq:two-pairs}.

\smallskip\noindent\emph{Step 9: the statement about zeros and the case of one pair.}
Let~$I_{j}$ be the part of~\(\left [ H, 2 H \right ]\) on which~$L_{j}$ is minimal. We claim
\begin{equation}\label{eq:local-count}
  N_{1} \left ( H \right ) = N \left ( H \right ) + \mathcal{O} \left ( 1 \right ) = \sum_{j \in \mathcal{I}}
    \omega_{j} \left \lvert I_{j} \right \rvert / \pi + \mathcal{O} \left ( 1 \right ).
\end{equation}
Since~\(m_{\mathcal{I}} > 0\) is smooth in~$\eta,$ the signed gap and the left side
of~\eqref{eq:two-pairs} have the same zeros with the same multiplicities.

We use the following counting rule, which is the argument after~\eqref{eq:cosine-law} in a
form that allows a variable phase. \emph{Let~$\varphi, e$ be real~$C^{1}$ functions on an interval
with~\(\varphi' \geq 1 / 2,\) \(\lvert e \rvert \leq 1 / 8,\) \(\lvert e' \rvert \leq 1 / 8.\) Then all zeros
of~$\cos \varphi + e$ are simple, and their number differs from the increase of~$\varphi$ divided
by~$\pi$ by at most three.} To prove it, note that a zero lies in one of the bands
\begin{equation*}
  \lvert \varphi - \tfrac{\pi}{2} - k \pi \rvert \leq \arcsin \tfrac{1}{4}, \qquad k \in \mathbb{Z},
\end{equation*}
on which~\(\lvert \cos \varphi \rvert \leq 1 / 4\) and~\(\lvert \sin \varphi \rvert > 9 / 10.\) There
\begin{math} ( \cos \varphi + e )' = -\varphi' \sin \varphi + e' \end{math} has constant sign and modulus at
least~\(9 / 20 - 1 / 8 > 0.\) So each band contains at most one zero, and it is simple. If the whole
band lies in the interval, then~\(\cos \varphi = \pm 1 / 4\) at its ends with opposite signs, so
there is exactly one zero. At most two bands are cut by the ends of the interval. Finally, the
number of band centers in the interval differs from the increase of~$\varphi$ divided by~$\pi$ by
at most one.

Suppose first that~\(\mathcal{I} = \{ n \}.\) Then~\(m_{n} / m_{\mathcal{I}} = 1.\) The amplitude
\begin{math} b_{n} \to \left \lvert p_{0} \left ( 0 \right ) \right \rvert^{2} > 0, \end{math} and
\(\omega_{n} \asymp t_{n} \geq 1 / n\) with~\begin{math} n \asymp \sqrt {\log H}. \end{math} We use the
variable~\begin{math} \varphi=\omega_{n} \eta+\arg b_{n}. \end{math} In~\eqref{eq:two-pairs}
\begin{equation*}
  -\frac{\Delta_{1 / \eta}^{\mathrm{sgn}}}{4 m_{n} \lvert b_{n} \rvert} = \cos \varphi + e, \qquad e =
    \mathcal{O} \lparen H^{-1} \rparen , \quad \frac{\mathrm{d} e}{\mathrm{d} \varphi} = \mathcal{O} \lparen H^{-1}
    \omega_{n}^{-1} \rparen = \mathcal{O} \Big( \frac{\sqrt{\log H}}{H} \Big ).
\end{equation*}
By the counting rule in the variable~\begin{math} \varphi \end{math} all zeros in~\begin{math} [H, 2 H] \end{math} are simple and their
number is~\begin{math} \omega_{n} H/\pi+\mathcal{O} \lparen 1\rparen . \end{math} Since~\begin{math} I_{n}=[H, 2 H], \end{math} this
is~\eqref{eq:local-count}.

\smallskip\noindent\emph{Step 10: two pairs, change of variables.}
Now let~\begin{math} \mathcal{I} = \left\{ n, n + 1 \right\}. \end{math} The two terms have slightly different
frequencies, and their weights exchange dominance at~$\eta = T_n.$ Near this point they can
nearly cancel, and the counting rule does not apply there. We write the sum as
$\operatorname{Re} (\mathrm e^{\mathrm i \tau} a (\tau))$ with a slowly varying complex
amplitude~$ a. $ In Step~11 we treat the set where~$a$ is small, in Step~12 its complement. Put
\[
  \tau=\omega_n \eta,\quad \tau_0=\omega_n T_n,\quad \delta=1-\omega_{n+1}/
    \omega_n,\quad \lambda=\left(F_n - F_{n+1} \right)/\omega_n,\quad w=\left(1+
    \mathrm e^{\lambda \left(\tau-\tau_0 \right)} \right)^{-1}.
\]
In these steps~$\lambda$ is a small positive number, unrelated to the Rayleigh
quotients~$\lambda_\pm,$ and primes denote derivatives in~$\tau.$
By~\eqref{eq:p7-line-difference},
\begin{equation*}
  \frac {m_{n + 1}}{m_{n}} = \mathrm {e}^{L_{n} - L_{n + 1}} = \exp \big( ( \eta - T_{n} ) ( F_{n} - F_{n +
    1} ) \big ) = \exp \left ( \lambda \left ( \tau - \tau_{0} \right ) \right ),
\end{equation*}
so~\(w = m_{n} / m_{\mathcal{I}}\) and~\begin{math} 1 - w = m_{n + 1} / m_{\mathcal{I}}. \end{math} The
parameter~$\delta$ is the relative difference of the two frequencies, and~$\lambda$ is the rate at which
the weights change.

We need the size of these parameters. For our fixed~$\rho, \varepsilon$ and~$y \to 0$ the
bounds~\eqref{eq:p7-rate-derivatives} read~\(F' ( y ) \asymp y\) and~\(-\vartheta' ( y ) \asymp 1,\)
and~\(t_{n + 1} \sim t_{n}.\) By the mean value theorem
\begin{math} \omega_{n} - \omega_{n + 1} \asymp t_{n} - t_{n + 1}, \end{math} \(\omega_{n} \asymp t_{n}\) and \begin{math} F_{n} - F_{n +
1} \asymp t_{n} ( t_{n} - t_{n + 1} ). \end{math} Hence
\begin{equation*}
  \delta \asymp \left ( t_{n} - t_{n + 1} \right ) / t_{n}, \qquad \lambda \asymp t_{n} - t_{n + 1} \asymp 
    t_{n} \delta .
\end{equation*}
With~\begin{math} t_{n} - t_{n + 1} \geq 1 / ( n ( n + 1 ) ), \end{math} \begin{math} t_{n + 1} / t_{n} \geq n / ( n + 1 ) \end{math}
and~\(1 / n \leq t_{n} \to 0\) this gives
\begin{equation}\label{eq:p7-small-parameters}
  c / n^{2} \leq \delta \leq C / n, \qquad \lambda = o ( \delta ), \qquad \delta^{2} / \lambda \leq C
    \delta / t_{n} = \mathcal{O} ( 1 ).
\end{equation}

Write~$g$ for the left side of~\eqref{eq:two-pairs} as a function of~$\tau.$
Since~\begin{math} \omega_{n + 1} \eta = ( 1 - \delta ) \tau, \end{math} we have
\begin{equation*}
  g = \operatorname{Re} \left ( \mathrm{e}^{\mathrm{i} \tau} a \left ( \tau \right ) \right ) +
    o_{C^{4}_{\tau}} \left ( \delta \right ), \qquad a = w b_{n} + \left ( 1 - w \right ) b_{n + 1}
    \mathrm{e}^{-\mathrm{i} \delta \tau}.
\end{equation*}
For the error, each derivative in~$\tau$ costs a factor~\(\omega_{n}^{-1},\) and
\begin{math} H^{-1} \omega_{n}^{-4} = \mathcal{O} ( n^{4} / H ) = o \left ( \delta \right ), \end{math} as~\(\delta \geq c /
n^{2}\) and~\(n \asymp \sqrt{\log H}.\) Also~\begin{math} w' = -\lambda w \left ( 1 - w \right ). \end{math} By induction
\(w^{( j )}\) is~$\lambda^{j}$ times a polynomial in~$w,$ and~\(0 < w < 1.\) Since~$\lambda \leq 
\delta$ for large~$n,$
\begin{equation*}
  \left \lvert a^{\left ( j \right )} \right \rvert \leq C_{j} \delta^{j}, \qquad j \geq 0.
\end{equation*}

\smallskip\noindent\emph{Step 11: two pairs, the region of near cancellation.}
Fix~$K$ large. We show that the set where~\(\left \lvert a \right \rvert \leq K \delta\) is covered
by~\(\mathcal{O}_{K} ( 1 )\) intervals of bounded length, and that~$g$ has only~\(\mathcal{O}_{K} ( 1 )\) zeros on
these intervals, each of multiplicity at most three.

\smallskip\noindent\emph{Location.}
Let~\(\left \lvert a \right \rvert \leq K \delta\) at~$\tau.$ The function~\begin{math} y \mapsto \overline{p_{0} ( 0,
y )}\,p_{0} ( 0, -y ) \end{math} is smooth, so \begin{math} b_{n + 1} - b_{n} = \mathcal{O} \left ( t_{n} - t_{n + 1} \right ) =
\mathcal{O} ( t_{n} \delta ) = o \left ( \delta \right ), \end{math} and~\(\left \lvert b_{n} \right \rvert\) is
bounded below. Dividing by~$b_{n}$ we get
\begin{equation*}
  \lvert w + \left ( 1 - w \right ) \mathrm{e}^{-\mathrm{i} \delta \tau} \rvert \leq C_{K} \delta .
\end{equation*}
The reverse triangle inequality
gives~\begin{math} \left \lvert 2 w - 1 \right \rvert = \lvert w - ( 1 - w ) \rvert \leq C_{K} \delta. \end{math} From the identity
\begin{equation*}
  1 + \mathrm{e}^{-\mathrm{i} \delta \tau} = 2 \big( w + ( 1 - w ) \mathrm{e}^{-\mathrm{i} \delta \tau}
    \big ) + ( 1 - 2 w ) \big( 1 - \mathrm{e}^{-\mathrm{i} \delta \tau} \big )
\end{equation*}
it follows that~\begin{math} 1 + \mathrm{e}^{-\mathrm{i} \delta \tau} = \mathcal{O}_{K} \left ( \delta \right ). \end{math}
We take logarithms in~\begin{math} \left ( 1 - w \right ) / w = \mathrm{e}^{\lambda \left ( \tau - \tau_{0} \right )} \end{math} for the
first and
use~\begin{math} \left \lvert 1 + \mathrm{e}^{-\mathrm{i} \delta \tau} \right \rvert = 2 \left \lvert \cos \left (
\delta \tau / 2 \right ) \right \rvert \geq ( 2 / \pi ) \operatorname{dist} ( \delta \tau, \pi + 2 \pi
\mathbb{Z} ) \end{math} for the second of the bounds
\begin{equation}\label{eq:p7-cancellation-set}
  \lambda \left \lvert \tau - \tau_{0} \right \rvert \leq C_{K} \delta, \qquad \operatorname{dist} \left (
    \delta \tau, \pi + 2 \pi \mathbb{Z} \right ) \leq C_{K} \delta,
\end{equation}
with a larger~$C_{K}.$ Let~$\mathcal{B}$ be the set of all~\begin{math} \tau \in [\omega_{n} H, 2 \omega_{n} H] \end{math} that
satisfy~\eqref{eq:p7-cancellation-set}. It contains the set
where~\(\left \lvert a \right \rvert \leq K \delta.\) The first inequality describes an interval of
length~\(2 C_{K} \delta / \lambda.\) In it the second inequality
selects intervals of length at most~$2 C_{K}$ with centers spaced by~\(2 \pi / \delta.\) There are
therefore~\begin{math} \mathcal{O}_{K} \left ( 1 + \delta^{2} / \lambda \right ) = \mathcal{O}_{K} \left ( 1 \right ) \end{math}
of them by~\eqref{eq:p7-small-parameters}.

\smallskip\noindent\emph{A lower bound for some derivative of~$g.$}
On~$\mathcal{B}$ we read the implications backwards. The first inequality gives~\begin{math} w = 1 / 2 +
\mathcal{O}_{K} \left ( \delta \right ), \end{math} the second gives~\begin{math} 1 + \mathrm{e}^{-\mathrm{i} \delta \tau} =
\mathcal{O}_{K} ( \delta ), \end{math} and so~\begin{math} a = \tfrac{1}{2} b_{n} ( 1 + \mathrm{e}^{-\mathrm{i} \delta \tau} ) +
\mathcal{O}_{K} ( \delta ) = \mathcal{O}_{K} \left ( \delta \right ). \end{math} Moreover
\begin{equation*}
  a' = -\mathrm{i} \delta \left ( 1 - w \right ) b_{n + 1} \mathrm{e}^{-\mathrm{i} \delta \tau} + \mathcal{O}
    \left ( \lambda \right ), \qquad \left \lvert a' \right \rvert \asymp \delta,
\end{equation*}
since~\(w' = \mathcal{O} ( \lambda )\) and~\(\lambda = o \left ( \delta \right ).\) The constants in the last relation do not depend
on~$K$ if~$H$ is large. Applying~\(\partial_{\tau}^{2} + 1\)
to~$\mathrm{e}^{\mathrm{i} \tau} a$ removes the undifferentiated amplitude and
gives~\begin{math} \mathrm{e}^{\mathrm{i} \tau} \left ( 2 \mathrm{i} a' + a'' \right ). \end{math} As~\(a'' =
\mathcal{O} ( \delta^{2} )\) and~\begin{math} a^{( 3 )} = \mathcal{O} ( \delta^{3} ) \end{math} are~\(o \left ( \delta \right ),\) taking real
parts we get
\begin{equation*}
  g'' + g = \operatorname{Re} \big( 2 \mathrm{i} \mathrm{e}^{\mathrm{i} \tau} a' \big ) + o ( \delta ), \qquad
    g''' + g' = \operatorname{Re} \big( -2 \mathrm{e}^{\mathrm{i} \tau} a' \big ) + o ( \delta ).
\end{equation*}
For the second formula we differentiated the first and used that~$a''$ is negligible. With
\(\zeta = -2 \mathrm{e}^{\mathrm{i} \tau} a'\) the first right side
is~\(\operatorname{Re} ( -\mathrm{i} \zeta ) = \operatorname{Im} \zeta.\) Therefore
\begin{equation*}
  \left ( g''' + g' \right ) + \mathrm{i} \left ( g'' + g \right ) = -2 \mathrm{e}^{\mathrm{i} \tau} a' + o
    \left ( \delta \right ), \qquad \max_{0 \leq j \leq 3} \left \lvert g^{\left ( j \right )}
    \right \rvert \geq c \delta
\end{equation*}
at every point of~$\mathcal{B},$ with~$c$ independent of~$K.$

\smallskip\noindent\emph{Counting on~$\mathcal{B}.$}
By~\(a = \mathcal{O}_{K} ( \delta )\) and the bounds for~\(a^{( j )}\) we have
\begin{math} \left \lvert g^{( j )} \right \rvert \leq C_{K}' \delta \end{math} on~$\mathcal{B}$ for~\(0 \leq j \leq 4.\) Take a
subinterval of one of the intervals of~$\mathcal{B},$ of length below~\begin{math} c / \left ( 2 C_{K}'
\right ), \end{math} and choose~$j \leq 3$
with~\begin{math} \left \lvert g^{\left ( j \right )} \right \rvert \geq c \delta \end{math} at its midpoint.
On the subinterval this derivative varies by at most~\begin{math} C_{K}' \delta \cdot c / ( 4 C_{K}' ) = c \delta /
4, \end{math} so it does not vanish there. If~$g$ had~$j + 1$ zeros counted with multiplicity on the
subinterval, repeated use of Rolle's theorem would give a zero of~\(g^{( j )}.\) Hence~$g$ has at most
three zeros there, counted with multiplicity. A subdivision of~$\mathcal{B}$
into~\(\mathcal{O}_{K} \left ( 1 \right )\) such pieces gives~\(\mathcal{O}_{K} \left ( 1 \right )\) zeros
with multiplicity, and no zero in~$\mathcal{B}$ has multiplicity larger than three.

\smallskip\noindent\emph{Step 12: two pairs, the complement.}
We split the complement of~$\mathcal{B}$ in~\begin{math} [\omega_{n} H, 2 \omega_{n} H] \end{math} at~$\tau_{0}$ (if this point lies in the interval). It then consists
of~\(\mathcal{O}_{K} ( 1 )\) intervals, which we call components, on
which~\(\left \lvert a \right \rvert > K \delta.\) On each of them choose a continuous argument
of~$a.$ We have
\begin{equation*}
  \frac{g}{\left \lvert a \right \rvert } = \cos \left ( \tau + \arg a \right ) + o_{C^{1}} \left ( 1
    \right ), \qquad \left \lvert \left ( \arg a \right )' \right \rvert \leq \left \lvert a' / a
    \right \rvert \leq C / K < 1 / 2,
\end{equation*}
if~$K$ is fixed large enough. Indeed, let~\begin{math} e_{0} = o_{C^{4}} ( \delta ) \end{math} be the error in the formula for~$g.$
Then~\(e_{0} / \lvert a \rvert\) is~\(o ( 1 ),\) and its derivative is bounded by
\begin{math} \lvert e_{0}' \rvert / \lvert a \rvert + ( \lvert e_{0} \rvert / \lvert a \rvert ) \lvert a' / a \rvert
= o ( 1 ). \end{math} By the counting rule of Step~9 with~\(\varphi = \tau + \arg a,\) all zeros on the
components are simple. On each component their number is the increase of~$\varphi$ divided
by~$\pi,$ up to an error of at most three.

It remains to compute the increase of~$\varphi.$ We must exclude that~$\arg a$ winds.
For~\(\tau \leq \tau_{0}\) we have~\(w \geq 1 / 2,\) and~\begin{math} b_{n + 1} / b_{n} = 1 + o ( \delta ), \end{math} so
\begin{equation*}
  \operatorname{Re} \left ( a / b_{n} \right ) = w + ( 1 - w ) \cos ( \delta \tau ) + o ( \delta ) \geq 2 w -
    1 - o \left ( \delta \right ) \geq - o \left ( \delta \right ).
\end{equation*}
Since~\(\left \lvert a / b_{n} \right \rvert \geq c K \delta,\) the quotient \(a / b_{n}\) avoids the
negative real axis, and we can choose its argument in~\(\left ( -\pi, \pi \right ).\) So on this
side~\(\arg a = \mathcal{O} ( 1 ),\) uniformly over the components, and \(\varphi = \tau +
\mathcal{O} \left ( 1 \right ).\)

For~\(\tau \geq \tau_{0}\) we have~\(w \leq 1 / 2.\) Then
\begin{equation*}
  \operatorname{Re} \left ( \mathrm{e}^{\mathrm{i} \delta \tau} a / b_{n + 1} \right ) = ( 1 - w ) + w
    \cos ( \delta \tau ) + o ( \delta ) \geq 1 - 2 w - o ( \delta ) \geq - o ( \delta ),
\end{equation*}
so in the same way the argument of \(\mathrm{e}^{\mathrm{i} \delta \tau} a / b_{n + 1}\) can be chosen
in~\(( -\pi, \pi ).\) Here \(\arg a = -\delta \tau + \mathcal{O} ( 1 )\) and
\begin{math} \varphi = \left ( 1 - \delta \right ) \tau + \mathcal{O} \left ( 1 \right ). \end{math}

The set~$\mathcal{B}$ has total length~\(\mathcal{O}_{K} ( 1 ),\) and there
are~\(\mathcal{O}_{K} ( 1 )\) components. The increases of~$\varphi$ over all components on the left
of~$\tau_{0}$ therefore add up to the length of the part of~\begin{math} [\omega_{n} H, 2 \omega_{n} H] \end{math} to the left
of~$\tau_{0},$ up to~\(\mathcal{O} ( 1 ).\) As~\(\tau \leq \tau_{0}\) means~\(\eta \leq T_{n},\) where~$L_{n}$ is
minimal, this length is~\(\omega_{n} \left \lvert I_{n} \right \rvert.\) On the right we get
\begin{math} \left ( 1 - \delta \right ) \omega_{n} \left \lvert I_{n + 1} \right \rvert = \omega_{n + 1} \left \lvert
I_{n + 1} \right \rvert. \end{math} Dividing by~$\pi$ and adding the~$\mathcal{O} ( 1 )$ zeros
in~$\mathcal{B}$ proves~\eqref{eq:local-count}. All zeros outside~$\mathcal{B}$ are simple, and
those in~$\mathcal{B}$ have multiplicity at most three.

\smallskip\noindent\emph{Step 13: conclusion.}
By~\eqref{eq:p7-heights-count} and the expansion of~$\vartheta'$ in Step~2,
\begin{math} \omega_{j} = -\vartheta ( t_{j} ) \sim - \vartheta' \left ( 0 \right ) q \left ( H \right ) \end{math}
for~$j \in \mathcal{I},$ and the lengths~\(\left \lvert I_{j} \right \rvert\) add up to~$H.$ Since
\(q ( H ) \geq c / \sqrt{\log H},\) the product~\(H q ( H )\) tends to infinity and absorbs the bounded
errors in~\eqref{eq:local-count}. This
gives the asymptotics in~\eqref{eq:crossing-count} with
\begin{equation*}
  \alpha_{\rho, \varepsilon} = -\vartheta' \left ( 0 \right ) = \varepsilon \big( 4 / 3 + \mathcal{O} ( \rho +
    \varepsilon^{2} ) \big ) = \varepsilon \left ( 4 / 3 + \mathcal{O} \left ( \rho \right ) \right ),
\end{equation*}
because~\(\varepsilon^{2} \leq c_{0}^{2} \rho.\) By~\eqref{eq:p7-prescribed-count},
\begin{math} \left \lvert Q_{0} ( H ) \right \rvert \leq H q ( H )^{2} = o ( H q ( H ) ). \end{math}
The bounds~\(N - N_{1} = \mathcal{O} ( 1 )\) and on the multiplicities were proved in Steps~9 to~12.

Finally~\begin{math} H_{n} = \sqrt{a_{n} a_{n + 1}} \end{math} satisfies~\begin{math} T_{n - 1} \ll H_{n} \ll T_{n}. \end{math} Indeed by the
bounds on the intersections and~\begin{math} ( a_{n + 1} / a_{n} )^{1 / 2} = \mathrm{e}^{n + 1 / 2}, \end{math}
\begin{equation*}
  \frac{T_{n - 1}}{H_{n}} \leq C n^{2 m + 1} \mathrm{e}^{-n - 1 / 2} \longrightarrow 0, \qquad
    \frac{H_{n}}{T_{n}} \leq C \mathrm{e}^{-n - 1 / 2} \longrightarrow 0 .
\end{equation*}
For large~$n$ only index~$n$ is retained on \begin{math} \left [ H_{n}, 2 H_{n} \right ], \end{math}
so all crossings there are simple by Step~9. This choice of $H_{n}$ is independent
of~$\rho, \varepsilon.$
\end{proof}

For instance, taking \begin{math} Q_{0} \left ( H \right ) = H / \log H \end{math} gives more than $H / \log H$
simple crossings for large $H,$ while \begin{math} N \left ( H \right ) = o \left ( H \right ). \end{math} Indeed
\begin{math} N_{1} ( H ) \sim \alpha_{\rho, \varepsilon} H q ( H ) / \pi \end{math} by~\eqref{eq:crossing-count}, \begin{math} Q_{0} ( H ) = o ( H q ( H )
) \end{math} and~\(q ( H ) \to 0.\)

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
We return to the unperturbed Dirichlet states of Theorem~\ref{thm:stability}.
Write~\(u = u_{h},\) \(v = v_{h},\) \(S = S_{\rho}\) and use the gauge~\(A = \left ( -y, 0 \right ).\) In this
proof~$u$ and~$v$ are normalized states without cutoffs.

The idea is as follows. For the approximate
odd and even states \(( u - v ) / \sqrt{2},\) \(( u + v ) / \sqrt{2}\) the difference of the densities
is~\begin{math} \tfrac{1}{2} \left ( \left \lvert u - v \right \rvert^{2} - \left \lvert u + v \right \rvert^{2}
\right ) = -2 \operatorname{Re} \left ( \bar{u} v \right ). \end{math}
By the Feynman--Hellmann formula~\cite{Feynman} the derivative of a simple eigenvalue under a change~$W$ of the
potential is the integral of~$W$ times the density of its normalized eigenfunction. This suggests that a small potential~$W$ changes
the signed gap by~\(-2 \int W \operatorname{Re} ( \bar{u} v ),\) and that a positive gap closes
most efficiently if we put~$W$
where~\(\operatorname{Re} \left ( \bar{u} v \right ) > 0.\) This set consists of narrow stripes. As the
phase of~$\bar{u} v$ oscillates rapidly, the integral of the positive part of~$\operatorname{Re} ( \bar{u}
v )$ is the fraction~$1 / \pi$ of the integral of~$\lvert u v \rvert.$ A potential of height~$t$
on these stripes changes the gap by~\(2 t I_{h} / \pi,\) which leads to~\begin{math} t = \pi \Delta_{h}[0] / ( 2 I_{h} ). \end{math}

The proof has four parts. First we locate the maximum of the overlap~$\lvert u v \rvert$ and compare
it with the gap. Then we compute the factor~$1 / \pi.$ In the third part we prove the first order
formula for the gap with an error that is uniform over all~$W.$ In the last part we optimize
over~$W.$ The parameters~$\rho, \varepsilon$ are fixed. Constants~$c, C$ may depend on them unless we
say that they are uniform. The letter~$\eta > 0$ denotes a small exponent, as
in the theorem, which may decrease from line to line. It is no longer~$1 / h.$

\smallskip\noindent\emph{The overlap: expansion on~$K.$}
The compact set~$K$ does not contain the wells. Fix~\(b_{*} < 1\) such
that~\(\left \lvert x \right \rvert < b_{*}\) on the part of the minimizing
segment in~$K.$ For~\(X = \left ( x, y \right )\)
near~\begin{math} \left [ -b_{*}, b_{*} \right ] \times \left\{ 0 \right\}, \end{math}
\begin{equation*}
  \bar{u} v = h^{-1} \mathrm{e}^{- \left ( \Phi + \mathrm{i} \vartheta \right ) / h} \big( b \left ( X,
    h \right ) + \mathcal{O} \left ( \mathrm{e}^{-c / h} \right ) \big ), \qquad \Phi + \mathrm{i} \vartheta =
    \overline{\Psi \left ( X \right )} + \Psi \left ( -X \right ).
\end{equation*}
Here~$\Psi$ is the left phase in~\eqref{eq:one-well-phase}, $\Phi$ and~$\vartheta$ are real, and
\begin{math} b = b_{0} + \mathcal{O} \left ( h \right ) \end{math} is an analytic symbol with~\begin{math} a = b_{0} \left ( 0 \right ) > 0. \end{math}
In fact, if~$p$ is the symbol of~$u$ as in the proof of Proposition~\ref{prop:flat-count},
then~\begin{math} b ( X, h ) = \overline{p ( X, h )}\,p ( -X, h ) \end{math} and~\begin{math} a = \lvert p_{0} ( 0 ) \rvert^{2}. \end{math}
To use the expansion of~$u$ up to the point~\(( b_{*}, 0 )\) close to the other well, note that
Lemma~\ref{lem:coercivity} allows any interior endpoint of the arc. So \S\ref{sec:analytic-flux} applies
from either well to the far end of the interval. Replacing~$X$ by~$-X$ conjugates~$\bar{u} v.$
Hence
\begin{equation}\label{eq:p7-inversion}
  \Phi ( -X ) = \Phi ( X ), \qquad \vartheta ( -X ) = -\vartheta ( X ), \qquad b ( -X, h ) = \overline{b ( X, h )}.
\end{equation}

Elsewhere on~$K$ the overlap is exponentially smaller than~\(\mathrm{e}^{-S / h}.\) At~$\rho = 0$ the
continuous function~\(d_{-} + d_{+}\) is larger than~$S$ off the segment, because the minimizing path is
unique. On the compact set of points of~$K$ outside a fixed neighborhood of the
segment it is thus at least~\(S + 2 c.\) By the local uniform convergence of distances in
Lemma~\ref{lem:geodesic}, \(d_{-} + d_{+} > S + c\) there for small~$\rho.$
The weighted estimate~\eqref{weighted-state} for the two states and the interior
estimate~\eqref{eq:interior-estimate}
give~\begin{math} \left \lvert u v \right \rvert = \mathcal{O} \left ( \mathrm{e}^{- \left ( S + c \right ) / h} \right ) \end{math}
on this set, decreasing~$c.$ This~$c$ is uniform for small~$\rho$ and~$\varepsilon.$

\smallskip\noindent\emph{The overlap: the decay rate has a minimum at the midpoint.}
For~\(0 < \varepsilon \leq c_{0} \sqrt{\rho}\) with~$c_{0}$ small, we claim that near the segment
\begin{equation}\label{eq:stability-geometry}
  \Phi \left ( X \right ) - D \geq c \left ( \varepsilon^{2} x^{2} + \rho y^{2} \right ), \qquad D = \Phi
    \left ( 0 \right ), \qquad - \partial_{y} \vartheta \left ( 0 \right ) \asymp \varepsilon.
\end{equation}
The constants here are uniform. The term~$\rho y^{2}$ comes from the action at zero field. At zero
field~$\Phi$ is constant along the segment, and the growth~\(\varepsilon^{2} x^{2}\) comes from the
quadratic correction to the phase in~$\varepsilon.$ We treat the two in turn.

\smallskip\noindent\emph{Zero field.}
At zero field~\(\Phi = d_{-} + d_{+}.\) Join the two minimizing half-arcs
at~\(X = ( x, y )\) at time zero to a curve~$z ( s )$ between the wells. Its action is~\begin{math} d_{-} ( X ) + d_{+} ( X ). \end{math}
Write~$Y$ for its transverse coordinate. In this paragraph~$P$ denotes the function of
\S\ref{sec:quartic-example}, not the operator. We
have~\(\partial_{y} P = f Y\) along the curve with~$f$ bounded. Indeed
\(\partial_{y} P = -2 x y\) for~\eqref{polynomial}, and
\begin{equation*}
  \partial_{y} P = -\frac{\beta x}{1 + x^{2}} \cdot \frac{2 y}{( 1 + y^{2} )^{2}}
\end{equation*}
for the bounded wells.
In both cases \(V_{\rho} = \lvert \nabla P \rvert^{2} + (\text{a nonnegative term}) + \rho\,g_{1} (y)\)
with~\begin{math} g_1 (y)=y^2 \end{math} or~\begin{math} g_1 (y)=y^2/(1+y^2). \end{math} Since \begin{math} \int \dot{z} \cdot \nabla P ( z )\,
\mathrm{d} s \end{math} is the difference of~\begin{math} P \end{math} at the wells, which equals~\begin{math} S, \end{math} completing the square as
in~\eqref{eq:completion-of-squares} and keeping only the second component of~\begin{math} \dot {z} - \nabla P \end{math}
gives
\[
  d_-+d_+ - S \ge c \int_{\mathbb R} \big(\left\lvert \dot Y - f Y \right\rvert^2+\rho
    \left\lvert Y \right\rvert^2 \big)\,\mathrm d s \ge c' \rho \left\lVert Y
    \right\rVert_{H^1}^2 \ge c'' \rho y^2.
\]
For the first inequality, \begin{math} g_{1} \left(Y \right) \asymp Y^{2} \end{math} on the arcs, which stay in a bounded
set. For the second, \begin{math} \left\lVert \dot Y \right\rVert \le \left\lVert \dot Y - f Y \right\rVert+C
\left\lVert Y \right\rVert \end{math} and~\begin{math} \rho \leq 1. \end{math} The last one is the trace estimate
\[
  \left\lvert y \right\rvert^{2}=2 \int_{-\infty}^{0} Y \dot{Y}\,\mathrm{d} s \leq 
    \left\lVert Y \right\rVert_{H^{1}}^{2},
\]
where we used~\begin{math} Y ( 0 ) = y \end{math} and~\(Y ( s ) \to 0\) as~\(s \to - \infty.\)

\smallskip\noindent\emph{The coefficient of~$\varepsilon^{2}$ on the axis.}
At~$\rho = 0$ we use the abscissa as parameter on the axis. Write~\(l \left ( x \right ) = \dot{x}\) for
the axial speed and~\(j \left ( x \right )\) for the transverse Jacobi field up to normalization.
By \S\ref{sec:quartic-example},
\begin{equation*}
  \left ( l, j \right ) = \left ( 1 - x^{2}, 1 - x^{2} \right ) \quad \text{or} \quad
    \big( \left ( 1 - x^{2} \right ) / \left ( 1 + x^{2} \right ), \left ( 1 - x^{2} \right )^{\beta} \big )
\end{equation*}
for the polynomial and the bounded wells, respectively.
Moving the left arc's endpoint~\(\left ( x, 0 \right )\) vertically with unit speed gives the
variation~\begin{math} \left ( 0, j \left ( t \right ) / j \left ( x \right ) \right ) \end{math} at abscissa~$t.$ Indeed the
variation is a decaying solution of the Jacobi equation on the half-line with this value at the
endpoint, and such a solution is unique by Lemma~\ref{lem:coercivity}.

Recall from~\eqref{eq:one-well-phase} that~\begin{math} \Psi = d_{-} - \mathrm{i} \varepsilon \theta +
\varepsilon^{2} q + \mathcal{O} ( \varepsilon^{3} ), \end{math} with~$\theta$ and~$q$
given by~\eqref{eq:phase-and-transport}. Here~$\theta$ is the integral of~\(A \cdot \mathrm{d} X =
-y\, \mathrm{d} x\) along the arc. It vanishes on the axis, and only the variation of~$y$
contributes to its first variation there. The function~$q$ satisfies
\begin{math} 2 \nabla d_{-} \cdot \nabla q = \left \lvert A - \nabla \theta \right \rvert^{2}. \end{math} On the axis
\(\nabla d_{-} = ( l, 0 ),\) $A = 0$ and~\(\partial_{x} \theta = 0.\) Therefore
\begin{equation*}
  k \left ( x \right ) \coloneqq - \partial_{y} \theta \left ( x, 0 \right ) = \frac{\int_{-1}^{x} j
    \left ( t \right ) \,\mathrm{d} t}{j \left ( x \right )}, \qquad q_{0}' \left ( x \right ) = \frac{k
    \left ( x \right )^{2}}{2 l \left ( x \right )}, \qquad q_{0} \left ( x \right ) = q \left ( x, 0
    \right ).
\end{equation*}
Since~$l, j$ are even, \begin{math} \int_{-1}^{ \pm x} j = \int_{-1}^{0} j \pm \int_{0}^{x} j, \end{math} and so
\begin{equation*}
  k \left ( x \right ) - k \left ( -x \right ) = \frac{2}{j \left ( x \right )} \int_{0}^{x} j \left ( t
    \right ) \,\mathrm{d} t \geq c x, \qquad k \left ( x \right ) + k \left ( -x \right ) = \frac{2}{j \left (
    x \right )} \int_{-1}^{0} j \left ( t \right ) \,\mathrm{d} t \geq c
\end{equation*}
for~\(0 \leq x \leq b_{*}.\) Multiplying the two we obtain
\begin{equation*}
  \frac{\mathrm{d}}{\mathrm{d} x} \big( q_{0} \left ( x \right ) + q_{0} \left ( -x \right ) \big ) =
    \frac{k \left ( x \right )^{2} - k \left ( -x \right )^{2}}{2 l \left ( x \right )} \geq c x \qquad
    \left ( 0 \leq x \leq b_{*} \right ).
\end{equation*}

\smallskip\noindent\emph{Small fields.}
Changing the sign of~$\varepsilon$ conjugates~$\Psi$ at real points. So~\begin{math} \Phi = \operatorname{Re} \Psi
( X ) + \operatorname{Re} \Psi ( -X ) \end{math} is even in~$\varepsilon,$ and by the
expansion~\eqref{eq:one-well-phase} the function
\begin{math} G = \left ( \Phi - d_{-} - d_{+} \right ) / \varepsilon^{2} \end{math} extends smoothly to zero field.
There~\begin{math} G ( X ) = q ( X ) + q ( -X ). \end{math} For small~$\rho, \varepsilon$
\begin{equation*}
  G \left ( x, 0 \right ) = q_{0} \left ( x \right ) + q_{0} \left ( -x \right ) + \mathcal{O}_{C^{2}} \left ( \rho
    + \varepsilon^{2} \right ).
\end{equation*}
The leading part increases by at least~\(c x^{2} / 2\) between zero and~$x$ by the previous
paragraph. Both~\(G ( x, 0 )\) and the leading part are even in~$x$ by inversion. So the
increment of the error is~\begin{math} \mathcal{O} ( ( \rho + \varepsilon^{2} ) x^{2} ). \end{math} Hence~\begin{math} G ( x, 0 ) - G
( 0 ) \geq c x^{2} \end{math} with a smaller~$c.$ Inversion also gives~\(\nabla G \left ( 0 \right ) = 0,\) so
that~\begin{math} \partial_{y} G ( x, 0 ) = \mathcal{O} ( \lvert x \rvert ). \end{math} Taylor's formula in~$y$ yields
\begin{equation*}
  G \left ( x, y \right ) - G \left ( 0 \right ) \geq c x^{2} - C \left ( \left \lvert x y \right \rvert +
    y^{2} \right ) \geq \tfrac{1}{2} c x^{2} - C' y^{2},
\end{equation*}
where the last step absorbs the mixed term by Young's inequality. We add the bound at zero
field. Since~\(d_{-} + d_{+} = S\) at~$X = 0,$
\begin{equation*}
  \Phi ( X ) - D = ( d_{-} + d_{+} - S ) + \varepsilon^{2} ( G ( X ) - G ( 0 ) ) \geq c'' \rho y^{2} +
    \tfrac{1}{2} c \varepsilon^{2} x^{2} - C' \varepsilon^{2} y^{2}.
\end{equation*}
As~\(\varepsilon^{2} \leq c_{0}^{2} \rho\) with~$c_{0}$ small, the last term is absorbed by the first.
This is the first part of~\eqref{eq:stability-geometry}. The statement on~$\vartheta$ follows from
\begin{math} \vartheta ( X ) = -\operatorname{Im} \Psi ( X ) + \operatorname{Im} \Psi ( -X ) = \varepsilon ( \theta ( X ) -
\theta ( -X ) ) + \mathcal{O} ( \varepsilon^{3} ), \end{math} since therefore
\begin{math} \partial_{y} \vartheta \left ( 0 \right ) = -2 \varepsilon \left ( k \left ( 0 \right ) + \mathcal{O} \left (
\rho + \varepsilon^{2} \right ) \right ) \end{math} and~\(k ( 0 ) > 0.\)

The same expansion gives the value of~$D.$ By~\(q_{0} ( -1 ) = 0\) and the formula for~\(q_{0}',\)
\begin{equation*}
  D - S = \varepsilon^{2} G ( 0 ) = \varepsilon^{2} \left ( \int_{-1}^{0} \frac{k \left ( x \right )^{2}}{l
    \left ( x \right )}\,\mathrm{d} x + \mathcal{O} \left ( \rho + \varepsilon^{2} \right ) \right ) > 0.
\end{equation*}
For~\eqref{polynomial} the integral can be evaluated. We have~\begin{math} \int_{-1}^{x} ( 1 - t^{2} )\,\mathrm{d} t =
( 1 + x )^{2} ( 2 - x ) / 3, \end{math} hence
\begin{math} k \left ( x \right ) = \left ( 1 + x \right ) \left ( 2 - x \right ) / \left ( 3 \left ( 1 - x \right ) \right ), \end{math}
and with~\(t = 1 - x\) the integral is
\begin{equation*}
  \int_{-1}^{0} \frac{( 1 + x ) ( 2 - x )^{2}}{9 ( 1 - x )^{3}}\,\mathrm{d} x = \frac{1}{9} \int_{1}^{2}
    \Big( \frac{2}{t^{3}} + \frac{3}{t^{2}} - 1 \Big )\,\mathrm{d} t = \frac{5}{36}.
\end{equation*}

\smallskip\noindent\emph{Comparison with the gap.}
We show that the unperturbed gap decays faster than~\(\mathrm{e}^{-D / h}.\) The contour shift
proving~\eqref{eq:unperturbed-interaction}, Step~3 of the proof of
Proposition~\ref{prop:flat-count}, applies to both families, with~\(\Phi ( 0, y )\)
and~\(\vartheta ( 0, y )\) in place of~$F ( y )$ and~\(\vartheta ( y ).\) We check the properties of these
functions used there. By the inversion symmetry~\eqref{eq:p7-inversion}, on~$x = 0$ the
function~$\Phi$ is even and~$\vartheta$ is odd in~$y.$ At zero field \(\Phi ( 0, y )\) is the
section minimum in~\eqref{eq:section-expansion} with~\begin{math} r = y / \left \lvert \xi_{*} \left ( 0 \right )
\right \rvert. \end{math} So~\(\Phi ( 0, y ) - S\) is at least~\begin{math} c \left ( \rho y^{2} + y^{2 m} \right ) \end{math} at zero field. The
field adds~\begin{math} \varepsilon^{2} ( G ( 0, y ) - G ( 0 ) ) = \mathcal{O} \left ( \varepsilon^{2} y^{2} \right ) \end{math}
to~\(\Phi ( 0, y ) - D,\) which is absorbed. Thus
\begin{math} \Phi \left ( 0, y \right ) - D \geq c \left ( \rho y^{2} + y^{2 m} \right ). \end{math}
Moreover~\(\Phi ( 0, y ) - D\) is analytic and even in~$y,$ and at~\(\rho = \varepsilon = 0\) it
vanishes to order~$2 m.$ Expanding in~\(( \rho, \varepsilon^{2} )\) as in Step~2 of that proof, we get for complex~$z$ near zero
\begin{equation*}
  \left \lvert \partial_{y}^{2} \Phi \left ( 0, z \right ) \right \rvert \leq C \left ( \rho +
    \left \lvert z \right \rvert^{2 m - 2} \right ), \qquad \left \lvert \partial_{y}^{3} \vartheta \left ( 0, z
    \right ) \right \rvert \leq C \varepsilon .
\end{equation*}
Finally~\begin{math} -\partial_{y} \vartheta ( 0, y ) \asymp \varepsilon \end{math} for small~$y.$ These are all the
inputs of Step~3. Thus with~$c'$ from~\eqref{eq:unperturbed-interaction}, decreasing~$\kappa,$
\begin{equation}\label{eq:stability-margin}
  R_{h} \coloneqq \mathrm{e}^{D / h} \Delta_{h}[0] \leq C \mathrm{e}^{-c' / h}, \qquad 0 < D - S <
    c' / 4.
\end{equation}
For the second inequality we use~\(D - S = \mathcal{O} ( \varepsilon^{2} )\) and
\begin{equation*}
  \frac{\varepsilon^{2}}{c'} = \frac{1}{\kappa} \max \big( \rho, \varepsilon^{2 - 2 m / ( 2 m - 1 )} \big ) =
    \mathcal{O} \left ( \rho + \varepsilon^{\left ( 2 m - 2 \right ) / \left ( 2 m - 1 \right )} \right ),
\end{equation*}
which is small.

The range~\(\varepsilon \leq c_{0} \sqrt{\rho}\) includes~\(\varepsilon_{c} \left ( \rho \right )\) for
small~$\rho,$ since \begin{math} \varepsilon_{c} \asymp \rho^{( 2 m - 1 ) / ( 2 m - 2 )} \end{math} by~\eqref{threshold}. Below that
field Theorem~\ref{thm:transition} gives \begin{math} \Delta_{h}[0] = h^{1 / 2} \mathrm{e}^{-T / h} ( C +
\mathcal{O} ( h ) ) \end{math} with~$C > 0.$ Comparison with~\eqref{eq:stability-margin} shows~\(T \geq D + c'.\)
In particular~\(S < D < T.\)

\smallskip\noindent\emph{The factor~$\pi / 2$: the total overlap.}
We evaluate the overlap~\begin{math} I_{h} = \int_{K} \left \lvert u v \right \rvert \,\mathrm{d} X. \end{math} By the
expansion of~$\bar{u} v$ at~$X = 0,$
\begin{math} \left \lvert u \left ( 0 \right ) \right \rvert^{2} = h^{-1} \mathrm{e}^{-D / h} \left ( a + \mathcal{O}
\left ( h \right ) \right ). \end{math}
In this proof~$H$ denotes the Hessian \begin{math} H = \nabla^{2} \Phi \left ( 0 \right ), \end{math} which is
positive definite by~\eqref{eq:stability-geometry}. By the same estimate~$\Phi$ has a strict
minimum~$D$ at~$0$ near the segment. Elsewhere on~$K$ the overlap is~\begin{math} \mathcal{O} (
\mathrm{e}^{-( S + c ) / h} ), \end{math} where~\(S + c > D\) for small~$\rho.$ So up to a relative
error~\(\mathcal{O} ( \mathrm{e}^{-\eta / h} )\) we can integrate over a
small neighborhood of the origin. Laplace's method in two variables, as
in~\eqref{eq:analytic-stationary-phase}, for the integrand~\begin{math} h^{-1} \mathrm{e}^{-\Phi / h} \lvert b \rvert \end{math}
gives
\begin{equation}\label{eq:stability-constant}
  I_{h} = \frac{2 \pi a}{\sqrt{\det H}}\,\mathrm{e}^{-D / h} \left ( 1 + \mathcal{O} \left ( h \right ) \right ),
    \qquad C_{*} = \frac{C \sqrt{\det H}}{4 a},
\end{equation}
with~$C$ from Theorem~\ref{thm:transition}. Here the second formula defines~$C_{*}.$ It gives
the last equality of~\eqref{eq:stability}, since
\begin{equation*}
  \frac{\pi}{2} \cdot \frac{\Delta_{h}[0]}{I_{h}} = \frac{\pi}{2} \cdot \frac{\sqrt{\det H}}{2 \pi a}\,C
    \sqrt{h}\,\mathrm{e}^{-( T - D ) / h} \left ( 1 + \mathcal{O} ( h ) \right ) = \left ( C_{*} + \mathcal{O} ( h )
    \right ) \sqrt{h}\,\mathrm{e}^{-( T - D ) / h}.
\end{equation*}
None of~\(C, H, a\) depends on~$K.$ The formulas for~$I_{h}$ and~\(\lvert u ( 0 ) \rvert^{2}\)
also prove the two expressions for~$D$ as a limit.

\smallskip\noindent\emph{The factor~$\pi / 2$: the positive part.}
For either sign we claim
\begin{equation}\label{eq:positive-overlap}
  \int_{K} \left ( \pm \operatorname{Re} \left ( \bar{u} v \right ) \right )_{+}\,\mathrm{d} X = \left (
    \frac{1}{\pi} + \mathcal{O} \left ( \mathrm{e}^{-\eta / h} \right ) \right ) I_{h}.
\end{equation}
The function~\begin{math} \operatorname{Re} (\bar u v) \end{math} is~$\lvert u v \rvert$ times the cosine of a rapidly
varying phase. We expand the positive part of the cosine in a Fourier series. The mean gives
the main term. Every other mode is an oscillatory integral with analytic phase, which is
exponentially small by a shift of contour.

By~\eqref{eq:stability-geometry} we can restrict to a small square~\begin{math} \mathcal Q=\{\lvert x \rvert,\lvert y \rvert
 \le y_0 \} \end{math} about zero in~$K^{ \circ }$ at the price of a
relative error~\(\mathcal{O} ( \mathrm{e}^{-\eta / h} ).\) There, by the expansion of~$\bar{u} v$ and
since~$t \mapsto t_{+}$ is Lipschitz continuous with constant one,
the integrand is, up to~\begin{math} \mathcal{O} \left ( h^{-1} \mathrm{e}^{- \left ( \Phi + c \right ) / h} \right ), \end{math}
\begin{equation*}
  h^{-1} \mathrm{e}^{-\Phi / h} \left \lvert b \right \rvert \, \left ( \pm \cos \left ( \vartheta_{h} /
    h \right ) \right )_{+}, \qquad \vartheta_{h} = \vartheta - h \arg b.
\end{equation*}

\smallskip\noindent\emph{The Fourier series.}
Let~\begin{math} ( \pm \cos t )_{+} = \sum_{n \in \mathbb{Z}} c_{n}^{ \pm } \mathrm{e}^{\mathrm{i} n t}. \end{math}
Translation by~$\pi$ interchanges the two functions~\begin{math} \left(\pm \cos t \right)_+, \end{math} so both have mean
\[
  c_0^\pm=\left(2 \pi \right)^{-1} \int_{-\pi/2}^{\pi/2} \cos t\,\mathrm d t=1/\pi.
\]
The function is continuous and piecewise smooth. Two
integrations by parts on the smooth pieces give~\begin{math} c_n^\pm=\mathcal O \left(n^{-2} \right) \end{math} for the other
coefficients, so the series converges absolutely and uniformly, and we may integrate termwise.
The term~\begin{math} n = 0 \end{math} gives~\begin{math} 1/\pi \end{math} times the integral of~\begin{math}h^{-1} \mathrm{e}^{-\Phi / h} \lvert b \rvert\end{math}
over~\(\mathcal Q,\) which is~\begin{math} I_{h} / \pi \end{math} up to a relative error~\(\mathcal{O} ( \mathrm{e}^{-\eta / h} ).\)

\smallskip\noindent\emph{The other modes.}
For~$n \neq 0$ we estimate
\begin{equation*}
  \int_{\mathcal{Q}} h^{-1} \lvert b \rvert \exp \Big( -\frac{\Phi - \mathrm{i} n \vartheta_{h}}{h}
    \Big )\,\mathrm{d} x\,\mathrm{d} y.
\end{equation*}
We first extend the integrand holomorphically in~$y.$ Take for~$b$ the finite sum
defining the symbol, which is holomorphic near zero. Since~$b$ is near~$a > 0,$ its logarithm and that
of~\(\overline{b \left ( \bar{X}, h \right )}\) are holomorphic there. Their half-sum
continues~\(\log \left \lvert b \right \rvert,\) and their difference divided by~$2 \mathrm{i}$
continues~$\arg b.$ The functions~$\Phi, \vartheta$ continue as in Step~3 of the proof of
Proposition~\ref{prop:flat-count}.

Now shift~\ensuremath{y} by~\ensuremath{\mathrm{i} s,} where the real number~\ensuremath{s} has the sign for
which~\ensuremath{n s\,\partial_{y} \vartheta_{h} > 0}
throughout the square. Such a sign exists for small~\ensuremath{y_{0}} and~\ensuremath{h} by~\eqref{eq:stability-geometry}
and~\ensuremath{\vartheta_h=\vartheta+\mathcal O \lparen h\rparen .} On the shifted square, by Taylor's formula in~\ensuremath{s,}
\[
  \operatorname{Re} \left(\Phi-\mathrm{i} n \vartheta_{h} \right) \left(x,y+\mathrm{i} s
    \right)=\Phi \left(x,y \right)+n s\,\partial_{y} \vartheta_{h} \left(x,y \right)+\mathcal{O}
    \left(\left(1+\left\lvert n \right\rvert \right) s^{2} \right) \geq \Phi \left(x,y \right)
+c \left\lvert n s \right\rvert
\]
for fixed sufficiently small~\ensuremath{\left\lvert s \right\rvert > 0,} uniformly in~\ensuremath{n.} Indeed the term of first order
in~\ensuremath{\Phi} is~\ensuremath{\mathrm i s \partial_y \Phi,} which is imaginary, and~\ensuremath{1+\lvert n \rvert \le 2
\lvert n \rvert.} So the integral over the shifted square is at most
\ensuremath{C h^{-1} \mathrm e^{-(D+c \lvert s \rvert)/h}.} For each\nobreakspace \ensuremath{x} the
shifted and the original integral in~\ensuremath{y} differ by the two vertical sides at~\ensuremath{y=\pm y_0.}
These satisfy the same inequality at intermediate heights,
and~\ensuremath{\Phi (x,\pm y_0) \ge D+c \rho y_0^2.} Hence every mode~\ensuremath{n \ne 0}
is~\ensuremath{\mathcal {O} ( h^{-1} \mathrm {e}^{-( D + 2 \eta ) / h} )} with constants independent of~\ensuremath{n.}
Multiplying by~\ensuremath{c_{n}^ \pm = \mathcal{O} \lparen n^{-2}\rparen} and summing over~\ensuremath{n \ne 0}
gives~\eqref{eq:positive-overlap}, since~\ensuremath{I_{h} \asymp \mathrm{e}^{-D / h}.}

\smallskip\noindent\emph{Uniformity in the perturbation: the plan.}
We need a first order formula for the gap whose error is small relative to the integral of~\ensuremath{W}
times~\ensuremath{\mathrm {e}^{-D / h}.} The formula~\eqref{eq:linear-perturbation} is not sufficient. Its error
contains the separate densities~\ensuremath{\lvert u \rvert^{2}} and~\ensuremath{\lvert v \rvert^2,} and
off~\ensuremath{x = 0} one of these can be much
larger than~\ensuremath{\left\lvert u v \right\rvert.} To avoid this loss we test the perturbed right
state against the unperturbed left state. We first show that a
perturbation in\nobreakspace \ensuremath{K} changes energies and states very little. Then we derive an exact identity
for the change of the gap, \eqref{eq:mixed-states}. Finally we replace the perturbed
right state in it by the unperturbed one.

Suppose~$0\leq W\leq1,\ \operatorname{supp}W\subset K.$ Put
\[
 M=\int W(X)\,\mathrm{d}X,\qquad P_W=P_0+W,
 \qquad \lambda(W)=\tfrac{1}{2}\left (\lambda_1(P_W)+\lambda_2(P_W)\right ),
\]
where\nobreakspace \ensuremath{P_{0}} has potential\nobreakspace \ensuremath{V_\rho.} Let\nobreakspace \ensuremath{\mathcal P_W} be
the spectral projection for these two levels. In the right Dirichlet
well write\nobreakspace \ensuremath{\mu_W} for the ground energy and\nobreakspace \ensuremath{v_W} for the
normalized ground state with~$\langle v,v_W\rangle\geq0,\ v_0=v.$ All bounds below are uniform in~$W.$
The exponents\nobreakspace \ensuremath{\nu, \gamma, \nu'} and\nobreakspace \ensuremath{c} introduced below can also be chosen independently of\nobreakspace \ensuremath{\rho}
and\nobreakspace \ensuremath{\varepsilon,} as long as these are small. They depend only on the distance of~\ensuremath{K} from the wells, on the cutoffs
and on the constants in~\eqref{weighted-state} and Lemma~\ref{lem:common-spectral}, which are uniform. We need this
at the end, where~\ensuremath{D - S} has to be small compared with\nobreakspace \ensuremath{c.}

\smallskip\noindent\emph{Energies.}
The set~\ensuremath{K} has positive distance from both wells. By the weighted
estimate~\eqref{weighted-state}, for the whole space and for the right well,
and~\eqref{eq:interior-estimate} we can choose\nobreakspace \ensuremath{\nu>0} so that for every normalized\nobreakspace \ensuremath{f} in
\ensuremath{\operatorname {ran}\mathcal {P}_{0},} and also for\nobreakspace \ensuremath{f = v,}
\[
 0 \le \langle f,Wf\rangle \le M\lVert f\rVert_{L^\infty(K)}^2
 \le CM\mathrm e^{-2\nu/h}.
\]
By the min--max principle with the span of the first one or two unperturbed eigenfunctions as trial
space, and by\nobreakspace \ensuremath{W \geq 0} for the lower bound,
\[ 
 0 \le \lambda_j( P_W )-\lambda_j( P_0 ) \le CM\mathrm e^{-2\nu/h},
 \qquad j=1,2.
 \]
The same inequalities hold for the mean~\begin{math} \lambda\lparen W \rparen - \lambda\lparen 0 \rparen . \end{math} Since~\begin{math} \lambda_{3}\lparen P_{W}
\rparen \geq \lambda_{3}\lparen P_{0} \rparen , \end{math} the gap above the pair is still at least~\begin{math} ch \end{math} on reducing~\begin{math} c. \end{math} If~\begin{math} W \end{math} is
invariant under inversion, we apply the same argument separately in the two parity spaces. Each of them contains one of
the two low levels.

\smallskip\noindent\emph{The state in the right well.}
Decompose~$v_W=\langle v,v_W\rangle v+w$ with~$w\perp v.$ By Lemma~\ref{lem:common-spectral} the
second Dirichlet eigenvalue of~$ P_{0} $ in the right well is at least~$\mu_{0} + c h.$ Hence
\[
  \mu_W=\langle v_W,(P_0+W) v_W \rangle \ge \langle v_W,P_0 v_W \rangle \ge \mu_0
+c h \lVert w \rVert^2.
\]
On the other hand the trial state~$v$ gives~$\mu_{W} \leq \mu_{0}+\langle v,W v \rangle.$ Together,
\begin{equation}\label{eq:p7-state-shift} 
 ch\left ( 1-|\langle v, v_{W}\rangle|^{2}\right )
 =ch\lVert w\rVert^{2} \leq \mu_{W} - \mu_{0} \leq CM\mathrm{e}^{-2\nu / h}.
 \end{equation}

\smallskip\noindent\emph{Projection to the low energy space.}
Choose reflected cutoffs~$0 \leq \chi_{\pm}\leq1$ as in
\S\ref{sec:common-reduction}, taking both equal to one near~$ K $ and near~$\{d_\pm \le S-r \}.$
We use the projected states
\begin{equation*}
 \ell = \mathcal{P}_{0}( \chi_{-}u ), \qquad
 r_{W} = \mathcal{P}_{W}( \chi_{+}v_{W} ), \qquad
 r_{0} = \Pi\ell, \quad ( \Pi f )( X ) = f( -X ).
\end{equation*}
The last formula agrees with the second for~$W = 0,$ because~$\Pi$ commutes with~$\mathcal{P}_{0}$
and maps~$\chi_{-} u$ to~\(\chi_{+} v.\)

Fix~\(0 < \gamma < \nu / 4.\) We claim that, for~$r$ small enough, that is, for cutoffs which drop to zero
at distances from their wells sufficiently close to~$S,$
\begin{equation}\label{eq:p7-projection}
  \left \lVert \ell - \chi_{-} u \right \rVert + \left \lVert r_{W} - \chi_{+} v_{W} \right \rVert+
    \left \lVert \ell - u \right\rVert_{L^{\infty} \left ( K \right )} + \left \lVert r_{W} - v_{W}
    \right\rVert_{L^{\infty} \left ( K \right )} \leq C \mathrm{e}^{- \left ( S - \gamma \right ) / h}.
\end{equation}
Consider~$r_{W}$ and set~\(b_{W} = \chi_{+}v_{W},\) \begin{math} e = r_{W} - b_{W} = -( 1 - \mathcal{P}_{W} ) b_{W}. \end{math}
From~\begin{math} ( P_{W} - \mu_{W} ) v_{W} = 0 \end{math} on the well domain we get~\begin{math} ( P_{W} - \mu_{W} ) b_{W} = [P_{W}, \chi_{+}]
v_{W}. \end{math} Agmon's identity~\eqref{eq:agmon-identity} has the additional nonnegative
term~\(\int W \lvert \cdot \rvert^{2}\) on the left when~$V_{\rho}$ is replaced by~\(V_{\rho} + W.\) So
the weighted estimate~\eqref{weighted-state} holds for~$v_{W}$ with the same distance~$d_{+}$ and
constants independent of~$W.$ The commutator is supported where~\(d_{+} \geq S - r.\) Therefore
\[
 (P_W - \mu_W)e=-(1-\mathcal P_W)[P_W,\chi_+]v_W,\qquad
 \lVert[P_W,\chi_+]v_W\rVert
 \le C\mathrm e^{-(S-\gamma/2)/h},
\]
if~\begin{math} r \end{math} and the parameter~\begin{math} \delta' \end{math} in~\eqref{weighted-state} are small. On~$\operatorname{ran}(1-\mathcal P_W)$
the spectrum of~\begin{math} P_W \end{math} is at distance at least~$c h$ from~\begin{math} \mu_W, \end{math} so inversion costs at
most~\begin{math} C / h \end{math} and~\begin{math} \lVert e \rVert \leq C h^{-1} \mathrm{e}^{-\lparen S-\gamma/2\rparen /h}. \end{math}

For the supremum on~\begin{math} K \end{math} we use the interior estimate in the following form. Rescale a ball of
radius~\begin{math} 2 h \end{math} about a point of~$K$ by~\(X = X_0 + h Z.\) Then~\begin{math} P_W - \mu_W \end{math}
becomes~$-\Delta_Z$ plus terms of lower order with bounded coefficients. The interior~\begin{math} W^{2, 2} \end{math} estimate
and the embedding~\begin{math} W^{2,2} \subset L^\infty \end{math} in dimension two give, as in~\eqref{eq:interior-estimate},
\begin{equation}\label{eq:p7-sup-bound}
  \lVert e \rVert_{L^\infty (B (X_0,h))} \le C h^{-1} \big(\lVert e \rVert_{L^2 (B (X_0,2 h))}+
    \lVert (P_W - \mu_W) e \rVert_{L^2 (B (X_0,2 h))} \big),
\end{equation}
where~$ h^{ -1 } $ comes from the dilation of the~$L^2$ norms. On~$ K $ we have~$e=r_W-v_W.$
Powers of~$h$ are absorbed since~$h^{-N}\mathrm {e}^{-\gamma / ( 2h )}\to0$ for every fixed~$N.$
This proves the bounds for~$r_W$ in~\eqref{eq:p7-projection}. For~$\ell$ take~$W=0$ and the left well.

\smallskip\noindent\emph{Two scalar products.}
For some~\(\nu' > 0,\)
\begin{equation}\label{eq:p7-scalar-products}
  \left \langle r_{0}, r_{W} \right \rangle = 1 + \mathcal{O} \left ( \mathrm{e}^{-\nu' / h} \right ), \qquad
    \left \langle \ell, r_{W} \right \rangle = \mathcal{O} \left ( \mathrm{e}^{- \left ( S - \gamma \right ) / h}
    \right ).
\end{equation}
By~\eqref{eq:p7-projection} we may replace~\(r_{0}, r_{W}, \ell\) by~\begin{math} \chi_{+} v, \chi_{+} v_{W}, \chi_{-} u. \end{math}
In the first product, \begin{math} \langle \chi_{+} v, \chi_{+} v_{W} \rangle \end{math} differs
from~\(\langle v, v_{W} \rangle\) by an integral over~\(\{ d_{+} \geq S - r \},\) which is exponentially
small, and~\(1 - \langle v, v_{W} \rangle\) is exponentially small by~\eqref{eq:p7-state-shift}. For the
second, let~$\delta' > 0$ be small. By~\(d_{-} + d_{+} \geq S,\) the Cauchy--Schwarz inequality
and~\eqref{weighted-state},
\begin{equation*}
  \lvert \langle \chi_{-} u, \chi_{+} v_{W} \rangle \rvert \leq \mathrm{e}^{-( 1 - \delta' ) S / h} \big\lVert
    \mathrm{e}^{( 1 - \delta' ) d_{-} / h} u \big\rVert\,\big\lVert \mathrm{e}^{( 1 - \delta' ) d_{+} / h} v_{W}
    \big\rVert \leq C \mathrm{e}^{-( 1 - \delta' ) S / h}.
\end{equation*}

\smallskip\noindent\emph{An exact identity for the change of the gap.}
On the range of~$\mathcal{P}_{W}$ the operator~\(P_{W} - \lambda \left ( W \right )\) has the
eigenvalues~\(\pm \Delta_{h}[W] / 2,\) hence norm \(\Delta_{h}[W] / 2.\) For invariant~$W$ it
equals \begin{math} -\Delta_{h}^{\mathrm{sgn}}[W] \Pi / 2, \end{math}
where the bracket again denotes the perturbation. Indeed its value on the even state is \begin{math} E_{+} - ( E_{+} +
E_{-} ) / 2 = -\Delta_{h}^{\mathrm{sgn}}[W] / 2, \end{math} and on the odd state the opposite number. Define
\begin{equation*}
  L \left ( W \right ) \coloneqq - 2 \operatorname{Re} \frac{\left \langle \ell, \left ( P_{W} - \lambda
    \left ( W \right ) \right ) r_{W} \right \rangle }{\left \langle r_{0}, r_{W} \right \rangle }.
\end{equation*}
Since~\begin{math} \left \lVert \ell \right \rVert, \left \lVert r_{W} \right \rVert \leq 1, \end{math} the first
scalar product in~\eqref{eq:p7-scalar-products} gives
\begin{equation}\label{eq:p7-functional-bound}
    \left \lvert L \left ( W \right ) \right \rvert \leq \left ( 1 + \mathcal{O} \left ( \mathrm{e}^{-\nu' / h}
    \right ) \right ) \Delta_{h}[W].
\end{equation}
In the invariant case
\begin{math} \langle \ell, \Pi r_{W} \rangle = \langle \Pi \ell, r_{W} \rangle = \langle r_{0}, r_{W} \rangle, \end{math}
so~\begin{math} L \left ( W \right ) = \Delta_{h}^{\mathrm{sgn}}[W]. \end{math} Thus~$L ( W )$ replaces the signed gap for
perturbations without symmetry. If the gap closes, then~\(L ( W ) = 0.\)

For general~$W$ we use inversion only for the unperturbed operator. By self-adjointness,
\begin{math} ( P_{0} - \lambda ( 0 ) ) \ell = -\tfrac{1}{2} \Delta_{h}^{\mathrm{sgn}}[0] \Pi \ell \end{math}
and~\(\Pi \ell = r_{0},\)
\begin{equation*}
  \left \langle \ell, \left ( P_{0} - \lambda \left ( 0 \right ) \right ) r_{W} \right \rangle =
    \left \langle \left ( P_{0} - \lambda \left ( 0 \right ) \right ) \ell, r_{W} \right \rangle =
    -\tfrac{1}{2} L \left ( 0 \right ) \left \langle r_{0}, r_{W} \right \rangle.
\end{equation*}
We insert \begin{math} P_{W} - \lambda ( W ) = ( P_{0} - \lambda ( 0 ) ) + W - ( \lambda ( W ) - \lambda ( 0 ) ) \end{math} in the
definition of~\(L \left ( W \right )\) and obtain
\begin{equation}\label{eq:mixed-states}
  \frac{L \left ( 0 \right ) - L \left ( W \right )}{2} = \operatorname{Re} \frac{\left \langle \ell, W
    r_{W} \right \rangle - \left ( \lambda \left ( W \right ) - \lambda \left ( 0 \right ) \right )
    \left \langle \ell, r_{W} \right \rangle }{\left \langle r_{0}, r_{W} \right \rangle }.
\end{equation}

\smallskip\noindent\emph{Replacing~$v_{W}$ by~$v.$}
Put~\(z = v_{W} - v,\) \begin{math} \phi = \left ( 1 - \delta \right ) d_{+}, \end{math}
\begin{math} Z = \left \lVert \mathrm{e}^{\phi / h} z \right \rVert \end{math} on the right domain, with~$\delta > 0$
small. We want a pointwise bound for~\(\mathrm{e}^{\phi / h} z\) by a power of~$1 / h$
times~\(M^{1 / 2}.\) From the two eigenvalue equations
\begin{equation*}
  \left ( P_{0} - \mu_{0} \right ) z = \left ( \mu_{W} - \mu_{0} - W \right ) v_{W}, \qquad \left \lVert
    \mathrm{e}^{\phi / h} \left ( P_{0} - \mu_{0} \right ) z \right \rVert \leq C_{\delta} h^{-1} M^{1 / 2}.
\end{equation*}
To see the bound, consider the two terms separately. The first is at most
\begin{math} ( \mu_{W} - \mu_{0} ) \lVert \mathrm{e}^{\phi / h} v_{W} \rVert \leq C_{\delta} M \leq C_{\delta}' M^{1 / 2}, \end{math}
since~\(M \leq \lvert K \rvert.\) For the second use
\begin{math} \sup_{K} \mathrm{e}^{\phi / h} \left \lvert v_{W} \right \rvert \leq C_{\delta} h^{-1}, \end{math} which follows
from the interior estimate, and~\begin{math} \left \lVert W \right\rVert_{2} \leq M^{1 / 2}, \end{math} which holds
because~\(W^{2} \leq W.\)

Apply Agmon's identity~\eqref{eq:agmon-identity} to~$z.$ As in the proof of~\eqref{weighted-state},
\begin{math} V_{\rho} - \lvert \nabla \phi \rvert^{2} - \mu_{0} \geq h \end{math} except where~\(d_{+} \leq C_{\delta} h.\)
There the integrand is at least~$-C h$ and the weight~\(\mathrm{e}^{\phi / h}\) is bounded. This
gives the first of the bounds
\begin{equation*}
  \begin{aligned}
    h Z^{2} & \leq C_{\delta} h \left\lVert z \right\rVert^{2} + C_{\delta} h^{-1} M^{1 / 2} Z, \\
    \left\lVert z \right\rVert^{2} & = 2 \left( 1 - \left\langle v, v_{W} \right\rangle \right) \leq
      C M h^{-1} \mathrm{e}^{-2 \nu / h}.
  \end{aligned}
\end{equation*}
The second follows from~\eqref{eq:p7-state-shift} and~\(1 - t \leq 1 - t^{2}\) for~\(0 \leq t \leq 1.\)
Bounding the mixed term by~\begin{math} h Z^{2} / 2 + C'_{\delta} h^{-3} M \end{math} and absorbing~\(h Z^{2} / 2\)
gives~\begin{math} Z \leq C_{\delta} h^{-2} M^{1 / 2}. \end{math} The weight varies by a bounded factor on balls of
radius~$h.$ The interior estimate in the form~\eqref{eq:p7-sup-bound}, applied to~$z$
and~\(P_{0} - \mu_{0},\) therefore gives
\begin{equation*}
  \sup_{K} \mathrm{e}^{\phi / h} \left \lvert z \right \rvert \leq C_{\delta} h^{-1} \left ( Z + h^{-1} M^{1 /
    2} \right ) \leq C'_{\delta} h^{-3} M^{1 / 2}.
\end{equation*}
Multiplying by~\begin{math} \lvert u \rvert \leq C_{\delta} h^{-1} \mathrm{e}^{-( 1 - \delta ) d_{-} / h} \end{math} on~$K$ and
using~\(d_{-} + d_{+} \geq S\) we obtain
\begin{equation}\label{eq:p7-product-change}
  \sup_{K} \left \lvert u z \right \rvert \leq C_{\delta} h^{-4} M^{1 / 2} \mathrm{e}^{- \left ( 1 - \delta
    \right ) S / h}.
\end{equation}

\smallskip\noindent\emph{The error terms.}
We now estimate the right side of~\eqref{eq:mixed-states}.
\begin{itemize}
\item[(i)] In~\(\langle \ell, W r_{W} \rangle\) replace~$\ell$ by~$u$ and~$r_{W}$ by~$v_{W}.$
By~\eqref{eq:p7-projection} each projection error on~$K$ is~\begin{math} \mathcal{O} ( \mathrm{e}^{-( S -
\gamma ) / h} ) \end{math} and multiplies a state of size~\begin{math} \mathcal{O} \left ( \mathrm{e}^{-\nu / h} \right ). \end{math}
Since~\(\gamma < \nu / 4,\) the change is~\begin{math} \mathcal{O} ( M \mathrm{e}^{-( S + c ) / h} ). \end{math}
\item[(ii)] The energy shift~\(\mathcal{O} ( M \mathrm{e}^{-2 \nu / h} )\) multiplies the
overlap~\begin{math} \langle \ell, r_{W} \rangle = \mathcal{O} ( \mathrm{e}^{-( S - \gamma ) / h} ). \end{math} The product
is~\begin{math} \mathcal{O} ( M \mathrm{e}^{-( S + c ) / h} ). \end{math}
\item[(iii)] Write~\begin{math} \langle u, W v_{W} \rangle = \langle u, W v \rangle + \langle u, W z \rangle. \end{math}
By~\eqref{eq:p7-product-change} the last term is
at most~\begin{math} C_{\delta} h^{-4} M^{3 / 2} \mathrm{e}^{-( 1 - \delta ) S / h}. \end{math}
\item[(iv)] In the term with~\(\left \langle u, W v \right \rangle\) replacing the denominator by one introduces
a relative error~\(\mathcal{O} ( \mathrm{e}^{-\nu' / h} ).\) This is
\begin{math} \mathcal{O} \left ( M \mathrm{e}^{- \left ( S + c \right ) / h} \right ) \end{math}
since~\begin{math} \sup_{K} \left \lvert u v \right \rvert = \mathcal{O} \left ( h^{-1} \mathrm{e}^{-D / h} \right ) \end{math}
by the first two paragraphs on the overlap, and~$D > S.$
\end{itemize}
Thus
\begin{equation}\label{eq:stability-error}
  L \mleft( 0 \mright ) - L \mleft( W \mright ) = 2 \int_{K} W \operatorname{Re} \mleft( \bar{u} v \mright )
    \, \mathrm{d} X + \mathcal{O}_{\delta} \big( M \mathrm{e}^{- \mleft( S + c \mright ) / h} + h^{-4} M^{3 / 2}
    \mathrm{e}^{- \mleft( 1 - \delta \mright ) S / h} \big ).
\end{equation}

For~\(M = \mathcal{O} \left ( R_{h} \right )\) both errors
are~\begin{math} \mathcal{O} \left ( M \mathrm{e}^{- \left ( D + \eta \right ) / h} \right ). \end{math} For the first,
the constant~$c$ is uniform for small~$\rho,$ and we take~$\rho$ small enough
that~\(D - S < c / 2.\) For the second take~\(\delta S < c' / 8.\) By~\eqref{eq:stability-margin},
\begin{math} M^{1 / 2} = \mathcal{O} ( \mathrm{e}^{-c' / ( 2 h )} ) \end{math} and~\(S > D - c' / 4,\) so
\begin{equation*}
  h^{-4} M^{1 / 2} \mathrm{e}^{-( 1 - \delta ) S / h} \leq C h^{-4} \exp \Big( -\frac{1}{h} \Big( D -
    \frac{c'}{4} - \frac{c'}{8} + \frac{c'}{2} \Big ) \Big ) = C h^{-4} \mathrm{e}^{-( D + c' / 8 ) / h}.
\end{equation*}

\smallskip\noindent\emph{Optimization: the lower bound.}
Let~\(0 \leq W \leq t \leq C_{1} R_{h}\) with a constant~$C_{1}$ to be chosen, $\operatorname{supp} W
 \subset K.$ Then~\(M \leq t \left \lvert K \right \rvert.\) Let~\(\Delta_{h}[0] > 0\)
and~\(\sigma = \operatorname{sgn} L \left ( 0 \right ).\) The pointwise inequality
\begin{math} \sigma W \operatorname{Re} \left ( \bar{u} v \right ) \leq t \left ( \sigma \operatorname{Re} \left (
\bar{u} v \right ) \right )_{+}, \end{math} the bound~\eqref{eq:p7-functional-bound} for~$L,$ the
formula~\eqref{eq:stability-error} and the integral~\eqref{eq:positive-overlap} give
\begin{equation}\label{eq:stability-linear}
  \mleft( 1 + \mathcal{O} \mleft( \mathrm{e}^{-\nu' / h} \mright ) \mright ) \Delta_{h}[W] \geq \sigma L \mleft( W
    \mright ) \geq \Delta_{h}[0] - t I_{h} \big( 2 / \pi + \mathcal{O} \mleft( \mathrm{e}^{-\eta / h} \mright )
    \big ).
\end{equation}
Here we used~\begin{math} \sigma L ( 0 ) = \Delta_{h}[0], \end{math} and~\begin{math} M \mathrm{e}^{-( D + \eta ) / h} = \mathcal{O} ( t I_{h}
\mathrm{e}^{-\eta / h} ). \end{math} The factor~$2 / \pi$ is the product of the factor two
in~\eqref{eq:stability-error} and the average~$1 / \pi$ in~\eqref{eq:positive-overlap}.

By~\eqref{eq:stability-constant}, \begin{math} \Delta_{h}[0] / I_{h} = R_{h} \mathrm{e}^{-D / h} / I_{h} \asymp R_{h}. \end{math}
Choose~$C_{1}$ so large that~\begin{math} C_{1} R_{h} \geq \pi \Delta_{h}[0] / I_{h} \end{math} for small~$h.$
Suppose~\(\Delta_{h}[W] = 0\) and put~\(t = \lVert W \rVert_{\infty}.\) If~\(t > C_{1} R_{h},\) then~$t$ exceeds
\begin{math} \pi \Delta_{h}[0] / I_{h}. \end{math} Otherwise~\eqref{eq:stability-linear} applies and
gives~\begin{math} t \geq ( \pi / 2 + \mathcal{O} ( \mathrm{e}^{-\eta / h} ) ) \Delta_{h}[0] / I_{h}. \end{math} This is
the lower bound for~$d_{h}$ in~\eqref{eq:stability}.

\smallskip\noindent\emph{Optimization: the trial potential.}
The pointwise inequality above is an equality for~$t$ times the indicator of the set
where~\(\sigma \operatorname{Re} ( \bar{u} v ) > 0.\) We approximate this indicator by smooth functions. Choose
smooth~\(0 \leq \chi, \zeta \leq 1,\) with $\chi$ supported inside the
square~$\mathcal{Q}$ and one near zero, and~$\zeta$ zero on~\(( -\infty, 0]\) and one on~\([1, \infty ).\)
For~\(0 < \tau < 1\) let~$w_{h}$ be the average under inversion of
\begin{equation}\label{eq:stability-cutoff}
  \chi \left(X \right) \,\zeta \left(\frac{\left\lvert y \right\rvert}{h \tau} - 1 \right) \zeta
    \left(\frac{\sigma \cos \left(\vartheta_h \left(X \right)/h \right)}{\tau} \right).
\end{equation}
The second factor vanishes for~$\lvert y \rvert \leq h \tau.$ So~\(w_{h}\) is smooth, invariant,
\(0 \le w_h \le 1,\) and it is supported in~\begin{math} K^{\circ} \end{math} away from~$ y = 0. $
Inversion conjugates~\begin{math} \bar {u} v, \end{math} so the average preserves the integral
against~\(\operatorname{Re} \left(\bar u v \right).\)

We compare~\(\int w_{h} \sigma \operatorname{Re} (\bar{u} v)\) with the integral of the positive
part. On~$\mathcal{Q}$ we replace~$\operatorname{Re} ( \bar{u} v )$ by
\begin{equation*}
  h^{-1} \mathrm{e}^{-\Phi / h} \lvert b \rvert \cos ( \vartheta_{h} / h ),
\end{equation*}
which changes the integral by~\begin{math} \mathcal{O} ( \mathrm{e}^{-\eta / h} I_{h} ). \end{math} The last cutoff
in~\eqref{eq:stability-cutoff} is zero where~$\sigma$ times the cosine is negative. There are three losses.
\begin{itemize}
\item[(i)] The region where~$\chi \neq 1$ has~$\Phi \geq D + c$ and
contributes~\begin{math} \mathcal{O} ( \mathrm{e}^{-\eta / h} I_{h} ). \end{math}
\item[(ii)] The strip~\(\left \lvert y \right \rvert \leq 2 h \tau\) contributes~\(\mathcal{O} \left (
\tau I_{h} \right )\) since \begin{math} \sup_{K} \left \lvert u v \right \rvert \leq C h^{-1} \mathrm{e}^{-D / h} \end{math}
and its area is~\(\mathcal{O} ( h \tau ).\)
\item[(iii)] The last cutoff is one where~\begin{math} \sigma \cos ( \vartheta_{h} / h ) \geq \tau. \end{math} Where it is
between zero and one the cosine is at most~$\tau,$ so it loses at
most~\begin{math} \tau \int h^{-1} \mathrm{e}^{-\Phi / h} \lvert b \rvert = \mathcal{O} ( \tau I_{h} ). \end{math}
\end{itemize}
Taking~\(\tau = \mathrm{e}^{-\eta / h}\) we get
\begin{math} \int w_{h} \sigma \operatorname{Re} ( \bar{u} v )\,\mathrm{d} X = ( 1 / \pi + \mathcal{O} ( \mathrm{e}^{-\eta /
h} ) ) I_{h}. \end{math} For~\(W = t w_{h},\) the middle term in~\eqref{eq:stability-linear}
therefore equals the right side,
\begin{equation}\label{eq:p7-trial-gap}
  \sigma \Delta_{h}^{\mathrm{sgn}}[t w_{h}] = \sigma L ( t w_{h} ) = \Delta_{h}[0] - t I_{h} \big( 2 / \pi +
    \mathcal{O} ( \mathrm{e}^{-\eta / h} ) \big ), \qquad 0 \leq t \leq C_{1} R_{h}.
\end{equation}
At~$t = 0$ this is positive, and at~\(t = C_{1} R_{h}\) it is negative by the choice of~$C_{1}.$
By the min--max principle each eigenvalue in a parity sector changes by at most~\(\lvert t - t' \rvert\)
when~$t$ is replaced by~$t',$ so the signed gap is continuous in~$t.$ Hence there is an
exact zero~$t_{h}.$ Solving~\eqref{eq:p7-trial-gap} for~$t$ there gives
\begin{math} d_{h} \leq t_{h} = ( \pi / 2 + \mathcal{O} ( \mathrm{e}^{-\eta / h} ) ) \Delta_{h}[0] / I_{h}. \end{math}
With the lower bound this proves the first equality of~\eqref{eq:stability}, also with the
restriction to smooth invariant perturbations supported in~$K^{\circ}$ away from~$y = 0.$ The second
equality was derived after~\eqref{eq:stability-constant}.

The argument did not use that the field is below~\(\varepsilon_{c} ( \rho ).\) So the first equality of~\eqref{eq:stability} holds
throughout \(0 < \varepsilon \leq c_{0} \sqrt{\rho}\) for fixed parameters, including the
case~\(\Delta_{h}[0] = 0,\) when~\(d_{h} = 0.\)

\smallskip\noindent\emph{Optimization: the profile.}
Let~\(0 \leq s \leq 1.\) For~\(0 \leq W \leq s d_{h}\) the lower bound~\eqref{eq:stability-linear}
with~\(t = s d_{h}\) and~\begin{math} d_{h} I_{h} \cdot 2 / \pi = ( 1 + \mathcal{O} ( \mathrm{e}^{-\eta / h} ) )
\Delta_{h}[0] \end{math} has the right side
\begin{math} \Delta_{h}[0] \left ( 1 - s + \mathcal{O} \left ( \mathrm{e}^{-\eta / h} \right ) \right ), \end{math} uniformly
in~$s$ and~$W.$ This gives the lower bound in~\eqref{eq:stability-profile}. For the
trial potential~\(s d_{h} w_{h}\) the gap is the absolute value of~\eqref{eq:p7-trial-gap}, which
gives the matching upper bound.

\smallskip\noindent\emph{Derivatives of the perturbation.}
Below the critical field one can also take~$\tau = h$ in~\eqref{eq:stability-cutoff}. By the
three estimates above the relative loss is now~\(\mathcal{O} \left ( h \right ).\) Each derivative of the
second factor in~\eqref{eq:stability-cutoff} costs at most~\begin{math} ( h \tau )^{-1} = h^{-2}. \end{math} A
derivative of the third factor costs~\begin{math} h^{-1} \tau^{-1} = h^{-2} \end{math} as well. Hence
\begin{math} \left \lVert w_{h} \right\rVert_{C^{k}} = \mathcal{O}_{k} \left ( h^{-2 k} \right ) \end{math} by the chain rule.
The argument for the zero gives again a height~$t_{h},$ and for~\(W_{h} = t_{h} w_{h}\)
\begin{equation*}
  d_{h} \leq \left \lVert W_{h} \right\rVert_{\infty} \leq t_{h} = \left ( 1 + \mathcal{O} \left ( h \right )
    \right ) d_{h}.
\end{equation*}
For each fixed~$k$ this gives
\begin{equation*}
  d_{h} \leq \left \lVert W_{h} \right\rVert_{C^{k}} \leq C_{k} h^{-2 k} \left ( 1 + \mathcal{O} \left ( h \right )
    \right ) d_{h}.
\end{equation*}
Taking logarithms and using~\eqref{eq:stability} yields
\begin{math} h \log \left \lVert W_{h} \right\rVert_{C^{k}} \to D - T, \end{math} since~\(h \log h \to 0.\)

\smallskip\noindent\emph{Perturbations of small support.}
Finally write~\(d_{h} \left ( \alpha \right )\) for the infimum defining~$d_{h}$ subject
to~\begin{math} \left \lvert \operatorname{supp} W \right \rvert \leq \mathrm{e}^{-\alpha / h}. \end{math} For
fixed~\(0 < \alpha \leq T - D\) we have
\begin{equation}\label{eq:stability-area}
  d_{h} \left ( \alpha \right ) = \left ( \frac{C}{2 a} + \mathcal{O} \left ( h \right ) \right ) h^{3 / 2}
    \mathrm{e}^{- \left ( T - D - \alpha \right ) / h},
\end{equation}
with~$C$ from Theorem~\ref{thm:transition}. On such a small set the best choice is to concentrate at the maximum
of~$\lvert u v \rvert,$ where the average over the phase plays no role.

For the lower bound let~\(\Delta_{h}[W] = 0.\) We may assume that~$\lVert W \rVert_{\infty}$ is at most
a fixed multiple of the right side of~\eqref{eq:stability-area}. In particular~$W \leq 1$ for
small~$h.$ Then
\begin{equation*}
  M \leq \left \lVert W \right\rVert_{\infty} \mathrm{e}^{-\alpha / h} = \mathcal{O} \big( h^{3 / 2}
    \mathrm{e}^{-( T - D ) / h} \big ) = \mathcal{O} \left ( h R_{h} \right ),
\end{equation*}
because~\begin{math} R_{h} = \mathrm{e}^{D / h} \Delta_{h}[0] \asymp h^{1 / 2} \mathrm{e}^{-( T - D ) / h}. \end{math}
So~\eqref{eq:stability-error} applies with error~\begin{math} \mathcal{O} ( M \mathrm{e}^{-( D + \eta ) / h} ). \end{math} We
also need the constant in the supremum of the overlap,
\begin{equation*}
  \sup_{K} \left \lvert u v \right \rvert \leq h^{-1} \mathrm{e}^{-D / h} \left ( a + \mathcal{O} \left ( h
    \right ) \right ).
\end{equation*}
By~\eqref{eq:p7-inversion}, \begin{math} b_{0} ( -X ) = \overline{b_{0} ( X )}, \end{math} so~$\lvert b_{0} \rvert$ is even and
\begin{math} \left \lvert b_{0} \left ( X \right ) \right \rvert = a + \mathcal{O} \left ( \left \lvert X
\right \rvert^{2} \right ). \end{math} By~\eqref{eq:stability-geometry} the overlap is at most
\begin{equation*}
  h^{-1} \mathrm{e}^{-D / h} \big( \mathrm{e}^{-c \lvert X \rvert^{2} / h} ( a + C \lvert X \rvert^{2} ) +
    \mathcal{O} ( h ) \big ),
\end{equation*}
and the product with the Gaussian is at most~$a$ for small~$h,$ since~\begin{math} a + C \lvert X \rvert^{2} \leq a \exp ( C \lvert X
\rvert^{2} / a ). \end{math} Now~\(L ( W ) = 0\) by~\eqref{eq:p7-functional-bound}, and~\eqref{eq:stability-error} gives
\begin{equation*}
  \Delta_{h}[0] = \lvert L ( 0 ) \rvert \leq 2 M h^{-1} \mathrm{e}^{-D / h} \left ( a + \mathcal{O} ( h ) \right )
 \leq 2 \lVert W \rVert_{\infty} \mathrm{e}^{-\alpha / h} h^{-1} \mathrm{e}^{-D / h} \left ( a + \mathcal{O}
    ( h ) \right ).
\end{equation*}
With \begin{math} \Delta_{h}[0] = h^{1 / 2} \mathrm{e}^{-T / h} ( C + \mathcal{O} ( h ) ) \end{math} this is the lower bound
in~\eqref{eq:stability-area}.

For the upper bound take two discs of total area~\(\mathrm{e}^{-\alpha / h}\) centered
at~\(\left ( 0, \pm y_{h} \right ),\) where~\begin{math} \vartheta \left ( 0, y_{h} \right ) = -2 \pi h \end{math} and
\(y_{h} \asymp h.\) Such a number exists since~\begin{math} -\partial_{y} \vartheta ( 0, y ) \asymp \varepsilon \end{math}
near zero. The radii are exponentially small, so the discs do not meet~$y = 0.$ On both discs we claim
\begin{equation*}
  \operatorname{Re} \left ( \bar{u} v \right ) = h^{-1} \mathrm{e}^{-D / h} \left ( a + \mathcal{O} \left ( h
    \right ) \right ).
\end{equation*}
At the centers the phase factor~\(\mathrm{e}^{-\mathrm{i} \vartheta / h}\) is one. On the discs it
is~\(1 + \mathcal{O} ( h )\) because the radii are~\(o \left ( h^{2} \right ).\)
Moreover~\begin{math} \Phi \left ( 0, \pm y_{h} \right ) = D + \mathcal{O} \left ( h^{2} \right ), \end{math}
as~\(\nabla \Phi ( 0 ) = 0.\) Finally~$\operatorname{Re} b_{0}$ is even
by~\eqref{eq:p7-inversion}, so it equals~\(a + \mathcal{O} ( h^{2} )\) there,
and~\(\operatorname{Im} b_{0} = \mathcal{O} ( h )\) contributes~\(\mathcal{O} ( h^{2} )\) to the real part.

Take smooth reflected
cutoffs inside the discs with values in~\([0, 1]\) and with integral at
least~\begin{math} \left ( 1 - h \right ) \mathrm{e}^{-\alpha / h} \end{math} in total, and let~$W$ be~$t$ times their sum. Below the critical field~\begin{math} L ( 0 ) =
\Delta_{h}^{\mathrm{sgn}}[0] > 0 \end{math} for small~$h$ by Theorem~\ref{thm:transition}.
By~\eqref{eq:stability-error}
\begin{equation*}
  \Delta_{h}^{\mathrm{sgn}}[W] = \Delta_{h}[0] - 2 t\,h^{-1} \mathrm{e}^{-( D + \alpha ) / h} \left ( a +
    \mathcal{O} ( h ) \right )
\end{equation*}
for~$t$ up to a large multiple of~\begin{math} h^{3 / 2} \mathrm{e}^{-( T - D - \alpha ) / h}. \end{math} The right side changes sign in this range. By
continuity in~$ t $ the signed gap vanishes for some~$ t, $ and solving for it shows that~\(t\) has the
value in~\eqref{eq:stability-area}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flat-bumps}]
We look for a perturbation~\(W\geq0\) whose contribution to the signed gap oscillates in~$ 1 / h $
and is exponentially larger than the unperturbed gap. A single disc in the barrier contributes
the product of the two states there, and this is at most of size~$\mathrm{e}^{-D / h},$
where~\(D\) is the decay rate at the origin. We therefore place discs on \emph{both} sides
of~$x=0.$ In the terms quadratic in~\(W\) a particle is scattered at one disc, travels to the
other disc, and is scattered again. We show that this costs only~\(\mathrm{e}^{-B / h}\) with some~$B<D.$
Compare the pairing of cusps in~\cite[Fig.~1 and Theorem~7.2]{BFGHSW}.

The proof has six parts. First we compute the kernel that describes the propagation between
two discs near the origin. Second we compute the total exponent of a pair of
discs and show that it can be smaller than~$D.$ Third we define~$W.$ Fourth we expand
the signed gap in powers of~$W$ and bound all terms. Fifth we show that for most~$h$ one pair
of discs dominates. Finally we count the zeros of the resulting cosine.

Throughout, $\rho>0$ is small and~\(0<\varepsilon<\varepsilon_{c}( \rho ).\) Constants
\(c, C>0\) and the implied constants are independent of~$\rho, \varepsilon$ until we fix these
two parameters. By the formula~\eqref{threshold} for the critical field and~\eqref{eq:transition-scales},
\begin{math} \varepsilon_{c}( \rho ) \asymp \rho^{( 2m - 1 ) / ( 2m - 2 )}, \end{math} so
\begin{equation}\label{eq:p8-small-field}
 \varepsilon^{2} / \rho \leq C\rho^{m / ( m - 1 )}\longrightarrow0\qquad( \rho\to0 ).
\end{equation}
In particular~\(\varepsilon \leq c_{0}\sqrt\rho,\) as required for the estimates of
\S\ref{sec:flat-perturbation}. The constants in the bounds~\eqref{eq:unperturbed-interaction}
and~\eqref{eq:stability-geometry} from there are uniform in this range. We use the gauge~\(A = ( -y, 0 ),\) the action~\(S = 4 / 3\) of the axis,
the phase~$\Psi$ of the left well~\(( -1, 0 )\) from~\eqref{eq:one-well-phase}, and
\begin{equation*}
 R = \operatorname{Re}\Psi, \qquad D = 2R( 0 ).
\end{equation*}
Thus the state in the left well decays like~\(\mathrm{e}^{-R( X ) / h}\) and its image under inversion
like~\begin{math} \mathrm e^{-R(-X)/h}. \end{math} In the notation of~\eqref{eq:stability-geometry} we have
\begin{math} \Phi(X)=R(X)+R(-X),\end{math} so
\begin{equation}\label{eq:p8-sum-of-rates}
 R(X)+R(-X)\geq D\qquad\text{near the origin}.
\end{equation}

\smallskip\noindent\emph{Part 1: propagation near the midpoint.}

\smallskip\noindent\emph{Step 1.1: the two states.}
Let~\(P\) be the unperturbed operator, \(E\) the mean of its lowest two eigenvalues
and~$\mathcal P$ the spectral projection onto their span. We need an orthonormal basis~$u, v$
of~\(\operatorname{ran}\mathcal P\) with
\begin{equation}\label{eq:p8-symmetry-states}
 v(X)=u(-X),\qquad u(x,-y)=\overline{u(x,y)},
\end{equation}
where~\begin{math} u \end{math} is concentrated in the left well. Take the cut-off Dirichlet ground
states~\(\psi_-,\ \psi_+=\Pi\psi_-\) of \S\ref{sec:common-reduction}, \begin{math} (\Pi f)(X)=f(-X). \end{math} The
map~\(\mathcal{C}f(x,y)=\overline{f(x,-y)}\) commutes with~\begin{math} P \end{math} in this gauge and fixes the left
well. Hence we may choose the cutoffs symmetric in~\(y\) and the phase of~\(\psi_{-}\) such
that~\begin{math} \mathcal{C}\psi_{-}=\psi_{-}. \end{math} The Gram matrix of~$\mathcal P\psi_-,\mathcal P\psi_+$ has equal
diagonal entries, and since~\begin{math} \Pi \end{math} commutes with~$\mathcal{P}$ its off-diagonal
entry~\begin{math} \langle\mathcal{P}\psi_{-}, \mathcal{P}\Pi\psi_{-}\rangle \end{math} is real. Its inverse square root is
therefore a real matrix with rows~\begin{math} ( \alpha, \beta ),( \beta, \alpha ). \end{math} We put
\begin{equation*}
 u = \alpha\mathcal{P}\psi_{-}+\beta\mathcal{P}\psi_{+}, \qquad v = \Pi u.
\end{equation*}
These functions are orthonormal and satisfy~\eqref{eq:p8-symmetry-states}. The functions
\(( u \pm v ) / \sqrt2\) span the even and the odd part of~$\operatorname{ran}\mathcal{P},$ so they
are the normalized eigenfunctions of~$P$ for the two lowest levels.

Near the origin we claim that
\begin{equation}\label{eq:p8-state-expansion}
 u = h^{-1 / 2}\mathrm{e}^{-\Psi / h}\left ( p_{0} + \mathcal{O}( h )\right ), \qquad p_{0}( 0 )\neq0, \qquad
 E / h = e_{0} + \mathcal{O}( h ),
\end{equation}
where~$e_{0}$ is the ground energy of the harmonic oscillator at one well in~\eqref{oscillator-levels}. For the
Dirichlet ground state in the left well and its energy~$\mu$ this is the WKB expansion of
\S\ref{sec:analytic-flux}. It remains to pass from~$\psi_{-}$ to~$u.$ The residuals
in \S\ref{sec:common-reduction} satisfy~\begin{math} \lVert( P - \mu )\psi_ \pm \rVert = \mathcal{O}( \mathfrak{r} ) \end{math}
with~\begin{math} \mathfrak{r} = \mathrm{e}^{-( S - r' ) / h}, \end{math} \(r'<S / 4.\) As the third level lies above~$\mu$ by at
least~$ch,$
\begin{equation*}
 \lVert( 1 - \mathcal{P} )\psi_ \pm \rVert \leq Ch^{-1}\mathfrak{r}, \qquad
 |\alpha - 1|+|\beta| \leq Ch^{-2}\mathfrak{r} .
\end{equation*}
Near the origin the cutoff is one, so there~\(w = ( 1 - \mathcal{P} )\psi_{-}\) solves
\begin{math} ( P - \mu )w=-\mathcal{P}( P - \mu )\psi_{-}. \end{math} The right side is a combination of two eigenfunctions with coefficients of
size~\(\mathcal{O}( \mathfrak{r} ).\) The interior estimate~\eqref{eq:interior-estimate} on balls of
radius~$h,$ applied first to these eigenfunctions and then to~$w,$ gives
\(|w| \leq Ch^{-N}\mathfrak{r}\) near the origin for some~$N.$ The same estimate bounds the
eigenfunctions in~$\operatorname{ran}\mathcal{P}$ and hence the
term~\(\beta\mathcal{P}\psi_{+}\) by~\(Ch^{-N}\mathfrak{r}.\) Since~\(S - r'>3S / 4,\) altogether
\begin{math} u = \psi_{-}+\mathcal{O}( \mathrm{e}^{-( S / 2 + c ) / h} ) \end{math} near the origin with a fixed~$c>0.$ Finally
\begin{math} R( 0 ) = S / 2 + \mathcal{O}( \varepsilon^{2} ), \end{math} so on a small ball about the origin
\(R<S / 2 + c / 2\) for small fields. The error is thus exponentially small compared
with~\begin{math} h^{-1 / 2}\mathrm{e}^{-R / h}, \end{math} which proves the first formula
in~\eqref{eq:p8-state-expansion}. The energies differ from~$\mu$ by~\(\mathcal{O}( \mathrm{e}^{-c / h} )\)
by~\eqref{eq:two-level-reduction} and its proof, which gives the second.

\smallskip\noindent\emph{Step 1.2: what we prove about the resolvent.}
Let the \hypertarget{reduced-resolvent}{reduced resolvent}~$G$ be the inverse of $P - E$ on
\(\operatorname{ran} \left ( 1 - \mathcal{P} \right ),\) extended by zero
to~$\operatorname{ran}\mathcal{P}.$ By the gap above the two lowest levels
\(\lVert G\rVert = \mathcal{O}( h^{-1} ).\) Fix a small number~$\sigma > 0.$ We show that on a sufficiently
small ball $\mathcal{D}$ about zero,
\begin{equation}\label{eq:p8-parametrix}
 \mathbf{1}_{\mathcal{D}} G \mathbf{1}_{\mathcal{D}} = K + \mathcal{O} \left ( \mathrm{e}^{-\gamma / h} \right )
\end{equation}
in operator norm. Here $\gamma > 0$ does not change when we shrink~$\mathcal{D}.$ For
\(r = \left \lvert X - Y \right \rvert\) the kernel of $K$ satisfies
\begin{equation}\label{eq:bridge-kernel}
 \begin{split}
 &\sup_{X\in\mathcal D}\int_{\mathcal D} \mathrm e^{(1-\sigma)r/h}|K(X,Y)|\,\mathrm dY\leq C_\sigma
 \quad\text{and likewise with \(X,Y\) exchanged},\\
 &|K(X,Y)|\leq Ch^{-2}\mathrm e^{-\operatorname{Re} L(X,Y)/h}
 \quad(r\geq h),\\
 &K(X,Y)=h^{-3/2}\mathrm e^{-L(X,Y)/h}(g(X,Y)+\mathcal{O}(h)),
 \qquad g\ne0\quad\text{locally for }r>0 .
 \end{split}
\end{equation}
Here $L$ is the stationary action from $Y$ to $X$ with free travel time for the Lagrangian
\begin{math} \dot{X}^{2} / 4 + V_{\rho} - \mathrm{i} \varepsilon A \cdot \dot{X}, \end{math} that is, the action is
made stationary both in the path and in its duration. At zero field~$L$ is
the length of the short Agmon geodesic, since~\(a^{2} / 4 + V \geq a\sqrt{V}\) with equality
for~\(a = 2\sqrt{V}.\) ``Locally for~$r>0$'' means uniformly for~$r$ in compact subsets
of~\(( 0, \infty ).\) The first bound says that~$K$ decays almost like~\(\mathrm{e}^{-r / h},\) which is
the expected rate since~\(V_{\rho}( 0 ) = 1.\)

The idea is to write~\begin{math} ( P - E )^{-1} = h^{-1}\int_{0}^{\infty}\mathrm{e}^{-s( P - E ) / h}\,\mathrm{d}s, \end{math} to
construct the kernel of~\(\mathrm{e}^{-sP / h}\) for small times~$s$ by a WKB expansion with an
exponentially small error, and to stop the integral at a small time~$s_{0}.$ Large times are irrelevant for us,
since~$V_{\rho}$ is close to one near the origin, so the part of the integral
beyond~$s_{0}$ is of size~\(\mathrm{e}^{-cs_{0} / h}.\) Steps 1.3--1.5 construct the
kernel, Step 1.6 compares it with~$G,$ and Steps 1.7 and 1.8 prove~\eqref{eq:bridge-kernel}.

Constants are chosen in the following order. First~$\sigma$ is fixed, then a small
radius~\(b_{1}>0,\) then a small time~$s_{0},$ then a small constant~$c_{*}$ (which determines
the number~\(c_{*}/h\) of terms in the expansion), and last the radius of~$\mathcal{D}.$

\smallskip\noindent\emph{Step 1.3: the action for a fixed time.}
For small~$s$ let~\(U( s, X, Y )\) be the stationary value of
\begin{math} \int_{0}^{s}( \dot{X}^{2} / 4 + V_{\rho} - \mathrm{i}\varepsilon A\cdot\dot{X} ) \end{math} over paths from~\begin{math} Y \end{math} to~\begin{math} X \end{math} of
duration~$s.$ We claim that
\begin{equation}\label{eq:p8-fixed-time-action}
  U=\frac{\mleft(X-Y \mright)^2}{4 s} - \mathrm i \varepsilon \int_{\mleft[Y,X \mright]} A
    \cdot \mathrm d X+s U_1,\qquad U_1 \mleft(0,Y,Y \mright)=V_\rho \mleft(Y \mright),
\end{equation}
where~$[Y,X]$ is the straight segment and~$U_1$ is analytic in all variables, including
small complex~\begin{math} s \end{math} and complex~$ X, Y $ near the origin.

Rescale time to~$[0,1]$ and write the path as~$Z( \tau ).$ The functional becomes
\begin{equation*}
 \frac1{4s}\int_{0}^{1}( Z' )^{2}\,\mathrm{d}\tau - \mathrm{i}\varepsilon\int_{0}^{1}A( Z )\cdot Z'\,\mathrm{d}\tau
 +s\int_{0}^{1}V_{\rho}( Z )\,\mathrm{d}\tau .
\end{equation*}
Its Euler--Lagrange equation is
\begin{equation}\label{eq:p8-path-equation}
 Z'' = 2 s^{2} \nabla V_{\rho} \mleft( Z \mright ) + 2 \mathrm{i} s \varepsilon \mleft( D A - D A^{T}
\mright ) Z', \qquad Z( 0 ) = Y, \quad Z( 1 ) = X .
\end{equation}
Write~\begin{math} Z( \tau ) = Y + \tau( X - Y ) + \zeta( \tau ) \end{math} with~\begin{math} \zeta( 0 ) = \zeta( 1 ) = 0. \end{math} The second derivative
with zero endpoint data is inverted by the Green function,
\begin{equation*}
 \zeta(\tau)=-\int_{0}^{1}G_{0}(\tau,\tau')\zeta''(\tau')\,\mathrm{d}\tau',\qquad
 G_{0}(\tau,\tau')=\min(\tau,\tau')\left(1-\max(\tau,\tau')\right) \leq \tau(1-\tau).
\end{equation*}
Inserting~\eqref{eq:p8-path-equation} for~\begin{math} \zeta'' \end{math} we get a fixed point equation for~\(\zeta\)
in~\begin{math} C^1[0,1]. \end{math} Its right side has Lipschitz constant~\begin{math}\mathcal{O}( |s|^{2}+|s\varepsilon| )<1 / 2\end{math} in~\(\zeta,\) so it
is a contraction with a unique small solution. The solution is analytic in the data, being a
locally uniform limit of analytic iterates. Moreover
\begin{equation}\label{eq:p8-correction}
 \lVert\zeta\rVert_{C^{1}} \leq C\left ( |s|^{2}+|s\varepsilon|r\right ), \qquad
 |\zeta( \tau )| \leq C\tau( 1 - \tau )\left ( |s|^{2}+|s\varepsilon|r\right ).
\end{equation}
The right side of~\eqref{eq:p8-path-equation} contains a factor~$s,$ so~\(\zeta = s\zeta_{1}\) with~$\zeta_{1}$ analytic.
We insert this in the functional. In the kinetic term the cross term
\begin{math} \int_{0}^{1}( X - Y )\cdot\zeta'\,\mathrm{d}\tau \end{math} vanishes by the boundary values of~$\zeta,$ so this
term is~\begin{math} ( X - Y )^{2} / ( 4s ) + ( s / 4 )\int( \zeta_{1}' )^{2}. \end{math} Replacing~\(Z\) by the segment in the
line integral of~\(A\) changes it by an analytic function that vanishes at~$s=0,$
hence by~\(s\) times an analytic function. The last term already has a factor~\(s.\) This proves the
formula~\eqref{eq:p8-fixed-time-action}. For~$ X = Y $ and~$ s\to0 $ the first two contributions
to~$U_{ 1 }$ vanish by~\eqref{eq:p8-correction} with~$r = 0,$ which leaves~\(V_{\rho}( Y ).\)
Since~$V_\rho(0)=1,$ we can choose~\(b_{1}\) and then~$ s_{0} $ so small that
\begin{equation}\label{eq:p8-u1}
 |U_1-1|\leq\sigma/4\qquad\text{for }|X|,|Y|\leq4b_1,\ |s|\leq2s_0 .
\end{equation}

We need two derivatives of~\(U.\) Varying the endpoint~$X$ and the duration in the
stationary action gives, by the usual first variation formula,
\begin{equation*}
 \nabla_{X}U = \tfrac{1}{2}\dot{X} - \mathrm{i}\varepsilon A( X ), \qquad
 U_{s} = V_{\rho}( X ) - \tfrac{1}{4}\dot{X}^{2},
\end{equation*}
where~$\dot{X}$ is the velocity on arrival. Hence
\begin{equation}\label{eq:p8-hamilton-jacobi}
 U_{s} + b^{2} = V_{\rho}, \qquad b \coloneqq \nabla_{X} U + \mathrm{i} \varepsilon A,
\end{equation}
and~$2b$ is the arrival velocity. By~\eqref{eq:p8-fixed-time-action},
\begin{math} b = ( X - Y ) / ( 2s ) + \mathcal{O}( 1 ), \end{math} where the remainder is analytic and has bounded first derivatives.
In two dimensions~\(\operatorname{div}( X - Y ) = 2,\) so
\begin{equation}\label{eq:p8-divergence}
 \operatorname{div}b-1/s\quad\text{is analytic and bounded, also at }s=0 .
\end{equation}

\smallskip\noindent\emph{Step 1.4: the transport equations.}
We look for an approximate solution of~\begin{math} (h\partial_{s}+P)k_{s}=0 \end{math} with initial value the
delta function at~$ Y, $ in the form
\begin{equation}\label{eq:p8-heat-ansatz}
 k_{s} = \mleft ( 4 \pi h s \mright )^{-1} \mathrm{e}^{-U / h} \sum_{j = 0}^{N} h^{j} a_{j}( s, X, Y ),
 \qquad N = \mleft \lfloor c_{*} / h\mright \rfloor .
\end{equation}
Conjugating the magnetic momentum~\(-\mathrm{i}h\nabla-\varepsilon A\) by~\begin{math} \mathrm{e}^{-U/h} \end{math}
gives~\begin{math} -\mathrm{i}h\nabla+\mathrm{i}b. \end{math} Squaring, we find
\begin{equation*}
 \mathrm e^{U/h}(h\partial_s+P)\mathrm e^{-U/h}
=\left(-U_s - b^2+V_\rho\right)+h\left(\partial_s+2b\cdot\nabla_X+\operatorname{div}b\right) - h^2\Delta_X .
\end{equation*}
The first bracket vanishes by the Hamilton--Jacobi equation~\eqref{eq:p8-hamilton-jacobi}. The
derivative of the prefactor~\begin{math} s^{-1} \end{math} contributes~$-1/s.$ Comparing powers of~\begin{math} h \end{math} we require
\begin{equation}\label{eq:p8-transport}
  \left( \partial_s + 2 b \cdot \nabla_X +
    \operatorname{div} b - 1 / s \right) a_j = \Delta_X a_{j - 1}, \quad a_{-1} = 0,
  \qquad a_0|_{s=0}=1,\quad a_j|_{s=0}=0\ \ (j\geq1).
\end{equation}
All terms then cancel except the last one, and
\begin{equation}\label{eq:p8-heat-residual}
 R_s\coloneqq( h\partial_s + P )k_s=-( 4\pi hs )^{-1}\mathrm{e}^{-U / h}h^{N + 2}\Delta_{X}a_N .
\end{equation}

The left side of~\eqref{eq:p8-transport} is a derivative along the stationary path. Indeed, let~$ Z $
be the rescaled path from~$ Y $ to~$X$ for the time~$s.$ Its restriction to~$[0, \tau]$ is
the stationary path from~$Y$ to~$ Z( \tau ) $ for the time~$\tau s,$ by uniqueness of the
small solution of~\eqref{eq:p8-path-equation}. Its arrival velocity is~\(2b( \tau s, Z( \tau ) ).\)
Hence for every smooth function~\(a( s, X ),\)
\begin{equation*}
 \frac{\mathrm{d}}{\mathrm{d}\tau}\,a( \tau s, Z( \tau ) )
 =s\left [\left ( \partial_{s} + 2b\cdot\nabla_{X}\right )a\right ]( \tau s, Z( \tau ) ).
\end{equation*}
For~$j = 0$ we obtain
\begin{equation*}
 a_{0}( s, X, Y ) = \exp\left ( -s\int_{0}^{1}\left ( \operatorname{div}b - 1 / s'\right )\big|_{s'=\tau s, \,X = Z( \tau )}\,\mathrm{d}\tau\right ),
\end{equation*}
which is analytic by~\eqref{eq:p8-divergence}, never vanishes, and is bounded above and below.
For~$j\geq1$ we divide by~$a_{0}$ and integrate,
\begin{equation}\label{eq:p8-amplitudes}
  \frac{a_{j}}{a_{0}} ( s, X, Y ) = s \int_{0}^{1} \frac{\Delta_{X} a_{j - 1}}{a_{0}} \left ( \tau s, Z \left ( \tau
    \right ), Y \right ) \,\mathrm{d} \tau .
\end{equation}

\smallskip\noindent\emph{Step 1.5: factorial bounds and the size of the residual.}
We show that for real~$Y$ with~\(|Y| \leq b_{1}\) and for~\(|X - Y|<b_{1},\) also for complex~$X$ and complex~\(|s| \leq s_{0},\)
\begin{equation}\label{eq:p8-factorial}
 \left \lvert a_{j} \right \rvert + \left \lvert\nabla_{X}a_{j}\right \rvert + \left \lvert
    \Delta_{X} a_{j} \right \rvert \leq C^{j + 1} j!\,\left \lvert s \right \rvert^{j}, \qquad j\geq0 .
\end{equation}
Each step in~\eqref{eq:p8-amplitudes} takes two derivatives, which we bound by Cauchy's
estimate on slightly larger balls. For this the path must stay in the ball. Let
\(b_{1} \leq b_{0}\leq2b_{1}\) and~\(|X - Y|<b_{0}.\) By the pointwise bound in~\eqref{eq:p8-correction},
\begin{equation*}
 |Z( \tau ) - Y| \leq \tau b_{0} + C\tau( 1 - \tau )\left ( |s|^{2}+|s\varepsilon|b_{0}\right )<b_{0},
\end{equation*}
since the second term is at most~\(( 1 - \tau )b_{0}\) if~$s_{0}$ is small compared with~$b_{1}.$
So the path stays in the ball of radius~$b_{0}$ about~$Y.$

Fix~$j$ and put~\begin{math} \beta_{i} = 2b_{1} - ib_{1} / ( j + 1 ) \end{math} for~\(0 \leq i \leq j + 1.\) These radii decrease
from~$2b_{1}$ to~$b_{1}$ in~$j + 1$ equal steps. By Cauchy's estimate, a
holomorphic function bounded by~$M$ on the ball of radius~\(\beta_{i - 1}\) has Laplacian at most
\(C( j + 1 )^{2}M\) on the ball of radius~$\beta_{i}.$ We claim that for~$0 \leq i \leq j$
\[
 |a_i/a_0|\leq\left(C(j+1)^2\right)^i|s|^i/i!\qquad\text{on }|X-Y|<\beta_i .
\]
This holds for~$i = 0.$ If it holds for~$i - 1,$ then the integrand
in~\eqref{eq:p8-amplitudes} is at most
\begin{math} ( C( j + 1 )^{2} )^{i}( \tau|s| )^{i - 1} / ( i - 1 )!, \end{math} and~\begin{math} |s|\int_{0}^{1}( \tau|s| )^{i - 1}\,\mathrm{d}\tau=|s|^{i} / i \end{math}
gives the claim for~$i.$ One more use of Cauchy's estimate, between the radii~$\beta_{j}$
and~\(\beta_{j + 1} = b_{1},\) bounds the derivatives of~$a_{j}.$ Thus the left side of~\eqref{eq:p8-factorial} is
at most
\begin{equation*}
  C^{j + 1} \left ( j + 1 \right )^{2 j + 2} \left \lvert s \right \rvert^{j} / j! \leq C_{1}^{j + 1}
    j!\,\left \lvert s \right \rvert^{j}.
\end{equation*}
In the last step we used
\begin{math} ( j + 1 )^{j + 1} \leq \mathrm{e}^{j + 1}( j + 1 )! \leq ( 2\mathrm{e} )^{j + 1}j!, \end{math} squared. This
proves~\eqref{eq:p8-factorial}.

For~\(1 \leq j \leq N \leq c_{*}/h\) we have~\(j! \leq j^{j - 1},\) hence~\begin{math} h^{j}j! \leq h\,c_{*}^{\,j - 1}. \end{math} If~$c_{*}$
is small, \eqref{eq:p8-factorial} gives
\begin{equation}\label{eq:p8-symbol-bounded}
 \sum_{j=0}^Nh^ja_j=a_0+\mathcal O(h)\qquad(|X-Y|<b_1,\ |s|\leq s_0).
\end{equation}
For the last term, \begin{math} h^{N}|\Delta_{X}a_{N}| \leq C( C_{1}h|s| )^{N}N! \leq C( C_{1}c_{*}s_{0} )^{N}. \end{math} We take~$c_{*}$ so small
that~\begin{math} C_{1}c_{*}s_{0} \leq \mathrm{e}^{-1}. \end{math} As~\(N \geq c_{*}/h - 1,\) the residual~\eqref{eq:p8-heat-residual} satisfies
\begin{equation}\label{eq:p8-residual-small}
 |R_{s}| \leq C( hs )^{-1}\mathrm{e}^{-\operatorname{Re}U / h}\,\mathrm{e}^{-c_{*}/h}.
\end{equation}

For real~$X, Y$ and~\(0<s \leq s_{0}\) the second term of~$U$ in~\eqref{eq:p8-fixed-time-action}
is imaginary. The bound~\eqref{eq:p8-u1} on~$U_{1}$ and~\eqref{eq:p8-symbol-bounded} therefore give
\begin{equation}\label{eq:p8-gaussian-bound}
  \left \lvert k_{s} \right \rvert \leq C \left ( h s \right )^{-1}\mathrm{e}^{-\mathfrak{q} / h}, \qquad
  \mathfrak{q} = \frac{r^{2}}{4s} + \left ( 1 - \frac\sigma4 \right ) s .
\end{equation}

\smallskip\noindent\emph{Step 1.6: comparison with the reduced resolvent.}
We prove~\eqref{eq:p8-parametrix}. Let~$\mathcal{D}$ be a ball about zero of radius at
most~\(b_{1} / 8\) and at most~\(s_{0} / 16,\) and let~$\chi_{0}$ be a smooth radial cutoff equal to one for~\(|X| \leq b_{1} / 4\) and
zero for~\(|X| \geq b_{1} / 2.\) For~\(X \in \operatorname{supp}\chi_{0}\) and~$Y \in \mathcal{D}$ we have~\(|X - Y|<b_{1},\) so the
kernel~$k_{s}$ is defined. For~\(f \in L^{2}( \mathcal{D} )\) put
\begin{equation*}
 K_{0}f( X ) = \int_{0}^{s_{0}}\frac{\mathrm{e}^{sE / h}}h\,\chi_{0}( X )\int_{\mathcal{D}}k_{s}( X, Y )f( Y )\,\mathrm{d}Y\,\mathrm{d}s .
\end{equation*}
The product rule and the definition of~$R_{s}$ give
\begin{equation}\label{eq:p8-time-derivative}
  \left ( P - E \right ) \frac{\mathrm{e}^{s E / h}}{h} k_{s} = -\partial_{s} \left ( \mathrm{e}^{s E /
    h} k_{s} \right ) + \frac{\mathrm{e}^{s E / h}}{h} R_{s}.
\end{equation}
The factor~\(\mathrm{e}^{sE / h}\) is bounded since~\(E = \mathcal{O}( h ).\) We multiply by~$\chi_{0}$ and
integrate over~\(\delta \leq s \leq s_{0}.\) There are four terms.

(i) At the lower limit we get~\begin{math} \mathrm{e}^{\delta E / h}\chi_{0}k_{\delta} f. \end{math} By~\eqref{eq:p8-fixed-time-action} and
\(a_{0}|_{s = 0} = 1,\) for fixed~$h$ the kernel~$k_{\delta}$ is the Gaussian
\begin{math} ( 4\pi h\delta )^{-1}\mathrm{e}^{-r^{2} / ( 4h\delta )} \end{math} of integral one times a factor that is bounded and
tends to one as~\(r, \delta\to0.\) Hence this term tends to~$f$ in~$L^{2}$ as~$\delta\to0,$
first for continuous~$f$ with compact support in~$\mathcal{D}$ and then for all~\(f \in L^{2}( \mathcal{D} )\) by the uniform
bound on the operator norm from~\eqref{eq:p8-gaussian-bound}.

(ii) At the upper limit~\begin{math} |k_{s_{0}}| \leq C( hs_{0} )^{-1}\mathrm{e}^{-( 1 - \sigma / 4 )s_{0} / h} \end{math} is exponentially small.

(iii) The residual~$R_{s}$ contains the factor~\(\mathrm{e}^{-c_{*}/h}\) by~\eqref{eq:p8-residual-small}. The
remaining Gaussian~\begin{math} ( hs )^{-1}\mathrm{e}^{-\mathfrak{q} / h} \end{math} has bounded integral in~$X$ or in~$Y,$ uniformly
in~$s,$ and the integration over~$s$ costs at most~\(s_{0} / h.\)

(iv) The commutator~\([P, \chi_{0}]\) contains~$h\nabla k_{s}$ and~$k_{s}$ on~\(\operatorname{supp}\nabla\chi_{0}.\)
There~\(r \geq b_{1} / 8,\) and since~\(|\nabla U| \leq C / s\) both are bounded by
\begin{math} C( hs )^{-1}s^{-1}\mathrm{e}^{-c / ( sh )}, \end{math} which is exponentially small uniformly in~\(0<s \leq s_{0}.\)

We estimate all these kernels by Schur's test: the norm of an integral operator is at most the
geometric mean of the suprema of~\(\int|\cdot|\,\mathrm{d}Y\) and~\(\int|\cdot|\,\mathrm{d}X.\) Since~$P$ is a
closed operator we may let~$\delta\to0,$ and we obtain for some~$\gamma>0$
\[
 (P-E)K_0=\mathbf1_{\mathcal D}+\mathcal O(\mathrm e^{-2\gamma/h})\qquad\text{on }L^2(\mathcal D).
\]
Moreover~\begin{math} \lVert\mathcal{P}K_{0}\rVert = \mathcal{O}( \mathrm{e}^{-2\gamma / h} ) \end{math} after decreasing~$\gamma,$ because the
eigenfunctions spanning~$\operatorname{ran}\mathcal{P}$ are exponentially small
on~$\operatorname{supp}\chi_{0}$ by the weighted estimate~\eqref{weighted-state}. Now we
apply~$G$ and use~\(G( P - E ) = 1 - \mathcal{P},\)
\begin{equation*}
 G\mathbf1_{\mathcal{D}} = ( 1 - \mathcal{P} )K_{0} - G\,\mathcal{O}( \mathrm{e}^{-2\gamma / h} )
 =K_{0} + \mathcal{O}( h^{-1}\mathrm{e}^{-2\gamma / h} ).
\end{equation*}
This proves~\eqref{eq:p8-parametrix} for~\(K = \mathbf1_{\mathcal{D}}K_{0}.\) If~$\mathcal{D}$ is replaced by a smaller
ball, we multiply~\eqref{eq:p8-parametrix} by its indicator from both sides. So~$\gamma$ can be
kept.

\smallskip\noindent\emph{Step 1.7: the integral bound.}
We prove the first line of~\eqref{eq:bridge-kernel}. By the arithmetic-geometric mean
inequality the exponent~$\mathfrak{q}$ in~\eqref{eq:p8-gaussian-bound} satisfies~\begin{math} \mathfrak{q} \geq ( 1 - \sigma / 4 )^{1 / 2}r, \end{math} so
\begin{equation*}
  \left( 1 - \sigma / 4 \right) \mathfrak q \geq \left( 1 - \sigma / 4 \right)^{3 / 2} r \geq \left( 1 - \sigma
    \right) r,\qquad\text{i.e.}\qquad (1-\sigma)r-\mathfrak q\leq-\sigma \mathfrak q/4 .
\end{equation*}
Therefore
\begin{equation*}
 \int_{\mathcal{D}}\mathrm{e}^{( 1 - \sigma )r / h}|K( X, Y )|\,\mathrm{d}Y
 \leq \frac Ch\int_{0}^{s_{0}}\frac1{hs}\,\mathrm{e}^{-\sigma( 1 - \sigma / 4 )s / ( 4h )}
 \int_{\mathbb{R}^{2}}\mathrm{e}^{-\sigma r^{2} / ( 16hs )}\,\mathrm{d}Y\,\mathrm{d}s .
\end{equation*}
The inner integral is~\(16\pi hs / \sigma,\) which cancels~\(( hs )^{-1}.\) The remaining time integral
is~\(\mathcal{O}_{\sigma}( h ),\) which cancels~\(h^{-1}.\) The bound is symmetric in~$X$ and~$Y,$ so it holds
also for the integral in~$X.$

\smallskip\noindent\emph{Step 1.8: the pointwise bounds.}
The kernel of~$K$ is an integral over the time~$s.$ We compute it by the method of steepest descent. For~$r>0$
substitute~\(s = r\zeta.\) Since~\(\mathrm{d}s / s = \mathrm{d}\zeta / \zeta,\)
\begin{equation}\label{eq:p8-time-saddle}
 K( X, Y ) = \frac1{4\pi h^{2}}\int_{0}^{s_{0} / r}\mathrm{e}^{-r\mathcal{U}( \zeta ) / h}\,
 \frac{\mathrm{e}^{r\zeta E / h}}\zeta\sum_{j = 0}^{N}h^{j}a_{j}\,\mathrm{d}\zeta, \qquad \mathcal{U} = \frac Ur .
\end{equation}
Put~\(\omega = ( X - Y ) / r.\) By~\eqref{eq:p8-fixed-time-action},
\begin{equation*}
 \mathcal{U}( \zeta ) = \frac1{4\zeta} + \zeta\,U_{1}( r\zeta, X, Y ) - \mathrm{i}\varepsilon\int_{0}^{1}A( Y + \tau r\omega )\cdot\omega\,\mathrm{d}\tau .
\end{equation*}
On~\(1 / 4 \leq \zeta\leq1\) this is a small analytic perturbation of~\(1 / ( 4\zeta ) + \zeta,\) which has a
nondegenerate minimum with value~$1$ and second derivative~$4$ at~\(\zeta = 1 / 2.\) By the analytic implicit
function theorem~$\mathcal{U}$ has a unique critical point~$\zeta_{c}$ near~$1 / 2,$ and its critical
value is~$L / r.$ It follows that
\begin{equation}\label{eq:p8-action-analytic}
 L( X, Y ) = r\,\ell( Y, \omega, r ), \qquad \ell( Y, \omega, 0 ) = \sqrt{V_{\rho}( Y )} - \mathrm{i}\varepsilon A( Y )\cdot\omega,
\end{equation}
where~\(\ell\) is analytic in~$Y, \omega, r, \rho, \varepsilon$ down to~$r=0.$ For the second formula
we used~\begin{math}U_{1}( 0, Y, Y ) = V_{\rho}( Y ).\end{math} In particular~\begin{math} \ell( 0, \omega, 0 ) = 1 \end{math} for all~\(\omega,\rho,\varepsilon,\) and the first derivatives of~\begin{math} L \end{math} are bounded.

By the choice of~$\mathcal{D}$ we have~$r \leq s_{0} / 8,$ so~$[1/4,1]$ lies in the interval of integration. Outside
\begin{math} [1 / 4, 1] \end{math} the bound~\eqref{eq:p8-u1} gives
$\operatorname{Re}\mathcal U\geq1/(4\zeta)+(1-\sigma/4)\zeta.$ This function is convex and exceeds~$1$ by a fixed amount at the points~$1/4$ and~\(1,\) and
it grows like~$\zeta + \zeta^{-1}$ at both ends. Since~\(\operatorname{Re}L / r\) is close to~$1,$
\begin{equation}\label{eq:p8-tails}
 \operatorname{Re}\left(\mathcal{U}(\zeta) - L/r\right) \geq c(\zeta+\zeta^{-1}),\qquad \zeta \in (0,s_{0}/r)\setminus[1/4,1].
\end{equation}
On~$[1/4,1]$ the real part of~\begin{math} \mathcal {U} - L / r \end{math} is bounded below by a positive constant outside
any fixed neighborhood of~\(1/2.\) Near~\begin{math} \zeta_c \end{math} use the analytic coordinate
\begin{math} \xi = ( \mathcal{U} - L / r )^{1 / 2}\approx\sqrt2( \zeta - \zeta_{c} ). \end{math} The image of a short real interval about~$1 / 2$
is a curve close to a real interval, and~$\operatorname{Re}\xi^{2}$ is bounded below at its two ends. By Cauchy's theorem we
can replace it by a real segment~\([-\xi_{0}, \xi_{0}]\) and two short arcs on
which~\(\operatorname{Re}\xi^{2} \geq c.\)

The amplitude in~\eqref{eq:p8-time-saddle} is bounded by~$C / \zeta$ by~\eqref{eq:p8-symbol-bounded}, also for complex~$\zeta$
near~$1 / 2.$ The three parts of the integral, with the
factor~\(\mathrm{e}^{-L / h}\) taken out, are therefore at most
\begin{equation*}
 C\int_{-\xi_{0}}^{\xi_{0}}\mathrm{e}^{-r\xi^{2} / h}\,\mathrm{d}\xi \leq C\sqrt{h / r}, \qquad
 C\mathrm{e}^{-cr / h}, \qquad
 C\int_{0}^{\infty}\mathrm{e}^{-c( r / h )( \zeta + \zeta^{-1} )}\,\frac{\mathrm{d}\zeta}\zeta .
\end{equation*}
For~\begin{math} r \ge h \end{math} all three are bounded, which is the second line of~\eqref{eq:bridge-kernel}.

Suppose now that~\begin{math} r \end{math} is bounded away from zero. The second and third parts are exponentially small.
In the first part we expand the amplitude times~$\mathrm d\zeta/\mathrm d\xi$ as
\begin{math} A_0+A_1\xi+\mathcal O(\xi^2). \end{math} The linear term integrates to zero, the quadratic remainder
gives~\begin{math} \mathcal O((h/r)^{3/2}),\end{math} and the constant term gives~\begin{math} A_{0}( \pi h / r )^{1 / 2}. \end{math} With~\begin{math} E / h = e_{0} + \mathcal{O}( h ) \end{math}
from~\eqref{eq:p8-state-expansion} and~\eqref{eq:p8-symbol-bounded} this is the third line
of~\eqref{eq:bridge-kernel} with
\begin{equation*}
 g( X, Y ) = \frac1{4\sqrt{\pi r}}\,\frac{\mathrm{e}^{r\zeta_{c}e_{0}}}{\zeta_{c}}\,a_{0}( r\zeta_{c}, X, Y )\,\frac{\mathrm{d}\zeta}{\mathrm{d}\xi}\Big|_{\xi = 0}\neq0 .
\end{equation*}

\smallskip\noindent\emph{Part 2: the exponent of two points.}
A term with two discs contains~\begin{math} \overline{u( X )}K( X, Y )v( Y ) \end{math} with~$X$ in the first
and~$Y$ in the second disc. Its exponent is the sum of the two one-well phases and the action~$L$
in~\eqref{eq:bridge-kernel}. For
\begin{math} X = \left ( -t, y \right ), \,Y = \left ( t, z \right ) \end{math} set
\begin{equation*}
  \mathcal{L} \left ( t, y, z \right ) = \overline{\Psi \left ( X \right )} + L \left ( X, Y \right ) +
    \Psi \left ( -Y \right ), \qquad \mathcal{L} \left ( t, y, y \right ) = B \left ( t, y \right ) +
    \mathrm{i} \theta \left ( t, y \right )
\end{equation*}
with real \begin{math} B \left ( t, y \right ), \theta \left ( t, y \right ). \end{math} Thus~$B$ is the decay rate and~$\theta$
the phase of a pair of points at equal height.

\smallskip\noindent\emph{Step 2.1: symmetries.}
We have~\(A\cdot\mathrm{d}X=-y\,\mathrm{d}x.\) Reflection of a path in the line~$x = 0$ changes the sign of
this form, and so does reversing the path. Both together preserve the action and map a path from~\(( t, z )\)
to~\(( -t, y )\) to a path from~\(( t, y )\) to~\(( -t, z ).\) So the term~$L$ is symmetric in~$y, z.$ By~\eqref{eq:p8-symmetry-states} for the phase,
\begin{math} \Psi( -Y ) = \Psi( -t,-z ) = \overline{\Psi( -t, z )}, \end{math} so the one-well terms are
\begin{math} \overline{\Psi( -t, y )} + \overline{\Psi( -t, z )}. \end{math} Hence $\mathcal{L}$ is symmetric in $y, z.$
Negating both heights changes the sign of~$\varepsilon$ in all actions, which conjugates them. Therefore
$B$ is even and~$\theta$ odd in~$y.$ For the same reason~$B$ is even and~$\theta$ odd in~$\varepsilon.$

By~\eqref{eq:p8-action-analytic} with~\begin{math} X - Y = ( -2t, 0 ), \end{math} that is~\(\omega = ( -1, 0 )\) and~\(r = 2t,\) the functions~$B, \theta$ extend
analytically to~$t = 0,$ where~$L = 0.$

We claim that for small $t > 0$ and \(t \leq y, z \leq t + t^{2}\)
\begin{equation}\label{eq:bridge}
  \begin{split}
    B \left( t, 0 \right) & = D - \varepsilon^{2} t \left( 4 / 9 + \mathcal{O} \left( t + \rho +
      \varepsilon^{2} \right) \right), \\
    \partial_{y} B \left( t, y \right) & \asymp \rho t + t^{2 m - 1}, \qquad \left\lvert \theta
      \left( t, t \right) \right\rvert \asymp \varepsilon t, \\
    \operatorname{Re} \mathcal{L} \left( t, y, z \right) & \geq \left( B \left( t, y \right) + B
      \left( t, z \right) \right) / 2.
  \end{split}
\end{equation}
By the first line, separating the two points horizontally by~$2t$ lowers the exponent below~$D$ by an
amount linear in~$t.$ The second line gives the price for moving off the axis, which
is necessary since~$W$ has to vanish there, and the frequency of the resulting oscillation. The third line
shows that points at equal height are optimal.

\smallskip\noindent\emph{Step 2.2: the first line of~\eqref{eq:bridge}.}
By definition~\begin{math} B( t, 0 ) = 2R( -t, 0 ) + \operatorname{Re}L( ( -t, 0 ),( t, 0 ) ) \end{math} and~\(D = 2R( 0 ).\) At zero field
\(R = d_{-}\) is the Agmon distance from the left well and the axis is the shortest path. The three
lengths then add up to the length~$S$ of the axis, so~\(B( t, 0 ) = S = D\) for~$\varepsilon = 0.$ All functions are
even in~$\varepsilon,$ so it remains to compute the terms of order~$\varepsilon^{2}.$

In~\begin{math} 2R( -t, 0 ) - 2R( 0 ) \end{math} they are~\begin{math} -2\varepsilon^{2}t\left ( q_{x}( 0 ) + \mathcal{O}( t + \varepsilon^{2} )\right ), \end{math} where
\begin{math} R = d_{-}+\varepsilon^{2}q + \mathcal{O}( \varepsilon^{4} ). \end{math} By the computation following~\eqref{eq:stability-geometry},
\begin{math} q_{x}( 0 ) = k( 0 )^{2} / ( 2l( 0 ) ) \end{math} up to~$\mathcal{O}( \rho )$ with~\(k( 0 ) = 2 / 3\) and~\(l( 0 ) = 1.\) Thus
\[
 q_x(0)=\frac29+\mathcal O(\rho),\qquad\text{equivalently}\qquad
 R_{x} \left( 0 \right) = 1 + \varepsilon^{2} \left( 2 / 9 + \mathcal{O} \left( \rho + \varepsilon^{2}
\right) \right).
\]
In~\(\operatorname{Re}L = 2t\operatorname{Re}\ell\) the field gives a smaller contribution. By~\eqref{eq:p8-action-analytic},
\begin{math} \ell = 1 - \mathrm{i}\varepsilon A( Y )\cdot\omega + \mathcal{O}( t ) \end{math} for~\(Y = ( t, 0 ),\) and~\(A( Y ) = 0\) on the axis. So
the even part of~$\ell$ in~$\varepsilon$ minus its value at zero field vanishes at~$t = 0,$ hence
is~\(\mathcal{O}( \varepsilon^{2}t ).\) The total contribution of the field is
\begin{math} -\varepsilon^{2}t( 4 / 9 + \mathcal{O}( t + \rho + \varepsilon^{2} ) ), \end{math} as claimed.

\smallskip\noindent\emph{Step 2.3: the derivative in the height.}
We first show that at~\(\rho = \varepsilon = 0,\) for small~$t\geq0$ and small real~$y,$
\begin{equation}\label{eq:p8-flat-in-y}
  0 \leq B \left ( t, y \right ) - S \leq C y^{2 m}.
\end{equation}
Here~\(B( t, y )\) is the sum of the Agmon distance from the left well to~\(( -t, y ),\) the length of the short geodesic to~\(( t, y ),\)
and the distance from there to the right well. This is at least~$S.$ For the upper bound it
suffices to find a path from well to well through both points with action at most~\(S + Cy^{2m}.\) By the
completion of squares~\eqref{eq:completion-of-squares} with~$c = 2,$ a solution of~\(\dot{z} = \nabla P( z )\)
has action~\begin{math} S + \frac{1}{2}\int y^{2m}\,\mathrm{d}s. \end{math} As recalled in \S\ref{sec:quartic-example}, such solutions are given by
\begin{equation*}
 x + y = \tanh( s + \kappa_{1} ), \qquad x - y = \tanh( s - \kappa_{1} ).
\end{equation*}
Changing~$s$ to~$-s$ replaces~\(( x, y )\) by~\(( -x, y ).\) So if the path passes through~\(( -t, y )\)
at time~\(-s_{1},\) it passes through~\(( t, y )\) at time~$s_{1}.$ The first condition reads
\begin{equation*}
 \kappa_{1} - s_{1} = \operatorname{artanh}( y - t ), \qquad \kappa_{1} + s_{1} = \operatorname{artanh}( y + t ),
\end{equation*}
and determines~$s_{1}$ and~\begin{math} \kappa_{1} = \tfrac{1}{2}( \operatorname{artanh}( y - t ) + \operatorname{artanh}( y + t ) ). \end{math}
The last expression vanishes for~$y = 0,$ so~\(\kappa_{1} = \mathcal{O}( |y| ).\) The height on the path is
\begin{math} \frac{1}{2}( \tanh( s + \kappa_{1} ) - \tanh( s - \kappa_{1} ) ) = \mathcal{O}( |\kappa_{1}|\operatorname{sech}^{2}s ), \end{math} and the
integral of its~$2m$-th power is~\(\mathcal{O}( y^{2m} ).\) This proves~\eqref{eq:p8-flat-in-y}, because
each of the three pieces of the path is at least as long as the corresponding term of~$B.$ For
the short piece we use that at zero field the stationary path is the shortest one between nearby points.

Now consider general~$\rho, \varepsilon.$ The function~\begin{math} B( t, y ) - B( t, 0 ) \end{math} is even in~$y$ and in~$\varepsilon$
and vanishes at~$y = 0,$ so it is~$y^{2}$ times a smooth function of~\(t, y, \rho, \varepsilon^{2}.\) At~\(\rho = \varepsilon = 0\)
it is divisible by~$y^{2m}$ by~\eqref{eq:p8-flat-in-y}, as~\(B( t, 0 ) = S\) there. Expanding to first order in~$\rho$ and~$\varepsilon^{2}$ we get
\begin{equation*}
  B \left ( t, y \right ) - B \left ( t, 0 \right ) = y^{2 m} b_{1} + \rho y^{2} b_{2} + \varepsilon^{2}
    y^{2} b_{3}
\end{equation*}
with smooth coefficients. At~$t = 0$ we have~$L = 0$ and~\begin{math} \mathcal{L}( 0, y, y ) = \overline{\Psi( 0, y )} + \Psi( 0,-y ), \end{math} so
\(B( 0, y )\) is the function~$F( y )$ and~\(\theta( 0, y )\) the function~$\vartheta( y )$ of the proof of
Proposition~\ref{prop:flat-count}. The expansions of~$F$ and~$\vartheta'$ given there show
that at the origin of all variables
\begin{equation*}
 b_{1} = \tfrac{1}{2}\int_{\mathbb{R}}\operatorname{sech}^{4m}s\,\mathrm{d}s>0, \qquad b_{2} = \tfrac{2}{3}>0, \qquad
 \theta_{y} \left ( 0, 0 \right ) / \varepsilon = -4 / 3 + \mathcal{O} \left ( \rho + \varepsilon^{2} \right ).
\end{equation*}
By continuity~\(b_{1}, b_{2}\) are bounded below near the origin. Differentiating the expansion,
\begin{equation*}
 \partial_{y}B = y^{2m - 1}\left ( 2mb_{1} + \mathcal{O}( y )\right ) + \rho y\left ( 2b_{2} + \mathcal{O}( y )\right ) + \mathcal{O}( \varepsilon^{2}y ).
\end{equation*}
The last term is negligible since~\(\varepsilon^{2} = o( \rho )\) by~\eqref{eq:p8-small-field}. For~\(t \leq y \leq t + t^{2}\) this is the first
relation in the second line of~\eqref{eq:bridge}. Integrating it from zero we also note
\begin{equation}\label{eq:p8-height-cost}
 B( t, y ) - B( t, 0 ) \asymp y^{2m} + \rho y^{2} .
\end{equation}
Since~$\theta$ is odd in~$y$ and in~$\varepsilon,$ it is~$\varepsilon y$ times a smooth function whose
value at~\(t = y = 0\) is~\(\theta_{y}( 0, 0 ) / \varepsilon.\) Hence
\begin{math} \theta( t, t ) = \varepsilon t( -4 / 3 + \mathcal{O}( t + \rho + \varepsilon^{2} ) ), \end{math} the second relation.

\smallskip\noindent\emph{Step 2.4: unequal heights.}
We prove the third line of~\eqref{eq:bridge}. Put~\begin{math} H \left ( y, z \right ) = \operatorname{Re} \mathcal{L} \left ( t, y, z \right ), \end{math}
so that~\begin{math} H( y, y ) = B( t, y ). \end{math} The one-well terms depend on~$y$ or on~$z$ alone. Therefore~\begin{math} \partial_{1}\partial_{2}H = \partial_{y}\partial_{z}\operatorname{Re}L. \end{math}
Scale the heights by~$t.$ The points~\(( -t, ty' )\) and~\(( t, tz' )\) have distance~\begin{math} t\sqrt{4 + ( y'-z' )^{2}}, \end{math} so~\eqref{eq:p8-action-analytic} gives
\begin{equation*}
 \frac1t\operatorname{Re}L\left ( ( -t, ty' ),( t, tz' )\right )\longrightarrow\sqrt{4 + ( y'-z' )^{2}}\qquad( t\to0 )
\end{equation*}
in~$C^{2}$ near~\begin{math} ( y', z' ) = ( 1, 1 ), \end{math} uniformly in the small parameters. The mixed derivative of the limit
is~\begin{math} -4( 4 + ( y'-z' )^{2} )^{-3 / 2}, \end{math} which equals~$-1 / 2$ at~\(y'=z'.\) Returning to~$y, z$ we find
\begin{math} \partial_{1}\partial_{2}H = t^{-1}( -1 / 2 + o( 1 ) )<0 \end{math} for all heights in~\([t, t + t^{2}].\) For~$y < z,$ integration
over the square~\([y, z]^{2}\) and the symmetry of~$H$ give
\begin{equation*}
  B \left ( t, y \right ) + B \left ( t, z \right ) - 2 H \left ( y, z \right ) =
    \int_{y}^{z}\!\int_{y}^{z} \partial_{1} \partial_{2} H \left ( y_{1}, z_{1} \right ) \, \mathrm{d}
    y_{1}\, \mathrm{d} z_{1} \leq 0 .
\end{equation*}

\smallskip\noindent\emph{Part 3: the perturbation.}

\smallskip\noindent\emph{Step 3.1: definition.}
For a sufficiently small fixed $q > 0$ with~\(q<1 / 10,\) and for \( n \geq n_{0},\ k \geq 1, \) put
\begin{equation*}
  t_{ n } = q^{ n }, \qquad y_{ n k } = t_{ n } + t_{ n }^{ 2 } / k, \qquad r_{ n k } = t_{ n }^{ 2 m + 6 }
    \mathrm{ e }^{ -8 \left ( k + 1 \right )^{ 2 } }, \qquad w_{ n k } = \mathrm{ e }^{ -n^{ 2 } - a_{ k } }, \quad
 a_{ k } = \mathrm{ e }^{ k^{ 2 } }.
\end{equation*}
The index~$n$ selects the horizontal distance~\(2t_{n}.\) We need a sequence of such scales since the best distance
depends on~$\rho, \varepsilon,$ while~$W$ must not. At each scale the heights~$y_{nk}$
decrease to~$t_{n}$ as~$k \to \infty.$ A larger~$k$ means a smaller action but also a much smaller bump. As~$h\to0$
the best~$k$ increases, and this provides a dominant pair for every small~$h.$

Index the four \hypertarget{disc-centres}{disc centers}
\begin{math} Z_{i} = \left ( \pm t_{n}, \pm y_{n k} \right ) \end{math} independently at each \begin{math} n, k, \end{math} so that~$ i $ stands for~\begin{math} n, k \end{math} and two
signs. Write \begin{math} r_i,w_i \end{math} for the corresponding radii and weights and~$D_i=B(Z_i,r_i)$ for the discs. With the radial
probability density~$ \chi $ of~\eqref{eq:flat-discs}, supported in the unit disc, set
$W=\sum_i w_i \chi \left(\left(X-Z_i \right)/r_i \right).$

\smallskip\noindent\emph{Step 3.2: properties.}
For large~$ n_{0} $ all discs lie in~\begin{math} \mathcal D. \end{math} They are disjoint. Indeed, discs at different scales have disjoint
horizontal projections, and consecutive heights at the same scale differ
by~\begin{math} t_n^2/\left(k \left(k+1 \right) \right),\end{math} which is much larger than the radii. For every
integer~\begin{math} j \ge 0, \end{math}
\[
  w_{n k} r_{n k}^{-j}=\exp \big(-n^2+j \left(2 m+6 \right) n \left\lvert \log q
    \right\rvert-\mathrm e^{k^2}+8 j \left(k+1 \right)^2 \big)
\]
is summable in~\begin{math} n, k, \end{math} and this quantity bounds the~$ j $th derivatives of a summand. Thus the series can be differentiated termwise to every order
and~\begin{math} W \in C_{c}^{\infty}. \end{math} Each summand vanishes near the axis~\(y=0,\) so all derivatives of~\(W\) vanish there. The function~$W$ is even in each
coordinate because~\(\chi\) is radial and the four discs with the same~\begin{math} n,k \end{math} have equal radii and weights. Since~$W \ge 0$ and~\begin{math} W = 0 \end{math} on the axis, the action of
every path for~$V_\rho+W$ is at least its action for~\(V_\rho,\) with equality on the axis. The
axis therefore remains the unique minimizer.

We fix the remaining constants. Below we shall ask that~\begin{math} \sigma \end{math} is small, that
the ball~\begin{math} \mathcal D \end{math} is small depending on~$\sigma,$ and that~\(n_0\) is large depending on both. All these
choices, and that of~$ q, $ are independent of \(\rho,\varepsilon\) in the stated range, since the estimates of Parts 1 and 2 are uniform.
In particular one~$W$ serves for all~$\rho,\varepsilon.$

\smallskip\noindent\emph{Step 3.3: the least exponent.}
Now fix~$\rho,\varepsilon.$ Put $B_n=B \left(t_n,t_n \right)$ and \begin{math} d=\varepsilon^2/\rho. \end{math}
Combining the first line of~\eqref{eq:bridge} with~\eqref{eq:p8-height-cost} at~$y = t,$
\begin{equation*}
  c \varepsilon^{2} t - C \left ( \rho t^{2} + t^{2 m} \right ) \leq D - B \left ( t, t \right ) \leq C
    \varepsilon^{2} t - c \left ( \rho t^{2} + t^{2 m} \right ).
\end{equation*}
The gain~$\varepsilon^{2}t$ and the loss~$\rho t^{2}$ balance at~$t \asymp d.$ By~\eqref{eq:p8-small-field}, \begin{math} d \leq C\rho^{m / ( m - 1 )}, \end{math} so
\begin{math} d^{2 m - 2} = \mathcal{O} \left ( \rho^{2 m} \right ). \end{math} Let~$b>0$ be a small fixed number, unrelated to the vector field~$b$ of Step 1.3. If~$\rho$ is small, then~\(bd \leq t_{n_{0}}\) and there
is a grid point~\(q b d < t_{n} \leq b d.\) For it
\begin{equation*}
 \rho t_{n}^{2} \leq \rho bd\,t_{n} = b\varepsilon^{2}t_{n}, \qquad
 t_{n}^{2m} \leq ( bd )^{2m - 1}t_{n} \leq C\rho^{2m}d\,t_{n} = C\rho^{2m - 1}\varepsilon^{2}t_{n},
\end{equation*}
so for small~$b$ and then small~$\rho$ the gain is at least~\begin{math} \frac c2\varepsilon^{2}t_{n} \geq c_{b} \varepsilon^{2} d. \end{math} Thus the
\hypertarget{leastcost}{minimum}~\(B_{*} = \min_{n} B_{n}\) is strictly
less than the one-point decay rate~$D.$ As $B_{n} \to D$ for~$n \to \infty,$ the minimum is attained at finitely
many indices and the other values of~$B_{n}$ stay above~$B_{*}$ by a positive amount. If~\(B_{n} = B_{*},\) then the
upper bound gives~\begin{math} C\varepsilon^{2}t_{n} \geq c_{b}\varepsilon^{2}d \end{math} and~\begin{math} C\varepsilon^{2}t_{n} \geq c\rho t_{n}^{2}, \end{math} hence
\begin{equation}\label{eq:p8-selected-scale}
 t_n\asymp d=\varepsilon^2/\rho\qquad\text{for all minimizing indices~\(n.\)}
\end{equation}

\smallskip\noindent\emph{Part 4: repeated interactions.}
We expand the signed gap of~$P + W$ in powers of~$W.$ Each factor of~$W$ restricts an integration variable to one of the
discs. We call this a visit, allowing successive visits to the same disc. The leading contribution will come from
two visits, one on either side of~$x = 0.$ Write~\(d_{\mathcal{D}} = \inf_{\mathcal{D}} R.\) By~\eqref{eq:p8-state-expansion} and
\eqref{eq:p8-symmetry-states},
\begin{equation}\label{eq:p8-mass-in-ball}
 \lVert \mathbf1_{\mathcal{D}}u\rVert + \lVert\mathbf1_{\mathcal{D}}v\rVert = \mathcal{O}\left ( h^{-1 / 2}\mathrm{e}^{-d_{\mathcal{D}} / h}\right ).
\end{equation}
As~$\mathcal{D}$ shrinks to the origin, \begin{math} d_{\mathcal{D}} \to R( 0 ) = D / 2, \end{math} while~$\gamma$ in~\eqref{eq:p8-parametrix} is fixed. We may therefore take~$\mathcal{D}$
so small that for some fixed~$\nu>0$
\begin{equation}\label{eq:p8-ball-choice}
 4 d_{\mathcal{D}}> D + \nu, \qquad 2 d_{\mathcal{D}} + \gamma > D + \nu .
\end{equation}

\smallskip\noindent\emph{Step 4.1: the expansion.}
We claim that
\begin{equation}\label{eq:multiple}
  \Delta_{h}^{\mathrm{sgn}} = \Delta_{h, 0}^{\mathrm{sgn}} - 2 \operatorname{Re} \sum_{j \geq 0}
    \left ( -1 \right )^{j} \left \langle u, W \left ( K W \right )^{j} v \right \rangle + \mathcal{O} \left (
    \mathrm{e}^{- \left ( D + \nu \right ) / h} \right ).
\end{equation}
The proof reduces the eigenvalue problem to the two-dimensional space~$\operatorname{ran}\mathcal{P},$ replaces the resolvent
by its local approximation~$K,$ and expands in a Neumann series.

\emph{(a) Reduction to a matrix.} Write \(Q = 1 - \mathcal{P}\) and let~$z$ be a real number with~\(|z - E| \leq ch.\) Decompose an
eigenfunction of~$P + W$ with eigenvalue~$z$ as~\(f + f^{\perp},\) \(f \in \operatorname{ran}\mathcal{P},\) \(f^{\perp} \in \operatorname{ran}Q.\) The component of the
eigenvalue equation in~$\operatorname{ran}Q$ gives~\begin{math} f^{\perp}=-( Q( P + W - z )Q )^{-1}QWf. \end{math} The inverse on~$\operatorname{ran}Q$ exists and is~\(\mathcal{O}( h^{-1} ),\)
since~\(QPQ \geq E + 2ch\) there by the gap to the third level and~$W\geq0.$ In particular~$f\neq0,$ since~$f = 0$ would give~\(f^{\perp} = 0.\) The component in~$\operatorname{ran}\mathcal{P}$ then says that~$z$ is an
eigenvalue of the matrix~\(\mathcal{P}( P + M( z ) )\mathcal{P},\) where
\begin{equation*}
 M( z ) = W - W Q \left ( Q \left ( P + W - z \right ) Q \right )^{-1} Q W .
\end{equation*}
Since~$W$ is even under inversion, this matrix is diagonal in the basis~\(f_ \pm = ( u \pm v ) / \sqrt2\) of even and odd states.
The lowest eigenvalue~$z_ \pm$ of~$P + W$ in either parity space satisfies~\(|z_ \pm - E| \leq ch\) by the first estimate in~(b) below. So
\begin{equation}\label{eq:p8-parity-equation}
 z_ \pm = E_ \pm + \langle f_ \pm , M( z_ \pm )f_ \pm \rangle,
\end{equation}
where~$E_ \pm$ are the unperturbed levels, \begin{math} E_{-}-E_{+}=\Delta_{h, 0}^{\mathrm{sgn}}. \end{math}

\emph{(b) The energy in~$M$ can be replaced by~$E.$} We need a first bound on~$z_ \pm .$ As~$W\geq0,$ monotonicity gives~\(z_ \pm  \geq E_ \pm ,\) and the trial states~$f_ \pm$
give~\begin{math} z_ \pm  \leq E_ \pm + \langle f_ \pm , Wf_ \pm \rangle. \end{math} By~\eqref{eq:p8-mass-in-ball},
\begin{equation*}
 |z_ \pm - E| \leq C\left ( \left \lvert \Delta_{h, 0}^{\mathrm{sgn}} \right \rvert + h^{-1} \mathrm{e}^{-2 d_{\mathcal{D}} / h}\right ).
\end{equation*}
The derivative of the inverse in~$M( z )$ with respect to~$z$ is the square of the inverse, of norm~\(\mathcal{O}( h^{-2} ).\)
Moreover~\begin{math} \lVert W\mathcal{P}\rVert = \mathcal{O}( h^{-1 / 2}\mathrm{e}^{-d_{\mathcal{D}} / h} ) \end{math} by~\eqref{eq:p8-mass-in-ball}. Hence replacing~$z_ \pm$ by~$E$
in~$M$ changes~\eqref{eq:p8-parity-equation} by at most
\begin{equation*}
 Ch^{-3}\mathrm{e}^{-2d_{\mathcal{D}} / h}\left ( \left \lvert \Delta_{h, 0}^{\mathrm{sgn}} \right \rvert + h^{-1} \mathrm{e}^{-2 d_{\mathcal{D}} / h}\right )
 =\mathcal{O}( \mathrm{e}^{-( D + \nu ) / h} ).
\end{equation*}
For the first product we used~\begin{math} \Delta_{h, 0}^{\mathrm{sgn}} = \mathcal{O}( \mathrm{e}^{-D / h} ) \end{math} by~\eqref{eq:unperturbed-interaction}, for the second~\(4d_{\mathcal{D}}>D + \nu,\) decreasing~$\nu$
slightly to absorb the powers of~$h.$ Put~\(M = M( E ).\) It is self-adjoint, so subtracting the two equations~\eqref{eq:p8-parity-equation} and expanding~\(f_{\mp} = ( u\mp v ) / \sqrt2\) gives
\begin{equation}\label{eq:p8-gap-matrix}
 \Delta_{h}^{\mathrm{sgn}} = \Delta_{h, 0}^{\mathrm{sgn}}
 +\langle f_{-}, Mf_{-}\rangle - \langle f_{+}, Mf_{+}\rangle + \mathcal{O}( \mathrm{e}^{-( D + \nu ) / h} )
 =\Delta_{h, 0}^{\mathrm{sgn}} - 2\operatorname{Re}\langle u, Mv\rangle + \mathcal{O}( \mathrm{e}^{-( D + \nu ) / h} ).
\end{equation}

\emph{(c) Localization to~$\mathcal{D}.$} Fix~$f \in \operatorname{ran}\mathcal{P}$ and let~\begin{math} f^{\perp}=-( Q( P + W - E )Q )^{-1}QWf, \end{math} so~\(Mf = W( f + f^{\perp} )\) by the definition of~$M.$
The equation for~$f^{\perp}$ reads~\begin{math} Q( P - E )f^{\perp}=-QW( f + f^{\perp} ). \end{math} In terms of the \hyperlink{reduced-resolvent}{reduced resolvent} this is~\begin{math} f^{\perp}=-GW( f + f^{\perp} ). \end{math} We would like to solve for~\(f + f^{\perp}\)
by a Neumann series, but the global bound~\begin{math} \left \lVert G \right \rVert = \mathcal{O} \left ( h^{-1} \right ) \end{math} does not
make~$GW$ small. The remedy is that~$W$ is supported in~$\mathcal{D}.$ Put
\begin{math} G_{\mathcal{D}} = \mathbf{1}_{\mathcal{D}} G \mathbf{1}_{\mathcal{D}} \end{math} and
\begin{math} F_{f} = \mathbf{1}_{\mathcal{D}} \left ( f + f^{\perp} \right ). \end{math} Then~\begin{math} W( f + f^{\perp} ) = WF_{f} \end{math} and
\begin{equation*}
  F_{f} = \mathbf{ 1 }_{ \mathcal{ D } } f - G_{ \mathcal{ D } } W F_{f}, \qquad \left \lVert G_{ \mathcal{ D } } W
    \right \rVert \leq \left ( C_{ \sigma } + \mathcal{ O } \left ( \mathrm{ e }^{ -\gamma / h } \right ) \right )
    \left \lVert W \right\rVert_{ \infty }.
\end{equation*}
Here we used~\eqref{eq:p8-parametrix} and Schur's test, which bounds~$\left \lVert K \right \rVert$ by the geometric mean of the two
integral bounds in~\eqref{eq:bridge-kernel}. As~\begin{math} \lVert W\rVert_{\infty} \leq \mathrm{e}^{-n_{0}^{2}}\lVert\chi\rVert_{\infty}, \end{math} taking~$n_{0}$ large
gives~\begin{math} \max \left ( \left \lVert G_{\mathcal{D}} W \right \rVert, \left \lVert K W \right \rVert
\right ) < 1 / 2, \end{math} uniformly for small~$h.$ Hence~\begin{math} F_{f} = ( 1 + G_{\mathcal{D}}W )^{-1}\mathbf1_{\mathcal{D}}f \end{math} and
\begin{equation}\label{eq:p8-localized-matrix}
 \langle u, Mv\rangle = \langle\mathbf1_{\mathcal{D}}u, W( 1 + G_{\mathcal{D}}W )^{-1}\mathbf1_{\mathcal{D}}v\rangle .
\end{equation}

\emph{(d) Replacement of~$G_{\mathcal{D}}$ by~$K.$} Both inverses in the identity
\begin{equation*}
  \left ( 1 + G_{ \mathcal{ D } } W \right )^{ -1 } - \left ( 1 + K W \right )^{ -1 } = \left ( 1 +
    G_{ \mathcal{ D } } W \right )^{ -1 } \left ( K - G_{ \mathcal{ D } } \right ) W \left ( 1 + K W \right )^{ -1 }
\end{equation*}
have norm at most two, so the right side is~\(\mathcal{O} \left ( \mathrm{e}^{-\gamma / h} \right )\) in norm
by~\eqref{eq:p8-parametrix}. By~\eqref{eq:p8-mass-in-ball} the error in~\eqref{eq:p8-localized-matrix} is
\begin{math} \mathcal{O} \left ( h^{-1} \mathrm{e}^{- \left ( 2 d_{\mathcal{D}} + \gamma \right ) / h} \right ) = \mathcal{O}( \mathrm{e}^{-( D + \nu ) / h} ), \end{math} by the second
choice in~\eqref{eq:p8-ball-choice}. Inserting this in~\eqref{eq:p8-gap-matrix} and expanding~\(\left ( 1 + K W \right )^{-1}\) in its
Neumann series proves~\eqref{eq:multiple}.

\smallskip\noindent\emph{Step 4.2: chains of discs.}
The term with index~$j$ in~\eqref{eq:multiple} is an integral over~$j + 1$ variables, each in one of
the \hyperlink{disc-centres}{discs}. We split it into chains~\(i_{0}, \ldots, i_{j}\) of visited discs. The chain contributes
\begin{equation}\label{eq:p8-chain}
 \int_{D_{i_{0}}}\!\!\cdots\int_{D_{i_{j}}}\overline{u( X_{0} )}\,W( X_{0} )K( X_{0}, X_{1} )W( X_{1} )\cdots K( X_{j - 1}, X_{j} )W( X_{j} )\,v( X_{j} )\,\mathrm{d}X_{0}\cdots\mathrm{d}X_{j} .
\end{equation}
Consider a step~$a \to b$ between consecutive discs. Write~\begin{math} Z_{b} - Z_{a} = ( \Delta x, \Delta y ) \end{math} and~\begin{math} \ell=|Z_{b} - Z_{a}|. \end{math}
Let~\(\operatorname{dist}( D_{a}, D_{b} )\) be the distance of the two discs and~\begin{math} p = \left ( 1 - \sigma \right ) \operatorname{dist}( D_{a}, D_{b} ), \end{math}
with~\(\ell = p = 0\) for~$a = b.$ The first bound in~\eqref{eq:bridge-kernel} gives
\begin{equation*}
  \sup_{X \in D_{a}} \int_{D_{b}} \left \lvert K \left ( X, Y \right ) \right \rvert \,\mathrm{d} Y \leq 
    C_{\sigma} \mathrm{e}^{-p / h},
\end{equation*}
and the same bound on integrating in~$X$ first. Since~$W \leq Cw_{i}$ on~$D_{i},$ each integration costs at most~$C w_{i}$
apart from the exponential, even when~$a = b.$ We choose~$n_{0}$ so
that~\begin{math} \sum_{i} C w_{i} < 1 / 2. \end{math}

The first factor~$ |u| $ in~\eqref{eq:p8-chain} is at most~\begin{math} Ch^{-1 / 2}\mathrm {e}^{-R( X_{0} ) / h} \end{math} with~$X_{0} \in D_{i_{0}}.$ The last factor~$|v|$ is at
most~\begin{math} Ch^{-1/2}\mathrm e^{-R(-X_j)/h} \end{math} with~\begin{math} X_j \in D_{i_j}. \end{math} As~\begin{math} |\nabla R|\leq2 \end{math} in~\begin{math} \mathcal {D}, \end{math} replacing the points by the centers costs at most~\begin{math} 2r_{i_0}+2r_{i_j} \end{math} in the exponent. So the chain is bounded by
\begin{equation}\label{eq:p8-chain-bound}
 Ch^{-1}\prod_{\lambda=0}^j(Cw_{i_\lambda})\exp\left(-\frac1h\Big[R(Z_{i_0})+\sum p+R(-Z_{i_j}) - 2r_{i_0} - 2r_{i_j}\Big]\right),
\end{equation}
where~$ \sum p $ runs over the~$ j $ steps. We have to bound the bracket from below.

\smallskip\noindent\emph{Step 4.3: the cost of a single step.}
Near the origin~\(\nabla R\) is close to~$(1,0),$ so~\(R\) increases by about~\(\Delta x\) along a step. A step is
cheap if~\begin{math} p \end{math} is close to this increase. Call the step distinguished if for
some~\begin{math} \sigma_{0} \in \{-1,1\} \end{math} it has the form
\begin{displaymath}
 (-t_n,\sigma_0 y_{nk})\longrightarrow(t_n,\sigma_0 y_{nl}),
\end{displaymath}
that is, if it crosses from left to right at one scale without changing the sign of the height. For small fixed~$\sigma$ and sufficiently large~$n_{0}$ we claim
\begin{equation}\label{eq:p8-step-cost}
 p-\Delta x\geq
 \begin{cases}
 -2\sigma\ell & \text{on distinguished steps},\\
 c_1\ell & \text{on all other steps}
 \end{cases}
\end{equation}
with~\(c_{1}>0\) independent of~$\sigma.$

First we compare~$p$ and~$\ell.$ The distance of~\(Z_{( n, k )}\) to any other center is at least~\(ct_{n}^{2} / k^{2}:\) the nearest ones are the neighboring heights
at the same scale, and centers at other scales are at distance at least~\(( 1 - q )t_{n}.\) The
radius~\begin{math} r_{nk} = t_{n}^{2m + 6}\mathrm{e}^{-8( k + 1 )^{2}} \end{math} is much smaller. For large~$n_{0}$ therefore
\begin{equation}\label{eq:p8-radius}
 r_a,r_b\leq\sigma\ell/2\qquad\text{for every step with }a\neq b .
\end{equation}
Hence~\begin{math} \operatorname{dist}( D_{a}, D_{b} ) \geq \ell - r_{a} - r_{b} \geq ( 1 - \sigma )\ell \end{math} and~\(p \geq ( 1 - \sigma )^{2}\ell.\) Since~$\Delta x \leq \ell$ and~\begin{math} ( 1 - \sigma )^{2}\geq1 - 2\sigma, \end{math} this gives
the first bound in~\eqref{eq:p8-step-cost}.

For the second bound consider a step that is not distinguished. If~$\Delta x\leq0,$ including a repeated
visit to the same disc, then~\begin{math} p - \Delta x \geq ( 1 - \sigma )^{2}\ell. \end{math} Let~$\Delta x>0.$ If the scales differ, let~$t>t'$ be the two horizontal coordinates in modulus,
so~$t' \leq qt.$ Then
\begin{equation*}
 \Delta x \leq t + t' \leq ( 1 + q )t, \qquad |\Delta y| \geq t - ( t'+t'^{2} ) \geq ( 1 - 2q )t,
\end{equation*}
and~\(|\Delta y| \geq \Delta x / 2\) as~\(q<1 / 10.\) If the scales are equal, then~\(\Delta x = 2t_{n},\) and
the two heights must have opposite signs, since otherwise the step would be distinguished. So~\(|\Delta y|\geq2t_{n} = \Delta x.\)
In either case~\(\ell^{2} \geq \frac{5}{4}\Delta x^{2},\) that is~\(\Delta x \leq 2\ell / \sqrt5,\) and
\begin{math} p - \Delta x \geq ( ( 1 - \sigma )^{2} - 2 / \sqrt5 )\ell. \end{math} As~\(2 / \sqrt5<0.9,\) this proves~\eqref{eq:p8-step-cost} for small~$\sigma.$

\smallskip\noindent\emph{Step 4.4: chains without or with several distinguished steps.}
Let~$L_{1}$ and~$L_{0}$ be the sums of~$\ell$ over distinguished
and remaining steps, respectively. Suppose first that there are~\(N_{\mathrm{d}}\geq2\)
distinguished steps, at scales~\(n_{1}, \ldots, n_{N_{\mathrm{d}}}\) in this order. Each has length
at most~\(3t_{n_{i}}.\) After the $i$th one the path is at horizontal coordinate~\(t_{n_{i}},\) and it must return
to~\(-t_{n_{i + 1}}\) before the next one starts. It does so by steps that are not distinguished. Thus
\begin{equation*}
 L_{ 0 } \geq \sum_{ i = 1 }^{ N_{\mathrm{d}} - 1 }( t_{ n_{ i } } + t_{ n_{ i + 1 } } )
 \geq \sum_{ i = 1 }^{ N_{\mathrm{d}} } t_{ n_{ i } } \geq L_{ 1 } / 3 .
\end{equation*}
This also holds without distinguished steps, when~\(L_{1} = 0.\) So for~\(N_{\mathrm{d}}\ne1,\) summing~\eqref{eq:p8-step-cost} and using~\(L_{1}\leq3L_{0},\) \begin{math} \sum\ell = L_{0} + L_{1}\leq4L_{0}, \end{math}
\begin{equation}\label{eq:p8-sum-steps}
 \sum( p - \Delta x ) \geq c_{ 1 } L_{ 0 } - 2\sigma L_{ 1 }
 \geq ( c_{1} - 6\sigma )L_{0} \geq c_{ 2 }\sum\ell, \qquad c_{ 2 } = ( c_{ 1 } - 6\sigma ) / 4>0 .
\end{equation}
We fix~$\sigma$ so small that~\(2\sigma \leq c_{2} / 4.\) Next we make~$\mathcal{D}$ so small that
\begin{math} \sup_{\mathcal{D}} \left \lvert \nabla R - \left ( 1, 0 \right ) \right \rvert < c_{2} / 2. \end{math} This is possible uniformly for small~$\rho, \varepsilon,$ because~\(\nabla R( 0 ) \to ( 1, 0 ).\) The
mean value theorem gives on each step~$a \to b$
\begin{equation}\label{eq:p8-mean-value}
 R \left ( Z_{b} \right ) - R \left ( Z_{a} \right ) \leq \Delta x + c_{2} \ell / 2, \qquad
 R( -Z_{a} ) - R( -Z_{b} ) \leq \Delta x + c_{2}\ell / 2 .
\end{equation}
Summing the first inequality over the chain and inserting~\eqref{eq:p8-sum-steps}, then adding~\(R( -Z_{i_{j}} ),\) we get
\begin{equation*}
  R \left ( Z_{i_{0}} \right ) + \sum p + R \left ( -Z_{i_{j}} \right ) \geq R \left ( Z_{i_{j}} \right ) +
    R \left ( -Z_{i_{j}} \right ) + \left ( c_{2} / 2 \right ) \sum \ell.
\end{equation*}
The first two terms on the right sum to at least $D$ by~\eqref{eq:p8-sum-of-rates}. It remains to absorb the two radii in~\eqref{eq:p8-chain-bound}.

If some step changes \hyperlink{disc-centres}{discs}, the first such step starts at~\(D_{i_{0}}\) and the last one ends at~\(D_{i_{j}}.\) By~\eqref{eq:p8-radius} the
sum~\begin{math} 2r_{i_{0}} + 2r_{i_{j}} \end{math} is at most~\begin{math} 2\sigma\sum\ell \leq ( c_{2} / 4 )\sum\ell, \end{math} even if the two steps coincide.

If all visits are to a single disc~$D_{i},$ then~$\sum\ell = 0$ and we need a lower bound for~\begin{math} \Phi( Z_{i} ) = R( Z_{i} ) + R( -Z_{i} ) \end{math} that is slightly better than~$D.$ We claim
\begin{equation}\label{eq:p8-single-disc}
 \Phi( Z_{i} ) - D \geq c\left ( \rho y^{2} + y^{2m}\right ), \qquad Z_{i} = ( \pm t_{n}, \pm y ).
\end{equation}
At zero field~\(\Phi = d_{-}+d_{+}\) and~$D = S.$ Join the two minimizing half-arcs at the point~$Z_{i}$ at time zero and let~\(( x( s ), Y( s ) )\) be the resulting path. By the
completion of squares~\eqref{eq:completion-of-squares} for~\begin{math} c=2, \end{math} where~\begin{math} \partial_{y}P=-2xy, \end{math} its excess of action is
\begin{equation*}
 \mathcal{E}=d_{-}+d_{+}-S \geq \tfrac{1}{2}\int_{\mathbb{R}}\left(|\dot{Y}+2xY|^{2}+|Y|^{2m}+\rho Y^{2}\right)\mathrm{d}s .
\end{equation*}
As~\begin{math} x \end{math} is bounded, variation of constants expresses~\begin{math} Y( 0 ) \end{math} by~\begin{math} Y\lparen s\rparen \end{math} and the integral of~\begin{math} \dot{Y}+2xY \end{math} between~\begin{math} 0 \end{math} and\nobreakspace \ensuremath{s.} Averaging over~\ensuremath{|s|\leq1} we obtain
\begin{equation*}
 \vert Y\lparen 0 \rparen \vert \leq C\mleft ( \lVert Y\rVert_{L^{2m}\lparen -1, 1 \rparen } + \lVert\dot{Y} + 2xY\rVert_{L^{2}\lparen -1, 1 \rparen }\mright ),
\end{equation*}
and the same with~\ensuremath{L^2} in place of\nobreakspace \ensuremath{L^{2m}.} Raise the first inequality to the power\nobreakspace \ensuremath{2m} and use that\nobreakspace \ensuremath{\mathcal E} is bounded,
so\nobreakspace \ensuremath{\mathcal {E}^{m} \leq C\mathcal {E}.} This gives\nobreakspace \ensuremath{y^{2m} \leq C\mathcal {E}.} Squaring the second inequality gives\nobreakspace \ensuremath{\rho y^{2} \leq C\mathcal{E}.}
So~\eqref{eq:p8-single-disc} holds at zero field. The field changes\nobreakspace \ensuremath{\Phi-D} by\nobreakspace \ensuremath{\varepsilon^2} times a smooth function that is even under inversion and
vanishes at the origin, hence by\nobreakspace \ensuremath{\mathcal {O}\lparen \varepsilon^{2}\vert Z_{i}\vert ^{2} \rparen = \mathcal {O}\lparen \varepsilon^{2}y^{2} \rparen = o\lparen \rho y^{2} \rparen .} This proves~\eqref{eq:p8-single-disc}. The radius\nobreakspace \begin{math} r_{ i } \leq t_{ n }^{ 2m+6 } \end{math} is
negligible compared with\nobreakspace \ensuremath{y^{2m} \geq t_{n}^{2m}.}

In all cases of this step the bracket in~\eqref{eq:p8-chain-bound} is at least\nobreakspace \ensuremath{D.} For fixed~\ensuremath{j} the sum of the products of weights over all chains is at most
\begin{math} \left ( \sum_{i} C w_{i} \right )^{j + 1} \leq 2^{-j - 1}, \end{math} even if some visits coincide. Summing over\nobreakspace \begin{math} j, \end{math} all chains with\nobreakspace \ensuremath{N_{\mathrm{d}}\neq1} together contribute
\begin{equation}\label{eq:p8-other-chains}
 \mathcal{O} \left ( h^{-1} \mathrm{e}^{-D / h} \right ).
\end{equation}

\smallskip\noindent\emph{Step 4.5: chains with one distinguished step.}
Let the distinguished step be\nobreakspace \begin{math}i_{\tau} \to i_{\tau + 1}\end{math} and write\nobreakspace \begin{math} p_{\lambda}, \ell_{\lambda} \end{math} for the step\nobreakspace \begin{math} i_{ \lambda } \rightarrow i_{\lambda + 1}. \end{math} We keep the exact kernel on
the distinguished step and telescope separately on either side. By~\eqref{eq:p8-step-cost} and~\eqref{eq:p8-mean-value} every other step \begin{math} a \to b \end{math} satisfies
\begin{equation*}
  p \geq \max \mleft\{R ( Z_{b} )-R ( Z_{a} ),R (-Z_{a} )-R
    (-Z_{b} ) \mright\}+c \ell,\qquad c=c_{1} - c_{2}/2>0.
\end{equation*}
Summing the first difference over the steps before the distinguished one and the second over the steps after it gives
\begin{equation*}
  \begin{aligned}
    R (Z_{i_{0}}) + \sum_{\lambda < \tau} p_{\lambda} & \geq R (Z_{i_{\tau}}) + c \sum_{\lambda <
      \tau} \ell_{\lambda}, \\
    R (-Z_{i_{j}}) + \sum_{\tau < \lambda < j} p_{\lambda} & \geq R (-Z_{i_{\tau + 1}}) + c
      \sum_{\tau < \lambda < j} \ell_{\lambda}.
  \end{aligned}
\end{equation*}
The two remaining endpoints~\begin{math} Z_{i_\tau}=(-t_n,\sigma_{0}y_{nk}) \end{math} and\nobreakspace \begin{math}Z_{i_{\tau+1}}=(t_n,\sigma_{0}y_{nl})\end{math} are joined by the
kernel of the distinguished step. Its exponent\nobreakspace \begin{math}\operatorname{Re}L\end{math} and the two rates on the right add up to\nobreakspace \begin{math} \operatorname{Re}\mathcal L(t_n,y_{nk},y_{nl}),\end{math} for both signs~\begin{math} \sigma_{0}. \end{math}

Consider the radii. If\nobreakspace \begin{math} i_0 \ne i_\tau,\end{math} the first change of disc on the left has length~\begin{math}\ell\end{math}
with\nobreakspace $2r_{i_{0}} \le \sigma\ell \le c\ell/2$ by~\eqref{eq:p8-radius}. If\nobreakspace \begin{math} i_0=i_\tau, \end{math} the outer radius is already that of the
distinguished endpoint. On the right use the last change of disc and\nobreakspace $ i_j $ in the same way. Thus we keep\nobreakspace \begin{math}(c/2)\sum_{\mathrm{other}}\ell,\end{math} the sum over all steps
except the distinguished one, and lose at most\nobreakspace $C(r_{nk}+r_{nl}),$ regardless of returns. Here we also used that\nobreakspace \begin{math}L\end{math} has bounded first derivatives.

\emph{Small scales, \begin{math}t_n\leq2h.\end{math}} Then the pointwise kernel bound is not available, but the distinguished step has length at most~\(3t_{n}\leq6h.\) We use~\eqref{eq:p8-step-cost} for all steps.
As in Step 4.4, with~\(L_{1}\leq6h,\) the bracket in~\eqref{eq:p8-chain-bound} is at least~\(D - Ch.\) The factor~$\mathrm{e}^{C}$ is harmless and
the bound~\eqref{eq:p8-other-chains} still applies to the sum of these chains.

\emph{Scales~\(t_{n}>2h.\)} Now two points of the discs at the distinguished step have distance at least~\(t_{n}>h\) and we may use the second bound
in~\eqref{eq:bridge-kernel}. Put
\begin{equation*}
  b_{n k} = B \left ( t_{n}, y_{n k} \right ), \qquad \beta_{n} = t_{n}^{2} \partial_{y} B \left (
    t_{n}, t_{n} \right ) \asymp \rho t_{n}^{3} + t_{n}^{2 m + 1}.
\end{equation*}
By the third line of~\eqref{eq:bridge} the exponent, in addition to
\(( c / 2 ) \sum_{\mathrm{other}} \ell,\) is at least
\begin{equation}\label{eq:paired-cost}
  \tfrac{1}{2} \left ( b_{n k} + b_{n l} \right ) - C \left ( r_{n k} + r_{n l} \right ) \geq B_{n} + c
    \beta_{n} \left ( 1 / k + 1 / l \right ).
\end{equation}
For the inequality integrate~\begin{math} \partial_{y}B \asymp \rho t_{n} + t_{n}^{2m - 1} \end{math} from~$t_{n}$ to~\begin{math} y_{nk} = t_{n} + t_{n}^{2} / k. \end{math} This gives~\begin{math} b_{nk} \geq B_{n} + 2c\beta_{n} / k. \end{math}
The radius~\begin{math} r_{nk} = t_{n}^{2m + 6}\mathrm{e}^{-8( k + 1 )^{2}} \end{math} is much smaller than~\(\beta_{n} / k\) for large~$n_{0}.$

We now sum these chains for a fixed pair of discs at the distinguished step, at heights~\(y_{n k}, y_{n l}.\) Keep the two
variables of the distinguished step fixed and integrate the others from both ends towards them,
using the two integral bounds of Step 4.2. For the last two integrations use the pointwise kernel
bound~\(C h^{-2}\) times its exponential and~\begin{math} \int_{D_{i}} W = w_{i} r_{i}^{2}. \end{math} Including the
factor~\(C h^{-1}\) from the states we obtain, after summing over all other visits, the bound
\begin{equation}\label{eq:p8-pair-bound}
  C h^{-3} w_{n k} r_{n k}^{2} w_{n l} r_{n l}^{2} \exp\! \left ( -\frac{b_{n k} + b_{n l} - C \left (
    r_{n k} + r_{n l} \right )}{2 h} \right ) \sum_{j \geq 1} j \Big( \sum_{i} C w_{i} \Big )^{j - 1}.
\end{equation}
Indeed the distinguished step has~$j$ possible positions, leaving $j - 1$ visits to sum
independently. With~\(\sum_{i} Cw_{i}\leq1 / 2\) the last sum is at most~\begin{math} ( 1 - 1 / 2 )^{-2} = 4. \end{math}
Before summing over the discs we may also keep the
factor~\begin{math} \exp \left ( -( c / 2 ) \sum_{\mathrm{other}} \ell / h \right ) \end{math} in each summand.

\smallskip\noindent\emph{Part 5: the leading pair of discs.}
Write \(\eta = 1 / h,\) $J = \sqrt{\log H}$ and let \(H / 2 \leq \eta \leq 3 H,\) where~$H \to \infty.$ By~\eqref{eq:p8-pair-bound} a pair of discs
at equal height~$y_{nk}$ contributes, up to powers of~$\eta,$ the factor
\begin{math} w_{nk}^{2} r_{nk}^{4}\mathrm{e}^{-\eta b_{nk}}, \end{math} with negative logarithm
\begin{equation*}
 \eta b_{nk} + 2a_{k} + 2n^{2} + 4\log( 1 / r_{nk} ).
\end{equation*}
At fixed~$n$, increasing~$k$ eventually lowers the action~$b_{nk}$ but makes the bumps
smaller. As~$h$ decreases, the saving in action carries more weight. We show that except on a short interval of~$\eta$ a single
index~\(( n_{*}, k )\) dominates all others by more than any power of~$H.$

\smallskip\noindent\emph{Step 5.1: the scale~$n_{*}.$}
Recall~\begin{math} B_{n} = B \left ( t_{n}, t_{n} \right ) \end{math} and its
\hyperlink{leastcost}{minimum}~\(B_{*}<D.\) Let~$\mathcal{N}$ be the finite set of indices with~\(B_{n} = B_{*}\) and let~$n_{*}$ be its largest element. Since~\begin{math} \beta_{n} \asymp \rho t_{n}^{3} + t_{n}^{2m + 1} \end{math} with constants
independent of~$q,$ we have~\begin{math} \beta_{n + 1} \leq Cq^{3}\beta_{n}. \end{math} We take $q$ so small that \begin{math} \beta_{n + 1} \leq \beta_{n} / 10. \end{math} Then~$n_{*}$ has the
smallest~$\beta_{n}$ in~$\mathcal{N}.$

For~$n \in \mathcal{N}$ the number~\begin{math} b_{nk} = B( t_{n}, t_{n} + t_{n}^{2} / k ) \end{math} is a smooth function of~$1 / k$ with
value~$B_{*}$ and derivative~$\beta_{n}$ at~\(1 / k = 0.\) It decreases in~$k$ because~\(\partial_{y}B>0,\) and as~$k \to \infty$
\begin{equation}\label{eq:p8-b-expansion}
  b_{n k} = B_{*} + \beta_{n} / k + \mathcal{O}_{n} \left ( k^{-2} \right ), \qquad b_{n k} - b_{n, k + 1} \sim 
    \beta_{n} / k^{2} .
\end{equation}

\smallskip\noindent\emph{Step 5.2: the best index~$k.$}
We leave out the radius term, which grows only quadratically in~$k,$ and put for~$n \in \mathcal{N}$
\begin{equation*}
 A_{nk}( \eta ) = a_{k} + \tfrac{1}{2}\eta( b_{nk} - B_{*} ).
\end{equation*}
Let~$C$ be a constant for which~\eqref{eq:paired-cost} and~\eqref{eq:p8-pair-bound} hold. We claim that for every fixed~\(C_{2} \in [0, C]\)
\begin{equation}\label{eq:p8-min-over-k}
 \min_{k}\left ( A_{nk}( \eta ) - C_{2}\eta r_{nk}\right ) = \left ( 1 + o \left ( 1 \right ) \right ) \frac{\eta \beta_{n}}{ 2 J},
\end{equation}
and that every minimizing~$k$ satisfies~$k \sim J.$

For the upper bound take~\(k = \left \lfloor J \right \rfloor - 1.\) Then~\begin{math} k^{2} \leq ( J - 1 )^{2}, \end{math} so
\begin{math} a_{k} = \mathrm{e}^{k^{2}} \leq H \mathrm{e}^{1 - 2 J} = o \left ( H / J \right ), \end{math} while~\begin{math} \frac{1}{2}\eta( b_{nk} - B_{*} ) \sim \eta\beta_{n} / ( 2J ) \end{math} by~\eqref{eq:p8-b-expansion}.

For the lower bound we distinguish three ranges of~$k.$ By~\eqref{eq:paired-cost} with~$l = k,$ the function minimized is at least~\begin{math} a_{k} + c\eta\beta_{n} / k. \end{math}
For~$k$ in a bounded set this is of order~$H,$ much more than the upper bound, so a minimizing~$k$ tends to infinity. Fix~$\delta > 0.$ For~\(k \geq \left ( 1 + \delta \right ) J\) we have
\begin{math} a_{k} \geq H^{\left ( 1 + \delta \right )^{2}}, \end{math} which is again too large. For large~\(k \leq ( 1 - \delta )J\) the second
term is~\begin{math} ( 1 + o( 1 ) )\eta\beta_{n} / ( 2k ), \end{math} since~\begin{math} r_{nk} = o( 1 / k ), \end{math} and this exceeds the upper bound by the factor~\(( 1 - \delta )^{-1}.\) Hence a minimizing~$k$ lies between~\(( 1 - \delta )J\)
and~\(( 1 + \delta )J\) for large~$H.$ There the second term is at least~\begin{math} ( 1 + o( 1 ) )\eta\beta_{n} / ( 2( 1 + \delta )J ). \end{math} As~$\delta$ is arbitrary, both claims follow.

\smallskip\noindent\emph{Step 5.3: discarding other scales and large~$k.$}
Rewrite the bound~\eqref{eq:p8-pair-bound} for~$n \in \mathcal{N}$ with~\(A_{nk},\)
\begin{equation}\label{eq:p8-pair-bound-a}
 C\eta^{3}\mathrm{e}^{-2n^{2} - \eta B_{*}}\prod_{i \in \{k, l\}}r_{ni}^{2}\exp\left ( -A_{ni}( \eta ) + C\eta r_{ni}\right ).
\end{equation}
The pair~$k = l$ that minimizes~\(A_{n_{*}k}\) has size~\begin{math} \exp( -\eta B_{*}-( 1 + o( 1 ) )\eta\beta_{n_{*}} / J ) \end{math} by~\eqref{eq:p8-min-over-k} with~\(C_{2} = 0.\) The powers of~$\eta$ and of~\(r_{n_{*}k}\) are
powers of~$H$ and do not matter here. We compare the other contributions with it.

(i) Chains with~\(N_{\mathrm{d}}\neq1\) and the scales~\(t_{n}\leq2h\) contribute~\(\mathcal{O}( h^{-1}\mathrm{e}^{-\eta D} )\) by~\eqref{eq:p8-other-chains}, and the unperturbed gap
is~\(\mathcal{O}( \mathrm{e}^{-\eta D} )\) by~\eqref{eq:unperturbed-interaction}. As~\(D>B_{*},\) they are smaller by a factor~\(\mathrm{e}^{-cH}.\) So is the error in~\eqref{eq:multiple}.

(ii) For~$n\notin\mathcal{N}$ we have~\(B_{n} \geq B_{*}+c\) with~$c>0$ depending on~$\rho, \varepsilon.$ By~\eqref{eq:paired-cost} and the summability of the
weights these scales are also smaller by~\(\mathrm{e}^{-cH}.\)

(iii) For~$n \in \mathcal{N},$ \(n \neq n_{*},\) we have~\begin{math} \beta_{n}\geq10\beta_{n_{*}}. \end{math} By~\eqref{eq:p8-min-over-k} each of the~\(\mathcal{O}( J^{2} )\) pairs with~\(k, l\leq2J\) is smaller by a factor~\(\mathrm{e}^{-cH / J}.\)

(iv) For~$n \in \mathcal{N}$ and~$k>2J$ we have~\(a_{k} \geq H^{4},\) so the sum of the weights with~$k>2J$ is~\begin{math} \mathcal{O} \left ( \mathrm{e}^{-H^{3}} \right ). \end{math} This beats~\(\mathrm{e}^{CH / J}.\)

It remains to compare the pairs with~\(k, l\leq2J\) at the scale~$n_{*}.$ We suppress $n_{*}$ in
\begin{math} b_{k}, y_{k}, r_{k}, w_{k}, A_{k} \end{math} and put \(t = t_{n_{*}}.\)

\smallskip\noindent\emph{Step 5.4: switches between indices.}
Each~$A_{k}$ is an affine function of~$\eta.$ As~$k$ increases, its slope~\(( b_{k} - B_{*} ) / 2\) decreases and its value at~$\eta = 0$ increases. The equality~\begin{math} A_{k} \left ( \eta \right ) = A_{k + 1} \left ( \eta \right ) \end{math} holds at
\begin{equation*}
  T_{k} = \frac{2 \left ( a_{k + 1} - a_{k} \right )}{b_{k} - b_{k + 1}} \sim 2 k^{2} a_{k + 1}/
    \beta_{n_{*}},
\end{equation*}
and
\begin{equation}\label{eq:p8-difference}
 A_{l}( \eta ) - A_{l + 1}( \eta ) = \tfrac{1}{2}( b_{l} - b_{l + 1} )( \eta - T_{l} ).
\end{equation}
Since~\begin{math} a_{k + 2} / a_{k + 1} = \mathrm{e}^{2k + 3}, \end{math} we have~\begin{math} T_{k + 1} / T_{k} \to \infty, \end{math} so the sequence~$T_{k}$ is increasing for~\(k \geq k_{0}.\) If~$k$ is large and~\(T_{k - 1} \leq \eta \leq T_{k},\) then
by~\eqref{eq:p8-difference} the numbers~\(A_{l}( \eta )\) decrease for~\(k_{0} \leq l \leq k\) and increase for~$l \geq k.$ The finitely many
indices~\(l<k_{0}\) have~\(A_{l}( \eta ) \geq c\eta,\) which is larger than the minimum. So~\begin{math} A_{k} \left ( \eta \right ) = \min_{l} A_{l} \left ( \eta \right ). \end{math}

For large~$H$ at most one~$T_{j}$ belongs to~\(\left [ H / 2, 3 H \right ].\) If there is one, omit from~\([H, 2H]\) the points with
\begin{math} \left \lvert \eta - T_{j} \right \rvert \leq 2 \sqrt{H}. \end{math} We call the remaining~\(\eta \in \left [ H, 2 H \right ]\) retained. They form at most two
intervals, and on each of them the minimizing index~$k$ is constant. For every real~$\eta'$ within distance~$\sqrt{H}$ of a retained point, \(|\eta'-T_{l}| \geq \sqrt{H}\) for all~$l.$ So the minimizing index is still the same at~$\eta',$ and by~\eqref{eq:p8-difference}
and~\eqref{eq:p8-b-expansion}
\begin{equation}\label{eq:p8-separation}
  \left \lvert A_{l} \left ( \eta' \right ) - A_{l + 1} \left ( \eta' \right ) \right \rvert \geq c \sqrt{H} / J^{2},
    \qquad 0.9 J \leq l \leq 2 J.
\end{equation}

\smallskip\noindent\emph{Step 5.5: one pair dominates.}
Let~\(\eta\) be within~$\sqrt {H}$ of a retained point, let~\begin{math} k \end{math} be the minimizing index, \(k \sim J,\) and put
\begin{equation}\label{eq:p8-pk}
 P_k \left ( \eta \right ) = \eta^{5 / 2} w_k^2 r_k^4 \mathrm{e}^{-\eta b_k}.
\end{equation}
This will be the size of the leading term. We first show that pairs of endpoints~\begin{math} ( k', l ) \neq ( k, k ) \end{math} contribute~\(\mathcal{O}( H^{-N} )P_{k}\) for every~$N.$ In~\eqref{eq:p8-pair-bound-a} each endpoint~$l$ contributes the factor~\begin{math} \exp( -A_{l} + C\eta r_{l} ) \end{math} apart from its area, and we
compare it with~\(\mathrm{e}^{-A_{k}}.\)

For~\(0.9 J \leq l \leq 2 J\) we have \begin{math} r_{l} \leq \mathrm{e}^{-8( 0.9J )^{2}} \leq H^{-6}, \end{math} so~\begin{math} \eta r_{l} = \mathcal{O}( H^{-5} ). \end{math} If~$l \neq k,$ then the differences in~\eqref{eq:p8-separation} between~$k$
and~$l$ all have the sign that makes~$A_{l}$ larger, so~\begin{math} A_{l} - A_{k} \geq c\sqrt{H} / J^{2}. \end{math} For~\begin{math} l < 0.9 J \end{math} the proof of~\begin{math}k \sim J\end{math} in Step 5.2 gives~\begin{math} A_{l}-C\eta r_{l}-A_{k} \ge cH/J. \end{math}
The areas and powers of~\begin{math} \eta \end{math} cost only a power of~\begin{math} H, \end{math} because~\begin{math} r_k^{-1}=H^{8+o \left(1 \right)}. \end{math} Since~\begin{math} \exp\lparen -c\sqrt{H} / J^{2} \rparen \end{math} is smaller than any power
of~\begin{math} H, \end{math} the claim follows if either endpoint differs from~\begin{math} k. \end{math}

It remains to consider chains whose distinguished step joins the two discs at height~\begin{math} y_k \end{math} or the two at height~\begin{math} -y_k. \end{math} We show that those
with~\begin{math} j\geq2, \end{math} i.e.\ with further visits, are also negligible. By~\eqref{eq:p8-pair-bound}, the bound for the distinguished step alone divided by~\begin{math} P_k \end{math}
is~\begin{math} \mathcal O \left (\eta^3/\eta^{5/2} \right )=\mathcal O \left (\sqrt H \right ), \end{math}
as~\begin{math} H r_k=o \mleft(1 \mright). \end{math} Suppose first that some further step changes the disc. Starting from the distinguished step, on the left or on the
right, the first move to a different disc has length at least~$c / k^{2}$ by the spacing of the heights. We use the
factor~$\mathrm e^{-\lparen c/2\rparen \sum_{\mathrm{other}}\ell/h} \leq \mathrm e^{-c H/k^{2}}$ and sum the weights as in~\eqref{eq:p8-pair-bound}. If no further step changes the disc, then each
further visit is to one of the two endpoint discs and contributes at most~$C w_k.$ Together the
relative error is bounded by
\[
  C \sqrt H \left(4 \mathrm e^{-c H/k^2}+\sum_{j \ge 2} j \left(2 C w_k \right)^{j-1}
    \right)=\mathcal O \left(H^{-N} \right)
\]
for every fixed~$ N. $ Indeed~$k^{2} \sim \log H,$ the series is~$\mathcal O \left(w_k \right),$
and~$-\log w_k \ge a_k=\mathrm e^{k^2}=H^{1+o \left(1 \right)}.$

\smallskip\noindent\emph{Part 6: counting the zeros.}

\smallskip\noindent\emph{Step 6.1: the leading term.}
Only the term~$j = 1$ of~\eqref{eq:multiple} remains, with the step from \begin{math} X_{k} = \left ( -t, y_{k} \right ) \end{math} to \begin{math} Y_{k} = \left ( t, y_{k} \right ) \end{math}
and its reflection in the~$x$ axis. Write
\begin{equation*}
  C_{k} = \overline{p_{0} \left ( X_{k} \right )}\,g \left ( X_{k}, Y_{k} \right ) \,p_{0} \left ( -Y_{k}
    \right ), \qquad \theta_{k} = \theta \left ( t, y_{k} \right ).
\end{equation*}
The first of the two terms is
\begin{equation*}
 \int_{D( X_{k} )}\int_{D( Y_{k} )}\overline{u( X )}W( X )K( X, Y )W( Y )v( Y )\,\mathrm{d}Y\,\mathrm{d}X ,
\end{equation*}
where~\begin{math} D( X_{k} ), D( Y_{k} ) \end{math} are the discs with these centers. The centers stay a fixed distance $2 t > 0$ apart, so the last formula in
\eqref{eq:bridge-kernel} holds uniformly there. Together with~\eqref{eq:p8-state-expansion} the integrand is
\begin{equation*}
 h^{-1}h^{-3 / 2}\,W( X )W( Y )\,\mathrm{e}^{-( \overline{\Psi( X )} + L( X, Y ) + \Psi( -Y ) ) / h}\left ( \overline{p_{0}( X )}g( X, Y )p_{0}( -Y ) + \mathcal{O}( h )\right ).
\end{equation*}
Replacing~$X, Y$ by the centers in the exponential changes the exponent by~\begin{math} \mathcal {O} \left ( H r_{k} \right ) = \mathcal{O}( H^{-5} ), \end{math} and in the amplitude it costs~\(\mathcal{O}( r_{k} ).\)
The two integrations of~\begin{math} W \end{math} supply the factor \begin{math} \left(w_k r_k^2 \right)^2, \end{math} since~\begin{math} \int\chi=1. \end{math} So the term equals
\begin{math} P_{k}(\eta)\left(C_{k}\mathrm{e}^{-\mathrm{i}\eta\theta_{k}}+\mathcal{O}(H^{-1})\right). \end{math} Reflection of both heights conjugates phases and amplitudes, so the
other term is the complex conjugate up to the same error. In~\eqref{eq:multiple} the sum of the two is multiplied by~\begin{math} -2\cdot(-1)^1=2. \end{math} Whence
\begin{equation}\label{eq:linear-cosine}
  \Delta_{1 / \eta}^{\mathrm {sgn}} / \left ( 4 P_{k} \left ( \eta \right ) \right ) = \operatorname {Re}
    \left ( C_{k} \mathrm {e}^{-\mathrm {i} \eta \theta_{k}} \right ) + \mathcal {O} \left ( H^{-1} \right ),
\end{equation}
for all real~$\eta$ within~$\sqrt{H}$ of a retained point. As~$k \to \infty,$ $C_{k}$ tends to a nonzero constant and
\begin{math} \left \lvert \theta_{k} \right \rvert \to \omega_{\rho, \varepsilon} = \left \lvert \theta \left ( t,
t \right ) \right \rvert \asymp \varepsilon t \asymp \varepsilon^{3} / \rho \end{math}
by the second line of~\eqref{eq:bridge} and~\eqref{eq:p8-selected-scale}.

\smallskip\noindent\emph{Step 6.2: the derivative of the error.}
We count zeros of~\eqref{eq:linear-cosine} by monotonicity. For this we need the
derivative of the error term. We continue the gap to complex~$\eta$ and use the two-constants estimate~\eqref{eq:two-constants}.

The energies extend holomorphically. Indeed~\begin{math} |A|^{2} = y^{2} \leq C( V_{\rho} + W ): \end{math} at infinity~$V_{\rho}$ grows faster than~\(|X|^{2},\) near the wells the Hessian is positive, and elsewhere~$V_{\rho}$ is
bounded below. Thus~\eqref{eq:growth-in-agmon-distance} holds with~$b = 0$ on the whole space, and the argument of
Lemma~\ref{lem:parity-eigenvalues} simplifies as follows. Let~$P_{h}$ be the operator with potential~\(V_{\rho} + W\) in a parity space, \(D_{h}=-\mathrm{i}h\nabla - \varepsilon A,\) and let~$\varsigma$ be a small
complex number. Then~\begin{math} D_{h( 1 + \varsigma )} = ( 1 + \varsigma )D_{h} + \varsigma\varepsilon A, \end{math} so with~\begin{math} Q_h=P_h+h \end{math}
\[
 \left\lVert Q_h^{-1/2}\left(P_{h(1+\varsigma)} - P_h\right)Q_h^{-1/2}\right\rVert \le C(|\varsigma|+|\varsigma|^2).
\]
The lowest level in the sector is separated from the next one by at least~\(ch.\) For~$ P $ this is the gap to the third level, and adding~\(W\geq0\) does not
lower the second level of the sector, while the lowest one moves by an exponentially small amount. By a Neumann series on a circle of radius~\begin{math} ch \end{math} about the lowest level the spectral
projection continues to~\begin{math} |\varsigma|<c' \end{math} with rank one, and so does the eigenvalue, which stays of size~\(\mathcal{O}(h).\)

We now write~\begin{math} h=1/z \end{math} and consider~\( |z - \eta| \leq cH \) for real~\(\eta \in [H, 2H].\) Since
\begin{equation*}
 \frac {|z^{-1} - \eta^{-1}|}{\eta^{-1}}
 = \frac {|z - \eta|}{|z|} \leq \frac {c}{1 - c},
 \qquad H \leq \eta \leq 2H, \quad |z - \eta| \leq cH,
\end{equation*}
for small~$c$ both parity energies at~\(h = 1 / z\) are holomorphic on these discs
with modulus bounded by~$C / H.$ The same holds for~\(\Delta^{\mathrm{sgn}}_{1 / z}.\)

Fix a retained~$\eta.$ For~\(|z - \eta| \leq \sqrt {H}\) take the branch
of~\(z^{5 / 2}\) in~\(P_{k}( z )\) positive on the real axis and set
\begin{equation*}
 \mathcal {R}_{k}( z ) = \frac {\Delta_{1 / z}^{\mathrm {sgn}}}{4P_{k}( z )}
 -\tfrac {1}{2}\left ( C_{k}\mathrm {e}^{-\mathrm {i}z\theta_{k}}
 +\overline {C_{k}}\mathrm {e}^{\mathrm {i}z\theta_{k}}\right ).
\end{equation*}
On the real diameter this is the error in~\eqref{eq:linear-cosine}, since the
minimizing index is constant there by Step 5.4. On the disc~\begin{math} |P_{ k }( z )|^{ -1 } \leq \mathrm {e}^{ CH }, \end{math} as~\begin{math} a_{ k } \leq A_{ k }( \eta ) = \mathcal{O}( H / J ) \end{math} by Step 5.2 and~\begin{math} \log( 1 / r_{k} ) = \mathcal O( \log H ). \end{math} Thus
\begin{equation*}
 \log |\mathcal{R}_k(\eta+\sqrt H\,w)|\leq
 \begin{cases}
 CH,& |w|\leq1,\ \operatorname{Im}w\ne0,\\
 \log(C/H),& -1\leq w\leq1 .
 \end{cases}
\end{equation*}
We apply~\eqref{eq:two-constants} with these two bounds. For~\(|w|\leq1 / H\) the factor in parentheses there
is at least~\begin{math} 1 - H^{-2} - 2H^{-1}\geq1 - 3 / H. \end{math} On returning to~$z$ we get
\begin{equation*}
 \sup_{|z - \eta| \leq H^{-1 / 2}}\log|\mathcal {R}_{k}( z )|
 \leq \log( C / H ) + \frac {3}{H}\left ( CH - \log( C / H )\right ) \leq \log( C'/H ).
\end{equation*}
So the bound on the real diameter persists up to a constant
on the smaller disc, of radius~\(H^{-1 / 2}.\) Cauchy's inequality gives~\begin{math} |\mathcal {R}_{k}'( \eta )| \leq C H^{-1 / 2}. \end{math}

\smallskip\noindent\emph{Step 6.3: zeros in the retained intervals.}
Fix one of the retained intervals~\begin{math} I \end{math} and set
\begin{math} s=\eta\theta_k - \arg C_k, \end{math} so that~\begin{math} \operatorname{Re}( C_{k}\mathrm e^{-\mathrm i\eta\theta_{k}} )=|C_{k}|\cos s. \end{math} Outside the intervals
\[
  \mathcal B_j=\{\eta: |s-\pi/2-j\pi| \le \pi/6\},\qquad j \in \mathbb Z,
\]
we have~\begin{math} |\cos s| \ge 1/2. \end{math} Hence~\eqref{eq:linear-cosine}
excludes zeros there, since~\begin{math} |C_{k}| \end{math} is bounded below.
On~$\mathcal B_j$ we have~\(|\sin s| \geq \sqrt3 / 2,\) so
\begin{equation*}
  \big|\partial_{\eta}( |C_{k}|\cos s )\big|
  =|C_{k}\theta_{k}\sin s| \geq \tfrac{\sqrt3}{2}|C_{k}\theta_{k}|.
\end{equation*}
This lower bound stays positive uniformly in~$H,$ while~\(\mathcal{R}_{k}'=o( 1 ).\)
The normalized gap~\begin{math} \Delta^{\mathrm{sgn}}_{1 / \eta} / ( 4P_{k} ) \end{math} therefore has a derivative of constant strict sign
on~\(I\cap \mathcal{B}_{j}.\) If~\(\mathcal{B}_{j} \subset I,\) the values at its two endpoints
have opposite signs and there is exactly one zero, which is simple. At most
two of these intervals are cut by the endpoints of~$I,$ each contributing at most
one zero. Their centers have spacing~\(\pi/|\theta_{k}|,\) so the number
of zeros in~$I$ is~\(|I|\,|\theta_k|/\pi+\mathcal O(1).\)
Summing over at most two intervals of total length
\begin{math} H-\mathcal O(\sqrt H) \end{math} and using~\(|\theta_k| \to \omega_{\rho, \varepsilon}\)
gives~\begin{math} (\omega_{\rho,\varepsilon}/\pi+o(1))H \end{math} simple zeros.

\smallskip\noindent\emph{Step 6.4: zeros in the omitted interval.}
If an interval was omitted, it has length at most~$4\sqrt H$ and we bound its zeros by Jensen's formula. The longer retained
interval has length at least~\begin{math} H/3 \end{math} and is adjacent to the omitted one. Choose in it a point~\(\eta_{0}\) with~\begin{math} |\cos s|=1 \end{math} within
distance~\(\mathcal {O} \left ( 1 \right )\) of the omitted interval. By~\eqref{eq:linear-cosine},
\begin{math} f \left ( \eta \right ) = \Delta_{1 / \eta}^{\mathrm{sgn}} \end{math} satisfies
\begin{math} \left \lvert f \left ( \eta_{0} \right ) \right \rvert \geq cP_{k}( \eta_{0} ) \geq \mathrm{e}^{-C H}, \end{math}
since~\begin{math} -\log P_{k} = \eta B_{*} + o \left ( H \right ) \end{math} by Step 5.2. On the disc~\(|z - \eta_{0}| \leq cH / 2\) the function~$f$ is holomorphic
and bounded by~$C / H.$ The disc of radius~$6 \sqrt{H}$
about~$\eta_{0}$ covers the omitted interval. Jensen's formula bounds the number of zeros of~$f$ in the disc of radius~$\varrho_{1}$ by
\begin{math} \log( \sup_{|z - \eta_{0}| \leq \varrho_{2}}|f|/|f( \eta_{0} )| ) / \log( \varrho_{2} / \varrho_{1} ) \end{math} for~\(\varrho_{1}<\varrho_{2}.\) So the number of zeros in this
disc, with multiplicity, is at most
\begin{equation*}
  \frac{\log \big( \sup_{\left \lvert z - \eta_{0} \right \rvert \leq c H / 2} \left \lvert f \left ( z
    \right ) \right \rvert / \left \lvert f \left ( \eta_{0} \right ) \right \rvert \big )}{\log \left ( c
    \sqrt{H} / 12 \right )} = \mathcal{O} \left ( H / \log H \right ) = o \left ( H \right ).
\end{equation*}
Together with Step 6.3 this proves~\begin{math} N_{1}( H ) \sim N( H ) \sim \omega_{\rho, \varepsilon}H / \pi \end{math} and~\begin{math} \omega_{\rho, \varepsilon} \asymp \varepsilon^{3} / \rho. \end{math} At every simple zero
the signed gap changes sign, so the lowest even and odd levels exchange their order. In particular the ground state changes parity infinitely often.
\end{proof}

We now let~\begin{math} \rho=\rho \left(h \right) \downarrow 0. \end{math} To locate the first crossing for
smooth potentials we compare the correction to the exponent, of
order~\begin{math} \varepsilon^{2} / \left ( h \rho \right ), \end{math} with~\begin{math} \log \left ( 1 / h \right ). \end{math} For smooth, nonanalytic data the integral
representation~\eqref{eq:smooth-higher-integral} of the gap has an error~\begin{math} \mathcal{O}\lparen h^{N} \rparen , \end{math} so a Gaussian factor~\begin{math} \exp\lparen -c\varepsilon^{2} / \lparen h\rho \rparen \rparen \end{math} can be trusted as long as it is
at least a power of~\begin{math} h. \end{math} The
following proposition gives the range of fields for which the gap stays open, and shows by examples that beyond this range a flat perturbation can close it.

\begin{proposition}
For\label{prop:smooth-field-range} the smooth family of Proposition~\ref{prop:smooth-flux} let
$h^{1 - 1 / m} \ll \rho = \rho \left ( h \right ) \rightarrow 0$ and use~\eqref{eq:transition-scales}.
Fix~$ C > 0 $ and~$0 < b < \kappa_m.$ Uniformly for
$0 \le \varepsilon \le b \varepsilon_\rho$ with
$\varepsilon^{2} \leq C h \rho \log \left ( 1 / h \right ),$
\begin{equation}\label{eq:smooth-field-range} 
  \Delta_{h}^{\mathrm{sgn}} \sim K h^{1 / \left ( 2 m \right )} F_{U} \left ( \Lambda \right ) \exp
    \left ( -\frac{S_{\rho} + \left ( C_{\gamma_{\rho}} - M_{*}^{2} / \left ( 2 \rho \right ) \right )
    \varepsilon^{2}}{h} \right ) > 0.
 \end{equation}
Conversely, fix~$0 < \alpha \le 1$ and
$\varepsilon_{0} = \varepsilon_{0} \left ( h \right ) > 0$ with
$h \rho \log \left(1/h \right) \ll \varepsilon_{0}^{2} \ll \varepsilon_{\rho}^{2}.$
For~\eqref{polynomial} with~$c=2$ there are a nonnegative
$W \in C_{c}^{\infty} \left ( \mathbb{R}^{2} \right )$ even in both variables and flat
on~$ y = 0, $ \(c_{0} > 0\) and~\(h_{n} \downarrow 0\) such that at~\(h = h_{n}\) the first positive
crossing for~\(V_{\rho} + W\) is \emph{exactly} at~\(\varepsilon_{0} \left ( h \right ).\) All
crossings up to~\(c_{0} \sqrt{\rho}\) are simple.
For~\(\varepsilon_{0} < E \leq c_{0} \sqrt{\rho}\) with
\begin{math} \left ( E - \varepsilon_{0} \right ) \varepsilon_{0} \gg h \rho \end{math} their number
in~\(\left [ \varepsilon_{0}, E \right ]\) is asymptotic to
\begin{math} 4 \alpha \left ( E - \varepsilon_{0} \right ) \varepsilon_{0} / \left ( 3 \pi h \rho \right ). \end{math}
\end{proposition}

\begin{proof}
The first assertion follows from a steepest descent computation of both sides. For the converse we
construct one potential whose bumps are tuned at a sequence~$h_{n},$ and use a fixed point argument to place the crossings exactly.

\smallskip\noindent\emph{Part 1: the gap stays open.}

\smallskip\noindent\emph{Step 1.1: the dominant saddle.}
In the notation~\eqref{eq:transition-scales} put~$p = 2m$ and
\begin{math} t = \varepsilon / \varepsilon_{\rho} \in \left [ 0, b \right ]. \end{math} Here~\(\rho\gg h^{1 - 1 / m}\) means~$U \to \infty,$ and hence~$L \to \infty.$ Substitute~\(r = a_{\rho} z\)
in the integral representation~\eqref{eq:smooth-higher-integral} of the gap. Its exponent becomes~\(-LQ_{t}( z )\) with~$Q_{t}$ from~\eqref{eq:scaled-higher}, and~\begin{math} Q_{t} = P_{t} + \mathcal{O}( a_{\rho}^{2} ) \end{math} with derivatives,
where~$P_{t}$ is the polynomial~\eqref{eq:transition-phase}. This also holds for~$m = 2,$ since~\begin{math} \rho = q_{2m}a_{\rho}^{p - 2} = \mathcal{O}( a_{\rho}^{2} ) \end{math} for all~$p\geq4.$

The contours of \S\ref{sec:higher-threshold} pass through a saddle of~$P_{t}$ on the imaginary axis, and on them the real part of~$P_{t}$ is larger
everywhere else. For~\(t \leq b<\kappa_{m}\) this saddle is simple, uniformly on the compact interval~\([0, b].\) The construction for even~$m$ applies
to~$m = 2$ as well. It uses that~$p / 4$ is an integer, that~\begin{math} ( p - 1 )b^{p - 2}\leq1, \end{math} and the inequality
\begin{equation*}
 \tfrac p2( 1 - s^{2} )s^{2}<( 1 - s )\left ( 1 + ( p - 1 )s\right )\qquad( 0 \leq s<1 ).
\end{equation*}
For~$p = 4$ this says~\begin{math} 2s^{2}( 1 + s )<1 + 3s. \end{math} The difference~\begin{math} 1 + 3s - 2s^{2} - 2s^{3} \end{math} is concave on~\([0, 1]\) with the values~$1$ and~$0$ at the ends, so it is positive for~$s<1.$ Alternatively one can use the horizontal line of~\eqref{eq:shifted-contour}. For small~$a_{\rho}$ the same is true for~$Q_{t},$ by the perturbation argument given there.
All estimates are uniform for~\(t \in [0, b],\) since this interval is compact and~\(Q_{t} \to P_{t}\) uniformly with derivatives. They do not involve~$h.$ So we may let~$\rho\to0$ and~$L \to \infty$ at any relative rate. Denote the critical values
of~\(Q_{t}, P_{t}\) at these saddles by \begin{math} D_{\rho} \left ( t \right ), D_{0} \left ( t \right ), \end{math} respectively. Both are smooth and even in~$t$ and
vanish at~$t = 0,$ and~\begin{math} D_{\rho} - D_{0} = \mathcal{O} \left ( a_{\rho}^{2} \right ) \end{math} with all derivatives.

We check that the error~\(\mathcal{O}( h^{N} )\) in~\eqref{eq:smooth-higher-integral} is negligible. By~\eqref{eq:transition-scales},
\begin{equation}\label{eq:p8-lt2}
 L t^{2} = \frac{\rho a_{\rho}^{2}}h\cdot\frac{M_{*}^{2}\varepsilon^{2}}{\rho^{2}a_{\rho}^{2}} = \frac{M_{*}^{2}\varepsilon^{2}}{h\rho} \leq CM_{*}^{2}\log( 1 / h ).
\end{equation}
As~$D_{\rho}$ is even and vanishes at zero, \begin{math} L D_{\rho} \left ( t \right ) = \mathcal{O} \left ( L t^{2} \right ) = \mathcal{O} \left ( \log \left ( 1 / h \right ) \right ), \end{math}
even if~$L$ itself is much larger. So~\(\mathrm{e}^{-LD_{\rho}}\) is at least a power of~$h,$ and we take~$N$ larger than this power.

\smallskip\noindent\emph{Step 1.2: comparison of the prefactors.}
Put~\begin{math} T = S_{\rho} + \rho a_{\rho}^{2} D_{\rho} \left ( t \right ), \end{math} so~\begin{math} T / h = S_{\rho} / h + LD_{\rho}. \end{math} Gaussian integration at the saddles gives
\begin{align*}
 \mathrm{e}^{T / h}\Delta_{h}^{\mathrm{sgn}}&=a_{\rho}\sqrt{\frac{2\pi}{LQ_{t}''( z_{\rho} )}}\left ( \widetilde a_{0}( a_{\rho} z_{\rho}, \rho, \varepsilon ) + o( 1 )\right ), \\
 \mathrm{e}^{LD_{0}( t )}F_{U}( \Lambda )&=U^{1 / ( p - 2 )}\sqrt{\frac{2\pi}{LP_{t}''( z_{0} )}}\left ( 1 + o( 1 )\right ),
\end{align*}
where~\(z_{\rho}, z_{0}\) are the two saddles. For the second line substitute~\begin{math} x = U^{1 / ( p - 2 )}z \end{math} in~\eqref{quartic}. Multiply both lines by~\(\sqrt{\rho / h} = \sqrt{L} / a_{\rho}\)
and the second also by~\(Kh^{1 / p}.\) The identity
\begin{equation*}
 h^{1 / p} U^{1 / \left ( p - 2 \right )} = q_{2 m}^{1 / p} a_{\rho}
\end{equation*}
follows from the definitions of~$U$ and~$a_{\rho}.$ Moreover~\begin{math} \widetilde a_{0}( 0, 0, 0 ) = q_{2m}^{1 / p}K, \end{math} and the second derivatives differ by~\(\mathcal{O}( a_{\rho}^{2} )\) and are bounded away from
zero. So both right sides become~\begin{math} Kq_{2m}^{1 / p}\sqrt{2\pi / P_{t}''( z_{0} )}\,( 1 + o( 1 ) ), \end{math} and
\begin{equation}\label{eq:p8-ratio}
 \Delta_{h}^{\mathrm{sgn}} \sim Kh^{1 / p}F_{U}( \Lambda )\,\mathrm{e}^{-S_{\rho} / h - L( D_{\rho}( t ) - D_{0}( t ) )}.
\end{equation}
The right side is positive, since~$K>0$ and the second line shows~\(F_{U}( \Lambda )>0.\)

\smallskip\noindent\emph{Step 1.3: comparison of the exponents.}
We compute~\(D_{\rho} - D_{0}\) through order~$t^{2}.$ As a function of~$\varepsilon,$ $T$ is the critical value on the section of the magnetic phase, whose expansion in the field
is~\begin{math} d_{-}+d_{+}+\mathrm{i}\varepsilon\Theta + \varepsilon^{2}( q_{-}+q_{+} ) + \cdots. \end{math} Its critical value through second order
is~\begin{math} S_{\rho} + \varepsilon^{2}\left ( q_{-}+q_{+}+\frac{1}{2}\nabla\Theta\cdot H_{s}^{-1}\nabla\Theta\right ) \end{math} up to imaginary terms of odd order, which vanish by symmetry.
By~\eqref{eq:matching-formula} the bracket is~\(C_{\gamma_{\rho}}.\) The phase in~\eqref{eq:smooth-higher-integral} is a Taylor approximation, but it has the same derivatives through second order. Hence
\begin{equation*}
 \tfrac{1}{2}\partial_{\varepsilon}^{2} T |_{\varepsilon = 0} = C_{\gamma_{\rho}}, \qquad
 L\,\tfrac{1}{2}D_{\rho}''( 0 )t^{2} = C_{\gamma_{\rho}}\varepsilon^{2} / h .
\end{equation*}
For the polynomial~$P_{t}$ we have~\begin{math} D_{0}'' \left ( 0 \right ) = 1, \end{math} since the saddle~$\mathrm{i}b$ satisfies~\(b = t + \mathcal{O}( t^{3} )\) and~\begin{math} P_{t}( \mathrm{i}b ) = tb - b^{2} / 2 + \mathcal{O}( b^{p} ) = t^{2} / 2 + \mathcal{O}( t^{4} ). \end{math}
By~\eqref{eq:p8-lt2}, \begin{math} \frac{1}{2}Lt^{2} = M_{*}^{2}\varepsilon^{2} / ( 2\rho h ). \end{math} The difference~\(D_{\rho} - D_{0}\) is even in~$t,$ vanishes at zero and has fourth
derivative~\(\mathcal{O}( a_{\rho}^{2} ).\) Taylor's formula gives
\begin{equation*}
  L \left ( D_{\rho} \left ( t \right ) - D_{0} \left ( t \right ) \right ) = \left ( C_{\gamma_{\rho}} -
    \frac{M_{*}^{2}}{2 \rho} \right ) \frac{\varepsilon^{2}}{h} + \mathcal{O} \left ( L a_{\rho}^{2} t^{4}
    \right ).
\end{equation*}
From~\eqref{eq:transition-scales} we have \(a_{\rho}^{2} = h L / \rho,\) and hence by~\eqref{eq:p8-lt2}
\begin{equation*}
  L a_{\rho}^{2} t^{4} = \frac{h}{\rho} \left ( L t^{2} \right )^{2} \leq C \frac{h}{\rho} \log^{2}
    \left ( 1 / h \right ) = o( 1 ),
\end{equation*}
since~\(h / \rho\ll h^{1 / m}.\) This explains why the bound on~$L t^{2}$ suffices even for large~$L.$ Inserting this in~\eqref{eq:p8-ratio}
proves~\eqref{eq:smooth-field-range}.

\smallskip\noindent\emph{Part 2: the converse, construction.}
We use the pairs of discs on the line~$x = 0$ from~\eqref{eq:flat-discs} with new heights, radii
and weights. At each~$h_{n}$ we choose one pair to cancel the unperturbed gap
at~\(\varepsilon_{0} \left ( h_{n} \right )\) to leading order. We then adjust all the weights
together to obtain exact zeros for a single potential.

We use the notation of Proposition~\ref{prop:flat-count} and its proof: $P^{0}$ is the unperturbed operator, \(\Delta_{h, 0}^{\mathrm{sgn}}\) its signed gap, and
\(F( y ) + \mathrm{i}\vartheta( y )\) is the exponent of~$\bar{u}v$ at~\(( 0, y ),\) with decay rate~$F$ and phase~$\vartheta,$ \(D = F( 0 ).\) We write~\begin{math} F( y, \varepsilon ), \vartheta( y, \varepsilon ) \end{math} when the field matters. From the expansions there,
for~\(\varepsilon \leq c_{0}\sqrt\rho,\)
\begin{equation}\label{eq:p8-f-expansion}
 F( y ) - D = \left ( \tfrac{2\rho}3 + \mathcal{O}( \rho^{2} + \varepsilon^{2} )\right )y^{2} + \mathcal{O}( y^{2m} + \rho y^{4} + \varepsilon^{2}y^{4} ), \qquad
 \vartheta = \varepsilon y\left ( -\tfrac{4}{3} + \mathcal{O}( \rho + \varepsilon^{2} + y^{2} )\right ).
\end{equation}
We put
\[
 L_{h} = \varepsilon_{0}^{2} / \left( h \rho \right),\qquad\text{so that}\qquad \log \left( 1 / h \right) \ll L_{h} \ll L .
\]
The first relation is the assumption on~$\varepsilon_{0}.$ The second holds because~$L_h/L=\varepsilon_0^2/(\rho a_\rho)^2=(\varepsilon_0/(M_*\varepsilon_\rho))^2\to0.$

\smallskip\noindent\emph{Step 2.1: the unperturbed gap.}
The potential~\begin{math} V_\rho \end{math} is analytic, so for~\begin{math} P^0 \end{math} the exact phase gives
the Gaussian calculation of Step 1.2. The error in~\begin{math} \Delta_{h,0}^{\mathrm{sgn}} \end{math} is~\begin{math} \mathcal O( \mathrm e^{-( S_{\rho} + c ) / h} ) \end{math} with~$ c>0 $ independent of~\begin{math} \rho,\varepsilon, \end{math} as recalled
before~\eqref{eq:scaled-higher}. It is exponentially small also relative to~\(\mathrm{e}^{-T / h},\) because~\begin{math} T - S_{\rho} = \rho a_{\rho}^{2}D_{\rho}( t )\to0. \end{math} For
\(0 \leq \varepsilon \leq M \varepsilon_{0}\) with~$M$ fixed, that is, for~\(t = \varepsilon / \varepsilon_{\rho}\to0,\) we obtain
\begin{equation}\label{eq:p8-unperturbed}
  \Delta_{h, 0}^{\mathrm{sgn}} = \sqrt{h / \rho}\,C_{h} \left ( t \right ) \,\mathrm{e}^{-T / h},
    \quad T - D = \frac{\varepsilon^{2}}{\rho} \left ( \tfrac{2}{3} + \mathcal{O} \left ( \rho + t^{2} \right )
    \right ), \quad C_{h} \asymp 1, \quad \partial_{t} C_{h} = \mathcal{O} \left ( 1 \right ).
\end{equation}
For the second formula recall that~\begin{math} C_{\gamma_{\rho}} = 2 / \left ( 3 \rho \right ) \end{math} for the example~\eqref{polynomial}, by \S\ref{sec:quartic-example}. So~\begin{math} T - S_{\rho} = \rho a_{\rho}^{2}D_{\rho}( t ) = \frac{2\varepsilon^{2}}{3\rho} + \mathcal{O}( \rho a_{\rho}^{2}t^{4} ), \end{math}
and~\begin{math} \rho a_{\rho}^{2}t^{2} = M_{*}^{2}\varepsilon^{2} / \rho. \end{math} Moreover~\begin{math} D - S_{\rho} = \mathcal{O} \left ( \varepsilon^{2} \right ) = \frac{\varepsilon^{2}}\rho\mathcal{O}( \rho ). \end{math} The parenthesis is a smooth function
of~\(a_{\rho}, t\) and even in~$t,$ so we may differentiate it. For the derivative of~$C_{h}$ translate the moving saddle~$z_{t}$ to the origin,
\begin{equation*}
 C_{h}( t ) = \sqrt{L}\int\widetilde a\;\mathrm{e}^{-L\left ( Q_{t}( z_{t} + x ) - Q_{t}( z_{t} )\right )}\,\mathrm{d}x + \mathcal{O}( \mathrm{e}^{-c / h} ).
\end{equation*}
The value and the first~$x$-derivative of~\begin{math} Q_{t}( z_{t} + x ) - Q_{t}( z_{t} ) \end{math} vanish at~$x = 0$ for all~$t.$ Differentiation in~$t$ therefore brings down only a factor~\(\mathcal{O}( Lx^{2} ),\) which is
bounded after integration against the Gaussian~\(\mathrm{e}^{-cLx^{2}}.\) The same argument was used for~\eqref{eq:higher-contact}. The analytic error stays exponentially small after
differentiation by the last part of the proof of Lemma~\ref{lem:quartic-normal-form}.

\smallskip\noindent\emph{Step 2.2: choice of the height~$t_{n}.$}
In choosing the~$n$th pair, abbreviate~\(h = h_{n},\) \(\rho = \rho \left ( h_{n} \right ),\)
\begin{math} \varepsilon_{0} = \varepsilon_{0} \left ( h_{n} \right ). \end{math} All quantities in this step and the next are taken at the field~$\varepsilon_{0}.$ We first set the
exponential size by solving
\begin{equation}\label{eq:p8-choice-tn}
  F \left ( t_{n} \right ) - D = \alpha^{2} \left ( 1 - \sqrt{\log \left ( 1 / h \right ) / L_{h}}
    \right ) \left ( T - D \right ).
\end{equation}
This is possible since~$F$ increases from~$D$ on a fixed interval. For~\(0<y\ll a_{\rho}\) we have~\(y^{2m}\ll\rho y^{2},\) and~\(\varepsilon_{0}^{2}\ll\rho,\) so~\begin{math} F( y ) - D\sim2\rho y^{2} / 3 \end{math}
by~\eqref{eq:p8-f-expansion}. The right side of~\eqref{eq:p8-choice-tn} is asymptotic to~\begin{math} 2\alpha^{2}\varepsilon_{0}^{2} / ( 3\rho ). \end{math} Hence
\begin{equation}\label{eq:p8-tn}
 t_{n} \sim \alpha\varepsilon_{0} / \rho\ll a_{\rho}, \qquad t_{n}^{2} \sim \alpha^{2}hL_{h} / \rho .
\end{equation}
The relation~\(t_{n}\ll a_{\rho}\) holds since~\begin{math} \varepsilon_{0}\ll\varepsilon_{\rho} = \rho a_{\rho} / M_{*}. \end{math}

Next we move~$t_{n}$ by~\(\mathcal{O} \left ( h / \varepsilon_{0} \right )\) so that
\begin{math} \vartheta \left ( t_{n}, \varepsilon_{0} \right ) \in 2 \pi h \mathbb{Z}. \end{math} The cosine is then
one at the prescribed field. This is possible as~\(-\partial_{y}\vartheta \asymp \varepsilon_{0}.\) The relations~\eqref{eq:p8-tn} are unaffected since~\begin{math} ( h / \varepsilon_{0} ) / t_{n}\asymp1 / L_{h}\to0. \end{math} As~\begin{math} F' \left ( t_{n} \right ) \asymp \rho t_{n} \asymp \varepsilon_{0}, \end{math} the move
changes~\(F \left ( t_{n} \right ) / h\) only by~\(\mathcal{O} \left ( 1 \right ).\)

\smallskip\noindent\emph{Step 2.3: choice of the weight.}
Put~\(r_{n} = h^{m}\) and let~\begin{math} b_{n} = \overline{p_{0}( 0, t_{n} )}\,p_{0}( 0,-t_{n} ) \end{math} be the amplitude of the pair, as in~\eqref{eq:two-pairs}. By~\eqref{eq:p7-amplitude}, whose constant is independent of~$\rho, \varepsilon,$
it equals~\begin{math} |p_{0}( 0 )|^{2} + \mathcal{O}( t_{n} ). \end{math} As~\(\rho, \varepsilon, t_{n}\to0\) it converges to the value~\(b_{*}>0\) of~\begin{math} \left \lvert p_{0} \left ( 0 \right ) \right \rvert^{2} \end{math} at~\(\rho = \varepsilon = 0.\) Choose~$a_{n}$ by
\begin{equation}\label{eq:p8-choice-an}
  m_{n} \left ( \varepsilon \right ) = h^{2 m - 1} \exp \left ( -a_{n} - F \left ( t_{n}, \varepsilon
    \right ) / h \right ), \qquad 4 b_{*} m_{n} \left ( \varepsilon_{0} \right ) = \Delta_{h,
    0}^{\mathrm{sgn}} \left ( \varepsilon_{0} \right ).
\end{equation}
By the proof of Proposition~\ref{prop:flat-count}, $m_{n}$ is the size of the contribution of two discs of radius~$r_{n}$ and weight~\(\mathrm{e}^{-a_{n}}\) at
the heights~$\pm t_{n},$ as~\begin{math} r_{n}^{2} / h = h^{2m - 1}. \end{math} Inserting~\eqref{eq:p8-unperturbed} and then~\eqref{eq:p8-choice-tn},
\begin{equation*}
 a_{n} = \frac{T - F \left ( t_{n} \right )}h + \mathcal{O} \left ( \log \left ( 1 / h \right ) \right )
 =\frac{T - D}h\left ( 1 - \alpha^{2} + \alpha^{2}\sqrt{\log( 1 / h ) / L_{h}}\right ) + \mathcal{O}( \log( 1 / h ) ).
\end{equation*}
Since~\begin{math} ( T - D ) / h\sim2L_{h} / 3 \end{math} and~$\alpha\leq1,$ the main term is at least~\begin{math} c\sqrt{L_{h}\log( 1 / h )}\gg\log( 1 / h ). \end{math} This is the reason for the square root in~\eqref{eq:p8-choice-tn}, which matters
for~$\alpha = 1.$ Thus throughout
\begin{equation}\label{eq:p8-an-size}
 \log \left ( 1 / h \right ) \ll a_{n} = \mathcal{O} \left ( L_{h} \right ).
\end{equation}

\smallskip\noindent\emph{Step 2.4: the potential.}
Take the sequence~$h_{n}$ so sparse that~\begin{math} h_{n + 1} < h_{n} / 2, \end{math}
\begin{math} \rho \left ( h_{n} \right ) \ll t_{n - 1}^{2 m - 2} \end{math} and~\(L_{h_{n}} \ll a_{n + 1}\) as~$n \to \infty.$ These are conditions on~$h_{n}$ given~\(h_{n - 1}\) and can be satisfied one after another
because~\(\rho( h )\to0\) and~\begin{math} a_{n + 1}\gg\log( 1 / h_{n + 1} ). \end{math} In~\eqref{eq:flat-discs} replace~\(\mathrm{e}^{-a_{n}}\) by~\(c_{n} \mathrm{e}^{-a_{n}}\) with parameters
\(1 / 2 \leq c_{n} \leq 3 / 2\) to be chosen in Part 4. So
\begin{equation*}
 W = \sum_{n \geq n_{0}}c_{n}\mathrm{e}^{-a_{n}}\sum_ \pm \chi\left ( ( X\mp( 0, t_{n} ) ) / r_{n}\right ).
\end{equation*}

By~\eqref{eq:p8-tn} \begin{math} t_{n}^{2} \asymp h L_{h} / \rho \gg h, \end{math} so~\begin{math} r_{n} = h^{m} = o \left ( t_{n}^{2 m} \right ). \end{math} By~\eqref{eq:p8-tn} and the second sparsity condition,
\begin{math} t_{n}\ll a_{\rho( h_{n} )} = ( \rho( h_{n} ) / q_{2m} )^{1 / ( 2m - 2 )}\ll t_{n - 1}. \end{math} So the discs are disjoint for large~$n.$ The~$j$th derivatives of the~$n$th term are at most~\begin{math} C_{j}\exp( -a_{n} + jm\log( 1 / h_{n} ) ), \end{math} which is summable
by~\eqref{eq:p8-an-size} and~\begin{math} h_{n}\leq2^{-n}h_{0}. \end{math} Hence~\(W \in C_{c}^{\infty},\) $W$ is nonnegative, even in both variables and flat on~$y = 0.$ We may therefore use the formula~\eqref{eq:linear-perturbation} for the gap, which
requires only these properties of the discs. By the paragraph on uniformity after its proof (Step 5 of the proof of Proposition~\ref{prop:flat-count}) its constants and the range~\(0<h \leq h_{0}\) are the same
for all small~$\rho>0$ and~\(0 \leq \varepsilon \leq c_{0}\sqrt\rho,\) so we may let~\(\rho = \rho( h )\to0.\) They do not depend on~\begin{math} c_{n} \in [\frac{1}{2}, \frac{3}{2}] \end{math} either, since only upper bounds for~$W$ enter.

\smallskip\noindent\emph{Part 3: the gap at~\(h = h_{n}.\)}
To measure fields near~$\varepsilon_{0}$ put, at~\(h = h_{n},\)
\begin{equation}\label{eq:p8-x}
  x = L_{h} \left ( \varepsilon / \varepsilon_{0} - 1 \right ) = \frac{\left ( \varepsilon -
    \varepsilon_{0} \right ) \varepsilon_{0}}{h \rho}, \qquad \varphi_{n} = -\vartheta \left ( t_{n},
    \varepsilon \right ) / h, \qquad \partial_{x} = \frac{h\rho}{\varepsilon_{0}}\,\partial_{\varepsilon} .
\end{equation}
Thus~$x = 0$ is the desired crossing and~$\varepsilon = 0$ corresponds to~\(x=-L_{h}.\) We claim that for~\(0 \leq \varepsilon \leq c_{0} \sqrt{\rho},\)
uniformly in all weights~$c_{j},$
\begin{equation}\label{eq:tuned-crossing}
  g_{n} \left ( x \right ) \coloneqq \frac{\Delta_{h}^{\mathrm{sgn}}}{4 b_{*} m_{n}} = R_{n} \left ( x
    \right ) - c_{n} \cos \varphi_{n} + o_{C^{1}_{x}} \left ( 1 \right ), \qquad R_{n} \left ( x \right )
    \coloneqq \frac{\Delta_{h, 0}^{\mathrm{sgn}}}{4 b_{*} m_{n}}.
\end{equation}

\smallskip\noindent\emph{Step 3.1: the error on the real axis is~\(\mathcal{O}( h ).\)}
By~\eqref{eq:linear-perturbation}, \begin{math} \Delta_{h}^{\mathrm{sgn}} - \Delta_{h, 0}^{\mathrm{sgn}}=-2J_{h} \end{math} up to~\begin{math} \mathcal{O}( h^{-1}M_{2} + \mathrm{e}^{-( S + c ) / h} ), \end{math}
where~\(J_{h} = \langle u, Wv\rangle\) and~\begin{math} M_{\ell} = \int W^{\ell}( |u|^{2}+|v|^{2} ). \end{math} We estimate the contributions of all pairs to these integrals. By~\eqref{eq:p8-f-expansion}
and~\eqref{eq:p8-tn}, \begin{math} F \left ( t_{n} \right ) - D = \mathcal{O} \left ( \rho t_{n}^{2} \right ) = \mathcal{O} \left ( h L_{h} \right ) \end{math} for all fields considered. With~\eqref{eq:p8-an-size} this gives
\begin{equation}\label{eq:p8-mn-lower}
 \mathrm{e}^{-D / h} / m_{n} = h^{1 - 2m}\mathrm{e}^{a_{n} + ( F( t_{n} ) - D ) / h} \leq h^{1 - 2 m} \mathrm{e}^{C L_{h}}.
\end{equation}

\emph{The other pairs.} The~$k$th pair contributes to~$M_{1}$ at most~\begin{math} Ch^{-1}\mathrm{e}^{-a_{k}}\exp( -( D + c\rho t_{k}^{2} ) / h ) \end{math} by the disc estimate
following~\eqref{eq:linear-perturbation}. For~$k<n$ we use~\(t_{k} \geq t_{n - 1},\) for~$k>n$ we use the weights
and~\begin{math} \sum_{k > n} \mathrm{e}^{-a_{ k }} \leq 2 \mathrm{e}^{-a_{n + 1}}, \end{math} which holds because~\begin{math} a_{k + 1}\gg L_{h_k} \geq ca_k. \end{math} With~\eqref{eq:p8-mn-lower}, the contribution to~\begin{math} M_{1}/m_{n} \end{math} off the~$ n $th
pair is bounded by
\begin{equation*}
  C h^{-2 m} \mathrm {e}^{C L_{h}} \left ( \exp \left ( -c \rho t_{n - 1}^{2} / h \right ) + 2
    \mathrm {e}^{-a_{n + 1}} \right ) = \mathcal {O}_{N} \left ( h^{N} \right )
\end{equation*}
for all~\begin{math} N. \end{math} For the first term compare the exponents:
\begin{equation*}
 \frac{\rho t_{n-1}^{2}}h\Big/L_{h}=\frac{\rho^{2}t_{n-1}^{2}}{\varepsilon_{0}^{2}}\gg\frac{\rho^{2}a_{\rho}^{2}}{\varepsilon_{\rho}^{2}}=M_{*}^{2},
\end{equation*}
so~\begin{math} \rho t_{n - 1}^{2} / h\gg L_{h}\gg\log\lparen 1 / h \rparen . \end{math} For the second use~\begin{math} a_{n + 1}\gg L_{h}\gg\log( 1 / h ). \end{math} Since~\begin{math} 2\vert uv\vert \leq \vert u\vert ^{2}+\vert v\vert ^{2}, \end{math} the same bound holds for the contributions to~\begin{math} J_{h}/m_{n}, \end{math} and
also to~\(M_{2} / m_{n}\) as~\begin{math} W \leq C. \end{math}

\emph{The~$n$th pair in~\begin{math} M_{2}. \end{math}} Here the integrand has an additional factor~$W \leq C\mathrm{e}^{-a_{n}},$ so the contribution to~\begin{math} h^{-1}M_2/m_n \end{math} is~\begin{math} \mathcal{O}( h^{-1}\mathrm{e}^{-a_{n}} ) = \mathcal{O}_{N}( h^{N} ) \end{math}
by~\eqref{eq:p8-an-size}.

\emph{The term~\(\mathrm{e}^{-\lparen S+c\rparen /h}.\)} Divided by~\begin{math} m_n \end{math} it is at most~\begin{math} h^{1 - 2m}\mathrm {e}^{( D - S - c ) / h + CL_{h}} \end{math} by~\eqref{eq:p8-mn-lower}. As~\begin{math} D - S\to0 \end{math} and~\begin{math} L_{h}\ll L = \rho a_{\rho}^{2} / h = o( 1 / h ), \end{math} it is exponentially small.

\emph{The~\(n\)th pair in~\begin{math} J_h. \end{math}} Replace the phase and the amplitude by their values at the centers. Both vary by~\begin{math} \mathcal O(r_n) \end{math} on a disc, and~\begin{math} p=p_{0}+\mathcal{O}\lparen h\rparen , \end{math} uniformly in~\begin{math} \rho,\varepsilon. \end{math} The relative error is~\begin{math} \mathcal O(r_n/h+h)=\mathcal O(h), \end{math}
since~\begin{math} r_{n} / h = h^{m - 1} \leq h. \end{math} The two discs give conjugate terms, and~\begin{math} J_{h} = 2c_{n}m_{n}\operatorname{Re}\lparen b_{n}\mathrm{e}^{\mathrm{i}\varphi_{n}}\rparen + \mathcal{O}\lparen hm_{n}\rparen . \end{math} After multiplication by~\begin{math} -2 \end{math} and division by~\begin{math}4b_{*}m_n\end{math} the leading term
is~\begin{math} -c_{n}\operatorname{Re} \left ( b_{n} \mathrm{e}^{\mathrm{i} \varphi_{n}} \right ) / b_{*}. \end{math}

Altogether
\begin{equation}\label{eq:p8-tuned-real}
 g_{n} = R_{n} - c_{n}\operatorname{Re} \left ( b_{n} \mathrm{e}^{\mathrm{i} \varphi_{n}} \right ) / b_{*} + e_{n}, \qquad e_{n} = \mathcal{O}( h )
\end{equation}
for real fields in the given range.

\smallskip\noindent\emph{Step 3.2: the derivative of the error.}
The derivative bound in~\eqref{eq:two-pairs} was proved for fixed~\begin{math} \rho, \varepsilon, \end{math} and for derivatives in~\begin{math} 1 / h. \end{math} Here we need the derivative in the field, uniformly as~\begin{math} \rho\to0, \end{math} and prove it separately.
As in Step 6.2 of the proof of Theorem~\ref{thm:flat-bumps} the energies extend holomorphically, now in the field~\begin{math} \varepsilon \end{math} on discs of a fixed small radius independent of~\begin{math} h,\rho. \end{math} Indeed~\begin{math} \vert A\vert ^{2} = y^{2} \leq CV_{0} \leq C\lparen V_{\rho} + W \rparen \end{math} with~$C$ independent of~\begin{math} \rho\geq0, \end{math} and changing~\begin{math} \varepsilon \end{math} by~\begin{math} \varsigma \end{math} changes the magnetic momentum by~\begin{math} -\varsigma A. \end{math} The relative
form perturbation is thus~\begin{math} \mathcal{O}\lparen \vert \varsigma\vert +\vert \varsigma\vert ^{2}\rparen , \end{math} while the gap in each parity space is at least~\begin{math} ch \end{math} uniformly in~\begin{math} \rho. \end{math} Also~\begin{math} F, \vartheta, b_{n} \end{math} are analytic in~\begin{math} \varepsilon, \end{math} with conjugates continued by reflection.
On complex discs of radius~\begin{math} \varepsilon_{0} \end{math} about real fields we have~\begin{math} |m_{n}|^{-1} \leq \mathrm{e}^{C / h}, \end{math} since~\begin{math} a_{n} = \mathcal{O}( L_{h} ) = o( 1 / h ), \end{math} and~\begin{math} |\mathrm{e}^{ \pm \mathrm{i}\varphi_{n}}| \leq \mathrm{e}^{C / h}, \end{math} so the function~$e_{n}$ is holomorphic
and bounded by~\(\mathrm{e}^{C / h}\) there. Everything in~\eqref{eq:p8-tuned-real} is even in~$\varepsilon,$ since complex conjugation reverses the field and preserves the energies. So
\eqref{eq:p8-tuned-real} holds for~\(|\varepsilon| \leq c_{0}\sqrt\rho.\) If the centers are restricted to~\begin{math} [0, c_{0}\sqrt\rho / 2], \end{math} all real diameters lie in this range. We halve~$c_{0}$ accordingly.

Apply~\eqref{eq:two-constants} on such a disc, scaled to the unit disc, with the bounds~$C / h$ for~\(\log|e_{n}|\) on the disc and~\(\log( Ch )\) on the diameter. On the disc of relative radius~$h$
the factor in parentheses is at least~\(1 - 3h,\) so there~\begin{math} \log|e_{n}| \leq \log( Ch ) + 3h( C / h - \log( Ch ) ), \end{math} that is~\(e_{n} = \mathcal{O}( h ).\) This disc has radius~$h \varepsilon_{0}$ in~$\varepsilon,$ i.e.\ $h L_{h}$
in~$x$ by~\eqref{eq:p8-x}. Cauchy's inequality gives~\begin{math} \partial_{x}e_{n} = \mathcal{O}( h / ( hL_{h} ) ) = \mathcal{O} \left ( 1 / L_{h} \right )\to0. \end{math}

Finally we replace~$b_{n}$ by~$b_{*}.$ As~$b_{n}$ is smooth in~$\varepsilon$ and~\begin{math} \partial_{x} = ( \varepsilon_{0} / L_{h} )\partial_{\varepsilon}, \end{math} we have~\(b_{n} \to b_{*}\) in~\(C^{1}_{x}.\) The derivative of the phase
is bounded, since by~\eqref{eq:p8-f-expansion} and~\eqref{eq:p8-tn}
\begin{equation}\label{eq:p8-phase-speed}
 \partial_{x} \varphi_{n}=-\frac{\rho}{\varepsilon_{0}}\,\partial_{\varepsilon}\vartheta( t_{n}, \varepsilon ) \sim \frac{4 \rho t_{n}}{ 3 \varepsilon_{0}} \longrightarrow \frac{4 \alpha}{3}
\end{equation}
uniformly in the range of fields. This proves~\eqref{eq:tuned-crossing}.

\smallskip\noindent\emph{Part 4: exact crossings for one potential.}
We need a single choice of the weights that gives a crossing
at~$x = 0$ for every~$h_{n}.$ The leading terms in~\eqref{eq:tuned-crossing} cancel at~$x = 0$ for~\(c_{n} = 1.\) The
errors depend on all weights at once, so we solve for the sequence~\(c = ( c_{n} )\) by a fixed point argument. Put
\begin{equation*}
 \mathcal {C} = \prod_{n \geq n_{0}}\left [\tfrac {1}{2}, \tfrac {3}{2}\right ],
 \qquad \mathcal{T}_{n}( c ) = c_{n} + g_{n}( 0;c ), \qquad c \in \mathcal {C},
\end{equation*}
where~\begin{math} g_{n}( \,\cdot\,;c ) \end{math} is the function in~\eqref{eq:tuned-crossing} for the weights~$c.$ A fixed point of~\(\mathcal{T} = ( \mathcal{T}_{n} )\) is a sequence with~\(g_{n}( 0;c ) = 0\) for all~$n.$

\emph{$\mathcal{T}$ maps~$\mathcal{C}$ to itself.} We have~\(R_{n}( 0 ) = 1\) by the choice of~$a_{n}$ in~\eqref{eq:p8-choice-an} and~\(\cos\varphi_{n}( 0 ) = 1\) by the choice of~$t_{n}.$ By~\eqref{eq:tuned-crossing}, \begin{math} g_{n}( 0;c ) = 1 - c_{n} + o( 1 ), \end{math} so
\begin{math} \sup_{c \in \mathcal{C}}|\mathcal{T}_{n}( c ) - 1|=o( 1 ). \end{math} Increasing~$n_{0}$
we obtain~\(\mathcal{T}( \mathcal{C} ) \subset \mathcal{C}.\)

\emph{Each~$\mathcal{T}_{n}$ is continuous in the product topology.} Coordinatewise convergence of the weights implies uniform convergence of the
potentials, because the tails of the series for~$ W $ are uniformly small.
For fixed~\(h_n\) the min--max principle bounds the change in either
energy by the sup norm of the change in~$W.$ The denominator~\(4b_{*}m_n\)
in~\eqref{eq:tuned-crossing} is independent of~\begin{math} c. \end{math}

\emph{Existence.} Consider the sets
\begin{equation*}
 \mathcal{C}_N=\{c\in\mathcal{C}\colon
 \mathcal T_n(c)=c_n\text{ for }n_0\leq n\leq N\},\qquad N\geq n_0.
\end{equation*}
They are closed by continuity and nested. They are nonempty: set~\(c_n=1\)
for~$ n>N $ and apply Brouwer's theorem to the continuous map~\begin{math} ( c_{n_0}, \ldots, c_N )\mapsto( \mathcal{T}_{n_0}( c ), \ldots, \mathcal{T}_N( c ) ) \end{math} of the finite
cube~\begin{math} [1 / 2, 3 / 2]^{N - n_{0} + 1} \end{math} into itself. Since~$\mathcal{C}$ is compact by Tychonoff's theorem, there is a point~\begin{math} c \in \bigcap_{N \geq n_{0}}\mathcal{C}_{N}. \end{math}
For it~\(g_{n}( 0;c ) = 0\) for all~$n \geq n_{0}$ and~\begin{math} c_{n} = \mathcal{T}_{n}( c )\to1. \end{math} We fix this~$c$ and the corresponding~$W.$

\smallskip\noindent\emph{Part 5: no earlier crossing, simplicity and the count.}

\smallskip\noindent\emph{Step 5.1: the function~$R_{n}.$}
Let first~\(\varepsilon \leq M \varepsilon_{0},\) that is~\begin{math} -L_{h} \leq x \leq ( M - 1 )L_{h}. \end{math} By~\eqref{eq:p8-unperturbed} and~\eqref{eq:p8-choice-an},
\[
 \log R_n=\log C_h-\frac{T-D}h+\frac{F(t_n)-D}h+\text{const} .
\]
We differentiate the three terms with~\begin{math} \partial_{x} = ( h\rho / \varepsilon_{0} )\partial_{\varepsilon}. \end{math} The first gives~\begin{math} \mathcal{O}( \varepsilon_{0} / ( \varepsilon_{\rho} L_{h} ) ) = o( 1 ). \end{math} The second gives
\begin{equation*}
 -\frac\rho{\varepsilon_{0}}\,\partial_{\varepsilon}( T - D )=-\left ( \frac{4}{3} + o( 1 )\right )\frac\varepsilon{\varepsilon_{0}}=-\left ( \frac{4}{3} + o( 1 )\right )\left ( 1 + \frac x{L_{h}}\right ).
\end{equation*}
For the third, \(F( y ) - D\) depends on the field only through a term~\(\varepsilon^{2}y^{2}\) times a smooth function, by evenness in~$y$ and~$\varepsilon.$ So
\begin{math} \partial_{\varepsilon} \left ( F \left ( t_{n} \right ) - D \right ) = \mathcal {O} \left ( \varepsilon t_{n}^{2}
\right ) \end{math}
and this term gives~\begin{math} \mathcal{O}( \rho\varepsilon t_{n}^{2} / \varepsilon_{0} ) = o( 1 ). \end{math} Together
\begin{equation*}
  \partial_{x} \log R_{n} = - \left ( 4 / 3 + o \left ( 1 \right ) \right ) \left ( 1 + x / L_{h} \right )
    + o \left ( 1 \right ), \qquad R_{n} \left ( 0 \right ) = 1.
\end{equation*}
The mean of~\(1 + x / L_{h}\) between zero and~$x$ is
\begin{math} 1 + x / \left ( 2 L_{h} \right ) \geq 1 / 2 \end{math} in this range, so after integration the last error can be included in the first one,
\begin{equation}\label{eq:p8-log-rn}
 \log R_{n} \left ( x \right )=- \left ( 4 / 3 + o \left ( 1 \right ) \right ) x \left ( 1 + x/
\left ( 2 L_{h} \right ) \right ).
\end{equation}
Thus~\begin{math} R_{n}( x ) \geq \mathrm{e}^{|x|/2} \end{math} for~$x<0$ and~\begin{math} R_{n}( x ) \leq \mathrm{e}^{-x / 2} \end{math} for~$x>0$ if~$n$ is large. In particular~\(R_{n} \to \infty\) for~$x \to - \infty$ and \begin{math} R_{n}, \partial_{x} R_{n} \to 0 \end{math}
for~\(x \to + \infty,\) uniformly in~$n,$ as~\begin{math} \partial_{x}R_{n} = R_{n}\cdot\mathcal{O}( M ). \end{math}

Now let~\begin{math} M\varepsilon_{0} \leq \varepsilon \leq c_{0}\sqrt\rho. \end{math} The bound~\eqref{eq:unperturbed-interaction} holds with the same~$C, \kappa$ for all small~$\rho$ and~\(\varepsilon \leq c_{0}\sqrt\rho,\) by the end of Step 3 of the proof of Proposition~\ref{prop:flat-count}. With~\eqref{eq:p8-mn-lower} it gives
\begin{math} 0 \leq |R_{n}| \leq Ch^{1 - 2m}\mathrm{e}^{C_{1}L_{h} - c'/h} \end{math} with~$C_{1}$ independent of~$M$ and~\begin{math} c'=\kappa\min( \varepsilon^{2} / \rho, \varepsilon^{2m / ( 2m - 1 )} ). \end{math} The two functions in the minimum increase in~$\varepsilon,$
and at~\(\varepsilon = M\varepsilon_{0}\ll\varepsilon_{\rho}\) the first one is the smaller, since~\begin{math} \varepsilon^{2} / \rho \leq \varepsilon^{2m / ( 2m - 1 )} \end{math} is equivalent to~\begin{math} \varepsilon \leq \rho^{( 2m - 1 ) / ( 2m - 2 )} \asymp \varepsilon_{\rho}. \end{math}
Hence~\begin{math} c' / h \geq \kappa M^{2}\varepsilon_{0}^{2} / ( \rho h ) = \kappa M^{2} L_{h} \end{math} throughout. We choose~$M$ with~\begin{math} \kappa( M - 1 )^{2}>2C_{1}. \end{math} Then~\begin{math} R_{n} = \mathcal{O}( h^{1 - 2m}\mathrm{e}^{-C_{1}L_{h}} ) = \mathcal{O}_{N}( h^{N} ), \end{math} even for~\(\varepsilon \geq ( M - 1 )\varepsilon_{0}.\) Its
derivative is~$o( 1 )$ by the argument of Step 3.2 applied to~$R_{n}$ on discs of radius~$\varepsilon_{0}$ about these fields, whose
real diameters lie in~\(\varepsilon \geq ( M - 1 )\varepsilon_{0}.\)

\smallskip\noindent\emph{Step 5.2: the limit function.}
Since~\begin{math} \varphi_{n} \left ( 0 \right ) \in 2 \pi \mathbb{Z}, \end{math}
\(\partial_{x} \varphi_{n} \to 4 \alpha / 3\) and~\(c_{n}\to1,\) the formula~\eqref{eq:tuned-crossing} and~\eqref{eq:p8-log-rn} give, locally
in~$C^{1},$
\begin{equation*}
  g_{n} \left ( x \right ) \longrightarrow g_{\infty}( x ) = \mathrm{e}^{-4 x / 3} - \cos \left ( 4 \alpha x / 3 \right ).
\end{equation*}
The limit is positive for~$x < 0.$ We show that its zeros in~$x\geq0$ are simple. At a zero the cosine is positive. On each interval where the
cosine is positive write
\begin{equation*}
 g_{\infty} = \mathrm{e}^{-4x / 3}\left ( 1 - \mathrm{e}^{\psi}\right ), \qquad \psi( x ) = 4 x / 3 + \log \cos \left ( 4 \alpha x / 3 \right ).
\end{equation*}
So the zeros of~$g_{\infty}$ are those of~$\psi,$ with the same multiplicity. The function~$\psi$ is strictly concave and tends to~$-\infty$ at both ends of the interval. At the
center~\begin{math} x_{k} = 3 \pi k / \left ( 2 \alpha \right ) \end{math} it has the value~\(4 x_{k} / 3\) and the slope~$4 / 3.$ For~$k \geq 0$ its maximum is therefore
positive. A strictly concave function with positive maximum has exactly two zeros in such an interval, and its derivative does not vanish there. In particular~\begin{math} g_{\infty}'( 0 )=-4 / 3. \end{math}

\smallskip\noindent\emph{Step 5.3: conclusion.}
\emph{No earlier crossing.} Choose~$X_{0}$ so large that~\(R_{n}( x )\geq2\) for~\(-L_{h} \leq x \leq - X_{0}\) and large~$n.$ Then~\(g_{n}>0\) there by~\eqref{eq:tuned-crossing}. Since~\(g_{n}( 0 ) = 0\) and~\(g_{n}' \to g_{\infty}'\) uniformly near zero with~\(g_{\infty}'( 0 )<0,\) there is~$\delta>0$ such
that~$g_{n}$ is strictly decreasing on~\([-\delta, \delta]\) for large~$n.$ So~$x = 0$ is a simple zero, and~\(g_{n}>0\) on~\([-\delta, 0 ).\) On~\([-X_{0},-\delta]\) the limit is bounded below by a
positive constant, hence so is~$g_{n}.$ Thus the first positive crossing at~\(h = h_{n}\) is exactly at~\(\varepsilon_{0}( h_{n} ).\)

\emph{Simplicity.} On a bounded interval~\([0, X_{1}]\) with~\(g_{\infty}( X_{1} )\neq0\) convergence in~$C^{1}$ and simplicity of the zeros of~$g_{\infty}$ imply that~$g_{n}$ has only simple zeros for large~$n,$ one near each zero of~$g_{\infty}.$ By Step 5.1 we can choose~$X_{1}$
so large that~\begin{math} |R_{n}|+|\partial_{x}R_{n}| \end{math} is as small as we like for~$x \geq X_{1}$ and large~$n.$ There
\[
 g_n=-\cos\varphi_n+\text{(small in }C^1),\qquad \alpha\leq\partial_x\varphi_n\leq2\alpha .
\]
Where~\(|\cos\varphi_{n}|\geq1 / 2\) there is no zero. Where~\(|\cos\varphi_{n}|\leq1 / 2\) we have~\begin{math} |\sin\varphi_{n}| \geq \sqrt3 / 2, \end{math} so~$g_{n}$ is strictly monotone. As in the argument
for~\eqref{eq:cosine-law} there is exactly one zero while~$\varphi_{n}$ runs through an interval~\begin{math} [l\pi,( l + 1 )\pi], \end{math} $l \in \mathbb{Z},$ and it is simple.

\emph{Count.} Let~\begin{math} x( E ) = ( E - \varepsilon_{0} )\varepsilon_{0} / ( h\rho ) \to \infty. \end{math} The number of zeros in~\([0, X_{1}]\) is bounded. Beyond~$X_{1}$ it is~\begin{math} ( \varphi_{n}( x( E ) ) - \varphi_{n}( X_{1} ) ) / \pi + \mathcal{O}( 1 ). \end{math} By~\eqref{eq:p8-phase-speed} the total is
asymptotic to
\begin{equation*}
 \frac{4\alpha}{3\pi}\,x( E ) = \frac{4 \alpha \left ( E - \varepsilon_{0} \right ) \varepsilon_{0} }{ 3 \pi h \rho },
\end{equation*}
which completes the proof.
\end{proof}

\smallskip\noindent\emph{Finite regularity at the transition.}
How much regularity do we need to locate the first crossings? We keep~\(p, L, t\)
from~\eqref{eq:transition-scales}--\eqref{eq:transition-phase} and
put~\begin{math} \mathcal{L}_{h} = \log \left ( 1 / h \right ). \end{math} For~\(0 \leq t \leq \kappa_{m}\) let
\(b = b \left ( t \right )\) be the smallest nonnegative solution of
\begin{math} t = b - \left ( -1 \right )^{m} b^{p - 1}, \end{math} so that~$\mathrm{i}b$ is a critical point of~$P_{t}.$ Substituting this expression for~$t$
in~\begin{math} P_{t}( \mathrm{i}b ) = ( -1 )^{m}b^{p} / p - b^{2} / 2 + tb \end{math} gives the critical value on the imaginary axis,
\begin{equation*}
  D \left ( t \right ) = P_{t} \left ( \mathrm{i} b \right ) = b^{2} / 2 - \left ( -1 \right )^{m} \left (
    1 - 1 / p \right ) b^{p}, \qquad D' \left ( t \right ) = b \left ( t \right ), \qquad D_{*} = D
    \left ( \kappa_{m} \right ).
\end{equation*}
For the derivative only the explicit dependence of~$P_{t}$ on~$t$ contributes, since~$\mathrm{i}b$ is stationary, and~\begin{math} \partial_{t}P_{t}( z )=-\mathrm{i}z. \end{math}
Thus~$D$ increases from zero to~$D_{*}.$ At the transition we have to compare the exponential
factor~\(\exp \left ( -L D_{*} \right )\) with the Taylor remainder of order~\(h^{\alpha / p}\) up
to logarithmic factors. For~$m = 2$ we have~\begin{math} b( \kappa_{2} ) = 1 / \sqrt3, \end{math} so~\begin{math} D_{*} = 1 / 6 - 1 / 12 = 1 / 12, \end{math} and~\(L = U^{2}.\) Equality of~\(\mathrm{e}^{-U^{2} / 12}\) and~\(h^{\alpha / 4}\) occurs
at~\(U^{2} = 3 \alpha \mathcal{L}_{h}.\)

\begin{proposition}\label{prop:finite-airy}
Assume (H1)--(H5) with~$V_{\rho}$ jointly~\(C^{p, \alpha}\) and \(F \in C^{0, \alpha}\) near the
closed reference arc, \(0 < \alpha \leq 1.\) Let~$U \to + \infty$ and
set~\begin{math} \ell_{*} = \alpha / \left ( p D_{*} \right ). \end{math}
If~\(\limsup L / \mathcal{L}_{h} < \ell_{*},\) the conclusions of Theorem~\ref{thm:log-window}
hold. For even~$m$ the expansion in~\eqref{eq:higher-first} continues to all orders
in~\(L^{-1 / 3},\) in particular giving~\eqref{eq:airy-correction} when~$m = 2.$

If~\(L = \ell \mathcal{L}_{h},\) \(\ell \geq \ell_{*}\) fixed, define~$t_{\ell}$
by~\begin{math} D \left ( t_{\ell} \right ) = \alpha / \left ( p \ell \right ) \end{math}
on~\(\left [ 0, \kappa_{m} \right ].\) Every sequence of positive crossings
satisfies~\(\liminf t \geq t_{\ell}.\) This bound is attained by the first crossing of
\begin{equation}\label{eq:finite-example}
  V_{\rho} \left ( x, y \right ) - \left ( -1 \right )^{m} d \chi \left ( x, y \right ) \left \lvert y
    \right \rvert^{p + \alpha}, \qquad 0 < d < 1,
\end{equation}
with~$V_{\rho}$ as in~\eqref{polynomial} for~$c = 2.$ Here~\(0 \leq \chi \leq 1\) is smooth, even
in each variable, compactly supported in~\(\left \lvert y \right \rvert < 1\) and one near the
segment joining the wells. For any fixed~\(C_{0} > 1\) there is exactly one crossing on
\(0 < t \leq C_{0} \kappa_{m},\) simple, if~\(\ell > \ell_{*},\) or if \(\ell = \ell_{*}\) and~$m$
is even.

For~\(\ell = \ell_{*}\) and odd~$m$ the number in this interval grows like a positive constant
times~$\log L,$ given at the end of the proof.

For even~$m$ put
\begin{equation*}
  c = \big( \left ( p - 2 \right ) / \left ( 2 b_{m} \right ) \big )^{1 / 3}, \quad \zeta = \left ( t -
    \kappa_{m} \right ) L^{2 / 3} / c, \quad B = b_{m} c L^{1 / 3}, \quad \zeta_{*} = \left ( \alpha
    \mathcal{L}_{h} / p - L D_{*} \right ) / B.
\end{equation*}
If~\(\liminf \zeta_{*} > \zeta_{j},\) the first~$j$ crossings are simple and have the expansion
above. If~\(\zeta_{*} \to a \in \mathbb{R},\) every sequence of positive crossings
satisfies~\begin{math} \liminf \zeta \geq \min \left ( a, \zeta_{1} \right ). \end{math} This too is sharp.
In~\eqref{eq:finite-example} let~$j$ count the Airy zeros~\(\zeta_{k} < a.\) After those~$j$
simple crossings, all further zeros in the same field range satisfy~$\zeta \to a.$ There is
one more simple crossing for even~$j$ and none for odd~$j,$ except when~$j$ is odd
and~\(a = \zeta_{j + 1}.\) Then two simple zeros, one double zero and no further zero are all
possible.
\end{proposition}

\begin{proof}
The normalized signed gap is the Fourier integral~$F_{U}$ of~\eqref{quartic} plus an error of
size~\(h^{\alpha / p}\) up to powers of~\(\log ( 1 / h ).\) For fields below the transition the integral
is positive and of size~\(\mathrm{e}^{-L D ( t )}\) up to powers of~$L.$ As long as this exceeds the
error there is no crossing. This comparison gives the constant~$\ell_{*}$ and the lower bounds. To
show that the bounds are attained we compute the error for the example~\eqref{eq:finite-example} to
leading order. It is negative relative to~$F_{U}$ and decays only like a power of~$L,$ so the
crossing sits where the exponential~\(\mathrm{e}^{-L D ( t )}\) drops below it. The order of the steps is:
the absolute error (Steps 1--3), the lower bounds (Steps 4--6), the correction in the example (Steps
7--8), and the count of its crossings for~\(\ell > \ell_{*},\) for even~$m$ at the transition, and for
odd~$m$ at the transition (Steps 9--14).

\smallskip\noindent\emph{Notation.} We use~\(p = 2 m,\) \(a_{\rho}, \varepsilon_{\rho}, L\)
from~\eqref{eq:transition-scales} and the phase~$P_{t}$ from~\eqref{eq:transition-phase}. As
before~$\mathcal L_h=\log (1/h),$ and~\begin{math} b (t) \end{math} is the smallest nonnegative solution
of~\begin{math}t = b - ( -1 )^{m} b^{p - 1}.\end{math} Moreover
\[
  D (t)=P_t (\mathrm i b (t)),\qquad D' (t)=b (t),\qquad D_*=D (\kappa_m).
\]
Write~\begin{math} \delta=h^{1/p}, \end{math} the transverse scale for~$p=2 m.$ From the definitions of~\begin{math} U, \end{math}
\begin{math} \Lambda \end{math} and~\(L\) we have
\begin{equation*}
  U = L^{1 - 2 / p}, \qquad \Lambda = L^{1 - 1 / p} t, \qquad \rho = q_{2 m}^{2 / p} \delta^{p - 2} U,
    \qquad \varepsilon = \frac{q_{2 m}^{1 / p}}{M_{*}}\,\delta^{p - 1} \Lambda .
\end{equation*}
In the whole proof~$L \to \infty,$ \(L = \mathcal{O} ( \mathcal{L}_{h} )\)
and~\(0 \leq t \leq C_{0} \kappa_{m},\) so~$U$ and~$\Lambda$ are at most~\(C \mathcal{L}_{h}.\) The
letter~$C_{1}$ denotes an exponent of~$\mathcal{L}_{h}$ that may increase from line to line.

\smallskip\noindent\emph{The absolute error.}
For~\(L = \mathcal{O} \left ( \mathcal{L}_{h} \right )\) and~\(0 \leq t \leq C_{0} \kappa_{m}\) we claim
\begin{equation}\label{eq:finite-airy-error}
  \mathcal{G}_{h} = \frac{\mathrm{e}^{S_{\rho} / h} \Delta_{h}^{\mathrm{sgn}}}{\delta K_{h} \left (
    \rho \right )} = F_{U} \left ( \Lambda \right ) + \mathcal{O}_{C^{2}_{\Lambda}} \left ( \delta^{\alpha}
    \mathcal{L}_{h}^{C_{1}} \right )
\end{equation}
for some~$C_{1},$ where~$K_{h}$ is given by~\eqref{eq:quartic-prefactor}. The proof takes three steps.

\smallskip\noindent\emph{Step 1: the section minimum~\(f ( r, \rho )\) to finite order.}
We show that for small~$r$ and~$\rho > 0$
\begin{equation}\label{eq:p9-section-taylor}
  f ( r, \rho ) - S_{\rho} = \frac{\rho r^{2}}{2} + \frac{q_{2 m} r^{p}}{p} + \mathcal{O} \left ( \rho^{2}
    r^{2} + \rho r^{4} + \rho^{\alpha} r^{p} + \left \lvert r \right \rvert^{p + \alpha} \right ).
\end{equation}

We first need the joint~\(C^{p - 2, \alpha}\) regularity of~\(D^{2} d_{ \pm }\) in~\(( x, \rho ).\) Recall
from \S\ref{sec:distance-from-one-well} that~\begin{math} \nabla d ( x ) = \dot{z}_{x} ( 0 ), \end{math} where~$z_{x}$ is the
minimizing arc from the well~\(a = a ( \rho )\) to~$x,$ and that~\(z_{x} - a\) is found by applying the
implicit function theorem to the map~$\mathcal{F}_{a}.$ The only nonlinear term of this map is
\begin{equation*}
  \nabla V_{\rho} \left ( a + u \right ) = \int_{0}^{1} D^{2} V_{\rho} \left ( a + s u \right )
    u\,\mathrm{d} s .
\end{equation*}
Here we used~\(\nabla V_{\rho} ( a ) = 0.\) Since~\(D^{2} V_{\rho}\) is jointly~\(C^{p - 2, \alpha},\)
composition with it is a~\(C^{p - 2, \alpha}\) map from bounded sets of~$L^{\infty}$ to~$L^{\infty}.$
On the half-line~\(H^{2} \subset L^{\infty},\) and the remaining factor~$u$ is in~$L^{2}.$ Therefore
the display defines a~\(C^{p - 2, \alpha}\) map from~$H^{2}$ into~$L^{2},$ jointly with~$\rho.$ The
implicit function theorem gives the same regularity
for~\begin{math} ( x, \rho ) \mapsto z_{x} - a \in H^{2}. \end{math} To gain one more derivative in~$x,$ recall that
\begin{equation*}
  D_{x} z_{x} = L_{x}^{-1} \left ( 0, \cdot \right ), \qquad L_{x} u = \big( -\ddot{u} + \tfrac{1}{2} D^{2}
    V_{\rho} ( z_{x} ) u, \, u ( 0 ) \big ).
\end{equation*}
The coefficient~\(D^{2} V_{\rho} ( z_{x} )\) is a~\(C^{p - 2, \alpha}\) function of~\(( x, \rho )\) with
values in~$L^{\infty}.$ Inversion of a bounded operator is a smooth operation, so~\(D_{x} z_{x}\)
is~\(C^{p - 2, \alpha}\) with values in~$H^{2}.$ The trace of the time derivative at~$s = 0$ is bounded
on~$H^{2}.$ Applying it to~\(D_{x} z_{x}\) gives~\(D^{2} d ( x )\)
by~\eqref{eq:gradient-of-distance}, which proves the claim.

Next we pass to~$f.$ In the notation of \S\ref{sec:second-jacobi-field},
\begin{math} \psi_{\rho} ( r, y ) = ( d_{-} + d_{+} ) ( x_{*} + r e + y ) \end{math}
and~\(f (r,\rho)=\psi_\rho (r,Y (r,\rho)),\) where~\(Y\) solves~\(\psi_{y} ( r, Y ) = 0\) (we drop
the index~$ \rho $ of~\(\psi\)). Since~\(\psi_y\) is~\begin{math} C^{p-2,\alpha} \end{math}
and~$\psi_{y y}$ is close to~$B_* > 0,$ the implicit function theorem
gives~\begin{math} Y \in C^{p-2,\alpha}. \end{math} Differentiating~\(f,\) the term~\begin{math} \psi_y Y_r \end{math} vanishes. Differentiating
\begin{math} \psi_{y} \left ( r, Y \left ( r, \rho \right ) \right ) = 0 \end{math} gives~\begin{math} Y_{r} = -\psi_{y y}^{-1} \psi_{y r}. \end{math}
Hence on~\(y = Y \left ( r, \rho \right )\)
\begin{equation*}
  f_{r} = \psi_{r}, \qquad f_{r r} = \psi_{r r} - \psi_{r y} \psi_{y y}^{-1} \psi_{y r} \in C^{p -
    2, \alpha}.
\end{equation*}
For~$n = 2$ there is no variable~$y$ and~\(f_{r r} = \psi_{r r}.\)

It remains to read off the Taylor coefficients at~$r = 0.$ The function~$f$ is even in~$r,$ so only
even derivatives occur.
\begin{itemize}
\item \emph{Order two.} For fixed~$\rho$ divide the expansion~\eqref{eq:section-expansion} of~$f$
by~$r^{2}$ and let~$r \to 0.$ This gives~\begin{math} f_{r r} ( 0, \rho ) = \rho + o ( \rho ). \end{math}
Since~\(p - 2 \geq 2,\) the function~\(\rho \mapsto f_{r r} ( 0, \rho )\) is~$C^{2},$ and its remainder
is therefore~\(\mathcal{O} ( \rho^{2} ).\)
\item \emph{Orders~\(4, \ldots, p - 2.\)} At~$\rho = 0$ the same expansion
reads~\begin{math} f ( r, 0 ) = S_{*} + q_{2 m} r^{p} / p + o ( r^{p} ). \end{math} So these derivatives vanish
at~\(\left ( 0, 0 \right ).\) The derivative~\begin{math} \partial_{r}^{2 j} f = \partial_{r}^{2 j - 2} f_{r r} \end{math}
is~\(C^{p - 2 j, \alpha}\) with~\(p - 2 j \geq 2.\) Hence~\begin{math} \partial_{r}^{2 j} f ( 0, \rho ) = \mathcal O ( \rho ). \end{math}
\item \emph{Order~$p.$} Here~\(\partial_r^p f\) is only~\begin{math} C^{0,\alpha}, \end{math} with
value~\begin{math} ( p - 1 )!\,q_{2 m} \end{math} at the origin. It varies
by~\begin{math} \mathcal O (\rho^\alpha+\left\lvert r \right\rvert^\alpha). \end{math}
\end{itemize}
Taylor's formula in~$ r $ with the derivative of order~\begin{math} p \end{math} in the remainder now
gives~\eqref{eq:p9-section-taylor}. For~$p=4$ the second item is empty.

\smallskip\noindent\emph{Step 2: the integrand on the section.}
We insert Step~1 in the integral~\eqref{eq:current-on-section} over the section and collect the errors.
In that integral put
\begin{equation*}
  r = \delta x / q_{2 m}^{1 / p}, \qquad X = X_{\rho} \left( r \right) + \sqrt{h} Z, \qquad x \in
    \mathbb{R},\ Z \in \mathcal{E} .
\end{equation*}
Here~\(X_{\rho} ( r )\) is the minimum point on the section and~$\mathcal{E}$ is the space of the
remaining~$n - 2$ directions, see \S\ref{sec:second-jacobi-field}. We let~$\Lambda$ vary in complex discs
of radius one about real values, and consider first the
region~\begin{math} \left \lvert x \right \rvert + \left \lvert Z \right \rvert \leq \mathcal{L}_{h}. \end{math}

\emph{(a) The factor~\(1 + r_{h}.\)} Here the scaled field~$\lambda$ is not bounded, as~$L \to \infty.$ We therefore
use the bound~\eqref{eq:p4-rh}, which only requires~$\varepsilon / \sqrt{h}$ to be small,
\begin{equation*}
  \left\lvert r_{h} \right\rvert \leq C \left( s_{h} + \left\lvert z \right\rvert^{2} \right), \qquad
    z = \varepsilon / \sqrt{h} \in \mathbb{C},\ \left\lvert z \right\rvert \leq 1,
\end{equation*}
uniformly in~$\rho.$
Now~\begin{math} \varepsilon / \sqrt{h} = \mathcal{O} \left ( \delta^{p - 1 - p / 2} \Lambda \right ) = \mathcal{O} \left ( \delta^{p / 2 -
1} \mathcal{L}_{h} \right ) \end{math} tends to zero, also for complex~$\Lambda$ in the unit discs. Moreover~\(D^{2} V_{\rho}\)
is Lipschitz and~\(F \in C^{0, \alpha},\) so we may take~\(s_{h} = C h^{\alpha / 2}.\) Therefore
\begin{math} r_{h} = \mathcal{O} \left ( h^{\alpha / 2} + \delta^{p - 2} \mathcal{L}_{h}^{2} \right ). \end{math} Since~$p \geq 4,$
we have~\begin{math} h^{\alpha / 2} = \delta^{p \alpha / 2} \leq \delta^{2 \alpha} \end{math} and~\(\delta^{p - 2} \leq \delta^{2}.\)

\emph{(b) The electric exponent.} Since~\(h = \delta^{p},\) the two leading terms
of~\eqref{eq:p9-section-taylor} divided by~$h$ are exactly~\(U x^{2} / 2\) and~\(x^{p} / p.\) By the formula
for~$\rho,$ the four errors divided by~$h$ are bounded by constants times
\begin{equation*}
  \rho U x^{2}, \qquad U x^{2} r^{2}, \qquad \rho^{\alpha} \left \lvert x \right \rvert^{p}, \qquad
    \delta^{\alpha} \left \lvert x \right \rvert^{p + \alpha}.
\end{equation*}
Here~\(\rho = \mathcal{O} ( \delta^{2} \mathcal{L}_{h} )\) and~\(r = \mathcal{O} ( \delta \mathcal{L}_{h} ),\) so each
is~\begin{math} \mathcal{O} ( \delta^{\alpha} \mathcal{L}_{h}^{C_{1}} ). \end{math} In the transverse directions
Taylor's formula at the minimum~\(y = Y ( r, \rho )\) gives
\begin{equation*}
  \frac{( d_{-} + d_{+} ) ( X ) - f ( r, \rho )}{h} = \tfrac{1}{2} Z \cdot B_{*} Z + \mathcal{O} \left ( \left (
    \left \lvert r \right \rvert + \rho + \sqrt{h} \left \lvert Z \right \rvert \right ) \left \lvert Z
    \right \rvert^{2} \right ),
\end{equation*}
since the Hessian~$\psi_{y y}$ is Lipschitz in~\(( r, y, \rho )\) and equals~$B_{*}$ at the origin. The
error is~\begin{math} \mathcal{O} ( \delta \mathcal{L}_{h}^{C_{1}} ). \end{math}

\emph{(c) The magnetic phase.} Recall~\(\Theta = \theta_{-} - \theta_{+}.\)
By~\eqref{eq:skew-symmetry}, \begin{math} \nabla \theta_{ \pm } = A - \mathsf{R}_{ \pm } \nabla d_{ \pm }, \end{math} so~$A$ cancels
in~$\nabla \Theta.$ In the integral defining~$\mathsf{R} ( x )$ the factor~\(F ( z_{x} )\) is~$\alpha$-H\"older
in~\(( x, \rho )\) uniformly in the time variable, and~\(D_{x} z_{x}\) is Lipschitz in~\(( x, \rho )\) with
values in~$L^{2}.$ By the Cauchy--Schwarz inequality~$\mathsf{R}$ is~$\alpha$-H\"older,
hence~\(\nabla \Theta \in C^{0, \alpha}\) jointly with~$\rho.$ The
function~\(r \mapsto \Theta ( X_{\rho} ( r ) )\) is odd, and at~\(r = \rho = 0\) its derivative
is~$-M_{*}$ by~\eqref{eq:section-expansion}. Integrating the derivative from zero gives
\begin{equation*}
  \Theta \left ( X_{\rho} \left ( r \right ) \right ) = -M_{*} r + \mathcal{O} \left ( \left \lvert r \right \rvert
    \left ( \left \lvert r \right \rvert + \rho \right )^{\alpha} \right ).
\end{equation*}
By the formula for~$\varepsilon$ we have~\(\varepsilon M_{*} r / h = \Lambda x\) exactly. The error
contributes~\begin{math} \mathcal{O} ( \left \lvert \Lambda x \right \rvert ( \left \lvert r \right \rvert + \rho )^{\alpha} ) = \mathcal{O} (
\delta^{\alpha} \mathcal{L}_{h}^{C_{1}} ) \end{math} to the exponent. The displacement~$\sqrt{h} Z$
changes~$\varepsilon \Theta / h$
by~\begin{math} \mathcal{O} ( \varepsilon \left \lvert Z \right \rvert / \sqrt{h} ) = \mathcal{O} ( \delta \mathcal{L}_{h}^{2} ), \end{math} by~(a).

Combining (b) and (c), the exponent after extracting~\(\mathrm{e}^{-S_{\rho} / h}\) is
\begin{equation*}
  -Q \left ( x \right ) - \tfrac{1}{2} Z \cdot B_{*} Z + \mathcal{O} \left ( \delta^{\alpha} \mathcal{L}_{h}^{C_{1}}
    \right ), \qquad Q \left ( x \right ) = x^{p} / p + U x^{2} / 2 - \mathrm{i} \Lambda x .
\end{equation*}

\emph{(d) The amplitudes.} The measure in~\eqref{eq:current-on-section}
contains~\begin{math} u_{-} u_{+} = h^{-n / 2} \mathrm{e}^{-( d_{-} + d_{+} ) / h} b_{-, h} b_{+, h}. \end{math} At zero field
only the modulus of~\(D^{2} V_{\rho}\) enters, and it is Lipschitz. Lemma~\ref{lem:amplitude-estimates}
therefore gives~\begin{math} b_{h} = b_{0} + \mathcal{O} \left ( \sqrt{h}\,\mathcal{L}_{h} \right ), \end{math} the logarithm coming
from the first integral in the error bound there. The limit~$b_{0}$ in~\eqref{fr:eq:dini-limit-weight}
is~\(C^2.\) To see this, differentiate twice under the time integral. The
function~\(\Delta d\) is~\begin{math} C^2 \end{math} by Step~1, so we only need that the first two derivatives of the
flow~$X_{s}$ decay exponentially. For~$D X_s$ this is~\eqref{eq:contraction-of-flow}.
Differentiating~$\dot X_s=-2 \nabla d (X_s)$ twice in~\begin{math} x \end{math} gives a linear equation
for~\(D^{2} X_{s},\)
\begin{equation*}
  \partial_{s} D^{2} X_{s} + 2 D^{2} d ( X_{s} ) D^{2} X_{s} = -2 D^{2} \left ( \nabla d \right ) \left ( X_{s}
    \right ) \left [ D X_{s}, D X_{s} \right ], \qquad D^{2} X_{0} = 0 .
\end{equation*}
Its homogeneous solutions decay like~\(\mathrm{e}^{-c s}\) and its right hand side
like~\(\mathrm{e}^{-2 c s}.\) By variation of constants~\(D^{2} X_{s}\) decays exponentially too.
So the amplitudes and the normal derivative~\begin{math} \partial_{\nu} ( d_{-} - d_{+} ) \end{math} are Lipschitz. In our
region~\begin{math} \left \lvert X - X_{\rho} ( 0 ) \right \rvert = \mathcal{O} ( \delta \mathcal{L}_{h} ), \end{math} hence they vary
by~\(\mathcal{O} \left ( \delta \mathcal{L}_{h} \right ).\) At~\begin{math} X_{\rho} ( 0 ) = \gamma_{\rho} ( 0 ) \end{math} the normal derivative
differs from~\(2 \left \lvert v ( 0 ) \right \rvert,\) its value at~$\rho = 0,$
by~\begin{math} \mathcal{O} ( \rho ) = \mathcal{O} ( \delta^{2} \mathcal{L}_{h} ). \end{math}

\smallskip\noindent\emph{Step 3: integration, and proof of~\eqref{eq:finite-airy-error}.}
Surface measure is~\begin{math} \mathrm{d} \sigma = \left \lvert e \right \rvert q_{2 m}^{-1 / p} \delta\,h^{( n - 2 ) /
2}\,\mathrm{d} x\,\mathrm{d} Z, \end{math} as computed before~\eqref{eq:scaled-section}. The powers of~$h$ in
the measure cancel, since~\begin{math} h \cdot h^{-n / 2} h^{( n - 2 ) / 2} = 1. \end{math} The Gaussian integral in~$Z$
gives~\begin{math} ( 2 \pi )^{( n - 2 ) / 2} / \sqrt{\det B_{*}}. \end{math} Together with the factor~\begin{math} 2 \cdot 2 \left\lvert
v (0) \right\rvert \end{math} and the amplitudes at~\begin{math} X_{\rho} ( 0 ) \end{math} this is exactly~\begin{math} \delta K_h (\rho) \end{math}
by the definition~\eqref{eq:quartic-prefactor}. The remaining integral
is~\begin{math} \int_{\mathbb R} \mathrm e^{-Q (x)}\,\mathrm d x=F_U (\Lambda), \end{math} because
the odd part of~$\mathrm e^{\mathrm i \Lambda x}$ integrates to zero.

We compare with this limit. For~\begin{math} \left\lvert x \right\rvert+\left\lvert Z \right\rvert \le 
\mathcal L_h \end{math} the integrand differs from the limiting one by a relative
error~\(\mathcal O (\delta^\alpha \mathcal L_h^{C_1}).\) The modulus of the limiting integrand is at
most~\begin{math} \exp (-x^{p}/p+\left\lvert x \right\rvert-c \left\lvert Z \right\rvert^{2}),\end{math}
since~\begin{math} \left\lvert \operatorname{Im} \Lambda \right\rvert \le 1, \end{math} and this is integrable. In the rest
of the support of~\begin{math} \chi, \end{math} which we take small,~\eqref{eq:p9-section-taylor} and positivity of~\begin{math}B_*\end{math}
bound the real part of the electric exponent below by~\begin{math} c ( x^{p} + \left \lvert Z \right \rvert^{2} ), \end{math}
while~\begin{math} \left \lvert \operatorname{Im} \varepsilon\,\Theta / h \right \rvert \leq C ( \left \lvert x \right \rvert +
\left \lvert Z \right \rvert ). \end{math} The tails are thus bounded by a polynomial times
\begin{equation*}
  \int_{\left \lvert x \right \rvert + \left \lvert Z \right \rvert > \mathcal{L}_{h}} \exp \left ( -c' \left ( x^{p}
    + \left \lvert Z \right \rvert^{2} \right ) \right )\,\mathrm{d} x\,\mathrm{d} Z = \mathcal{O} \big(
    \mathrm{e}^{-c'' \mathcal{L}_{h}^{2}} \big ),
\end{equation*}
which is smaller than every power of~$h.$ So~\eqref{eq:finite-airy-error} holds without derivatives for
the integral~$\mathcal{J}_{h}$ in place of~\(\Delta_{h}^{\mathrm{sgn}},\) uniformly on the complex unit discs
in~$\Lambda.$ Both sides are holomorphic there. Cauchy's estimate on these discs bounds the first two
derivatives of the error at real~$\Lambda$ by the same quantity. Finally, the difference
of~\(\Delta_{h}^{\mathrm{sgn}}\) and~$\mathcal{J}_{h}$ is~\begin{math} \mathcal{O} ( \mathrm{e}^{-( S_{\rho} + c ) / h} ) \end{math} with its field
derivatives, by the reduction~\eqref{eq:two-level-reduction} to two levels and the interpolation
bound~\eqref{eq:interpolation}. This proves~\eqref{eq:finite-airy-error}.

\smallskip\noindent\emph{The lower bounds.}
We now compare the error in~\eqref{eq:finite-airy-error} with~$F_{U}.$ Put~\(R = L^{1 / p},\)
so~\(\Lambda = L^{1 - 1 / p} t.\) The substitution~$x = R z$ gives
\begin{equation}\label{eq:p9-rescaled}
  F_{U} ( \Lambda ) = R \int_{\mathbb{R}} \mathrm{e}^{-L P_{t} ( z )}\,\mathrm{d} z .
\end{equation}
So the contours constructed for~$P_t$ in \S\ref{sec:higher-threshold} apply, for~\begin{math} m=2 \end{math} as
well. For~\begin{math} m=2 \end{math} one can also use the horizontal lines in~\eqref{eq:shifted-contour}.

\smallskip\noindent\emph{Step 4: no crossing for~\begin{math} D (t) < \alpha \mathcal L_h/(p L). \end{math}}
On compact subsets of~\begin{math} 0 \le t < \kappa_m \end{math} the saddle~\begin{math} \mathrm i b (t) \end{math} is the only minimum of
the real part on the contour, and it is nondegenerate. Gaussian integration there gives
\begin{equation}\label{eq:subcritical-gaussian}
  F_U \left(\Lambda \right) \sim R \left(\frac{2 \pi}{L P_t'' \left(\mathrm i b \left(t
    \right) \right)} \right)^{1/2} \mathrm e^{-L D \left(t \right)}.
\end{equation}
In particular~$F_{U}$ is positive. To compare this with the error~\begin{math}\delta^\alpha
\mathcal L_h^{C_1},\end{math} recall that~\begin{math}\delta = h^{1 / p}\end{math} and~\begin{math} \mathcal{L}_h=\log \left(1/h
\right). \end{math} For~\(L=\ell \mathcal L_h\) the ratio of the two exponential factors is
\[
  \delta^\alpha\,\mathrm e^{L D \left(t \right)}=\exp\! \left[-\mathcal L_h \big(\alpha/
    p-\ell D \left(t \right) \big) \right].
\]
If~\begin{math}\alpha / p - \ell D \lparen t \rparen\end{math} is bounded below by a positive constant, this is a positive power of~\begin{math}h\end{math}
and absorbs every fixed power of~$\mathcal{L}_{h}.$ When the margin vanishes we have to retain the
powers multiplying the exponentials, which we do in Steps 9--14.

Let~$\ell \geq \ell_*.$ Then~\begin{math} \alpha/(p \ell) \le D_*, \end{math} and since~$ D $ increases from zero
to~\begin{math} D_* \end{math} the number~$t_{\ell}$ is well defined. For fixed~\begin{math} \eta > 0 \end{math} the margin is bounded below
on~\([0,t_\ell-\eta].\) So~$\mathcal G_h \sim F_U > 0$ there and there is no
crossing. This proves~\begin{math} \liminf t \ge t_\ell \end{math} for every sequence of positive crossings.

\smallskip\noindent\emph{Step 5: odd~$m$ with~$\limsup L / \mathcal L_h < \ell_*.$}
Now~$\alpha/p-L D_*/\mathcal L_h$ is bounded below by a positive constant. So the error
in~\eqref{eq:finite-airy-error} is~$\mathcal O (h^c)$ even after multiplication
by~\begin{math} \exp \left(L D_{*} \right) \end{math} and by powers of~\(L.\) In \S\ref{sec:higher-threshold} the
crossings for odd~$ m $ were found from the expansion~\eqref{eq:higher-contact} on bounded
intervals of~\(u=L (t-\kappa_m),\) after division by a quantity of
size~\begin{math} R L^{-1/2} \mathrm e^{-L D_*}, \end{math} and from the positivity of the gap
for~$u \rightarrow - \infty.$ An additional error~$\mathcal O (h^c),$ with two derivatives in~\(u,\) changes neither
argument. Hence the conclusions of Theorem~\ref{thm:log-window} hold for odd~\begin{math} m. \end{math}

\smallskip\noindent\emph{Step 6: even~\begin{math} m. \end{math}}
We expand~\(F_U\) near~$\kappa_m$ and then determine for which~$\zeta$ the error is negligible.
Let~\begin{math} A_{0} \left ( \zeta \right ) = \operatorname{Ai} \left ( -\zeta \right ). \end{math} The contour
at~$\mathrm{i} b_{m}$ gives on bounded~$\zeta$ intervals
\begin{equation}\label{eq:finite-profile}
  A_{h} \left ( \zeta \right ) = \frac{c L^{1 / 3}}{2 \pi R} \mathrm{e}^{L P_{t} \left ( \mathrm{i}
    b_{m} \right )} F_{U} \left ( \Lambda \right ) = A_{0} \left ( \zeta \right ) - \frac{P_{t}^{\left ( 4
    \right )} \left ( \mathrm{i} b_{m} \right )}{24 c^{4} L^{1 / 3}} A_{0}^{\left ( 4 \right )} \left (
    \zeta \right ) + \mathcal{O}_{C^{2}} \left ( L^{-2 / 3} \right ).
\end{equation}
To see this, compute the derivatives of~\begin{math} P_{t} ( z ) = z^{p} / p + z^{2} / 2 - \mathrm{i} t z \end{math}
at~$\mathrm{i} b_{m}$ for even~$m.$ Since~\begin{math} ( p - 1 ) b_{m}^{p - 2} = 1 \end{math}
and~\begin{math} \kappa_{m} = b_{m} - b_{m}^{p - 1}, \end{math}
\begin{equation*}
  P_{t}' = -\mathrm{i} ( t - \kappa_{m} ), \qquad P_{t}'' = 0, \qquad P_{t}''' = \frac{\mathrm{i} ( p - 2
    )}{b_{m}} = 2 \mathrm{i} c^{3}, \qquad P_{t}^{( 4 )} = \frac{( p - 2 ) ( p - 3 )}{b_{m}^{2}} .
\end{equation*}
Put~\begin{math} z = \mathrm{i} b_{m} + v / \left ( c L^{1 / 3} \right ) \end{math} and
recall~\begin{math} t - \kappa_{m} = c L^{-2 / 3} \zeta. \end{math} Taylor's formula, which is exact for the polynomial\nobreakspace \(P_{t},\)
becomes
\begin{equation*}
  L \mleft ( P_{t} \lparen z \rparen - P_{t} \lparen \mathrm{i} b_{m} \rparen \mright ) = \mathrm{i} \mleft ( \frac{v^{3}}{3} - \zeta v
    \mright ) + \mathcal{R} \lparen v \rparen , \qquad \mathcal{R} \lparen v \rparen = \sum_{k = 4}^{p} \frac{P_{t}^{\lparen k \rparen } \lparen 
    \mathrm{i} b_{m} \rparen }{k!\,c^{k}}\,L^{1 - k / 3} v^{k} .
\end{equation*}
Every term of\nobreakspace \begin{math} \mathcal {R} \end{math} is a monomial in\nobreakspace \(L^{-1 / 3}\) and\nobreakspace \begin{math} v. \end{math}

The contour of \S\ref{sec:higher-threshold} consists of two rays leaving\nobreakspace \begin{math} \mathrm {i} b_{m} \end{math} downwards at
a small angle\nobreakspace \(\varphi\) to the horizontal, of length\nobreakspace \begin{math} \eta_{0} \end{math} in the variable~\begin{math} z, \end{math} and of a remaining
part on which the real part of\nobreakspace \begin{math} P_{t} - P_{t} \lparen \mathrm{i} b_{m} \rparen \end{math} is bounded below by a positive constant. The
latter contributes\nobreakspace \begin{math} \mathcal{O} \lparen \mathrm{e}^{-c' L} \rparen \end{math} relative to the main term. On the rays the real part of\nobreakspace \begin{math} \mathrm {i} v^{3} / 3 \end{math}
is\nobreakspace \begin{math} \sin \lparen 3 \varphi \rparen \mleft \lvert v \mright \rvert^{3} / 3, \end{math} while\nobreakspace \begin{math} \mleft \lvert v \mright \rvert \leq c \eta_{0} L^{1 / 3} \end{math}
gives
\begin{equation*}
  \mleft \lvert \mathcal{R} \lparen v \rparen \mright \rvert \leq C L^{-1 / 3} \mleft \lvert v \mright \rvert^{4} \leq C' \eta_{0}
    \mleft \lvert v \mright \rvert^{3} .
\end{equation*}
For~\begin{math} \eta_{0} \end{math} small the last bound is at most a quarter of\nobreakspace \begin{math}\sin \lparen 3 \varphi \rparen \mleft \lvert v \mright \rvert^{3}.\end{math}
Now use
\begin{equation*}
  \Big\lvert \mathrm{e}^{-\mathcal{R}} - \sum_{k = 0}^{N} \frac{\lparen -\mathcal{R}\rparen ^{k}}{k!} \Big\rvert \leq 
    \frac{\left\lvert \mathcal{R} \right\rvert^{N + 1}}{\lparen N + 1\rparen !}\,\mathrm{e}^{\left\lvert \mathcal{R}
    \right\rvert} .
\end{equation*}
The right side is\nobreakspace \begin{math} \mathcal{O} \lparen L^{-\lparen N+1\rparen /3} \mleft\lvert v \mright\rvert^{4 \lparen N+1\rparen }\rparen \end{math} times an exponential
absorbed by the cubic term. A derivative in~\begin{math} \zeta \end{math} produces a factor\nobreakspace \begin{math} \mathrm {i} v, \end{math} which is harmless.
So we may integrate termwise to any order in\nobreakspace \begin{math} L^{-1 / 3}. \end{math} The moments~\eqref{eq:airy-moments} express
each term through derivatives of~\(A_0.\) For~\(N = 1\) the term with~\(k=4\)
in~\(\mathcal {R}\) gives the coefficient in~\eqref{eq:finite-profile}, since~\(\lparen -\mathrm{i} \rparen ^{4} = 1.\) The
prefactor is~\(R\) from~\eqref{eq:p9-rescaled} times~\(\mathrm{d} z / \mathrm{d} v = \lparen c L^{1 / 3}\rparen ^{-1}.\)

The Airy zeros are simple. So near each~\(\zeta_{j}\) the function~\(A_h\) has exactly one zero for
large~\(L.\) Substituting a series in~\(L^{-1 / 3}\) for it in the expansion of\nobreakspace \(A_{h}\)
determines each successive coefficient, with multiplier\nobreakspace \(A_{0}' \left ( \zeta_{j} \right ) \neq 0.\) For~\(m = 2\)
we have\nobreakspace \(P_{t}^{\lparen 4 \rparen } \lparen \mathrm{i} b_{2} \rparen / \lparen 24 c^{4} L^{1 / 3} \rparen = 1 / \lparen 4 \lparen 3 U \rparen ^{2 / 3} \rparen = c_{U}\) and no terms of order higher
than four in~\(\mathcal{R}.\) This is the expansion used for~\eqref{eq:airy-correction}.

Next we normalize the error. Since~\(P_{t} \lparen \mathrm{i} b_{m} \rparen = D_{*} + b_{m} \lparen t - \kappa_{m} \rparen ,\) the
definitions of~\(B\) and\nobreakspace \(\zeta_*\) give
\begin{equation}\label{eq:p9-threshold-identity} 
  L P_{t} \left ( \mathrm{i} b_{m} \right ) - \alpha \mathcal{L}_{h} / p = B \left ( \zeta - \zeta_{*} \right ).
 \end{equation}
As~\(\delta^{\alpha} = \mathrm{e}^{-\alpha \mathcal{L}_{h} / p},\) the error in~\eqref{eq:finite-airy-error} multiplied
by the prefactor in~\eqref{eq:finite-profile} is
\begin{equation*}
  \mathcal{O} \left ( \mathcal{L}_{h}^{C_{1}} \mathrm{e}^{B \lparen \zeta - \zeta_{*} \rparen } \right )
\end{equation*}
with two derivatives in\nobreakspace \(\zeta.\) We claim that for\nobreakspace \(\zeta\) in a bounded interval
with~\(\zeta \leq \zeta_{*} - \eta,\) $\eta > 0$ fixed, this is smaller than every inverse power of~$L.$ There are
two cases.
\begin{itemize}
\item If~\begin{math} L D_{*} \leq \alpha \mathcal{L}_{h} / \left ( 2 p \right ), \end{math} the left side
of~\eqref{eq:p9-threshold-identity} is at
most~\begin{math} -\alpha \mathcal{L}_{h} / ( 2 p ) + \mathcal{O} ( L^{1 / 3} ), \end{math} and the error is a positive power of~$h.$
\item Otherwise~\(L \asymp \mathcal{L}_{h}.\) Then~\begin{math} \mathrm{e}^{-\eta B} = \exp ( -\eta b_{m} c L^{1 / 3} ) \end{math}
absorbs all powers of~$\mathcal{L}_{h}.$
\end{itemize}

It remains to exclude crossings with~$\zeta \to - \infty$ when~$\zeta_{*}$ is bounded below. In this regime the
Gaussian estimate~\eqref{eq:subcritical-gaussian} remains valid, by the calculation at the lower
saddle in \S\ref{sec:higher-threshold}. There~\begin{math} L^{2 / 3} ( \kappa_{m} - t ) \to \infty \end{math} was all that was
needed. The curvature~\(P_{t}'' ( \mathrm{i} b ( t ) )\) is bounded above, so~\begin{math} F_{U} \geq c' R L^{-1 / 2} \mathrm{e}^{-L D ( t )}. \end{math} Moreover~$b$ is
nondecreasing and positive for~$t > 0,$ so
\begin{equation*}
  D_{*} - D \left ( t \right ) = \int_{t}^{\kappa_{m}} b \left ( v \right ) \,\mathrm{d} v \geq c'
    \left ( \kappa_{m} - t \right ) .
\end{equation*}
For even~$m$ this holds with~\(c' = \kappa_{m} / 2,\) as~\(b ( v ) \geq v.\) By~\begin{math} L D_{*} - \alpha \mathcal{L}_{h} / p = -B
\zeta_{*}, \end{math} the ratio of the error to~$F_{U}$ is at most
\begin{equation*}
  C \mathcal{L}_{h}^{C_{1}} \exp \left ( -B \zeta_{*} - c' L ( \kappa_{m} - t ) \right ) = C \mathcal{L}_{h}^{C_{1}} \exp
    \left ( -B \zeta_{*} - c' c L^{1 / 3} \left \lvert \zeta \right \rvert \right ).
\end{equation*}
Since~\(B = b_{m} c L^{1 / 3}\) and~$\zeta_{*}$ is bounded below, for~\(\left \lvert \zeta \right \rvert\) large the
exponent is at most~\begin{math} -c'' L^{1 / 3} \left \lvert \zeta \right \rvert. \end{math} The same two cases as before show that
the ratio tends to zero: in the first one~\begin{math} -B \zeta_{*} \leq - \alpha \mathcal{L}_{h} / ( 2 p ), \end{math} in the second
one~\(L \asymp \mathcal{L}_{h}.\) So~\(\mathcal{G}_{h} > 0\) for~\(\zeta \to - \infty.\)

We can now read off the claims for even~$m$ and general coefficients.
\begin{itemize}
\item Suppose~\(\liminf \zeta_{*} > \zeta_{j}.\) On~\([ -K, \zeta_{j} + \eta ],\) $\eta$ small and~$K$
large, the normalized gap converges to~$A_{0}$ in~$C^{2},$ with the full expansion of~$A_{h}$ and an error
smaller than every power of~$1 / L.$ Its zeros there are simple, one near each
of~\(\zeta_{1}, \ldots, \zeta_{j},\) and they have the expansion above. There are none to the left of~$-K.$
\item Suppose~\(\limsup L / \mathcal{L}_{h} < \ell_{*}.\) Then~\begin{math} B \zeta_{*} = \alpha \mathcal{L}_{h} / p - L D_{*} \geq c' \mathcal{L}_{h}, \end{math}
whereas~\(B = \mathcal{O} ( L^{1 / 3} ),\) so~\(\zeta_{*} \to \infty.\) The first item applies for every~$j$ and
gives the conclusions of Theorem~\ref{thm:log-window}.
\item Suppose~\(\zeta_{*} \to a.\) Take a sequence of positive crossings along which~$\zeta$ has a limit
in~\([ -\infty, \infty ].\) The limit is not~$-\infty.$ If it were a number
\begin{math} \zeta_{\infty} < \min ( a, \zeta_{1} ), \end{math} the normalized gap would tend
to~\(A_{0} ( \zeta_{\infty} ),\) which is positive since~\(A_{0} > 0\) on~\(( -\infty, \zeta_{1} ).\) This is
impossible at a crossing. Hence~\begin{math} \liminf \zeta \geq \min ( a, \zeta_{1} ). \end{math}
\end{itemize}

\smallskip\noindent\emph{The example.}
Write~\(V^{d}_{\rho}\) for the potential~\eqref{eq:finite-example}, including~$d = 0,$ where it is the
polynomial~\eqref{polynomial} with~$c = 2.$ The added term is~\(C^{p, \alpha}\) and no better at~$y = 0.$

\smallskip\noindent\emph{Step 7: the hypotheses, and the change of the action.}
In the completed square~\eqref{eq:completion-of-squares} the perturbation of~\eqref{eq:finite-example}
replaces the coefficient of~$y^{p}$
by~\begin{math} 1 - \left ( -1 \right )^{m} d \chi \left \lvert y \right \rvert^{\alpha} \geq 1 - d > 0, \end{math}
since~\(\left \lvert y \right \rvert < 1\) on the support of~$\chi.$ So for~$\rho \geq 0$ the action still
exceeds~$4 / 3$ unless~$y = 0,$ and the axis remains the unique shortest path. The zeros of the
potential are unchanged. It is even in each variable, so the symmetry~$R = -I$ and the invariance
of~\(A = ( 0, x )\) persist, and it equals the polynomial at infinity.

All derivatives of the perturbation through order~$p$ vanish on the axis. Thus the Jacobi operator is
unchanged. The coefficient~$q_{2 m}$ is unchanged for the following reason. A curve at~$H^{1}$ distance~\(\mathcal{O} ( \left \lvert r
\right \rvert )\) from the axis has~\(\int \left\lvert y \right\rvert^{p+\alpha}\,\mathrm d s=\mathcal O (\left\lvert r
\right\rvert^{p+\alpha}).\) The two constrained minimizers in~\eqref{hyp:quartic-minimum}, for~$d$ and
for~$d = 0,$ are such curves. Using each as a competitor for the other problem changes~$k_0 (r)$
by~$\mathcal O (\left\lvert r \right\rvert^{p+\alpha})=o (r^p).$ This is~\eqref{hyp:quartic-minimum}, and~\eqref{cost}
follows as in \S\ref{sec:second-jacobi-field} for a family~\(V_0 + \rho W\) with fixed path
and~\(W = y^{2}.\)

We now compute~\(f^{0} - f^{d},\) where~\(f^d (r,\rho)\) is the section minimum for~\(V_\rho^d.\) Here~$n = 2,$
the section is the line~$x = 0,$ and~$e=\xi_* (0)=(0,\sqrt 3/2).$ Thus~\(f^{d} ( r, \rho )\) is the
action of the curve~$z_d=\left(x_d,y_d \right)$ consisting of the two minimizing arcs from the wells
to the point~$\left(0,\sqrt{3}\,r/2 \right).$ At~\( r = \rho = 0, \) \(\partial_{r} z_{d} = \xi_{*},\)
since both solve the Jacobi equation on each half-line with the same trace at~$s = 0,$ and the solution
is unique by Lemma~\ref{lem:coercivity}. By Step~1, $z_{d}$ is~$C^{2}$ in~\((r,\rho)\) with values
in~$H^{2}$ on each half-line, uniformly in~$d$ in compact subsets of~\([ 0, 1 ).\) As~\(y_{d} = 0\) at~$r = 0,$
Taylor's formula in~$r$ gives
\begin{equation*}
  y_{d} / r = \left ( \sqrt{3} / 2 \right ) \operatorname{sech}^{2} s + \mathcal{O}_{H^{1}} \left ( \rho +
    \left \lvert r \right \rvert \right ).
\end{equation*}

The potential is affine in~$d.$ When we differentiate the action~\begin{math} f^{d} = \tfrac{1}{2} \int ( \left \lvert
\dot{z}_{d} \right \rvert^{2} + V_{\rho}^{d} ( z_{d} ) )\,\mathrm{d} s \end{math} in~$d,$ the variation of the curve
contributes nothing: the joining point is fixed and the arcs are stationary. Hence only the explicit
dependence remains, and
\begin{equation*}
  -2 \partial_{d} f^{d} = \left ( -1 \right )^{m} \int \left \lvert y_{d} \right \rvert^{p + \alpha}\,\mathrm{d} s
\end{equation*}
since $\chi = 1$ on the nearby arcs. The map~\(u \mapsto \int \left \lvert u \right \rvert^{p + \alpha}\) is
Lipschitz on bounded sets of~$H^{1},$ because~\(H^{ 1 } \subset L^{p + \alpha}.\) Inserting the expansion
of~\(y_{d} / r\) and integrating from zero to~$d$ gives
\begin{equation*}
  f^{0} - f^{d} = \left ( -1 \right )^{m} D_{1} \left \lvert r \right \rvert^{p + \alpha} \left ( 1 + \mathcal{O}
    \left ( \rho + \left \lvert r \right \rvert \right ) \right ), \qquad D_{1} = \tfrac{d}{2}
    \int_{\mathbb{R}} \left \lvert \left ( \xi_{*} \right )_{2} \right \rvert^{p + \alpha}\,\mathrm{d}
    s.
\end{equation*}

\smallskip\noindent\emph{Step 8: the leading correction to~$ F_{U}. $}
We repeat Steps 2 and 3 and show that all errors other than the one from~\(f^{ 0 } - f^{ d }\)
are~\begin{math} \mathcal{O} ( \delta^{2 \alpha} \mathcal{L}_{h}^{C_{1}} ). \end{math}
Let~\begin{math} \left\lvert x \right\rvert \le \mathcal L_h, \end{math} as the tails are negligible by Step~3.
\begin{itemize}
\item The function~\begin{math} f^{0} \end{math} is smooth and even in~$r,$ so the last two errors in~\eqref{eq:p9-section-taylor} are replaced
by~\begin{math} \rho \left \lvert r \right \rvert^{p} \end{math} and~\begin{math} \left \lvert r \right \rvert^{p + 2}, \end{math} the first of which is at
most~\begin{math} \rho r^{4}. \end{math} Beyond the two leading terms the phase~\begin{math} f^0 \end{math} contributes
\begin{equation*}
  \mathcal{O} \mleft ( \mleft ( \rho^{2} r^{2} + \rho r^{4} + \mleft \lvert r \mright \rvert^{p + 2} \mright ) / h \mright ) =
    \mathcal{O} \mleft ( \delta^{2} \mathcal{L}_{h}^{C_{1}} \mright ) .
\end{equation*}
\item The field tensor~\begin{math} F \end{math} is constant. So~$\mathsf{R}$ in~\eqref{eq:skew-symmetry} has the~\begin{math} C^{2} \end{math} regularity
of~\(D_{x} z_{x},\) and~\begin{math} \Theta \end{math} is~\begin{math} C^3. \end{math} It is odd on the section. Its derivative at~$r = 0$
is~\(-M_{*} + \mathcal{O} ( \rho )\) and its second derivative there vanishes. Hence~\begin{math} \Theta + M_{*} r = \mathcal{O} ( \left \lvert r \right \rvert (
\rho + r^{2} ) ) \end{math} and
\begin{equation*}
  \varepsilon \left ( \Theta + M_{*} r \right ) / h = \mathcal{O} \left ( \varepsilon \left \lvert r \right \rvert
    \left ( \rho + r^{2} \right ) / h \right ) = \mathcal{O} \left ( \left \lvert \Lambda x \right \rvert ( \rho + r^{2}
    ) \right ),
\end{equation*}
which has the same bound~\begin{math} \mathcal{O} ( \delta^{2} \mathcal{L}_{h}^{C_{1}} ). \end{math}
\item By reflection in~$y$ the product of the limiting amplitudes~$b_{0}$ and the normal
derivative~\begin{math} \partial_{\nu} ( d_{-} - d_{+} ) \end{math} are even in~$r.$ They are~$C^{2},$ so they vary
by~\(\mathcal{O} \left ( r^{2} \right ).\) At~$r = 0$ the normal derivative is~\(2 \sqrt{V ( 0 )} = 2\) for every~$\rho.$
\item Now~\(s_{h} = C \sqrt{h},\) as~$F$ is constant. By Step~2(a), (d) the errors~$r_{h}$ and~\(b_{h} - b_{0}\)
are~\begin{math} \mathcal{O} ( \sqrt{h}\,\mathcal{L}_{h} + \delta^{p - 2} \mathcal{L}_{h}^{2} ) = \mathcal{O} ( \delta^{2} \mathcal{L}_{h}^{2} ), \end{math}
because~\begin{math} \sqrt{h} = \delta^{p / 2} \leq \delta^{2}. \end{math}
\end{itemize}
Since~$\alpha \leq 1,$ all these are~\begin{math} \mathcal{O} ( \delta^{2 \alpha} \mathcal{L}_{h}^{C_{1}} ). \end{math} Thus the first correction comes
from~\begin{math} \exp \left ( \left ( f^{0} - f^{d} \right ) / h \right ). \end{math}
By Step~7 and~\begin{math} r = \delta x / q_{2 m}^{1 / p} \end{math} its exponent is
\begin{equation*}
  \frac{f^{0} - f^{d}}{h} = \frac{( -1 )^{m} D_{1} \delta^{\alpha}}{q_{2 m}^{1 + \alpha / p}} \left \lvert x
    \right \rvert^{p + \alpha} + \mathcal{O} \left ( \delta^{1 + \alpha} \mathcal{L}_{h}^{C_{1}} \right ).
\end{equation*}
Expanding the exponential to first order, with a quadratic
remainder~\begin{math} \mathcal{O} ( \delta^{2 \alpha} \mathcal{L}_{h}^{C_{1}} ), \end{math} gives
\begin{equation*}
  \mathcal{G}_{h} = F_{U} \left ( \Lambda \right ) + \frac{\left ( -1 \right )^{m} D_{1}
    \delta^{\alpha}}{q_{2 m}^{1 + \alpha / p}} \int_{\mathbb{R}} \left \lvert x \right \rvert^{p +
    \alpha} \mathrm{e}^{-Q \left ( x \right )}\,\mathrm{d} x + \mathcal{O}_{C^{2}_{\Lambda}} \left ( \delta^{2
    \alpha} \mathcal{L}_{h}^{C_{1}} \right ).
\end{equation*}
The derivatives follow again from Cauchy's estimate on unit discs in~$\Lambda.$

We evaluate the integral for large~$\Lambda.$ The function~$F_{U}$ is exponentially small
in~$L,$ but here the singularity of~\(\left \lvert x \right \rvert^{p + \alpha}\) at zero leaves only a power
of~$\Lambda.$ For the contribution from zero compare~\cite[(2.3.20)]{DLMF}.
Set~\(n_{0} = p + 1 + \alpha\)
and~\begin{math} I_{s} = \int_{0}^{\infty} x^{s - 1} \mathrm{e}^{-Q \left ( x \right )}\,\mathrm{d} x. \end{math}
Let~\begin{math} s = n_{0}, n_{0} + 1, n_{0} + 2 \end{math} and~$t \asymp 1.$
Fix~\begin{math} 0 < \varphi < \pi / \left ( 2 p \right ). \end{math} On the sector~\(0 \leq \arg x \leq \varphi\) both~$x^{2}$
and~$x^{p}$ have positive real part, and~\(\left \lvert \mathrm{e}^{\mathrm{i} \Lambda x} \right \rvert \leq 1.\) So we may rotate the
half-line to the ray of angle~$\varphi.$ With~$v = \Lambda x$ we obtain
\begin{equation*}
  \Lambda^{s} I_{s} = \int_{\mathrm {e}^{\mathrm {i} \varphi} \mathbb {R}_{+}} v^{s - 1}
    \mathrm {e}^{\mathrm {i} v} \exp \left ( -\frac {U v^{2}}{2 \Lambda^{2}} - \frac {v^{p}}{p
    \Lambda^{p}} \right ) \mathrm {d} v = \mathrm {e}^{\mathrm {i} \pi s / 2} \Gamma \left ( s \right ) +
    \mathcal {O} \left ( L^{-1} \right ).
\end{equation*}
To bound the error write~\(v = r\mathrm {e}^{\mathrm {i}\varphi}\) (here~$r > 0$ is the radius in the~$v$ plane).
Both powers in~\begin{math} w = Uv^{2} / ( 2\Lambda^{2} ) + v^{p} / ( p\Lambda^{p} ) \end{math} have
positive real part for~$r>0.$ Thus~\begin{math} |1 - \mathrm{e}^{-w}| \leq |w|. \end{math} We have~\begin{math} U / \Lambda^{2} = 1 / ( t^{2} L ) \end{math}
and~\begin{math} \Lambda^{p} = t^{p} L^{p - 1}. \end{math} So the error on omitting~$\mathrm{e}^{-w}$ is at most
\begin{equation*}
 \int_{0}^{\infty} r^{s - 1}\mathrm {e}^{-r\sin\varphi}
 \left ( \frac {Ur^{2}}{2\Lambda^{2}} + \frac {r^{p}}{p\Lambda^{p}}\right )\, \mathrm {d}r
 \leq C_{s, \varphi}\left ( \frac {1}{t^{2}L} + \frac {1}{t^{p}L^{p - 1}}\right ).
\end{equation*}
On the sector
\(\varphi \leq \arg v \leq \pi / 2\) we have
\begin{math} |\mathrm{e}^{\mathrm{i} v}| \leq \mathrm{e}^{-|v|\sin\varphi}. \end{math}
After dropping~\(\mathrm{e}^{-w},\) we may therefore rotate further to~$v = \mathrm{i} u,$ which gives the Gamma
integral~\begin{math} \mathrm{i}^{s} \int_{0}^{\infty} u^{s - 1} \mathrm{e}^{-u}\,\mathrm{d} u. \end{math}

To combine the two half-lines, use~\begin{math} \partial_{\Lambda}^{k} I_{n_{0}} = \mathrm{i}^{k} I_{n_{0} + k}. \end{math}
The negative half-line gives the complex conjugate. So the~$k$th derivative of the integral
is~\begin{math} 2 \operatorname{Re} ( \mathrm{i}^{k} I_{n_{0} + k} ), \end{math} and the sign in~\eqref{eq:finite-example} is explained by
\begin{equation*}
 2( -1 )^{m}\operatorname{Re}\left ( \mathrm{i}^{k}
   \mathrm{e}^{\mathrm{i}\pi( n_{0} + k ) / 2}\right )
 =-2( -1 )^{k}\sin( \pi\alpha / 2 ),
 \qquad n_{0} = 2m + 1 + \alpha.
\end{equation*}
Indeed~\(\mathrm{i}^{k} = \mathrm{e}^{\mathrm{i} \pi k / 2},\) so the real part is~\begin{math} ( -1 )^{k} \cos ( \pi n_{0} / 2 ), \end{math}
and~\begin{math} \cos ( \pi m + \pi / 2 + \pi \alpha / 2 ) = -( -1 )^{m} \sin ( \pi \alpha / 2 ). \end{math}
Since~\begin{math} ( -1 )^{k}\Gamma( n_{0} + k )\Lambda^{-n_{0} - k}
=\Gamma( n_{0} )\partial_{\Lambda}^{k}\Lambda^{-n_{0}}, \end{math} this proves for~$t \asymp 1$
\begin{equation}\label{eq:cusp-tail}
  \partial_{\Lambda}^{k} \left ( F_{U} - \mathcal{G}_{h} \right ) \sim C_{1}' \delta^{\alpha}
    \partial_{\Lambda}^{k} \Lambda^{-n_{0}}, \qquad C_{1}' = \frac{2 D_{1} \Gamma \left ( n_{0}
    \right ) \sin \left ( \pi \alpha / 2 \right )}{q_{2 m}^{1 + \alpha / p}}, \qquad 0 \leq k \leq 2.
\end{equation}
The remainder~\(\delta^{2 \alpha} \mathcal{L}_{h}^{C_{1}}\) is negligible, since~$\Lambda$ is at most a power
of~$\mathcal{L}_{h}.$ As~\(0 < \alpha \leq 1,\) the constant~$C_{1}'$ is positive. We write
\begin{equation*}
  \mathcal{E}_{h} = F_{U} - \mathcal{G}_{h} .
\end{equation*}
Crossings are the solutions of~\(F_{U} = \mathcal{E}_{h}.\)

\smallskip\noindent\emph{Step 9: the example for~\(\ell > \ell_{*}.\)}
We show that there is exactly one crossing, that it is simple, and that~\(t \to t_{\ell}.\) By Step~4 there
is none for~\(t \leq t_{\ell} - \eta,\) and~\(\mathcal{G}_{h} > 0\) there. As~\(\ell>\ell_{*},\) we have~\(0 < t_{\ell} < \kappa_{m}.\)

\emph{Fields above~$t_{\ell}.$} For any small fixed~$\eta > 0$ take the contour
for~\(P_{t_{\ell}}\) in \S\ref{sec:higher-threshold}. It lies in the closed upper half-plane,
and the unique minimum~\(\mathrm{i} b ( t_{\ell} )\) of the real part is strictly above the real axis. For
every~$z$
\begin{equation*}
  \operatorname{Re} P_{t} ( z ) = \operatorname{Re} P_{t_{\ell}} ( z ) + ( t - t_{\ell} ) \operatorname{Im} z .
\end{equation*}
So on replacing~$t_{\ell}$ by~\(t \geq t_{\ell} + \eta\) the real part increases by at
least~$\eta \operatorname{Im} z.$ Near the minimum this is bounded below. On the rest of the contour the
real part of~\(P_{t_{\ell}}\) already exceeds~\(D ( t_{\ell} )\) by a fixed amount, by compactness and by the growth on
the real tails. Hence for some~\(c_{\eta} > 0\) and all~\begin{math} t \in [ t_{\ell} + \eta, C_{0} \kappa_{m} ] \end{math}
\begin{equation*}
  \left \lvert F_{U} ( \Lambda ) \right \rvert \leq C R\,\mathrm{e}^{-L ( D ( t_{\ell} ) + c_{\eta} )} = C R\,\delta^{\alpha}
    \mathrm{e}^{-c_{\eta} L},
\end{equation*}
since~\begin{math} L D ( t_{\ell} ) = \alpha \mathcal{L}_{h} / p. \end{math} By~\eqref{eq:cusp-tail}, $\mathcal{E}_{h}$ is positive and at
least~$\delta^{\alpha}$ times a power of~$L.$ Thus~\(\mathcal{G}_{h} < 0\) there. It follows that there is
a crossing and that at every crossing \(t \to t_{\ell}.\)

\emph{Uniqueness.} Near~\(t_\ell\) we differentiate~\(F_U\) under the integral. This inserts the factor~\begin{math} \mathrm {i} x = \mathrm {i} R z, \end{math}
whose value at the saddle~\begin{math} z = \mathrm {i} b \end{math} is~$ -R b. $ By~\eqref{eq:subcritical-gaussian}
therefore~$F_U'/F_U \sim-R b (t_\ell).$ By~\eqref{eq:cusp-tail}, \begin{math} \mathcal E_h'/\mathcal E_h \sim-n_0/
\Lambda. \end{math} At a zero~\begin{math} F_U=\mathcal E_h, \end{math} so
\begin{equation*}
  \frac{\mathcal{G}_{h}'}{F_{U}} = \frac{F_{U}'}{F_{U}} - \frac{F_{U}' - \mathcal{G}_{h}'}{F_{U}} = -R b ( t_{\ell} ) ( 1 + o ( 1 )
    ) + \frac{n_{0}}{\Lambda} ( 1 + o ( 1 ) ) < 0 ,
\end{equation*}
because~$R$ and~$\Lambda$ tend to infinity. Thus all zeros are simple downward crossings. Between two downward
crossings there would be an upward one, so there is exactly one.

\smallskip\noindent\emph{Step 10: the example at the transition for even~$m.$}
Suppose the scaled threshold of Proposition~\ref{prop:finite-airy}
satisfies~\(\zeta_{*} \to a \in \mathbb {R}.\) Since~\begin{math} B \zeta_{*} = \mathcal{O} ( L^{1 / 3} ), \end{math} this
forces~\(L / \mathcal{L}_{h} \to \ell_{*}.\) We show that all zeros except those near the Airy zeros below~$a$
satisfy~$\zeta \to a,$ and we count them.

\emph{Fields above~$a.$} For any small fixed~$\eta > 0$ we
have~\(\mathcal {G}_{h} < 0\) for~$\zeta \geq a + \eta$ in our field range. Indeed, on the Airy
contour at~\(\zeta = a + \eta\) the integral of the absolute value of the integrand is
\begin{equation*}
  \mathcal {O} \big( R L^{-1 / 3} \mathrm{e}^{-L P_{t} ( \mathrm {i} b_{m} )} \big ) = \mathcal{O} \big( R L^{-1 / 3}
    \delta^{\alpha} \mathrm{e}^{-B ( a + \eta - \zeta_{*} )} \big ),
\end{equation*}
where we used~\eqref{eq:p9-threshold-identity}. The contour lies in the closed upper half-plane, so the absolute
value of the integrand only decreases for larger~$\zeta,$ by the formula for~$\operatorname{Re} P_{t}$ in Step~9. For
large~$L$ the last exponent is at most~\(-\eta B / 2,\) and~\(B \asymp L^{1 / 3}\)
dominates every multiple of~$\log L.$ So~\(\left \lvert F_{U} \right \rvert \ll \mathcal{E}_{h}\) by~\eqref{eq:cusp-tail}.

\emph{The window~\([ a - \eta, a + \eta ].\)} In this interval put
\begin{equation*}
  D_{h} ( \zeta ) = \frac {c L^{1 / 3}}{2 \pi R} \mathrm {e}^{L P_{t} ( \mathrm {i} b_{m} )} \left ( F_{U} -
    \mathcal {G}_{h} \right ) .
\end{equation*}
This is the normalized~$\mathcal{E}_{h},$ not to be confused with the exponent~\(D ( t ).\)
The zeros are those of~\(A_{h} - D_{h}\) by~\eqref{eq:finite-profile}.
By~\eqref{eq:cusp-tail} and~\eqref{eq:p9-threshold-identity},
\begin{equation*}
  D_{h} ( \zeta ) \sim \frac{c L^{1 / 3}}{2 \pi R}\,C_{1}' \Lambda^{-n_{0}} \mathrm{e}^{B ( \zeta - \zeta_{*} )} .
\end{equation*}
Each~$\zeta$ derivative contributes~$B$ when it falls on the exponential. On the power of~$\Lambda$ it contributes
the relative factor~\begin{math} -n_{0} \Lambda^{-1} \mathrm{d} \Lambda / \mathrm{d} \zeta = -n_{0} c L^{-2 / 3} / t = \mathcal {O} ( L^{-2 / 3} ). \end{math}
Thus
\begin{equation*}
  D_{h}' \sim B D_{h}, \qquad D_{h}'' \sim B^{2} D_{h} .
\end{equation*}
Both~\(D_{h}, D_{h}'\) tend to zero at the left endpoint and to infinity at the right, because~\(\mathrm{e}^{\mp \eta B / 2}\)
beats all powers of~$L.$ To the left of the window Step~6 applies: there the zeros are one simple zero near each Airy
zero~\(\zeta_{k} < a - \eta.\) For~$\eta$ small these are the~$j$ Airy zeros below~$a.$

\emph{The count in the window.} Recall that~\(A_{0} > 0\) on~\(( -\infty, \zeta_{1} )\) and that~$A_{0}$ changes sign at each
zero. We distinguish four cases and take~$\eta$ small in each.
\begin{itemize}
\item \(A_{0} ( a ) < 0,\) so~$j$ is odd. Then~\(A_{h} < 0 < D_{h}\) and there is no further zero.
\item \(A_{0} ( a ) > 0,\) so~$j$ is even. The logarithmic derivative of~\(D_{h} / A_{h}\)
is~\begin{math} B ( 1 + o ( 1 ) ) - A_{h}' / A_{h} = B \left ( 1 + o \left ( 1 \right ) \right ). \end{math} So this ratio increases from near
zero through one to infinity, and there is exactly one simple zero. This includes~\(\ell = \ell_{*},\) when~\(\zeta_{*} = a = 0\)
and~$j = 0.$
\item \(a = \zeta_{2 k - 1},\) so~\(j = 2 k - 2\) is even. Here~\(A_{h}' < 0\) and~\(D_{h}' > 0\) on the window. So~\(A_{h} - D_{h}\)
is strictly decreasing. It is positive at the left end and negative at the right end, again giving one simple crossing.
\item \(a = \zeta_{2 k},\) so~\(j = 2 k - 1\) is odd. Here we have~\(A_{h}' \geq c' > 0\) and
\begin{equation*}
  \left ( \log \left ( D_{h}' / A_{h}' \right ) \right )' = D_{h}'' / D_{h}' - A_{h}'' / A_{h}' \sim B.
\end{equation*}
Thus~\(D_{h}' / A_{h}'\) increases through one exactly once. At equality
\begin{math} \left ( A_{h} - D_{h} \right )'' = -A_{h}' \left ( D_{h}' / A_{h}' \right )' < 0. \end{math}
Hence~\(A_{h} - D_{h}\) first increases and then decreases. It is negative at both ends and has a single nondegenerate
maximum. According to the sign of the maximum there are two simple zeros, one double zero, or none.
\end{itemize}

\smallskip\noindent\emph{Step 11: all three possibilities occur when~\(a = \zeta_{2 k}.\)}
We choose~$\mathcal{L}_{h}$ so that~\(B D_{h} ( a )\) has a prescribed size, and compute the sign of the maximum. Fix~$r > 0$ and
choose~$\mathcal {L}_{h}$ for each large~$L$ by
\begin{equation*}
  \frac {B c L^{1 / 3}}{2 \pi R} C_{1}' \left ( \kappa_{m} L^{1 - 1 / p} \right )^{-n_{0}}
    \mathrm {e}^{B \left ( a - \zeta_{*} \right )} = r A_{0}' \left ( a \right ).
\end{equation*}
This is possible, since~\begin{math} \zeta_{*} = ( \alpha \mathcal{L}_{h} / p - L D_{*} ) / B \end{math} is an affine function of~$\mathcal{L}_{h}$
for given~$L.$ Taking logarithms, \begin{math} B ( a - \zeta_{*} ) = \mathcal{O} ( \log L ). \end{math}
Then~$\zeta_{*} \to a$ and~\begin{math} B D_{h} \left ( a \right ) \sim r A_{0}' \left ( a \right ), \end{math} since~\(t \to \kappa_{m}\)
at~$\zeta = a.$

We look at the scale~$1 / B$ about~$a.$ There~\begin{math} D_{h} ( a + y / B ) \sim D_{h} ( a )\,\mathrm{e}^{y}. \end{math}
For~$A_{h}$ use~\eqref{eq:finite-profile}, in which~\(A_{0} ( a ) = 0.\)
The Airy equation~\(A_{0}'' = -\zeta A_{0}\) gives~\begin{math} A_{0}^{\left ( 4 \right )} \left ( a \right ) = -2 A_{0}' \left ( a \right ). \end{math}
By Step~6 \begin{math} P_{t}^{\left ( 4 \right )} \left ( \mathrm {i} b_{m} \right ) = \left ( p - 2 \right ) \left ( p - 3
\right ) / b_{m}^{2} \end{math} and~\begin{math} 2 c^{3} = ( p - 2 ) / b_{m}. \end{math} So the second term of~\eqref{eq:finite-profile} contributes
\begin{equation*}
  \frac{B}{A_{0}' ( a )} \cdot \frac{2 P_{t}^{( 4 )} ( \mathrm{i} b_{m} )}{24 c^{4} L^{1 / 3}} A_{0}' ( a ) = b_{m} c
    \cdot \frac{( p - 2 ) ( p - 3 )}{12 b_{m}^{2} c^{4}} = \frac{( p - 2 ) ( p - 3 )}{12 b_{m} c^{3}} = \frac{p - 3}{6} .
\end{equation*}
Its remainder is~\begin{math} \mathcal{O} ( B L^{-2 / 3} ) = \mathcal{O} ( L^{-1 / 3} ). \end{math}
Hence locally in~$C^{1},$
\begin{equation*}
  \frac {B \left ( A_{h} - D_{h} \right ) \left ( a + y / B \right )}{A_{0}' \left ( a \right )}
    \longrightarrow y + \left ( p - 3 \right ) / 6 - r \mathrm {e}^{y}.
\end{equation*}
The limit has its maximum at~\(y = -\log r.\) The maximum of~\(A_{h} - D_{h}\) is close to it. Indeed
at~\(y=-\log r \pm \sigma,\) for~$\sigma>0,$
the limiting derivatives are~\(1 - \mathrm {e}^{ \pm \sigma},\) which have opposite signs.
These points thus bracket the unique maximum for large~$L.$ Letting~$\sigma$ tend to zero
gives
\begin{align*}
 \frac {B}{A_{0}'( a )}
 \max_{|\zeta - a| \leq \eta}( A_{h} - D_{h} )( \zeta )
 &=-\log r + \frac {p - 3}{6} - 1 + o( 1 )\\
 &=\log( r_{0} / r ) + o( 1 ), \qquad r_{0} = \exp\big( ( p - 3 ) / 6 - 1\big ).
\end{align*}
For~\(r = r_{0} / 2\) the maximum is positive and we have two simple zeros.
For~\(r = 2r_{0}\) it is negative and there are no zeros.

To obtain a double zero, fix~$L$ large and let~$\mathcal {L}_{h}$ vary between the two values corresponding
to~\(r_{0} / 2\) and~\(2 r_{0},\) taking
\begin{equation*}
 h = \mathrm {e}^{-\mathcal {L}_{h}}, \qquad
 \rho = h^{1 - 1 / m}q_{2m}^{1 / m}U.
\end{equation*}
So~\(U = L^{( m - 1 ) / m}\) stays fixed. The defining equation of~$\mathcal{L}_{h}$ is monotone in~$r,$ so throughout the
interpolation~$r$ stays in~\begin{math} [ r_{0} / 2, 2 r_{0} ] \end{math} and~\(\zeta_{*} = a + o( 1 ).\) In particular the
analysis of Step~10 applies at every intermediate value. The maximum of the
signed gap over the fixed compact interval~\(\left \lvert \zeta - a \right \rvert \leq \eta\) of fields depends continuously on
$\mathcal {L}_{h},$ because each level~$E_{ \pm }$ is continuous in~\(( h, \rho, \varepsilon )\) by min--max on the common form
domain. The signed gap is a positive multiple of~\(A_{h} - D_{h}.\) So its maximum has the sign of the displayed maximum, which
changes. At an intermediate value the maximum is zero, and nondegeneracy of the maximum of~\(A_{h} - D_{h}\) gives a double zero.

\smallskip\noindent\emph{Step 12: the position of the first crossing in the example.}
For \(\ell > \ell_{*}\)
put~\begin{math} t_0=t_\ell, \end{math} \begin{math} b_0 = b \left ( t_\ell \right ), \end{math} \begin{math} \nu = 1 / 2, \end{math}
\(C_2=\left(2 \pi/P_{t_\ell}'' \left(\mathrm i b_0 \right) \right)^{1/2}.\) For
even~\begin{math} m \end{math} and~\begin{math} \zeta_* \to a < \zeta_1 \end{math} finite, take
\begin{math} t_0=\kappa_m+c L^{-2/3} \zeta_*,\end{math} $b_{0} = b_{m},$
\(\nu = 1 / 3,\ C_{2} = 2 \pi \operatorname{Ai} \left( -a \right) / c.\) We show that in either case the first crossing
satisfies
\begin{equation}\label{eq:finite-airy-first}
  \frac{\varepsilon_{1}}{\varepsilon_{\rho}} = t_{0} + \frac{\big( \left ( 1 - 1 / p \right ) n_{0}+
    1 / p - \nu \big ) \log L + \log \left ( C_{2} t_{0}^{n_{0}} / C_{1}' \right ) + o \left ( 1
    \right )}{L b_{0}}.
\end{equation}
At the first zero of~$\mathcal{G}_{h}$ we have~\(\mathcal{E}_{h} = F_{U}.\) We insert~\eqref{eq:cusp-tail}
with~$k = 0$ on the left. On the right we insert~\eqref{eq:subcritical-gaussian} with~$t \to t_{\ell}$
or~\eqref{eq:finite-profile} with~$\zeta \to a,$ where~\(\operatorname{Ai} ( -a ) > 0.\) This gives
\begin{equation*}
 C_1'\delta^\alpha\Lambda^{-n_0}
 \sim F_U(\Lambda)\sim C_2 R L^{-\nu}\mathrm{e}^{-M(t)},
 \qquad M(t)=L D(t)\quad\text{or}\quad L P_t(\mathrm{i} b_m).
\end{equation*}
Take logarithms and substitute~\(R=L^{1/p},\ \Lambda=t L^{1-1/p}\) and
\begin{math} \delta^{\alpha} = \exp( -\alpha\mathcal{L}_{h} / p ). \end{math} The result is
\begin{equation*}
 M( t ) - M( t_{0} ) = \log\left ( \frac{C_{2} t^{n_{0}}}{C_{1}'}\right )
+\left ( \frac1p - \nu + n_{0}\left ( 1 - \frac1p\right )\right )\log L + o( 1 ),
\end{equation*}
since~\begin{math} M( t_{0} ) = \alpha\mathcal{L}_{h} / p. \end{math} In the first case this is the definition of~$t_{\ell},$ in the second
it is~\eqref{eq:p9-threshold-identity} at~\(\zeta = \zeta_{*}.\) Here~\(t - t_{0} = o( 1 ),\)
\begin{math} M'( t_{0} ) = Lb_{0} \end{math} and~\(M''=\mathcal{O}( L )\) near~$t_{0}.$ The right side of the last display is~\(\mathcal{O} ( \log L ),\) and~\(M' \geq c' L\)
near~$t_{0}.$ So the mean value theorem first gives~\begin{math} t - t_{0} = \mathcal{O}( L^{-1}\log L ). \end{math}
Thus~\begin{math} L( t - t_{0} )^{2} = o( 1 ), \end{math} and~\begin{math} M ( t ) - M ( t_{0} ) = L b_{0} ( t - t_{0} ) + o ( 1 ). \end{math}
Replacing~\(t^{n_{0}}\) by~\(t_{0}^{n_{0}}\) costs~\(o ( 1 ),\) and we get~\eqref{eq:finite-airy-first}.

\smallskip\noindent\emph{Step 13: the example at the transition for odd~$m.$ Normalization and sharpness.}
Now~\(\ell = \ell_{*},\) so~\begin{math} \delta^{\alpha} = \mathrm{e}^{-L D_{*}}. \end{math} Three saddles have equal height at~\(t = \kappa_{m}\): the
one on the imaginary axis, \(\mathrm{i} b ( \kappa_{m} ),\) and a pair~\(w, -\overline{w}.\) Write~\(w = X + \mathrm{i} Y\) for the
right saddle of~$P_{t}$ in~\eqref{eq:outer-saddle} at~\(t = \kappa_{m}\) and put
\begin{equation*}
  u = L ( t - \kappa_{m} ), \qquad \gamma = \left ( 1 - 1 / p \right ) n_{0} + 1 / p - 1 / 2, \qquad u_{0} = \left ( \gamma / Y \right ) \log L .
\end{equation*}
We have~\(0 < Y < b ( \kappa_{m} )\) by \S\ref{sec:higher-threshold}, and~$\gamma > 0.$ The derivative of a critical value of~$P_{t}$
is~$-\mathrm{i}$ times the saddle. So for~\(\left \lvert u \right \rvert \leq C \log L\) the real parts of~$L$ times the critical
values are
\begin{equation*}
  L D_{*} + b ( \kappa_{m} ) u + \mathcal{O} \left( u^{2} / L \right) \quad ( \text{axis} ), \qquad L D_{*} + Y u + \mathcal{O} \left(
    u^{2} / L \right) \quad ( \text{pair} ),
\end{equation*}
and the imaginary part at the right saddle is~\begin{math} -L \omega - X u + \mathcal{O} ( u^{2} / L ) \end{math} with~\begin{math} \omega = -\operatorname{Im} P_{\kappa_{m}} ( w ) > 0. \end{math}
Divide~$\mathcal{G}_{h}$ by the positive amplitude of the oscillatory pair, including its exponential
decay. For~\(\left \lvert u \right \rvert \leq u_{0} + C,\) Taylor expansion as
in~\eqref{eq:higher-contact} and~\eqref{eq:cusp-tail} gives
\begin{equation}\label{eq:p9-odd-profile}
\begin{split}
  \cos \left( L \omega + \theta + X u \right ) & +\mathcal O_{C^2} \left( L^{-1} \left( 1 + u_0^2 \right )
    \right )+A \mathrm e^{- \left( b \left( \kappa_m \right ) - Y \right ) u} \left( 1 + o_{C^2}
    \left( 1 \right ) \right ) \\
  & - A' \mathrm e^{Y \left( u - u_0 \right )} \left( 1 + o_{C^2} \left( 1 \right ) \right ),
\end{split}
\end{equation}
where~\(A, A' > 0\) are constants. The three terms come from the pair, the axial saddle and~\(-\mathcal{E}_{h}.\)
For the last term, the amplitude of the pair is~\begin{math} \asymp R L^{-1 / 2} \mathrm{e}^{-L D_{*}-Y u} \end{math} and
\begin{math} \Lambda^{-n_{0}} / \left ( R L^{-1 / 2} \right ) \asymp L^{-\gamma}. \end{math} Thus the correction
relative to the oscillatory amplitude has size \(L^{-\gamma} \mathrm{e}^{Y u},\) which reaches
one at \begin{math} u_{0} = \left ( \gamma / Y \right ) \log L. \end{math}

On bounded~$u$ intervals the last term tends to zero. Choose a fixed interval of~$u$ far enough to the right that the second
term is small, and longer than one period~\(2 \pi / X.\) For large~$L$ the expression~\eqref{eq:p9-odd-profile} changes sign on it.
This gives a crossing with~\begin{math} t \to \kappa_{m} = t_{\ell_{*}}, \end{math} proving sharpness also in this case.

\smallskip\noindent\emph{Step 14: the example at the transition for odd~$m.$ The count.}
The number of distinct crossings in the example is
\begin{equation*}
  \frac{X \gamma}{\pi Y} \log L + \mathcal{O} \left ( 1 \right ).
\end{equation*}
Fix a large constant~$C$ and divide the~$u$ axis at~\begin{math} -C, C, u_{0} - C, u_{0} + C. \end{math}

\emph{The main interval~\([ C, u_{0} - C ].\)} Both exponential terms in~\eqref{eq:p9-odd-profile} are small in~\begin{math} C^1 \end{math} here,
of size~\begin{math} \mathrm {e}^{-c' C}, \end{math} and the other error tends to zero. So the normalized gap is a~$C^{1}$ small perturbation of the cosine. Since
the phase advances by~\begin{math} X \end{math} per unit of~$u,$ this interval contains \(X u_0/\pi+\mathcal O \left(1 \right)\) half-periods.
There is one simple zero per half-period up to the two endpoints.

\emph{The intervals~\begin{math} [ -C, C ] \end{math} and~\begin{math} [u_0 - C,u_0+C]. \end{math}} Here the counts stay bounded. Otherwise there is a sequence
along which they are unbounded. Translate the intervals to~\( [-C, C] \) and pass to a subsequence along which the phases
converge modulo~\begin{math} 2 \pi. \end{math} On the first interval the last term of~\eqref{eq:p9-odd-profile} tends to zero, on the second the axial
term does. So we get a~\begin{math} C^{2} \end{math} limit~$ F $ with constants~$a \neq 0,$ $b \neq 0,$
\[
 F(v)=\cos(Xv+\varphi)+a\mathrm e^{bv},\qquad
 F(v)=0\ \Longrightarrow\ F''(v)=(X^2+b^2)a\mathrm e^{bv}\ne0 .
\]
For the implication we compute~\begin{math} F''=-X^2 \cos (X v+\varphi)+a b^2 \mathrm e^{b v},\end{math} and at a zero the cosine
is~$-a \mathrm{e}^{b v}.$ In particular the zeros of~\(F\) are isolated, so there are finitely many in~\begin{math} [-C,C]. \end{math}
Near each of them the second derivatives
of the approximating functions keep a strict sign. Rolle's theorem gives at most two zeros
there, counting multiplicity. On the compact remainder~$\min|F|>0$,
so uniform convergence excludes further zeros. This contradicts unbounded counts.

\emph{The range~$u < -C.$} Here the positive axial term dominates. Away from the transition, for~$t \le \kappa_m - \eta,$ this
is~\eqref{eq:subcritical-gaussian} together with Step~4. For~$\kappa_m - \eta \le t \le \kappa_m - C/L$ use the three Gaussian estimates. The ratio of
the pair to the axial term is at most~$C' \mathrm{e}^{-c' \left\lvert u \right\rvert}$ with~$ C' $ independent of~$ C. $ The ratio
of~$\mathcal E_h$ to the axial term is at most~$C' L^{-\gamma},$ since~$D (t) \le D_*.$ So~$\mathcal G_h > 0$ for~$C$ large.

\emph{The range~$u > u_{0}+C.$} Freeze the contour at~\(u_{0} + C.\) The outer pair is lowest there. So by the same Gaussian bounds the
integral of the absolute value of the integrand is
\begin{equation*}
  \mathcal{O} \left ( R L^{-1 / 2} \exp \left ( -L D_{*} - Y \left ( u_{0} + C \right ) \right ) \right ) = \mathcal{O} \left ( R L^{-1 / 2 - \gamma}
    \mathrm{e}^{-Y C} \delta^{\alpha} \right ) = \mathcal{O} \left ( \mathrm{e}^{-Y C} \delta^{\alpha} L^{-( 1 - 1 / p ) n_{0}} \right ) .
\end{equation*}
As in Step~9 it only decreases for larger~$t.$ On the other hand~\begin{math} \mathcal{E}_{h} \geq c' \delta^{\alpha} L^{-( 1 - 1 / p ) n_{0}} \end{math}
for~\(t \leq C_{0} \kappa_{m},\) by~\eqref{eq:cusp-tail}. The constants do not depend on~\(C.\) Taking~\(C\) large
gives~\begin{math} \mathcal G_h < 0 \end{math} throughout the remaining range. Adding the four counts proves the formula, and with it the last assertion
of Proposition~\ref{prop:finite-airy}.
\end{proof}

\subsection{Generic changes of parity}\label{sec:generic-parity}
Place a pair of bumps at each site of a chain of spacing~$ l $.
On short arcs the magnetic correction is cubic. Skipping one site
therefore costs an extra~\(c(2l)^3 - 2cl^3=6cl^3\) to leading order,
with~\begin{math} c>0 \end{math}. Each return costs another bump factor. The ordered
chain dominates, and displacing the middle pair gives two conjugate
terms whose sum oscillates in~\(1/h\).

\begin{proof}[Proof of Theorem~\ref{thm:generic-parity}]
We show that the set of potentials with infinitely many changes of parity contains a countable
intersection of sets~\(\mathcal{U}_{I, n}.\) Each~\(\mathcal{U}_{I, n}\) requires the signed gap to take both signs at possibly different values of \(h<1/n\) for each field in a compact interval~\begin{math} I. \end{math} Steps 1 and 2 define these sets, show that they are open and reduce the theorem to
their density. Steps 3 and 4 show that the spaces of potentials are Baire spaces and that we may start from a potential
analytic near the segment. Density is proved by adding a tiny perturbation, a chain of pairs of bumps along the
segment. Steps 5--7 express the sign of the gap through a resolvent and describe this resolvent near the wells. Steps 8--10
describe it on short arcs and show that the path visiting all sites of the chain in order has the least cost. Steps 11--13 sum
over all sequences of visits and find a cosine whose phase runs through many periods as~\begin{math} h \end{math} varies by a factor two.

\smallskip\noindent\emph{Notation.} In this proof~\begin{math} A=(-y,0), \end{math} points of the plane are written~$X=(x,y),$ and~$\Pi u ( X ) = u ( -X )$
is the inversion, which exchanges the wells~\( a_\pm=(\pm 1,0) \) and commutes with~\(P_{h,\varepsilon}.\)
Write~\(D\left(V,h,\varepsilon\right)=E_--E_+\) for the signed gap, where~\(E_{ \pm } ( V, h, \varepsilon )\) is the lowest
eigenvalue on functions of parity~$ \pm 1. $ Since~\begin{math} V \rightarrow \infty \end{math} at infinity the spectrum is discrete. We call the
potentials described before the theorem \emph{admissible}: smooth, even in each coordinate, equal to a given function
outside the closed disc, tending to infinity, positive except for nondegenerate zeros at~\begin{math} a_\pm, \end{math} with the segment as the
unique minimizing path and~\eqref{eq:nondegenerate}. The letters~$t,\alpha,\beta,\lambda,\kappa,M,R,J,T$ are redefined below and have no relation
to their use in Proposition~\ref{prop:finite-airy}.

\smallskip\noindent\emph{Step 1: the sets~$\mathcal {U}_{I, n}$ and the reduction to density.}
We first fix the space of potentials and~\begin{math} \varepsilon_*. \end{math} Let~\begin{math} V_0 \end{math} be the given potential and choose~$0<\mu\leq1$ with~\begin{math} D^{2}V_0(a_-)/2>\mu\mathrm{Id}. \end{math}
For the first assertion let~$\mathcal N$ be the set of admissible~\(V\) with~$D^{2}V( a_{-} ) / 2>\mu\mathrm {Id}.$ It is a neighborhood of~\(V_0\) in the space of admissible
potentials. For the second assertion let~\(\mathcal{N}\) be the cone. There all Hessians at the wells are those of~$V_0.$ In Step~7 we
choose~$\varepsilon_*$ in terms of~$\mu$ alone, so that it is the same for all~$V \in \mathcal{N}.$

Given~\(I\Subset\left ( 0, \varepsilon_{*}\right )\) a closed interval and~$n\ge1$,
let~\(\mathcal {U}_{I, n}\) consist of those~$V \in \mathcal{N}$ for which
\begin{equation*}
 \forall\varepsilon \in I\quad\exists h_{1}, h_{2} \in \left ( 0, 1 / n\right ):\qquad
 D\left ( V, h_{1}, \varepsilon\right )<0<D\left ( V, h_{2}, \varepsilon\right ).
\end{equation*}
The pair~\(( h_{1}, h_{2} )\) may depend on~$\varepsilon.$ Take compact intervals~\begin{math} I_{j}\uparrow\left ( 0, \varepsilon_{*}\right ) \end{math}
and let~\begin{math} V \in \bigcap_{j, n}\mathcal{U}_{I_{j}, n} \end{math}. Given~\(0 < \varepsilon < \varepsilon_{*},\) choose~$j$ with~\(\varepsilon \in I_{j}.\) For every~$n$
there are~\(h_{1}, h_{2} < 1 / n\) at which the gap has opposite signs. So both signs occur for arbitrarily small~$h$ at this
field. The ground state is even where~$D > 0$ and odd where~$D < 0,$ so its parity changes infinitely often
as~$h \downarrow 0.$ The intersection does not depend on~$\varepsilon,$ so one set of potentials serves all fields~\(0<\varepsilon<\varepsilon_{*}.\) Hence the set of potentials with the property claimed in the theorem contains~\begin{math} \bigcap_{j, n} \mathcal{U}_{I_{j}, n}, \end{math} a
countable intersection. By the definition of a residual set it remains to show that each~\(\mathcal{U}_{I_{j}, n}\) is open and dense in~$\mathcal{N}.$

\smallskip\noindent\emph{Step 2: openness of~\(\mathcal{U}_{I, n}.\)}
We show that a pair~\(( h_{1}, h_{2} )\) which works at~\(( V, \varepsilon )\) works in a whole neighborhood, and use compactness
of~$I.$

\emph{Dependence on~$V.$} Two admissible potentials~$V, \widetilde{V}$ agree outside the disc, so~$V - \widetilde{V}$ is bounded. The quadratic
forms for~$V$ and~$\widetilde{V}$ have the same domain and differ by at most~\begin{math} \left \lVert V - \widetilde{V} \right\rVert_{\infty} \left \lVert u
\right \rVert^{2}. \end{math} By the min--max principle in each parity space, for either parity
\begin{equation*}
 \left \lvert E_{ \pm }\left ( V, h, \varepsilon\right ) - E_{ \pm }\left ( \widetilde V, h, \varepsilon\right ) \right \rvert
 \leq \left \lVert V - \widetilde V \right\rVert_{\infty} .
\end{equation*}

\emph{Dependence on~\( ( h, \varepsilon ). \)} For fixed~\begin{math} V \end{math} the energies are continuous in~\(\left(h,\varepsilon\right)\) for~$h>0$.
Let~\begin{math} (h_j,\varepsilon_j) \to (h,\varepsilon) \end{math} with~\(h > 0.\)
For the upper bound test on compactly supported functions: $E_\pm$ is the infimum of the quotients
\begin{equation*}
  \left\lVert ( -\mathrm{i} h \nabla - \varepsilon A ) u \right\rVert^{2} + \int V \left\lvert u \right\rvert^{2}, \qquad u \in C_{c}^{\infty} (
    \mathbb{R}^{2} ),\ \left\lVert u \right\rVert = 1,\ \Pi u = \pm u,
\end{equation*}
and each quotient is continuous in~\(( h, \varepsilon ).\) An infimum of continuous functions is upper semicontinuous,
so~\begin{math} \limsup_{j} E_{ \pm } ( V, h_{j}, \varepsilon_{j} ) \leq E_{ \pm } ( V, h, \varepsilon ). \end{math}

For the lower bound let~$u_{j}$ be normalized eigenfunctions at~\(( h_{j}, \varepsilon_{j} ).\) Their energies are bounded by the
previous step. On a bounded set~$A$ is bounded, so~$u_{j}$ is bounded in~$H^{1}$ there. By Rellich's theorem and a diagonal
argument a subsequence converges in~\(L^{2}_{\mathrm{loc}}\) to some~$u.$ No mass escapes to infinity since, for a normalized
eigenfunction~$u$,
\begin{equation*}
 \int_{\left \lvert X \right \rvert>R}\left \lvert u \right \rvert^{2} \leq E_{ \pm } / \inf_{\left \lvert X \right \rvert>R}V\left ( X\right )
\end{equation*}
and the right side tends to zero as~\(R \to \infty.\) Therefore~\(u_j \to u\) in~$L^2,$ \begin{math} \left\lVert u \right\rVert=1, \end{math} and~$u$ has the same
parity. The functions~\((-\mathrm i h_j \nabla-\varepsilon_j A) u_j\) are bounded in~$ L^{2} $ and converge in distributions
to~\begin{math} (-\mathrm i h \nabla-\varepsilon A) u, \end{math} hence weakly in~\begin{math} L^2. \end{math} Norms are weakly lower semicontinuous, and Fatou's lemma applies
to~\(\int V \left\lvert u_{j} \right\rvert^{2}.\) So the energy of~\(u\) is at most\nobreakspace $\liminf_{j} E_{\pm} \lparen V,h_{j},\varepsilon_{j}\rparen ,$ and it is at
least\nobreakspace $E_ \pm \lparen V, h, \varepsilon\rparen .$

\emph{Conclusion.} Fix\nobreakspace $V \in \mathcal U_{I,n}$ and\nobreakspace $\varepsilon_0 \in I$ with a pair\nobreakspace $( h_{1}, h_{2} ).$ By the two continuity statements
\begin{displaymath}
  \lvert D ( \widetilde{V}, h_{i}, \varepsilon ) - D ( V, h_{i}, \varepsilon_{0} ) \rvert \leq 2 \lVert \widetilde{V} - V \rVert_{\infty}+
    \lvert D ( V, h_{i}, \varepsilon ) - D ( V, h_{i}, \varepsilon_{0} ) \rvert, \qquad i = 1, 2 .
\end{displaymath}
So the two strict inequalities persist for\nobreakspace $\varepsilon$ in an open interval\nobreakspace $I (\varepsilon_0)$ about\nobreakspace $\varepsilon_{0}$
and~$\lVert \widetilde{V} - V \rVert_\infty < r (\varepsilon_0).$ Finitely many of the intervals~$I (\varepsilon_0)$ cover\nobreakspace $I.$ Let~$r > 0$ be the smallest
of the corresponding radii. Every\nobreakspace $\widetilde{V} \in \mathcal {N}$ with~$\lVert \widetilde{V} - V \rVert_\infty < r$ is in\nobreakspace $\mathcal{U}_{I,n}.$ So this set is open in\nobreakspace $\mathcal {N}$ for the
sup norm, and a fortiori for the\nobreakspace $C^\infty$ topology.

\smallskip\noindent\emph{Step 3: the two spaces are Baire spaces.}
In a Baire space a countable intersection of open dense sets is dense, so that residual sets are large. Complete metric spaces and their open
subsets are Baire spaces. We check that this applies.

\emph{The cone.} Let\nobreakspace $V_0$ be admissible. Smooth functions supported in the disc form a complete metric space for the\nobreakspace $C^{\infty}$ topology. The conditions\nobreakspace $W \geq 0,$
evenness and vanishing of all derivatives on\nobreakspace $y = 0$ are preserved by limits. So the cone is closed, hence complete. All potentials\nobreakspace $V_{0} + W$
are admissible. Indeed adding\nobreakspace $W \geq 0$ increases lengths weakly and does not change the length of the segment, which therefore stays the unique
minimizer. As\nobreakspace $W$ is flat on the axis, the zeros, the Hessians there and the Jacobi operator of the segment are unchanged.

\emph{Neighborhoods of an admissible potential.} For the first assertion take the closed affine space\nobreakspace $\mathcal {A}$ of smooth functions
given by the exterior data, both symmetries and
$V\left(a_\pm\right)=0,\ \nabla V\left(a_\pm\right)=0.$ It is complete and contains all admissible potentials, since a
nonnegative function has zero gradient at its zeros. We show that the admissible potentials form an open subset of\nobreakspace \begin{math} \mathcal {A}. \end{math} Let\nobreakspace \begin{math} V \end{math} be
admissible and\nobreakspace \begin{math} \widetilde{V} \in \mathcal A \end{math} with\nobreakspace \begin{math} \widetilde{V} \to V \end{math} in\nobreakspace \begin{math} C^{2}. \end{math} Near\nobreakspace \begin{math} a_{\pm} \end{math} both functions vanish to second order,
so Taylor's formula and nondegeneracy give
\begin{displaymath}
  \lvert \widetilde{V} - V \rvert \leq \tfrac {1}{2} \lVert D^{2} ( \widetilde{V} - V ) \rVert_{\infty} \left \lvert X - a_{ \pm } \right \rvert^{2} \leq C \lVert D^{2}
    ( \widetilde{V} - V ) \rVert_{\infty} V .
\end{displaymath}
In the rest of the disc\nobreakspace \begin{math} V \end{math} is bounded below, and outside the disc the two functions agree. The Agmon length is the integral of\nobreakspace \begin{math} \sqrt {V} \lvert \dot {z} \rvert, \end{math} so
\begin{displaymath}
 \left(1 - \eta\right)V \leq \widetilde V \leq \left(1 + \eta\right)V, \qquad
 \sqrt{1 - \eta}\,d_{V} \leq d_{\widetilde V} \leq \sqrt{1 + \eta}\,d_{V},
 \qquad \eta\to0
\end{displaymath}
as\nobreakspace \begin{math}\widetilde V \to V\end{math}. In particular\nobreakspace \begin{math} \widetilde{V} \end{math} is positive except for the zeros\nobreakspace \begin{math}a_\pm,\end{math} which are nondegenerate, and it tends
to infinity. It remains to show that the segment is still the unique minimizer and nondegenerate.

Put\nobreakspace \begin{math} F\left ( y\right ) = \left ( d_{-} + d_{+}\right )\left ( 0, y\right ) \end{math} and let\nobreakspace \begin{math} \widetilde{F} \end{math} be the corresponding function for\nobreakspace \begin{math} \widetilde{V}. \end{math} (In Step~8 the letter\nobreakspace \begin{math} F \end{math} is again the field.) Every path between
the wells crosses the line\nobreakspace \begin{math} x = 0. \end{math} So the distance between the wells is~\begin{math} \min F, \end{math} and every minimizing path passes through a minimum
point of\nobreakspace \begin{math} F. \end{math} For the admissible\nobreakspace \begin{math} V \end{math}
\begin{equation*}
 F'\left ( 0\right ) = 0, \qquad F''\left ( 0\right )>0, \qquad \inf_{\left \lvert y \right \rvert \geq r}F\left ( y\right )>F\left ( 0\right )\quad\left ( r>0\right ).
\end{equation*}
The first statement holds by reflection. The second holds since the Hessian of\nobreakspace \begin{math} d_{-}+d_{+} \end{math} at the origin is nonnegative with
kernel the direction of the segment, see~\eqref{eq:second-variation-on-section}. The third holds by uniqueness of the minimizing path and
since~\begin{math} F \rightarrow \infty \end{math} at infinity.

These three properties pass to\nobreakspace \begin{math} \widetilde{F} \end{math} as follows. By the inverse function argument of \S\ref{sec:distance-from-one-well}, the minimizing
arcs from a well to points near the origin are unique for~$\widetilde{V}$ close to~$V,$ and~\begin{math} D^{2} d_{\widetilde{V}} ( a_{ \pm }, \cdot ) \end{math} is close
to~\begin{math} D^{2} d_{V} ( a_{ \pm }, \cdot ) \end{math} there. In fact by Lemma~\ref{lem:geodesic}, applied to a sequence~\(\widetilde{V}_{j} \to V,\) these arcs converge to
those of~$V,$ and the linearized operator is invertible at the limit. So we can fix~$r > 0$ with~\begin{math} \widetilde{F}'' \geq F'' ( 0 ) / 2 > 0 \end{math}
for~\(\left \lvert y \right \rvert \leq r\) and all~$\widetilde{V}$ close to~$V.$ By reflection~\(\widetilde{F}' ( 0 ) = 0,\) so on~\begin{math} \left\lvert y \right\rvert \le r \end{math} the
minimum of~$ \widetilde{F} $ is attained only at zero. For~$\left \lvert y \right \rvert \geq r$ we compare,
\[
  \inf_{\left\lvert y \right\rvert \ge r} \widetilde{F} \ge \sqrt{1-\eta} \inf_{\left\lvert y \right\rvert \ge r} F > \sqrt{1+\eta}\,F (0) \ge 
    \widetilde{F} (0)
\]
for~$\eta$ small. So every minimizing path for~\(\widetilde{V}\) passes through the origin. Its two halves are the unique minimizing arcs from the
wells to the origin. By reflection in~$ y $ these arcs are invariant, hence they lie on the axis. Thus the segment is the unique minimizing path. Finally~\begin{math} \widetilde{F}'' (0) > 0. \end{math}
The Hessian of~\(d_{ - }+d_{ + }\) for~$\widetilde{V}$ at the origin is diagonal by reflection and vanishes in the direction of the segment. So its kernel is this
direction, and after~\eqref{eq:second-variation-on-section} we saw that the kernel of the Jacobi operator is the image of this kernel under a linear
map. It has dimension one, which is~\eqref{eq:nondegenerate}. This proves openness. The set~\(\mathcal{N}\) is open
in the space of admissible potentials, hence in~\(\mathcal{A},\) so both choices of~\(\mathcal {N}\) are Baire spaces.

\smallskip\noindent\emph{Step 4: reduction to potentials analytic near the segment.}
To prove density we have to find an element of~$\mathcal{U}_{I,n}$ in every nonempty open subset~\(\mathcal{O}\) of~$\mathcal N.$ We show that~\( \mathcal O \) contains a
potential that is real analytic in a neighborhood of the segment. The neighborhood may be arbitrarily thin.

\emph{First assertion.} Let~\(V \in \mathcal{O}.\) Multiply~\(V\) by an even cutoff equal to one near the segment and convolve the product with a Gaussian of variance~$ s. $ The
result~\(V_s\) is entire and even in each coordinate, and as~$s \rightarrow 0$ it converges to~\(V\) with all derivatives near the segment. To restore the zeros of second order at~$a_{\pm},$ replace it by
\begin{equation*}
 V_s\left ( x, y\right ) - V_s\left ( 1, 0\right ) - \tfrac {1}{2}\left ( x^2 - 1\right )\partial_x V_s\left ( 1, 0\right ).
\end{equation*}
At~\(\lparen 1, 0 \rparen\) this function and its~\(x\) derivative vanish. Its~$ y $ derivative vanishes on the axis by evenness. The same holds at~\(\lparen -1,0\rparen\) by
evenness in~$x.$ The subtracted terms tend to zero with~$s,$ since~$V$ and~$\nabla V$ vanish at~\( ( 1, 0 ). \) Splice the function back into~\(V\) by an even cutoff which is
supported inside the disc and equal to one near the segment. The result is in~$\mathcal A$ and tends to~\(V\) in~\begin{math} C^\infty. \end{math} By the openness in Step~3 it is
admissible and in~$\mathcal {O}$ for small~$s.$

\emph{Second assertion.} Here~$V_0$ is analytic near the segment and the given potential is~\(V_0+W.\) Use
$W_r\left(x,y\right)=\chi\left(y/r\right)W\left(x,y\right)$ with~$0 \leq \chi\le1$ smooth and even,
zero on~$[-1,1]$ and one off~\begin{math} [-2,2] \end{math}. Then~\begin{math} W_r \end{math} is in the cone and vanishes for~\(\left \lvert y \right \rvert \leq r,\) so~$V_0+W_r$ is analytic near the segment.
All derivatives of~$ W $ are~$\mathcal O_m (\left\lvert y \right\rvert^m)$ for every~$m$ by flatness, and~\(W_r - W\) is supported in~\(\left\lvert y \right\rvert \le 2 r.\) A derivative of the
cutoff costs~\begin{math} r^{-1}. \end{math} Hence~\begin{math} \left \lVert W_{r} - W \right\rVert_{C^{k}} = O_{k, m}\left ( r^{m}\right ) \end{math} for all~\(k, m,\) and~\(W_{r} \rightarrow W\) in~\begin{math} C^{\infty}. \end{math}

From now on~\(V\) is a fixed admissible potential, analytic near the segment. We construct nonnegative functions~$B_t,$ even in each coordinate, supported in the disc
and vanishing near the axis, with~\begin{math} B_{t} \rightarrow 0 \end{math} in~$C^\infty$ as~$t \downarrow 0$ and~\begin{math} V + B_{t} \in \mathcal{U}_{I, n} \end{math} for small~\begin{math} t. \end{math} For the first assertion~\begin{math} V+B_t \end{math} is admissible
by Step~3, for the second~$B_{t}$ belongs to the cone. So this proves density. All constants below, also the choice of the chain and of~$ t, $ may depend on~\begin{math} V,I,n, \end{math} since density only asks for one element of~\begin{math} \mathcal U_{I,n} \end{math} in each~$\mathcal{O}.$ Only~$\varepsilon_*$ must not. It is fixed in
Step~7 in terms of the Hessian at the wells alone.

\smallskip\noindent\emph{The two parity levels.}

\smallskip\noindent\emph{Step 5: the sign of the gap as a resolvent matrix element.}
Put~$P = P_{h, \varepsilon}$ for the potential~\(V.\) We perturb~$P$ by~$ h $ times a projection that lifts the two lowest levels, so that the resolvent exists near these levels.

\emph{The trial states.} Near~$a_\pm$ replace~$V$ by its quadratic part. As~$A (a_\pm+X)=A (X)+A (a_\pm)$ and~$A (a_\pm)=0,$ this gives in both wells the same
magnetic oscillator. Its ground energy is~$h e_0,$ $e_0=e_0 \lparen \varepsilon\rparen > 0.$ Denote by~$f_\pm$ the normalized
oscillator ground states at~$a_{\pm}$ in the given gauge, cut off at radius~$h^{2/5}$
and renormalized. These states are Gaussians of width~$\sqrt h,$ see Step~7. The operator commutes with~$\Pi.$ The reflection~$ y \mapsto - y $ reverses the field, as does
complex conjugation. So we can choose
\begin{equation*}
 f_{+}=\Pi f_{-}, \qquad f_ \pm \left ( x,-y\right ) = \overline {f_ \pm \left ( x, y\right )}, \qquad
 Q = \sum_{ \pm }f_ \pm \langle f_ \pm , \cdot\rangle .
\end{equation*}
The supports of~$f_{ \pm }$ are disjoint, so~$Q$ is an orthogonal projection of rank two. It commutes with~$\Pi.$
For~$B\ge0$ inversion invariant,~\begin{math} \left \lVert B \right\rVert_{\infty} = o\left ( h\right ) \end{math}, set
\begin{equation*}
 G_{B}\left ( z\right ) = \left ( P + hQ + B - z\right )^{-1}, \qquad G\left ( z\right ) = G_{0}\left ( z\right ).
\end{equation*}

\emph{Existence of the inverse.} We claim that for real~\begin{math} \left \lvert z - he_{0} \right \rvert<ch \end{math}, with
$c>0$ small, the inverse is positive and of norm~\(\mathcal {O}\left ( h^{-1}\right )\).
Let~$\Pi_{h}$ be the spectral projection onto the two low states of~$P$. By
Lemma~\ref{lem:common-spectral} the two lowest levels of~$P$ are~\begin{math} h e_{0} + \mathcal{O} ( h^{3 / 2} ) \end{math} and the rest of the spectrum lies above~\(h ( e_{0} + 2 c_{1} )\) for some~\(c_{1} > 0,\)
uniformly for~$\varepsilon \in I.$ The potential differs from its quadratic part by~\begin{math} \mathcal{O} ( \left \lvert X - a_{ \pm } \right \rvert^{3} ), \end{math} which is of
size~\(h^{3 / 2}\) on the Gaussian. The cutoff at radius~\(h^{2 / 5} \gg \sqrt{h}\) costs~\begin{math} \mathcal O (\exp (-c h^{-1/5})). \end{math} Applying the inverse of~\begin{math} P-h e_0 \end{math} on the range of~\begin{math} 1 - \Pi_{h} \end{math} we obtain
\begin{equation*}
 \left\|(P-he_{0})f_ \pm \right\|=O(h^{3/2}),\qquad
 \left\|(1-\Pi_{h})Q\right\| \leq C h^{-1}\max_ \pm \left\|(P-he_{0})f_ \pm \right\|=O(\sqrt{h}).
\end{equation*}
For two orthogonal projections~\begin{math} Q, \Pi_{h} \end{math} of the same finite rank with~\begin{math} \left\lVert (1-\Pi_h) Q \right\rVert < 1 \end{math} one has
\begin{equation*}
  \left \lVert Q - \Pi_{h} \right \rVert = \max \left\{ \left \lVert ( 1 - \Pi_{h} ) Q \right \rVert, \left \lVert ( 1 - Q ) \Pi_{h} \right \rVert \right\} = \left \lVert (
    1 - \Pi_{h} ) Q \right \rVert .
\end{equation*}
The first equality follows from~\begin{math} ( Q - \Pi_{h} ) u = Q ( 1 - \Pi_{h} ) u - ( 1 - Q ) \Pi_{h} u, \end{math} a sum of orthogonal vectors. For the second, \begin{math} \left \lVert ( 1 - \Pi_{h} ) Q \right \rVert^{2} \end{math} is
one minus the least eigenvalue of~\(Q \Pi_{h} Q\) on~$\operatorname{ran} Q,$ and~\(\Pi_{h} Q \Pi_{h}\) on~$\operatorname{ran} \Pi_{h}$ has the same eigenvalues.
Hence~\begin{math} \|hQ - h\Pi_{h}\|=O( h^{3 / 2} ) \end{math}.
The operator~\(P + h \Pi_{h}\) has its two low levels raised to~\begin{math} h ( e_{0} + 1 ) + \mathcal{O} ( h^{3 / 2} ), \end{math} and the others are unchanged. So~\begin{math} P + h \Pi_{h} \geq h ( e_{0} + \min ( 1, 2 c_{1} ) ) - \mathcal{O} ( h^{3 / 2} ). \end{math} Replacing~$\Pi_{h}$ by~$Q$ costs
another~\(\mathcal{O} ( h^{3 / 2} ),\) and~$B \geq 0.$ This gives the claim, in the form
\begin{equation}\label{eq:p9-coercive}
  P + h Q + B - z \geq c h, \qquad \left \lvert z - h e_{0} \right \rvert < c h .
\end{equation}

The perturbation~$B$ raises each level of~$P$
by at most~\begin{math} \left \lVert B \right\rVert_{\infty} = o ( h ). \end{math} The two low states of~$P$ have opposite parity, since~\(f_{-} \pm f_{+}\) do. Thus both lowest parity levels of~$P + B$ lie in the
interval~\begin{math} \left \lvert z - h e_{0} \right \rvert < c h. \end{math}

\emph{The formula for the sign.} At the even level~$z_{B}$ of~$P + B$ we have
\begin{equation}\label{eq:p9-sign}
 \operatorname {sgn}\Delta_{h}^{\mathrm{sgn}}[B]
=\operatorname {sgn}\langle f_{-}, G_{B}\left ( z_{B}\right )f_{+}\rangle .
\end{equation}
Here~\(\Delta_{h}^{\mathrm{sgn}} [ B ]\) is the signed gap for the potential~$V + B.$
To prove this let~\(( P + B ) u = z u\) with~$\Pi u = \pm u,$ $u \neq 0$ and~$z$ in the interval. Adding~$h Q u$ on both sides, the eigenvalue equation becomes
\begin{math} u = hG_{B}\left ( z\right )Qu \end{math}, so~$Qu\ne0$. As~$Q u$ has the same parity as~$u,$ it is proportional to~\(f_{-} \pm f_{+}\). Pairing~\(u = h G_{B} ( z ) Q u\) with~$f_{-}$ and
cancelling the factor of proportionality we see that~$z$ solves
\begin{equation*}
 F_ \pm \left ( z\right ) = h\langle f_{-}, G_{B}\left ( z\right )\left ( f_{-} \pm f_{+}\right )\rangle = 1, \qquad
 F'_ \pm \left ( z\right ) = \tfrac h2\left \lVert G_{B}\left ( z\right )\left ( f_{-} \pm f_{+}\right ) \right \rVert^{2}>0.
\end{equation*}
For the derivative use~\begin{math} \partial_{z} G_{B} = G_{B}^{2} \end{math} and inversion symmetry, by which~\begin{math} \langle f_{-}, G_{B}^{j} ( f_{-} \pm f_{+} ) \rangle = \tfrac{1}{2} \langle f_{-} \pm f_{+}, G_{B}^{j} ( f_{-} \pm f_{+} )
\rangle \end{math} for~\(j = 1, 2.\) In particular~$F_{ \pm }$ is real and strictly increasing, so the level is the only solution in the interval. At~\(z = z_{B}\) we have~\(F_{+} = 1,\) hence
\begin{equation*}
  1 - F_{-}\left ( z_{B}\right ) = F_{+} ( z_{B} ) - F_{-} ( z_{B} ) = 2h\langle f_{-}, G_{B}\left ( z_{B}\right )f_{+}\rangle .
\end{equation*}
In particular the matrix element is real. The odd level~$z_{-}$ satisfies~\(F_{-} ( z_{-} ) = 1.\) As~$F_{-}$ increases, \(1 - F_{-} ( z_{B} )\) has the sign of~\(z_{-} - z_{B},\) which is the signed gap. This
proves~\eqref{eq:p9-sign}.

\smallskip\noindent\emph{Step 6: decay of the resolvent.}
Write~\(d = d_{V}\) and~\begin{math} S = d\left ( a_{-}, a_{+}\right ) \end{math}. We show that for compact sets~$U, U'$, any~$\delta>0$ and~\(j = 1, 2\),
\begin{equation}\label{eq:generic-agmon}
 \left \lVert \mathbf1_{U} G_{B}\left ( z\right )^{j}\mathbf1_{U'} \right \rVert
 \leq C_{\delta}\exp\left ( -\left ( d\left ( U, U'\right ) - \delta\right ) / h\right ),
\end{equation}
uniformly for~$\left \lvert z - h e_{0} \right \rvert < c h,$ $\varepsilon \in I$ and~$ B $ as in Step~5. This is an Agmon estimate: we conjugate by~$\mathrm e^{\phi/h}$ with a weight~$\phi$ that grows at
most like the Agmon distance, and check that the conjugated operator is still bounded below by~\begin{math} c h. \end{math}

\emph{The weight.} The operator~\(Q\) is not local. To let it commute with the weight we make~\begin{math} \phi \end{math} constant on the supports of~$ f_{ \pm }. $ Fix two small balls about the wells and
let~\(\hat d (X)\) be the distance from~\begin{math} U' \end{math} to~$ X $ when motion inside the balls is free, i.e.\ for the length element~\(\sqrt{V} \mathbf{1}_{\text{outside}} \left\lvert \mathrm{d} X \right\rvert.\) So each ball is collapsed
separately to a point. A path that enters a ball several times may be replaced between the first entry and the last exit by a shortest path. Hence passing from~$d$ to~$\hat d$
loses at most the sum of the two Agmon diameters, which we make smaller than~$\delta/4.$
To obtain~$\phi$, truncate~$ \hat{d} $ at a large constant and multiply by~\(1 - \eta\) for small~$\eta>0$. Then~$\phi$ is bounded, zero on~\begin{math} U' \end{math} and constant on each ball. Almost everywhere
\[
  \left\lvert \nabla \phi \right\rvert^2 \le (1-\eta)^2 V \le (1-\eta) V .
\]
For~$\eta$ small and the truncation constant large, \begin{math} \phi \geq d ( U, U' ) - \delta / 2 \end{math} on~$U.$

\emph{The lower bound.} For small~$h$ the support of each~$f_\pm$ lies in the corresponding half ball. Since~\begin{math} \phi \end{math} is constant there,
$[Q,\mathrm e^{\phi/h}]=0$. For~\begin{math} H=P+hQ+B-z \end{math} the conjugation changes~$-\mathrm i h \nabla-\varepsilon A$ into~\(-\mathrm{i} h \nabla-\varepsilon A+\mathrm{i} \nabla \phi.\) The cross terms are imaginary, as in Agmon's
identity~\eqref{eq:agmon-identity}, so
\begin{equation*}
 \operatorname {Re}\langle u, \mathrm{e}^{\phi / h}H\mathrm{e}^{-\phi / h}u\rangle
=\langle u, Hu\rangle - \left \lVert u\nabla\phi \right \rVert^{2} \geq c h\left \lVert u \right \rVert^{2}.
\end{equation*}
For the inequality take smooth~\begin{math} \chi_{1}^{2} + \chi_{2}^{2} = 1 \end{math} with~$\chi_{1}$ supported in the balls and equal to one on the concentric half balls. The IMS formula, recalled in \S\ref{sec:common-reduction}, writes the form of~$P$ at~$u$ as the sum of the forms at~$\chi_{1} u$
and~$\chi_{2} u$ up to~\begin{math} h^{2} \sum_{i} \left \lVert u \nabla \chi_{i} \right \rVert^{2} = \mathcal{O} ( h^{2} ) \left \lVert u \right \rVert^{2}. \end{math} The cutoffs are constant on the supports of~$f_{ \pm },$ so~$Q$ splits in the same way.
\begin{itemize}
\item Inside the balls~\(\nabla \phi = 0,\) and~$H \geq ch$ by~\eqref{eq:p9-coercive}.
\item On the support of~$\chi_{2}$ the term~$Q$ vanishes, and
\begin{math} V - \left \lvert \nabla\phi \right \rvert^{2} \geq \eta V \end{math}. There~$V$ has a positive lower bound, so~\(\eta V - z \geq c' > c h\) for small~$h.$
\end{itemize}
For~$h$ small the localization error is absorbed, with a smaller constant~$c.$

\emph{Conclusion.} The lower bound shows that~\begin{math} \mathrm{e}^{\phi / h} H \mathrm{e}^{-\phi / h} \end{math} has an inverse of norm at most~$C / h,$ and this inverse is~\begin{math} \mathrm{e}^{\phi / h}G_{B} ( z )\mathrm{e}^{-\phi / h}. \end{math}
Taking powers, \begin{math} \left \lVert \mathrm{e}^{\phi / h}G_{B}\left ( z\right )^{j}\mathrm{e}^{-\phi / h} \right \rVert \leq \left ( C / h\right )^{j} \end{math}.
As~$\phi = 0$ on~$U'$ and~\begin{math} \phi \geq d ( U, U' ) - \delta / 2 \end{math} on~$U,$
\begin{equation*}
  \left \lVert \mathbf{1}_{U} G_{B} ( z )^{j} \mathbf{1}_{U'} \right \rVert \leq \sup_{U} \mathrm{e}^{-\phi / h} \cdot ( C / h )^{j} \leq ( C / h )^{j} \mathrm{e}^{-( d ( U, U' ) - \delta / 2 ) / h} .
\end{equation*}
The remaining~$\delta / 2$ absorbs the powers of~\(h^{-1},\) which proves~\eqref{eq:generic-agmon}.

We shall use two variants. First, let~$U$ be closed but unbounded. The proof gives~\eqref{eq:generic-agmon} with~\(\min \{ d ( U, U' ), K \}\) in place
of~\(d ( U, U' )\) for any constant~$K,$ by truncating at~$K.$ Secondly, let~$U$ be compact and disjoint from~$U'$ and the wells. Then the bound~\eqref{eq:generic-agmon} also holds
for~\begin{math} ( -\mathrm{i} h \nabla - \varepsilon A ) G ( z ) \mathbf{1}_{U'}. \end{math} Indeed~\begin{math} w = G ( z ) \mathbf{1}_{U'} g \end{math} solves~\(( P - z ) w = 0\) on a neighborhood of~$U,$ for small~$h.$ Testing with~$\varkappa^{2} w$ for a
cutoff~$\varkappa$ in this neighborhood gives
\begin{equation*}
  \left \lVert ( -\mathrm{i} h \nabla - \varepsilon A ) ( \varkappa w ) \right \rVert^{2} + \int ( V - z ) \left \lvert \varkappa w \right \rvert^{2} = h^{2} \left \lVert w \nabla \varkappa \right \rVert^{2} ,
\end{equation*}
so derivatives on separated sections of the barrier are absorbed into the arbitrary loss~$\delta$.

\smallskip\noindent\emph{Near the wells.}

\smallskip\noindent\emph{Step 7: the function~$G f_{-}$ near~$a_{-},$ and the choice of~$\varepsilon_{*}.$}
We show that near~$a_{-}$ the function~$G f_{-}$ equals~\begin{math} h^{-3 / 2} \mathrm{e}^{-\Psi / h} \end{math} times a nonvanishing amplitude, for all fields up to an~$\varepsilon_{*}$ which does not depend on the width of
the analytic neighborhood.

\emph{The quadratic phase.} Write~\(\Psi = R + \mathrm{i} J\) for the left phase of~\eqref{eq:one-well-phase}, with~$R$ even and~$J$ odd in~$y$ by reflection. (Here~$J$ is not the Jacobi operator.) Set~\(s = x + 1\). By evenness in~$y$ the
quadratic part of~$V$ at~$a_{-}$ is~\begin{math} \alpha^{2}s^{2} + \beta^{2}y^{2} \end{math} with~\(\alpha, \beta > 0.\)
We claim that the quadratic part of~$\Psi$ is
\begin{equation*}
 \Psi_{2} = \tfrac {1}{2}\kappa\left ( \alpha s^{2} + \beta y^{2}\right )
+\mathrm{i}\varepsilon\frac{\alpha}{\alpha + \beta}sy, \qquad
 \kappa = \sqrt{1 + \varepsilon^{2} / \left ( \alpha + \beta\right )^{2}}.
\end{equation*}
Since~\(A = ( -y, 0 ),\) this form satisfies
\begin{equation*}
  \nabla \Psi_{2} + \mathrm{i} \varepsilon A = \left( \kappa \alpha s - \mathrm{i} \varepsilon \frac{\beta}{\alpha + \beta} y,\ \kappa \beta y + \mathrm{i} \varepsilon \frac{\alpha}{\alpha + \beta} s \right).
\end{equation*}
On squaring and adding, the terms in~$s y$ cancel and
\begin{equation*}
 \left ( \nabla\Psi_{2} + \mathrm{i}\varepsilon A\right )^{2}
=\left ( \kappa^{2} - \varepsilon^{2} / \left ( \alpha + \beta\right )^{2}\right )
 \left ( \alpha^{2}s^{2} + \beta^{2}y^{2}\right ) = \alpha^{2} s^{2} + \beta^{2} y^{2} .
\end{equation*}
This is the quadratic part of the eikonal equation in~\eqref{eq:one-well-phase}, and at~$\varepsilon = 0$ it is the solution~$d_{-}.$ So~$\Psi_{2}$ is its continuation in the field. It also shows that the oscillator ground state
is a multiple of~\(\mathrm{e}^{-\Psi_{2} / h}\) with~\begin{math} e_{0} = \operatorname{div} ( \nabla \Psi_{2} + \mathrm{i} \varepsilon A ) = \kappa ( \alpha + \beta ). \end{math}

\emph{The field range.} In the cone the Hessians at the wells are fixed. For both assertions
\begin{math} D^{2}V( a_{-} ) / 2 \geq \mu\mathrm{Id} \end{math} on~$\mathcal{N}$ with the number~\(0<\mu\le1\) of Step~1. So~\(\alpha, \beta \geq \sqrt{\mu}.\) We choose~$\varepsilon_{*},$ depending only on~$\mu,$ such that for~\(0 < \varepsilon < \varepsilon_{*}\) three conditions hold.
\begin{itemize}
\item[(i)] $2(\kappa-1)<1/2.$ This is used in Step~11.
\item[(ii)] The matrix~\begin{math} \mathcal{Z}=D (\nabla \Psi_{2}+\mathrm{i} \varepsilon A) \end{math} has~\begin{math} \mathcal Z+\mathcal Z^* > 0. \end{math} Its Hermitian part has diagonal entries~\begin{math} \kappa \alpha,\kappa \beta \end{math} and off-diagonal entries~\begin{math} \mp \mathrm i \varepsilon/2, \end{math} so~$\varepsilon^2 < 4 \mu$
suffices. Then the flow of~$-2 (\nabla \Psi_2+\mathrm i \varepsilon A)$ contracts.
\item[(iii)] The linearized equation for the magnetic path at the well is solvable, by the following estimate.
\end{itemize}
The path starting at the well and ending at~$X$ solves~\begin{math} -\ddot{z} + \tfrac{1}{2} \nabla V ( z ) + \mathrm{i} \varepsilon ( D A - D A^{T} ) \dot{z} = 0 \end{math} on~$\mathbb{R}_{-}.$ At the constant path~\(z = a_{-}\) with Dirichlet data the linearization
is~\(L_{0} + K_{\varepsilon},\) where~\begin{math} L_{0}=-\partial_{s}^{2} + D^{2}V( a_{-} ) / 2 \end{math} and~\begin{math} K_{\varepsilon} = \mathrm{i} \varepsilon ( D A - D A^{T} ) \partial_{s}. \end{math} The sine transform diagonalizes~$L_{0}$ and gives
\begin{equation*}
 \|L_{0}^{-1}\|_{L^{2} \to H^{2}\cap H^{1}_{0}}
 \leq C\sup_{\xi\ge0}( 1 + \xi^{2} )\left\|\left ( \xi^{2} + D^{2}V( a_{-} ) / 2\right )^{-1}\right\| \leq C',
\end{equation*}
where we may take~\(C'=C / \mu,\) since~\begin{math} ( 1 + \xi^{2} ) / ( \mu + \xi^{2} )\le1 / \mu \end{math}.
The magnetic term~$K_{\varepsilon}$ is~$O( \varepsilon )$ from~$H^{2}$ to~$L^{2}$. Condition (iii) is
\begin{math} \|K_{\varepsilon} L_{0}^{-1}\| \leq C_{\mu}|\varepsilon|<1 / 2 \end{math}. Then~\begin{math} L_{0} + K_{\varepsilon} = ( I + K_{\varepsilon} L_{0}^{-1} ) L_{0} \end{math} is invertible by the Neumann series.

\emph{Reaching the nonlinear phase.} The analytic neighborhood of the potential may be thin, so we work on a ball of small radius~\begin{math} r \end{math} about~\begin{math} a_- \end{math} and rescale. On a fixed complex ball
\[
 r^{-2}V\left(a_-+rX\right)\longrightarrow\tfrac{1}{2} D^{2}V\left(a_-\right)X\cdot X,
 \qquad r^{-1}A\left(a_-+rX\right)=A\left(X\right),
\]
the first with all derivatives as~\begin{math} r \to 0. \end{math} After the substitution~$z=a_-+r w$ the equation for the path becomes a small perturbation of the linear one with the \emph{same}~$\varepsilon.$ So for~\(r\) small, chosen for each potential
separately, the implicit function theorem gives~$\Psi$ as in \S\ref{sec:analytic-flux}, holomorphic on a complex ball of radius~$\asymp r$ and close to~$\Psi_2$ after rescaling, for all~$\varepsilon$ in a complex neighborhood of~$I.$
By~(ii) the flow of~\(-2 ( \nabla \Psi + \mathrm{i} \varepsilon A )\) contracts this ball. This is what the transport construction of \S\ref{sec:analytic-flux} needs, with the arcs~$K_{a}$ there replaced by the single point~$a_{-}.$

\emph{The local quasimode.} Cut off the solution of~\eqref{eq:transport-recursion} after analytic truncation, i.e.\ after~$\lfloor c / h \rfloor$ terms. Let~$u$ be the normalized result and~$E$ its Rayleigh quotient~\(\langle u, P u \rangle.\)
On the support of the cutoff derivatives~$R>0$, and the truncation error is exponentially small by \S\ref{sec:analytic-flux}. The Rayleigh quotient minimizes~\(\left \lVert ( P - z ) u \right \rVert\) over~$z.$ So
\begin{equation*}
 \|( P - E )u\| \leq C\mathrm{e}^{-c_{0} / h}, \qquad E / h \to e_{0},
 \qquad \langle f_{-}, u\rangle\to1.
\end{equation*}
For the last two limits scale by~$\sqrt{h}$ about~$a_{-}.$ The scaled function converges in~$L^{2}$ to the normalized Gaussian~\(\mathrm{e}^{-\Psi_{2}}\) by dominated convergence, and we choose the constant phase of~$u$ to match that of~$f_{-}.$
For each fixed potential~\(\inf_{I} c_{0}>0\) by compactness of~$I.$ We denote this infimum by~$c_{0}$ again.
In particular~$E$ lies in the interval of~\eqref{eq:p9-coercive}.

\emph{Comparison with~\(G ( E ) f_{-}.\)} The support of~$u$ avoids that of~$f_{+},$ so~\begin{math} Q u = \langle f_{-}, u \rangle f_{-}. \end{math}
Applying~\(G\left ( E\right )\) to~\begin{math} \left ( P + hQ - E\right )u = ( P - E ) u + h Q u \end{math} gives
\begin{equation}\label{eq:p9-quasimode}
 u - h\langle f_{-}, u\rangle G\left ( E\right )f_{-} = G\left ( E\right )\left ( P - E\right )u,
 \qquad \left \lVert G\left ( E\right )\left ( P - E\right )u \right \rVert \leq C h^{-1}\mathrm{e}^{-c_{0} / h}.
\end{equation}
On a smaller ball~\(R<c_{0} / 2\), so there the error is exponentially smaller than~$u,$ which is of size~\begin{math} h^{-1 / 2} \mathrm{e}^{-R / h}. \end{math} Both terms on the left satisfy an elliptic equation away from the support of~$f_{-}.$ So the interior
estimate~\eqref{eq:interior-estimate} on balls of radius~$h$ turns the~$L^{2}$ bound into a pointwise one at fixed positive distances from~$a_{-}.$ Dividing by~\(h \langle f_{-}, u \rangle\) we get there
\begin{equation}\label{eq:p9-well-asymptotics}
 G\left ( E\right )f_{-} = h^{-3 / 2}\mathrm{e}^{-\Psi / h}\left ( b + o\left ( 1\right )\right ), \qquad b\ne0 .
\end{equation}
The amplitude~$b$ is a continuous function of~\(( X, \varepsilon ),\) and the~$o ( 1 )$ is uniform on~$I.$ By inversion the corresponding formula for~\(G ( E ) f_{+}\) holds near~$a_{+},$ with~$-X$ in place of~$X.$

\emph{The magnetic excess~\(R - d_{-}.\)} We need how much~$R$ exceeds the electric distance~$d_{-}.$
By the quadratic formula above, the Hessian of~$R-d_-$ at the well is
$\left(\kappa-1\right)\operatorname{diag}\left(\alpha,\beta\right)>0$, and~\begin{math} \kappa-1 \end{math} is bounded below on~$I.$ The functions~\begin{math} R,d_- \end{math} are smooth near~\(a_-\) and their difference vanishes to second order at~$a_{ - }.$
So on a possibly smaller ball~\begin{math} R-d_- \end{math} is strictly convex. By evenness in~\(y\) its minimum on vertical lines is attained on the axis. With compactness of~\(I\) this gives
\begin{equation*}
 \left ( R - d_{-}\right )\left ( x, y\right ) \geq \left ( R - d_{-}\right )\left ( x, 0\right ), \qquad
 \partial_{x}\left ( R - d_{-}\right )\left ( x, 0\right ) \geq c_{I}\left ( x + 1\right )\quad\left ( x>-1\right ).
\end{equation*}
We fix this ball~$\mathcal{W}$ about~$a_{-}$ from now on.

\smallskip\noindent\emph{Short arcs.}

\smallskip\noindent\emph{Step 8: the kernel of~$G ( E )$ at short distance.}
We show that away from the wells~$G ( E )$ has a kernel of the form~\begin{math} h^{-3 / 2} \mathrm{e}^{-L / h} \end{math} at short distance, and that a field increases~$\operatorname{Re} L$ by a term cubic in the distance.

\emph{The local kernel.} Fix a compact subsegment of the open segment between the wells and let~\(v_{0}>0\) be the minimum of~$V$ on it. For real
points~$X, Y$ near the subsegment we repeat the construction of~\eqref{eq:bridge-kernel}, which was carried out near the origin for a potential close to one. All constants
below may depend on~$V, I$ and the subsegment, but not on its points or on~$ \varepsilon \in I. $

The Hamilton--Jacobi equation~\eqref{eq:p8-hamilton-jacobi}, the transport equations~\eqref{eq:p8-transport} and the
factorial bounds~\eqref{eq:p8-factorial} only use that~\(V\) is analytic on complex balls of radius~$2b_{1}$ about the points of the subsegment, and that the fixed point
equation behind~\eqref{eq:p8-path-equation} is a contraction. Its constant is~\begin{math} \mathcal O(|s|^2+|s\varepsilon|),\end{math} so it suffices to take the times~$|s|\leq2s_0$
small, while~\(\varepsilon\) stays in~$ I. $ The value of the potential enters
through~\eqref{eq:p8-u1}, which we replace as follows. Since~\begin{math} U_1 \end{math} is analytic and~\begin{math} U_1(0,Y,Y)=V(Y) \ge v_0,\end{math} we can choose~$b_{1}$ and then~$s_{0}$ so small that
\begin{equation}\label{eq:p9-u1}
 \left\lvert U_1(s,X,Y)-V(Y)\right\rvert\leq\tfrac1{16}V(Y),\qquad |X-Y|\leq b_1,\ 0\leq s\leq s_0,
\end{equation}
for real~$Y$ near the subsegment. As the field term in~\eqref{eq:p8-fixed-time-action} is imaginary for real points, the approximate heat kernel~$k_{s}$ of~$P$ satisfies
\begin{equation}\label{eq:p9-gaussian-bound}
 |k_{s}( X, Y )| \leq C( hs )^{-1}\exp\left ( -\frac1h\left ( \frac{r^{2}}{4s} + \tfrac{15}{16}V( Y )s\right )\right ), \qquad r=|X - Y|.
\end{equation}

\emph{Comparison with~\(G( E ).\)} Let~$\mathcal{D}$ be a small ball about a point of the subsegment and~$\chi_{0}$ a cutoff equal to one on a neighborhood of~$\overline{\mathcal{D}}$ and
supported in a ball of radius less than~$b_{1}.$ We take these balls so small that they avoid the supports of~$f_ \pm .$ Integrate~\(\chi_{0}k_{s}\) against~\(\mathrm{e}^{sE / h}\,\mathrm{d}s / h\)
over~\(0<s<s_{0}\) and denote by~$K_{0}$ the resulting operator on~\(L^{2}( \mathcal{D} ).\) By~\eqref{eq:p8-time-derivative} the function~\(( P - E )K_{0}f - f\) consists of three terms, which~\eqref{eq:p9-gaussian-bound} bounds.
\begin{itemize}
\item The upper limit~\(s = s_{0}\) gives a term of size~\begin{math} \exp( -\tfrac{15}{16}v_{0}s_{0} / h ) \end{math} up to powers of~$h.$
\item The truncation of the expansion gives the factor~\(\mathrm{e}^{-c_{*}/h}\) of~\eqref{eq:p8-residual-small}.
\item The commutator~\([P, \chi_{0}]\) lives where~\(r \geq c_{1}>0.\) There~\begin{math} r^{2} / ( 4s ) \geq c_{1}^{2} / ( 4s_{0} ). \end{math}
\end{itemize}
So for some~$\gamma>0$ we have~\begin{math} ( P - E )K_{0} = 1 + \mathcal{O}( \mathrm{e}^{-2\gamma / h} ) \end{math} as operators on~\(L^{2}( \mathcal{D} ).\) As~\(QK_{0} = 0,\) the same holds for~\(P + hQ - E.\) We
apply~\(G( E ),\) which has norm~\(\mathcal{O}( h^{-1} ),\) and find
\begin{equation}\label{eq:p9-local-parametrix}
 G( E )f = K_{0}f + \mathcal{O}\big( h^{-1}\mathrm{e}^{-2\gamma / h}\|f\|\big ), \qquad f \in L^{2}( \mathcal{D} ).
\end{equation}
Finitely many balls~$\mathcal{D}$ cover the subsegment, so~$\gamma$ is uniform.

\emph{The integral over~$s.$} It remains to compute the kernel of~$K_{0}$ for distinct~$X, Y$ at small distance~$r.$ Put~\(s = ru.\)
By~\eqref{eq:p8-fixed-time-action} the phase divided by~$r$ is
\begin{equation*}
 \frac1{4u} + u\,U_{1}( ru, X, Y ) - \frac{\mathrm{i}\varepsilon}{r}\int_{[Y, X]}A\cdot\mathrm{d}X ,
\end{equation*}
and the last term does not depend on~$u.$ As~$r\to0$ the first two terms tend to~\begin{math} 1 / ( 4u ) + uV( Y ), \end{math} with a simple minimum at~\(u = 1 / ( 2\sqrt{V( Y )} )\) and minimal value~\(\sqrt{V( Y )}.\) We
split the integral at the ends of the interval
\begin{equation*}
 \mathcal{I}_{Y} = \left [\frac1{4\sqrt{V( Y )}}, \frac1{\sqrt{V( Y )}}\right ],
\end{equation*}
which is contained in~\(( 0, s_{0} / r )\) for~\(r \leq s_{0}\sqrt{v_{0}} / 2.\)

On~$\mathcal{I}_{Y}$ and for small~$r$ the phase is a small analytic perturbation of the limit. So it has one nondegenerate critical point there, and
steepest descent applies as in the proof of~\eqref{eq:bridge-kernel}. The critical value is~\(L( X, Y ) / r,\) where~$L$ is the action from~$Y$ to~$X$ which is
stationary also in the time. Its real part tends to~$\sqrt{V( Y )}$ as~$r\to0.$

Outside~$\mathcal{I}_{Y}$ we use~\eqref{eq:p9-u1}. The convex function~\begin{math} 1 / ( 4u ) + \tfrac{15}{16}uV( Y ) \end{math} has its minimum inside~$\mathcal{I}_{Y}.$ So outside it is at least the smaller of its values at the two ends,
\begin{equation*}
 \frac1{4u} + \tfrac{15}{16}uV( Y ) \geq \min\left\{\tfrac{79}{64}, \tfrac{19}{16}\right\}\sqrt{V( Y )} = \tfrac{19}{16}\sqrt{V( Y )}, \qquad u \in ( 0, s_{0} / r )\setminus\mathcal{I}_{Y} .
\end{equation*}
For small~\begin{math}r\end{math} this exceeds~\( \operatorname {Re}L / r \) by at least~$\sqrt{V(Y)} / 8.$ The contribution of these~\begin{math} u \end{math} is therefore exponentially smaller than~$\mathrm e^{-\operatorname{Re}L/h}$ for fixed~$r>0.$

We count powers of~$h.$ The measure~\begin{math}\mathrm{d}s/h\end{math} and the factor~\((4\pi hs)^{-1}\) give~\(h^{-2},\) and the Gaussian integral gives~\begin{math} h^{1 / 2}. \end{math} By~\eqref{eq:p8-symbol-bounded}
the amplitude is~$ a_0+\mathcal O(h), $ and~\(a_0\) never vanishes. The factor~$\mathrm e^{sE/h}$ tends to~$\mathrm{e}^{se_{0}},$ because~\begin{math} E/h \to e_0. \end{math}
Together with~\eqref{eq:p9-local-parametrix} this shows that~$G (E)$ between separated small balls is the operator with kernel
\begin{equation}\label{eq:p9-local-kernel}
  h^{-3/2}\mathrm{e}^{-L\left(X,Y\right)/h}\left(b_{1}\left(X,Y\right)+o\left(1\right)\right),\qquad b_{1}\ne0,
\end{equation}
up to an error~\(\mathcal O (\mathrm e^{-\gamma/h})\) in operator norm. (The amplitude~\(b_{1}(X,Y)\) is not the radius~\begin{math} b_{1} \end{math} above.) Here~\begin{math} L (X,Y) \end{math} is the stationary action with free time for~$\dot X^2/4+V-\mathrm i \varepsilon A \cdot \dot X.$
The number~$ \gamma $ was fixed before the separation of the balls. As~\(\operatorname{Re} L \to 0\) for~$r \to 0,$ we can now shrink the separation
bound so that~\(\operatorname{Re}L<\gamma / 2.\) Then the operator error is exponentially smaller than the local
kernel term. We keep this error in operator norm.

\emph{The action at short distance.} For~\(r = \left \lvert X - Y \right \rvert\) we claim
\begin{equation}\label{eq:generic-cubic}
 \operatorname {Re}L\left ( X, Y\right ) = d\left ( X, Y\right ) + \frac{\varepsilon^{2} r^{3}}{24\sqrt{V\left ( Y\right )}} + O_{I}\left ( r^{4}\right ),
 \qquad
 \operatorname {Im}L\left ( X, Y\right )=-\varepsilon\int_{[Y, X]} A\cdot\mathrm{d}X + O_{I}\left ( r^{3}\right ).
\end{equation}
At zero field the action with free time is the Agmon distance~\(d ( X, Y ).\) To find the effect of the field fix the duration~$\tau \asymp r,$ rescale time to~\([ 0, 1 ]\) and vary the chord from~$Y$ to~$X$ on~\([0, 1]\)
by~$w$ with zero endpoints. The stationary correction is~\(\mathcal {O}\left ( r^{2}\right )\)
in~$C^{1}$ by the rescaled equation preceding the transport construction
in the proof of Theorem~\ref{thm:flat-bumps}. In the action of the varied chord
\begin{itemize}
\item the kinetic term is~\begin{math} \int ( ( X - Y )^{2} + w' \cdot w' ) / ( 4 \tau ), \end{math} since the cross term integrates to zero;
\item the potential contributes its value on the chord, \(\tau \int \nabla V ( Y ) \cdot w,\) and terms of order~\begin{math} \tau r \left \lvert w \right \rvert + \tau \left \lvert w \right \rvert^{2} = \mathcal{O} ( r^{4} ); \end{math}
\item the field contributes the chord integral, the linear term~\begin{math} \mathrm{i} \varepsilon \int ( F ( X - Y ) ) \cdot w \end{math} after an integration by parts, and a quadratic term~\begin{math} -\mathrm{i} \varepsilon \int ( D A\,w ) \cdot w' = \mathcal{O} ( r^{4} ). \end{math}
\end{itemize}
Thus up to~\(\mathcal{O}\left ( r^{4}\right )\) the change is
\begin{equation*}
 \int_{0}^{1}\left ( \frac{w'\cdot w'}{4\tau}
+\left ( \tau\nabla V\left ( Y\right ) + \mathrm{i}\varepsilon F\left ( X - Y\right )\right )\cdot w\right )\,\mathrm{d}u,
 \qquad F = DA - DA^{T} .
\end{equation*}
Here the dot product is bilinear. Abbreviate the constant linear coefficient by~$v.$ The equation for the critical point is~\(w'' = 2 \tau v,\) so~\(w = \tau v u\left ( u - 1\right )\). At a critical point of a quadratic
functional the value is half of its linear part,
\begin{equation*}
  \tfrac{1}{2} \int_{0}^{1} v \cdot w\,\mathrm{d} u = \tfrac{1}{2} \tau\,v \cdot v \int_{0}^{1} u ( u - 1 )\,\mathrm{d} u = -\tau v\cdot v / 12 .
\end{equation*}
For our field~\begin{math} \left \lvert F ( X - Y ) \right \rvert = r, \end{math} so
\begin{equation*}
  v \cdot v = \tau^{2} \left \lvert \nabla V ( Y ) \right \rvert^{2} - \varepsilon^{2} r^{2} + 2 \mathrm{i} \varepsilon \tau \nabla V ( Y ) \cdot F ( X - Y ) .
\end{equation*}
Thus the real increment over zero field is~\(\tau\varepsilon^{2}r^{2} / 12\), and the imaginary one beyond the chord integral is~\begin{math} \mathcal{O} ( \tau^{2} r ) = \mathcal{O} ( r^{3} ). \end{math}

It remains to make the action stationary in~$\tau.$
The chord integral is independent of time. The remaining dependence on the field is~\(\mathcal{O} ( r^{3} )\) as a function of~$\tau / r,$ with derivatives. The second derivative of the zero-field action in the variable~$\tau / r$ is of order~$r$.
So the stationary value of~$\tau / r$
changes by~\(\mathcal {O}\left ( r^{2}\right )\), and this changes the action by~\(\mathcal{O} ( r \cdot r^{4} ).\) At zero field~\begin{math} \tau = r / ( 2 \sqrt{V ( Y )} ) + \mathcal{O} ( r^{2} ). \end{math} Substitution in~\(\tau \varepsilon^{2} r^{2} / 12\) gives~\eqref{eq:generic-cubic}. The expansions
are analytic in~\begin{math} Y, r, \left ( X - Y\right ) / r \end{math}, so differentiating the imaginary remainder
costs at most one power of~$r$.

\smallskip\noindent\emph{Step 9: the chain of sites and the claim.}
We place sites on the axis and assign to each a cost, such that a step from one site to the next costs exactly the difference.
Take~$a>0$ small and then~$N$ large. Put
\begin{equation*}
 l = \left ( 1 - a\right ) / N, \quad x_{j} = -1 + a + jl, \quad X_{j} = \left ( x_{j}, 0\right )\quad\left ( 0 \leq j \leq 2N\right ),
 \qquad D_{a} = d_{-}\left ( X_{0}\right ), \quad R_{a} = R\left ( X_{0}\right ).
\end{equation*}
So~\(X_0\) and~\begin{math} X_{2 N}=-X_0 \end{math} are at distance~\begin{math} a \end{math} from the wells, inside~\begin{math} \mathcal {W} \end{math} and its reflection, and~\begin{math} X_N=0. \end{math} Since \(R-d_-\) and its gradient vanish at~\begin{math} a_{-}, \end{math} we have~\begin{math} R_a - D_a=\mathcal O (a^2). \end{math}
Set~\begin{math} C_{j}=\operatorname{Re}L\left(X_{j},X_{j+1}\right) \end{math} for~$ j<2N $ and
\[
 T=2R_a+\sum_{j<2N} C_j=S+2\left(R_a - D_a\right)+O_{a,I}\left(l^2\right).
\]
For the second equality we use that the Agmon distance is additive along the segment, so~\begin{math} S=2 D_a+\sum_{j < 2 N} d (X_j,X_{j+1}). \end{math} Each of the~\(2 N=\mathcal O (1/l)\) cubic corrections in~\eqref{eq:generic-cubic} is~$\mathcal O (l^3).$

Let~\begin{math} P_j \end{math} multiply by the indicator of a shrinking ball about~$X_{ j }$, of radius \(2h^{3/4}\). For \(t\le h\le2t\) these balls contain the supports of the bumps constructed in Step~11, since \(t^{3/4}+t^3<2h^{3/4}\) for small \(t\).
At the two ends use the functionals~\begin{math} P_{-1}=\langle f_-,\cdot\rangle \end{math} and
\begin{math} P_{2N+1}=\langle f_{+},\cdot\rangle \end{math}. So~$P_{-1}^{*}$ multiplies a number by~$f_{-},$ and~\begin{math} P_{-1} G P_{2 N + 1}^{*} = \langle f_{-}, G f_{+} \rangle. \end{math} Put
\begin{equation*}
 b_{-1} = 0, \qquad b_{j} = R_{a} + \sum_{i = 0}^{j - 1} C_{i}\quad\left ( 0 \leq j\le2N\right ),
 \qquad b_{2N + 1} = T.
\end{equation*}
This sequence is strictly increasing. We claim for some~$\sigma>0$, all~$\delta>0$ and~\(G = G\left ( E\right )\),
\begin{equation}\label{eq:chain-resolvent}
 \|P_{i} G P_{j}^{*}\| \leq C_{\delta}
 \exp\big( -( b_{j} - b_{i} + \sigma\mathbf1_{j - i\notin\{0, 1\}} - \delta ) / h\big ), \qquad - 1 \leq i, j \leq 2 N + 1 .
\end{equation}
In words, staying at a site or moving to the next one costs~\(b_{j} - b_{i}.\) Every other step costs at least~$\sigma$ more.

\smallskip\noindent\emph{Step 10: proof of~\eqref{eq:chain-resolvent}.}
There are finitely many pairs~\(( i, j ).\) So for each pair it suffices to find a positive excess, uniform on~$I,$ and to take the minimum at the end.

\emph{(a) No step, or a step backwards.} For~$j = i$ use~\(\left \lVert G \right \rVert \leq C / h\). For~$j<i$ take
\begin{math} \sigma<\min_{k}\left ( b_{k + 1} - b_{k}\right ) \end{math}. Then the exponent~\(b_{j} - b_{i} + \sigma\) is negative, so the right side of~\eqref{eq:chain-resolvent} is at least~\(C_{\delta} \mathrm{e}^{\delta / h},\) and the same bound suffices.

\emph{(b) A step to the next site.} For~\(j = i + 1\) use the local formulas. For~\(0 \le i < 2 N\) the kernel~\eqref{eq:p9-local-kernel} has size~\(h^{-3/2} \mathrm e^{-C_i/h}\) at the centers, and~$\operatorname{Re} L$ is continuous. For~\(i=-1\) and~\(i=2 N\)
use~\eqref{eq:p9-well-asymptotics} at~\begin{math} X_0 \end{math} and its reflection, with exponent~$R_a.$ For given~$ \delta $ and small~\begin{math} h \end{math} the balls are so small that the exponents vary by less than~$\delta/2.$

\emph{(c) Skipping sites on a short stretch.} Let~$0 \le i < j \le 2 N,$ \begin{math} j - i = k\ge2 \end{math} and~\(kl<r_0.\) We use~\eqref{eq:generic-cubic}. Choose
$r_0,$ depending on~$a$ and~$I,$ so small that the local kernel is available up to distance~$r_{0}$ and that the coefficients of the cubic increment, including
the remainder divided by~$r^{3}$, are positive and vary by a factor less than two on any
interval of length~$r_{0}.$ The electric distances add along the segment. With~$c$ the least
cubic coefficient on this interval, the direct step has increment at least~\(c ( k l )^{3},\) whereas the~$k$ single steps have total increment at most~\(2 c \cdot k l^{3}.\) So the gain is at least
\begin{math} c\left ( k^{3} - 2k\right )l^{3}>0 \end{math}.

\emph{(d) Skipping sites on a long stretch.} Let~\(0 \leq i < j \leq 2 N\) and~\(kl \geq r_{0}\). We cut the step in two. Take~\(\chi = \chi ( x )\) decreasing from one to zero in a thin vertical strip about~\(x = x_{i} + r_{0} / 3\). It is
constant on each oscillator support, so it commutes with~$Q,$ and~\begin{math} \chi G - G \chi = G [ P, \chi ] G. \end{math} Since~\(P_{i} \chi = P_{i}\) and~\(\chi P_{j}^{*} = 0,\)
\begin{equation*}
 P_{i}GP_{j}^{*}=P_{i}( \chi G - G\chi )P_{j}^{*}=P_{i}G[P, \chi]GP_{j}^{*} .
\end{equation*}
The commutator~\begin{math} [ P, \chi ] = -2 \mathrm{i} h \chi' ( -\mathrm{i} h \partial_{x} - \varepsilon A_{1} ) - h^{2} \chi'' \end{math} lives in the strip. For~$Z$ in the strip the first resolvent travels at least~\(r_{0} / 4\) before reaching~$Z.$ We bound the product by its exponential cost at the worst~$Z \in \operatorname{supp}d\chi$.

Near the axis use~\eqref{eq:generic-cubic}
for the first factor and~\eqref{eq:generic-agmon} for the second. By the triangle inequality for~\begin{math} d \end{math} we gain
\begin{equation*}
 \operatorname{Re}L(X_{i},Z)+d(Z,X_{j}) - d(X_{i},X_{j})
 \geq \operatorname{Re}L(X_{i},Z) - d(X_{i},Z) \geq c_{a,I}r_{0}^{3}.
\end{equation*}
Away from the axis~\eqref{eq:generic-agmon} alone suffices on both sides.
Indeed equality~\begin{math} d(X_{i},Z)+d(Z,X_{j})=d(X_{i},X_{j}) \end{math} would give a minimizing path between the wells through~\begin{math} Z, \end{math} off the axis. By uniqueness and compactness therefore~\begin{math} d( X_{i}, Z ) + d( Z, X_{j} ) - d( X_{i}, X_{j} ) \geq \eta>0 \end{math}.
Both lower bounds are independent of~$l$. In contrast,
\begin{equation*}
 b_{j} - b_{i} - d( X_{i}, X_{j} ) = \sum_{m = i}^{j - 1}( C_{m} - d( X_{m}, X_{m + 1} ) ) = O_{a, I}( kl^{3} ) = O_{a, I}( l^{2} ),
\end{equation*}
since~\(k l \leq 2.\) So for~$l$ small there is a positive excess.

To pass from exponents to norms, discard the strip at infinity, here and below, by~\eqref{eq:generic-agmon} for unbounded~$U$ with a large constant~$K.$ There the derivative in the commutator acts on~\(G P_{j}^{*},\) and it is bounded globally
by~\begin{math} \lVert ( -\mathrm{i} h \partial_{x} - \varepsilon A_{1} ) G \rVert \leq C h^{-1 / 2}, \end{math} from the quadratic form.
Cover the rest of the strip by finitely many balls retaining half the gain. On each of them use
the interior estimate for the derivative in~\([P, \chi]\), at the end of Step~6.

\emph{(e) The first visit is not to~$X_{0}.$} Let~$i = -1$ and~\(0<j \leq 2 N.\) Now~\begin{math} P_{-1} G P_{j}^{*} = \langle f_{-}, G P_{j}^{*} \cdot \rangle, \end{math} and we have to beat~$b_{j}.$ Insert as in~(d) a cutoff that varies in the strip
\begin{math} \left|x - x_{0} - l / 2\right|<l / 10, \end{math} between~$X_{0}$ and~$X_{1}.$ The point is that~\(R - d_{-}\) has already grown by an amount of order~$l$ there, whereas all later cubic corrections together are only~\(\mathcal{O} ( l^{2} ).\)

Fix a transverse range~$r > 0$ for which the points~\(( x, y ),\) \(\left \lvert y \right \rvert < r,\) with~$x$ near~$-1$ are in the ball~$\mathcal{W}$ of Step~7. For~\(Z = ( x, y )\) in the strip with~\(\left \lvert y \right \rvert < r\) use~\eqref{eq:p9-well-asymptotics} for~$G f_{-}$
and~\eqref{eq:generic-agmon} for the second factor. By the triangle inequality and Step~7,
\begin{align*}
 R( Z ) + d( Z, X_{j} ) - d_{-}( X_{j} )& \geq R( Z ) - d_{-}( Z )\\
 & \geq R_{a} - D_{a} + c_{I}\int_{x_{0}}^{x}( s + 1 )\,\mathrm{d}s
 \geq R_{a} - D_{a} + c_{a, I}l ,
\end{align*}
as~$s + 1 \geq a$ and~\(x - x_{0} \geq 2 l / 5.\)
This exceeds~\begin{math} b_{j} - d_{-}( X_{j} ) = R_{a} - D_{a} + O_{a, I}( l^{2} ) \end{math} for small~$l$.

For~\(\left \lvert y \right \rvert \geq r\) use~\eqref{eq:generic-agmon} for both factors. By uniqueness of the minimizing path, continuity and growth at infinity,
\begin{equation*}
 d_{-}\left ( x, y\right ) + d_{+}\left ( x, y\right ) \geq S + \eta_{r}, \qquad \eta_{r}>0,
\end{equation*}
with~$\eta_{r}$ independent of~$a.$ Append the remaining axial segment from~$X_{j}$ to~$a_{+}$: since~\begin{math} d_{+} ( Z ) \leq d ( Z, X_{j} ) + d_{+} ( X_{j} ) \end{math} and~\begin{math} S = d_{-} ( X_{j} ) + d_{+} ( X_{j} ), \end{math}
\begin{equation*}
  d_{-} ( Z ) + d ( Z, X_{j} ) \geq S + \eta_{r} - d_{+} ( X_{j} ) = d_{-} ( X_{j} ) + \eta_{r} .
\end{equation*}
We fixed~$r$ before
choosing~$a.$ So we may take~$a$ with~\begin{math} 2\left ( R_{a} - D_{a}\right ) = \mathcal{O}\left ( a^{2}\right )<\eta_{r} / 2 \end{math}, and then~$l$ small. The excess over~$b_{j}$ is at least~\(\eta_{r} / 2.\)

\emph{(f) The last visit is not to~\(X_{2 N}.\)} Let~\(0 \leq i < 2 N\) and~\(j = 2 N + 1.\) Conjugation by~$\Pi$ maps~$X_{i}$ to~\(X_{2 N - i},\) $f_{+}$ to~$f_{-}$ and commutes with~$G,$ and~\begin{math} T - b_{i} = b_{2 N - i}. \end{math} For the last identity use~\begin{math} L( -X,-Y ) = L( X, Y ) \end{math} and~\begin{math} L( Y, X ) = \overline{L( X, Y )}, \end{math} as reversing a path changes the sign of the field term. So~\begin{math} C_{2N - 1 - j} = C_{j}. \end{math} Taking adjoints, this case reduces to~(e).

\emph{(g) A direct passage.} Let~$i = -1$ and~\(j = 2 N + 1.\) Use both strips: $\chi_{L}$ decreases in the strip of~(e) and~$\chi_{R}$ in the reflected strip.
Put~$D_L=[P,\chi_L],\ D_R=[P,\chi_R].$ On the left strip~\(\chi_{R} = 1,\)
so~\(D_{L}\chi_{R} = D_{L}\). Moreover~\(\chi_{L} f_{-} = f_{-}\) and~\begin{math} \chi_{L} f_{+} = \chi_{R} f_{+}=0 \end{math}. Using~\begin{math} \chi G - G \chi = G [ P, \chi ] G \end{math} twice we get
\begin{equation*}
 \langle f_{-}, G f_{+}\rangle = \langle f_{-}, G D_{L} G f_{+}\rangle
 = \langle f_{-}, G D_{L} \chi_{R} G f_{+} \rangle = \langle f_{-}, G D_{L} G D_{R} G f_{+}\rangle .
\end{equation*}
For strip points~$Z, Z'$ near the axis, \(\left \lvert y \right \rvert < r,\) we use~\eqref{eq:p9-well-asymptotics} at both ends. Then
\begin{equation*}
 R\left ( Z\right ) + d\left ( Z, Z'\right ) + R\left ( -Z'\right ) \geq S + 2\left ( R_{a} - D_{a}\right ) + 2c_{a, I}l
\end{equation*}
by adding both endpoint gains from~(e) to~\begin{math} d_{-} ( Z ) + d ( Z, Z' ) + d_{+} ( Z' ) \geq S. \end{math} This exceeds~$T$ for small~$l,$ as~\begin{math} T = S + 2 ( R_{a} - D_{a} ) + \mathcal{O}_{a, I} ( l^{2} ). \end{math} If either point lies outside the fixed
transverse range, say~$Z,$ use~\eqref{eq:generic-agmon}
throughout. The cost is at least~\begin{math} d_{-} ( Z ) + d_{+} ( Z ) \geq S + \eta_{r} > T + \eta_{r} / 4 \end{math} for small~$l.$

Taking the minimum over the finitely many pairs proves the claim~\eqref{eq:chain-resolvent}. The constants were chosen in the order~$r,$ $a,$ $r_{0},$ $N,$ $\sigma.$

\smallskip\noindent\emph{Repeated visits.}

\smallskip\noindent\emph{Step 11: the constant~$\lambda$ and the perturbation~$B_{t}.$}
We place two bumps at each site, symmetric about the axis, and choose their strength~\(\mathrm{e}^{-\lambda / t}\) such that visiting all sites once in order is cheaper than omitting some of them, and
cheaper than any further visit. Let~\(M = 2N + 1\) be the number of sites. We choose~$\lambda>0$ with
\begin{equation}\label{eq:p9-lambda}
 2M\lambda<\sigma / 2, \qquad
 \max_{I}\left ( T - S\right ) + 2M\lambda<\min\left ( c_{0}, D_{a}\right ).
\end{equation}
The first condition says that omitting visits saves less than the loss~$\sigma.$ The second is used to replace the unknown level~$z_{B}$ by~$E.$

The second condition can be met. As~$a \downarrow 0,$ both~$R_{a}$ and~$D_{a}$ are given by their quadratic parts at the well, so~\(R_{a} / D_{a} \to \kappa\) uniformly on~$I.$ By condition~(i) of Step~7
the limit of~\begin{math} 2 ( R_{a} - D_{a} ) / D_{a} \end{math} is~\(2 ( \kappa - 1 ) < 1 / 2.\)
Choose~$a$ with~\(D_{a}<c_{0}\) and~\begin{math} 2\left ( R_{a} - D_{a}\right )<D_{a} / 2 \end{math}, then
take~$N$ so large that the sum of the cubic corrections is below
\(D_{a} / 4\). So~\(T - S < 3 D_{a} / 4,\) and~\begin{math} \min ( c_{0}, D_{a} ) = D_{a}. \end{math} These requirements on~$a$ and~$N$ are added to those of Step~10. Only now fix~$\sigma$ and~$\lambda$.

\emph{The heights of the bumps.} Let~\(y_{j} > 0\) be the height of the bumps at site~$j.$ We shall see in Step~13 that the phase varies linearly in~$y_{N}$ and the real action quadratically. For many oscillations with negligible damping we need
\begin{equation*}
 y_{N} / h \to \infty, \qquad y_{N}^{2} / h\to0 .
\end{equation*}
For~\(t \leq h\le2t\) any~\(y_{N} = t^{\vartheta}\) with~\(1 / 2<\vartheta<1\) works. Take~\(y_{N} = t^{3 / 4}\)
and~\(y_{j} = t^{2}\) for~$j \neq N.$
For a radial~\begin{math} 0 \leq \chi \in C_{c}^{\infty}( B( 0, 1 ) ) \end{math} of integral one put
\begin{equation*}
 B_{t}\left ( X\right ) = \mathrm{e}^{-\lambda / t}\sum_{j = 0}^{2N}\sum_ \pm 
 \chi\left ( t^{-3}\left ( X - \left ( x_{j}, \pm y_{j}\right )\right )\right ).
\end{equation*}
This has the properties required at the end of Step~4. Each derivative costs~\(t^{-3},\) so~\begin{math} \left \lVert B_{t} \right\rVert_{C^{k}} \leq C_{k} t^{-3k}\mathrm {e}^{-\lambda / t}\to0 \end{math} for every~$k.$
Both reflections are preserved, since~$\chi$ is radial, \(x_{2 N - j} = -x_{j}\) and~\(y_{2 N - j} = y_{j}.\) Moreover~\(B_{t} = 0\) near the axis, because the radius~$t^{3}$ is smaller than~$t^{2}.$ Keep this
perturbation fixed for~\(t \leq h\le2t\). In this range~\begin{math} \left \lVert B_{t} \right\rVert_{\infty} \leq C \mathrm{e}^{-\lambda / t} = o ( h ), \end{math} so Step~5 applies.

\smallskip\noindent\emph{Step 12. Summing over visits at energy \(E\).}
By~\eqref{eq:p9-sign} we need the sign of \(\langle f_-,G_{B_t}(z_{B_t}) f_+\rangle\).
We replace \(z_{B_t}\) by \(E\) and retain the term of the Neumann series that visits
each site once, in order. We bound the error after division by
\(\exp(-T/h-M\lambda/t)\). The ordered term can vanish by cancellation,
so the estimate must hold independently of its magnitude.

\emph{(a) The level.} We can evaluate the inverse at~$E$. Let~\(v = u + \Pi u,\) the even combination of the quasimode of Step~7 and its reflection. The supports are disjoint, so~\(\left \lVert v \right \rVert = \sqrt{2}.\) We claim
\begin{equation*}
  \left \lVert ( P + B_{t} - E ) v \right \rVert \leq C_{\delta}\exp\left ( -\left ( \min\left ( c_{0}, D_{a}\right ) - \delta\right ) / h\right ).
\end{equation*}
The part without~$B_{t}$ is~\(\mathcal{O} ( \mathrm{e}^{-c_{0} / h} )\) by Step~7. For the part with~$B_{t}$ read~\eqref{eq:p9-quasimode}
in reverse, namely~\begin{math} u = h\langle f_{-}, u\rangle G\left ( E\right )f_{-}+\mathcal{O}\left ( h^{-1}\mathrm{e}^{-c_{0} / h}\right ) \end{math}
in~$L^{2}$. The bumps have Agmon distance at least~\(D_{a} - o ( 1 )\) from~$a_{-},$ and~$f_{-}$ is supported in a shrinking ball about~$a_{-}.$ So~\eqref{eq:generic-agmon} bounds~\(G ( E ) f_{-}\) on the bumps by~\begin{math} C_{\delta} \mathrm{e}^{-( D_{a} - \delta ) / h}. \end{math}

On even functions~\(P + B_{t}\) is self-adjoint and has the single level~\(z_{B_{t}}\) in the interval of~\eqref{eq:p9-coercive}. The distance of~$E$ to the spectrum is at most~\begin{math} \left \lVert ( P + B_{t} - E ) v \right \rVert / \left \lVert v \right \rVert, \end{math} and~$E$ is at distance~$\geq c' h$ from the other levels. Hence the residual bounds
\(\left \lvert z_{B_{t}} - E \right \rvert\). Since~\begin{math} \partial_{z} G_{B} = G_{B}^{2}, \end{math} the estimate~\eqref{eq:generic-agmon} with~$j = 2$ shows that the off-diagonal error gains the additional exponent~$S - \delta$,
\begin{equation*}
 \left \lvert \int_{E}^{z_{B_{t}}}\langle f_{-}, G_{B_{t}}\left ( z\right )^{2} f_{+}\rangle\,\mathrm{d}z \right \rvert
 \leq C_{\delta}\exp\left ( -\left ( S + \min\left ( c_{0}, D_{a}\right ) - 2\delta\right ) / h\right ).
\end{equation*}
This is the error in replacing~\begin{math} G_{B_{t}} ( z_{B_{t}} ) \end{math} by~\(G_{B_{t}} ( E ).\)
Take~\begin{math} 2\delta<\min\left ( c_{0}, D_{a}\right ) - \max_{I}\left ( T - S\right ) - 2M\lambda, \end{math} which is possible by~\eqref{eq:p9-lambda}. As~\(M \lambda / t \leq 2 M \lambda / h,\) the error is then exponentially smaller than~\begin{math} \exp ( -T / h - M \lambda / t ), \end{math} the exponential scale of the ordered term.

\emph{(b) The Neumann series.} From~\begin{math} G_{B_{t}} ( E ) = ( 1 + G B_{t} )^{-1} G \end{math} we get~\begin{math} G_{B_{t}}\left ( E\right ) = \sum_{k\ge0}\left ( -1\right )^{k}G\left ( B_{t}G\right )^{k} \end{math}. The series converges in norm since
\begin{math} \left \lVert B_{t}G \right \rVert = \mathcal{O}\left ( h^{-1}\mathrm{e}^{-\lambda / t}\right ) \end{math} and~$h \asymp t.$ Write~\begin{math} B_{t} = \sum_{j} B_{t}^{( j )}, \end{math} where~\(B_{t}^{( j )}\) contains both
bumps at the site~$j.$ For small~$t$ it is supported in the ball of~$P_{j},$ so~\begin{math} B_{t}^{( j )} = P_{j}^{*} B_{t}^{( j )} P_{j}. \end{math} A term of the series is thus given by~$k$ and the visits~\begin{math} i_{1}, \ldots, i_{k} \in \{ 0, \ldots, 2 N \} \end{math}. Put~\(i_0=-1,\ i_{k+1}=2N+1\).
Even with repetitions,
\begin{equation*}
 \sum_{\nu = 0}^{k}( b_{i_{\nu + 1}} - b_{i_{\nu}} ) = b_{2N + 1} - b_{-1} = T .
\end{equation*}
By the resolvent bound~\eqref{eq:chain-resolvent} for the~$k + 1$ resolvents and
\begin{math} \|B_{t}\|_{\infty} \leq C\mathrm{e}^{-\lambda / t} \end{math} the contribution is bounded by
\begin{equation}\label{eq:p9-visits}
 C_{\delta}^{k + 1}\exp\left ( -\frac{T + \sigma e - \left ( k + 1\right )\delta}{h}
                          -\frac{k\lambda}{t}\right ),
\end{equation}
where~$e = 1$ if some step is not of size~$0$ or~$1,$ i.e.\ skips an entry or goes backwards, and~$e = 0$
otherwise. We compare with~\begin{math} \exp\left ( -T / h - M\lambda / t\right ) \end{math}. Choose~\begin{math} \left ( M + 2\right )\delta<\min\left ( \lambda, \sigma\right ) / 4 \end{math}.

\emph{(c) At most~$M$ visits.} The~$k + 1$ steps lead from~$-1$ to~\(2 N + 1,\) so they add up to~\(2 N + 2 = M + 1.\) If all of them are zero or one, then~\(k + 1 \geq M + 1.\) So for~$k \leq M$ only the sequence~\(0, \ldots, 2N\) has~$e = 0.$
Each other term with~$k \leq M$ has~$e = 1.$ As~\begin{math} ( M - k ) \lambda / t \leq 2 M \lambda / h, \end{math} relative to~\begin{math} \exp\left ( -T / h - M\lambda / t\right ) \end{math} it
has an extra factor at most
\begin{equation*}
 C_{\delta}^{k + 1}\exp\left ( -\left ( \sigma - \left ( M + 1\right )\delta - 2M\lambda\right ) / h\right )
 \leq C_{\delta}^{k + 1}\exp\left ( -\sigma / \left ( 4h\right )\right ),
\end{equation*}
by the choice of~$\delta$ and~\eqref{eq:p9-lambda}. There are finitely many such terms.

\emph{(d) More than~$M$ visits.} Let~\(k = M + r\), $r\ge1$. Here we use only the additional factors~\(\mathrm{e}^{-\lambda / t}.\) Since~\begin{math} k + 1 = M + r + 1 \leq r( M + 2 ) \end{math} and~\(h / t \geq 1,\) we have
\begin{math} r\lambda h / t - \left ( k + 1\right )\delta \geq r\lambda / 2 \end{math}. There are~$M^{k}$ sequences.
Thus the relative tail is bounded by
\begin{equation*}
 C_{\delta}^{M + 1} M^{M}\sum_{r\ge1}
 \left ( M C_{\delta}\mathrm{e}^{-\lambda / \left ( 2h\right )}\right )^{r} = \mathcal{O}\left ( \mathrm{e}^{-\lambda / \left ( 2h\right )}\right ).
\end{equation*}
All estimates were in operator norm. So the singularity of the resolvent kernel on the diagonal, which would matter between
equal sites, plays no role. We conclude
\begin{equation}\label{eq:p9-ordered}
  \langle f_{-}, G_{B_{t}} ( z_{B_{t}} ) f_{+} \rangle = ( -1 )^{M} \langle f_{-}, G B_{t}^{( 0 )} G B_{t}^{( 1 )} \cdots B_{t}^{( 2 N )} G f_{+} \rangle + \mathcal{O} \left ( \mathrm{e}^{-T / h - M \lambda / t - c / h} \right )
\end{equation}
for some~$c > 0,$ uniformly for~$\varepsilon \in I$ and~\(t \leq h \leq 2 t.\)

\smallskip\noindent\emph{The sign.}

\smallskip\noindent\emph{Step 13: the oscillating leading term.}
We insert the local formulas of Steps 7 and 8 into~\eqref{eq:p9-ordered} and evaluate the integrals over the small discs.

\emph{(a) Local kernels.} Consecutive sites are different and close, so~\eqref{eq:p9-local-kernel} applies to each of the~$2 N$ inner resolvents, with an error in operator norm.
Let~$\varrho>0$ be the least exponential gain of these errors over the kernels.
Expand the difference between the product of resolvents and the product of kernels by exchanging one factor at a time. In each term one factor gains~\(\mathrm{e}^{-\varrho / h},\) and the others are bounded by~\eqref{eq:chain-resolvent}. So replacing the adjacent resolvents by their local kernels in the ordered product costs at most
\begin{equation*}
 C_{\delta} \exp\left ( -\frac{T + \varrho - M\delta}{h} - \frac{M\lambda}{t}\right ),
 \qquad M\delta<\varrho / 2 ,
\end{equation*}
after decreasing~$\delta$. This is again negligible. At the ends use~\eqref{eq:p9-well-asymptotics}. Since~$G$ is self-adjoint, the first factor is the complex conjugate of~\(G f_{-},\) and~\begin{math} ( G f_{+} ) ( X ) = ( G f_{-} ) ( -X ). \end{math}

\emph{(b) The phase.} For~\begin{math} Y_{j} = ( x_{j}, u_{j} ), \end{math} \begin{math} u=(u_0,\ldots,u_{2 N}), \end{math} the phase in the matrix element is
\begin{equation*}
 \Phi(u)=\overline{\Psi(Y_{0})}+\sum_{j<2N}L(Y_{j},Y_{j+1})+\Psi(-Y_{2N}),
 \qquad \Phi(0)=T,\qquad \Phi(-u)=\overline{\Phi(u)}.
\end{equation*}
The last identity holds as the reflection~$y \mapsto - y$ turns~$\Psi$ and~$L$ into their complex conjugates. In particular they are real on the axis, and~\begin{math} \Phi ( 0 ) = 2 R_{a} + \sum_{j} C_{j} = T. \end{math} So~$\operatorname{Re} \Phi$ is even in~\begin{math} u \end{math} and~\begin{math} \operatorname{Im} \Phi \end{math} is odd.

Set~\begin{math} q=\partial_{u_N}\operatorname{Im}\Phi\left(0\right) \end{math}. (This is not the coefficient~\begin{math} q_{2 m}. \end{math}) Only~\begin{math} L (Y_{N-1},Y_N) \end{math} and~\begin{math} L (Y_{N},Y_{N+1}) \end{math} depend on~\(u_N.\) By~\eqref{eq:generic-cubic} their imaginary parts are~\(-\varepsilon\) times the integral of~\(A \cdot \mathrm d X = -y\,\mathrm{d}x\) along the oriented segments~\([Y_{N},Y_{N-1}]\) and~$[Y_{N+1},Y_N],$ up to a remainder. Both segments run to the left. If the other heights are zero, the mean height is~\begin{math} u_N/2, \end{math} so each integral is~$l u_{N}/2.$
The derivative of the remainder is~$\mathcal O_I (l^2),$ as explained at the end of Step~8. Hence~\begin{math} \left\lvert q \right\rvert=\varepsilon l+O_I\left(l^2\right),\end{math} and for large~\begin{math} N \end{math}
\[
  \left\lvert q \right\rvert \geq \varepsilon l/2 > 0 .
\]

Now let~\begin{math} Y_{j} \end{math} vary in the two discs of radius~\begin{math} t^3 \end{math} at the site~\begin{math} j. \end{math} Then~\begin{math} u_N=\pm t^{3/4}+\mathcal O (t^3), \end{math} the other heights are~\begin{math} O(t^2) \end{math}, and varying the horizontal coordinates
costs~\(O( t^3 )\). The even function~\begin{math} \operatorname {Re} \Phi \end{math} has no linear term in~\begin{math} u, \end{math} and the odd function~$\operatorname {Im} \Phi$ has no quadratic term. Consequently, throughout the discs,
\[
 \operatorname{Re}\Phi=T+\mathcal O\left(t^{3/2}\right),\qquad
 \operatorname{Im}\Phi=\pm qt^{3/4}+\mathcal O\left(t^{3/2}\right).
\]
After division by~$ h $ the errors tend to zero, since~$t^{3/2}/h \le \sqrt t$. Thus the leading phase is independent of every sign except the middle one.

\emph{(c) The amplitude.} The discs shrink to the points~\(X_j\) of the axis. For either sign of the middle bump there are~$2^{M - 1}$ choices of the other signs, and all these amplitudes tend to the same axial product
\begin{equation*}
  A = \left \lvert b ( X_{0} ) \right \rvert^{2} \prod_{j < 2 N} b_{1} ( X_{j}, X_{j + 1} ) .
\end{equation*}
This constant~\begin{math} A \end{math} (not the vector potential) is real by reflection, as~\begin{math} b_1 \end{math} is real on the axis, and it is not zero.
Each disc contributes the integral~\begin{math} t^6 \end{math} of its bump. Each of the two ends and each of the~\begin{math} M - 1 \end{math} kernels contributes~\begin{math} h^{-3/2} \end{math}. For~\begin{math} \theta = qt^{3 / 4} / h \end{math} the sum over the signs of the middle bump gives
\begin{equation*}
 \lparen -1\rparen ^M2^{M-1}A\lparen e^{i\theta}+e^{-i\theta}\rparen =\lparen -2\rparen ^M A\cos\theta .
\end{equation*}
With~\begin{math} C=(-2)^M A \end{math} we conclude
\begin{equation*}
 \langle f_{-}, G_{B_{t}}( z_{B_{t}} )f_{+}\rangle
 =t^{6M}h^{-3( M + 1 ) / 2}\mathrm{e}^{-T / h - M\lambda / t}
 \mleft ( C( \varepsilon )\cos( qt^{3 / 4} / h ) + o( 1 )\mright ).
\end{equation*}
The errors from Step~12 and~(a) are included in~\begin{math} o (1), \end{math} since they are exponentially smaller and the prefactor is a power of~\begin{math} t. \end{math} Each factor of~\begin{math} C \end{math} is continuous and nonzero on~\begin{math} I \end{math}, so~\begin{math} \min_{I}|C|>0 \end{math}. The~\begin{math} o \lparen 1 \rparen \end{math} is uniform for~\begin{math} \varepsilon \in I \end{math} and~\begin{math} t \leq h \leq 2 t. \end{math}

\emph{(d) Both signs occur.} Fix~\begin{math} \varepsilon \in I \end{math} and let~\begin{math} h \end{math} run from~\begin{math} t \end{math} to~\begin{math} 2 t. \end{math} The potential~\begin{math} V+B_t \end{math} does not change. The phase~\begin{math} q t^{3 / 4} / h \end{math} is continuous in~\begin{math} h, \end{math} and uniformly on~\begin{math} I \end{math} it varies by
\begin{equation*}
 \left \lvert \frac{qt^{3 / 4}}{t} - \frac{qt^{3 / 4}}{2t} \right \rvert
 \geq \tfrac {1}{4} l\left ( \min I\right )t^{-1 / 4}\longrightarrow\infty .
\end{equation*}
As soon as this exceeds~\begin{math} 2 \pi, \end{math} there are~\begin{math} h_1,h_2 \in [t,2 t] \end{math} at which the cosine is~\begin{math} 1 \end{math} and~$-1.$ If the absolute value of the uniform remainder is less than~\begin{math} \min_{I} \left\lvert C \right\rvert, \end{math} the matrix element has opposite signs at~$h_{ 1 }$ and~\begin{math} h_{2}. \end{math} By~\eqref{eq:p9-sign} so does the signed gap. Hence both signs occur for every field in~\begin{math} I \end{math}
for small~$t$ with~\begin{math} 2t<1/n \end{math}. In other words~\(V + B_{t} \in \mathcal U_{I, n}\) for all small~\(t,\) and~\(V + B_{t} \to V,\) proving density. The values of~\begin{math} h \end{math}
may depend on the field. The perturbation is the same throughout~$I$.
With Step~1 this proves the theorem.
This gives no linear count as in Theorem~\ref{thm:flat-bumps}.
\end{proof}

\section*{Statements and Declarations}
\noindent\textbf{Funding.} No funding was received for this work.

\noindent\textbf{Competing interests.} The author declares no relevant financial or
non-financial competing interests.

\medskip
\noindent\textbf{AI assistance.} OpenAI Codex assisted with drafting and revising the
manuscript, developing proof arguments, comparing citations with their sources, and checking
the LaTeX build. It also assisted with writing and running the numerical code and preparing
all three figures. Responsibility for the manuscript and computations rests with the author.

\raggedbottom

\end{document}